\documentclass[a4paper,11pt,reqno,twoside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathrsfs,mathtools}
\usepackage[a4paper,textwidth=153mm,textheight=232mm,centering,
  headheight=14pt,headsep=16pt,footskip=24pt]{geometry}
\usepackage[protrusion=true,expansion=true]{microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\definecolor{linkink}{RGB}{23,63,87}
\usepackage[unicode,colorlinks=true,linkcolor=linkink,citecolor=linkink,
 urlcolor=linkink,hypertexnames=false,linktoc=all,bookmarksnumbered,
 bookmarksdepth=2,bookmarksopen=true,bookmarksopenlevel=0,
 pdfdisplaydoctitle=true,pdfstartview=FitH]{hyperref}
\hypersetup{
 pdftitle={Transverse structures and surface pullbacks for codimension-one holomorphic foliations},
 pdfauthor={},
 pdfsubject={Holomorphic foliations on projective and compact K\"ahler manifolds},
 pdfkeywords={transverse projectivity, separatrix, Ueda theory, positive currents,
 algebraic reduction, minimal models}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.2em,
 itemsep=2pt,topsep=4pt,parsep=0pt}
\setlist[itemize]{leftmargin=1.7em,itemsep=2pt,topsep=4pt,parsep=0pt}
\allowdisplaybreaks[1]
\renewcommand{\thepart}{\Roman{part}}
\renewcommand{\thesection}{\thepart.\arabic{section}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\PP}{\mathbb P}
\newcommand{\CC}{\mathbb C}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\FF}{\mathcal F}
\newcommand{\HH}{\mathcal H}
\newcommand{\GG}{\mathcal G}
\newcommand{\OO}{\mathcal O}
\newcommand{\II}{\mathcal I}
\newcommand{\TT}{\mathscr T}
\newcommand{\VV}{\mathbb V}
\newcommand{\wh}{\widehat}
\newcommand{\wt}{\widetilde}
\newcommand{\bdel}{\bar\partial}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dlog}{\dd\!\log}
\newcommand{\rel}{\mathrm{rel}}
\newcommand{\sect}[1]{\S\ref{#1}}
\newcommand{\sects}[2]{\S\S\ref{#1}--\ref{#2}}

\DeclareMathOperator{\Supp}{Supp}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\BB}{BB}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Spf}{Spf}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\Rea}{Re}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\cO}{\mathcal O}

\newcommand{\cM}{\mathcal M}

\newcommand{\ddc}{dd^c}
\newcommand{\db}{\bar\partial}

\newcommand{\avg}{\mathop{\rm av}}
\newcommand{\op}{O_{\rm pol}}
\newcommand{\oh}{O_{\infty}}
\newcommand{\hz}{\mathcal H}
\newcommand{\dx}{d_{\hz}}
\newcommand{\bx}{\db_{\hz}}
\newcommand{\lap}{\Delta_{\hz}}
\newcommand{\lt}{\mathscr L}

\newcommand{\sch}{\mathcal S}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\divi}{\operatorname{div}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\supp}{\operatorname{Supp}}
\newcommand{\mult}{\operatorname{mult}}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\textrm{arXiv:#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\newcommand{\mat}{\mathcal M}
\newcommand{\glie}{\mathfrak{sl}_2}
\newcommand{\g}{\mathfrak g}

\newcommand{\cE}{\mathscr E}
\newcommand{\cL}{\mathscr L}

\newcommand{\mc}[1]{\mathcal{#1}}

\newcommand{\sreg}{\mathrm{reg}}
\newcommand{\psef}{pseudo-effective}
\newcommand{\Mcond}{\mathrm{D}}
\newcommand{\Scond}{\mathrm{S}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\ad}{\operatorname{ad}}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\NS}{\mathrm{NS}}
\newcommand{\BC}{\mathrm{BC}}
\newcommand{\RRR}{\mathsf R}

\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\qsim}{\sim_{\QQ}}

\theoremstyle{plain}
\newtheorem{kahlerthm}{Theorem}

\newtheorem{conclusion}[theorem]{Consequence}
\newtheorem{goal}[theorem]{Boundary assertion}
\theoremstyle{definition}
\newtheorem{mmresults}[theorem]{Minimal model theorems}
\newtheorem{projectivecase}[theorem]{Projective input}

\makeatletter
\def\toclevel@part{0}
\def\toclevel@section{1}
\def\toclevel@subsection{2}
\newcommand{\partappendices}{%
 \par\setcounter{section}{0}\setcounter{subsection}{0}%
 \def\sectionname{Appendix}%
 \renewcommand{\thesection}{\thepart.\Alph{section}}}
\newcommand{\articlepart}[3]{%
 \clearpage\thispagestyle{plain}%
 \setcounter{section}{0}\setcounter{subsection}{0}\setcounter{mainthm}{0}%
 \let\sectionname\@empty
 \renewcommand{\thesection}{\thepart.\arabic{section}}%
 \refstepcounter{part}\def\@currentlabelname{#3}\label{part:#1}%
 \addcontentsline{toc}{part}{Part \thepart. #2}%
 \gdef\shortpart{PART #1.\enspace\MakeUppercase{#3}}%
 \markboth{\shortpart}{\shortpart}%
 \begingroup\centering
 {\large\scshape Part \thepart\par}\vspace{.65em}%
 {\Large\bfseries #2\par}\endgroup
 \vspace{.45em}}
\newenvironment{synopsis}{\par\smallskip\begingroup\small
 \leftskip=1.65em\rightskip=1.65em\noindent\ignorespaces}
 {\par\endgroup\medskip}
\newcommand{\currentsection}[1]{%
 \markboth{\shortpart}{\thesection.\enspace\MakeUppercase{#1}}}
\newcommand{\frontheading}[2]{%
 \phantomsection\def\@currentlabelname{#2}\label{#1}\addcontentsline{toc}{part}{#2}%
 {\centering\large\scshape #2\par}\medskip}
\newcommand{\guidehead}[2]{\par\addvspace{1.1em}\penalty-100
 \phantomsection\def\@currentlabelname{#2}\label{intro:#1}\addcontentsline{toc}{section}{#2}%
 \noindent{\bfseries #2}\par\nobreak\smallskip\nobreak\noindent\ignorespaces}
\renewcommand{\@bibtitlestyle}{\thispagestyle{plain}\frontheading{refs}{References}%
  {\small\noindent For works listed with an arXiv identifier,
  theorem, section and page numbers refer to the indicated
  version unless another edition is specified.\par\medskip}}
\makeatother
\newcommand{\partlink}[1]{\hyperref[part:#1]{Part~#1}}
\newcommand{\partsummary}[2]{\noindent
  \hyperref[part:#1]{\makebox[2.75em][l]{\textsc{#1.}}#2\nobreak
   \hfill\pageref*{part:#1}}\par}
\newcommand{\mainresult}[2]{\par\medskip
 \noindent\textbf{#1}\enspace\textup{(#2).}\enspace\ignorespaces}
\newcommand{\sectionline}[2]{%
 \noindent\hyperref[#1]{\makebox[4.2em][l]{\ref*{#1}}#2\nobreak
 \leaders\hbox to .62em{\hss.\hss}\hfill\nobreak
 \makebox[2.15em][r]{\pageref*{#1}}}\par}
\newcommand{\chapterline}[2]{\par\addvspace{.8em}%
 \noindent\hyperref[#1]{\textbf{#2}\nobreak\hfill\textbf{\pageref*{#1}}}%
 \par\nobreak\vspace{.3em}}
\newcommand{\guideline}[2]{%
 \noindent\hyperref[intro:#1]{\hspace*{4.2em}#2\nobreak
 \leaders\hbox to .62em{\hss.\hss}\hfill
 \makebox[2.15em][r]{\pageref*{intro:#1}}}\par}

\title[Transverse structures and surface pullbacks]{Transverse structures and surface pullbacks\\
for codimension-one holomorphic foliations}
\subjclass[2020]{Primary 37F75, 32S65. Secondary 14E30, 14G40, 32J27, 32U40}
\keywords{Holomorphic foliation, transverse projective structure, surface pullback,
separatrix, Ueda theory, nodal curve, positive current, algebraic reduction}

\begin{document}
\begin{abstract}
We prove that every possibly singular codimension-one holomorphic
foliation on a connected compact K\"ahler manifold of dimension at
least three admits a singular transverse projective structure in
the meromorphic sense or is the pullback of a foliation by curves
under a dominant meromorphic map to a smooth projective surface.
On projective space one may take the target to be the plane.
For a projective threefold the proof turns on the intersection
matrices of the curves bounding invariant surface germs. When
a germ converges and its matrix is singular, torsion on the nodal
boundary and a local fibration criterion produce algebraic curves
in the leaves. When all the matrices are negative definite,
we construct two extensions of line bundles. For a divergent
formal surface, an estimate for positive currents constrains
the divisors obtained by reduction to positive characteristic.
On a compact K\"ahler manifold we prove that the foliation is
transversely affine or descends to the algebraic reduction.
We give two proofs of the covering property of simple manifolds
used in this step. The second also gives nonvanishing for
pseudo-effective adjoint divisors of Kawamata log terminal pairs
with effective rational boundary and identifies their divisorial
negative parts in Kodaira dimension zero.
\end{abstract}
\maketitle
\markboth{GENERAL INTRODUCTION}{TRANSVERSE STRUCTURES AND SURFACE PULLBACKS}
\frontheading{intro}{General introduction}
A codimension-one holomorphic foliation is locally given at a regular
point by the level sets of a submersion. There are two quite different
ways in which this local description might simplify globally. One
can try to choose the submersions so that changes of transverse
coordinate are M\"obius transformations. One can also look inside
the leaves for a family of compact subvarieties of codimension two in
the ambient manifold. In the first case the transverse geometry has a
flat connection. In the second, passage to the space of the
subvarieties may reduce the foliation to a differential equation on a
surface.

\mainresult{The projective alternative}{Theorems~\ref{V:thm:all}
and~\ref{V:thm:projective}}
Let $\FF$ be a possibly singular codimension-one holomorphic foliation
on a smooth complex projective variety $X$ of dimension $n\geq3$.
Then $\FF$ admits a singular transverse projective structure
in the meromorphic sense or satisfies
\[
          \FF=\pi^*\GG,\qquad
          \pi:X\dashrightarrow S
\]
for a dominant rational map to a smooth projective surface and a
foliation by curves $\GG$ on $S$. If $X=\PP^n$, one may take
$S=\PP^2$.

Here and throughout, pullback includes saturation. The assertion
for general $X$ is the Cerveau--Lins Neto alternative. We use
Brunella's conjecture on projective space for the strong assertion
with the plane as target. The terminology in the literature varies
\cite[p.~2]{CLNPisa}, \cite[p.~4]{Cerveau},
\cite[p.~2]{LBPRT}. Section~\ref{V:sub:transverse-projectivity-historical-terminology}
compares the formulations and explains the role of the polar
hypersurfaces. For orientation, see the \hyperref[intro:proofs]{guide to the proofs}
on page~\pageref{intro:proofs} and the \hyperref[contents]{contents}
beginning on page~\pageref{contents}.

\guidehead{meaning}{Transverse geometry and the surface target}
The two conclusions can hold at once. If $f$ is a rational first
integral, $\dd f$ is a closed rational form defining $\FF$. Choose a
second rational function $g$ algebraically independent of $f$.
Then $(f,g)$ maps $X$ dominantly to $\PP^1\times\PP^1$ and pulls the
foliation by the fibers of the first projection back to $\FF$.
At the other extreme a closed rational form can define a foliation
with no algebraic curve tangent through a general point. For a
logarithmic form on a torus this follows by testing the residues on
the normalization of such a curve
(Example~\ref{V:ex:projectivity}).

For a rational generator $\omega$ of the conormal of $\FF$, the
transverse projective condition is the existence of rational
one-forms $\eta,\gamma$ satisfying
\[
 \dd\omega=\eta\wedge\omega,\qquad
 \dd\eta=\gamma\wedge\omega,\qquad
 \dd\gamma=-\eta\wedge\gamma .
\]
Indeed these are the flatness equations for a trace-free matrix of
one-forms. A line in the rank-two bundle singles out the foliation.
Thus the intrinsic notion uses a flat meromorphic connection and a
meromorphic section of the projectivized bundle
\cite[Definition~3.3]{LBPRT}. This distinction matters on a compact
K\"ahler manifold, where the normal line may have no meromorphic
frame. The affine condition uses a flat meromorphic connection on the
normal line for which the defining form is covariantly closed. It
implies the projective condition by a triangular connection
(\sect{VI:sub:structures-used-here}).

\mainresult{The compact K\"ahler alternative}{Theorem~\ref{VI:k:thm:alternative}}
The same conclusion holds on a connected compact K\"ahler manifold
$X$ of dimension at least three, with a dominant meromorphic map
to a smooth projective surface. First we show that $\FF$ is
transversely affine or descends to the algebraic reduction of
$X$. In the latter case the problem reduces to a projective
variety of dimension $a(X)$. A bound on the fiber dimensions
in a tower suffices for a direct proof of the first step.
In arbitrary dimension we give two proofs of this step using
the minimal model program.

\guidehead{curve}{Why a curve on a surface enters the problem}
To see the local issue in the projective case, work on a smooth
projective threefold $Y$. Suppose that a smooth invariant surface
germ $S$ along a connected compact curve $D$ is Zariski dense in $Y$.
Three independent rational functions on $Y$ remain algebraically
independent as meromorphic germs on $S$. If $D$ supports the central
fiber of a proper local map to a disk, its nearby fibers are compact
curves tangent to the foliation. Their images are algebraic, and a
parameter-space argument turns them into a dominating family. This
is one way to reach the surface target. The delicate step is to
produce the local map.

Write $D=\bigcup D_i$ and $Q=(D_i\cdot D_j)_S$. The multiplicities
of a fiber give a positive vector in the kernel of $Q$. Conversely,
if $Q$ has a positive null vector, the associated integral cycle
$Z$ has degree zero on every component. To be a fiber, a multiple
of $Z$ must be principal. Already on $D$ this requires
$\OO_S(Z)|_D$ to be torsion. At a node one has to compare
trivializations on the two branches, and this comparison can
survive every test on the individual components. There is a further
difficulty if $S$ is known only to finite orders along $D$. The
intersections and the line on $D$ are then still defined, while
there may be no analytic neighborhood in $S$ on which to look
for compact fibers.

The first four parts develop four independent results suggested by
this problem. Each gives its own hypotheses and proofs. In particular
the proof at the complex places in Part~\ref{part:II} is direct.
Section~\ref{II:sec:optional} gives a second proof of just that step
using Part~\ref{part:I}. Part~\ref{part:IV} proves the local analytic
estimates it needs on finite approximations. Neither the growth
theorems nor the analytic fibration criterion are invoked for a
divergent formal surface.

\guidehead{I}{Part I. Neighborhoods of curves}
Begin with a compact connected reduced curve $D$ in a smooth surface
germ $(S,D)$. There is no foliation in the hypotheses. Let $Z$ be
an effective divisor of support $D$, and suppose $\OO_S(Z)|_D$ has
order $d<\infty$. Theorem~\ref{I:thm:fibration} gives the equivalence
\[
 \operatorname{trdeg}_{\CC}\mathcal M(S,D)>2
 \quad\Longleftrightarrow\quad
 \text{there is a proper local fibration with zero divisor }dZ .
\]
Here $\mathcal M(S,D)$ consists of meromorphic germs along the
whole curve. For the primitive positive null cycle the prescribed
fiber is minimal and the nearby fibers are connected. The order
hypothesis is essential even for a smooth elliptic curve
(Example~\ref{I:ex:theta}).

This criterion is a consequence of a quantitative study of the
obstruction theory of Ueda and Koike
\cite{U83,U91,Knodes,Klin}. For a nodal curve of finite type $n$
with unitary flat normal line, the optimal rate for a strictly
plurisubharmonic function tending to infinity is
$r_D^{-n}\mathcal A_D$, where $r_D$ is a defining norm
(Theorem~\ref{I:thm:nodal}). If the first obstruction survives on
the normalization, $\mathcal A_D=1$. If it comes from the dual
graph, even the angle of a local defining function may matter.
For example, a single cycle with trivial normal character can
give the extra factor $1+\log(1/r_D)|\cos\theta|$.
Resolution and rounded thickenings replace $n$ by a rational
exponent for singular and nonreduced divisors of multidegree zero
in the finite unitary case (Theorem~\ref{I:thm:weighted}).
For reduced curves the fractional part is related to multiplier
ideal jumping numbers. The criterion above can be read without
the sharp angular estimates, by the route in
\sect{I:sub:how-sign-obtained}.

\guidehead{II}{Part II. Torsion on a nodal boundary}
Two copies of $\PP^1$ meeting at two nodes give a useful test.
Glue the trivial line on each component by scalars $1$ and
$\lambda\in\CC^*$. A change of frame can remove either scalar.
The quotient survives, so the line is torsion exactly when
$\lambda$ is a root of unity. On a general nodal curve the same
phenomenon occurs once for each independent cycle of the graph.

Theorem~\ref{II:thm:main} proves torsion of $\OO_S(Z)|_D$ for the
primitive null cycle under the formal graph hypotheses of
\sect{II:sec:data}. The inputs include three independent ambient
functions on each generic graph, compatible algebraic models and
a differential recursion. Heights first control the classes in the
Jacobians of the components. After taking a common power one has
a character of the graph. Slopes of norms at finite places and a
construction of pseudoconcave boundaries at complex embeddings
control this character. Thus the conclusion gives a single
trivialization on $D$, exactly the datum required before applying
the fibration criterion.

\guidehead{III}{Part III. Logarithmic forms and two extensions}
On a smooth projective threefold let $E$ be a reduced invariant
divisor with simple normal crossings, let $N$ be the normal line
of the foliation, and put $L=N-E$. Differentiating logarithmic
defining forms in local frames leads to two extension classes.
Their simultaneous control requires numerical and cohomological
information. If the logarithmic form has at most isolated zeros
and $L^2\equiv0$, Theorem~\ref{III:thm:regular} gives the projective
alternative.

In general one looks for an effective rational correction
$\Delta$ on $E$ such that $(L+\Delta)^2\equiv0$. Theorem~\ref{III:thm:extensions}
specifies the additional vanishings on $\lceil\Delta\rceil$ and
$\lceil2\Delta\rceil$. When all external boundary matrices on the
separated model are negative definite, the same intersection
calculation gives the correction and these vanishings
(Proposition~\ref{III:prop:correction} and
Theorem~\ref{III:thm:definite}). Weak branches can leave extra terms
in the square. Lemma~\ref{III:lem:mixed} records them for later use.
The passage from threefolds to higher dimension is a separate
result, Theorem~\ref{III:thm:slicing}.

\guidehead{IV}{Part IV. Positive currents near a formal surface}
Suppose a formal surface along a nodal curve is divergent at a
smooth point of the curve. Near a smooth patch write $t$ for a
boundary parameter and $x$ for a transverse graph equation
truncated beyond order $l$. A positive metric with local weight
$\varphi$ is tested by
\[
 \varphi\leq a\log|t|+O(1)\qquad\text{on }\ |x|\leq|t|^l .
\]
For an analytic surface the weight $\log|x|$ would already allow
$a=l$. Under the degree and triviality conditions of
\sect{IV:sub:local-setting}, and in the absence of a formal boundary
equation, Theorem~\ref{IV:thm:nodalcur} bounds $a$ independently of
the metric on the given line and of large $l$. The proof reads the
first obstruction from periods of a mixed curvature coefficient.

A root construction extends the estimate to a weighted cycle $K$.
On a projective threefold let $B$ be a real divisor class with
$B\cdot K=0$ and let $\|[L_m]/m-B\|\leq\epsilon_m\to0$ for integral
divisors $L_m$. Under the hypotheses of \sect{IV:sec:face},
Theorem~\ref{IV:thm:asymptotic} gives
\[
 h^0(Y,\OO_Y(L_m))=o\!\left(m^2(1+m\epsilon_m)\right).
\]
It also gives uniqueness of a movable ray perpendicular to the cycle
on each smooth blowup model, if such a ray exists. The application
will have to produce a nonzero class on this ray.

\guidehead{V}{Part V. The three cases in the projective argument}
By Theorem~\ref{III:thm:slicing} we can work on a threefold.
A rational first integral gives a transverse structure immediately.
Otherwise we separate the invariant sheets over the singular curves.
An external sheet is a formal separatrix which is not one of the
global invariant divisors. Its boundary matrix is negative
semidefinite. This sign gives an ordered pair of tests.

\begin{enumerate}
\item \emph{Some convergent sheet has singular boundary matrix.}
On an ordinary sheet Part~\ref{part:II} gives a positive multiple
$T$ of the null cycle with trivial line on the boundary.
On a convergent weak sheet the polar primitive gives this
trivialization for the irregular divisor itself. The sheet is
Zariski dense. Corollary~\ref{I:cor:dense} applies with $d=1$,
giving a holomorphic equation of precisely $T$. Its completion
suffices for Lemma~\ref{III:lem:function}. Appendix~\ref{V:sec:formal}
also gives a proof working directly in the completion.
\item \emph{All the matrices are negative definite.} This includes
an empty collection of external sheets. Theorem~\ref{III:thm:definite}
applies on the separated model.
\item \emph{Both tests fail.} A singular matrix remains, and its
sheet is divergent. The local equations force it to be weak
on every boundary component. Under failure of the alternative
one constructs a movable class as a limit of normalized classes of
prime divisors in the zero divisor of the curvature in positive
characteristic (Theorem~\ref{V:thm:oneP}). Part~\ref{part:IV} controls
the orders on modifications. Orthogonality then transfers from
the boundary to adjacent invariant divisors. Congruences for the
orders of the curvature around circuits and at their exits give
the contradiction in Theorem~\ref{V:thm:noweak}.
\end{enumerate}

The first two cases suffice if every external separatrix converges
(Theorem~\ref{V:thm:three}). For the full projective argument,
\sect{V:sec:short} gives the short proof and
\sects{V:sec:primes}{V:sec:exits} treat the last case.

On simply connected smooth projective varieties of dimension at
least two, a transverse projective structure gives an invariant
hypersurface (Proposition~\ref{III:prop:invariant}). On $\PP^n$,
$n\geq3$, this gives the invariant-hypersurface corollary.
In the absence of such a hypersurface, one obtains a plane
pullback with geometrically integral general fiber. Every regular
point, even a point of indeterminacy, belongs to an integral
projective tangent subvariety of dimension $n-2$
(Theorem~\ref{V:b:thm:all}). Appendices~\ref{V:b:sec:special}--\ref{V:b:sec:higher}
give a second proof of this corollary and its refinements without
reduction to positive characteristic. The exceptional curves and
the pole bound used there are specific to projective space.

\guidehead{VI}{Part VI. Affine structures and algebraic reduction}
Let $a_X:X\dashrightarrow A$ be an algebraic reduction with $A$
smooth projective and $\dim A=a(X)$. Theorem~\ref{VI:k:thm:low}
gives an intrinsic affine structure or $\FF=a_X^*\HH$ if $X$ is
dominated by the top of a tower of meromorphic fibrations ending
in a projective manifold, with
\[
                         \dim V_i-a(V_i)\leq3
\]
for the very general fiber of every step. The one-step tower
given by $a_X$ applies whenever $\dim X-a(X)\leq3$. In particular
this covers nonprojective threefolds and fourfolds of positive
algebraic dimension. Corollary~\ref{VI:k:cor:four} also covers
nonsimple fourfolds of algebraic dimension zero. These conclusions
about affine structure or descent use neither the projective
alternative nor higher-dimensional termination.

In the descent case, a point cannot carry the required foliation.
A curve gives a meromorphic first integral and a surface is
already a suitable target. Only for $a(X)\geq3$ do we invoke
Theorem~\ref{V:thm:all}, on $A$. We then pull back the transverse
structure or compose the two maps. This is the sole use of
Part~\ref{part:V} in the proof. For a nonprojective K\"ahler
threefold $a(X)\leq2$, so this last invocation is unnecessary.

For the unrestricted assertion the central problem is a covering
property of simple compact K\"ahler manifolds. These are manifolds
of dimension at least two through whose very general point there
is no proper positive-dimensional irreducible compact analytic
subset. Condition $(\Mcond)$ asks for a dominant generically finite
meromorphic map from a normal compact K\"ahler space with Kawamata
log terminal singularities and no prime divisors. Theorem~\ref{VI:k:thm:volume}
gives a volume criterion for this condition. We give two routes
to it.
\begin{itemize}
\item Corollary~\ref{VI:k:cor:hw} applies the good minimal model
theorem of Hacon and Wang \cite[Corollary~1.2]{k-HW} twice,
first to the canonical divisor and then after adding a small
boundary. Remark~\ref{VI:k:rem:inputs} explains the role of
logarithmic subadditivity.
\item Theorems~\ref{VI:n:thm:main} and~\ref{VI:n:thm:NV} use
termination with scaling by Hacon and Wang
\cite[Theorem~1.1]{k-HW} and the projective good minimal model
theorem of Hu, Ji and Liu \cite[Theorem~1.1]{k-HJL}.
The induction gives nonvanishing for a pseudo-effective klt
adjoint with effective rational boundary. In Kodaira dimension
zero its pullback to a resolution is rationally linearly equivalent
to its divisorial negative part. If the adjoint is also nef,
it is rationally trivial.
\end{itemize}
Both routes use the minimal model program. The intermediate
adjunction result, Theorem~\ref{VI:k:thm:NVintro}, explains precisely
how termination and a theorem in dimension three extend the tower
bound to four.

\guidehead{reading}{Reading the paper}
Parts~\ref{part:I}--\ref{part:IV} can be read in any order.
For the projective proof, begin with \sect{V:sec:short} and follow
the references for the relevant boundary matrix. For the compact
K\"ahler argument, begin with Theorems~\ref{VI:k:thm:low},
\ref{VI:k:thm:reduction} and~\ref{VI:k:thm:general}.
The Roman numeral in a reference identifies the part. For example,
Theorem~\ref{I:thm:fibration} concerns a local fibration, whereas
Theorem~\ref{V:thm:three} concerns convergent separatrices.
Notation is local to each part. In particular, $K_S$ in the
projective separatrix argument denotes an irregular divisor, while
$K_X$ in the minimal model argument denotes a canonical divisor.

\clearpage
\guidehead{proofs}{Principal statements and proofs}
The last two columns give page numbers. A proof that extends
over several sections is linked at its concluding step. In
particular, the first two rows lead to the distance and
nonunitary cases. The arguments for these rows begin together
in \sect{I:sec:type}. The last two rows share a single induction.

\vspace{.65em}
\begingroup\small
\newcommand{\proofline}[3]{\hyperref[#2]{#1}&
 \hyperref[#2]{\ref*{#2}}&\hyperref[#2]{\pageref*{#2}}&
 \hyperref[#3]{\pageref*{#3}}\\}
\renewcommand{\arraystretch}{1.35}
\noindent\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}lrr@{}}
\hline
Result&Number&Statement&Proof\\
\hline
\proofline{Optimal growth near a nodal curve}{I:thm:nodal}{I:sub:growth-measured-distance}
\proofline{Singular and nonreduced divisors}{I:thm:weighted}{I:sub:joining-comparison}
\proofline{Local fibration criterion}{I:thm:fibration}{I:proof:thm:fibration}
\noalign{\vskip3pt}
\proofline{Torsion on the entire boundary}{II:thm:main}{II:proof:thm:main}
\noalign{\vskip3pt}
\proofline{Two extensions}{III:thm:extensions}{III:proof:thm:extensions}
\proofline{Negative definite boundaries}{III:thm:definite}{III:proof:thm:definite}
\proofline{Restriction and descent}{III:thm:slicing}{III:proof:thm:slicing}
\proofline{The case of zero correction}{III:thm:regular}{III:proof:thm:regular}
\noalign{\vskip3pt}
\proofline{Order estimate for positive currents}{IV:thm:nodalcur}{IV:proof:thm:nodalcur}
\proofline{Growth and movable classes}{IV:thm:asymptotic}{IV:proof:thm:asymptotic}
\noalign{\vskip3pt}
\proofline{Brunella's conjecture on projective space}{V:thm:projective}{V:proof:thm:projective}
\proofline{The Cerveau--Lins Neto alternative}{V:thm:all}{V:proof:thm:all}
\proofline{Convergent external separatrices}{V:thm:three}{V:proof:thm:three}
\noalign{\vskip3pt}
\proofline{The compact K\"ahler alternative}{VI:k:thm:alternative}{VI:proof:k:thm:alternative}
\proofline{The tower criterion}{VI:k:thm:low}{VI:proof:k:thm:low}
\proofline{Reduction by covers}{VI:k:thm:reduction}{VI:proof:k:thm:reduction}
\proofline{Adjunction in one lower dimension}{VI:k:thm:NVintro}{VI:proof:k:cor:fourfull}
\proofline{Passage from descent to the alternative}{VI:k:thm:general}{VI:proof:k:thm:general}
\proofline{A model without divisors}{VI:n:thm:main}{VI:proof:n:thm:main}
\proofline{Nonvanishing and rigidity}{VI:n:thm:NV}{VI:proof:n:thm:main}
\hline
\end{tabular*}\par
\endgroup

\vspace{1em}
\noindent\textit{Sources for the K\"ahler arguments.}
Several constructions in Part~\ref{part:VI} come from the OpenAI
Math Release preprints. The descent of a Hodge line in
\sect{VI:n:sec:compare} uses \cite[Proposition~2.7]{k-OAIOrb}.
The comparison of strata, the action on top forms and the
fibration argument build on \cite[\S\S4--5]{k-OAILog}.
The two-diagonal method in Appendix~\ref{VI:k:app:line}
comes from \cite[\S6]{k-OAILog} and \cite[\S5.3]{k-OAINum}.
The estimate in Appendix~\ref{VI:k:app:metric} is due to
\cite[Lemma~5.1]{k-OAICB}. The extension from the boundary uses
the cyclic cover and restriction arguments of
\cite[Lemma~7.1 and Proposition~7.3]{n-OAIBL}.
Remark~\ref{VI:k:rem:inputs} explains the precise role of
logarithmic subadditivity in \cite{k-OAIOrb,k-OAILog,k-OAIChar}.
The two minimal model theorems used in the induction are
recorded in \sect{VI:n:sec:intro}.\par

\clearpage
\markboth{CONTENTS}{CONTENTS}\thispagestyle{plain}
\frontheading{contents}{Contents}
\begingroup\small\setlength{\parindent}{0pt}
\setlength{\baselineskip}{15.1pt}
\chapterline{intro}{General introduction}
\guideline{meaning}{Transverse geometry and the surface target}
\guideline{curve}{Why a curve on a surface enters the problem}
\guideline{I}{Part I. Neighborhoods of curves}
\guideline{II}{Part II. Torsion on a nodal boundary}
\guideline{III}{Part III. Logarithmic forms and two extensions}
\guideline{IV}{Part IV. Positive currents near a formal surface}
\guideline{V}{Part V. The three cases in the projective argument}
\guideline{VI}{Part VI. Affine structures and algebraic reduction}
\guideline{reading}{Reading the paper}
\guideline{proofs}{Principal statements and proofs}
\chapterline{part:I}{I. Pseudoconcave neighborhoods of nodal curves and Ueda theory}
\sectionline{I:sec:intro}{Questions and principal results}
\sectionline{I:sec:type}{The obstruction on a reduced curve}
\sectionline{I:sec:geometry}{A family of flat circle bundles joined by cylinders}
\sectionline{I:sec:poisson}{Poisson equations with a varying twist}
\sectionline{I:sec:energy}{The obstruction energy}
\sectionline{I:sec:levi}{The full Levi form}
\sectionline{I:sec:critical}{The critical rate and the phase of the obstruction}
\sectionline{I:sec:cover}{Removing multiplicities}
\sectionline{I:sec:growth}{The two power exponents}
\sectionline{I:sec:log}{Nonunitary identifications at the nodes}
\sectionline{I:sec:matrix}{Arbitrary weights on the support}
\sectionline{I:sec:fibration}{Meromorphic germs and a holomorphic fiber}
\sectionline{I:sec:compact}{A bound on a compact surface}
\sectionline{I:sec:filtration}{A filtration of the first obstruction space}
\sectionline{I:sec:examples}{Examples and consequences}
\sectionline{I:sec:questions}{Further questions}
\chapterline{part:II}{II. Heights, non-Archimedean geometry, and torsion on nodal curves}
\sectionline{II:sec:intro}{The torsion problem}
\sectionline{II:sec:data}{The geometric and arithmetic hypotheses}
\sectionline{II:sec:graphs}{Fields of definition and convergence}
\sectionline{II:sec:heights}{Torsion on the individual components}
\sectionline{II:sec:gluing}{Gluing around the nodes}
\sectionline{II:sec:example}{An example and a comparison}
\clearpage
\noindent{\centering\large\scshape Contents \textnormal{\textit{(continued)}}\par}\medskip
\setlength{\baselineskip}{17.2pt}
\chapterline{part:III}{III. Foliations, logarithmic forms, and rank-two extensions}
\sectionline{III:sec:intro}{The logarithmic criterion}
\sectionline{III:sec:curves}{Producing algebraic curves in the leaves}
\sectionline{III:sec:model}{A resolved model and its separatrices}
\sectionline{III:sec:weak}{Incidences among compact sheets}
\sectionline{III:sec:weights}{Weights from the ordinary traces}
\sectionline{III:sec:corrected}{The corrected logarithmic normal line}
\sectionline{III:sec:trace}{The trace and nef classes}
\sectionline{III:sec:oriented}{Restriction of flat sections to the trace}
\sectionline{III:sec:lift}{Cohomology of the rounded divisors}
\sectionline{III:sec:logvanish}{Logarithmic forms on the correction divisor}
\sectionline{III:sec:structures}{Transverse structures and rational differential forms}
\sectionline{III:sec:integrability}{Invariant divisors and logarithmic integrability}
\sectionline{III:sec:coordinate}{Two sources of a transverse coordinate}
\sectionline{III:sec:connection}{A criterion in terms of two extensions}
\sectionline{III:sec:higher}{Passage to higher dimension}
\sectionline{III:sec:mixed}{The correction in the presence of weak traces}
\chapterline{part:IV}{IV. Positive currents near divergent formal surfaces and birational geometry}
\sectionline{IV:sec:intro}{Local and projective estimates}
\sectionline{IV:sec:currents}{Finite approximations and the fiber Laplacian}
\sectionline{IV:sec:periods}{Periods on the compact levels}
\sectionline{IV:sec:nodalcur}{Averaging a positive current}
\sectionline{IV:sec:slopes}{The order function and the period identity}
\sectionline{IV:sec:face}{Weighted null cycles and descent}
\sectionline{IV:sec:growth}{Sections of varying divisors}
\sectionline{IV:sec:movable}{Movable divisors of degree zero}
\sectionline{IV:sec:blowups}{Two blowup ideals}
\clearpage
\noindent{\centering\large\scshape Contents \textnormal{\textit{(continued)}}\par}\medskip
\setlength{\baselineskip}{12.6pt}
\chapterline{part:V}{V. The Cerveau--Lins Neto alternative and Brunella's conjecture}
\sectionline{V:sec:intro}{The projective alternatives}
\sectionline{V:sec:short}{The three cases on a threefold}
\sectionline{V:sec:primes}{Separation of the weak traces in finite characteristic}
\sectionline{V:sec:face}{Construction of a movable limit}
\sectionline{V:sec:orth}{An orthogonality constraint}
\sectionline{V:sec:arith}{Orders of the divisor of the curvature}
\sectionline{V:sec:transport}{The ordinary components adjacent to a weak trace}
\sectionline{V:sec:exits}{The adjacent surfaces}
\sectionline{V:sec:end}{Final passage to the projective theorems}
\sectionline{V:sec:formal}{A formal defining function without analytic linearization}
\sectionline{V:b:sec:special}{A second route on projective space}
\sectionline{V:b:sec:weak}{Weak separatrices and exceptional curves}
\sectionline{V:b:sec:irrational}{Continuation across an irrational corner}
\sectionline{V:b:sec:exceptionalweights}{The correction on exceptional primes}
\sectionline{V:b:sec:connection}{The connection criterion and the proof in dimension three}
\sectionline{V:b:sec:higher}{The reduction to a foliation on the plane}
\chapterline{part:VI}{VI. The compact K\"ahler alternative and algebraic reduction}
\sectionline{VI:k:sec:intro}{The compact K\"ahler problem}
\sectionline{VI:k:sec:descent}{Meromorphic descent}
\sectionline{VI:k:sec:embed}{Families of pointed embeddings}
\sectionline{VI:k:sec:symmetry}{Horizontal sections and descent}
\sectionline{VI:k:sec:cy}{Horizontal sections in algebraic dimension zero}
\sectionline{VI:k:sec:rank}{Rank of a projective triple}
\sectionline{VI:k:sec:torus}{Fibers of algebraic dimension zero}
\sectionline{VI:k:sec:proof}{Proof of the reduction}
\sectionline{VI:k:sec:low}{Covers and the low-dimensional cases}
\sectionline{VI:k:sec:inputs}{Cotangent tensors on simple manifolds}
\sectionline{VI:k:sec:volume}{A volume criterion for the covering property}
\sectionline{VI:k:sec:adjunction}{An alternative reduction by adjunction}
\sectionline{VI:n:sec:intro}{Nonvanishing and simple manifolds}
\sectionline{VI:n:sec:neg}{Negative parts and changes of model}
\sectionline{VI:n:sec:split}{Finding the fibration}
\sectionline{VI:n:sec:compare}{A rank-one comparison}
\sectionline{VI:n:sec:ambro}{Isomorphisms along the null directions}
\sectionline{VI:n:sec:lift}{Nonvanishing in the fibration case}
\sectionline{VI:n:sec:program}{Two consequences of the ordinary program}
\sectionline{VI:n:sec:adj}{Adjunction and comparison of restrictions}
\sectionline{VI:n:sec:link}{Extension from a stratum boundary}
\sectionline{VI:n:sec:scalar}{The scalar of a top form}
\sectionline{VI:n:sec:boundary}{Construction of the boundary section}
\sectionline{VI:n:sec:end}{Completion of the induction}
\sectionline{VI:k:app:line}{The line-bundle argument on a simple manifold}
\sectionline{VI:k:app:metric}{Metrics on nef klt adjoints}
\chapterline{refs}{References}
\endgroup

\articlepart{I}{Pseudoconcave neighborhoods of nodal curves\\ and Ueda theory}{Ueda theory and local fibrations}

\begin{synopsis}
Let $D$ be a compact connected nodal curve in a smooth complex surface.
For unitary flat normal line and finite Ueda type $n$, we determine
the optimal growth of strictly plurisubharmonic functions tending to
infinity along $D$. The power of a defining norm is $-n$.
If the first obstruction vanishes on the normalization, periods on
the dual graph contribute an additional factor that can depend on
the argument of a defining equation. We prove a one-sided
constancy theorem at the resulting rate. Resolution and a cyclic
cover give rational thresholds for arbitrary positive divisors
of multidegree zero. For reduced curves the possible positive
fractional parts are the complements of multiplier ideal jumps
below one. Finally, for a positive divisor $Z$ supported on $D$
with $\cO_S(Z)|_D$ of order $d$, three algebraically independent
meromorphic germs characterize the existence of a local fibration
with central divisor $dZ$. The fibration criterion allows arbitrary
curve singularities.
\end{synopsis}

\section{Questions and principal results}\label{I:sec:intro}
\currentsection{Questions and principal results}

Let $D$ be a compact connected curve in a smooth complex surface.
When can one find a holomorphic function whose zero divisor is $D$?
A necessary condition is that $\cO_S(D)|_D$ be trivial. Even with
this condition, extending a first-order equation through successive
thickenings can fail. The failure has a geometric consequence.
There are then arbitrarily small neighborhoods of $D$ with smooth,
strictly pseudoconcave boundary. For a smooth curve, Ueda's
theory relates these very different behaviors to the problem of
linearizing local defining functions to successively higher orders.
A finite obstruction has a quantitative consequence. Its order is the
threshold for the growth of strictly plurisubharmonic functions tending
to infinity along the curve \cite{U83,KT}.

At a node, the first obstruction may disappear on both branches.
For instance, the normalization of a rational curve with one node has
no first cohomology of the structure sheaf. On the curve itself there
is still a one-dimensional space of classes, measured by a difference
of values over the node. How can such a class control the Levi form at
every point of a punctured neighborhood? We study this question using
a smoothing of the underlying real surface. A difference of values
across a cylinder of length $L$ can be accommodated with energy of
order $L^{-1}$. The crucial fact is that a nonzero class cannot be
accommodated at smaller cost.

Three questions guide this part. How rapidly must a strictly
plurisubharmonic function grow as it approaches the curve? How does
that rate change under resolution or a change of multiplicities?
When do meromorphic functions force the existence of a fibration?
Theorems~\ref{I:thm:nodal}, \ref{I:thm:weighted} and \ref{I:thm:fibration}
answer these questions. The last one can be read first.

\subsection{The nodal theorem}\label{I:sub:nodal-theorem}
Throughout, $S$ is a smooth complex surface, with no compactness or
K\"ahler assumption unless indicated. A curve is a compact connected
reduced divisor. We allow reducible curves and nodes on an irreducible
component. For an effective divisor $Z$ write $[Z]=\cO_S(Z)$,
$r_Z=|s_Z|$ for the norm of its canonical section in a smooth Hermitian
metric, and $\delta_D$ for distance to $D=\supp Z$. The metric choices
only change these quantities by bounded positive factors near the
compact support. A statement of constancy near the curve always
allows shrinking the neighborhood.

For a unitary flat line $N=[D]|_D$, the type is the largest $k$ for which
$[D]$ agrees with the flat extension of $N$ on the scheme $kD$,
with value $\infty$ allowed. See Section~\ref{I:sec:type} for the
order convention and the obstruction class.

For a positive function $G$ tending to infinity along $D$, we say
that $G$ is an \emph{optimal growth rate} if there is a smooth
strictly plurisubharmonic function $\Phi$ on a punctured neighborhood
with $cG\le\Phi\le CG$ for some $c,C>0$, and if every plurisubharmonic
$\psi$ there with $\limsup_{p\to D}\psi(p)/G(p)\le0$ is constant near
$D$. This last condition is a one-sided upper bound. Equivalently,
for every $\varepsilon>0$ the inequality $\psi\le\varepsilon G$
holds sufficiently near $D$. There is no lower bound on $\psi$. We write
$L(R)=\log(1/R)$ for $R$ small and positive.

Here is the factor $\mathcal A_D$ in the critical rate, specified
up to bounded positive factors. If the first obstruction is nonzero
on the normalization, set $\mathcal A_D=1$. Otherwise call it a
\emph{graph class}. For infinite normal character put
$\mathcal A_D=\sqrt{L(r_D)}$. For finite character work on the
connected unramified cover killing the character, including
the identity cover in the trivial case. In a flat frame
represent the graph class by complex edge differences $d_e$ of
minimum squared norm modulo vertex differences. The real symmetric
matrix $\sum_e d_e d_e^{\mathsf t}/\sum_e|d_e|^2$, viewing $d_e$
as a real column of length two, has eigenvalues $p\ge q\ge0$,
$p+q=1$. If $w$ is a defining equation flat to order $n$, measure
$\theta=\arg(w^{-n})$ from the first eigenaxis in that frame. Put
\begin{equation}\label{I:eq:rateintro}
 \mathcal A_D=
 \big(L(r_D)^{2p}\cos^2\theta+L(r_D)^{2q}\sin^2\theta\big)^{1/2}.
\end{equation}
Sections~\ref{I:sec:energy} and \ref{I:sec:critical} justify this
description, including its independence of the sheet. A single
cycle gives $(p,q)=(1,0)$ for a nonzero graph class in a trivial
line. In this case $\mathcal A_D\asymp 1+L(r_D)|\cos\theta|$.
A purely radial square root of the logarithm would give a false
constancy assertion (Example~\ref{I:ex:loop}).

\begin{mainthm}[Optimal rate for a nodal curve]\leavevmode\label{I:thm:nodal}
Let $D$ be nodal, with unitary flat normal line and finite type $n$.
Then
\[
                         r_D^{-n}\mathcal A_D
\]
is an optimal growth rate. For each $b>n$ there is also a smooth
strictly plurisubharmonic function comparable to $r_D^{-b}$.
In particular $D$ has arbitrarily small relatively compact
neighborhoods with smooth strictly pseudoconcave boundary.
If $D$ has a node, the corresponding sharp upper bound in terms
of distance is $\delta_D^{-2n}\mathcal A_D$. There exists
a smooth strictly plurisubharmonic function tending to infinity
subject to this bound, and any little-$o$ upper bound forces
constancy.
\end{mainthm}

\begin{corollary}\leavevmode\label{I:cor:nodal}
Let $D$ be a compact connected reduced nodal divisor with
$\cO_S(D)|_D\simeq\cO_D$. If no formal function along $D$
has divisor $D$, then $D$ has arbitrarily small relatively compact
neighborhoods with smooth strictly pseudoconcave boundary.
\end{corollary}

\begin{proof}\leavevmode\phantomsection\label{I:proof:cor:nodal}
For trivial normal line, existence of an equation to every finite
order yields a compatible formal generator of the ideal of $D$,
by the affine stabilization argument of Section~\ref{I:sec:type}.
The hypothesis therefore forces a finite type $n$. Apply
Theorem~\ref{I:thm:nodal} with $b=n+1$ and use large regular
superlevels, adjoining $D$.
\end{proof}

No condition is imposed on the dual graph or on the restrictions
of the first obstruction. At a node $r_D\asymp |xy|$, whereas $\delta_D\asymp\min(|x|,|y|)$.
The factor two in Theorem~\ref{I:thm:nodal} requires a propagation argument,
since the inequality between these two quantities alone gives only
one direction.

\subsection{Singularities and multiplicities}\label{I:sub:singularities-multiplicities}
For a positive function $R$ tending to zero along $D$, call the
infimum of $b>0$ admitting a smooth strictly plurisubharmonic
$\Phi\to+\infty$ with $\Phi\le C R^{-b}$ the power threshold for $R$.
The empty infimum is $\infty$. A bound is understood on some punctured
neighborhood, which may depend on $b$.

\begin{mainthm}[Singular and nonreduced divisors]\leavevmode\label{I:thm:weighted}
Let $Z=\sum a_iD_i$ have positive integral coefficients, connected
compact support $D$ of arbitrary singularities and $Z\cdot D_i=0$ for
all $i$. On an embedded resolution by point blowups separating the
branches at all singular points write $T=\pi^*Z=\sum a'_i C_i$
and $C=\supp T$.
\begin{enumerate}
\item Suppose $[T]|_C$ is unitary flat. Let $F$ be the unitary flat
line on the original germ inducing it after pullback, and set
\[
 \nu=\sup\{\alpha\ge0:\ [T]\simeq\pi^*F\ \text{on}\
                              \lceil\alpha T\rceil\}.
\]
Then $\lfloor\nu\rfloor=n_Z$, the largest $j\ge0$ for which
$[Z]$ and $F$ agree on $jZ$, allowing infinity. For finite $\nu$
the power thresholds for $r_Z$ and $\delta_D$ are respectively
$\nu$ and $M\nu$, where $M=\max_{x\in D}\mult_x Z$.
In this case $\nu>0$ and $\nu a'_i$ is integral for some $i$.
Let $\mathcal A_Z$ be the factor above on the reduced nodal
model of Section~\ref{I:sec:cover}, averaged over the sheets.
It is one if the next obstruction for the rounded divisors
is nonzero on the normalization of its supporting curve
(Proposition~\ref{I:prop:orders}). Then
\[
                         r_Z^{-\nu}\mathcal A_Z
\]
is an optimal growth rate. There is a smooth strictly plurisubharmonic
function diverging along $D$ with upper bound
$C\delta_D^{-M\nu}\mathcal A_Z$ and a little-$o$ upper bound
forces constancy. For any $b>\nu$ the positive construction can
also be made comparable to $r_Z^{-b}$.
If $n_Z=\infty$, both power thresholds are infinite.
This assertion leaves open the existence of functions growing
faster than every power.
\item If $[T]|_C$ is not unitary flat, $L(r_Z)^2$ is an optimal
growth rate.
The equivalent rate $L(\delta_D)^2$ gives power threshold zero
for each convention.
\end{enumerate}
\end{mainthm}

The distinction between $[T]|_C$ and $[Z]|_D$ matters. The former
may be unitary even when the latter has a nontrivial additive
gluing datum at a cusp. In that situation the integral type $n_Z$
can be zero while the rational exponent is positive.
For a reduced curve with unitary flat normal line, $n_Z$ is the
usual type. Thus Theorems~\ref{I:thm:nodal} and~\ref{I:thm:weighted} give an affirmative answer to the
existence question in \cite[Question 6.6]{Klin} and specify the
growth laws including the critical order. Singularities can change
the number itself. For a rational curve with an ordinary cusp and
trivial normal line of finite type $n$, the defining-norm threshold
is $n+1/6$ (Proposition~\ref{I:prop:cusp}). In fact for reduced
curves the fractional part and the test for a graph class can be
computed from a filtration of the first obstruction space
(Section~\ref{I:sec:filtration}). Every nonzero leading class is
realizable by a surface germ. The possible positive fractional parts
are precisely the numbers $1-c$ for jumping numbers $c<1$ of the
multiplier ideals of the curve. Example~\ref{I:ex:four} exhibits both
corrections on a simply connected curve.

If a different choice of multiplicities is used to measure growth,
the threshold changes by a maximum of coefficient ratios.
Proposition~\ref{I:prop:matrix} treats arbitrary weights and the cases
where the intersection matrix has no positive null vector.

\subsection{A field criterion}\label{I:sub:field-criterion}
Write $\cM(S,D)$ for the field of \emph{convergent} meromorphic
germs along $D$. A local fibration means a proper surjective
holomorphic map from a neighborhood to a disk, with the stated central
divisor. The following criterion only uses the trivial-normal-line
case of the analytic construction.

\begin{mainthm}[Local fibration criterion]\leavevmode\label{I:thm:fibration}
Let $D$ be a compact connected reduced curve, of arbitrary
singularity type, in a smooth complex surface germ $(S,D)$.
Let $Z$ be an effective divisor with reduced support $D$.
If $[Z]|_D$ has finite order $d$, the following conditions are equivalent.
\begin{enumerate}
\item $\trdeg_\C\cM(S,D)>2$.
\item $\trdeg_\C\cM(S,D)=\infty$.
\item There is a nonconstant holomorphic germ along $D$.
\item There is a local fibration with zero divisor $dZ$.
\end{enumerate}
More generally $D$ is the support of a fiber if and only if the
field condition holds and the intersection matrix has a primitive
positive integral null vector defining a cycle $Z_0$ for which
$[Z_0]|_D$ is torsion. If the order is $d_0$, all possible fibers
supported on $D$ are the positive multiples of $d_0Z_0$.
The fibration with minimal central divisor has connected nearby
fibers. For $Z=hZ_0$ one has $d=d_0/\gcd(d_0,h)$ and
$dZ=\operatorname{lcm}(d_0,h)Z_0$. The divisor in
\textup{(iv)} need not be minimal.
\end{mainthm}

Whenever a positive null cycle exists, the fiber condition is also
equivalent to the existence of a nonconstant formal function
(Proposition~\ref{I:prop:ring}).
For $Z=D$ and trivial normal line this gives precisely the fiber
$D$. On a compact surface we also show that, under the torsion
hypothesis, the finite exponent $\nu$ is at most $d$
(Proposition~\ref{I:prop:compact}). In particular a reduced curve
of rational components with trivial normal line on any compact
complex surface is a fiber, even with singularities and cycles.
Example~\ref{I:ex:theta} shows that
numerical triviality cannot suffice in Theorem~\ref{I:thm:fibration}, even for a smooth
elliptic curve on a Zariski-dense surface germ in a projective
threefold.

\subsection{Relation to earlier work}\label{I:sub:relation-earlier-work}
Ueda proved the smooth growth estimates away from the critical
exponent and a linearization theorem including the torsion case in \cite[Theorems 1--3]{U83}. He treated
nonunitary normal bundles for a rational curve with one node in
\cite[Theorems~1--2, p.~682]{U91}. Koike \cite{Knodes} developed the
obstruction theory at nodes. In the arXiv numbering, Theorem 1.5
treats trivial normal line on a tree when the first obstruction is
nonzero on every component. Example~\ref{I:ex:tree} discusses the
distance convention in that version. Theorem 1.6 treats nonunitary
gluing on a cycle for type at least four in that paper's convention. The logarithmic
argument here uses a graph of arbitrary shape and only the leading
line on its components. Koike and Uehara \cite{KU} used a branched
cover and contraction in the ordinary cusp case, including a product
of deck translates to descend a fiber. Their exponent is a positive
multiple of $1/6$. We determine which one occurs.

For the formal principle on compact K\"ahler surfaces see
\cite[Corollary~1.4]{Kformal}, with the additional hypotheses
there. For singular curves see \cite{Klin}. The infinite-type
input in Theorem~\ref{I:thm:fibration} is Koike's theorem for a torsion normal line on a
reduced curve \cite[Theorem 1.1]{Klin}. We also give a deformation
argument using only Douady's representability theorem for this
step. Koike and Takakura
\cite[Theorems 1.2--1.3]{KT} distinguish a pseudoconcave basis from
a single plurisubharmonic function tending to infinity. Their
finite-type criterion already includes singular and nonreduced
divisors. It assumes a K\"ahler neighborhood, a unitary restriction
to the reduced support, a power bound in the defining norm and
Levi rank at least two. They also characterize the power threshold
for smooth curves on surfaces. In Section~\ref{I:sec:growth} we adapt
their integral argument to surfaces with an arbitrary Hermitian metric.
Proposition~\ref{I:prop:susp} adapts the suspension examples of
\cite{U83,KO,KT} to an arbitrary plane branch on a curve with
elliptic normalization, addressing \cite[Question 6.5]{KU}.

The relevance of Andreotti's algebraic dependence theorem
\cite[Th\'eor\`eme 4]{And} to smooth curves of finite type is
explained in \cite[\S2.3]{CLPT} and \cite[Corollary 2.6]{PT}.
Pereira \cite[Theorems 7.10, 7.11 and 7.13]{PereiraForms} applies
it to semi-global separatrices with smooth torsion boundary. We give a local section count
and a version for arbitrary multiplicities, independent of any
foliation. Corollary~\ref{I:cor:nodal} gives a criterion for
strictly pseudoconcave neighborhoods of a nodal curve with
trivial normal line. At the critical growth rate we need
control of the full Levi form on the cylinders at the nodes,
including the mixed term.

\subsection{How the sign is obtained}\label{I:sub:how-sign-obtained}
We use the first obstruction to choose an approximately holomorphic
transverse parameter. In its logarithm $\rho+i\theta$ the real
smoothings have cylinders of length $\rho/n+O(1)$. For a unitary
character of infinite order the local smoothings instead define
a foliation of a compact three-manifold. Section~\ref{I:sec:poisson}
constructs a Poisson solver of sufficient accuracy in both settings.
Section~\ref{I:sec:energy} bounds the obstruction energy from below.
For a prospective potential $e^{af}$ with $f$ close to $\rho$, the
tangential Levi term contributes that energy after rescaling, and the
mixed term in the Schur complement costs $1/a$ times the same energy.
Section~\ref{I:sec:osc} turns the resulting signed average into a
pointwise inequality. At $a=1$ the leading terms cancel. The variation
of the conformal structure in the middle of each cylinder then
contributes to the next term. It gives a first-order equation in
the radius and angle whose solution is the weight in
\eqref{I:eq:rateintro}. The smallest eigenvalue zero requires
additional control of the mixed derivatives.

\smallskip
\noindent\emph{A short route to Theorem~\ref{I:thm:fibration}.}
The criterion requires only one strictly positive mean on the
reduced model. Here is a reading order which isolates that calculation.
First read Section~\ref{I:sec:type} and the trivial-character case
of Sections~\ref{I:sec:geometry}--\ref{I:sec:energy}. Use
\eqref{I:eq:mean} with $a=2$ and continue directly with
Sections~\ref{I:sec:osc} and~\ref{I:sec:boundaries}. Only the
positive sign is needed. This gives Corollary~\ref{I:cor:nodal}.
Then read Lemma~\ref{I:lem:root} and the holomorphic norm construction
in Section~\ref{I:sec:holnorm}, and go to Section~\ref{I:sec:fibration}.

In particular the critical angular estimates, the comparison of
rounded orders, and the section on nonunitary identifications are
unnecessary for this implication.

\section{The obstruction on a reduced curve}\label{I:sec:type}
\currentsection{The obstruction on a reduced curve}

Let $D$ be compact, connected and reduced. In this section its singularities
are arbitrary. Write $I=\cO_S(-D)$, $N=\cO_S(D)|_D$ and assume that $N$
is unitary flat. We use the same letter for a line bundle and its invertible
sheaf. The space $kD$ has ideal $I^k$, so $D$ is the first thickening in
this convention.

\subsection{Flat comparisons}\label{I:sub:flat-comparisons}
The following order convention will be useful throughout. An
isomorphism of lines on $nD$ is a statement modulo $I^n$ about
their transition functions. For defining equations themselves the
same statement is modulo $I^{n+1}$, since one divides by one local
generator of $I$ to form the transition functions.

A section of a unitary flat line on $D$ is parallel. Indeed, on the compact
components of the normalization the squared norm is subharmonic, hence
constant, and the values agree over the singularities. In particular a
nonzero section trivializes the line. This also proves uniqueness of
the unitary flat structure up to parallel isomorphism. A torsion line of
order $d$ has such a structure, obtained by taking local $d$-th roots of
a generator of its $d$-th power. Its character has order $d$.

We use flat extensions to the germ. For clarity, locally constant transition
functions on a finite cover of $D$ extend over a smaller neighborhood of $D$
after refinement. Shrink the cover to sets whose closures lie in the original
sets. On each resulting compact overlap separate the finitely many sets of
constant value by disjoint open neighborhoods. The unwanted overlaps and
failures of the cocycle law can be removed by shrinking around $D$ once more,
by compactness. The same argument extends an isomorphism of local systems.
Equivalently one can use a small regular neighborhood of a triangulation of
the pair, as in \cite[\S2]{Klin}. Topologically $D$ is obtained from its
normalization by identifying finite sets of points. This follows from
compactness and the description of the fibers of the normalization.
In particular $H_1(D,\Z)$ is free abelian, by joining the preimages of each
singularity to a new vertex by edges and contracting the resulting trees.
Every $\C^*$-valued character therefore has a $q$-th root for each
positive integer $q$, unitary if the character is unitary.

Write $F$ for the flat extension of $N$ and set $P=\cO_S(D)\otimes F^{-1}$.
Choose an identification $P|_D\simeq\cO_D$. Define the type $n$ to be the
first $n\ge1$ such that $P|_{(n+1)D}$ is nontrivial, and $\infty$ if none
exists. A trivialization on $kD$ may always be normalized to be the chosen
one on $D$, since units on $D$ are constant. If trivializations exist for
every $k$, compatible ones exist. Indeed the spaces of sections with
prescribed value on $D$ are nonempty finite-dimensional affine spaces.
Their images at each fixed order stabilize by descending dimension. The
stable images map onto one another, and every section in them is a generator
by reduction modulo the nilradical. This proves equivalence with formal
triviality. In the case $N=\cO_D$, a formal trivialization is equivalent to
a formal function generating $I$.

Choose local equations $t_i$ so that, up to the largest order in question,
\begin{equation}\label{I:eq:trans}
 t_i=c_{ij}t_j\pmod{I^{n+1}},\qquad |c_{ij}|=1,
\end{equation}
with locally constant multipliers. We use the convention that the $t_i$
are the coordinate functions of the canonical section in local frames.
Thus the components of a section of $F$ transform by $c_{ij}$. Indeed
\eqref{I:eq:trans} says that the comparison is trivial on $nD$.
Lifting the local unit factors on $nD$ gives actual holomorphic equations
after refinement. Conversely these equations give the required
trivialization.

\begin{lemma}[First obstruction]\leavevmode\label{I:lem:class}
For finite type $n$, the differences
\[
 a_{ij}=(t_i^{-n}-c_{ij}^{-n}t_j^{-n})|_D
\]
are regular and define a nonzero class in $H^1(D,N^{-n})$. With the
first-order identification fixed, the class is independent of the system
\eqref{I:eq:trans}. A change by a common scalar rescales the class.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{I:proof:lem:class}
On an overlap write $t_i=c_{ij}t_j(1+b_{ij}t_j^n)$.
The expression before restriction is
\[
 c_{ij}^{-n}t_j^{-n}\big((1+b_{ij}t_j^n)^{-n}-1\big)
   =-n c_{ij}^{-n} b_{ij}+O(t_j^n).
\]
Divisibility here is in the local ring, also when $t_j=xy$.
The cocycle law follows by telescoping in a common frame. A
splitting permits us to add local holomorphic terms $h_i$ to $t_i^{-n}$ so
that the differences vanish on $D$. Replacing $t_i$ by
$t_i(1+t_i^nh_i)^{-1/n}$ improves \eqref{I:eq:trans} by one order. The
converse follows by reversing this operation if the correction starts in
degree $n+1$.

To compare two systems, first align the linear terms. If the first
difference has degree $k+1$ with $1\le k<n$, its coefficient on $D$ is
a section of $N^{-k}$ and hence parallel. Extend it as a parallel family
$b_i$ and make the coordinate change $t_i\mapsto t_i+b_i t_i^{k+1}$
with the sign chosen to match the other system. These polynomials intertwine
the linear multipliers. Applied to the difference of order $n+1$ on
an overlap they preserve its leading coefficient since their derivatives
at zero are one. After finitely many such changes the systems differ by
terms of order $n+1$, which change $a$ by a coboundary. This proves both
independence and the claimed converse, including for reducible $D$.
\end{proof}

If $N$ has finite order, we may pass to the connected unramified cyclic
cover defined by its character. The inverse image of $D$ is connected
because the character on $D$ is onto its image. The type is unchanged.
For instance, the class in Lemma~\ref{I:lem:class} remains nonzero since
normalized trace splits pullback on cohomology. The same conclusion
follows by averaging a generator of the pullback of $P$ on a thickening
after normalizing it on the reduced inverse image. Strict plurisubharmonic
functions descend by averaging over the sheets and upper bounds for
plurisubharmonic functions pull back. Thus in proving the analytic theorem
for nodes there are just two cases to consider, trivial character and
character of infinite order.

For later use, let $\nu_D:\widetilde D\to D$ be the normalization
of a nodal curve, and put $M=N^{-n}$. There is an exact sequence
\[
 0\longrightarrow M\longrightarrow(\nu_D)_*\nu_D^* M
     \xrightarrow{\ \partial\ }\bigoplus_{e\ {\rm node}} M_e
     \longrightarrow 0 .
\]
The last sheaf is supported at the nodes. In each stalk the last map
takes the difference of the two branch values. Exactness follows
from $\C\{x,y\}/(xy)=\C\{x\}\times_{\C}\C\{y\}$. Thus the kernel
of restriction on $H^1$ is the cokernel of $\partial$ on global
sections. This is the graph contribution. In Section~\ref{I:sec:energy}
we will choose its representative orthogonal to the image on
global sections.

\section{A family of flat circle bundles joined by cylinders}\label{I:sec:geometry}
\currentsection{A family of flat circle bundles joined by cylinders}

Assume from now through Section~\ref{I:sec:critical} that $D$ is nodal and has
finite type $n$. A node may join two branches of the same component.
The smooth case corresponds to an empty set of cylinders.

The geometry has two scales. A defining equation tends to zero
exponentially in $\rho$, whereas a neck in a smooth level grows
linearly in $\rho$. We will allow polynomial losses on the latter
scale. The reference complex structure on a level is specified
intrinsically on its two-dimensional leaves. These leaves need
not be complex submanifolds of the surface.

\subsection{A smooth transverse coordinate}\label{I:sub:smooth-transverse-coordinate}
Use a partition of unity to average the local sections $t_i^{-n}$ of
$F^{-n}$ on the complement of $D$, always transporting to the same flat
frame. Call the result $W$. In each chart
\[
 W_i=t_i^{-n}+\varphi_i,\qquad
 \tau_i=t_i(1+t_i^n\varphi_i)^{-1/n}.
\]
The $\varphi_i$ extend smoothly by \eqref{I:eq:trans}. At a node arrange
$t_i=xy$ by absorbing a unit into $x$ and use just that chart on a smaller
bidisk. Thus $\varphi_i=0$ there. Choose the roots close to one. The
ratios $\tau_i/(c_{ij}\tau_j)$ are $n$-th roots of unity tending to one,
so the $\tau_i$ form a smooth section of $F$. Write in flat frames
\begin{equation}\label{I:eq:coords}
 \tau_i=e^{-(\rho+i\theta_i)/n},\qquad
 W_i=r e^{i\theta_i},\qquad r=e^\rho,\qquad \lambda=e^{-\rho/n}.
\end{equation}
The coordinate $\theta_i$ has period $2\pi n$ and changes by constants.
Thus $d\theta$ is a global closed one-form. The norm $|\tau|=\lambda$
is comparable with $r_D$, the norm of the canonical section for any
smooth metric.

Work inside a relatively compact neighborhood with $|\tau|$ bounded away
from zero on its boundary. For large $\rho$ the level $M_\rho$ is compact.
Put $\hz=\ker d\rho\cap\ker d\theta$. We describe its smooth foliation
explicitly, without assuming compactness of its leaves.

Cut fixed disks of radius $r_0$ out of the normalization at both ends of
each node. The remaining connected pieces will be called cores. Over
each core, use its flat disk bundle as smooth coordinates with transverse
coordinate $\tau$. Indeed choose a smooth tubular projection agreeing
with the branch projection on collars, using a tubular metric which is
product there. Identify the flat fibers along the short normal paths.
The projection and $\tau$ together have invertible differential on the
zero section, so give these coordinates after shrinking. On a collar we
keep the branch coordinate fixed. The level is a flat circle bundle
over the core and $\hz$ is the tangent plane at constant angle in flat
charts. In the node bidisk the intervening piece is
\begin{equation}\label{I:eq:cyl}
 0\le l=-\log(|x|/r_0)\le L=\rho/n+2\log r_0,\quad
 \alpha=\arg x,\quad
 (l',\alpha')=(L-l,-\theta/n-\alpha),
\end{equation}
with $\theta$ in the node frame. Here $l',\alpha'$ use $y$ at the
opposite end. Each point of the level is accounted for, by compactness
away from the bidisks and the equation $xy=\tau$ inside. In particular the
levels are connected. For trivial character fix a global flat frame.
The fibers of $\theta$ in $M_\rho$ are then closed connected oriented
surfaces, obtained by joining the cores by these cylinders.

Equip $\hz$ with the complex structure $J_0$ from the cores and from
the annuli $xy=\tau$. They agree on collars, where changing the branch
coordinate means a holomorphic inversion at fixed $\tau$. Choose a
conformal metric on $\hz$, fixed on the cores and equal to
$dl^2+d\alpha^2$ on the cylinders and adjacent collars. Write $dA$ for
oriented leaf area. Fiberwise disks of fixed size have uniformly bounded
geometry. We use two conventions for integration, always denoting the
integral by $\int$ and its measure by $d\mu$.
\begin{itemize}
\item For trivial character integrate with $dA$ on each fiber of
$\theta$, keeping all estimates uniform in the fiber.
\item For infinite character integrate over $M_\rho$ with
$dA\,d\theta/(2\pi n)$.
\end{itemize}
In either case volume is $O(1+\rho)$. Write $\avg$ for the corresponding
mean. For a leafwise two-form the integral means the integral of its
coefficient relative to $dA$. A leafwise exact two-form integrates to
zero, by Stokes in the first case and by wedging with the closed $d\theta$
in the second.

\subsection{Transport and norms}\label{I:sub:transport-norms}
Let $R,V$ lift $\partial_\rho,\partial_\theta$ at fixed core point.
On every cylinder use a smooth cutoff $\chi(l/L)$ equal to zero near
the first end and one near the other, and set
\[
 Rl=\chi/n,\quad R\alpha=0,\qquad
 Vl=0,\quad V\alpha=-\chi/n .
\]
These formulas keep the requisite branch coordinate fixed near each
end. The two fields preserve $\hz$, and $[R,V]$ belongs to $\hz$.
The Lie derivatives of the leafwise metric and $J_0$ by either lift
are $O(1/\rho)$, by differentiating the cutoff in $l$. We use $\lt_R,\lt_V$
for transport derivatives of leafwise tensors. The differentiation of
integrals uses these transports, with the usual variation of area.
For infinite character $V$ preserves the full level and $d\theta$.

Write $\oh(b)$ for estimates $C_k b$ in every fixed number $k$ of
leaf and transport derivatives, and $\op(b)$ when a factor
$(1+\rho)^{B_k}$ is allowed. All constants can depend on the fixed
geometry and the order. These estimates can equivalently be made in
core charts and in cylinder coordinates with either end fixed, since
the changes of frame and their derivatives are bounded.

Put $\eta_{0,i}=\db(\varphi_i|_D)$ on the cores. The $\eta_{0,i}$ are
components of a smooth $N^{-n}$-valued $(0,1)$-form on the normalization,
zero on the collars. Define a scalar leafwise form
\[
 A_0=e^{-i\theta_i}\eta_{0,i}
\]
on the cores, extended by zero on the cylinders. We have
$\lt_R A_0=0$ and $\lt_V A_0=-i A_0$.
Use $d^c f=-df\circ J$, with $J$ the ambient complex structure. In the
splitting $\hz\oplus\R R\oplus\R V$ we have
\begin{align}
 J&=J_0\oplus J_{\rm st}+\oh(\lambda),\qquad J_{\rm st}R=V,
 \label{I:eq:almost}\\
 (d^c\rho-d\theta)|_{\hz}
 &=-2r^{-1}\re(-i A_0)+\oh(\lambda/r),\qquad
 (d^c\rho-d\theta)(R,V)=\oh(\lambda/r).
 \label{I:eq:dc}
\end{align}
In the last expression we mean the two evaluations separately. On
a cylinder the product formula for $J$ is exact. In the two
logarithmic coordinates the derivatives are
\[
  R(\log x,\log y)=-\tfrac1n(\chi,1-\chi),\qquad
  V(\log x,\log y)=-\tfrac in(\chi,1-\chi).
\]
In particular $JR=V$ there, with the sign fixed by
$\arg(xy)=-\theta/n$. On a core the vectors $R,V$ in ordinary smooth coordinates
are $O(\lambda)$. The transverse first jet of $\tau_i$ is that of $t_i$.
For the more precise estimate use the identity
\[
 (d\rho+i\,d\theta)\circ J
   =i(d\rho+i\,d\theta)-2i W_i^{-1}\db\varphi_i .
\]
The restriction of $\db\varphi_i$ to a core plane tends smoothly to
$\eta_{0,i}$ with error $\oh(\lambda)$. This also controls the
transverse coefficients in \eqref{I:eq:almost}, while the core-plane
coefficients follow by smoothness. Taylor expansion in
$\tau_i,\bar\tau_i$ gives the differentiated assertions.

\section{Poisson equations with a varying twist}\label{I:sec:poisson}
\currentsection{Poisson equations with a varying twist}

Write $\dx,\bx$ for the leafwise differential and its $(0,1)$ part on
functions. Set $\dx(-\dx h\circ J_0)=(\lap h)dA$. With this sign the
Laplacian is nonpositive. Integration by parts gives
\begin{equation}\label{I:eq:scalar}
 \|\dx h\|_2^2=2\|\bx h\|_2^2,\qquad
 \bx^*\bx=-\tfrac12\lap .
\end{equation}
These formulas hold also for complex functions. The integral of the
cross term in the first identity vanishes by Stokes.

A cylinder has length comparable to $\rho$, while the allowed error
in the equation is exponentially small in $\rho$. The distinction
between the two kinds of character lies in the inverse estimate.
For trivial character the following lemma is an ordinary estimate on
long compact Riemann surfaces. For infinite character the leafwise
Laplacian need not have a bounded inverse on the orthogonal complement
of constants. We will solve to finite accuracy, retaining only finitely
many transverse modes on the cores. We give the details since applying
a compact-fiber argument directly in this case would amount to an
assumption on small divisors.

\subsection{The class of right sides}\label{I:sub:class-right-sides}
In the infinite-character case use Fourier modes $e^{ij\theta/n}$,
$j\in\Z$, with coordinates fixed on the core. On a cylinder, the
modes are taken holding $(l,\alpha)$ fixed at the first end, or
$(l',\alpha')$ fixed at the second. In the first coordinates a mode
$e^{im\alpha+ij\theta/n}$ has second-end indices $(-m,j-m)$ by
\eqref{I:eq:cyl}. Constant phases from changes of frame do not affect the
indices.

Call a smooth family with bounds $\op(1)$ \emph{admissible} if for
every $p>0$ it agrees modulo $\op(\lambda^p)$ with a smooth family
having some fixed bound $K$ on $|j|$ on each core and from each end
up to $(1/2+\delta)L$, for some $0<\delta<1/4$. Both $K$ and $\delta$
may depend on $p$. In the overlap both bounds hold, so also $|m|\le2K$.
For tensors use core and cylinder frames, including the indicated lifts.
For a scale $b$ which is a fixed power of $\lambda$, admissibility at
scale $b$ means admissibility after division by $b$. For trivial character
it means just the estimates $\op(b)$.

This class is preserved by sums, products at the product scale, the
indicated derivatives and normalized integration. In the infinite-character
case an average is a scalar depending only on $\rho$. The assertions for
derivatives follow from the angle-independent coefficients in the
cylinder frames. Scales can be enlarged by powers of $\lambda^{-1}$.
Conversely, if an admissible expression has a better bound by a fixed
power of $\lambda$, it is admissible at that smaller scale, by using
more accuracy in the approximation. Smooth functions of fixed
angle-independent coefficients and exponentially small admissible
perturbations are admissible by Taylor's formula. In particular this
applies to inversion of matrices uniformly close to fixed invertible
ones. The geometric coefficients in \eqref{I:eq:almost}--\eqref{I:eq:dc}
have this property, by Taylor expansion on the cores and the exact
cylinder formulas. On collars one may take the expansion of the
difference from the product formulas, which vanishes there.

\begin{lemma}[Poisson estimate]\leavevmode\label{I:lem:poisson}
Let $g$ be admissible at scale $b$ with $\avg g=0$. There is a smooth
$h$ admissible at scale $b$ such that
\[
 \lap h=g+\op(\lambda b).
\]
For trivial character one can take the exact mean-zero solution. Real
data have real solutions in this assertion.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{I:proof:lem:poisson}
By scaling take $b=1$. In the trivial case a Poincar\'e inequality
with polynomial constant follows by chaining $O(1+\rho)$ overlapping
sets of uniform size, with bounded multiplicity and adjacent overlaps
of area bounded below. Indeed local Poincar\'e bounds the difference of
each pair of neighboring means by a constant times the sum of the two
gradient norms. Sum along chains, then over the cover. Inverting on the
mean-zero space now gives an $H^1$ bound polynomial in $\rho$. Interior
estimates on fixed enlarged disks give every leaf derivative. To see
smooth dependence, add the projection to constants to the Laplacian,
transport to a fixed fiber locally and differentiate the inverse.
At each step the equation for the derivative involves lower transport
derivatives and the differentiated coefficients. The derivative of the
mean is controlled by differentiating the area integral. All costs are
polynomial by the preceding bounds. Uniqueness makes the solutions
global, even when the family has monodromy.

Now let the character have infinite order. Replace $g$ up to
$\op(\lambda^2)$ by an approximant in the definition and subtract its
mean. Denote this smooth finite-mode function again by $g$, with bound
$K_0$ and overlap parameter $\delta$. Fix $K=K_0+2$.

\smallskip
\noindent\emph{The projected problem.}
On $M_\rho$ use the Hilbert space of $L^2$ functions with $\dx h\in L^2$
in distributions, restricting the core frequencies to $|j|\le K$.
Thus the traces from the two pieces agree at each cut. Indeed in a
product collar the weak derivative in the length variable belongs to
$L^2$, so the traces in $L^2$ of the two angles coincide. There is no
frequency restriction in the open cylinders. Restricting the
frequencies there in just one end frame would generally lose
the boundary data prescribed in the other frame. This is a closed space
in the graph norm. On this space
\begin{equation}\label{I:eq:pc}
 \|h-\avg h\|_2\le C_K(1+\rho)^B\|\dx h\|_2.
\end{equation}
On each core apply Poincar\'e and the trace estimate to the finitely
many flat lines for the modes. More explicitly, modulo their parallel
sections the $H^1$ norm is controlled by the gradient, by compactness of
the embedding $H^1\subset L^2$ on a fixed core and the characterization
of the kernel. Thus there is a parallel function of the angles on each
core with error in $L^2$ on the core and its boundary controlled by
$C_K\|\dx h\|_2$. Its expression at a boundary is independent of $\alpha$.
The differences of these parallel functions at opposite ends are bounded
in $L^2$ by $C_K(1+\sqrt L)\|\dx h\|_2$, by integration in $l$ at
fixed $(\alpha,\theta)$ and the measure-preserving end change.
The difference map is a fixed linear map of finite-dimensional spaces.
Its kernel consists of global parallel modes on $D$. These are constants,
since no nonzero power of the character is trivial. Invert on the
orthogonal complement of the kernel, and compare the function on each
cylinder to its initial trace by integration in $l$. This proves
\eqref{I:eq:pc}, with no uniformity in $K$ needed.

In particular the Dirichlet form is coercive on the closed
mean-zero subspace for each $\rho$, with inverse bounded by a
polynomial that may depend on $K$. Riesz representation for this
form gives a unique mean-zero weak solution in the projected space,
\begin{equation}\label{I:eq:variational}
 \int\langle\dx h,\dx v\rangle\,d\mu=-\int g\bar v\,d\mu
\end{equation}
for every test function in the space. Its graph norm is polynomially
bounded. The same is true of all derivatives in $\rho$ transported by
$R$. Indeed the flow identifies the spaces since it is the identity
in core coordinates and fixes the collars in end coordinates. The
transported forms, with the constant projection added, have derivatives
bounded in graph norm by polynomial factors. Differentiating the
variational equation proves the assertion by induction.

On each core and across the adjoining collar, projection of $h$ onto
$|j|\le K$ in that end frame solves the ordinary Poisson equation for
each mode, including across the seam. This follows by using test
functions of that mode in a flat chart meeting the seam, continued
into the cylinder. The coefficients and projected data match smoothly.
Interior elliptic estimates therefore give polynomial bounds for all
derivatives there and in particular for the cylinder boundary data.

\smallskip
\noindent\emph{Transmission of modes.}
In a cylinder take the Fourier series in $(\alpha,\theta)$ from the
first end. The coefficient $h_{mj}$ solves
\begin{equation}\label{I:eq:ode}
 h_{mj}''-m^2h_{mj}=g_{mj}
\end{equation}
with the two traces just found. All data and their differentiated
versions decrease faster than any inverse power of $1+|m|+|j|$, at
polynomial cost in $\rho$. At the far end use the integral shear
$(m,j)\mapsto(-m,j-m)$. For $m=0$ use linear interpolation and the
Dirichlet Green kernel bounded by $L$. For $m\ne0$ the weight of the
right boundary value is $\sinh(|m|l)/\sinh(|m|L)$, and the absolute
Green kernel is
\[
 \frac{\sinh(|m|\min(l,t))\sinh(|m|(L-\max(l,t)))}
 {|m|\sinh(|m|L)}
 \le \frac{C}{|m|}e^{-|m|\,|l-t|}.
\]
These formulas give polynomial bounds in all derivatives up to each
cut from within the cylinder. For length derivatives one can use $l/L$
and $t/L$ as fixed variables in the integrals. Each derivative costs
at most polynomial factors in $1+L+|m|$ and preserves the exponential
factor for separated arguments. For higher $l$ derivatives use
\eqref{I:eq:ode}. This also justifies convergence in the two angle variables.

In a fixed collar $0\le l\le2$ the sum of the modes $|j|>K$ is
$\op(\lambda)$. Their left trace is zero. A nonzero right trace in
these modes requires $|m|\ge1$, so contributes $O_{\rm pol}(e^{-L})$.
The source for such a mode lies beyond $(1/2+\delta)L$ and requires
$|j-m|\le K_0$, hence $|m|\ge3$. The kernel bound gives the same
estimate or better. We used $e^{-L}=r_0^{-2}\lambda$. The estimate at
the other cut is identical. Multiply these high modes by a smooth
cutoff zero near the cut and one beyond the collar, separately at
each end. Now $h$ is smooth across the cuts by the projected equation,
and the error in $\lap h$ is $\op(\lambda)$.

No angular inversion has been made on the full space of modes.
In particular the constants in \eqref{I:eq:pc} will never need to
be bounded as $K\to\infty$.

Finally the resulting family is admissible. On
$l\le(1/2+\delta/2)L$ consider frequencies $|j|>K'>K$. They can
come only from a right trace or a source at distance at least
$\delta L/2$, with $|m|\ge K'-K$. Their sum is
$\op(\exp(-(K'-K)\delta L/2))$ there. Given $p$, take $K'$ large and
cut them off to obtain just the modes $|j|\le K'$ up to
$(1/2+\delta/4)L$, with transition in the intervening band. Do this
also at the other end. The projections commute since both are diagonal
in the two-angle Fourier basis, and the cutoffs depend only on length.
This constructs the required smooth approximant with error
$\op(\lambda^p)$. All operations respect complex conjugation.
\end{proof}

\section{The obstruction energy}\label{I:sec:energy}
\currentsection{The obstruction energy}

The aim is to measure the part of the first obstruction that
cannot be removed by a change of coordinates on a level. A class
visible on a normalization component costs a fixed amount of
energy. For a graph class the least energy is of order $L^{-1}$.
The distinction is responsible for the two growth laws.

Apply Lemma~\ref{I:lem:poisson} with right side $-2\bx^*A_0$, of mean
zero by integration by parts. We obtain an admissible complex function
$B$ at scale one. Set
\begin{equation}\label{I:eq:eta}
 \eta=A_0-\bx B,\qquad \bx^*\eta=\op(\lambda),\qquad
 \dx\eta=\op(\lambda).
\end{equation}
The second relation follows from \eqref{I:eq:scalar}, and the last from
the formula for the adjoint on $(0,1)$-forms in complex dimension one.
For trivial character both errors are zero.

\subsection{The two parts of the obstruction}\label{I:sub:parts-obstruction}
On each compact normalization component $D_v$ use the pulled-back flat
line $N^{-n}$. Write
\[
       \eta_0=\db B_v+\omega_v,\qquad \db^*\omega_v=0 .
\]
This follows by solving $\db^*\db B_v=\db^*\eta_0$ orthogonally to
the parallel sections. The proof of \eqref{I:eq:scalar} in unitary
frames, fixed-surface Poincar\'e and interior regularity apply. The
$B_v$ are determined up to parallel sections. Let
$\mathcal E=\sum_v\|\omega_v\|_2^2$, using any conformal metric.
This is positive precisely when the obstruction has nonzero restriction
to the normalization. Indeed the local differences of the $\varphi_i$
on $D$ give the negative of the cocycle in Lemma~\ref{I:lem:class}, so
a solution of $\db B_v=\eta_0$ splits that cocycle on $D_v$ by
subtraction, and a splitting gives a solution.

Orient every edge $e$ and take, in its node frame, the difference $d_e$
of the values of the $B_v$ at its two marks, terminal minus initial.
Use the freedom in the $B_v$ to arrange
\begin{equation}\label{I:eq:incidence}
  d=(d_e)_e\ \perp\ \operatorname{im}\partial_\Gamma .
\end{equation}
Here $\partial_\Gamma$ takes a tuple of parallel sections on the
components to their differences in the node frames. We use the ordinary
Hermitian product on the edge space. If $\mathcal E=0$, then
$|d|^2=\sum_e|d_e|^2>0$. Indeed, if both $\mathcal E$ and $d$
vanished, the $B_v$ would be holomorphic near
the marks, with matching values in the two branches, hence descend
there by the local ring description of a node. Subtracting these
sections from the $\varphi_i|_D$ splits the cocycle on $D$, a
contradiction. This argument also covers a self-node.

\begin{lemma}[Energy and the middle of a cylinder]\leavevmode\label{I:lem:energy}
Uniformly in the integration convention of Section~\ref{I:sec:geometry},
\begin{align}
 \|\dx B\|_2+\|\eta\|_2&\le C,\label{I:eq:bound}\\
 \|\eta\|_2^2&=
 \begin{cases}
    \mathcal E+O(\rho^{-1})&\text{if }\mathcal E>0,\\
    \pi |d|^2/L+O(L^{-2})&\text{if }\mathcal E=0 .
 \end{cases}\label{I:eq:asymenergy}
\end{align}
In particular
\begin{equation}\label{I:eq:lower}
                    \|\eta\|_2^2\ge c/(1+\rho).
\end{equation}
On the part $aL<l<(1-a)L$ of each cylinder, for any fixed
$0<a<1/2$, one has
\begin{equation}\label{I:eq:mid}
 \left\|\dx B-e^{-i\theta}d_e\,dl/L\right\|_2=O(L^{-1})
\end{equation}
in the node frame, using the initial end for $l$.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{I:proof:lem:energy}
Use the comparison function $B'$ given by $e^{-i\theta_i}B_v$ on the
cores. On the cylinder from $v$ to $w$ with marks $P,Q$ take
\begin{align*}
 e^{i\theta} B'={}&B_v(P)+(l/L)d_e\\
 &+\zeta(l/L)(B_v(x)-B_v(P))
  +\zeta(l'/L)(B_w(y)-B_w(Q)),
\end{align*}
where $\zeta$ is one up to $1/4$ and zero after $1/3$. The expressions
agree at the seams. They define a continuous piecewise smooth function
with square integrable leaf derivatives. Formula \eqref{I:eq:scalar}
applies to such functions by Stokes, since the boundary terms on the
two sides cancel. In cylindrical frames all derivatives of the two
nonconstant end germs decay as $O(e^{-l})$ or $O(e^{-l'})$ by
smoothness on the compactifications.

Put $\eta'=A_0-\bx B'$. It is the sum of the forms
$e^{-i\theta_i}\omega_v$ with the same end cutoffs, and, on each
cylinder, the form
\begin{equation}\label{I:eq:slope}
        -\frac{e^{-i\theta} d_e}{2L}(dl+i\,d\alpha),
\end{equation}
up to exponentially small errors in $L^2$. Here
$J_0\partial_l=-\partial_\alpha$. The cut-off harmonic forms have
exponentially small adjoint since the uncut forms are co-closed and
decay exponentially on the ends. The squared norm of $dl+i\,d\alpha$ is two, and the area
is $2\pi L$. Thus \eqref{I:eq:slope} contributes
$\pi |d_e|^2/L$ to the squared norm. Its pairing with the end forms
is $O(1/L)$ by their bounded $L^1$ norms. Thus \eqref{I:eq:asymenergy}
holds for $\eta'$.

We claim that for a continuous piecewise smooth test function $h$ the
sum of the pairings of \eqref{I:eq:slope} with $\bx h$ has modulus at most
$C L^{-1}\|\dx h\|_{2,\mathrm{cores}}$. Integrating first in $\alpha$
annihilates the angular derivative. Integration in $l$ now gives, up
to a common constant divided by $L$, the pairing of $d$ with the vector
of differences of the end means of $e^{i\theta}h$. In the full-level
case average also over $\theta$. The end change
\eqref{I:eq:cyl} preserves the circle mean at fixed $\theta$. On a core
the resulting function before taking the boundary means is a section
of $N^{-n}$, since $e^{i\theta_i}$ transforms by $c_{ij}^{-n}$.
Its gradient is bounded in $L^2$ by that of $h$. Subtract its parallel
projection on each core. These projections extend across the punctures
and their differences pair to zero by \eqref{I:eq:incidence}.
The remaining means satisfy the claim by the fixed-core Poincar\'e
and trace inequalities.

Apply this with $h=B-B'$. The norm of $h$ is polynomially bounded.
Since $\bx h=\eta'-\eta$, \eqref{I:eq:eta} gives for some $c>0$
\[
 \tfrac12\|\dx h\|_2^2=\|\bx h\|_2^2
       \le C L^{-1}\|\dx h\|_2+O(e^{-cL}).
\]
Hence $\|\dx h\|_2=O(1/L)$. This proves \eqref{I:eq:mid} and
\eqref{I:eq:bound}. Also
$\|\eta'\|_2^2=\|\eta\|_2^2+\|\bx h\|_2^2+\op(\lambda)$
by \eqref{I:eq:eta}, proving the asserted energy estimates. If there
are no cylinders use $B'$ on the compact component alone. The slope
term is then absent and the error in the energy is exponentially small.
\end{proof}

\subsection{Transport of the harmonic representative}\label{I:sub:transport-harmonic-representative}
\begin{lemma}[Variation with radius and angle]\leavevmode\label{I:lem:transport}
The two lifts satisfy
\begin{equation}\label{I:eq:der}
 \|\dx RB\|_2+\|\dx(VB+iB)\|_2+
 \|\lt_R\eta\|_2+\|\lt_V\eta+i\eta\|_2\le C\rho^{-3/2}.
\end{equation}
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{I:proof:lem:transport}
For $T=R,V$ take $c_T=0,i$, respectively, and put $B_T=TB+c_T B$.
The derivative of the type projection is $O(1/\rho)$ and supported in
the middle parts of the cylinders. There $\dx B$ and $\eta$ have
norm $O(\rho^{-1/2})$ by \eqref{I:eq:mid}. As
$\lt_T A_0+c_T A_0=0$, we have
\[
 \lt_T\eta+c_T\eta=-\bx B_T+E_T,\qquad \|E_T\|_2\le C\rho^{-3/2}.
\]
Differentiate $\int\langle\eta,\bx h\rangle\,d\mu
=\int(\bx^*\eta)\bar h\,d\mu$ using a transported test function
at the level under consideration. In the full-level convention
one differentiates by a change of variables under the flow, also for
$V$. Metric, area and type projection vary only on the middle parts.
Their contributions cost at most $C\rho^{-3/2}\|\dx h\|_2$ by the
same bound. Adding $c_T$ times the original identity gives
\[
 \left|\int\langle\lt_T\eta+c_T\eta,\bx h\rangle\,d\mu\right|
 \le C\rho^{-3/2}\|\dx h\|_2+C(1+\rho)^b\lambda\|h\|_2 .
\]
The Hermitian pairing is linear in its first variable. Use $h=B_T$,
which has polynomial norm, and \eqref{I:eq:scalar}. The resulting
quadratic inequality gives the required bound on $\dx B_T$ and then
\eqref{I:eq:der}.
\end{proof}

\section{The full Levi form}\label{I:sec:levi}
\currentsection{The full Levi form}

The first calculation in this section suffices for finite-type
pseudoconcavity and for all noncritical powers. To determine what
happens at the critical power we will also compute one smaller term.

Write $d^c j=-dj\circ J$ for real functions. The sign convention
is $dd^c|z|^2=4\,dx\wedge dy$ for $z=x+iy$. We first make the
defect in the Cauchy--Riemann equations harmonic to leading order,
then eliminate the normal direction by completing a square.
The two operations act on different parts of the Levi form.

\subsection{Corrected coordinates}\label{I:sub:corrected-coordinates}
On the tube put
\begin{equation}\label{I:eq:f}
 u+iv=-B/r,\qquad f=\rho+u+h,\qquad g=\theta+v,\qquad
 h=\op(\lambda/r).
\end{equation}
Here $h$ is any real admissible function at the indicated scale,
to be chosen later. The local functions $g$ differ by constants.
Let $\beta=2r^{-1}\im\eta$ be a real leafwise one-form, extended
by zero on $R,V$. Then
\begin{equation}\label{I:eq:beta}
 \dx\beta,\ \dx(\beta\circ J_0)=\op(\lambda/r),\qquad
 N_\rho:=\|\beta\|_2^2=2r^{-2}\|\eta\|_2^2 .
\end{equation}
This uses $\eta\circ J_0=-i\eta$ and the Hermitian norm on complex
forms. On the full tube we have
\begin{equation}\label{I:eq:error}
 d^cf=dg-\beta+E,\qquad
 E|_{\hz}=\op(\lambda/r),\quad E(R),E(V)=\op(1/r).
\end{equation}
Indeed on $\hz$ use \eqref{I:eq:dc} and
$2\bx B=\dx B+i\,\dx B\circ J_0$. On the lifts,
\eqref{I:eq:almost} gives
\begin{align*}
 E(R)&=r^{-1}\big(\re(VB+iB)+\im RB\big)+\op(\lambda/r),\\
 E(V)&=r^{-1}\big(\im(VB+iB)-\re RB\big)+\op(\lambda/r).
\end{align*}
For instance $E(R)=-Vu-Rv+\op(\lambda/r)$. By
Lemma~\ref{I:lem:transport} their leafwise differentials have norm
$O(r^{-1}\rho^{-3/2})$.

For $j=f,g$ write $D_j=\ddc j$ and $m_{j,U}=D_j(U,\cdot)|_{\hz}$
for $U=R,V$. Then
\begin{align}
 D_j&=\op(1/r),\qquad D_j|_{\hz\times\hz}=\op(\lambda/r),\qquad
 \dx m_{j,U}=\op(\lambda/r),\label{I:eq:D}\\
 m_{f,R}&=\beta-\xi,\qquad m_{g,R}=\beta\circ J_0+\xi',\qquad
 \|\xi\|_2+\|\xi'\|_2=O(r^{-1}\rho^{-3/2}),\label{I:eq:m}\\
 m_{j,V}&=-m_{j,R}\circ J_0+\op(\lambda/r).\label{I:eq:JV}
\end{align}
In fact $D_f=d(-\beta+E)$ and $D_g=d(-\beta\circ J+E\circ J)$.
For the latter identity compose \eqref{I:eq:error} with $J$ to get
$d^cg=-df-\beta\circ J+E\circ J$.
The last estimate in \eqref{I:eq:D} follows from
$\dx m_{j,U}=\lt_U(D_j|_{\hz\times\hz})$ by Cartan's formula.
For \eqref{I:eq:m}, the lifts preserve $\hz$, so
\begin{equation}\label{I:eq:xi}
      \xi=(\lt_R+1)\beta+\dx(E(R))+\op(\lambda/r).
\end{equation}
Use \eqref{I:eq:der} and the bound on $\dx(E(R))$. For $g$ the same
calculation uses $E(V)$ and also the derivative of $J_0$, of size
$O(1/\rho)$ on the middle parts where $\beta$ has norm
$O(r^{-1}\rho^{-1/2})$. Equation \eqref{I:eq:JV} follows from
$J$-invariance of the two-forms and \eqref{I:eq:almost}.

\subsection{A scalar test}\label{I:sub:scalar-test}
Let $X^t=X+p(X)R+q(X)V$ represent the graph over $\hz$ of
$\ker df\cap\ker d^cf$, and $J_t$ its complex structure transported
to $\hz$. By \eqref{I:eq:error} the matrix of $df,d^cf$ on $R,V$ is
the identity up to $\op(1/r)$. Solving gives
\begin{equation}\label{I:eq:pq}
 p=-\dx u+\op(\lambda/r),\qquad
 q=\beta-\dx v+\op(\lambda/r),\qquad
 dg(X^t)=\beta(X)+\op(\lambda/r)|X|.
\end{equation}
Thus $J_t=J_0+\op(\lambda)$. Here $r^{-1}=\lambda^n\le\lambda$.

Consider first $\Phi=e^{af}$, $a>0$. Normalize its Levi form by
dividing by $ae^{af}$. For a real $J$-invariant form $Q$ such as
this normalized form, define
\[
 T(X,Y)=Q(X^t,Y^t),\quad m(X)=Q(R,X^t),\quad C=Q(R,JR).
\]
If $C>0$, define the scalar $\sch$ by
\begin{equation}\label{I:eq:schur}
              \sch\,dA=T-C^{-1}m\wedge(-m\circ J_t).
\end{equation}
On $(X,J_t X)$ the subtracted numerator is $m(X)^2+m(J_tX)^2$.
Completing the square in the two complex directions $R,X^t$ shows
that $\sch>0$ gives strict positivity and $\sch<0$ indefiniteness.
In detail, for $X^t+a_0R+b_0JR$ the Levi quadratic form has
constant term $T(X,J_tX)$, linear term
$2a_0m(J_tX)+2b_0m(X)$ and quadratic term $C(a_0^2+b_0^2)$.
Its minimum, attained for
$(a_0,b_0)=-C^{-1}(m(J_tX),m(X))$, is \eqref{I:eq:schur}
evaluated on $(X,J_tX)$.
This accounts for mixed derivatives invisible in the boundary Levi form.

For $Q=D_f+a\,df\wedge d^cf$ we have $C=a+\op(\lambda)$,
$m=m_{f,R}+\op(r^{-2})$ and $T$ is the graph restriction $T_f$ of
$D_f$. For $j=f,g$ expand the analogous restriction as
\[
 T_j=D_j|_{\hz\times\hz}+p\wedge m_{j,R}+q\wedge m_{j,V}
                     +D_j(R,V)p\wedge q .
\]
The first term integrates to zero by Stokes. The exact differentials
in \eqref{I:eq:pq} contribute only $\op(\lambda/r^2)$ by integration by
parts and the last estimate of \eqref{I:eq:D}. The last term and the
remaining errors are of this order as well. Consequently
\begin{equation}\label{I:eq:intT}
 \int T_j=\int\beta\wedge m_{j,V}+\op(\lambda/r^2)
          =\langle\beta,m_{j,R}\rangle_2+\op(\lambda/r^2).
\end{equation}
We used $\beta\wedge(-\gamma\circ J_0)=\langle\beta,\gamma\rangle dA$
for a real one-form $\gamma$. In particular
\begin{equation}\label{I:eq:mean}
 \int\sch\,d\mu
   =\langle\beta,m_{f,R}\rangle_2-a^{-1}\|m_{f,R}\|_2^2+\op(\lambda/r^2)
   =(1-a^{-1}+o(1))N_\rho ,
\end{equation}
by \eqref{I:eq:m} and $N_\rho\ge c/(r^2\rho)$. All estimates are uniform
in the angle under the compact-fiber convention. For $a\ne1$ one may
now proceed directly to Section~\ref{I:sec:osc}.

Thus even when all the obstruction is on the graph, the mean is
positive for $a>1$. Since $e^{af}\asymp r_D^{-an}$, this is the
range $b>n$ in Theorem~\ref{I:thm:nodal}. The task of Section~\ref{I:sec:osc} is to
make the sign hold at every point. At $a=1$ the two terms in
\eqref{I:eq:mean} have the same leading coefficient, so pointwise
correction must be preceded by a finer calculation.

\section{The critical rate and the phase of the obstruction}\label{I:sec:critical}
\currentsection{The critical rate and the phase of the obstruction}

In this section $p,q$ are scalar exponents. The one-forms in
\eqref{I:eq:pq} are used only through the graph they define.
For a nonzero contribution on the normalization put $p=q=0$. For a pure
graph class and infinite character put $p=q=1/2$. For a pure graph
class and trivial character, in a single flat frame, define
\begin{equation}\label{I:eq:matrix}
  \mathsf D=\frac{1}{|d|^2}\sum_e
  \begin{pmatrix}\re d_e\\ \im d_e\end{pmatrix}
  \begin{pmatrix}\re d_e&\im d_e\end{pmatrix}.
\end{equation}
Write $p\ge q$ for its eigenvalues and rotate the frame of $W$ so
the first axis is a $p$-eigendirection. In the three cases set
\[
 P=p\cos^2\theta+q\sin^2\theta,\quad Q_1=P'/2,\qquad
 H(s,t)=(s^{2p}\cos^2 t+s^{2q}\sin^2 t)^{1/2}.
\]
For equal exponents these three expressions are independent of angle.
For a graph class with trivialized character \eqref{I:eq:matrix} gives
\[
 P(\theta)=|d|^{-2}\sum_e(\re(e^{-i\theta}d_e))^2 .
\]
For infinite character the same quadratic expression has
angular mean $1/2$. The full-level integral uses just this mean.
In the finite-character case both axes matter. For example,
at rank one the weight ranges from $1$ to $s$ as the angle varies.
The function $H$ solves the transport equation
\begin{equation}\label{I:eq:drift}
             s H_s=P(t)H+Q_1(t)H_t .
\end{equation}
For example, multiplying by $H$ gives on the left
$p s^{2p}\cos^2t+q s^{2q}\sin^2t$.
On the right the mixed products cancel because
$Q_1=(q-p)\sin t\cos t$. We first show how this equation
arises from the mixed terms.

\subsection{A more precise estimate for a graph class}\label{I:sub:more-precise-estimate-graph-class}
Write $z=\langle\beta,\xi\rangle_2/N_\rho$ and
$z'=\langle\beta,\xi'\rangle_2/N_\rho$, with the prime a label.

\begin{lemma}[Radial variation of the periods]\leavevmode\label{I:lem:radial}
For $p=q$ we have $z=-p/\rho+O(\rho^{-3/2})$.
For a pure graph class with trivial character,
\begin{equation}\label{I:eq:radial}
 z=-P/\rho+O(\rho^{-2}),\qquad z'=Q_1/\rho+O(\rho^{-2}).
\end{equation}
If $p=1$ the error in $z'$ is
$O(|Q_1|\rho^{-2})+O(e^{-c\rho})$ for some $c>0$.
On each cylinder put $a_e+i b_e=e^{-i\theta}d_e$ and
\begin{equation}\label{I:eq:leading}
 \beta^0=-\frac{b_e\,dl+a_e\,d\alpha}{rL},\qquad
 (\xi^0,\xi^{\prime0})=\frac{(a_e,-b_e)}{nrL^2}\,d\alpha ,
\end{equation}
extending by zero on the cores. In this trivial-character graph case,
\[
 \|\beta-\beta^0\|_2+\rho\big(\|\xi-\xi^0\|_2+
         \|\xi'-\xi^{\prime0}\|_2\big)\le C\sqrt{N_\rho/\rho}.
\]
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{I:proof:lem:radial}
For $\mathcal E>0$ use \eqref{I:eq:m}. For infinite character and
$\mathcal E=0$, the exact term in \eqref{I:eq:xi} pairs to
$\op(\lambda/r^2)$ by \eqref{I:eq:beta}. With $J^*=J_0^*$ on leafwise
forms and $\Pi=(1+iJ^*)/2$,
\[
 (\lt_R+1)\beta=-2r^{-1}\im\big(\bx(RB)+(\lt_R\Pi)\dx B\big).
\]
The first term also pairs to $\op(\lambda/r^2)$, using both equations
in \eqref{I:eq:beta}. Put $u_0=\chi(l/L)/n$ and $\dot u_0=\partial_l u_0$.
Since $J^*dl=d\alpha$, $J^*d\alpha=-dl$,
\[
       (\lt_R\Pi)\dx B=-\tfrac i2\dot u_0
                        (B_\alpha\,dl+B_l\,d\alpha).
\]
On this middle region replace $\dx B$ by $e^{-i\theta}d_e\,dl/L$
also in $\beta$. This replaces the pairing by that of $\beta^0$
with $a_e\dot u_0\,d\alpha/(rL)$ at cost $O(r^{-2}L^{-5/2})$ by
\eqref{I:eq:mid}. Since $\int_0^L\dot u_0\,dl=1/n$ and the angular
mean of $a_e^2$ is $|d_e|^2/2$, division by \eqref{I:eq:beta} and
\eqref{I:eq:asymenergy} gives the first assertion in this case.

Suppose now the character is trivial and $\mathcal E=0$. On each
reference fiber let $\omega^0=d_e\,dl/L$ on the cylinders and zero
elsewhere. This real-coordinate form with complex coefficients is
weakly closed. Let $\omega=\omega^0+\dx h_0$ be its harmonic
representative. Equivalently, take local primitives $U$ with the
same constant jumps as the functions zero on cores and $d_e l/L$
on cylinders. One can first replace the affine ramp by a smooth
one constant at both ends, then solve the scalar Poisson equation
of Lemma~\ref{I:lem:poisson} for a global correction. This gives smooth
local primitives with polynomial bounds, including in transport
derivatives. The difference of the two ramps is a continuous global
function. The trace argument for \eqref{I:eq:slope}, now with $\dx$
in place of $\bx$, gives
\[
 |\langle\omega^0,\dx h_0\rangle_2|\le C L^{-1}\|\dx h_0\|_2,
 \qquad \|\omega-\omega^0\|_2=O(L^{-1}).
\]

We relate these primitives to the original $B$. On the cores put
$G=B_v$. On the cylinder put
\[
 G=B_v(P_e)+(B_v(x)-B_v(P_e))+(B_w(y)-B_w(Q_e)),
\]
where $P_e,Q_e$ are its marks. Cut the last summand to zero in a
fixed collar of the initial end and the middle summand to zero at
the terminal end. These cuts have errors $\oh(\lambda)$ there,
since the omitted germ has argument of size $O(e^{-L})$.
At the first seam $G=B_v$ and at the second $G=B_w-d_e$.
The jumps of $G$ therefore cancel those of $U$. The end germs are holomorphic,
so $\bx G=e^{i\theta} A_0+\oh(\lambda)$. Since $\lap U=0$, the
global function $e^{i\theta}B-G-U$ has Laplacian $\op(\lambda)$.
After removing its fiber mean it is $\op(\lambda)$ by the exact
Poisson estimate. Also $RG,VG$ are exponentially small with all
derivatives, since the lifts fix the nearby end and the other end
contributes only an exponentially small germ. In what follows such
errors, after removing the displayed powers of $r$, are denoted by
$O_{\exp}$.

We need two transport estimates. For $T=R,V$,
\begin{equation}\label{I:eq:varomega}
             \|\lt_T(\omega-\omega^0)\|_2=O(L^{-2}).
\end{equation}
In fact this derivative is exact, and $J^*\omega$ is closed.
The form $(\lt_T J^*)(\omega-\omega^0)$ has norm $O(L^{-2})$.
For $T=R$ the form $\lt_T(J^*\omega^0)=-J^*\omega^0/(nL)$
differs by $O(L^{-2})$ in norm from the closed form
$-J^*\omega/(nL)$. For $T=V$ it equals
$-\dot u_0 d_e\,dl/L$ on the cylinders and zero elsewhere, hence
is closed. There is no moving seam term in these formulas.
It follows that $J^*\lt_T(\omega-\omega^0)$ is within $O(L^{-2})$
of a weakly closed form. Wedging with the conjugate of the exact
derivative and integrating proves \eqref{I:eq:varomega}.

Write $a+i b=e^{-i\theta}\omega$ and use $a_T+i b_T=e^{-i\theta}\lt_T\omega$.
The equations for $E(R),E(V)$ and \eqref{I:eq:xi} give, up to
$O_{\exp}$,
\begin{align}
 r\beta&=-b-J^*a,\notag\\
 r\xi&=-(\lt_R J^*)a-J^*a_R+a_V,\qquad
 r\xi'=(\lt_R J^*)b+J^*b_R-b_V .\label{I:eq:transportgraph}
\end{align}
Indeed $r\dx E(R)=a_V+b_R$ and $r\dx E(V)=b_V-a_R$ to this
accuracy. Substitution of $\omega^0$ gives exactly \eqref{I:eq:leading},
since $\lt_R dl=\dot u_0\,dl$ and $\lt_V dl=0$. This proves the
norm estimates by \eqref{I:eq:varomega} and $\sqrt{N_\rho}\asymp
r^{-1}L^{-1/2}$.

For the pairings the last two terms in each mixed expression in
\eqref{I:eq:transportgraph} integrate away to exponential accuracy.
Indeed $a_T,b_T$ are exact because the jumps are fixed, and $a,b$
are harmonic. In the middle of the cylinder
$\omega=d_e^*\,dl/L+O_{\exp}$ with $d_e^*=d_e+O(L^{-1})$.
To see this, the nonconstant angular modes of a primitive decay
exponentially away from both ends by \eqref{I:eq:ode}. The constant
mode is affine. Its vector of differences $d^*$ is perpendicular
to the incidence image, by testing harmonicity with functions
constant on the cores and affine on the cylinders. The vector
$d^*-d$ consists of differences of boundary means of $h_0$.
Modulo the incidence image these are $O(L^{-1})$ by subtracting
core means and using the trace estimate. This proves the assertion.
Thus, up to $O_{\exp}$,
\[
 r^2 N_\rho (z,z')=\frac{2\pi}{nL^2}
       \sum_e\big(-(a_e^*)^2,a_e^*b_e^*\big),\qquad
       a_e^*+i b_e^*=e^{-i\theta}d_e^* .
\]
This follows from $(\lt_R J^*)dl=-\dot u_0\,d\alpha$. It proves
\eqref{I:eq:radial}. For $p=1$ the $d_e$ are all real in the chosen
frame. The harmonic projection is real, hence the $d_e^*$ are
also real. The product in the second sum then contains exactly the
factor $-\cos\theta\sin\theta=Q_1$, giving the sharper error.
\end{proof}

\subsection{A scalar inequality for angular weights}\label{I:sub:scalar-inequality-angular-weights}
Consider $\Phi=e^f A(f,g)$, for a positive function $A(s,t)$
with derivatives of polynomial growth, periodic in $t$ and independent
of $t$ for infinite character. In formulas without arguments evaluate
at $(s,t)=(\rho,\theta)$. Put
\[
 U=A+A_s,\quad W_1=A_t,\quad B_1=A_s+A_{ss},\quad
 C_0=A+A_{tt}+2A_s+A_{ss}.
\]
Assume $C_0$ positive with polynomially bounded reciprocal.
Normalize the Levi form by $e^f$ and define $\sch$ as in
\eqref{I:eq:schur}. Then
\begin{equation}\label{I:eq:criticalmean}
 \frac{\int\sch\,d\mu}{N_\rho}
 =B_1+Uz-W_1z'-
 \frac{\|B_1\beta+A_{st}\beta\circ J_0+U\xi-W_1\xi'\|_2^2}
      {C_0N_\rho}+\op(\lambda).
\end{equation}
Indeed the normalized form is
\begin{align}
 Q={}& U D_f+W_1 D_g+(U+B_1)\,df\wedge d^cf
       +A_{tt}\,dg\wedge d^cg\notag\\
    &+(W_1+A_{st})(df\wedge d^cg+dg\wedge d^cf),\label{I:eq:Q}
\end{align}
with coefficients initially at $(f,g)$. Freezing them at
$(\rho,\theta)$ costs $\op(1/r)$ in each coefficient. By
\eqref{I:eq:D}--\eqref{I:eq:pq} and \eqref{I:eq:intT},
\begin{align*}
 C&=C_0+\op(\lambda),\\
 m&=(U+A_{tt})\beta-A_{st}\beta\circ J_0-U\xi+W_1\xi'
                                               +\op(\lambda/r),\\
 \int T&=(U+A_{tt}-Uz+W_1z')N_\rho+\op(\lambda/r^2).
\end{align*}
Here $d^cg(R)=-1+\op(\lambda)$, so $dg\wedge d^cg$ contributes
$+\beta$ to the mixed term to leading order. On the graph the
freezing error in $U D_f+W_1D_g$ is $\op(\lambda/r^2)$ since each
restriction is $\op(\lambda/r)$. To see the cancellation, put
$M=B_1\beta+A_{st}\beta\circ J_0+U\xi-W_1\xi'$.
Then $m=C_0\beta-M+\op(\lambda/r)$ and
\[
 \frac{\|m\|_2^2}{C_0 N_\rho}
   =C_0-2(B_1+Uz-W_1z')+
      \frac{\|M\|_2^2}{C_0N_\rho}+\op(\lambda).
\]
Subtracting this from the formula for $\int T/N_\rho$ gives
\eqref{I:eq:criticalmean}, since $C_0=U+B_1+A_{tt}$. In particular a small
angular correction has no independent first-order $A_{tt}$ term
in that formula.

\begin{lemma}[Signed means]\leavevmode\label{I:lem:sign}
For each $\epsilon=\pm1$ there are a number $\sigma\in(0,1/2)$
and a smooth weight $A=(1+o(1))H$ as above, with $U\asymp H$, such
that for each correction in \eqref{I:eq:f}, uniformly in angle,
\[
          \frac{\int\sch\,d\mu}{N_\rho}
       = \frac{H}{s^{1+\sigma}}\big(\epsilon\sigma+o(1)\big).
\]
The weight can be taken $\pi$-periodic.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{I:proof:lem:sign}
Use $F_\epsilon(s)=\exp(-\epsilon s^{-\sigma})$. If $p=q$, take
$A=F_\epsilon H=F_\epsilon s^p$, $\sigma=1/4$. Then $C_0\sim H$.
Lemma~\ref{I:lem:radial} gives the claimed first term by cancellation
of $pH/s$, and \eqref{I:eq:m} bounds the square term by $O(H/s^2)$.

For $p>q$ set $\gamma=p-q$, $x=\cos t$, $y=-\sin t$ and
$R_0=(x^2+s^{-2\gamma})^{1/2}$. We have
\begin{equation}\label{I:eq:basicH}
 H\asymp s^pR_0,\quad H+H_{tt}=s^2/H^3,\quad
 |\partial_s^j H|\le C_j H s^{-j},\quad
 |\partial_s^j H_t|\le C_j s^{p-j}.
\end{equation}
These follow by differentiation of the square root, using
$p+q=1$. The angular curvature $H+H_{tt}$ alone can be too small
to control the square in \eqref{I:eq:criticalmean}. We add a positive
function $D$ with prescribed angular curvature $K$,
\begin{equation}\label{I:eq:kernel}
 D(s,t)=\tfrac12\int_0^\pi|\sin(t-v)|K(s,v)\,dv,\qquad
 D+D_{tt}=K .
\end{equation}
The second identity follows from the unit jump of the derivative
of $|\sin t|/2$ on the circle of length $\pi$. The kernels below
are smooth, positive or nonnegative, $\pi$-periodic and have all
derivatives polynomially bounded. So does $D$, by moving angular
derivatives to $K$. Take $A=F_\epsilon(H+D)$.

\smallskip
\noindent\emph{Two positive eigenvalues.}
If $0<\gamma<1$ set
\[
   \delta=(1+\gamma)/2,\qquad
   \sigma=(1-\gamma)/4,\qquad K=s^{p-\delta}/R_0.
\]
Then $|\partial_s^j D|+|\partial_s^j D_t|
\le C_j s^{p-\delta-j}\log s$, since the integral of $1/R_0$
is $O(\log s)$ and its $j$th radial derivative is
$O(s^{-j}/R_0)$. In particular $D/H=O(s^{\gamma-\delta}\log s)$,
$C_0\ge cK$ since $H/s=o(K)$, and $C_0 H\ge c s^{2p-\delta}$.
By \eqref{I:eq:drift}, \eqref{I:eq:radial} and \eqref{I:eq:basicH},
\begin{align*}
 B_1+Uz-W_1z'
 &= A_s-(P A+Q_1 A_t)/s+O(s^{p-2})\\
 &= F_\epsilon' H+
    O(s^{p-\delta-1}\log s+s^{p-2}).
\end{align*}
The errors are $o(H/s^{1+\sigma})$ since $H\ge s^{p-\gamma}$
and $\delta-\gamma=2\sigma$. By \eqref{I:eq:m} the norm in the
numerator of \eqref{I:eq:criticalmean} is $O(s^{p-1}\sqrt{N_\rho})$.
Thus the square term is $O(Hs^{\delta-2})=o(H/s^{1+\sigma})$,
as $1-\delta=2\sigma$.

\smallskip
\noindent\emph{One positive eigenvalue.}
Let $p=1$, $q=0$. Here $H^2=s^2 x^2+y^2$ and $Q_1=xy$.
Take $\sigma=5/16$ and a smooth even cutoff $\chi_1$ equal to one
on $[-1,1]$, zero outside $[-2,2]$, and between zero and one.
Set
\[
                K=s^{-1/4}\chi_1(s^{1/8}x)/R_0 .
\]
For every fixed $j$,
\begin{align}
 |\partial_s^j D|&\le C_j s^{-1/4-j}
                         (|x|\log s+s^{-1/8}),\notag\\
 |\partial_s^j D_t|&\le C_j s^{-1/4-j}\log s .\label{I:eq:Dweight}
\end{align}
Indeed $|\sin(t-v)|\le |x|+|\cos v|$, and the integral of
$|\cos v|/R_0(s,v)$ over the support is $O(s^{-1/8})$.
Radial differentiation costs $O(s^{-1})$ per derivative in these
bounds, also on the support of a differentiated cutoff. Thus
$D+|Q_1 D_t|=O(H s^{-3/8})$, using $H\ge1$ and $s|x|\le H$.
The sharper error for $z'$ in Lemma~\ref{I:lem:radial} and
$|Q_1 H_t|\le C H$ give
\[
 B_1+Uz-W_1z'
  =A_s-(P A+Q_1 A_t)/s+O(H/s^2)
  =F_\epsilon' H+O(H s^{-1-3/8}).
\]

The pivot satisfies
\begin{equation}\label{I:eq:pivot}
 C_0\ge c(s^2/H^3+K+H_s),\qquad C_0 H\ge c s^{3/4}.
\end{equation}
Indeed $H_s=sx^2/H\ge0$. If $|x|\ge s^{-1/8}$, then
$H_s H\ge s^{3/4}$. Otherwise $K H\ge c s^{3/4}$.
In both regions $H/s=O(H_s+K)$, so all errors in replacing
$C_0$ by $F_\epsilon(H+H_{tt}+K+2H_s)$ are absorbed by
\eqref{I:eq:basicH} and \eqref{I:eq:Dweight}.

For the mixed square we need cancellation before estimating the
norm. Divide the norm by $\sqrt{N_\rho}$. Replacing the three
forms by \eqref{I:eq:leading} costs $O(s^{-1/2})$ by
Lemma~\ref{I:lem:radial}, since $B_1,A_{st}=O(1)$ and $U,W_1=O(s)$.
Replacing $B_1,A_{st},U,W_1$ by $F_\epsilon$ times
$H_s,H_{st},H,H_t$, respectively, costs $O(s^{-\sigma})$
by \eqref{I:eq:basicH} and \eqref{I:eq:Dweight}. In \eqref{I:eq:leading}
one can replace $1/(nL)$ in the last two forms by $1/s$, at
additional cost $O(s^{-1})$. Put $J_1=xH+yH_t$. Then
\[
           H_s=xJ_1/s,\qquad H_{st}=(yJ_1+xy(H+H_{tt}))/s .
\]
On a cylinder, $a_e=d_e x$, $b_e=d_e y$ with $d_e$ real.
In units of $d_e/(rL)$ the leading terms of $M$ after removing
$F_\epsilon$ have respective coefficients
\[
 \left(-yH_s+xH_{st},\ -xH_s-yH_{st}+J_1/s\right)
       =\frac{xy(H+H_{tt})}{s}(x,-y).
\]
Thus the terms containing $J_1$ cancel before one squares the norm. The remaining norm after division is at
most $C|x|(H+H_{tt})/s$ plus the stated errors. Hence the square
term in that formula is at most
\[
 C\left(\frac{x^2(H+H_{tt})}{s^2}+
                 \frac{s^{-2\sigma}}{C_0}\right)
 \le C H\left(s^{-2}+s^{-2\sigma-3/4}\right)
       =o(H/s^{1+\sigma}).
\]
We used $x^2s^2\le H^2$ and $\sigma>1/4$. This proves the sign
in the last case. All choices have $U\sim H$ and satisfy the
polynomial derivative requirements.
\end{proof}
\subsection{Removing the oscillation}\label{I:sec:osc}
Use either the exponential with $a\ne1$ or the construction
of Lemma~\ref{I:lem:sign}. In the latter case divide $\sch$ also by
$U(\rho,\theta)$, a positive constant on the domain of integration.
This preserves the sign and cancels the factor $H$ up to $1+o(1)$.
In both cases $\sch=\sch(f)$ is admissible at scale $\lambda/r$,
by \eqref{I:eq:D}, \eqref{I:eq:pq} and the graph formulas. In the
infinite-character case the coefficients of \eqref{I:eq:Q} depend
only on $f$, and their Taylor expansions about $\rho$ have remainders
of arbitrarily small exponential order by taking sufficiently many
terms. For a further real admissible correction $h_1=\op(b_1)$,
$b_1\le\lambda/r$ a power of $\lambda$, we have
\begin{equation}\label{I:eq:improve}
 \sch(f+h_1)-\sch(f)=\lap h_1+\op(\lambda b_1).
\end{equation}
Indeed the changes in the graph coefficients of \eqref{I:eq:pq},
in $J_t,m,C$ and in the scalar coefficients are
$\op(b_1)$ by the graph equations and differentiation at fixed $g$.
The restriction of $\ddc h_1$ to $\hz$ is
$(\lap h_1)dA+\op(\lambda b_1)$ by \eqref{I:eq:almost}. Replacing its
arguments by the graph costs $\op(b_1/r)$ by \eqref{I:eq:pq}.
Changing the arguments of $D_f,D_g$ costs the same by \eqref{I:eq:D}.
The coefficient of $D_f$ is one or $U(f,g)/U(\rho,\theta)
=1+\op(1/r)$. All inverse pivots cost at most polynomial factors.
On the graph the terms involving $df$ or $d^cf$ vanish identically
for each choice of $f$, and $dg,d^cg$ there are $\op(1/r)$.
The mixed square has an extra factor $\op(1/r)$ in its variation.
All these estimates hold in every fixed number of derivatives.

Start with $h=0$. If $\sch(f)-\avg\sch(f)$ is admissible at scale
$\lambda^j/r$, apply Lemma~\ref{I:lem:poisson} to its negative. Add
the solution to $f$. Formula \eqref{I:eq:improve} improves the oscillation
to scale $\lambda^{j+1}/r$, and the total correction still satisfies
\eqref{I:eq:f}. Starting at $j=1$, after $n$ steps the oscillation is
$\op(\lambda/r^2)$, since $\lambda^n=r^{-1}$.
Every step uses a new right side of mean zero. The mean itself
need not be preserved exactly, since the estimates for the signed
mean hold for the entire class of allowed corrections. By \eqref{I:eq:mean} or Lemma~\ref{I:lem:sign},
\eqref{I:eq:lower} and the volume bound, the absolute mean is at least
$c/(r^2(1+\rho)^{4})$ with sign that of $a-1$ or $\epsilon$,
respectively. This dominates the oscillation for large $\rho$.

In particular we have smooth functions $\Phi_+,\Phi_-$ comparable to
\begin{equation}\label{I:eq:barrier}
              r H(\rho,\theta)\asymp r_D^{-n}\mathcal A_D,\qquad
              \mathcal A_D=H(\rho,\theta),
\end{equation}
the first strictly plurisubharmonic and the second with indefinite
Levi form. Indeed $H\ge1$ and polynomial derivative bounds make
the changes of arguments in \eqref{I:eq:f} negligible.

\subsection{Invariance and descent}\label{I:sec:invariance}
The distinction between a graph class and a contribution on the normalization
persists under a finite unramified cover by trace on the normalized
components. In the graph case the projected vector $d$ in
\eqref{I:eq:incidence} depends only on the class with the prescribed
leading frame. To see this, the holomorphic splitting on the
normalization obtained by subtracting $B_v$ gives branch-value
differences represented, up to the fixed sign convention, by $d$.
Changing a splitting adds parallel differences. A coboundary on $D$
has matching branch values. Thus orthogonal projection removes both
ambiguities.

On the connected cover killing a finite character, a change of the
leading equations scales the inverse-power class and $d$ by the
same nonzero scalar $c$ by Lemma~\ref{I:lem:class}. It replaces $W$
by $cW(1+O(\lambda))$. It therefore rotates both the eigenaxes and
the argument of $W$ by $\arg c$, up to $O(\lambda)$ in the latter,
and changes $\rho$ by $O(1)$. These changes preserve $H$ up to
a factor $1+o(1)$ by its formula. Orienting edges differently
or permuting them leaves \eqref{I:eq:matrix} unchanged. In particular
$\mathcal A_D$ is natural up to this equivalence under isomorphisms
of surface germs. Such isomorphisms lift to the character covers by
uniqueness of the unitary structure. Equivalently for a deck
transformation the projected vector changes by a signed permutation
and a common phase. If $p>q$, preservation of the two eigenaxes
forces that phase to be a sign. One may use the sheet average of
$\mathcal A_D$ downstairs. For descent of the functions average
only the positive function. The indefinite one will be used upstairs.

\subsection{Boundaries and comparison}\label{I:sec:boundaries}
For the positive construction $R\Phi_+>0$ near $D$ by \eqref{I:eq:f}
and $U\asymp H$ in Lemma~\ref{I:lem:sign}. High superlevel sets with $D$ added form
relatively compact neighborhoods shrinking to $D$. A defining function
negative inside is $\mathrm{const}-\Phi_+$, with negative Levi form on
the complex tangents. For finite descent the averaged positive function
still diverges uniformly, and arbitrarily large regular values suffice.
Take the component containing $D$.

If $\psi$ is plurisubharmonic off $D$ and locally bounded above across
it, it extends plurisubharmonically by upper regularization
\cite[I, (5.24)--(5.25)]{Dem}. On any one of the preceding domains
compactly contained in the extension neighborhood the maximum on the
closure is achieved in the interior. Indeed at a boundary point there
is a holomorphic disk centered there lying otherwise inside. Take a
complex tangent direction and choose the normal quadratic term of the
disk to cancel the pure quadratic term of the defining function. The
remaining quadratic term is strictly negative. The submean inequality
then gives an interior maximum. The strong maximum principle gives
constancy. This proof includes the identically $-\infty$ case.

Suppose that $\psi$ is bounded above by a little-$o$ of
\eqref{I:eq:barrier}. Pull back to the unramified cover if necessary.
Subtract a constant so that $\psi$ is nonpositive on a fixed outer
boundary. For every $\eps>0$, $\psi-\eps\Phi_-$ is negative near $D$.
A positive interior maximum is impossible, since a smooth upper test
for a plurisubharmonic function has nonnegative Levi form, by the
disk submean inequality. Let $\eps$ decrease to zero. This bounds
$\psi$ above and proves constancy as a germ by the preceding paragraph.
The same argument works for a minimum of finitely many smooth upper
barriers locally. At a contact, each active branch touches from
above, so one negative Levi direction of that branch suffices. Together with
the exponential construction for $a>1$ this proves the assertions
of Theorem~\ref{I:thm:nodal} concerning the defining section.

\section{Removing multiplicities}\label{I:sec:cover}
\currentsection{Removing multiplicities}

We now return to arbitrary singularities. Two operations will be
kept separate. First, resolve the support without changing the
complement. Then take a cyclic cover on which the total transform
becomes a multiple of a reduced curve. The first operation preserves
the defining norm up to bounded factors. The second changes its
power by the degree of the cover.

Let $Z$ be an effective divisor with compact connected reduced support
$D$, and suppose $Z\cdot D_i=0$ for every component. Resolve the
support by point blowups $\pi:X\to S$ over $D$, so that
$T=\pi^*Z=\sum a_i C_i$ has reduced nodal support $C$. We use only
embedded resolution of plane curves
\cite[Theorem~3.4.4, p.~48, and \S8.1]{Wall}.
There are finitely many singular points by compactness, so the local
sequences of blowups can be performed over disjoint neighborhoods.
Additional point blowups are allowed. In particular one can separate the
branches of a self-node if desired.

On each compact normalization component the restriction of $[T]=\cO_X(T)$
has degree zero and hence has unitary flat frames. One way to see this
is to make the curvature of a metric zero by the scalar Poisson
equation, whose compatibility condition is the degree. Identify the
fibers in these frames at the nodes. This describes $[T]|_C$ by a
character with values in $\C^*$, unitary on each normalization
component. Indeed sections in the resulting line are precisely tuples
of branch sections with the prescribed matching of values. Changes
of the component metrics rescale the vertex frames by constants.
Thus the logarithms of the absolute values of the identifications give
a well-defined class
\[
 \ell_Z\in H^1(\Gamma_C,\R)
\]
on the dual graph. Its vanishing is equivalent to unitary flatness on $C$.

\subsection{The root modification}\label{I:sub:root-modification}
Let $q$ be a common multiple of the $a_i$. Extend the above character
to the germ and choose a $q$-th root, unitary if the given character
is unitary. Choose equations $t_i$ of $T$ with ratios restricting on
$C$ to the constant transitions $c_{ij}$ of the flat line. Here chart
indices are independent of component indices. If $d_{ij}$ are
transitions for the root, in compatible frames, glue the equations
\[
 w_i^q=t_i,\qquad
 w_i=d_{ij}\left(\frac{t_i}{c_{ij}t_j}\right)^{1/q}w_j .
\]
The roots of the units are chosen close to one. Their product on a
triple overlap is a root of unity equal to one on $C$, hence identically
one after shrinking. Normalize and resolve as below. Write
$p:Y\to X$ for the resulting proper map and $E=(p^{-1}C)_{\rm red}$.
It has an action of $G=\mu_q$ and is a $G$-torsor away from $C$.

\begin{lemma}\leavevmode\label{I:lem:root}
The surface $Y$ is smooth, $E$ is nodal, and $p^*T=qE$.
The functions $w_i$ define $E$ and their ratios on it are the pullbacks
of $d_{ij}$. The group acts transitively on the connected components
of $E$. Each component maps onto $C$. The class of logarithmic moduli
on each component vanishes exactly when $\ell_Z=0$.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{I:proof:lem:root}
At a smooth branch of multiplicity $a\mid q$, normalization splits
$w^q=x^a$ into $a$ branches with parameter $w$. At a node write
$w^q=x^a y^b$ after absorbing a unit. Put
$d=\gcd(a,b)$, $a'=a/d$, $b'=b/d$, $k=(q/d)/(a'b')$.
The last number is integral. After splitting the $d$ branches and
rescaling by constants, each normalization is
\begin{equation}\label{I:eq:ak}
 UV=w^k,\qquad x=U^{b'},\quad y=V^{a'} .
\end{equation}
This is finite and birational, since $U^{b'}=x$ and
$U^{a'}=w^{ka'}/y$ determine $U$ on the torus. The hypersurface is
normal by the isolated-singularity criterion. Its resolution has
charts $(s,t)$, $1\le j\le k$, with
\[
 U=s^jt^{j-1},\qquad V=s^{k-j}t^{k-j+1},\qquad w=st .
\]
Indeed the blowup of $(U,w)$ has one smooth chart and one of the
form \eqref{I:eq:ak} with exponent $k-1$, and we iterate. These are
proper modifications, equivariant under constant rescalings if the same
ordering of the original branches is used over a node. They insert
chains between the two ends. This proves the equations and the action.

Each component contains a curve dominating a base component, since
every inserted chain joins strict branches. A dominating curve covers
the corresponding normalization, and at each incident node a path
along the chain or through a crossing leads to a curve dominating the
neighbor. Hence every component covers all of $C$. Over a fixed general
point of $C$ the action on the normalized branches is transitive,
which proves transitivity on components. The same path argument lets
one follow any closed walk of the base graph repeatedly upstairs.
Some lifted vertex recurs over the starting vertex. The intervening
closed walk has sum of logarithmic moduli equal to a positive multiple
of the original sum divided by $q$, since the inserted chains can be
framed in one chart. This proves the last assertion.
\end{proof}

\subsection{A holomorphic norm}\label{I:sec:holnorm}
We isolate a descent that needs no statements about thickened curves.
Take $[T]|_C$ trivial and choose the trivial root character.
If a function $g$ near $E$ has divisor $E$, take on a common invariant
neighborhood
\begin{equation}\label{I:eq:norm}
 G_0=\prod_{\sigma\in G}\sigma^*g .
\end{equation}
Over the complement of $C$ the group acts freely and transitively
on each fiber. The function descends off $C$ and is locally bounded there up to $C$
by properness. It extends over $C$ on the smooth base. More precisely,
$G_0/p^*t_i$ and its reciprocal are invariant holomorphic units, since
$\divi G_0=qE=p^*T$. They descend by the same boundedness argument.
The descended equation therefore cuts out exactly $T$. If $T=\pi^*Z$,
the equation descends once more by bounded extension across the blowup
centers, and its divisor is $Z$ by inspection at the generic points.
All shrinking here is legitimate for germs, since the image of the
closed complement of an open neighborhood of the full inverse image
avoids the compact set by properness.

\subsection{Comparison of finite orders}\label{I:sec:finiteorders}
Assume now $\ell_Z=0$. There is a unitary flat line $F$ on the
original germ whose pullback agrees on $C$ with $[T]|_C$.
Indeed the map $C\to D$ induces an isomorphism on first homology.
It replaces a singular point by a connected tree of rational curves
with the branches attached, and the same holds for further blowups.
Contracting each such tree induces the assertion, for example by
the homology sequence of the pair. The pushforward of the character
therefore defines the desired flat line. This also identifies the
choice after any further modification. Put
\[
 P_Z=[Z]\otimes F^{-1},\qquad
 n_Z=\sup\{j\ge0:\ P_Z|_{jZ}\simeq\cO_{jZ}\}.
\]
The condition for $j=0$ is void. For a reduced curve with unitary
normal bundle this is the type of Section~\ref{I:sec:type}.
In general $P_Z|_D$ need not be trivial.

Set $P_T=\pi^*P_Z$. The exponent and the test for a graph class
can be computed on $X$ itself. Define
\begin{equation}\label{I:eq:ceil}
  B_\alpha=\lceil\alpha T\rceil=\sum_i\lceil\alpha a_i\rceil C_i,
 \qquad
 \nu=\sup\{\alpha\ge0:\ P_T|_{B_\alpha}\simeq\cO_{B_\alpha}\}.
\end{equation}
For small positive $\alpha$ one has $B_\alpha=C$. A finite supremum
is attained and is a positive multiple of $1/a_i$ for some $i$,
by the one-sided continuity of the ceiling function. Use the pullback
of $F$ in the root construction. On $Y$ put
$P_E=[E]\otimes(F')^{-1}$ with $F'$ the pullback of the flat root.
Then $P_E|_E$ is trivial and
\begin{equation}\label{I:eq:comp}
                  P_E^{\otimes q}=p^*P_T .
\end{equation}
All connected components of $E$ have the same type $m$ by transitivity.
At a smooth point of $C_i$, the identity $x=w^{q/a_i}$ up to a
unit explains the rounding. A base function of order $b_i$ pulls
back to order $b_i q/a_i$, which is at least $k$ precisely for
$b_i\ge\lceil k a_i/q\rceil$. The issue is to check the same
rule at the nodes and for sections on thickenings.
We will prove
\begin{equation}\label{I:eq:floor}
               \nu=m/q,\qquad n_Z=\lfloor\nu\rfloor ,
\end{equation}
including $\infty$. This descent of finite orders is separate from
the holomorphic norm argument.

\begin{lemma}[Invariants on thickenings]\leavevmode\label{I:lem:descent}
For $k,j\ge1$ the pullback maps give
\[
     \cO_{B_{k/q}}\simeq(p_*\cO_{kE})^G,\qquad
     \cO_{jZ}\simeq\pi_*\cO_{jT}.
\]
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{I:proof:lem:descent}
For a point blowup of a smooth surface or any of the partial resolutions
in \eqref{I:eq:ak}, denote the map by $b$. We show that
$b_*\cO_{b^*H}=\cO_H$ for every effective Cartier divisor $H$ locally
at the center. Holomorphic functions descend by normality. It suffices
to lift sections on the thickening near the exceptional fiber. A local
lift vanishing on the thickening is divisible by the pullback of an
equation of $H$, and its quotient also descends.

For a partial resolution write the two charts as
\[
 (U,s),\ w=Us,\ V=U^{k-1}s^k,\qquad
 (v,V,w),\ vV=w^{k-1},\ U=vw,\quad v=1/s .
\]
Use Stein chart neighborhoods of the two closed disks of radius
$R>1$ in the exceptional line, obtained by small polydisks in the
remaining variables. Cartan's theorem B \cite[Exp.~18]{Car} gives lifts on each
chart. One can work in the ambient polydisk, lifting from the closed
analytic subspace defined by the chart and the thickening.
On the overlap their difference divided by the pulled-back equation
is holomorphic. On a smaller annulus $1/R'<|s|<R'$ with
$1<R'<R$ and $|w|$ small, expand it in Laurent powers of $s$ and
nonnegative powers of $w$. The nonnegative part in $s$ extends to
the first chart by $w=Us$, and the negative part to the second by
$s^{-1}=v$. Normal convergence on smaller disks follows from the
Cauchy bounds on two intermediate circles. The resulting splitting,
multiplied by the equation, corrects the lifts. Shrink the chart
neighborhoods of the exceptional disks so their overlap lies in the
region of equality. For a point blowup the same argument uses
$(x,s=y/x)$ and $(v=x/y,y)$, expanding on the overlap in $s,x$.
A term $s^{-a}x^b$ with $a>0$, $b\ge0$ becomes $v^{a+b}y^b$.
Properness gives the required germ assertion.

This proves the second assertion by iteration. Apply the same argument
to the resolutions of the finite normalized root cover, with divisor
given there by $w^k$. Finite pushforward and taking group invariants
are exact. Invariant holomorphic functions are the base functions by
bounded extension. Such a function pulls back to a multiple of
$w^k$ if and only if its order along $C_i$ is at least
$\lceil k a_i/q\rceil$ for all $i$. Indeed at a general point of
$C_i$ its order is multiplied by $q/a_i$. Divisibility in codimension
one suffices on the normal cover, since the quotient extends over
the isolated remaining points. This proves the first assertion.
\end{proof}

\begin{proposition}[Rounded orders]\leavevmode\label{I:prop:orders}
Equation \eqref{I:eq:floor} holds. If $\nu<\infty$, put
\[
 B=B_\nu,\qquad C_\nu=\sum_{\nu a_i\in\Z}C_i.
\]
Choose a generator of $P_T|_B$ and let
\begin{equation}\label{I:eq:obsround}
 \xi_\nu\in H^1(C_\nu,\cO_{C_\nu}(-B))
\end{equation}
be its obstruction to extension to $B+C_\nu$, using a fixed
trivialization of $P_T|_C$. Then $\xi_\nu\ne0$. Its restriction to
the normalization is nonzero if and only if the first obstruction
of $E$ is nonzero on the normalization of $E$.
\end{proposition}
\begin{proof}\leavevmode\phantomsection\label{I:proof:prop:orders}
The pullback of $B_{k/q}$ contains $kE$. By \eqref{I:eq:comp} a
generator on $B_{k/q}$ gives a generator of $P_E^{\otimes q}$ on
$kE$. It has a $q$-th root after choosing a root on $E$. Indeed,
normalize on each connected component using $P_E|_E=1$, then use
the unique binomial root reducing to one for a unit of the form one
plus a nilpotent. Thus $m\ge k$. Notice that containment of $kE$ in
$p^*B_{k/q}$ follows coefficientwise from
$B_{k/q}\ge(k/q)T$ and $p^*T=qE$.

Conversely if $m\ge k$, choose a generator of $p^*P_T$ on $kE$.
Normalize it on each connected component to equal the pullback
of the fixed generator over $C$. Its group average is still a
generator by this invariant reduction. It descends in local frames
by Lemma~\ref{I:lem:descent} and generates by surjectivity on the
underlying sets. This proves $\nu=m/q$ since all jumps occur at
multiples of $1/q$. For $B_j=jT$, the second isomorphism of the
lemma likewise gives descent of a generator to $jZ$, proving the
floor formula.

For each component $a_i/q$ is the reciprocal of an integer.
Increasing $m$ by one therefore changes $\lceil m a_i/q\rceil$
exactly when $m a_i/q$ is integral. The next divisor after $B$
is $B_{(m+1)/q}=B+C_\nu$, so the
connecting class from the exact sequence with kernel
$P_T(-B)|_{C_\nu}$ is nonzero. A lift would still generate.
Under pullback to $mE$ and $(m+1)E$ the class maps to the
obstruction for a generator of $P_E^{\otimes q}$. This is a
nonzero scalar multiple, on each connected component, of the class
in Lemma~\ref{I:lem:class}. Indeed take a root on $mE$ as above.
The kernel ideal at the next step has square zero, so the power
map multiplies the additive obstruction by $q$. In equations the
first-order change of the ratio $t_i/(c_{ij}t_j)-1$, divided by $t_i^m$, gives
the inverse-power cocycle upon multiplication by $-m$ and restriction
to $E$.

For the assertion about restrictions, let $A$ be the normalization
of a component above $C_i$, with finite map $p_i:A\to\widetilde C_i$
to its normalization. If $\nu a_i\notin\Z$, the pulled-back
differences vanish on $A$ after division by $w^m$, since $p^*B-mE$
contains this component. The inserted rational curves have trivial
coefficient line and no $H^1$. For $\nu a_i\in\Z$ the map on the
coefficient line $L_i=\cO(-B)|_{\widetilde C_i}$ is
\[
         p_i^* L_i\ \longrightarrow\
          \cO(-mE)|_A=p_i^*L_i(R_i),\qquad
            R_i=(p^*B-mE)|_A\ge0.
\]
Each coefficient of $R_i$ is strictly less than the local ramification
index of $p_i$. It suffices to check a node $x^a y^b=0$ with
$C_i=(x=0)$, $\nu a\in\Z$. In the notation of \eqref{I:eq:ak} the end
chart has parameter $V$ on $A$, $y=V^{a'}$ and, off $V=0$,
$x=w^{kb'}V^{-b'}$. Thus
\[
  x^{\nu a}y^{\lceil\nu b\rceil}/w^m
                 =V^{a'(\lceil\nu b\rceil-\nu b)}
\]
up to a unit. The exponent is an integer in $[0,a')$.

Consequently $L_i\to(p_i)_*(p_i^*L_i(R_i))$ is split by normalized
trace. In a coordinate $y=V^e$ the trace of a Laurent series with
pole of order $<e$ is holomorphic, by summing over the roots.
This gives injectivity on $H^1$ since $p_i$ is finite. Applying
this to the local differences defining \eqref{I:eq:obsround} proves
the assertion and shows that the test is independent of the
chosen generator.
\end{proof}

\section{The two power exponents}\label{I:sec:growth}
\currentsection{The two power exponents}

\subsection{Growth measured by an equation}\label{I:sub:growth-measured-equation}
Suppose first that $\ell_Z=0$ and $n_Z<\infty$. Use
Proposition~\ref{I:prop:orders}, so $\nu=m/q$ where $q$ again denotes
the root degree. Thus $0<\nu$ and $n_Z\le\nu<n_Z+1$.
On the complement, $p_0=\pi p$ is an unramified cover of degree $q$
and
\begin{equation}\label{I:eq:normcompare}
            r_Z\circ p_0\asymp r_E^q .
\end{equation}
This compares smooth metrics on the same line bundle.
Define $\mathcal A_Z$ by averaging the factors $\mathcal A_E$ over
the finite fibers, using the nodal construction on each connected
component. By transitivity and Section~\ref{I:sec:invariance} these
values on different sheets are comparable. Thus
\[
            (r_Z^{-\nu}\mathcal A_Z)\circ p_0
                           \asymp r_E^{-m}\mathcal A_E.
\]
Apply Theorem~\ref{I:thm:nodal} upstairs and average the positive functions.
Properness permits a common shrinking, and ramification and
contracted curves are entirely over $D$. The same works at any
power $b>\nu$ by using the exponent $qb$ upstairs. A plurisubharmonic
function subject to the little-$o$ upper bound pulls back to one
constant near each component of $E$. The constants agree downstairs
by surjectivity and connectedness of the punctured germ.

In particular $\nu$ is the power threshold for $r_Z$, because
$1\lesssim\mathcal A_Z\lesssim L(r_Z)$ and the little-$o$ test
excludes all lower powers. Thus it is independent of the resolution.
Proposition~\ref{I:prop:model} below also compares the angular factors.
For a nodal curve we can take $q=1$ and no blowups to recover the
ordinary type.

\subsection{Propagation from part of a level}\label{I:sub:propagation-part-level}
An upper bound on a fixed patch controls the whole tube if an
a priori power bound is available elsewhere. We allow an angular
factor and also patches in the middle of a cylinder.

\begin{lemma}\leavevmode\label{I:lem:propagate}
Let $E$ be a compact connected nodal curve of finite type $m$
with unitary flat normal line. Work in the coordinates of
Section~\ref{I:sec:geometry} with $n=m$, passing to the character
cover for finite character. Let $\psi$ be plurisubharmonic off $E$,
with $\psi\le C r_E^{-B}$ for some $B>0$. Suppose for $b>0$
that
\[
                 \limsup\frac{\psi}{r_E^{-b}\mathcal A_E}\le0
\]
as one approaches $E$ in the tube over a fixed open disk in a core,
or in the band $|l-L/2|<1$ of one cylinder. Then the same holds
near all of $E$. An upper bound with a finite constant in place of
zero propagates with a possibly different constant.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{I:proof:lem:propagate}
Take a nonnegative smooth bump $\chi_0$ of integral one supported
inside the specified patch, independent of the angle. In the band
use a function of $l-L/2$ alone. Write $V_\rho=\int d\mu$.
By Lemma~\ref{I:lem:poisson} there is $h=\op(1/r)$ with
\[
 \lap h=\frac{\rho^2}{r}(V_\rho\chi_0-1)+\op(\lambda/r).
\]
The right side before the error has mean zero. Its negative part
outside the patch will supply a strict negative direction there,
with the balancing positive part confined to the patch.
Both $\ddc\rho$ and $\ddc\theta$ are $\oh(1/r)$ by the logarithmic
coordinate identity in Section~\ref{I:sec:geometry}. The complex
tangent plane to $s=\rho+h$ is a graph of size $\op(1/r)$ over
$\hz$. Pulling back $\ddc s$ to it gives
\[
   (\ddc\rho)|_{\hz\times\hz}+(\lap h)dA+\op(\lambda/r)\,dA
\]
as in \eqref{I:eq:improve}. This is at most $-\rho^2 dA/(2r)$
outside the patch. Put $Y=e^{bs/m} H(s,\theta)$ with $H$ as in
Section~\ref{I:sec:critical}. Then $Y_s\asymp Y$,
$|Y_\theta|\le C\rho Y$, and $|Y_{\theta\theta}|\le C\rho^2 Y$
by the square-root formula. On the same plane the Levi form of $Y$
restricts to
\[
 Y_s\ddc s+Y_\theta\ddc\theta
             +Y_{\theta\theta}\,d\theta\wedge d^c\theta .
\]
The last wedge is $\op(1/r^2)$ there. Hence the negative term
dominates. This sign persists on adding a positive multiple of
$e^{B's}$ for any $B'>0$.

For $\eta>0$ and $B'>B/m$ compare $\psi$ with
$C_\eta+\eta Y+\eps e^{B's}$. Since $Y\asymp r_E^{-b}\mathcal A_E$,
one can arrange domination on the patch and outer boundary
independently of $\eps>0$, and the last term gives domination
near $E$. A positive maximum of the difference elsewhere is
impossible by the negative complex direction. Let $\eps\downarrow0$,
take the upper limit of the quotient and let $\eta\downarrow0$.
For a finite bound use a sufficiently large fixed multiple of $Y$.
\end{proof}

\subsection{Growth measured by distance}\label{I:sub:growth-measured-distance}
Let $\delta_D$ be distance to the reduced support in a smooth Hermitian
metric, and $M=\max_{x\in D}\mult_x Z$. Locally, and uniformly near
the compact support,
\begin{equation}\label{I:eq:distance}
                c\,\delta_D^M\le r_Z\le C\,\delta_D .
\end{equation}
For the lower estimate take a Weierstrass coordinate for a local
equation at a point of multiplicity $k$. Each of the $k$ linear factors
in the distinguished variable, counted with multiplicity, has modulus
at least a constant times the distance to the support, since one can
keep the other coordinate fixed to reach its root. Shrink so the roots
lie in the coordinate chart and use a finite cover. The upper estimate
follows from a bound for the first derivatives of a local equation.

The inequalities in \eqref{I:eq:distance} give the existence half
of a distance estimate. For the converse they have to be sharp
only on one open set, because Lemma~\ref{I:lem:propagate} transfers
the resulting bound to every point of the same level family.

The critical construction is bounded above by
$C\delta_D^{-M\nu}\mathcal A_Z$. Suppose $\psi$ is
plurisubharmonic with a little-$o$ upper bound relative to this
expression. It has a global power bound in the defining norm by
\eqref{I:eq:distance}. Choose a point of multiplicity $M$. If it
is a singular point of the support, the resolution in Theorem~\ref{I:thm:weighted}
includes its blowup. Over directions outside the tangent cone
on that blowup we have on a small open patch
\begin{equation}\label{I:eq:direction}
              \delta_D\circ\pi\asymp |x|,\qquad
              r_Z\circ\pi\asymp |x|^M ,
\end{equation}
where $x=0$ is the exceptional line. Indeed the leading homogeneous
term is nonzero in these directions, and a sequence with distance
$o(|x|)$ would give a limiting direction in the cone. Use a patch
untouched by further blowups. If the maximum occurs at a smooth point
of the support, use an open patch of that component with $x$ an
equation of the reduction. Each connected component upstairs covers
$C$ by Lemma~\ref{I:lem:root}. Thus on a patch of its smooth locus
we have
$\limsup(\psi\circ p_0)/(r_E^{-m}\mathcal A_E)\le0$,
since $q\nu=m$. Apply Lemma~\ref{I:lem:propagate} to obtain the
improved bound throughout. The defining-norm assertion gives
constancy.

For Theorem~\ref{I:thm:nodal} use the original nodal model. On the band
$|l-L/2|<1$ of any node, $|x|\asymp|y|$, so
$r_D\asymp\delta_D^2$. The band version of
Lemma~\ref{I:lem:propagate} gives the assertion with the original
factor $\mathcal A_D$. These arguments prove the distance
thresholds as well, by comparison with powers on either side.

\subsection{Infinite type}\label{I:sub:infinite-type}
For completeness we give the surface version of the integral argument
of Koike and Takakura \cite[\S4]{KT}. It also shows why a K\"ahler
hypothesis is unnecessary here. Assume $\ell_Z=0$ and $n_Z=\infty$.
For each $N$ choose equations $t_i$ of $Z$ such that
$t_i/(c_{ij}t_j)=1+O(t_i^N)$ with unitary constants, using a generator
of $P_Z|_{NZ}$. The big $O$ here denotes holomorphic divisibility.
Patch the functions $-\log|t_i|$ by a fixed smooth partition on
a sufficiently small neighborhood for this order. Their differences
are smooth pluriharmonic and divisible in the real part sense by
$t_i^N$ (the real part of a holomorphic multiple). The result $s$
satisfies in a fixed smooth metric
\[
   e^{-s}\asymp r_Z,\qquad |ds|\le C e^s,\qquad
   |\ddc s|\le C e^{-(N-1)s}.
\]
Indeed only first derivatives of the differences occur with first
derivatives of the partition, besides the undifferentiated differences.

Suppose $\Phi$ is smooth strictly plurisubharmonic, tends uniformly
to infinity along $D$ and is $O(r_Z^{-b})$. Choose $N>2b+3$.
Use a smooth convex increasing truncation of $\Phi$ after subtracting
a large constant, obtaining $u\ge0$ plurisubharmonic, zero near an
outer boundary and differing by a constant from $\Phi$ near $D$.
Let $\chi(s-R)$ be one below $R$ and zero above $R+1$, with a smooth
transition, and let $\kappa(s-R)$ be a nonnegative smooth compactly
supported cutoff equal to one on that transition. Write $\omega$
for a smooth positive Hermitian form. Integration by parts gives
\[
 0\le\int \chi(\ddc u)^2=\int u\,\ddc\chi\wedge\ddc u .
\]
The absolute value of the right side is bounded by a constant times
\[
 e^{bR}\left(
 \int\kappa\,ds\wedge d^cs\wedge\ddc u
 +e^{-(N-1)R}\int\kappa\,\omega\wedge\ddc u\right).
\]
Integrating by parts once more, the first integral is
$O(e^{(b+3-N)R})$, since
$\ddc(\kappa ds\wedge d^cs)$ is a sum, up to signs, of
$\kappa(\ddc s)^2$ and $\kappa' ds\wedge d^cs\wedge\ddc s$.
The second is $O(e^{(b+2)R})$ since
$|\ddc(\kappa\omega)|=O(e^{2R})$ by the chain rule, even for
nonclosed $\omega$. All estimates use just the finite volume of
the fixed neighborhood. Thus the original integral tends to zero.
This contradicts positivity on a fixed compact ball where $u$ is
strictly plurisubharmonic. By \eqref{I:eq:distance} a distance power
bound would also be a defining-norm power bound. Combining the estimates, the bound for
$\int\chi(\ddc u)^2$ is $O(e^{(2b+3-N)R})$. Its decay follows from
the single choice $N>2b+3$, with no uniformity of the charts in
$N$ required. This completes the infinite-type assertion.

\section{Nonunitary identifications at the nodes}\label{I:sec:log}
\currentsection{Nonunitary identifications at the nodes}

We prove the logarithmic alternative in Theorem~\ref{I:thm:weighted}.
In this section we start afresh with $s$ comparable to the
logarithm of the inverse defining norm. A fixed level $s$
will be a graph over each end of a cylinder. To force the
correct sign we prescribe its height as a function of $s$
before solving for $s$ itself. By
Lemma~\ref{I:lem:root} and \eqref{I:eq:normcompare} it suffices to consider
a reduced nodal curve of multidegree zero with $\ell_D\ne0$.
There is no positive power of the defining norm at the threshold.
The relevant variable is its logarithm, and the target exponent in
that variable is two. A second-order calculation on the dual
graph determines the curvature of the interpolating graphs
as well as their end slopes. Both enter the estimate for the
full Hessian.

\subsection{The inverse-variable calculation}\label{I:sub:inverse-variable-calculation}
For $\epsilon=\pm1$ put
\[
 d(s)=s^{-1/4},\qquad \Psi_\epsilon(s)=s^2\exp(-\epsilon d(s)),\qquad
 \frac{\Psi_\epsilon''}{\Psi_\epsilon'}
  =\frac{1+\epsilon c_* d(s)+O(d(s)^2)}{s},\quad c_*=\tfrac7{32}.
\]
In a product chart let $t=-\log|w|$ up to a constant, where $w$ is
a holomorphic transverse coordinate, and let $z$ be the other holomorphic
coordinate. Describe a function $s$ implicitly by $t=H(s,z)$,
$H_s>0$. Put
\begin{equation}\label{I:eq:B}
 \mathcal B=(\Psi_\epsilon''/\Psi_\epsilon')H_s-H_{ss}.
\end{equation}
For $\mathcal B>0$, the Levi form of $\Psi_\epsilon(s)$ is positive
definite if
\begin{equation}\label{I:eq:test}
              -\Delta_z H-|\nabla_z H_s|^2/\mathcal B>0,
\end{equation}
and indefinite if the left side is negative. In fact set
$v=\Psi_\epsilon(s)$ and differentiate $t=H(\Psi_\epsilon^{-1}(v),z)$
twice, using $\partial v,dz$ as independent $(1,0)$-forms. Up to a
positive factor the resulting Hermitian matrix is the negative of the
Hessian of the right side in $(v,z)$, where the $v$ derivative is real.
Its $vv$ entry before negation is $-\mathcal B(ds/dv)^2$.
Indeed its $v\bar z$ entry before negation is
$H_{s\bar z}(ds/dv)$ and its $z\bar z$ entry is $H_{z\bar z}$.
Both terms of the Schur complement acquire the same factor four
when expressed in real coordinates. This gives \eqref{I:eq:test} with the Euclidean
Laplacian, or with any conformal metric if both terms use that metric.
In a cylinder take a local branch of $-\log(x/r_0)$ as $z$ and
$w=xy$. For a radial $H$ the test becomes
$-H_{ll}-H_{ls}^2/\mathcal B$.

\subsection{The graph data}\label{I:sub:graph-data}
Trivialize by flat frames unitary on each punctured component, and use
a single frame per node. As in Section~\ref{I:sec:geometry} one can patch
local equations to smooth flat coordinates $\tau_i=t_i+O(|t_i|^2)$
with exact constant multipliers, for example by averaging the $t_i$
in flat frames. Choose $\tau=xy$ in the smaller node bidisk.
On a core $v$ put $t_v=-\log|\tau_v|$, which is single valued in
the component frames. At an end $ve$ use
$l=\log(r_0/|x|)$, $l'=\log(r_0/|y|)$ and write
\[
                 U=l+l'=t_v+B_{ve}=t_w+B_{we},
\]
where $w$ now labels the other vertex of the edge $e$. The constants
include the fixed cut radii. For loops the two flags are kept distinct.
The differences $B_{we}-B_{ve}$ have a nonzero sum along some loop.

The constants at the ends of a neck need not agree. We first
balance their differences at each vertex. We then balance a
second-order term which accounts for the energy of the first one.

Choose constants $c_v$ so that
\begin{equation}\label{I:eq:p}
 p_{ve}=c_w+B_{we}-c_v-B_{ve},\qquad \sum_{e\ni v}p_{ve}=0 .
\end{equation}
This is the graph Laplacian equation with zero total right side.
Write $p_e^2=p_{ve}^2$. We have $\sum_e p_e^2>0$. On the punctured
normalizations take real harmonic functions with expansions
\[
                f_v=A_{ve}+p_{ve}l+O(e^{-l}).
\]
They exist by the zero sum in \eqref{I:eq:p}, for instance by cutting off
the logarithms and solving the mean-zero Poisson equation on each
compact component. The remainders have the same estimates in all fixed
cylindrical derivatives. Define
\[
 q^0_{ve}=A_{we}-A_{ve}-p_{ve}(c_w+B_{we}),\qquad
 \sum_{v,e}q^0_{ve}=-\sum_e p_e^2.
\]
In fact the two flags of each edge contribute
$q^0_{ve}+q^0_{we}=-p_{ve}[(c_w+B_{we})-(c_v+B_{ve})]=-p_e^2$.
Change the additive constants of the $f_v$ so that
\[
             \sum_{e\ni v}(q^0_{ve}+p_e^2/2)=0
\]
at each vertex. This is possible since the change of these sums is the
graph Laplacian of the added constants and the total sum is zero.
Set $q^*_{ve}=q^0_{ve}+p_e^2/2$ and choose harmonic functions $g_v$
with logarithmic slopes $q^*_{ve}$ as for $f_v$.

We will perturb the second slopes to get strict inequalities at
the critical exponent. Choose $\sigma>0$ small enough that
\begin{equation}\label{I:eq:k}
      k'_e=\sigma-c_*p_e^2,\qquad \sum_e k'_e<0,\qquad
      k_e(s)=p_e^2+\epsilon d(s)k'_e .
\end{equation}
Choose constants $b_v$ by the graph Laplacian so that
$\sum_{e\ni v}(b_w-b_v+k'_e/2)$ are all equal and therefore negative.
For sufficiently small $\sigma_1>0$ put
\begin{equation}\label{I:eq:qlog}
 q'_{ve}=b_w-b_v+k'_e/2+\sigma_1,\qquad \sum_{e\ni v}q'_{ve}<0 .
\end{equation}
Choose real functions $h_v$ with $\Delta h_v<0$ away from the
punctures and logarithmic slopes $q'_{ve}$. Indeed put point masses
$-2\pi q'_{ve}$ at the punctures and add a smooth strictly negative
density with the compensating integral. Solve by subtracting cut-off
logarithms and applying the Poisson equation. All regular parts are
smooth in disk coordinates. For reference write
\begin{align*}
 f_v+\epsilon d(s)b_v
   &= A_{ve}+\epsilon d(s)b_v+p_{ve}l+O(e^{-l}),\\
 g_v+\epsilon d(s)h_v
   &= G_{ve}(s)+\big(q^*_{ve}+\epsilon d(s)q'_{ve}\big)l+O(e^{-l}).
\end{align*}
Here $G_{ve}(s)$ is affine in $d(s)$. We denote the two displayed
constant terms by $A_{ve}(s),G_{ve}(s)$ and the second slope by
$q_{ve}(s)$.

\subsection{Estimates on the components}\label{I:sub:estimates-components}
Let $R=R(s)=4\log s$. Up to $l=R+3$ at each end use
\begin{equation}\label{I:eq:Hcore}
 t_v=s+c_v+\frac{f_v+\epsilon d(s)b_v}{s}
      +\frac{g_v+\epsilon d(s)h_v}{s^2}
      -\frac{\epsilon A J_v}{s^3},
\end{equation}
where $J_v$ is smooth on the punctured component and equals $l^2$
sufficiently far along each end. Here $A$ is a fixed large positive
number. The right side has $H_s=1+O((1+R)/s^2)$ and
$\mathcal B\sim1/s$. On fixed compact sets the term
$-\epsilon d(s)\Delta h_v/s^2$ gives sign $\epsilon$ in
\eqref{I:eq:test}, since the mixed square costs only $O(s^{-3})$.
Farther along an end $|\nabla H_s|=O(s^{-2})$ in the cylindrical
metric, and the last term in \eqref{I:eq:Hcore} contributes
$2\epsilon A/s^3$ to $-\Delta H$. This gives strict sign $\epsilon$
throughout by choosing $A$ large and then $s$ large. The leading
bound for $s^2|\nabla H_s|$ is independent of $A$, since $AR/s^2\to0$.

On fixed core charts use a smooth projection agreeing with the end
coordinates in collars. Replacing $\tau_v$ by a holomorphic local
equation changes $t_v$ by $O(e^{-s})$ with two derivatives in a
logarithmic transverse frame. Indeed the ratio is smooth, one on the
curve, and $|t_i|\asymp e^{-s}$. Replacing the projection by a
holomorphic coordinate projection has the same error. Implicit
differentiation with $H_s$ bounded below changes the Levi matrix by
at most a polynomial in $s$ times $e^{-s}$. The pivots in
\eqref{I:eq:B}--\eqref{I:eq:test} are bounded away from zero by inverse
powers of $s$ on these fixed sets, so the signs persist. On the growing
end pieces the node formula is exact.

\subsection{The connecting cylinder}\label{I:sub:connecting-cylinder}
Write the radial part through order $s^{-2}$ of the target for $U$ as
\[
 H_{ve}(s,l)=s+c_v+B_{ve}
       +(A_{ve}(s)+p_{ve}l)/s+(G_{ve}(s)+q_{ve}(s)l)/s^2 .
\]
Join the points $(R,H_{ve}(s,R))$ and $(M,H_{we}(s,R))$, where
$M=H_{we}(s,R)-R$, by a chord in $(l,U)$. Add to its height
\begin{equation}\label{I:eq:join}
                   \frac{k_e(s)}{2s^3}(l-R)(M-l)
\end{equation}
and call the result $H_e(s,l)$, extending the formula two units
past either end. To see the end slopes, the difference of heights is
\[
 p_{ve}+(A_{we}(s)-A_{ve}(s)-2p_{ve}R)/s+O((1+R)/s^2),
\]
and the chord length in $l$ is
$s+c_w+B_{we}-2R+O((1+R)/s)$. The terms containing $R$ cancel
in the second slope coefficient. Thus, uniformly for $|l-R|\le2$,
\begin{align*}
 (H_e)_l&=\frac{p_{ve}}s+
 \frac{q^0_{ve}+\epsilon d(s)(b_w-b_v)+k_e(s)/2}{s^2}
                         +O((1+R)^2/s^3)\\
 &=\frac{p_{ve}}s+\frac{q_{ve}(s)-\epsilon d(s)\sigma_1}{s^2}
                         +O((1+R)^2/s^3).
\end{align*}
The same assertion holds in the coordinate $l'=U-l$ at the other end.
Indeed the slope becomes $(H_e)_l/((H_e)_l-1)$ there, and
$q^0_{we}=-q^0_{ve}-p_e^2$.

On the whole connecting region direct differentiation gives
\begin{align*}
 (H_e)_s&=1+O(1/s), & (H_e)_{ss}&=O(1/s^2),\\
 (H_e)_{ls}&=-p_{ve}/s^2+O((1+R)^2/s^3), &
 (H_e)_{ll}&=-k_e(s)/s^3 .
\end{align*}
For example, write the chord as its initial height plus its slope
times $l-R$, and differentiate at fixed $l$, using $R'=4/s$,
$M'=1+O(1/s)$, $d'=-d/(4s)$ and $l=O(s)$.
Thus $\mathcal B=s^{-1}(1+\epsilon c_* d(s)+O(d(s)^2))$.
The expression in \eqref{I:eq:test} is
\[
 s^{-3}\big(k_e(s)-p_e^2(1-\epsilon c_*d(s))+o(d(s))\big)
             =s^{-3}d(s)(\epsilon\sigma+o(1)).
\]
This estimate covers the edges with $p_e=0$ as well. It is here
that the mixed derivative is essential. The unperturbed curvature
$p_e^2/s^3$ cancels the leading mixed square, leaving the smaller
term of the prescribed sign.

\subsection{Joining and comparison}\label{I:sub:joining-comparison}
The equations determine unique large $s$ on their respective pieces
since the derivatives in $s$ are $1+o(1)$, and $s=U+O(1)$ in the
node region. Use the two candidates on $|l-R(U)|\le1$, where
$R(U)=4\log U$. At $l=R(s)$ the two targets differ by
$O((1+R)^2/s^3)+O(e^{-R}/s)=o(d(s)/s^2)$. Their slopes differ
with sign $\epsilon$ (component minus connector) and magnitude at
least $c\,d(s)/s^2$. Since $R(s)-R(U)=O(1/s)$, the two inverse
values exchange order on this strip. For $\epsilon=1$ their maximum
gives the component value near the first edge and the connector near
the second. For $\epsilon=-1$ use the minimum. The same argument in
$l'$ works at the other end. Here the transformed height is given
implicitly by $U=H_e(s,U-l')$, so its $s$ derivative is again
$1+O(1/s)$. The gaps between the two values of $\Psi_\epsilon$
near the strip edges are at least $c'd(s)/s$.

When $\epsilon=1$ take a smooth maximum of the two values of
$\Psi_1$. To allow shrinking gaps, put $x=(u+v)/2$, $y=(u-v)/2$
for the candidate values $u,v$ and use
\[
              x+w(x)\,\psi(y/w(x)),\qquad w(x)=(1+x)^{-3},
\]
where $\psi$ is a smooth even convex regularization of absolute value,
equal to it outside $[-1,1]$. The perspective $w\psi(y/w)$ is jointly
convex and nondecreasing in $w>0$. In fact
$0\le\psi(t)-t\psi'(t)\le1-|\psi'(t)|$, by integration of
$u\psi''(u)$ from $|t|$ to one for $|t|\le1$. Thus the displayed
function is convex and nondecreasing in $u,v$ for large $x$, with
sum of the two partial derivatives positive. It preserves strict
plurisubharmonicity and equals the appropriate branch near the strip
edges. We obtain a smooth strictly plurisubharmonic function comparable
to $(\log(1/r_D))^2$.

When $\epsilon=-1$ leave the minimum unsmoothed. It is a continuous
upper barrier locally equal to a minimum of smooth functions with
indefinite Levi form. The comparison of Section~\ref{I:sec:boundaries} gives
constancy under a little-$o$ upper bound relative to $(\log(1/r_D))^2$.
The bounded case uses regular superlevels of the positive construction.
This proves the logarithmic alternative, unchanged by replacing the
defining norm by distance, by \eqref{I:eq:distance}.

\section{Arbitrary weights on the support}\label{I:sec:matrix}
\currentsection{Arbitrary weights on the support}

One need not use the null cycle itself to measure growth. We also
record how the two elementary curvature cases fit the result.
For the negative definite case compare Grauert's stronger
contractibility criterion \cite[no.~8(e), pp.~366--367]{Gra}.

\begin{proposition}[Change of weights]\leavevmode\label{I:prop:matrix}
Let $D$ be any curve, $B=\sum b_i D_i$ with all $b_i>0$ integral,
and $\mu$ the largest eigenvalue of $(D_i\cdot D_j)$.
\begin{enumerate}
\item If $\mu>0$, $L(r_B)$ is an optimal growth rate.
If $\mu<0$, $D$ has no strictly pseudoconcave neighborhood basis
and admits no smooth strictly plurisubharmonic function diverging along it.
\item If $\mu=0$, let $Z_0=\sum z_iD_i$ be the primitive positive
null cycle. In the finite power case of Theorem~\ref{I:thm:weighted} for $Z_0$ the
power threshold for $r_B$ is
\[
               b_*=\nu(Z_0)\max_i (z_i/b_i).
\]
One can attain the upper bound $C r_B^{-b_*}\mathcal A_{Z_0}$
and a little-$o$ upper bound relative to this expression forces
constancy. The logarithmic and infinite-threshold cases of Theorem~\ref{I:thm:weighted}
are unchanged for $r_B$.
\end{enumerate}
\end{proposition}
\begin{proof}\leavevmode\phantomsection\label{I:proof:prop:matrix}
A unit vector maximizing the quadratic form can be replaced by its
coordinatewise absolute value since off-diagonal entries are
nonnegative. It is then strictly positive by the eigenvector equation
and connectedness. For $\mu\ne0$, approximate by rational weights and
clear denominators to get an effective cycle $A$ on all of $D$ with
every $A\cdot D_i$ of sign $\mu$. If $\mu=0$ the kernel is a line
by \eqref{I:eq:q} below, so has a primitive positive integral generator.

A line with strictly positive degrees on the components has a metric
of positive curvature near $D$. Here are details for singular curves.
Starting with any smooth metric, add to its local weights
$-\log|\cdot|$ a function on each normalization component giving
strictly positive curvature off the branch marks and having small
positive multiples of $\log|z|$ as singularities there. This is the
Poisson equation prescribing a positive smooth curvature form and
small positive point masses of total integral, including the form,
equal to the original curvature integral. It can be solved after
subtracting cut-off logarithms. At each singular point choose a
smooth ambient correction giving strictly positive curvature in a
small ball. Subtract a large constant so it is below the branch
corrections near the outer edge. It dominates near the marks.
Glue by a regularized maximum of fixed small width, as in
Section~\ref{I:sec:log}. This gives an ambient correction near the
singularities, smooth and strictly positive in tangential curvature
elsewhere on the curve. Extend smoothly by a partition of unity,
preserving the ambient choice near the singularities. Adding a
sufficiently large multiple of $|s_D|^2$ to the weights gives
positivity near the whole curve. Its Levi form on $D$ is
semipositive and is positive on the normal direction at smooth points.

Apply this to $[A]$ for $\mu>0$ and $[-A]$ for $\mu<0$. In the
first case $-\log|s_A|$ is strictly plurisubharmonic off $D$ and
comparable to $L(r_B)$. A plurisubharmonic $\psi$ with the
little-$o$ upper bound is locally bounded above. Indeed on a
Weierstrass polydisk for an equation $w$ of $B$ use the maximum
principle on the vertical disks for $\psi+\eps\log|w|$. It tends
to $-\infty$ at the roots and has a uniform upper bound on their
outer circles, independent of small $\eps>0$. Let $\eps\downarrow0$
and use Section~\ref{I:sec:boundaries}. In the second case
$\log|s_A|$ in the dual metric is strictly plurisubharmonic off
$D$ and bounded above. This contradicts the same constancy argument
if a pseudoconcave basis exists. Divergence of a smooth strictly
plurisubharmonic function would give such a basis by regular values.

Finally for $\mu=0$ one has $r_{Z_0}^{-\nu}\le C r_B^{-b_*}$
by coefficientwise comparison. The two sides are comparable near
an open disk on a component attaining the maximum, away from all
intersections and singularities. Pull back to the reduced model for
$Z_0$ and apply Lemma~\ref{I:lem:propagate} on such a disk exactly
as in the distance proof. This gives the lower assertion. The other
cases follow since $L(r_B)\asymp L(r_{Z_0})$.
\end{proof}

\section{Meromorphic germs and a holomorphic fiber}\label{I:sec:fibration}
\currentsection{Meromorphic germs and a holomorphic fiber}

Throughout this section $D$ is compact, connected and reduced on
a smooth surface $S$. Unless otherwise specified, $Z$ is an
effective divisor with reduced support exactly $D$. Neither
nodality nor a common multiplicity is assumed.

A meromorphic germ along $D$ is represented by a meromorphic function
on some connected open neighborhood of $D$, with two representatives
identified after shrinking. This gives a field $\cM(S,D)$ since $S$ is
smooth and $D$ is connected. We use a local version of the dimension
argument of Andreotti \cite{And}. We include it to exhibit the dependence
on the domain of definition of a finite list of germs.

Here is the logical order. A large field forbids a pseudoconcave
basis. On a reduced model with trivial normal line this forces formal
equations. A separate analytic step supplies a holomorphic equation,
which descends by a product. Only this last descent determines the
multiplicities downstairs.

\subsection{Excluding a concave basis}\label{I:sec:count}
\begin{lemma}[Section count]\leavevmode\label{I:lem:count}
Let $\Omega$ be a connected relatively compact domain in a smooth
complex surface with smooth strictly pseudoconcave boundary. Let $W$
be an open neighborhood of $\overline\Omega$ and $H$ a holomorphic
line bundle on $W$. Then
\[
 \dim\operatorname{im}\big(H^0(W,H^{\otimes k})
                    \longrightarrow H^0(\Omega,H^{\otimes k})\big)
                 =O(k^2).
\]
In particular, arbitrarily small such domains about $D$ imply
$\trdeg_\C\cM(S,D)\le2$.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{I:proof:lem:count}
Use a smooth metric and denote the supremum on $\overline\Omega$ by
$M$. At each boundary point use the tangent disk with quadratic normal
correction described in Section~\ref{I:sec:boundaries}. A small fixed circle
on the disk lies strictly inside, also for all sufficiently small
translations of the disk in coordinates. All translated disks lie in
one frame chart in $W$. The maximum principle in this frame bounds
the norm over a neighborhood of the boundary point by $C^kM$.
Finitely many choices bound it on a fixed larger neighborhood.
Cover $\overline\Omega$ by finitely many half-radius coordinate balls
whose doubled balls lie there in frame charts. A section vanishing
to order $b$ at their centers satisfies $M\le C_1^k 2^{-b}M$ by
Schwarz's lemma on radial disks. Taking $b$ a sufficiently large
constant times $k$, the jets determine the restriction. In complex
dimension two the total number of these jet coordinates is $O(k^2)$.

Given three germs take a common neighborhood and a common effective
polar divisor $P$ there, using local factoriality of the surface.
All monomials of total degree at most $k$ are sections of $\cO(kP)$.
Choose $\Omega$ with closure in that common neighborhood. Algebraic
independence would give $\binom{k+3}{3}$ independent restrictions,
contrary to the count.
\end{proof}

\subsection{From formal to holomorphic equations}\label{I:sec:actual}
We give two justifications of the analytic step, in the precise
generality in which we will use it. Let $E$ be a compact connected
reduced divisor with trivial normal line on a smooth surface $Y$.
Suppose there is a formal function $u$ with divisor $E$. We claim
that an equation of $E$ exists on an open neighborhood.

The first justification is \cite[Theorem~1.1, p.~2]{Klin}. For a
compact connected reduced curve in a nonsingular complex surface
whose normal line is unitary flat of order $e$, that theorem
identifies infinite type, linearization with multipliers in $\mu_e$
and a proper surjection to a disk with central divisor $eE$.
The convention there uses the thickening with ideal $I^\mu$ for
the comparison of order $\mu$ \cite[Remark~3.3, p.~22]{Klin}.
Equation~\eqref{I:eq:trans} and the stabilization in
Section~\ref{I:sec:type} give exactly this comparison at every order.
Here $e=1$. Local irreducibility and a Diophantine estimate occur
in a different theorem of that paper.

\smallskip
\noindent\emph{A second proof in the case $e=1$.}
We spell it out because it explains which analytic assertion is
needed. By Douady's representability and finiteness theorems
\cite[\S9, nos.~7--8, pp.~83--85]{Dou}, compact analytic subspaces
of $Y$, including curves with singularities, have a finite-dimensional
analytic parameter germ $H$ at $[E]$ with a universal proper flat
family. Apply the result to quotients of $\cO_Y$ with compact
support. The ambient surface may be open. We use the full parameter
germ, allowing nilpotents.

For $k\ge2$ take the graph of $s=u\bmod I_E^k$ on $kE$ over the
analytic point with ring $\C[s]/(s^k)$. It is proper, since its
support is $E$, and flat. Indeed multiplication by $s$ on
$\cO_{kE}$ is locally multiplication by a defining equation times
a unit. For $1\le j\le k$ its $j$-th power has kernel
$s^{k-j}\cO_{kE}$, which is the flatness test for the ideals
$(s^j)$ in that Artin ring. These are compatible deformations and
give arcs of arbitrary order in $H$.

At first order, local deformations have equations
$t_i-s a_i=0$ modulo $s^2$, where $t_i$ cut out $E$.
Indeed flatness makes reduction of the ideal exact and Nakayama's
lemma lifts a local generator. Changing its lift changes $a_i$
by a multiple of $t_i$. Agreement on overlaps is precisely the
normal transformation law for $a_i|_E$. Conversely these equations
for a normal section glue and are flat by the same kernel test.
Thus
\[
 T_{[E]}H=H^0(E,\cO_E(E))=\C.
\]
The first-order arc is nonzero and its normal section is a unit
everywhere, since $u$ generates $I_E$ formally. A one-dimensional
tangent space embeds the analytic germ in a smooth disk, by the
implicit function theorem. A nonzero ideal in this disk would
contain a power of its parameter. An arc with nonzero derivative
over $\C[s]/(s^k)$ for arbitrarily large $k$ precludes this.
Consequently $H$ itself is a smooth disk near $[E]$.

For a parameter $s$ of this disk, the universal ideal is locally
principal near $E\times\{0\}$, again by flatness and Nakayama.
A generator $F_i(y,s)$ has $\partial_sF_i(y,0)\ne0$ along $E$,
by the normal section just computed. The implicit function theorem
writes the universal family as $s=g_i(y)$. Uniqueness makes these
graphs agree as germs along $E$. The $g_i$ cut out $E$ with
multiplicity one, since $F_i(y,0)$ does. Compactness gives the
claimed holomorphic equation.

Neither proof asserts convergence of the specified $u$. For
instance, on a product with transverse coordinate $t$, the formal
generator $t+\sum_{j\ge2}j!\,t^j$ diverges, although $t$ itself
is an equation.

\subsection{Proof of the criterion}\label{I:sec:criterion}
\begin{proof}[Proof of Theorem~\ref{I:thm:fibration}]\leavevmode\phantomsection\label{I:proof:thm:fibration}
First suppose $[Z]|_D$ has order $d$ and
$\trdeg_\C\cM(S,D)>2$. Apply the construction of
Section~\ref{I:sec:cover} to $dZ$, with the trivial root character.
The reduced divisor $E$ has trivial normal line. On each of its
connected components the pullbacks of three independent germs remain
independent, since any neighborhood of that component contains an
open set on which the map is locally biholomorphic and the image is
open. The identity theorem on a connected base neighborhood applies
to each polynomial in the germs.

If any component had finite type, Corollary~\ref{I:cor:nodal}
and the section count in Lemma~\ref{I:lem:count} would contradict
this independence. Each component therefore has a formal equation.
Apply Section~\ref{I:sec:actual} on the disjoint germs to obtain
a holomorphic $g$ with divisor $E$. Formula \eqref{I:eq:norm} gives a holomorphic function with
divisor $dZ$ downstairs, including the precise multiplicities. This
argument uses neither Lemma~\ref{I:lem:descent} nor a formal
algebraization theorem.

An equation $f$ with compact connected zero set $D$ gives a proper
disk map after shrinking and rescaling. Take a relatively compact
neighborhood in the domain of definition. On its boundary $|f|$ has
a positive minimum. Take the component containing $D$ of the inverse
image inside it of a smaller disk. Its restriction is proper by the
boundary bound and maps onto the disk by openness and closedness.
This proves \textup{(i)}$\Rightarrow$\textup{(iv)}, and
\textup{(iv)} gives \textup{(iii)}.
A nonconstant holomorphic germ $f$ gives infinite transcendence degree.
For any $k$ choose $k$ rationally independent complex numbers $\gamma_j$.
The exponentials $e^{\gamma_j f}$ are algebraically independent.
A polynomial relation gives a linear relation among exponentials with
distinct exponents on an open disk, impossible by the Vandermonde
determinant. This proves the converse and also the equivalence with
existence of a nonconstant holomorphic germ under the stated torsion
hypothesis.

For completeness, suppose a disk map has central fiber supported on
$D$. Its multiplicity vector $b>0$ is killed by the intersection matrix
$Q=(D_i\cdot D_j)$, since this fiber is principal. For every real vector
$x$,
\begin{equation}\label{I:eq:q}
 x^{\mathsf t}Qx=-\sum_{i<j}Q_{ij} b_i b_j
          (x_i/b_i-x_j/b_j)^2 .
\end{equation}
Hence the kernel is a line by connectedness and $b$ is a positive
integer multiple of the primitive positive generator $z$. For
$Z_0=\sum z_iD_i$ the order $d_0$ of $[Z_0]|_D$ divides this multiple.
Conversely the argument above for $Z_0$ gives the equation for
$d_0Z_0$ whenever the field condition holds, and powers give exactly
the other possible divisors. In particular if a specified $Z$ is
nonprimitive and $[Z]|_D$ has order $d$, one obtains $dZ$,
which need not be the minimal fiber. More precisely, for
$Z=hZ_0$ the restriction is the $h$-th power of a line of order
$d_0$, so $dZ=\operatorname{lcm}(h,d_0)Z_0$.

The map for the minimal divisor has connected nearby fibers.
Indeed, after another shrinking it is a submersion off the central
fiber. Any local curve of critical points through that fiber has
constant value zero, and the critical set is analytic. A proper
submersion is locally differentiably trivial, as one sees by lifting
coordinate vector fields using a metric and integrating over small
closed disks. The connected components of the smooth fibers define
a finite covering of the punctured disk, connected because removing
a complex curve from a connected smooth surface preserves path
connectedness. A connected cover of degree $k$ of a punctured disk
is the power map, by the classification using the fundamental group
$\Z$. For $k>1$ this gives a holomorphic $k$-th root of the map on
the complement, extending by boundedness across $D$. Its divisor
would contradict minimality.
In contrast, composing the minimal map with a power of degree
$r>1$ gives a central divisor $r d_0 Z_0$ and $r$ connected
components in each sufficiently small nonzero fiber.
\end{proof}

\smallskip
\noindent\emph{What follows before the analytic step.}
Under condition \textup{(i)} of Theorem~\ref{I:thm:fibration} and its torsion
hypothesis, there is already a formal equation of $dZ$. Indeed
multiply the translates of the formal equations of the reduced
inverse image in the proof. The product is invariant and has divisor
$qE=p^*\pi^*(dZ)$. Lemma~\ref{I:lem:descent} with $k=jq$ descends
its restrictions to $j\pi^*(dZ)$ for every $j$. The same applies
to its quotient by the pullback of a local defining equation and
to the reciprocal quotient. These operations commute with
restriction since the isomorphisms are given by pullback.
Descend once more through the blowups by the second assertion of
the lemma. This argument uses no linearization or deformation
theorem. It is an assertion in a completed local ring.

\subsection{Formal functions and the primitive cycle}\label{I:sec:formal-ring}
\begin{corollary}[Formal equations]\leavevmode\label{I:cor:formal}
Suppose $[Z]|_D$ is trivial. Then one has a formal equation with divisor $Z$ if and only if one has
a holomorphic equation with that divisor, and either is equivalent to
$\trdeg_\C\cM(S,D)>2$. If these fail, there is a
smooth strictly plurisubharmonic function on a punctured neighborhood
tending to infinity along $D$.
\end{corollary}
\begin{proof}\leavevmode\phantomsection\label{I:proof:cor:formal}
A formal equation trivializes $[Z]$ on every $jZ$. Equivalently, in
the root construction with trivial character pull back the equation
and divide locally by $w_i^q$. The resulting units reduce to the same
constant on each component of $E$, since the $w_i$ have ratios one
there. Taking their formal $q$-th roots with matching leading values
and multiplying by $w_i$ gives a formal equation of $E$. Indeed the
ratios are roots of unity reducing to one. Section~\ref{I:sec:actual} and
\eqref{I:eq:norm} give a holomorphic equation of $Z$. The remaining
implications follow from Theorem~\ref{I:thm:fibration}. If there is no equation, the
components upstairs are of finite type by transitivity and the
implication just proved, hence Theorem~\ref{I:thm:nodal} gives the
asserted function after averaging on the unramified complement.
\end{proof}

\begin{corollary}[Necessary flatness]\leavevmode\label{I:cor:flatnecessary}
Let $Z$ have connected support and $Z\cdot D_i=0$ for every
component. If $\trdeg_\C\cM(S,D)>2$, then $[Z]$ agrees on the
formal neighborhood with a unitary flat line. If a nonconstant
holomorphic germ exists, its level through $D$ gives a fiber
supported on $D$, without any initial torsion hypothesis.
\end{corollary}
\begin{proof}\leavevmode\phantomsection\label{I:proof:cor:flatnecessary}
Both the nonunitary case and the finite exponent case of Theorem~\ref{I:thm:weighted}
give arbitrarily small strictly pseudoconcave boundaries by regular
levels. They contradict Lemma~\ref{I:lem:count}. Thus $\ell_Z=0$ and
$n_Z=\infty$, which gives the formal assertion by the stabilization
argument of Section~\ref{I:sec:type}, using the cofinal thickenings $jZ$.
For the last claim subtract the constant value of the germ on $D$.
Write its divisor as $\sum b_iD_i+H$ with $b_i>0$ and $H$ effective
with no common component with $D$. Intersecting with $Z$ gives
$H\cdot Z=0$, so $H$ is disjoint from $D$. Shrink as in Theorem~\ref{I:thm:fibration}.
\end{proof}

\begin{proposition}[Functions on the completion]\leavevmode\label{I:prop:ring}
Suppose the intersection matrix admits a primitive positive null cycle
$Z_0$. No torsion assumption is needed. A nonconstant formal function
along $D$ exists if and only if $D$ supports a fiber. In that case, if
$f$ is an equation of the minimal fiber, then
\[
 \varprojlim_k H^0(kZ_0,\cO_{kZ_0})=\C[[f]],\qquad
             \cO(S,D)=\C\{f\},
\]
where the second ring consists of holomorphic germs along $D$.
\end{proposition}
\begin{proof}\leavevmode\phantomsection\label{I:proof:prop:ring}
Subtract the constant reduction of a nonconstant formal function $h$.
Choose $k$ with $h|_{kZ_0}\ne0$. Let $B$ be maximal among subcycles
of $kZ_0$ on which $h$ vanishes, with $D\le B$, and put $A=kZ_0-B$.
By the exact sequence of this sum, $h|_{kZ_0}$ gives a section of
$\cO_A(-B)$ restricting nontrivially to every component of $A$.
Indeed a zero restriction to $D_i\le A$ would give vanishing on
$B+D_i$. Thus $B\cdot D_i\le0$ there. But
\[
               0\ge A\cdot B=-B^2\ge0
\]
by \eqref{I:eq:q}, applied to the positive kernel vector of $Z_0$.
Equality forces $B=\ell Z_0$ for some
$0<\ell<k$. Now $A$ has full support, and the section restricted
to $D$ is nowhere zero, by degree zero on every normalized component.
Consequently $h$ generates the ideal of $B$ formally. In local terms,
the quotients by its equation at every higher order are compatible
modulo the residual divisor and are units by reduction to $D$.
This also proves $[B]|_D$ trivial. Corollary~\ref{I:cor:formal}
gives a fiber, and the converse is immediate.

The order $d_0$ of $[Z_0]|_D$ divides every such $\ell$. Thus every
formal function vanishing on $D$ is divisible by $f$ in the completion.
Iterating after subtracting constants gives a unique power series,
since the multiples of $d_0Z_0$ are cofinal. For a holomorphic germ
restrict the series to a transverse disk at a smooth point, where
$f=t^a$ in a suitable parameter $t$. Convergence there gives convergence
of the one-variable series in $f$. Equality of formal expansions of
holomorphic germs gives equality by the identity theorem.
\end{proof}

\subsection{Dense images and invariant germs}\label{I:sec:denseimages}
The next two consequences require an analytic surface germ. A map
on a formal completion alone need not supply convergent meromorphic
germs or compact analytic fibers.

\begin{corollary}[Surface germs in projective varieties]\leavevmode\label{I:cor:dense}
Let a smooth surface germ along $D$ have a holomorphic map to an
irreducible projective variety $Y$ of dimension at least three with
Zariski-dense image as a germ. If $[Z]|_D$ has order $d$, then $dZ$
is the zero fiber of a proper disk map. In particular this holds
for a Zariski-dense smooth semi-global separatrix once the torsion of
the indicated line is known.
\end{corollary}
\begin{proof}\leavevmode\phantomsection\label{I:proof:cor:dense}
Pullback embeds $\C(Y)$ into $\cM(S,D)$. In projective coordinates
rational functions are quotients of homogeneous sections of equal
degree, and no nonzero denominator vanishes identically by density.
Apply Theorem~\ref{I:thm:fibration}.
\end{proof}

\begin{corollary}[Invariant surface germs]\leavevmode\label{I:cor:fol}
Let $\mathcal F$ be a codimension-one foliation on a smooth projective
threefold $X$. Let $\iota:(S,D)\to X$ be a holomorphic map of generic
rank two, with $\mathcal F$ tangent to its image at general points.
Assume that some positive divisor $Z$ supported on all of $D$ has
$[Z]|_D$ torsion. Then the Zariski closure of the image is an invariant
algebraic surface or $\mathcal F$ is the rational pullback of a
foliation on a projective surface.
\end{corollary}
\begin{proof}\leavevmode\phantomsection\label{I:proof:cor:fol}
If the closure is proper it is a surface by the rank assumption.
Tangency holds on a Euclidean open subset of its regular locus and
hence generically. Suppose the image is dense. Use
Corollary~\ref{I:cor:dense} and the minimal fibration of Theorem~\ref{I:thm:fibration}.
On a nonempty open set off $D$ the map $\iota$ is immersive with
image in the regular locus of $\mathcal F$. Through each such point
of the image passes an integral projective tangent curve. Indeed the
fiber is a compact smooth connected curve. Its image is a curve by
the rank condition, analytic by proper mapping and algebraic by
Chow's theorem \cite[II, (8.8), (8.10)]{Dem}. The pullback of a
defining form vanishes by analytic continuation, giving tangency.

We justify the passage to a general point of $X$. Embed $X$ in
projective space. For each triple of degrees vary homogeneous
polynomials $P,Q,R$ of these degrees. Consider the points in the
regular locus of $\mathcal F$ with $P=Q=0$, $R\ne0$ and $dP,dQ$
independent on $X$, in local frames. Retain triples for which this
set is nonempty and everywhere tangent. These conditions are
constructible, by projecting the incidence and the locus of failure
of tangency and applying Chevalley's theorem \cite[Tag 054K]{Stacks}.
The union of the indicated loci for retained triples of fixed degrees
is therefore constructible too. Every point in it lies on an algebraic
tangent curve, by taking a component of the intersection through it.
Conversely every integral tangent curve meeting the regular locus
is contained in the closure of one of these unions. Choose $P,Q$
in its ideal with independent differentials at a general point, then
choose $R$ vanishing on the other components of the intersection
and not identically on this curve.

The preimages of these countably many closures cover the open set on
$S$ above. By Baire and the identity theorem, one closure contains
the image germ, hence equals $X$. The corresponding constructible
set contains a dense open subset. To obtain a family, decompose
the set of retained triples of these degrees into finitely many
smooth irreducible locally closed subsets. Over each subset the
open incidence is smooth of relative dimension one, by the
Jacobian criterion applied in the $X$ variables to $P,Q$.
Its irreducible components are therefore open in it and dominate
that parameter subset whenever nonempty. At least one has dense
evaluation on $X$. Take its closure and, if necessary, a finite
extension of the parameter field separating the components of
the geometric generic fiber. At least one resulting component
still has dense evaluation. Tangency persists on the general curve
by vanishing on its dense open part.
We now have a covering family in the sense of Loray, Pereira and Touzet \cite[\S2.3, Lemma 2.4]{LPT-K}.
Their lemma for a projective manifold of dimension $n$ covered by
tangent subvarieties of dimension $n-k$ applies with $n=3$, $k=2$.
It gives a rational pullback from a variety of dimension at most two.
Take a smooth projective model of the target, transferring the
conormal line at the generic point and saturating there and on $X$. In dimension one the map is a
rational first integral, and adjoining an algebraically independent
rational function gives a pullback from the product of that curve
with $\PP^1$.
\end{proof}

This gives the conclusion of \cite[Theorem 7.13]{PereiraForms} when the
normalization of the semi-global separatrix is smooth near the
connected boundary and the latter supports such a divisor $Z$.
The curve can be singular. No inference of torsion from numerical
triviality for invariant surface germs is used.

\section{A bound on a compact surface}\label{I:sec:compact}
\currentsection{A bound on a compact surface}

For a smooth closed curve $Y$ on a compact K\"ahler surface, Neeman
\cite[Article~2, Theorem~5.1, p.~109]{Neeman} proves that if
the conormal bundle has order $d$ and the first $d$ Ueda classes
vanish, then all of them vanish and $dY$ moves in a possibly
irrational pencil. For a smooth connected hypersurface $Y$ in a
compact K\"ahler manifold, Claudon, Loray, Pereira and Touzet
\cite[Theorem~1.3 and \S4.2]{CLPT} show that if the normal bundle
has order $d$ and the Ueda type exceeds $d$, then $dY$ is a
fiber of a fibration. The following surface version bounds the rational exponent and
allows multiplicities and arbitrary singularities. Its fibration
is local. The ambient surface may be non-K\"ahler.

\begin{proposition}[Compact surfaces]\leavevmode\label{I:prop:compact}
Let $S$ be compact, let $\widetilde D$ denote the normalization
of $D$ and let $[Z]|_D$ have order $d<\infty$.
Either $dZ$ is a fiber of a local fibration or the exponent $\nu$
of Theorem~\ref{I:thm:weighted} is finite and satisfies $\nu\le d$. At equality
the obstruction of Proposition~\ref{I:prop:orders} is nonzero on the
normalization, so $\mathcal A_Z=1$.
If $H^1(S,\R)\to H^1(\widetilde D,\R)$ vanishes and $[Z]|_Z$ is
trivial, then $Z$ is a fiber. In particular this holds for a
reduced curve with trivial normal line and rational components,
with no restriction on the singularities or the graph.
\end{proposition}

\begin{proof}\leavevmode\phantomsection\label{I:proof:prop:compact}
We may work on the connected component containing $D$.
The obstruction will be the restriction of a class in
$H^1(X,\cO_X)$ on the resolved surface. We first show that such
a class cannot be visible only on the graph of the resolved curve.

\smallskip
\noindent\emph{Real classes on a surface and on a curve.}
We use two facts about real classes. First, on a connected compact
complex surface $X$, put $V=H^1(X,\cO_X)$ and let $R$ be the
image of $H^1(X,\R)$ in $V$. Then $\dim_\R V/R\le1$.
To see this, represent a class by a $\db$-closed $(0,1)$-form
$\alpha$. Put $\gamma=\alpha+\bar\alpha$, so $d\gamma$ is real of
type $(1,1)$. Fix a Hermitian form and denote its trace operator by
$\Lambda$. The real scalar elliptic operator $u\mapsto\Lambda\ddc u$
has image of codimension one. Indeed it has constant kernel by the
maximum principle and index zero. For the latter assertion, as a
map $H^2\to L^2$ it differs from a nonzero multiple of the metric
Laplacian by an operator of order at most one, hence compact by
Rellich. The Laplacian plus the constant projection, with the same
principal factor, is invertible by the scalar Hodge theorem.
Use the Fredholm alternative for a compact perturbation of the
identity and elliptic regularity \cite[VI, \S2]{Dem}.

Map $[\alpha]$ to the class of $\Lambda d\gamma$ in this real
cokernel. Replacing $\alpha$ by $\alpha+\db h$ changes $d\gamma$
by $\ddc\im h$, so the map is well defined. Its kernel is $R$.
Indeed classes represented by closed real forms are in the kernel.
Conversely if $\Lambda(d\gamma-\ddc u)=0$ for some real $u$, the
form in parentheses is primitive and hence anti-self-dual. Its
square integrates to zero by exactness, so it vanishes. The closed
real form $\gamma-d^cu$ maps to $[\alpha]$ as required.
In particular each element of $V$ has a nonzero complex multiple in
$R$.

Second, $H^1(K,\R)\to H^1(K,\cO_K)$ is injective for a compact
reduced curve $K$. If a real constant cocycle is split by holomorphic
functions, their imaginary parts glue and are constant on each
connected component by harmonicity on the normalization. The real
parts are then locally constant and split the real cocycle. A real
class trivial on $K$ is trivial on a smaller neighborhood if it
comes from the ambient space, by the extension argument of
Section~\ref{I:sec:type} for locally constant functions.

\smallskip
\noindent\emph{Excluding a pure graph restriction.}
We claim more on the resolved surface $X$ with divisor $T$ of
Section~\ref{I:sec:cover}. A class in $V$ restricting to zero on
the normalization of $C$ must restrict to zero on $C$.
If not, scale it to a class $a\in R$ with nonzero graph restriction.
The normalization sequences for the constant sheaf and for $\cO_C$
identify the graph parts with $H^1(\Gamma_C,\R)$ inside
$H^1(\Gamma_C,\C)$, since the sections on the compact normalized
components are constants. By real injectivity there, $a$ cannot
belong to $iR$. Otherwise its restriction would be in both the
real graph space and its imaginary multiple.

In particular $R\ne V$. Take $d\gamma$ whose trace represents a
nonzero cokernel element as above. For the real normalized curvature
$\Omega$ of $[T]$ one can subtract a real multiple of $d\gamma$
and then a form $\ddc u$ to obtain a primitive form. Its square integrates
to $T^2=0$, so again this form is zero. Here
$\int_X\Omega^2=\sum a_i\int_{C_i}\Omega$ also follows by integrating
the identity $\ddc\log|s_T|=2\pi(\sum a_i[C_i]_{\rm cur}-\Omega)$
against $\Omega$, with $[C_i]_{\rm cur}$ the current of integration.
The identity follows locally from $\Delta\log|z|=2\pi\delta_0$
in normal crossing coordinates. Thus $c_1([T])$ is zero over $\R$,
so some positive power $[T]^k$ is topologically trivial. By the
exponential sequence and $V=iR+\R a$ it has a flat presentation
$\exp(i b+c a)$ for real constant cocycles $b,a$ and $c\in\R$.
Here $c\ne0$, since an effective nonzero divisor on a compact
connected complex manifold cannot have unitary flat line, by the
maximum principle for the norm of its section. On each normalized
component the real class $a$ vanishes. These transitions are
therefore unitary in component frames, with graph class of logarithmic
moduli $c\,a|_C\ne0$. This contradicts torsion of $[T]|_C$,
proving the claim.

\smallskip
\noindent\emph{The obstruction at order $d$.}
If $\nu\ge d$, a generating section on $dT$ exists for $P_T$.
Its $d$-th power gives a generator $\sigma$ of $[dT]|_{dT}$,
since $F^d$ is trivial. Consider its obstruction
$\partial\sigma\in H^1(X,\cO_X)$ to lifting in
\[
    0\longrightarrow\cO_X\longrightarrow[dT]\longrightarrow
                 [dT]|_{dT}\longrightarrow0 .
\]
Its restriction to $C$ is precisely the obstruction to lifting
$\sigma$ to $dT+C$, by dividing local differences by the equation
of $dT$. If $\nu>d$, including $\nu=\infty$, choose the generator
to extend to $dT+C$, the next rounded divisor. Thus the restriction
is zero. If $\nu=d$, the restriction identifies up to a nonzero
factor with $\xi_d$ by the square-zero power calculation of
Proposition~\ref{I:prop:orders}. It is nonzero and hence nonzero on
the normalization by the claim.

When the restriction vanishes, the two real-class facts imply
$\partial\sigma=0$ near $C$. Thus $\sigma$ lifts to a section
nonzero along $C$. Dividing the canonical section by this lift
gives an equation of $dT$, descending through the blowups to one
of $dZ$. Conversely a fiber $dZ$ makes $P_Z^d$ trivial on the germ,
so $P_Z$ is trivial on every thickening by its trivial reduction
and extraction of roots.

For the last assertion $d=1$ and $\nu\ge1$. Use the generator
on $T$ pulled back from $[Z]|_Z$. Its obstruction is the pullback
of the corresponding obstruction on $S$, hence restricts to zero
on the normalization of $C$ by the hypothesis and the first fact
on $S$. The claim and the same division give an equation of $Z$.
\end{proof}

\begin{corollary}[One cycle of rational curves]\leavevmode\label{I:cor:rational-cycle}
Let $D$ be a reduced connected nodal curve of rational components
with one independent graph cycle and normal line of order $d<\infty$
on a compact surface. Then $dD$ is a fiber.
\end{corollary}
\begin{proof}\leavevmode\phantomsection\label{I:proof:cor:rational-cycle}
For $0<j<d$, the line $N^{-j}$ has no nonzero section and has
Euler characteristic zero by the normalization sequence. Thus the
type is at least $d$. Equality is impossible since all components
are rational. Apply Proposition~\ref{I:prop:compact}.
\end{proof}

\section{A filtration of the first obstruction space}\label{I:sec:filtration}
\currentsection{A filtration of the first obstruction space}

In the reduced case the fractional part of the exponent can be read
from the \emph{first} Ueda class, without further jets of the
neighborhood. Assume $N=[D]|_D$ unitary flat. Take $T=\pi^*D$ with
smooth components $C_i$ and write $T=\sum a_iC_i$. For $0\le s<1$
put
\[
 A_s=\lceil sT\rceil,\quad C_s=\sum_{s a_i\in\Z}C_i,\quad
 A_{s+}=A_s+C_s,\qquad L=\pi^*N^{-n} .
\]
Here $\pi:T\to D$ denotes the restriction as a map of analytic spaces,
so $L=\cO_T(-nT)$. We use $A_0=0$, $C_0=C$. Define
\[
 K_s=\ker\big(H^1(D,N^{-n})\longrightarrow H^1(A_s,L)\big)
\]
and $K_{s+}$ by $A_{s+}$. It suffices to take the finitely many
$s$ with $C_s\ne0$.

\begin{proposition}[The graded obstruction]\leavevmode\label{I:prop:filter}
There are natural isomorphisms
\begin{equation}\label{I:eq:graded}
     K_s/K_{s+}\simeq H^1(C_s,L(-A_s)|_{C_s}).
\end{equation}
If $D$ has type $n<\infty$ and first obstruction $u_n$, there is a
unique jump with $u_n\in K_s\setminus K_{s+}$. Then $\nu=n+s$.
The image of the leading class under \eqref{I:eq:graded} gives the
normalization test in Proposition~\ref{I:prop:orders}.
\end{proposition}
\begin{proof}\leavevmode\phantomsection\label{I:proof:prop:filter}
Pullback identifies $H^1(D,N^{-n})$ with $H^1(T,L)$.
Indeed Lemma~\ref{I:lem:descent} gives the direct image and the same
calculation gives vanishing of the first higher direct image for
each blowup. To spell this out, a class on the transformed cycle
near the exceptional fiber is zero on both chart polydisks by
Cartan's theorem B, hence represented by a difference on their
overlap. On a smaller annulus times a disk this difference lifts
to an ambient function by the same theorem. Split it by the Laurent
calculation in Lemma~\ref{I:lem:descent}. Thus the class vanishes
after shrinking about the fiber. This gives the identification by
the low-degree direct image sequence. Also $H^2$ of a line bundle
on any subcycle vanishes, by removing components one at a time
and using the assertion on smooth curves.

We claim that $H^0(A_s,L)$ is obtained by restriction from $T$.
A section on $A_s$ vanishing on $C$ must be zero. Otherwise take a
maximal subcycle $B=\sum b_i C_i$ containing $C$ on which it vanishes.
For $C_j\le A_s-B$ the induced section of $L(-B)|_{C_j}$ is nonzero,
so $B\cdot C_j\le0$. The minimum of $b_i/a_i$ is strictly less than
$s$ and occurs only at such indices $j$. At a minimum,
\[
 B\cdot C_j=\sum_{i\ne j}(C_i\cdot C_j)a_i(b_i/a_i-b_j/a_j)\ge0.
\]
Hence every neighbor has the same ratio. Propagation contradicts
the presence of a strict transform of multiplicity one.
Now a nonzero section on $C$ is parallel and extends to $T$ in
the pulled-back flat line, by Section~\ref{I:sec:type}. This proves
the claim, the case $s=0$ being immediate. The exact sequence for
$A_s+C_s$ now identifies the kernel of restriction on $H^1$
from $A_{s+}$ to $A_s$ with the right side of \eqref{I:eq:graded}.
Restriction from $T$ to $A_{s+}$ is surjective by the $H^2$ vanishing.
This proves \eqref{I:eq:graded}.

Choose a generator of $P_D$ on $nD$. Its additive obstruction to
extension to $(n+1)D$ is a fixed nonzero multiple of $u_n$ after
the leading identification, by the inverse-power calculation in
Proposition~\ref{I:prop:orders}. The obstruction for the pulled-back
generator to extend from $nT$ to $nT+A_s$ is its image in
$H^1(A_s,L)$. Conversely any generator on $nT+A_s$ restricts
on $nT$ to one descending from $nD$ by Lemma~\ref{I:lem:descent}.
After normalization the same obstruction applies by
Lemma~\ref{I:lem:class}. Thus triviality on $nT+A_s$ is precisely
membership in $K_s$. When $u_n$ first leaves the kernel, lift the
generator to $nT+A_s$. Its local differences at the next step
represent the class in \eqref{I:eq:obsround}. Under the injection
just proved they give the obstruction on $A_{s+}$, proving the
last assertions.
\end{proof}

For $0<s<1$ the curve $C_s$ is a forest of exceptional rational
curves. On a connected tree $J$ of this forest put
\[
 h_i=A_s\cdot C_i
    =\sum_{s a_j\notin\Z}(C_j\cdot C_i)
                  \big(\lceil s a_j\rceil-s a_j\big)
       \quad(C_i\subset J).
\]
These are nonnegative integers, positive on the vertices adjacent
to the complement. There is at least one such vertex. The line
in \eqref{I:eq:graded} has degrees $-h_i$ and no global section on
$J$, by propagation from a negative-degree vertex. Its $H^1$ has
dimension $\sum_{C_i\subset J}h_i-1$ by the normalization sequence.
The kernel of restriction to the normalization has dimension
$\#\{i:C_i\subset J,\ h_i>0\}-1$, since the restriction on $H^1$
is surjective and the summands have dimensions $\max(h_i-1,0)$.
Thus even a tree can contribute a logarithmic factor at a fractional
order.

\subsection{Which fractional powers can occur?}\label{I:sub:which-fractional-powers-can-occur}
For a local equation $w$ of $D$ let $\mathcal J(cD)$ consist of
holomorphic germs $h$ with $|h|^2|w|^{-2c}$ locally integrable. A
jumping number $c$ is a value where this multiplier ideal is smaller
than $\mathcal J((c-\eps)D)$ for all sufficiently small $\eps>0$.
Write $\operatorname{lct}(D)$ for the least jump along $D$, which
is at most one. The role of these numbers in the spectrum of an
isolated hypersurface singularity is classical
\cite[Corollary and Propositions 2.7, 2.9]{Bud}. Here they describe
the possible shifts in the growth threshold.

\begin{corollary}[Jumping numbers]\leavevmode\label{I:cor:jump}
For $0<s<1$, $c=1-s$ and $0<\eps\ll1$,
\[
 \dim K_s/K_{s+}=
 \sum_{x\in\operatorname{Sing}D}
  \dim_\C\big(\mathcal J((c-\eps)D)/\mathcal J(cD)\big)_x .
\]
In particular $\nu\le n+1-\operatorname{lct}(D)$ in finite type.
For fixed $D$, unitary $N$ and $n\ge1$, the positive fractional
parts of $\nu$ realized by surface germs of type $n$ are exactly
$1-c$ for the jumps $0<c<1$.
\end{corollary}
\begin{proof}\leavevmode\phantomsection\label{I:proof:cor:jump}
Separate the strict transforms, writing $C=H+G$ with $H$ their
union and $G$ the exceptional forest. By change of variables,
\[
       \omega_S(D)\mathcal J(cD)
       =\pi_*\omega_X(T-\lfloor cT\rfloor)
       =\pi_*\omega_X(A_s).
\]
Indeed the pullback of $h$ times the Jacobian must vanish along
$C_i$ to order at least $\lfloor ca_i\rfloor$ by the one-variable
integrability test in each coordinate. Conversely a section on the
right gives such an $h$ off the blowup centers and extends there by
Hartogs. Replacing $c$ by $c-\eps$ replaces $A_s$ by $A_s+C_s$.

We give the local vanishing argument for these divisors. For a
point blowup $b$ with exceptional line $E$, the canonical bundle
is the pulled-back canonical bundle twisted by $E$. The quotient
by the pullback is $\cO_E(-1)$. Thus $\pi_*\omega_X=\omega_S$ and
$R^1\pi_*\omega_X=0$ by iteration, using the Laurent splitting in
Lemma~\ref{I:lem:descent} for functions. For a rational tree $J$ put
$\omega_J=(\omega_X(J))|_J$. If $A\cdot C_i=h_i\ge0$ on $J$ and
at least one $h_i$ is positive, then
\[
 H^1(J,\omega_J(A))=0,\qquad h^0(J,\omega_J(A))=\sum_{C_i\subset J}h_i-1 .
\]
Indeed root the tree at a positive vertex. The degree on each
vertex is $-2+\operatorname{val}_J(i)+h_i$, at least the number
of children minus one. Hence sections interpolate arbitrary values
at the child nodes. Working from the leaves up gives surjectivity of
the difference map in the normalization sequence, and the formula
follows by counting dimensions.

First add $H$ to $\omega_X$, with quotient supported on a curve
finite over $D$, then $G$, with quotient $\omega_G(H)$. Each tree
meets $H$. Next add the successive $C_t$ for $0<t<s$ in increasing
order, with quotients $\omega_{C_t}(A_t)$. The preceding calculation
gives $R^1\pi_*\omega_X(A_s)=0$ at every step. Thus the difference
at $s$ is measured by $\pi_*\omega_{C_s}(A_s)$, a sum over trees
contracted to points. Its dimension agrees with \eqref{I:eq:graded}
by the two tree computations. This proves the formula and bound.
Indeed the first nonzero graded image occurs at $s=0$ or at
$s=1-c$ with $c\ge\operatorname{lct}(D)$. The local ideal quotients
in the formula depend only on the given plane curve germs. The
resolved exceptional trees with their multiplicities are fixed by
these local germs, and $L$ is trivial on each such tree.
The realization assertion follows from Proposition~\ref{I:prop:realize}
below, applied to a lift of any nonzero graded class.
\end{proof}
\subsection{The phase on different models}\label{I:sec:models}

We return here to arbitrary multiplicities. The definition of
$\mathcal A_Z$ in Theorem~\ref{I:thm:weighted} uses a particular reduced model. The
power threshold alone does not determine its angular dependence.

\begin{proposition}[Independence of the model]\leavevmode\label{I:prop:model}
In the finite power case of Theorem~\ref{I:thm:weighted} the factor $\mathcal A_Z$
is independent up to bounded positive factors of the resolution,
root degree and flat root. If $Z$ is primitive and the two graph
eigenvalues are distinct, then $2\nu\in\Z$ and $F^{2\nu}$ is trivial.
\end{proposition}
\begin{proof}\leavevmode\phantomsection\label{I:proof:prop:model}
Here $q$ always denotes the root degree. First, a finite unramified
cover of a nodal model preserves the rate by pullback. Infinite
characters remain infinite and nonzero normalized classes remain
nonzero by trace. For finite character pass to a common unramified
cover trivializing it. Each projected edge difference lifts unchanged.
Indeed the signed sum at a lifted vertex is the original sum times
the degree of the covering of the normalized component, hence zero.
All edges repeat with the same total multiplicity on a connected
cover, so \eqref{I:eq:matrix} is unchanged. The argument of the inverse
power pulls back as well.

Consequently for fixed $q$ we may identify any two flat roots after
an unramified base change killing their finite quotient character.
Such a change pulls the reduced model back by an unramified map,
by the chart construction. With roots aligned, changes of equations
of $T$ give isomorphic covers. In compatible frames their ratios
reduce to one on $C$ after constant rescaling, so take roots close
to one. For a change from $q$ to $bq$ we can therefore choose
compatible roots, with $w=(w')^b$. Locally \eqref{I:eq:ak} changes from
$UV=w^k$ to $UV=(w')^{bk}$. On the resolution this subdivides each
edge into $b$ edges. Indeed chart $j$ of the first resolution has
coordinates $U/w^{j-1},V/w^{k-j}$. Their pullbacks are monomials
with nonnegative exponents on charts $b(j-1)+1,\ldots,bj$ of
the second. The old components map isomorphically and the new
chains contract. The reduced divisor pulls back to $b$ times the
new one.

Thus an equation flat to order $m$ upstairs for degree $q$ pulls
back to a $b$-th power locally. Its root is flat to order $bm$
with the new leading multipliers. The inverse powers agree exactly
in these frames. The obstruction pulls back, with periods unchanged
along paths through subdivided edges. Equivalently, the differences
on the chain sum to the old one by telescoping branch values.
Subdividing preserves first homology, and the infinite or finite
nature of the character is unchanged since its $b$-th power is
the old character. In trivializing covers the projected differences
on the new edges are $d_e/b$, by the vertex equations. This leaves
\eqref{I:eq:matrix} unchanged. General degrees compare by a common
multiple.

Compare resolutions one point blowup at a time, with $q$ divisible
by the multiplicities on both. Two sequences of point blowups admit
a common refinement by performing the union of their centers in
order of precedence, since distinct centers commute. Over a smooth
branch the chart $x=w^h$, $h=q/a$, changes to $y=w^h v$ and
$uy=w^h$, $u=1/v$. Resolving the latter amounts altogether to $h$
successive blowups following $y=0$, as the charts in
Lemma~\ref{I:lem:root} show. Each adds a rational tail at a smooth
point of the reduced inverse image. The equations pull back and
the projected differences on a tail are zero after killing a
finite character. At a crossing set $i=ka'/(a'+b')$, integral
because $a+b$ divides $q$ and $a'+b'$ is prime to $a'b'$.
On the chart $(x,y/x)$ the normalized equation becomes
$U(V/w^{k-i})=w^i$, since $y/x=(V/w^{k-i})^{a'+b'}$.
On the other chart it is $(U/w^i)V=w^{k-i}$. Their resolutions
are exactly charts $1,\ldots,i$ and $i+1,\ldots,k$ of the old
resolution. This proves the comparison.

Finally an infinite character on $C$ remains infinite on each
component of the root model. A nontorsion component character remains
so under a finite map by lifting repeated loops away from the branch
points. Otherwise take a power trivial on the components and use
the closed walks in Lemma~\ref{I:lem:root}. Thus distinct eigenvalues
require $F$ torsion. Pass to the connected unramified base cover
killing the chosen flat root of $F$. The reduced model over this
base is connected if $Z$ is primitive. In fact its number of
connected components divides every $a_i$ by transitivity on the
$a_i$ points over a general point of $C_i$. Their gcd is one.
The deck group of the root construction and the lifted base deck
group act on the leading equation in a parallel frame by $\mu_q$
and the root character, up to inversion. On inverse powers these
rotations must preserve the two distinct eigenaxes by
Section~\ref{I:sec:invariance}. Hence $q\mid 2m$ and the root
character raised to $2m$ is trivial, as claimed.
\end{proof}

\section{Examples and consequences}\label{I:sec:examples}
\currentsection{Examples and consequences}

The examples distinguish three phenomena. The obstruction can
vanish on every component and survive at the nodes. A fractional
part can appear after resolution, even on a simply connected
curve. Finally a large field of meromorphic germs can coexist
with the absence of any nonconstant holomorphic germ.

\subsection{Realizing the first obstruction}\label{I:sub:realizing-first-obstruction}
\begin{proposition}[Realization]\leavevmode\label{I:prop:realize}
Let $D$ be a compact connected reduced locally planar curve, $N$
a unitary flat line, $n\ge1$. Any nonzero $u\in H^1(D,N^{-n})$
can be realized as the first obstruction of an embedding in a smooth
surface germ with normal line $N$, with a choice of leading identification.
\end{proposition}
\begin{proof}\leavevmode\phantomsection\label{I:proof:prop:realize}
Choose small disjoint local plane charts of the singularities and
additional disjoint smooth disk charts, at least one smooth mark on
each component. Shrink so $u$ vanishes on each such chart. On the
complement of smaller closed branch disks $u$ also vanishes. Indeed
this restriction factors through the normalization, where allowing
a sufficiently high pole at a smooth mark kills $H^1$ on each
component by Serre duality \cite[VI, (7.3)]{Dem}. Thus the class is
represented by functions $h$ in flat frames on the disjoint joining
annuli. Shrink the cover slightly so the annuli have closed collars
on which these functions are still defined.

Use the flat normal disk bundle over the outside piece, with fiber
coordinate $t$, and the local plane charts with equations $w=0$
on the inside. On each joining annulus $a<|z|<b$ take coordinates
$(z,w)$. Such coordinates exist on a thin tube. A generic linear
projection on a singularity can be written $x=z^k$ on a normalized
branch. The root $z$ extends on a tube around the closed annulus,
by the local inverse branches agreeing along the annulus. The pair
$(z,w)$ is then a coordinate system by compactness and the inverse
function theorem. Distinct branch collars can be made disjoint.
There is a parallel frame on each annulus since $N$ comes from
the curve including the marked point. If $c$ is the transition
from the inner frame to the outer one, glue at fixed $z$ by
\begin{equation}\label{I:eq:glue}
  t=cw(1+c^nh(z)w^n)^{-1/n},\qquad t^{-n}=c^{-n}w^{-n}+h(z).
\end{equation}
Choose the unit root with value one. At a node take $w=xy$, with
$z=x,y$ on the respective ends and $|xy|<a^2$.

Use these identifications wherever both chart inequalities hold,
cutting the inner charts at $|z|=b$ in their outer collars.
They are biholomorphic for small transverse radii by the explicit
inverse. A limiting pair in two open charts still lies over the
open annulus, by the strict inner inequality in the outside chart
and strict outer inequality in the inside chart. It satisfies the
same identification. Thus the equivalence relation is closed and
the quotient map is open, giving a Hausdorff germ. There are no
triple changes between joining annuli. Equation \eqref{I:eq:glue}
gives the stated line and obstruction by Lemma~\ref{I:lem:class}.
\end{proof}

One may prescribe in particular a nonzero class of any graded
piece in \eqref{I:eq:graded} and take a lift to $K_s$. In this
construction the resolved space $T$ over $D$ is independent of
the gluing functions $h$. The changes take place on annuli where
$T$ is reduced and their restrictions to $D$ are fixed.

\begin{example}[A class invisible on the normalization]\leavevmode\label{I:ex:loop}
Take $\PP^1$ with two marks forming a single node. Use $h=0$ at
one end and $h=1$ at the other. Use $c=1$ in both
gluings and identity changes at any extra smooth marks. The
class of Lemma~\ref{I:lem:class} is nonzero. A splitting on the nodal curve,
pulled back to the normalization, would extend the component
function across the two missing disks
using the node function and the respective constants. The extension
would be constant on $\PP^1$, in contradiction with the equal branch
values required of the node function. The type is $n$ although the
normalized component has $H^1(\cO)=0$. Linear overlaps with a ratio of nonunit modulus give
the logarithmic case of \cite{U91}.

For vanishing on every irreducible component itself, take two
copies of $\PP^1$ meeting in two nodes, with $h=1$ on just one of
the four annuli and zero on the others. A splitting would require
the same difference of the two component constants to equal both
zero and one. The first obstruction is supported on the graph.
One can add a third node between the two curves using
$t=e^{2\pi i\alpha}w$ at just one end and $t=w$ at the other,
with $\alpha$ irrational. The normal line then has infinite order,
and the incompatible differences at the first two nodes still
give type $n$. Here the infinite character gives $p=q=1/2$.

The first two examples have one independent cycle, so after a
rotation $p=1$ and $q=0$. This distinction is necessary. In the
given real gluings $\im(t^{-n})$ is single-valued and pluriharmonic
because the translations are real. It is nonconstant yet has upper
bound $O(r_D^{-n})$. Hence a uniform factor $\sqrt{L(r_D)}$ in
the little-$o$ test would be false. On the other hand two
self-nodes on a rational component with periods $1,i$ give
$p=q=1/2$ even with trivial normal line. Periods $1,i b$,
$0<b<1$, give every pair $1>p>q>0$ with sum one.
\end{example}

\begin{example}[Distance at a separating node]\leavevmode\label{I:ex:tree}
Join two elliptic curves by a node with $h=0$ at both ends. Take
$c=1$ throughout and use one additional smooth mark on each,
with $h=1/z$. On each elliptic
curve a splitting would give a meromorphic function with exactly one
simple pole, hence a degree-one map to $\PP^1$, which is impossible.
Both restrictions are therefore nonzero and the type is $n$.
The infimum of defining-norm exponents is $n$, whereas that of distance
exponents is $2n$ by Section~\ref{I:sec:growth}. To compare with
\cite[Theorem~1.5(i), p.~3 of v1]{Knodes}, suppose the upper
bound $\Phi=O(\delta_D^{-\lambda n})$ there holds for some
$1<\lambda<2$, with ordinary Euclidean distance as specified
in that version. Then $\Phi/\delta_D^{-2n}\to0$. Theorem~\ref{I:thm:nodal}
forces constancy, contradicting the required divergence.
This comparison concerns that version and distance convention. The leading term in the construction in
\cite[\S5]{Knodes} uses $|xy|^{-\lambda n}$, of order
$\delta_D^{-2\lambda n}$ when $|x|=|y|$. This observation by itself
would only identify a problem with that construction.
Lemma~\ref{I:lem:propagate} excludes a different function attaining the
smaller distance bound. The defining-equation version has the expected
exponent.
\end{example}

\begin{example}[A fractional power with a logarithm]\leavevmode\label{I:ex:four}
Join four rational components at one point with plane germ
$y(y-x^2)(y-x)(y+x)=0$. The first blowup gives multiplicity four.
Two strict transforms meet its exceptional line at a common point
with three distinct tangent directions there. The second blowup
gives multiplicity six. Each exceptional line meets the other and
two branches of multiplicity one. At $s=1/2$ the selected tree
consists of these two lines with $h_i=1$ on both. Its graded
piece is one dimensional and vanishes on normalization. With
$N$ trivial, a lift of a nonzero class gives for each $n\ge1$ the
exponent $\nu=n+1/2$ with an angular factor. Indeed on the
twelfth-root model each exceptional line has a single component
over it, since it meets an arm of multiplicity one with just one
point over the intersection. There are two paths joining these
components, by $\gcd(4,6)=2$ in Lemma~\ref{I:lem:root}. The other
paths are tails. Thus the graph has just one cycle, the root
character can be taken trivial, and $(p,q)=(1,0)$. The original
topological curve is simply connected.
\end{example}

\subsection{The ordinary cusp}\label{I:sub:ordinary-cusp}
Let $D$ be a rational curve with one ordinary cusp and no other
singularities, with $D^2=0$. The following determines the exponent in
\cite[Theorem 1.1(ii)]{KU} and compares the types asked about in
\cite[Question 6.4]{KU}.

\begin{proposition}[The shift at a cusp]\leavevmode\label{I:prop:cusp}
If $N_{D/S}$ is trivial and the type is $n<\infty$, the type on the
sixfold reduced model is $6n+1$ and the defining-norm exponent is
$n+1/6$. If $N_{D/S}$ is nontrivial, the exponent is $1/6$.
In both cases the distance exponent is twice the defining-norm exponent.
\end{proposition}
\begin{proof}\leavevmode\phantomsection\label{I:proof:prop:cusp}
The resolved support is a rational tree, so $F$ is trivial.
For nontrivial normal line $n_D=0$ by definition. Three point blowups
of $y^2=x^3$ give a central component of multiplicity six with three
arms of multiplicities $3,2,1$. Indeed first write $y=ux$,
then $x=uv$, and finally $v=uz$, giving
\[
             x=u^2z,\qquad y=u^3z,\qquad
             y^2-x^3=u^6z^2(1-z).
\]
The points on the central line are $0,1,\infty$.
Denote the central line by $C_6$ and the three arms by
$C_3,C_2,C_1$, indexed by multiplicity. Since $T$ has multidegree
zero the self-intersections are $-1,-2,-3,-6$ respectively.

Write $\nu=n_D+j/6$ using Proposition~\ref{I:prop:orders}, where
$0\le j\le5$. As $[T]|_C$ is trivial, only the fractional part
contributes to the degrees of $\cO_{C_\nu}(-B_\nu)$. For $j=0$
the cohomology in \eqref{I:eq:obsround} vanishes on the rational
tree with trivial coefficients. For $1\le j\le5$ the central degree
is
\[
     j-\lceil j/2\rceil-\lceil j/3\rceil-1,
\]
equal to $-2$ for $j=1$ and $-1$ otherwise. The selected arms
are exactly those of multiplicities $a$ with $6\mid aj$, and
their degrees are zero, since $(6/a)\lceil aj/6\rceil-j=0$.
Removing any such end component preserves $H^1$, by evaluation of
constant sections at its attaching point. Thus only $j=1$ can
support an obstruction and there is no logarithmic factor.

In particular $m=6\nu=6n_D+1$. This is also the type on the
contracted elliptic model of \cite[\S5.1]{KU}. To see the geometry of the sixfold cover, an arm of
multiplicity $a$ has $a$ sheets over its smooth part away from the
central component. That part is an affine line, so the sheets split
and each completes to a rational curve mapping with degree one.
The central curve is a connected cover of degree six, since there
is just one point over its meeting with $C_1$. The chart
\eqref{I:eq:ak} gives indices $2,3,6$ above the three marks.
The total ramification is $3+4+5=12$, giving genus one by
Riemann--Hurwitz. Each end meets the central curve once, and its
self-intersection is $-1$ by multidegree zero. The six
contractions therefore forget blowups at distinct smooth points
of the central curve. The total transform of that curve is
reduced, so \eqref{I:eq:floor} applied with $q=1$ preserves its type.
Infinite type likewise gives infinite type on both models.
The distance assertion follows from $M=2$.
\end{proof}

\begin{example}[Finite type at a cusp]\leavevmode\label{I:ex:cusp}
Apply \eqref{I:eq:glue} with $c=1$ and $h(z)=z$ on the joining
annulus of the cuspidal rational curve, where $w=y^2-x^3$ and
$z=y/x$. Use the sheet through $x=z^2$ of $x^2(z^2-x)=w$.
A splitting would express $z$ as a difference of a function in
$\C\{z^2,z^3\}$ on the cusp disk and a function regular on the
outside disk including infinity. The Laurent coefficient of $z$
makes this impossible. This gives local examples for
\cite[Question 6.3]{KU} of every positive type with trivial
normal line.
\end{example}

The compact version of the same question has a negative answer.
Indeed Proposition~\ref{I:prop:compact} shows that in any compact
smooth complex surface a rational curve with trivial normal line
is a fiber, irrespective of the singularities.

\subsection{Multiplicity and the intersection matrix}\label{I:ex:mult}

Take a smooth elliptic curve of type $n$ given by one smooth mark
with $h=1/z$ as above. Blow up a point on it and then the crossing
of the two inverse-image components. Write $A,E$ for their strict
transforms and $G$ for the last exceptional curve. The total
transform $Z=A+E+2G$ has trivial restriction to its reduction.
It has $\nu=n$, since the modifications are isomorphisms
on the complements and the defining norms pull back up to bounded
factors. The pullback of the original optimal rate is again optimal. The largest local multiplicity is three,
at a crossing. The distance threshold is therefore $3n$.
Starting from the zero fiber of a product instead gives the same
multiplicities in a fiber.

The degree assumption cannot simply be removed. An exceptional line
of a point blowup admits many independent holomorphic germs by pullback,
so the section count precludes a strictly pseudoconcave basis, yet no
positive multiple can be principal by its negative square.

\subsection{Torsion and numerical triviality}\label{I:sub:torsion-numerical-triviality}
\begin{example}[Minimal multiple]\leavevmode\label{I:ex:torsion}
For an elliptic curve $A$, a point $P$ of order $d$ and a primitive
$d$-th root $\zeta$, take the free quotient of $A\times\Delta$ by
$(x,t)\mapsto(x+P,\zeta t)$. The image $D$ of $t=0$ has normal
character of order $d$. The function $t^d$ cuts out $dD$ downstairs,
and no smaller positive multiple can be principal by restriction to $D$.
\end{example}

\begin{example}[An infinite field without a fiber]\leavevmode\label{I:ex:theta}
On $\C^2$ with coordinates $(z,w)$ take the quotient by
\[
 (z,w)\mapsto(z+1,w),\qquad
 (z,w)\mapsto(z+i,e^{2\pi i\alpha}w),\qquad
                       \alpha\in\R\setminus\Q .
\]
This is a flat line over an elliptic curve, with zero section $D$.
Every holomorphic germ along $D$ is constant. Indeed its positive
Taylor coefficients are sections of nontrivial degree-zero lines.
Nevertheless $\trdeg_\C\cM(S,D)=\infty$. Put
\[
 \vartheta(z)=\sum_{j\in\Z}e^{-\pi j^2+2\pi ijz},\qquad
 F_b(z,w)=\frac{\vartheta(0)}{\vartheta(z)}
 \sum_{k\ge0}\frac{(bw)^k}{k!}
                 \frac{\vartheta(z+k\alpha)}{\vartheta(k\alpha)}
 \quad (b\in\C).
\]
The real values of $\vartheta$ on the real axis are bounded away
from zero since $2\sum_{j\ge1}e^{-\pi j^2}<1$. The numerator series
converges normally on compact sets by periodicity in the real
direction. The identities
$\vartheta(z+1)=\vartheta(z)$ and
$\vartheta(z+i)=e^{\pi-2\pi iz}\vartheta(z)$ follow by reindexing.
The extra multiplier $e^{-2\pi i k\alpha}$ cancels that of $w^k$,
so the functions descend. On $z=0$ they restrict to $e^{bw}$.
Arbitrarily large rationally independent sets of $b$ give algebraically
independent germs as in Theorem~\ref{I:thm:fibration}. Thus numerical triviality alone
cannot replace torsion in a statement about arbitrary surface germs.
One can even realize the example as a Zariski-dense embedded germ in a smooth projective threefold. Here are the details.

Compactify the flat line to a ruled
surface over the elliptic curve. It is algebraic, as the section
$\vartheta(z-\alpha)/\vartheta(z)$ identifies the line with that of
a divisor. Fix $b\ne0$, put $H_b$ equal to the series in the displayed
formula without its prefactor, and use the graph of the map
\[
 [\,\vartheta(z)H_b(z,w):\vartheta(z+a)\vartheta(z-a)\,]
                    \quad\text{to }\PP^1 .
\]
The entries have identical multipliers. Choose real $a$ so the
denominator does not vanish at any zero of $\vartheta(z)$ on the
elliptic curve, which excludes only finitely many classes modulo one.
The entries have no common zero near the zero section. The graph in
the product of the ruled surface and $\PP^1$ is Zariski dense. Indeed
an algebraic equation would locally give a polynomial relation between
the ratio and a fiber coordinate, with coefficients meromorphic in
$z$. In a local trivialization over zero the fiber coordinate differs
from $w$ by a nonvanishing holomorphic factor. After clearing poles
and dividing out the common order at $z=0$, restriction to this fiber
would make a nonzero constant times $e^{bw}$ algebraic over $\C(w)$.
This is impossible, for instance by growth along a ray with $bw$
real positive. The example imposes no ambient projective foliation.
\end{example}
\subsection{Infinite type with a cusp}\label{I:sub:infinite-type-cusp}
We give examples for \cite[Question 6.5]{KU} with elliptic normalization, as in
the ordinary cusp of \cite[Example 2.11]{Klin}. We use Ueda's suspension
\cite[\S5, no.~4]{U83}, the parameter argument of
\cite[\S3]{KT}, and a version of the maximum principle argument
of \cite[\S4]{KO}. The last step has to allow a singular compact
curve in place of the smooth torus leaf.

\begin{proposition}[Two infinite-type neighborhoods]\leavevmode\label{I:prop:susp}
Fix a reduced singular plane branch. There is a compact curve
with elliptic normalization and this single singularity, with two
embeddings of infinite type having the same nontorsion unitary
normal line. In one, the divisor line is unitary flat on the germ.
In the other, the curve has a strictly pseudoconcave neighborhood
basis and no plurisubharmonic function on a punctured neighborhood
tends to infinity along the curve. In particular the divisor line
in the second germ is not unitary flat on any neighborhood.
\end{proposition}
\begin{proof}\leavevmode\phantomsection\label{I:proof:prop:susp}
Use the closed strip $0\le\re z\le1$ modulo $z\mapsto z+i$,
with transverse coordinate $t$. In its interior replace a disk
about $1/2$ by the given plane branch, identifying the centered
disk parameter with the normalization parameter and $t$ with a
reduced plane equation on the joining annulus. This is the
construction in Proposition~\ref{I:prop:realize} with identity
transverse change. Identify the right end with the left by
\[
                (z,t)\longmapsto(z-1,F_\zeta(t)),\qquad
                         F_\zeta(t)=\zeta t+t^2 .
\]
Use slightly enlarged strips with disjoint end collars, identifying
points whenever both chart inequalities hold. For $\zeta$ in a small
annulus about the unit circle these maps are uniformly univalent
near zero and the identifications have closed graph as in
Proposition~\ref{I:prop:realize}. We obtain a holomorphic family of
smooth surface germs with a fixed compact reduced curve $D$.

For $|\zeta|=1$ the normal character has multiplier $\zeta$ around
the horizontal generator and one around the vertical generator.
If $\zeta$ has order $k$, take the unramified cover with $k$ strips
and put all transitions except the last equal to the identity by
iterating the local inverse. The last is $F_\zeta^{\circ k}$.
This polynomial of degree $2^k$ has linear term $t$ and a first
nonlinear term $c t^{j+1}$, $c\ne0$. The obstruction of order $j$
restricts on the normalized torus to the constant jump $-jc$
on the last seam. This is nonzero by injectivity for real
cohomology in Proposition~\ref{I:prop:compact}, since the seam
class has period one along the horizontal generator. Thus the
type is finite upstairs, and also downstairs. For irrational
rotation the formal conjugacy $h\circ F_\zeta=\zeta h$ with
$h'(0)=1$ exists recursively, since $\zeta^j-\zeta\ne0$ for
$j\ge2$. Substitution in every transverse chart gives infinite
type.

For each positive integer $j$ the set of unit parameters with a
smooth strictly pseudoconcave domain about $D$ relatively compact
in a tube of radius $1/j$ is open. Use a continuous family of norms
of the defining section inside a fixed relatively compact
neighborhood of the curves over the circle. Openness follows by
transporting the compact closure a short time using smooth lifts
of the parameter vector field. Local product lifts preserve the
curve, also in its fixed plane chart, and a partition of unity
combines them. The strict boundary inequality persists in the
$C^2$ topology. These sets are dense by the root-of-unity case
and Theorem~\ref{I:thm:weighted}. Baire gives an irrational rotation in all of them.
For this parameter the divisor line cannot be unitary flat since
the squared norm of its section would be nonconstant and
plurisubharmonic near $D$, contradicting Section~\ref{I:sec:boundaries}.
In particular $F_\zeta$ is not analytically linearizable.

We verify the assertion about divergence. By P\'erez-Marco
\cite[Theorem 1 and Theorem IV.2.3, p.~274]{PM}, in any sufficiently
small closed disk about zero there is a nontrivial invariant
continuum $K$, with $0\in\partial K$ and a two-sided orbit dense
in $\partial K$. The germ and its inverse are univalent on a
neighborhood of the disk and the fixed point is irrationally
indifferent and nonlinearizable, as required. The orbit avoids
zero, since zero is fixed and the continuum has more than one point. Its initial point is not isolated in $\partial K$, since
$K$ is connected and nontrivial. Hence some subsequence of positive
or negative iterates tends to the initial point. In that time
direction every tail is dense, by shifting these returns by each
fixed iterate. We can therefore take finite consecutive orbit
segments with both ends bounded away from zero and an interior
value arbitrarily close to zero.

Before the end identification, for each small $t\ne0$ the slice
with this transverse value contains a compact bordered Riemann
surface joining the two end circles. Indeed the plane equation is
a submersion off the central curve after shrinking. A critical
curve through the singularity would lie in the zero fiber,
contradicting reducedness. Cut out a relatively compact tube around
the compact central strip with additional side boundary disjoint
from the zero fiber. For small values the only boundary of a slice
is then the two end circles, joined in the unchanged part of the
strip. Use the component containing both. For an orbit segment
$t_0,\ldots,t_N$, glue these pieces at $t_0,\ldots,t_{N-1}$
by the end maps to obtain a bordered surface mapping holomorphically
into the punctured germ. Its boundary maps to the cuts at $t_0,t_N$.
The disk for $K$ can be chosen so all pieces lie in the given
neighborhood. A plurisubharmonic function is uniformly bounded above
on the two boundary circles of all these segments by compactness
away from zero, hence on each assembled surface by the maximum
principle. The interior values approaching the curve exclude divergence.

Finally, replacing $F_\zeta(t)$ by $\zeta t$ with the same parameter
gives the first embedding. These are the analogues of classes
$(\beta'')$ and $(\gamma)$, respectively in the order of the
statement.
\end{proof}

\section{Further questions}\label{I:sec:questions}
\currentsection{Further questions}

\subsection*{Compact realizations}\label{I:sub:compact-realizations}
The filtration in Section~\ref{I:sec:filtration} and
Proposition~\ref{I:prop:realize} describe possible leading classes
for surface germs. Which classes occur on compact surfaces?
Proposition~\ref{I:prop:compact} gives a bound in the torsion case.
In particular it forces the fractional part to vanish whenever
the ordinary type already equals the torsion order.

\subsection*{Infinite type}\label{I:sec:questions:infinite-type}
The power obstruction in Section~\ref{I:sec:growth} leaves open the
behavior of functions with faster growth for many infinite-order
characters. The examples of \cite[Theorem 1.2]{KT} show the importance
of distinguishing a pseudoconcave basis from a plurisubharmonic
function tending to infinity. A criterion for the latter in terms of
formal and analytic equivalence of neighborhoods would complement the
finite-order result.

\subsection*{Meromorphic functions and rigidity}\label{I:sub:meromorphic-functions-rigidity}
Theorem~\ref{I:thm:fibration} uses torsion to produce a reduced model with trivial
normal line. Example~\ref{I:ex:theta} shows the need for more information
to deduce torsion from many meromorphic functions. A natural question
is which additional restrictions on a surface germ invariant by a
projective foliation could imply this conclusion. This is separate
from the analytic passage from torsion to a fiber.

\articlepart{II}{Heights, non-Archimedean geometry,\\ and torsion on nodal curves}{Heights and torsion on nodal curves}

\begin{synopsis}
A line of degree zero on a nodal curve can have finite order on
every component and infinite order on the whole curve. We give a
torsion criterion for the line of a positive null cycle in a
smooth formal surface in a projective threefold. The hypotheses
concern algebraic independence and a transverse differential
equation with constant, nonresonant ratio. An auxiliary section
and a quadratic height estimate control the abelian part of the
generalized Jacobian. For the torus part we use the slopes of
Gauss norms at finite places and a direct construction of strictly
pseudoconcave boundaries at complex embeddings. The same sum of
squares on the graph enters both arguments.
\end{synopsis}

\section{The torsion problem}\label{II:sec:intro}
\currentsection{The torsion problem}
Let $D=\bigcup_i D_i$ be a connected nodal curve with smooth
components. Let $Z=\sum_i z_iD_i$ be a positive divisor in a
smooth surface along $D$, with $Z\cdot D_i=0$ for every $i$.
An equation with divisor $hZ$, even a formal one, makes
$\OO_S(Z)|_D$ torsion. How can one prove this necessary condition
using information away from the higher infinitesimal neighborhoods?

The normalization exact sequence for units gives
\begin{equation}\label{II:eq:jacseq}
 1\longrightarrow \operatorname{Hom}(H_1(\Gamma,\ZZ),\CC^*)
 \longrightarrow \Pic^0(D)
 \longrightarrow \prod_i \Pic^0(D_i)\longrightarrow 0 ,
\end{equation}
where $\Gamma$ has one edge per node and $\Pic^0$ denotes
multidegree zero. In fact, after fixing lines on the components one
can glue the two fibers at each node by any isomorphism. Rescaling
the component frames changes these isomorphisms by vertex ratios.
Trivializing along a spanning tree gives \eqref{II:eq:jacseq}.
For example, glue two copies of $\PP^1$ at two pairs of points.
Use trivial lines and the identifications $1$ and $2$. All the
component classes are zero, while the resulting line has infinite
order. This example explains the need for two estimates.

\begin{mainthm}[Torsion on the whole curve]\leavevmode\label{II:thm:main}
Let $Y$ be a smooth complex projective threefold and let $S$ be a
smooth embedded formal surface along $D$ satisfying the geometric
and arithmetic hypotheses of \sect{II:sec:data}. If $Z$ is the
primitive positive null cycle, then $\OO_S(Z)|_D$ is torsion.
Thus a positive multiple $T$ of $Z$ has a trivialization on the
entire reduced curve, compatible at all nodes.
\end{mainthm}

The hypotheses allow a transcendental surface. They require
three ambient rational functions algebraically independent
after restriction to each generic formal graph,
compatible algebraic finite neighborhoods over a finitely generated
field, and local differential recursions specified below. Neither
a normal trivialization nor a polynomial of exceptionally high order
is among the hypotheses. A family with arbitrary prescribed finite
order appears in \sect{II:sec:example}.

\subsection{Proof in outline}\label{II:sub:proof-outline}
Fix a component. Sections of degree $m$ in three independent
functions form a space of dimension of order $m^3$. A single
coefficient along the component costs only $O(m)$ conditions because
the intersection matrix has a positive kernel vector. This leaves
room to impose order at least $\varepsilon m^2$. Let $j$ denote the
actual order. The leading coefficient has $O(m)$ zeros. If the
normal class has infinite order in the Jacobian, the sum of the
heights of these zeros is at least a constant times $j^2/m$.
The recursion and a small solution of a linear system give instead
$O(j\log^2(j+2)+m)$. The proof works with arbitrary complex
coefficients by using a height over a finitely generated field.

After killing all the component classes, suppose that a product
of gluing scalars around a loop has infinite order. Choose an
absolute value detecting it. At each end of an edge there is then
a natural logarithmic radius. The first-order changes of radius
can be balanced at the vertices. At second order they leave a
strictly negative sum of squares, equation~\eqref{II:eq:strict}.
At a finite place this forces an impossible maximum of the norm
of a section. At a complex embedding it makes it possible to join
strictly pseudoconcave boundaries. A count of jets then contradicts
cubic growth.

\section{The geometric and arithmetic hypotheses}\label{II:sec:data}
\currentsection{The geometric and arithmetic hypotheses}
A formal surface along $D$ means compatible analytic thickenings
locally given by a smooth formal graph in a smooth threefold,
completed in the ideal of $D$. In a smooth chart of the boundary
the graph is a power series in one transverse variable with
coefficients regular along the axis. At a node we use the
completion in the ideal of the union of the two axes. For a
Cartier divisor on $S$, intersection with $D_i$ means degree of
the restricted line. All coordinates below can be taken after
a fixed finite extension of the ground field.

\subsection{The surface, sections and cuts}\label{II:sec:surface}
We make the following assumptions.
\begin{enumerate}
\item The compact connected reduced curve $D\subset Y$ has smooth
irreducible components and only transverse double points on $S$.
The matrix $Q_S=(D_i\cdot D_j)_S$ admits an integral kernel
vector $z$ with all entries positive. Divide by the greatest common divisor of the entries. The resulting $Z=\sum z_iD_i$ is called primitive.
\item There is an ambient Cartier divisor $E_i$ near each $D_i$
cutting out $D_i$ on the formal surface near that component with
multiplicity one and no other local component. At a node the two
cuts give parameters on the surface. The same ambient divisor
may serve on disjoint components. It is enough to have the
corresponding algebraic local equations and transition functions
along the axes.
\item A very ample line bundle $B$ on $Y$ has four sections
$s_0,\ldots,s_3$ with $s_0$ nonzero at the nodes and generically
nonzero on each component. The three ratios $s_j/s_0$, $1\le j\le3$,
are algebraically independent on the formal graph at the generic
point of each $D_i$. In particular this assumption holds if each
complete graph is Zariski dense in $Y$. In that case project a
very ample embedding generally to $\PP^3$ and choose the first
hyperplane avoiding the marked points.
\item The preceding algebraic data, including the labeled curves,
marked points and cuts, are defined over a common finitely generated
subfield $K\subset\CC$. The components are geometrically integral
over $K$. The finite graph neighborhoods are defined over this
field, compatibly at the nodes. The local criterion in
\sect{II:sec:graphs} explains how to verify this last condition from
generic data.
\end{enumerate}
The elementary identity
\[
 v^{\mathsf t}Q_Sv=-\sum_{i<j}(D_i\cdot D_j)z_i z_j
                     (v_i/z_i-v_j/z_j)^2
\]
shows that the matrix is negative semidefinite with kernel $\RR z$.
This uses connectedness and includes a single smooth component.

\subsection{Differential equation for the graphs}\label{II:sec:recur}
At the generic point of each component $C$ use an algebraic
projection to a parameter on the axis and two transverse
parameters $y,w$. The formal graph is tangent to the $y$-axis.
Require that it satisfy the equation of an invariant graph for
the transverse field
\[
 (a y+b w+F(y,w))\partial_y+(c w+G(y,w))\partial_w .
\]
Here $a\ne0$, $c/a$ is a constant in $K\setminus\QQ_{>0}$,
and $F,G$ have order at least two. The coefficients of the field
are algebraic in the following precise sense. After the choice
of coordinates they are obtained from regular functions in
algebraic charts, allowing division by units at the generic
point. Equivalently for the estimates, they may be obtained by
finitely many polynomial implicit equations over $K(C)$ with
invertible constant Jacobian. The same requirement applies to
the expansions of the sections in the frame $s_0$.
For $w=g(y)=\sum_{l\ge2}g_l y^l$ the equation is
\begin{equation}\label{II:eq:rec}
 (la-c)g_l=[y^l]\{G(y,g)-(b g+F(y,g))g'\}.
\end{equation}
This identity follows by multiplying $g'$ by the first component
of the field and comparing with the second. For instance, if
$G_{20}$ denotes the coefficient of $y^2$ in $G(y,0)$, then
$(2a-c)g_2=G_{20}$. At this order the product with $g'$ cannot
contribute, because $g'$ starts in degree one. The right side involves
only earlier coefficients. In particular, no lower bound for
a family of small divisors in the original complex ground
field has been assumed.

At a point omitted by the generic chart, including each node,
require the analogous description over the punctured axis in
adapted algebraic coordinates. Before subtracting the linear
graph it is enough that the slope be meromorphic there and
regular at the center. The coefficients of the graph must be
regular at the center and come from the same completed graph,
as in \sect{II:sec:graphs}. Poles of the fixed input functions at
the center are allowed. There are only finitely many such charts.
More intrinsically, one may take any algebraic transverse vector
fields with these eigenlines and ratios, and with the stated
compatible formal graphs. Integrability of an ambient foliation
is unnecessary here.

\section{Fields of definition and convergence}\label{II:sec:graphs}
\currentsection{Fields of definition and convergence}

\begin{lemma}[Algebraic data on the curve]\leavevmode\label{II:lem:graph}
Suppose the formal graph ideals are given analytically to each
order and are compatible, with no embedded points on the finite
thickenings. If the algebraic input of \sect{II:sec:recur} and the
eigenlines are defined over $K$, and the graph is the unique
invariant graph in those directions, then its finite neighborhoods
descend to $K$. In particular the cuts and the coefficients
needed to compute the leading line are defined over one such field.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{II:proof:lem:graph}
Equation~\eqref{II:eq:rec} determines each generic coefficient in
$K(C)$ using only field operations. At a node take coordinates
$(x,y,w)$ with axes $y=w=0$ and $x=w=0$ and write the completed
graph as $w=G_0(x,y)$, with $xy\mid G_0$. The coefficients in
$y$ calculated along the first axis agree in the Laurent field
with those of $G_0$. They have no negative powers of $x$, and
the reversed assertion holds on the other axis. These comparisons
also apply to a linear term subtracted before the recursion.
For a fixed $k$ the two strips of degrees $<k$ in one of $x,y$
determine the graph modulo $(xy)^k$ by subtracting the doubly
counted intersection of the strips. All their compatibility
relations are over $K$.

For clarity, a finite graph thickening is a closed analytic
subspace of the projective $Y$ supported on $D$ and hence is
algebraic by the coherent-sheaf comparison theorem
\cite[Th\'eor\`emes~2--3]{Serre}. Its ideal is the contraction of
the generic ideals, component by component. In fact the kernel of
the map from its structure sheaf to the sum of the localizations
at the generic points would have finite support, impossible
without embedded points. Take these contractions over $K$.
They give the same ideals after extension to $\CC$, by flatness
and geometric integrality of the components. Equivalently,
saturate by a fixed finite omitted set on each affine chart,
which commutes with flat field extension. This construction also
shows compatibility between different orders. The absence of
embedded points is automatic for the effective Cartier thickenings
of $D$ in a smooth formal surface, since a quotient of a regular
surface local ring by a nonzerodivisor is Cohen--Macaulay.
\end{proof}

\begin{lemma}[Convergence at a complex embedding]\leavevmode\label{II:lem:converge}
For every embedding $K\hookrightarrow\CC$ the base-changed
formal surface is the completion of a smooth analytic surface
germ on a common neighborhood of all of $D$. This neighborhood
can depend on the embedding. The intersection matrix is unchanged.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{II:proof:lem:converge}
The ratio $\kappa=c/a$ still lies outside $\QQ_{>0}$, since
embeddings fix $\QQ$. Thus $|l-\kappa|\ge c_0l$ for $l\ge2$
with $c_0>0$ depending on the embedding and the component.
On a compact subchart of the axis, or on a fixed small circle
enclosing a missing point, the nonlinear coefficients after
division by $a$ are bounded exponentially in total degree.
This follows from the implicit function theorem for the fixed
algebraic inputs. Use a convergent series $R(y,W)$ of order
two with nonnegative coefficients dominating both nonlinear
terms there. In degree $l$ the derivative in \eqref{II:eq:rec}
costs at most $l$, canceled by the divisor. A coefficientwise
majorant is consequently obtained from
\[
 W=C_1\big(R(y,W)+(W+R(y,W))W/y\big)
\]
for a large fixed $C_1$ also bounding the linear cross term.
After putting $W=yV$ and dividing by $y$, the right side is
analytic and has zero constant and zero derivative in $V$ at
$(0,0)$. The implicit function theorem gives a convergent
majorant. At an omitted point, all coefficients are regular at
the center by the graph condition, which is preserved by base
change. The poles outside the center lie in a fixed finite set.
In fact all inputs are obtained by sums and products from
the fixed implicit equations after inversion of the constant
Jacobian, and the only varying denominators $l-\kappa$
are constants on the axis. Hence the
circle bounds hold on the whole disk by the maximum principle.
This proves bidisk convergence even at a node.

A finite collection of these disks and compact subcharts covers
the compact curve. On overlaps the equations agree as germs by
the identity of every finite restriction and separation in the
completed local ring. Shrink around the curve to obtain one
embedded smooth analytic germ. Finally the off-diagonal entries
count nodes, and the diagonal entries are degrees of the lines
given by the transverse cuts. These are unchanged under extension
of the ground field.
\end{proof}

The last lemma establishes convergence separately for each complex
embedding. The proof of the estimates at finite places will require
a different control on the product of the recursion divisors.

\section{Torsion on the individual components}\label{II:sec:heights}
\currentsection{Torsion on the individual components}

Fix the surface, curves, sections and field of
\sect{II:sec:data}. We prove the assertion about the last term of
\eqref{II:eq:jacseq} before turning to the kernel.

\begin{samepage}
\begin{theorem}[Componentwise torsion]\leavevmode\label{II:thm:height}%
For every component $D_i$ of $D$, the degree-zero line bundle $\OO_S(Z)|_{D_i}$ is torsion in
$\Pic^0(D_i)$.
\end{theorem}
\end{samepage}

The proof compares two estimates for the zeros of a leading coefficient. By choosing its
coefficients suitably, we can make a polynomial of degree at most $m$ in three independent
functions vanish to order $j\ge c m^2$ along a chosen component, with $c>0$ independent of
$m$. Its leading term, after removing the forced vanishing on the other components, has only
$O(m)$ zeros. A nontorsion normal line would give a quadratic lower bound in $j$ for the
canonical height of their sum in the Jacobian. The recursion \eqref{II:eq:rec} allows us to
choose the polynomial with a much smaller upper bound. It will be important that our upper
bound holds for the \emph{actual} order $j$, which may exceed the imposed order.

\subsection{Heights over a finitely generated field}\label{II:sub:heights-over-finitely-generated-field}
The fixed coefficients may be transcendental over $\QQ$.
For arithmetic heights and the Northcott finiteness theorem in
this setting see Moriwaki \cite[Theorem~A and \S4]{MoriHeight}.
Our elementary construction uses Gauss norms and integration
over a torus, as in the one-variable example of Chen and
Moriwaki \cite[\S3.2.5]{ChenMor}. We include a degree contribution
at the polynomial places and its compensating term at infinity.
We prove the product formula and finiteness for these specific
weights below.

Enlarge the field of
\sect{II:sec:data} to include the finitely many additional data chosen below. Write $K$
as a finite extension of
\[
                       K_0=\QQ(t_1,\ldots,t_e),
\]
where the $t_i$ are algebraically independent. Use the following absolute values on $K_0$.
\begin{enumerate}
\item For each rational prime take the Gauss extension of its usual absolute value.
\item On the torus $|t_i|=1$ take evaluation, integrating the logarithm against probability
Haar measure $\mu$.
\item For each nonconstant primitive irreducible $q\in\ZZ[t_1,\ldots,t_e]$ up to sign, use the
logarithmic absolute value
\[
       -(\deg q+\mathfrak m(q))\ord_q,\qquad
                         \mathfrak m(q)=\int\log|q(t)|\,\dd\mu(t).
\]
\item Use the total degree of the numerator minus that of the denominator as one further
logarithmic absolute value.
\end{enumerate}
For $e=0$ omit the last two items. Evaluation is injective outside a countable union of null
sets. For a nonzero integral polynomial the integral defining $\mathfrak m$ is finite and
nonnegative. Indeed integration in the last variable bounds it below by the integral for the
leading coefficient, by the one-variable Mahler measure formula. The coefficient sum gives an
upper bound, justifying induction and successive integrations. The product formula follows by
testing rational constants and primitive irreducibles. The extra degree terms cancel.

Over finite extensions average over the embeddings in an algebraic closure of each completion,
or in $\CC$ above almost every torus evaluation. At the latter places the averages are
measurable by describing the embeddings through the roots of a separable polynomial away from
its discriminant. The root bound applied also to inverses gives integrability. These averages
are compatible with further extension and satisfy the product formula by the norm. Define
$h([x_0:\cdots:x_b])$ by summing and integrating $\log\max_i|x_i|$ and put $h(x)=h([1:x])$.
The product formula gives well-defined nonnegative heights.

\begin{samepage}
\begin{lemma}[Basic height bounds]\leavevmode\label{II:lem:elemheight}%
The following assertions hold for this height.
\begin{enumerate}
\item A finite array of integral polynomials in $t$ of degree at most $B$ and individual
coefficient sums in absolute value at most $\exp B$ has joint affine height at most $2B$.
\item For a nonzero polynomial of degree $b$ in $u$ with joint projective coefficient height
$h_0$, the sum of the heights of its roots with multiplicities is at most $h_0+\log(b+1)$.
\item In any fixed finite extension of $K_0$ the elements of bounded height form a finite set.
\item On a smooth projective curve $C$ over $K$, for every fixed nonconstant function $u$ and
every fixed morphism $\phi$ to projective space,
\[
                 h(\phi(P))\le c\bigl(1+h(u(P))\bigr)
                         \qquad(P\in C(\overline K)).
\]
\end{enumerate}
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{II:proof:lem:elemheight}
In (i) only the degree place and the torus can give positive contributions. For (ii) use
multiplicativity of the Gauss norm at non-Archimedean places and the one-variable Mahler
measure formula at infinity, bounding the Mahler measure by the coefficient sum. The leading
coefficient cancels by the product formula. Explicitly, for roots
$\alpha_j$ of $a_b\prod_j(u-\alpha_j)$ the local expression is
$\log|a_b|+\sum_j\log^+|\alpha_j|$. It equals the logarithmic
Gauss norm at finite places and is at most the logarithm of the
largest coefficient modulus plus $\log(b+1)$ at complex places.

For (iii) represent an element of $K_0$ by relatively prime integral polynomials $p,q$ of
joint content one. Its height is
\[
               \max(\deg p,\deg q)+\int\log\max(|p|,|q|)\,\dd\mu .
\]
For nonzero $p,q$ the integral bounds both logarithmic Mahler measures from above. Each
nonzero coefficient of an integral polynomial of degree $b$ has logarithmic absolute value at
most its logarithmic Mahler measure plus $eb\log2$, by the one-variable coefficient bound and
successive integration. Hence the degrees and coefficients are bounded. In a fixed finite
extension the coefficients of the minimal polynomial have bounded height by the elementary
symmetric functions of the conjugates. This reduces the assertion to $K_0$.

For (iv) each affine coordinate satisfies a fixed polynomial equation over $K(u)$. Use (ii)
and evaluation of the coefficients at $u(P)$ outside the finitely many exceptional points.
Increase the constant at those points, taking the projective height of infinity at poles.
\end{proof}

\begin{samepage}
\begin{lemma}[Quadratic height]\leavevmode\label{II:lem:canonical}%
Let $J$ be an abelian variety over $K$, embedded by a sufficiently high power of a symmetric
ample line bundle. There is a nonnegative quadratic height $\wh h=h+O(1)$ on $J(\overline K)$.
It is positive at each nontorsion point and satisfies
\begin{equation}\label{II:eq:cauchyheight}
           \wh h\left(\sum_{\nu=1}^b P_\nu\right)
                         \le b\sum_{\nu=1}^b\wh h(P_\nu).
\end{equation}
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{II:proof:lem:canonical}
We give the N\'eron--Tate construction for the preceding height.
A morphism given on a projective variety by homogeneous forms of
the same degree without common zeros multiplies heights by that
degree up to bounded error. For the upper bound use
evaluation. For the lower bound express powers of each homogeneous coordinate modulo the ideal
as combinations of the forms by the Nullstellensatz. At each place evaluate the identity for a
coordinate of largest modulus. The constants have finite total logarithmic contribution. The
same estimate for multidegrees follows using the Segre and Veronese embeddings.

Choose the embedding projectively normal, replacing a very ample
line by a sufficiently divisible power. Indeed a high Veronese
eliminates the finitely many degrees in which restriction from
ambient projective space need not be onto. Apply Serre
vanishing \cite[Tag~0B5U]{Stacks} to the coherent ideal of the
embedded variety on projective space with its ample twisting
sheaf. Surjectivity in the degrees divisible by the chosen
power then suffices by factoring each monomial into blocks.
By symmetry and the theorem of the cube
\cite[\S5, Corollaries~5.3--5.4]{Milne-AV}, doubling
pulls the embedding line back to its fourth power. Hence
\[
                   \wh h(P)=\lim_{r\to\infty}4^{-r}h([2^r]P)
\]
exists and differs from $h$ by a bounded amount. The Segre product of sum and difference on
$J\times J$ has bidegree $(2,2)$ by the same theorem. In fact
apply the three-map identity to the projections $p_1,p_2$ and
$-p_2$. For the symmetric embedding line $M$ it gives
\[
 (p_1+p_2)^*M\otimes(p_1-p_2)^*M
       \simeq p_1^*M^{\otimes2}\otimes p_2^*M^{\otimes2}.
\]
Projective normality on the two factors supplies the required
bihomogeneous representatives. Passing to the limit gives
\[
          \wh h(P+R)+\wh h(P-R)=2\wh h(P)+2\wh h(R).
\]
Polarization gives a positive semidefinite quadratic form on each finitely generated subgroup
tensored with $\QQ$. In particular $\wh h(nP)=n^2\wh h(P)$, and Cauchy--Schwarz gives
\eqref{II:eq:cauchyheight}. A nontorsion point of height zero would have infinitely many
multiples of bounded height over a single finite extension, contrary to
Lemma~\ref{II:lem:elemheight}(iii).
\end{proof}

\subsection{The order filtration and the lower bound}\label{II:sub:order-filtration-lower-bound}
Fix $C=D_i$. Use the sections of \sect{II:sec:surface}. The
degree-$m$ monomials span a space $V_m$ of dimension
$N_m=\binom{m+3}{3}$, also after restriction to the formal graph
along $C$. Indeed division by $s_0^m$ turns any dependence
into a polynomial relation among the three ratios.

\begin{samepage}
\begin{lemma}[Orders along the null cycle]\leavevmode\label{II:lem:orders}%
For $0\ne P\in V_m$ let $v_l$ be the order of $P|_S$ along $D_l$ and put $j=v_i$. Uniformly in
$m,j$ and $P$ one has
\begin{equation}\label{II:eq:orders}
                        v_l=(j/z_i)z_l+O(m).
\end{equation}
Each successive order of vanishing along $C$ imposes at most $c_1m$ independent linear
conditions on $V_m$.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{II:proof:lem:orders}
After removing the boundary components the residual divisor meets every $D_l$ nonnegatively.
Thus $Q_S v\le m b$ coordinatewise, where $b_l=B\cdot D_l$. Since $z^{\mathsf t}Q_S=0$ and $z$
is strictly positive, every entry of $Q_Sv$ is $O(m)$ in absolute value. Invert $Q_S$ on the
orthogonal complement of its kernel and use $v_i=j$ to get \eqref{II:eq:orders}.

On the space of sections of order at least $j$ the lower bounds on the other orders are
\[
       b_l(j)=\max(0,\lfloor jz_l/z_i\rfloor-c_0m)\quad(l\ne i),
             \qquad b_i(j)=j
\]
for a fixed sufficiently large integer $c_0$. Divide by the indicated divisor and restrict to
$C$. The quotient by the space of order at least $j+1$ injects into the sections of
\begin{equation}\label{II:eq:leading}
         M_{mj}=\left(B^m\otimes\OO_S\Bigl(-\sum_l b_l(j)D_l\Bigr)\right)\Big|_C .
\end{equation}
The degree of this line is $O(m)$ since $Q_Sz=0$. The assertion follows from the elementary
bound on the dimension of sections of a line bundle on a smooth curve.
\end{proof}

Let $E_\nu$ denote the chosen ambient cut for $C$. All the lines in \eqref{II:eq:leading} are
formed from a fixed finite list over $K$. In fact, for any integral coefficients $a_l$ one has
\begin{equation}\label{II:eq:normalcut}
 \OO_S\Bigl(\sum_l a_lD_l\Bigr)\Big|_C
   =\OO_Y(a_i E_\nu)|_C\otimes
       \OO_C\Bigl(\sum_{l\ne i}a_l(D_l\cap C)\Bigr).
\end{equation}
The factor with index $i$ follows from $\OO_S(D_i)|_C
=\OO_Y(E_\nu)|_C$. Each other $D_l$ contributes the reduced
divisor of the nodes it shares with $C$. In particular no
exceptionality of an ambient cut is required.

Choose a base point $P_0\in C(K)$ after finite extension.
As $C$ is smooth, projective and geometrically integral, the
Jacobian and the Abel map over $K$ of \cite[III, \S\S1--2, 4]{Milne-AV}
apply. Write $[M]$ for the class of $M(-(\deg M)P_0)$. For the
divisor of a nonzero section this identifies $[M]$ with the
sum of the images of its zeros under $P\mapsto[P-P_0]$,
counted with multiplicities. Put $U=\OO_S(Z)|_C$. Suppose $U$ is nontorsion. Then
$[M_{mj}]$ differs from $-\lfloor j/z_i\rfloor[U]$ by a combination of fixed points with
coefficients $O(m+1)$. By Lemma~\ref{II:lem:canonical}, the triangle inequality for $\sqrt{\wh
h}$ and positivity for $[U]$ give
\[
                \wh h([M_{mj}])\ge c_3j^2 \qquad(j\ge c_2m)
\]
for suitable positive constants. If the leading section is defined over $K$, denote its zeros
with multiplicity by $P_1,\ldots,P_b$. We have $b=O(m)$. Apply \eqref{II:eq:cauchyheight} to
their Abel images and Lemma~\ref{II:lem:elemheight}(iv) to the Abel map. For any fixed
nonconstant rational function $u$ on $C$ we obtain
\begin{equation}\label{II:eq:heightlow}
              c_3j^2\le c_4m\left(m+\sum_{\nu=1}^b h(u(P_\nu))\right).
\end{equation}
If $b=0$, the class of the leading line is zero, which is already impossible for $j\ge c_2m$.

\subsection{The transverse equation over the function field}\label{II:sub:transverse-equation-over-function-field}
Use the algebraic projection in \sect{II:sec:recur}, writing $u$ for
the restriction of its axis coordinate, a nonconstant rational
function on $C$. At the
generic point of $C$, on the generic fiber over $K(u)$, use transverse parameters $x,y$ and
coefficient field $K(C)$. The completed ring is $K(C)[[x,y]]$. Indeed one can start with an
\'etale chart $(u,x,y)$ and the separable closed point of the generic fiber given by $C$. The
remaining coordinates are obtained from polynomial equations with invertible Jacobian at the
constant solution. Include reciprocals of units by adjoining one variable for each inverse.
This describes expansions of all needed algebraic functions by implicit power series.

The eigenvalues are distinct since $c/a\ne1$. Take the graph
direction to the $x$-axis and the other eigenline to the $y$-axis
by a linear change over $K(C)$. Divide the field by $a$ and
write $c$ now for the ratio of the two eigenvalues. The field is
\[
         (x+F(x,y))\partial_x+(cy+G(x,y))\partial_y ,
                    \qquad c\notin\QQ_{>0},
\]
with $F,G$ of order at least two. By hypothesis $c$ is a constant in $K$. In these coordinates \eqref{II:eq:rec} becomes
\begin{equation}\label{II:eq:arithrec}
       (n-c)f_n=[x^n]\{G(x,f)-F(x,f)f'\},\qquad
                   y=f(x)=\sum_{n\ge2}f_nx^n .
\end{equation}
By uniqueness and Lemma~\ref{II:lem:converge} this is the
analytic graph on a nonempty open subset of $C$. Thus this algebraic computation measures its actual orders and leading
coefficients. No analytic straightening has entered the arithmetic data.

\begin{samepage}
\begin{lemma}[Expansion bound]\leavevmode\label{II:lem:expansion}%
Fix a basis of $K(C)$ over $\QQ(t_1,\ldots,t_e,u)$ and use the sum of absolute values of
coefficients as the norm $\|\cdot\|_1$ on integral polynomials. For $J\ge m\ge1$, expand all
degree-$m$ monomials in the frame $s_0^m$ on the graph \eqref{II:eq:arithrec} through order $J$.
The coordinates of all these coefficients have a common nonzero denominator in $\ZZ[t,u]$. For
the integral numerators and this denominator both the degrees and $\log\max(1,\|\cdot\|_1)$
are
\[
                             O\bigl(J\log^2(J+2)\bigr).
\]
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{II:proof:lem:expansion}
Choose a fixed common denominator for the multiplication table of the basis and the finite
list of constants in the implicit equations. Subtract the constant solutions and invert the
constant Jacobian. The resulting equations have the form
\[
           w=L(x,y)+P(x,y,w)
\]
with $L$ linear and $P$ polynomial starting in degree two. A coefficient of degree $l$ is a
sum over ordered rooted trees with $l$ leaves and at most $l-1$ internal vertices, each
internal vertex having at least two inputs. The finite choices of coefficients at the vertices
give at most exponentially many terms in $l$, each with $O(l)$ fixed factors. A linear change
of variables preserves these bounds.

Assign weight $n-1$ to $f_n$ in \eqref{II:eq:arithrec}. A monomial $x^a y^b$ of $G$ uses children
whose weights sum to $n-1-(a+b-1)$. For $Ff'$ the same identity holds with the differentiated
factor counted as a child of its original weight. Indeed
$n=a+\sum_{\nu=1}^b n_\nu+n_0-1$ in this case, so
$\sum_{\nu=0}^b(n_\nu-1)=n-a-b$. Thus each recursion vertex consumes at least
one unit of weight and its input coefficient has degree one more than the weight consumed. It
contributes one divisor $n-c$ and possibly a derivative factor at most $J+1$. The total number
of vertices and the sum of the degrees of input coefficients are $O(J)$ in each term.

For a product of $m$ coordinate series evaluated on $f$, the roots corresponding to
substituted $f_n$ have total weight at most $J$. The other series use total degree at most $J$
and at most $m$ constant terms. Each expanded monomial therefore uses $O(J)$ fixed factors in
addition to the divisors $n-c$. There are at most $\exp(O(J\log(J+2)))$ terms. Indeed one can
record the ordered forest by listing its vertices, edges and input slots, altogether $O(J)$
entries, with a bounded number of integers at most $J+1$ and a fixed finite choice at each
entry.

The key point for a \emph{common} denominator is that the weight decreases strictly along a
recursion edge. The subtrees rooted at vertices of weight $n-1$ are pairwise
disjoint. Each accounts for $n-1$ units of weight, by adding
the identities at all its vertices. Their number is at most
$J/(n-1)$. Thus a divisor associated to a large label can
appear only a few times. The product of denominators can
be chosen before any particular monomial is expanded. By inverting the fixed-size multiplication matrix of $n-c$ by cofactors, write the
coordinates of $(n-c)^{-1}$ with common denominator $d_n$ and with degrees bounded
independently of $n$. The norms of the numerators and of $d_n$ are at most $(n+2)^{c_5}$.

Use a power of the fixed denominator with exponent a sufficiently large constant times $J$,
multiplied by
\[
                         \prod_{n=2}^J d_n^{\lfloor J/(n-1)\rfloor}.
\]
Supply the unused factors in each term. Multiplication in the basis costs only a fixed extra
denominator and a fixed expansion factor per operation. By submultiplicativity of the norm,
the cost of the variable divisors and their numerator entries is at most
\[
                  c_6\sum_{n=2}^J\frac{J\log(n+2)}{n-1}
                         =O\bigl(J\log^2(J+2)\bigr).
\]
Differentiations and the number of summands cost $O(J\log(J+2))$ in logarithmic norm. The same
bounds control the degrees.
\end{proof}

\subsection{An auxiliary section}\label{II:sub:auxiliary-section}

\begin{samepage}
\begin{lemma}[A small auxiliary section]\leavevmode\label{II:lem:aux}%
There is a fixed $\eps>0$ such that, for all sufficiently large $m$ and $J=\lfloor\eps
m^2\rfloor$, there is a nonzero $P\in V_m$ of order at least $J$ on $C$ whose coefficients in
the monomial basis belong to $\ZZ[t]$ and have degrees and logarithmic norms
$O(J\log^2(J+2))$.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{II:proof:lem:aux}
Impose vanishing through order $J-1$. Over $K$ the map to $K(C)^J$ has rank at most $c_1mJ$ by
Lemma~\ref{II:lem:orders}. The order bound applies after extension to $\CC$, and geometric
integrality makes $K(C)\otimes_K\CC\to\CC(C)$ injective.
Consequently the rank of this finite list of columns is
unchanged by extension of constants. The image over $K$ has
dimension at most $[K:K_0]c_1mJ$ as a $K_0$-space. Restricting
the unknown coefficients to $K_0$ only shrinks the image.

Clear the common denominator of Lemma~\ref{II:lem:expansion} and compare coefficients of $u$ in
the basis coordinates. This gives equations over $\QQ(t)$ with entries in $\ZZ[t]$ of degrees
and logarithmic norms bounded by
\[
                         B_0=\lceil c_7 J\log^2(J+2)\rceil .
\]
Keep a maximal independent subset of the original rows. Seek each unknown as an integral
polynomial in $t$ of total degree at most $B_0$. Comparing coefficients gives an integral
system with numbers of unknowns and equations respectively
\[
    n=N_m\binom{B_0+e}{e},\qquad
    r\le [K:K_0]c_1mJ\binom{2B_0+e}{e}.
\]
Choose $\eps$ small enough that $r\le n/2$ for large $m$. The entries have absolute value at
most $\exp B_0$. Vectors in $\{0,\ldots,M\}^n$ have at most $(2nM\exp B_0+1)^r$ images. Taking
$M=\lceil4n\exp B_0+3\rceil$ and subtracting two vectors with the same image gives a nonzero
solution of logarithmic size $O(B_0+\log(n+2))$. The number of coefficients per polynomial
costs only $O(\log(B_0+2))$ more in logarithmic norm.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{II:thm:height}]\leavevmode\phantomsection\label{II:proof:thm:height}
Take the section of Lemma~\ref{II:lem:aux}. Its actual order $j$ on $C$ is finite by the independence assumption.
Apply Lemma~\ref{II:lem:expansion} again with cutoff $j$ in place of $J$. Since $j\ge J$, the
bound for the multipliers is absorbed. Thus the nonzero coefficient $f_P\in K(C)$ of $x^j$ in
our chosen frame has coordinates with a common denominator and numerators of degrees and
logarithmic norms
\[
                             O\bigl(j\log^2(j+2)\bigr).
\]
Away from a fixed finite set of $C$, the zeros of $f_P$ are precisely the zeros of the leading
section of \eqref{II:eq:leading}, with multiplicities. There $x$ is a boundary equation on $S$,
$u$ is a coordinate on $C$, the frame is a unit and there are no other boundary components.

Multiply $f_P$ by the indicated common denominator and by a fixed nonzero polynomial in $u$
over $K_0$ making all basis elements regular over the finite $u$-line on its normalization in
$K(C)$. The norm of this element down to $K_0(u)$ is a nonzero polynomial in $u$. It is
obtained by a determinant of fixed size. Clearing the fixed denominators of the multiplication
table as well gives a polynomial in $\ZZ[t,u]$ with the same bounds. The norm has lost no zero
over finite $u$ through cancellation with a pole on another branch. Indeed its divisor is the
pushforward of the divisor of an element regular there. This remains true after extending the
constants to an algebraic closure and including all conjugate curves.

More explicitly, after extending constants the contribution at a
finite value $u_0$ is the sum of the orders at all points above
$u_0$. A local parameter with $u-u_0=t^e$ has norm of order one
in $u-u_0$, so a ramified point contributes its full order once.
Thus the roots count at least the indicated zeros on $C$ away
from the fixed exceptional set, with their multiplicities.
Lemma~\ref{II:lem:elemheight}(i),(ii), and the $O(m)$ zeros possible in the fixed exceptional
set, give
\[
             \sum_{\nu=1}^b h(u(P_\nu))=O\bigl(j\log^2(j+2)+m\bigr).
\]
If $U$ were nontorsion, \eqref{II:eq:heightlow} would imply
\[
                    j^2\le c_8m\bigl(m+j\log^2(j+2)\bigr).
\]
But $x/\log^2(x+2)$ is eventually increasing and its value at $\lfloor\eps m^2\rfloor$ divided
by $m$ tends to infinity. This contradiction proves the theorem.
\end{proof}

\begin{samepage}
\begin{corollary}\leavevmode\label{II:cor:simul}%
The monomials spanning $V_m$ remain independent on the formal graph after any embedding of the
field of definition into an algebraically closed field of characteristic zero. For every
sufficiently large $m$ a nonzero section of $V_m$ vanishes on every $D_l$ to order at least
$\eps' m^2$, for a fixed $\eps'>0$. This assertion also persists after such an embedding.
\end{corollary}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{II:proof:cor:simul}
Independence is detected by finitely many coefficients of the expansions. A nonzero minor can
be obtained by evaluating their rational functions at finitely many points of the
geometrically integral curve over the algebraic closure of $K$. Its nonvanishing is preserved
by extension of the given embedding. For the second assertion use Lemma~\ref{II:lem:aux} on $D_i$ and
\eqref{II:eq:orders} on all components. For example, take
$\eps'=\frac12\eps\min_l(z_l/z_i)$ and absorb the rounding and
the $O(m)$ loss for large $m$. The imposed vanishings are identities on finite neighborhoods defined over
$K$.
\end{proof}

Theorem~\ref{II:thm:height} concerns the Jacobians of the components. A line trivial on each
$D_i$ may still have nontrivial identifications around loops in the dual graph. On the
corresponding torus the height of a power grows only linearly, so we need a different
argument.

\section{Gluing around the nodes}\label{II:sec:gluing}
\currentsection{Gluing around the nodes}

\begin{samepage}
\begin{theorem}[Matching the frames]\leavevmode\label{II:thm:torsion}%
For some positive multiple $T=\sum_i a_iD_i$ of $Z$, the restriction $\OO_S(T)|_D$ is trivial
on the reduced curve $D$.
\end{theorem}
\end{samepage}

Choose first a multiple $T$ for which $\OO_S(-T)$ is trivial on each $D_i$, by
Theorem~\ref{II:thm:height}. Fix a nonvanishing section on each component. Comparing the two
sections in the common fiber at a node gives a nonzero scalar, inverted on reversing the
orientation. Products along loops give a character
\[
                  \chi\colon H_1(\Gamma,\ZZ)\longrightarrow K^*
\]
of the dual graph $\Gamma$ of $D$, after a finite enlargement of $K$. Indeed the sections may
be taken over such a field by flat base change on the proper
curves \cite[Tag~02KH]{Stacks}. The space of sections has
dimension one after extending scalars, and a nonzero
section of a degree-zero line on a smooth projective curve
has no zeros. Formula~\eqref{II:eq:normalcut} gives
the lines on the components, and near each node the two algebraic cut equations cut out
the axes on $S$. The fiber comparisons are therefore algebraic over the same field. A line on
a nodal curve is determined by its pullback to the normalization and its fiber identifications
at the nodes. It follows, for example by first matching frames along a spanning tree, that
Theorem~\ref{II:thm:torsion} is equivalent to finiteness of the image of $\chi$.

Suppose this image is infinite. One of a finite set of generators is not a root of unity. If
it is transcendental, include it in a transcendence basis and
send it to a transcendental complex number of modulus greater
than one. Complete to an algebraically independent tuple and
extend the embedding across the finite algebraic extension. For an algebraic generator, Kronecker's argument shows that
either an Archimedean conjugate or a finite place detects it.
Indeed an algebraic number of modulus one at all finite places
is an algebraic unit. If all
its conjugates also have complex modulus one, the minimal
polynomials of all its positive powers are monic integral, with
bounded degree and bounded coefficients by the elementary
symmetric functions. Only finitely many powers are then possible,
so the number is a root of unity. If a finite place detects
the generator, extend that place to $K$ by a Gauss valuation
on a transcendence basis over the number field followed by
finite extension. Only these extensions of finite places will
be needed in the proof. Work in the completed algebraic closure. Thus it suffices to exclude a
nonzero character $\log|\chi|$ at either kind of place.

\subsection{The two ends of a node}\label{II:sub:ends-node}
We begin with the same numerical calculation for both kinds of absolute value. The convergence
needed after change of field is proved below. Take local equations of $T$ inducing the
prescribed section of $\OO_S(-T)$ on each component. At a node $e$ joining $D_i=(y=0)$ to
$D_j=(x=0)$, one equation can serve both branches up to constants. Indeed the two required
units on the branches may be made to have equal value at the node. Given $u(x),v(y)$ with
$u(0)=v(0)$, extend by $u(x)v(y)/u(0)$ and absorb this unit in a coordinate by a local root.
This is valid in characteristic zero after shrinking and choosing a root of the constant.

With constants depending on the end of the edge the two levels are
\[
        s_i=-\log|c_{ie} x^{a_j}y^{a_i}|,\qquad s_j=s_i+b_{ij}.
\]
Thus $b_{ji}=-b_{ij}$ and some sum of the $b_{ij}$ around a loop is nonzero. Distinct edges
between the same vertices are counted separately. Cut out small coordinate disks on the
normalizations with fixed radii $r_x,r_y$ and set
\[
           l_i=-\log(|x|/r_x),\qquad l_j=-\log(|y|/r_y).
\]
For constants $B_{ie}$ with $B_{ie}-B_{je}=b_{ij}$ one has
\[
               U=a_j l_i+a_i l_j=s_i+B_{ie}=s_j+B_{je}.
\]
Given end levels $S_i,S_j$, write
\begin{equation}\label{II:eq:length}
           L_i=S_i+B_{ie},\quad L_j=S_j+B_{je},\quad
           d_{ij}=L_j-L_i=S_j-S_i-b_{ij}.
\end{equation}
In the $(l_i,U)$ plane the segment joining the two ends goes from $(0,L_i)$ to
$(L_j/a_j,L_j)$. Its slope from the first end is $a_jd_{ij}/L_j$. In the coordinates at the
other end the slope is $-a_i d_{ij}/L_i$. The length in each denominator is determined at the
\emph{arriving} end. The weighted sum is therefore
\begin{equation}\label{II:eq:strict}
        a_i a_j d_{ij}(1/L_j-1/L_i)
                    =-\frac{a_i a_jd_{ij}^2}{L_iL_j}.
\end{equation}
This strict term of second order is what detects the character.

\begin{samepage}
\begin{lemma}[Choice of levels]\leavevmode\label{II:lem:levels}%
Replace each vertex $i$ of $\Gamma$ by a finite connected metric graph $\Gamma_i$, possibly a
point. Give each vertex $v$ of $\Gamma_i$ weight $a_i$. Attach each node edge to the specified
vertices of its two graphs. Denote internal edge lengths by $\ell_{vw}>0$. In
\eqref{II:eq:length} use $S_v,S_w$ at the ends of a node edge, with $L_v,L_w$ computed for that
edge. If $\log|\chi|\ne0$, there is $\delta>0$ such that for every sufficiently large $s$ one
can choose $S_v=s+O(1)$ satisfying
\begin{equation}\label{II:eq:level}
       \sum_{\text{internal }vw}\frac{S_w-S_v}{\ell_{vw}}
          +\sum_{\text{nodes }vw}\frac{a_j d_{vw}}{L_w}
                    <-\frac{\delta}{s^2}\qquad(v\in\Gamma_i).
\end{equation}
In the second sum $w\in\Gamma_j$.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{II:proof:lem:levels}
Multiply the expression on the left by $a_i$. Seek
\[
               S_v=s+c_i+\frac{b_i+p_v}{s}+\frac{q_v}{s^2}.
\]
First solve on $\Gamma$ for $c_i$ so that
\begin{equation}\label{II:eq:d0}
          d^0_{ij}=c_j-c_i-b_{ij},\qquad
                         \sum_j a_ia_jd^0_{ij}=0
\end{equation}
at every vertex. This is a graph Laplace equation with symmetric positive weights and right
side of sum zero. Some $d^0_{ij}$ is nonzero by the loop hypothesis.

At order $s^{-1}$ the node contributions sum to zero on each $\Gamma_i$. Choose $p_v$ by its
internal Laplacian with weights $a_i/\ell_{vw}$ to cancel this coefficient at every vertex. By
\eqref{II:eq:strict} the total coefficient of $s^{-2}$ over all vertices is
\[
                     -\sum_e a_i a_j(d^0_{ij})^2<0 .
\]
Internal terms cancel, and this sum is independent of $b_i,q_v$. Varying the $b_i$ changes the
second-order sums on the $\Gamma_i$ by the original graph Laplacian. Distribute the negative
total in proportion to the numbers of vertices of the $\Gamma_i$. Finally choose the $q_v$ by
the internal Laplacians to distribute each negative sum equally among its vertices. The
remaining errors are $O(s^{-3})$, which proves \eqref{II:eq:level}.
\end{proof}

\begin{example}\leavevmode\label{II:ex:levels}
For two vertices of weight one joined by two edges with changes $b,0$ in the same orientation,
\eqref{II:eq:d0} gives $c_2-c_1=b/2$. The first differences are $-b/2,b/2$. Their sum vanishes,
but the second-order total is $-b^2/2$. The possibility of needing a finite place is
illustrated by $(3+4\ii)/5$, whose two complex conjugates have
modulus one. In $\QQ(\ii)$ this element is
$(2+\ii)/(2-\ii)$, so its orders at the two primes over $5$
are $1$ and $-1$.
\end{example}

\subsection{Convergence after a change of absolute value}\label{II:sub:convergence-after-change-absolute-value}

\begin{samepage}
\begin{lemma}[A common tube at each place]\leavevmode\label{II:lem:places}%
At any of the above places the formal graphs of $S$ converge near the marked points and on
compact parts of the normalizations away from the marked points, with a positive uniform
transverse radius on each such part. Their changes of charts agree. Here the markings can
include any fixed finite set and are enlarged to contain the exceptional points of the
algebraic charts.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{II:proof:lem:places}
At a complex embedding use Lemma~\ref{II:lem:converge}. The excluded positive
rational ratios remain excluded. The absence of poles of individual coefficients at the
omitted points is an algebraic statement about orders of rational functions. The finite
neighborhoods over $K$ give the same gluing identities to all orders, hence analytically. One
may also view the resulting graphs directly in the complex base change of their algebraic
ambient variety.

At a finite place the varying divisors in \eqref{II:eq:arithrec} require an estimate. First,
there exist $C,b>0$ with
\begin{equation}\label{II:eq:small}
                         |n-c|\ge C(n+1)^{-b},\qquad n\ge2.
\end{equation}
For algebraic $c$ this follows by a number field norm after clearing fixed denominators. In
general take the norm of $n-c$ to the rational function field in the chosen transcendence
basis over the number field. After clearing fixed denominators, at least one coefficient in
the basis variables is a nonzero polynomial in $n$ over the number field. Its absolute value
has the required lower bound for large $n$ by the same norm argument. The Gauss norm bounds
this coefficient from above and the remaining conjugates of $n-c$ are bounded above. Adjust
the constant at the finitely many other integers.

In a \emph{single term} of the expansion through order $J$ the total positive logarithmic cost
from all the $(n-c)^{-1}$ is $O(J)$ at this place. To see this, fix $h>0$ and mark the
vertices in the expansion forest of Lemma~\ref{II:lem:expansion} for which $-\log|n-c|\ge h$. The
weight $n-1$ at each such vertex is at least $C_1\exp(C_2h)$ by \eqref{II:eq:small}. Two distinct
selected labels differ by at least the same quantity, decreasing the positive constants as
necessary. Indeed their difference is a nonzero rational integer of absolute value at most
$\exp(-h)$ at the finite place.

Connect the selected vertices to their nearest selected ancestors. Each terminal vertex uses
at least the indicated weight. A vertex with just one selected child costs at least this much
more weight than its child since labels decrease strictly along each path. These costs are
disjoint by the weight rule in Lemma~\ref{II:lem:expansion}, and there are at most as many
branching vertices as terminal ones. The number selected is therefore $O(J\exp(-C_2h))$.
More explicitly, if $N_J(h)$ counts the marked vertices,
the identity
\[
 \sum_{\text{vertices}}\log^+\bigl|(n-c)^{-1}\bigr|
       =\int_0^\infty N_J(h)\,\dd h
       \le C_3J\int_0^\infty\exp(-C_2 h)\,\dd h
\]
proves the bound. The fixed factors are exponentially bounded and addition
uses the ultrametric inequality. Unlike the estimate of Lemma~\ref{II:lem:expansion}, this bound
need only hold term by term at one place.

Use an algebraic transverse chart over the function field of each component as in
\sect{II:sec:heights}. All the coefficients are regular away from a fixed finite set, since only
division by fixed functions and by the constants $n-c$ is required. On any compact part
avoiding the set their norms grow at most exponentially by the preceding argument. This gives
a tube of uniform positive radius.

At an omitted point use algebraic local parameters with distinguished axis $y=w=0$ and axis
coordinate $x$. At a node the other axis is $x=w=0$. Project so the sheet is a graph
$w=f(x,y)$. Its coefficients in $y$ are meromorphic at the point and regular there by the
order calculation for the original complex graph. Subtract the linear slope in $y$ using the
eigenline and divide the transverse field by the nonzero eigenvalue on it. The triangular
linear term $bw$ in \eqref{II:eq:rec} adds a binary vertex from $bff'$ with no weight
consumption. The number of such vertices is bounded by the number of terminal vertices.
Weights still decrease strictly along any path, so the argument with selected vertices is
unchanged.

Compute now on a small fixed circle $|x|=r$ with its Gauss norm and all the fixed inputs
regular on an annulus about it. The implicit equations for the algebraic coordinates are
uniform on this annulus. After inversion of the constant
Jacobian their coefficients have bounded Gauss norm.
In the expansion of Lemma~\ref{II:lem:expansion} each term of
degree $l$ uses $O(l)$ factors with this bound, so even
before the recursion the coefficients grow at most exponentially. The coefficient of $y^n$ is regular on the whole disk after
choosing $r$ to exclude the other points of the fixed exceptional set. Its norm is at most
$C^{n+1}$ by the circle estimate. This proves convergence on a bidisk, including at the node.
Taylor coefficients on the two strips at a node are defined over the common field after finite
extension. They agree by the original complex identities. This also proves agreement of the
changes of charts.
\end{proof}

\subsection{The argument at a finite place}\label{II:sub:argument-finite-place}
Assume first that $\log|\chi|$ is nonzero at a finite place. We use the semistable vertex set
theorem and the slope formula for non-Archimedean curves
\cite[Theorems~4.22 and~5.15]{BPR}. Our ground field is the
completed algebraic closure at a nontrivial rank-one absolute
value extending a finite place of a number field. It is complete
and algebraically closed by \cite[Theorem~1.1]{Conrad}, applied
to the completion for that absolute value. The curves to which we apply these
theorems are smooth, geometrically connected normalizations with
a finite set of marked points removed. We give the details of
the functions on their skeleta. In particular we will apply the
slope formula to rational functions, one coefficient at a time.

On each normalization take a transverse coordinate $w$ in the generic chart, now denoting by
$w$ the parameter \emph{on} the sheet normal to the curve. The chosen equation of $T$ has
leading term $gw^{a_i}$ for a nonzero rational function $g$ on $D_i$. Mark the exceptional
points of the chart, the node preimages, the zeros of $s_0$, and the zeros and poles of $g$.
Add markings if necessary to have at least three. Take a semistable skeleton and truncate the
infinite rays at small fixed coordinate circles, inserting vertices at the cuts. These are the
internal graphs $\Gamma_i$ of Lemma~\ref{II:lem:levels}. The two cuts of each node are joined by
its node edge.

On an annulus of parameter $z$ the length is change in $-\log|z|$, and points of its central
segment are Gauss norms at intermediate radii. Retain a collar on both sides of each cut, free
of fixed poles or ramification points of the axis charts. The cut radii can be chosen in the value group, so the cut
points have type two. The refinements here and below are
legitimate by \cite[Proposition~3.13(1)--(3)]{BPR}. In particular
one can retain the original vertices on puncturing the curve
at finitely many additional points. The levels may be arbitrary real numbers since Gauss norms are defined at every
positive real radius.

Expand a nonzero section $P\in V_m$ in the generic chart as $P/s_0^m=\sum_n f_nw^n$. For a
point $q$ of the truncated graph define its logarithmic Gauss norm at level $s_i$ by
\begin{equation}\label{II:eq:gauss}
        F(q,s_i)=\max_n\left\{\log|f_n(q)|
                   -\frac n{a_i}\bigl(s_i+\log|g(q)|\bigr)\right\}.
\end{equation}
Only finitely many terms can be active locally for large
levels by Lemma~\ref{II:lem:places}. Indeed on a closed subinterval
of levels above the convergence threshold the tail tends
uniformly to $-\infty$ in logarithmic norm. At every graph
point a fixed nonzero rational coefficient has finite logarithm. The threshold for
the level can be fixed independently of $m,P$ because the finitely many ratios $s_l/s_0$
converge on a common tube over this compact graph. The value is finite by
Corollary~\ref{II:cor:simul}. Each term is jointly convex in length and level on an internal
edge. Indeed $\log|g|$ is affine and $\log|f_n|$ is convex by its Laurent expansion without
poles on the open annulus.

\begin{samepage}
\begin{lemma}[Slopes at the cuts]\leavevmode\label{II:lem:cuts}%
For a fixed $P$, perturb the levels within the strict inequalities of Lemma~\ref{II:lem:levels}
so that at every vertex there is a unique maximizing transverse exponent $n$ in
\eqref{II:eq:gauss}. Use the outgoing slopes $\tau$ of that term at fixed level on the internal
edges. On each outgoing node edge one can choose a supporting affine function in $(l_i,s_i)$
with derivatives $(\tau,-n/a_i)$, valid up to the opposite cut. At every vertex the sum of
these outgoing slopes satisfies
\begin{equation}\label{II:eq:slopes}
                              \sum\tau\ge -Cm
\end{equation}
for a constant independent of $m,P$ and of the active exponent.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{II:proof:lem:cuts}
The slope formula in \cite[Theorem~5.15]{BPR} uses $-\log|f|$.
We use $\log|f|$ in \eqref{II:eq:gauss}, so the outgoing slope
towards a simple zero is $-1$. At a vertex other than a cut,
harmonicity gives sum zero over all directions for each of
$\log|f_n|$ and $\log|g|$. To apply \cite[Theorem~5.15]{BPR}
one may delete all their zeros and poles and refine the skeleton.
This does not change the outgoing slopes on the original edges.
In a direction off the original skeleton the open disk contains no
marked point. With the sign $\log|f_n|$ the outgoing slope
toward that disk is the number of poles minus the number
of zeros there, counted with multiplicities. This follows
also by summing the slope formula on the added finite tree
up to the rays to the zeros and poles. There are no poles,
and for $g$ there are neither zeros nor poles. Removing these directions proves the bound at such vertices.

At a cut the orders of poles in the generic chart can grow with $n$. We first show that
\eqref{II:eq:gauss} equals the norm computed in the regular bidisk of Lemma~\ref{II:lem:places}. On
a closed subannulus about the cut let $z$ be a tangential parameter kept constant transversely
in the generic chart. In the bidisk take parameters $\wt z,v$ with $\wt z|_{D_i}=z$ and $v$
transverse. The change of coordinates has the form
\[
                \wt z=z+O(w),\qquad v=d(z)w+O(w^2)
\]
with $d$ invertible on the annulus. These expansions and their inverses converge uniformly on
a smaller closed collar for some positive transverse radius. In fact the axis coordinate $u$
of \sect{II:sec:heights} is unramified there. Solving $u|_{D_i}(z)=u_{\rm ambient}$ with
prescribed initial value lifts $z$ by implicit equations with invertible Jacobian. The
estimates for the implicit series and Lemma~\ref{II:lem:places} give uniform convergence.

Write $\|\cdot\|_R$ for the axis Gauss norm at $|z|=R$. The leading frames $gw^{a_i}$ and $\wt
g v^{a_i}$ satisfy $g=\wt g d^{a_i}$. The corresponding radii therefore obey
\[
          \wt r=\|d\|_R r,\qquad r^{a_i}\|g\|_R=\exp(-s_i).
\]
For large levels the correction to $z$ has norm less than $R$, and that to $dw$ has norm less
than $\wt r$, uniformly on the collar. Substitution cannot increase the corresponding Gauss
norm. Check this first for $\wt z^b v^c$, allowing $b<0$ by a geometric series, then pass to
convergent series. Inverse substitution gives equality. The threshold involves only the
coordinate changes.

At a cut other than a node use a regular local transverse parameter so the leading frame is a
unit of constant norm on the disk. The numerator of $P/s_0^m$ in a local frame is regular on
the bidisk. On the collar, for sufficiently large levels independent of $m,P$, the denominator
has the norm of $s_0(z,0)^m$. If the order of $s_0(z,0)$ at the center is $b$, the resulting
logarithmic norm at fixed transverse radius is a maximum of affine functions of $-\log|z|$ of
slopes $bm-p$ with $p\ge0$. Thus the outgoing slope on the internal edge back from the cut is
at least $-bm$. The sign is reversed on this edge because its
outgoing direction goes toward smaller $-\log|z|$. The bound
depends on the order of the fixed section $s_0$ alone.

At a node $s_0$ is a unit and the logarithmic norm is the maximum for monomials $c_{pq}x^py^q$
on the entire bidisk. Their derivatives in $(l_i,s_i)$ are
\[
                       -p+qa_j/a_i,\qquad -q/a_i ,
\]
since $\log|x|=\log r_x-l_i$ and $\log|y|=\log r_y-(s_i+B_{ie}-a_j l_i)/a_i$. A maximizing
monomial gives a supporting plane valid throughout the node region and a little way back into
the starting collar. Its slope into the node and the outgoing slope back on the internal edge
therefore sum to at least zero.

Finally, avoid ties of distinct transverse exponents at each vertex in both sets of charts.
This excludes only countably many levels and is compatible with \eqref{II:eq:level}, reducing
$\delta$ if necessary. Equality of norms on an interval of levels gives equality of their
level derivatives there, so the unique maximizing transverse exponents agree. Local finiteness
keeps this exponent active near the cut. Ties between tangential powers of the same transverse
exponent allow any of the corresponding supporting planes. This proves the lemma.
\end{proof}

\begin{samepage}
\begin{proposition}[Finite places]\leavevmode\label{II:prop:finite}%
The character $\log|\chi|$ is zero at the indicated finite places.
\end{proposition}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{II:proof:prop:finite}
Otherwise fix $s$ sufficiently large for \eqref{II:eq:level} and all chart comparisons. For
arbitrarily large $m$ take $P$ as in Corollary~\ref{II:cor:simul}. Use the perturbed levels of
Lemma~\ref{II:lem:cuts} and choose $v\in\Gamma_i$ maximizing $F(v,S_v)$ among all vertices. Its
active transverse exponent is $n\ge\eps'm^2$. For an internal edge of length $\ell_{vw}$
convexity gives
\[
    0\ge F(w,S_w)-F(v,S_v)
              \ge-\frac n{a_i}(S_w-S_v)+\ell_{vw}\tau .
\]
For a node edge the opposite cut in the starting coordinates has $s_i=S_v+d_{vw}$ and
$l_i=L_w/a_j$. The supporting plane gives
\[
    0\ge F(w,S_w)-F(v,S_v)
              \ge-\frac n{a_i}d_{vw}+\frac{L_w}{a_j}\tau .
\]
Add the resulting upper bounds on the slopes and use \eqref{II:eq:level} and \eqref{II:eq:slopes}.
We obtain
\[
                       -Cm\le\sum\tau\le-\frac{n\delta}{a_i s^2},
\]
impossible as $m$ tends to infinity with $s$ fixed. In this
order of choices the perturbations can depend on the section,
but both the chart threshold and the margin $\delta/(2s^2)$
before relabeling $\delta$ are independent of it.
\end{proof}

\subsection{A dimension bound at a complex place}\label{II:sub:dimension-bound-complex-place}
We now work at an arbitrary complex embedding. The strict term in
\eqref{II:eq:strict} will yield pseudoconcavity. The obstruction to
such a boundary is a local section estimate in the spirit of
Andreotti \cite{And}. Our sign convention for
strict pseudoconcavity is that a defining function negative on the inside has negative Levi
form on the complex tangent line.

\begin{samepage}
\begin{lemma}[A two-dimensional section bound]\leavevmode\label{II:lem:concave}%
Let $\Omega$ be a connected relatively compact domain with smooth strictly pseudoconcave
boundary in a smooth complex surface. Fix a neighborhood $W$ of $\overline\Omega$ and a
holomorphic line bundle $B$ on $W$. The image of $H^0(W,B^m)$ on $\Omega$ has dimension
$O(m^2)$.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{II:proof:lem:concave}
Use a smooth metric and let $M$ be the supremum norm of a section on $\overline\Omega$. Its
norm on a fixed slightly larger neighborhood is at most $C^m M$. To see this at a boundary
point, take a disk in the complex tangent direction and cancel the pure quadratic term of a
defining function by a quadratic displacement in the normal direction. The remaining quadratic
term is a strictly negative multiple of the absolute square of the disk coordinate. A small
circle on that disk is strictly inside. Translate the disk to cover a neighborhood of the
point, apply the maximum principle in a local frame, and use compactness of the boundary.

Cover $\overline\Omega$ by finitely many concentric half-balls of coordinate balls in this
larger neighborhood. A section vanishing to order $b$ at every center has supremum at most
$C_1^m 2^{-b}M$ by Schwarz's lemma on radial lines and comparison of frames. Taking $b>C_2m$
with $C_2$ large shows that jets at those centers determine the restriction. Their total
dimension is $O(m^2)$.
\end{proof}

On the surface germ at a complex embedding the restrictions of the sections of $V_m$ have
dimension $\binom{m+3}{3}$ by Corollary~\ref{II:cor:simul}. They exist on a common neighborhood
of $D$. Thus arbitrarily small neighborhoods of $D$ with smooth strictly pseudoconcave
boundary are impossible.

\subsection{A strictly pseudoconcave neighborhood from a nonzero character}\label{II:sub:strictly-pseudoconcave-neighborhood-nonzero-character}

\begin{samepage}
\begin{proposition}[Complex embeddings]\leavevmode\label{II:prop:arch}%
At every complex embedding one has $\log|\chi|=0$.
\end{proposition}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{II:proof:prop:arch}
Suppose the contrary. We construct the forbidden neighborhoods. Here the strict term
in \eqref{II:eq:strict} will give room to join the defining functions on the two sides of each node.

\smallskip\noindent
\emph{Functions on the punctured components.}
On the punctured normalization of $D_i$ seek the boundary level in the form
\[
                   S_i=s+c_i+f_i/s+g_i/s^2 .
\]
Choose $c_i$ as in \eqref{II:eq:d0}. Since $\sum_e a_j d^0_{ij}=0$ at $i$, the Green function on
the compact normalization gives a real harmonic function away from the punctures with
expansions
\[
              f_i=A_{ie}+p_{ie}l_i+O(\ee^{-l_i}),\qquad
                          p_{ie}=a_j d^0_{ij}.
\]
The remainder satisfies the same estimate for every fixed number of cylindrical derivatives.
Each $f_i$ is determined up to an additive constant. Define
\begin{equation}\label{II:eq:q0}
           q^0_{ie}=a_j\bigl(A_{je}-A_{ie}
                              -d^0_{ij}(c_j+B_{je})\bigr).
\end{equation}
These are the second-order coefficients in the slopes of the segments of \eqref{II:eq:length}
with virtual end levels $s+c_i+A_{ie}/s$. Summing over the ends gives
\[
           \sum_{i,e}a_i q^0_{ie}=-\sum_e a_ia_j(d^0_{ij})^2<0.
\]
Changing the additive constants of $f_i$ changes the weighted sums on the components by the
graph Laplacian. Choose them to make each sum negative. Now take $q_{ie}>q^0_{ie}$
sufficiently close to retain $\sum_e q_{ie}<0$ for every $i$.

There is a strictly superharmonic function on the punctured normalization with
\[
                         g_i=G_{ie}+q_{ie}l_i+O(\ee^{-l_i}).
\]
Indeed, with Laplacian $\partial_x^2+\partial_y^2$ in conformal coordinates, prescribe point
masses $-2\pi q_{ie}$ at the punctures and add a smooth strictly negative density whose
integral cancels their sum. Solve the Poisson equation on the compact normalization. After
subtraction of the logarithms the remainders are smooth in disk coordinates.

\smallskip\noindent
\emph{Joining the two ends.}
Put $R=C_0\log s$ with $C_0$ large. Use the functions on the punctured components up to
$l_i=R+2$. In the bidisk at $e$ write $U=a_j l_i+a_i l_j$ as before. The radial part of the
target $S_i+B_{ie}$ is
\[
      H_{ie}(l)=s+c_i+B_{ie}+\frac{A_{ie}+p_{ie}l}{s}
                                   +\frac{G_{ie}+q_{ie}l}{s^2}.
\]
Join the points given by $l_i=R,\ U=H_{ie}(R)$ and $l_j=R,\ U=H_{je}(R)$. Their abscissas in
the $(l_i,U)$ plane are $R$ and $M=(H_{je}(R)-a_iR)/a_j$. The chord has slope
\begin{equation}\label{II:eq:chord}
      \frac{H_{je}(R)-H_{ie}(R)}{M-R}
       =\frac{p_{ie}}s+\frac{q^0_{ie}}{s^2}
                           +O\bigl((1+R)^2/s^3\bigr).
\end{equation}
In fact the numerator has leading term $d^0_{ij}$ and next coefficient
$A_{je}-A_{ie}-(a_i+a_j)d^0_{ij}R$. The denominator is
\[
       \frac1{a_j}\bigl(s+c_j+B_{je}-(a_i+a_j)R+O((1+R)/s)\bigr).
\]
The terms in $R$ cancel in the second coefficient, giving \eqref{II:eq:q0}. At the other end, exchange $i,j$ and use $d^0_{ji}=-d^0_{ij}$.
The sign in the second-order sum would be lost if one used
the departure level in place of the arrival level.

Add to the chord the function
\[
                         \frac{\eps}{s^3}(l_i-R)(M-l_i)
\]
with fixed small $\eps>0$, extending the formula slightly past the endpoints. The graph
$U=h(l_i)$ is strictly concave. It stays strictly concave as a function of $l_j$. Indeed
$l_j=(h(l_i)-a_j l_i)/a_i$ has derivative negative and bounded away from zero, and the second
derivative of $U$ in $l_j$ has the same sign as $h''$. At each end the derivative into the
joining region in its own coordinate is smaller than $H_{ie}'$ by at least $\delta_0/s^2$ on
$|l_i-R|\le1$ for some $\delta_0>0$. This follows from $q_{ie}>q^0_{ie}$ and \eqref{II:eq:chord},
since the correction changes the two slopes by at most $C\eps/s^2$.

The true target $S_i+B_{ie}$ differs from $H_{ie}$ by $o(s^{-2})$ on this strip. Join it to
the concave graph by a smooth minimum of the two targets. Use a concave nondecreasing function
of the two arguments, equal to the minimum for differences of size at least $\delta_0/(3s^2)$
and with partial derivatives summing to one. Such a function is obtained by smoothing the
absolute value in the formula for the minimum. By the slope inequality and equality of the
radial levels at $R$, this gives the component target near $R-1$ and the joining graph near
$R+1$. Both targets are strictly superharmonic in the punctured disk coordinate, so their
smooth minimum is also. Make this construction separately at both ends in their respective
coordinates.

The interior is the side $U$ greater than the target. The two descriptions give the same side
by strict monotonicity in the other variable. The defining function, target minus $U$, has
strictly negative Levi form on the complex tangent line since $U$ is pluriharmonic off the
axes and the derivative in the other variable is nonzero.

\smallskip\noindent
\emph{Closing the neighborhood.}
On the fixed compact remainder of each component use the target $S_i$ and local equations of
$T$ inducing the chosen frame. Extend $S_i$ by local projection onto the axis and patch the
defining functions by a partition of unity, keeping the bidisk formula near the node disks. In
a fixed chart $(z,w)$ with axis $w=0$ the result is
\[
                     S_i(z)+\log|t_i|+O(|w|),
\]
where $t_i$ is one such holomorphic equation of $T$. Indeed differences of the logarithms,
after cancellation of their common singularity, vanish along the axis. The same is true of
differences of the extensions of the target. The error remains $O(|w|)$ after up to two
derivatives using $\partial_z,\partial_{\bar z},w\partial_w,\bar w\partial_{\bar w}$,
uniformly in $s$. On the boundary $|w|$ is exponentially small and the logarithmic normal
derivative is bounded away from zero. The strict superharmonicity on this compact part has
margin at least $c/s^2$. Thus the Levi form is strictly negative on the complex tangent.

These pieces enclose a relatively compact neighborhood of $D$ for large $s$. On the fixed
parts this follows by monotonicity in the logarithmic normal radius. In each node bidisk the
graphs join the cuts and separate the side containing the axes from the outside. The boundary
approaches $D$ since $a_j l_i+a_i l_j=s+O(1)$ in the joining region. Taking the connected
component containing $D$ gives the contradiction to Lemma~\ref{II:lem:concave}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{II:thm:torsion}]\leavevmode\phantomsection\label{II:proof:thm:torsion}
Propositions~\ref{II:prop:finite} and~\ref{II:prop:arch} exclude every absolute value that could
detect a nontorsion generator of the image of $\chi$. The image is finite. Replacing $T$ by a
multiple killing it gives a trivialization on $D$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{II:thm:main}]\leavevmode\phantomsection\label{II:proof:thm:main}
Let $h$ kill the finitely many component classes supplied by
Theorem~\ref{II:thm:height}. For $T=hZ$ take the exponent $r$ of the
finite image of its gluing character, as obtained in
Theorem~\ref{II:thm:torsion}. Choose the frames for $rT$ successively
along a spanning tree. Every remaining edge closes a loop with
product one, so the frames glue to a nowhere vanishing section of
$\OO_S(-rhZ)|_D$. Dualize.
\end{proof}

\section{An example and a comparison}\label{II:sec:example}
\currentsection{An example and a comparison}

\begin{example}[Prescribed order and a dense graph]\leavevmode\label{II:ex:order}
Fix an integer $d\ge2$, an elliptic curve $A$ over a number
field and a point $P$ of order $d$. Enlarge the number field to
contain the coordinates of $P$ and a primitive $d$-th root of
unity $\zeta$. The transformation
\[
  (u,t,w)\longmapsto (u+P,\zeta t,w)
\]
generates a free action of order $d$ on
$A\times\PP^1\times\PP^1$. Write $Y$ for the smooth projective
quotient and $D$ for the image of $A\times\{(0,0)\}$.
The invariant analytic graph
\[
                  1+w=\exp(t^d)
\]
defines a surface $S$ along $D$. Its completion is defined over
the same field, order by order. The divisor $t=0$ descends to
a cut of $D$ on $S$.

The transverse field upstairs is
\[
             t\partial_t+d t^d(1+w)\partial_w .
\]
It has ratio zero in the convention of \sect{II:sec:recur}. For
algebraic coordinates on the quotient choose a rational function
$h$ on $A$ satisfying $h(u+P)=\zeta h(u)$, regular and nonzero
at a chosen orbit. Indeed choose a function taking values
$1,0,\ldots,0$ on the ordered orbit by interpolation on an affine
open and sum its translates with weights $\zeta^{-j}$. The new
coordinate $x=t/h$ is invariant and $h^d$ comes from the base
$A/\langle P\rangle$. The equation becomes
$x\,\dd w/\dd x=d h^d x^d(1+w)$. A finite collection of these
charts suffices.

The graph is Zariski dense. On a fiber over $u$, a polynomial
relation between $t$ and $\exp(t^d)$ would extend to the whole
complex line. Dividing by the largest exponential and letting
$t$ tend to positive infinity would force its polynomial
coefficient to tend to zero. Thus the graph is dense in each
such fiber upstairs, which gives density downstairs. The
independence condition follows by projection. Finally the normal
line pulls back to the trivial line on $A$ with character
$\zeta$ or its inverse, according to the choice of frames.
Its degree is zero. A trivialization of a lower positive power
would pull back to a nowhere zero function on $A$, hence a
constant, contradicting the character. Thus $Z=D$ and the
order in Theorem~\ref{II:thm:main} is exactly $d$.
\end{example}

\subsection{Another proof at the complex places}\label{II:sec:optional}
There is a shorter proof of Proposition~\ref{II:prop:arch} for
readers using the necessary flatness criterion in
Corollary~\ref{I:cor:flatnecessary}. Fix an embedding
$\sigma\colon K\hookrightarrow\CC$. Lemma~\ref{II:lem:converge}
gives one smooth analytic surface germ $(S_\sigma,D_\sigma)$
along the entire connected compact curve. The same lemma
gives $Z_\sigma\cdot D_{i,\sigma}=0$ for every $i$.
By Corollary~\ref{II:cor:simul}, all monomials remain independent
on the completed graph, in every degree and with complex
coefficients. A polynomial relation of the meromorphic germs
$s_j/s_0$ on $S_\sigma$ would therefore give a contradiction
after homogenization and completion. The field of meromorphic
germs along $D_\sigma$ has transcendence degree at least three.

The cited corollary now gives a unitary flat representative
of the line of $Z_\sigma$ on the formal neighborhood. Restrict
to the reduced curve, dualize, and take the power defining
$-T_\sigma$. This line is trivial on each component by
Theorem~\ref{II:thm:height} and base change. In flat unitary
frames the logarithm of the norm of a nowhere zero holomorphic
component section is harmonic, hence constant by compactness.
After rescaling on the components all node identifications
therefore have modulus one. The products around loops are
unchanged by the rescaling, proving the desired assertion for
this $\sigma$. The argument applies separately to every embedding.

This comparison does not use the local fibration theorem, which
would require the torsion under discussion. Even the conclusion
for all complex embeddings leaves open, for instance, the
number $(3+4\ii)/5$, whose two conjugates have modulus one and
which is not integral. The finite-place argument is essential
to the passage from these moduli to finite order.

\articlepart{III}{Foliations, logarithmic forms,\\ and rank-two extensions}{Logarithmic forms and rank-two extensions}

\begin{synopsis}
We give a criterion for a foliation on a smooth projective
threefold to carry a meromorphic transverse projective structure
or to come from a surface. The criterion concerns the square of
a corrected logarithmic normal line and three vanishing groups
on the rounded correction. We construct the correction when the
curves bounding the external separatrices have negative definite
intersection matrices. The same weighted surface identity gives
a restriction theorem for flat sections and the needed
cohomology. Two extension classes then control a change of
transverse coordinates. We also give a formula for the square
when weak traces occur and prove a reduction by complete
intersections to dimension three.
\end{synopsis}

\section{The logarithmic criterion}\label{III:sec:intro}
\currentsection{The logarithmic criterion}
Let $\HH$ be a possibly singular codimension-one holomorphic
foliation on a smooth projective threefold $Y$ over $\CC$.
A local defining form is easy to differentiate. The problem
is to make the differentiated equations agree on overlaps.
We study the first two failures of agreement. They give
extensions of line bundles, and the pole orders in a splitting
of one extension enter quadratically in the other. An
intersection calculation controls the two splittings
simultaneously.

The other problem is geometric. The quotient of the normal
line by an invariant boundary need not have square zero.
In favorable circumstances one can add a rational combination
of the boundary components to obtain square zero. This operation
introduces conditions on infinitesimal neighborhoods of the
components. A central point of this part is that the calculation
which produces the coefficients also supplies the vanishing
theorems on these neighborhoods.

\subsection{The criterion}\label{III:sub:criterion}
We use additive notation for lines and divisors. Write
$N=N_{\HH}$ for the double dual of the quotient by the saturated
tangent sheaf. A primitive defining form has coefficients in $N$
and no divisor of zeros. If $E$ is a reduced simple normal
crossings divisor of invariant hypersurfaces, divide by a
reduced equation of $E$. Invariance gives a section
\[
   \alpha\in H^0\big(Y,\Omega^1_Y(\log E)\otimes\OO_Y(L)\big),
                      \qquad L=N-E.
\]
For instance, the coefficient of $\dd x_j$ in a primitive
form is divisible by every boundary parameter $x_i$ with
$i\ne j$. Zeros of $\alpha$ are measured in the logarithmic
bundle. We allow $E=0$.

\begin{definition}\leavevmode\label{III:def:alternative}
We use the following two conclusions, which may overlap.
\begin{enumerate}
\item The foliation is \emph{transversely projective} in the
meromorphic sense. Some rational conormal generator $\omega$
extends to a triple of rational one-forms $\omega,\eta,\gamma$
with $\dd\omega=\eta\wedge\omega$, $\dd\eta=\gamma\wedge\omega$
and $\dd\gamma=-\eta\wedge\gamma$.
\item It is the saturated pullback of a foliation by curves under
a dominant rational map to a smooth projective surface.
\end{enumerate}
Their disjunction is the Cerveau--Lins Neto alternative. The
first condition allows poles. Its interpretation by a flat
meromorphic connection is given in \sect{III:sec:structures}.
Saturation means equality of the saturated tangent sheaves,
equivalently equality of the generic distributions.
\end{definition}

\begin{mainthm}[Two extensions]\leavevmode\label{III:thm:extensions}
Suppose $\codim Z(\alpha)\ge3$. Let $\Delta$ be an effective
rational divisor supported on $E$, and put $A=L+\Delta$ and
$Z_j=\lceil j\Delta\rceil$. Suppose
\[
 A^2\equiv0,\qquad H^1(Z_j,\OO(-jL))=0\quad (j=1,2),\qquad
 H^0(Z_1,\Omega^1_Y(\log E)\otimes\OO(-L))=0 .
\]
Then the Cerveau--Lins Neto alternative holds for $\HH$.
\end{mainthm}

Squares on a threefold are numerical curve classes, tested
against all divisors. Rounding is coefficient by coefficient.
A sheaf from $Y$ in cohomology on $Z_j$ denotes its restriction
to the indicated scheme, including its multiplicities.
Theorem~\ref{III:thm:criterion} gives a slightly more informative
intermediate conclusion. It produces a projective structure or
a dominating family of tangent curves.

\subsection{When the correction exists}\label{III:sub:when-correction-exists}
Let $\FF$ be a codimension-one foliation on a smooth projective
threefold $X$ without a rational first integral. Resolve and
separate as in \sect{III:sec:model}, obtaining $f:Y\to X$ with
saturated transform $\HH$. Now include in $E$ every invariant
prime on $Y$. At a general point of a singular curve there are
two formal invariant surface germs, called sheets. At least
one of them is compact, meaning a component of $E$. A curve
with just one compact side is a \emph{trace}. Along each connected
union $D$ of traces forming a component of the trace locus, the
other sides glue to one smooth formal surface $S$, called an
\emph{external separatrix}. The boundary matrix $Q_S$ records
the intersections on $S$ of the components of $D$. The diagonal
entries can be read on $Y$ by transverse cuts.

\begin{mainthm}[Negative definite boundaries]\leavevmode\label{III:thm:definite}
If all the external boundary matrices on such a separated model
are negative definite, the Cerveau--Lins Neto alternative holds
on $X$. This includes the case with no external sheet.
\end{mainthm}

The assertion rests on the following construction. All
cohomological conclusions refer to the very same correction.

\begin{proposition}[Correction and vanishing]\leavevmode\label{III:prop:correction}
If every $Q_S$ is negative definite, the zero set of $\alpha$ as a logarithmic form has
codimension at least three. There is a nonnegative rational divisor $\Delta$ supported
on $E$ with
\begin{equation}\label{III:eq:num}
        A=L+\Delta,\qquad A^2\equiv0,\qquad
              A|_{E_i}\equiv0\quad(E_i\subset\Supp\Delta).
\end{equation}
Writing $Z_j=\lceil j\Delta\rceil$, one has
$H^1(Z_j,\OO(-jL))=0$ for $j=1,2$. In particular
\begin{equation}\label{III:eq:lift}
 H^1(Y,\OO(-jL-Z_j))\longrightarrow H^1(Y,\OO(-jL))
                    \quad\text{is surjective for }j=1,2 .
\end{equation}
One also has $H^0(Z_1,\Omega^1_Y(\log E)\otimes\OO(-L))=0$.
\end{proposition}

A saddle-node along a trace can have the external branch tangent
to the zero eigendirection. In that event the boundary matrix
is singular. Lemma~\ref{III:lem:mixed} describes what remains of
the construction if only the boundaries without such a weak
branch are required to be negative definite. The square then
has the explicit additional terms in \eqref{III:eq:weakBB}.
In particular, the two-extension criterion cannot be invoked
from those weights alone.

\subsection{Curves, slices and a direct application}\label{III:sub:curves-slices-direct-application}
By a dominating family of tangent subvarieties we mean an
algebraic family with dominant evaluation whose general member
is integral, meets the regular locus, and is tangent at its
general point. A very general point lies outside
a countable union of proper closed subsets.

\begin{mainthm}[Restriction and descent]\leavevmode\label{III:thm:slicing}
On a smooth projective variety of dimension $n\ge3$, suppose
the induced foliation on a very general three-dimensional
complete intersection of fixed very ample systems has a
meromorphic transverse projective structure or a dominating
family of tangent curves. Then the original foliation satisfies
the Cerveau--Lins Neto alternative. It suffices also that the
induced foliations satisfy that alternative. On $\PP^n$ one
may take linear three-planes and the surface may be taken
to be $\PP^2$.
\end{mainthm}

\begin{mainthm}[No correction]\leavevmode\label{III:thm:regular}
Let $E$ be a reduced simple normal crossings invariant divisor
for a codimension-one foliation $\HH$ on a smooth projective
threefold $Y$. If the logarithmic defining form has only
isolated zeros or none, and $(N_{\HH}-E)^2\equiv0$, the
Cerveau--Lins Neto alternative holds.
\end{mainthm}

\begin{example}\leavevmode\label{III:ex:logproduct}
On $P\times\PP^1$, with $P$ a smooth projective surface,
let $\omega=\dd z/z+\theta$ for a holomorphic one-form
$\theta$ pulled back from $P$. Along the invariant fibers
$E=\{z=0,\infty\}$ the logarithmic coefficient is $\pm1$.
Thus $\omega$ has no logarithmic zeros and $N=E$, as in
Theorem~\ref{III:thm:regular}. Since $\theta$ is closed,
$(\omega,0,0)$ is a projective triple.
\end{example}

\subsection{How to read the proof}\label{III:sub:how-read-proof}
For Theorems~\ref{III:thm:extensions} and~\ref{III:thm:regular} read
Lemma~\ref{III:lem:cover} and \sects{III:sec:structures}{III:sec:higher},
using Lemma~\ref{III:lem:specialize}. The two changes of connection
form give classes in degrees $-L$ and $-2L$. After correction
and passage to a cover the bundles have discriminant zero.
A projectively unitary bundle gives a transverse coordinate.
Otherwise lines in both bundles yield \eqref{III:eq:max}, and
a logarithmic integrability test concludes the proof.

For Theorem~\ref{III:thm:definite} start with the incidence rules
and weights in \sects{III:sec:model}{III:sec:corrected}. Identity
\eqref{III:eq:weighted} compares the compact squares with the
negative external form. Its rescaling \eqref{III:eq:balance}
controls nef classes and flat sections in
\sects{III:sec:trace}{III:sec:oriented}. We treat component classes
and gluing on rounded layers in \sect{III:sec:lift}, then
logarithmic forms in \sect{III:sec:logvanish}. The proofs meet
in \sect{III:sec:higher}. Section~\ref{III:sec:mixed} treats weak traces.

\section{Producing algebraic curves in the leaves}\label{III:sec:curves}
\currentsection{Producing algebraic curves in the leaves}

We explain how a formal family can give actual algebraic curves tangent to a foliation.
The argument works on a smooth projective variety $X$ with a codimension-one foliation
$\FF$, represented in local frames by $\omega$. Its regular locus is $X^\circ$.

\subsection{From a general point to every point}\label{III:sub:general-point-every-point}
For a field extension $K/\CC$, a subvariety of $X_K$ has \emph{dense image over $\CC$} if it
is contained in no base change of a proper closed subset of $X$.

\begin{samepage}
\begin{lemma}[Specialization]\leavevmode\label{III:lem:specialize}%
Let $X$ have dimension $n$ and $1\le k<n$. Suppose that over an algebraically closed extension $K/\CC$
there is an integral projective $k$-fold $W\subset X_K$ tangent to $\FF_K$ with dense image
over $\CC$. Then every point of $X^\circ$ lies on an integral projective $k$-fold tangent to
$\FF$.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{III:proof:lem:specialize}
Use the Hilbert scheme of $X$ for the Hilbert polynomial of $W$. It is projective by
Grothendieck's theorem \cite[Theorem~5.1]{Nitsure}, applied to quotients of $\OO_X$. Let $B$
be the reduced closure of the image of the $K$-point $[W]$ and let $\mathcal Z\subset X\times
B$ be the universal family over $B$. Evaluation $\mathcal Z\to X$ is proper. Its image is all
of $X$ by the density assumption.

This argument already gives a dominating family
once we have checked tangency and integrality on a dense open
set. The geometric generic fiber is integral and tangent, since both assertions can be tested after
extension to $K$. They hold over a dense open $B^\circ\subset B$. Indeed geometric integrality
is open here by \cite[Th\'eor\`eme~12.2.4(viii)]{EGA}.
The universal family is flat by construction, proper and
of finite presentation. We use the same openness result
for the Hilbert strata in \sect{III:sec:higher}. On the relative smooth locus, nonvanishing of $\omega$ on
the relative tangent space is open and its image in $B$ is open by smoothness. Meeting
$X^\circ$ is open by flatness.

Fix $x\in X^\circ$ and choose $b\in B(\CC)$ with $x\in\mathcal Z_b$. If $b\in B^\circ$ we are
done. Otherwise take a curve through $b$ meeting $B^\circ$. For instance, in an affine
neighborhood use a finite Noether normalization and pull back a general line through the image
of $b$. The line is not contained in the image of the complement of $B^\circ$. By the
dimension bound for the defining equations, a component through $b$ dominates this line.

Normalize the curve and choose a point over $b$ with local parameter $s$. The family over this
smooth curve is integral by flatness and generic integrality. Each component of its special
fiber has dimension $k$ by the principal ideal theorem. We check tangency in a way that allows
the special fiber to have multiplicities.

Normalize the total space. At the generic point of a divisor lying over a component of the
special fiber write $s=a z^e$, where $z$ is a uniformizer, $a$ a unit and $e\ge1$. The
normalization is smooth there. In a local frame the pulled-back form satisfies
$\omega\wedge\dd s=0$ by tangency over the general point of the base. Cancel $z^{e-1}$ to get
\[
               \omega\wedge(ea\,\dd z+z\,\dd a)=0 .
\]
We reduce the coefficients modulo $z$ \emph{before} passing
to the cotangent bundle of the divisor. In the restricted
ambient bundle $\dd z$ is still a nonzero conormal and
$\omega\wedge\dd z=0$. Thus
$\omega$ annihilates the tangent space of the divisor at a general point. Its map onto the
reduced component is generically finite and separable, so that component is tangent if it
meets $X^\circ$. Taking one through $x$ proves the assertion.
\end{proof}

For the rest of this section let $X$ be a smooth projective threefold, let $f\colon Y\to X$ be a composition of blowups
with smooth centers, and write $\HH$ for the saturated transform of $\FF$.

\subsection{A function on a formal surface}\label{III:sub:function-formal-surface}
Let $D=\bigcup_i D_i$ be a compact connected reduced nodal curve in $Y$. By a smooth embedded
formal surface $S$ along $D$ we mean a closed formal subscheme of the completion of $Y$ along
$D$, given locally by a smooth graph equation, with $D$ Cartier on $S$. We may construct it
analytically. Its finite neighborhoods are then closed subspaces of finite neighborhoods of
$D$ in $Y$ and are algebraic by projective GAGA \cite[Th\'eor\`emes~2--3]{Serre} applied to
their coherent ideals.

Call $S$ \emph{invariant} if the conormal of $\HH$ pulls back to zero in continuous
differentials on $S$. Call it \emph{Zariski dense} if no nonzero section of any positive power
of a fixed very ample bundle on $Y$ vanishes identically on $S$. This is independent of the
very ample bundle, since a section of any line bundle can be multiplied into a sufficiently
high very ample power.

\begin{samepage}
\begin{lemma}[Formal function]\leavevmode\label{III:lem:function}%
Suppose $S$ is invariant and Zariski dense. If there exists a formal function $u$ on $S$ such
that
\[
                       \Div_S(u)=\sum_i a_iD_i,\qquad a_i>0,
\]
then there is a dominating family of tangent curves.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{III:proof:lem:function}
Put $R=\CC[[s]]$ and let $s$ act by $u$. The $u$-adic topology agrees with the topology
defined by $D$. The graphs of the resulting map $S\to\Spf R$ modulo $s^l$ are compatible
closed subschemes of $Y\times\Spec(R/s^l)$. They are flat over $R/s^l$, since $u$ is a
nonzerodivisor. Grothendieck existence \cite[Tag~088C]{Stacks} gives a closed projective
family $\mathcal C\subset Y\times\Spec R$ with these reductions. Indeed, apply existence to
the quotients of the structure sheaf and full faithfulness to the quotient map.
Here $R$ is Noetherian and complete in $(s)$, and $Y_R$ is
projective over $R$. The maps between successive reductions
are base changes since the graph ideals are compatible.
Surjectivity follows from completion and properness.

At a closed point of the special fiber the completed local ring of $\mathcal C$ is the regular
complete local ring of the graph, with $s=u$. In particular the local ring is a domain, by injection into
its completion, and $s$ is a nonzerodivisor in it. Every
point specializes to such a closed point, by properness over
the local base. Localization gives the two properties
everywhere. Thus $\mathcal C$ is flat over the discrete
valuation ring and its irreducible components are disjoint.
Each component meets the closed fiber. The latter has connected
support $D$, so there is just one component.

It follows that the generic fiber is integral. Its dimension
is one by constancy of the Hilbert polynomial. In particular
\emph{every} geometric generic component is a curve. Indeed
after an algebraic extension minimal primes still lie over
the generic point by flatness and the transcendence degree
of their function fields is unchanged. The geometric generic
fiber is reduced since the ground field has characteristic
zero.

The relative pullback of the defining form of $\HH$ to $\mathcal C$ vanishes. To see this,
complete at any closed point of the special fiber. A presentation of the completed relative
cotangent module uses the ambient coordinate differentials modulo the differentials of the
completed graph equations, with $\dd s=0$. This follows by completing a finite presentation
and applying the continuous product rule. The claimed vanishing is now the invariance of $S$
followed by passage to relative differentials. Faithful flatness of completion and properness
give the assertion on $\mathcal C$.

At least one geometric generic component has dense image over $\CC$ in $Y$. Otherwise finitely
many proper closed subsets defined over $\CC$ contain the geometric generic fiber. A nonzero
section of a very ample power vanishing on their union vanishes on $\mathcal C$ by generic
reducedness and flatness, and hence on $S$. This contradicts density. The generic point of
such a component lies in the isomorphism locus of $f$, since the complement is defined over
$\CC$. Its reduced image under $f$ is therefore an integral tangent curve with dense image
over $\CC$. The proof of Lemma~\ref{III:lem:specialize}
gives both a dominating family and an integral tangent curve
through every regular point of $X$.
\end{proof}

\subsection{A pencil of degree zero}\label{III:sub:pencil-degree-zero}
On a formal surface we interpret intersection with a compact curve as the degree of the
divisor line on the normalization of that curve. Assume that
\[
              Q=(D_i\cdot D_j)_S\le0,\qquad \ker Q\ne 0 .
\]
The off-diagonal entries are nonnegative and the graph is connected. Perron--Frobenius applied
to $Q+tI$ for large $t$ shows that the kernel is one-dimensional and has a strictly positive
generator. Since $Q$ is integral we may take a primitive integral generator $z=(z_i)$. We call
$Z=\sum_i z_iD_i$ the \emph{null cycle}.

\begin{samepage}
\begin{lemma}[A null pencil]\leavevmode\label{III:lem:nullpencil}%
Under the invariance and density hypotheses of Lemma~\ref{III:lem:function}, suppose a line bundle
$M$ on $Y$ has two independent sections and $M\cdot Z=0$. Then there is a dominating family of tangent curves.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{III:proof:lem:nullpencil}
Two independent sections remain independent on $S$. Write their divisors there in the form
\[
              \sum_i e_{ki}D_i+R_k,\qquad k=0,1,
\]
where no $D_i$ occurs in $R_k$. This decomposition is obtained by dividing by local branch
equations to the orders at the generic points. At a node the two branch equations are
independent parameters. The residual sections restrict to nonzero sections on the normalized
components. Since $R_k\cdot D_i\ge0$ for all $i$ and $R_k\cdot Z=0$, they have no zeros there.
Thus the residual equations are units along $D$.

We obtain $Q(e_1-e_0)=0$. After possibly interchanging the two sections, their quotient is a
formal function. If the orders differ, it vanishes on every component. Otherwise the quotient
restricts to a constant on the compact connected curve $D$. Subtract this constant. The
resulting function is nonzero by independence and vanishes along $D$. Applying the same
residual calculation to the trivial line bundle shows that it has no further zero factors.
Lemma~\ref{III:lem:function} applies in either case.
\end{proof}

In particular, if the curve conclusion fails, some component of every such null cycle maps to
a curve under $f$. Indeed one may take $M=f^*\OO_X(1)$ when all the components are contracted
to points, using a very ample line bundle in place of $\OO_X(1)$ if necessary.

Both curve constructions apply unchanged
to a sequence of blowups of $\PP^3$. Specialization takes
place downstairs and thus includes regular points under the
exceptional locus. Likewise Lemma~\ref{III:lem:specialize} applies
to $k=n-2$ on $\PP^n$, independently of whether a rational
map used to produce its generic member is defined at the
point under consideration.

\section{A resolved model and its separatrices}\label{III:sec:model}
\currentsection{A resolved model and its separatrices}

Let $X$ be a smooth projective threefold. We may assume that $\FF$ has no rational first
integral, since a rational first integral gives a closed rational defining form. By the
Darboux--Jouanolou theorem there are then only finitely many invariant
prime divisors. Darboux's work on polynomial differential equations
\cite{Darboux} is the origin of the method. The projective case
used here is covered by Jouanolou
\cite[\S2, Proposition~(i), pp.~240--241]{Jouanolou}.
His two conditions on the Hodge spectral sequence hold by
degeneration at the first page. Ghys
\cite{Ghys} proves the result on a compact complex manifold. On each model we will eventually include every one of them in the boundary.

For completeness, infinitely many invariant primes would give infinitely many linearly
independent integral combinations of them with numerically trivial class, since the
rational N\'eron--Severi space has finite dimension.
Recall why a numerically trivial line on a smooth projective
variety has a unitary flat metric. Its real first Chern class
is primitive for an ample class and has square of degree zero,
so is zero by Hodge index on real $(1,1)$-classes. On a curve
use the degree directly. The curvature of any smooth metric
can therefore be removed by changing the logarithm of that
metric by a real potential, by the $\partial\bdel$-lemma
\cite[VI, Lemma~8.6]{Dem}.

The logarithmic derivatives of the canonical
meromorphic sections of the corresponding unitary flat lines are global closed
meromorphic differentials, independent by their residues. Wedging with the primitive
defining form produces regular twisted two-forms by invariance.
Indeed at a general point of a prime with local equation $x$
the numerator of the wedge with $\dd x/x$ is divisible by $x$,
and regularity in codimension one suffices. Since the space
of regular twisted two-forms is finite dimensional, two independent linear
combinations are conormal to the foliation. Their ratio is a nonconstant rational first
integral.

\subsection{Simple singularities}\label{III:sub:simple-singularities}
Cano and Cerveau established reduction to simple
singularities in the non-dicritical case in dimension three
\cite[Part~III]{CC92}. Their argument for separatrices follows
connected components of the curves generically contained
in a single exceptional component \cite[p.~10 and Part~IV]{CC92}.
We shall also use such components, keeping the separatrix
formal when convergence has not been established.

Apply Cano's general reduction theorem
\cite[Theorems~1 and~3]{Cano}, starting with empty boundary.
We take the compact analytic set in that theorem to be $X$
itself. The first stage produces presimple singularities and
the second makes them simple. There are finitely many blowups.
The centers are smooth and have normal crossings with the exceptional boundary. They are
algebraic by compactness and Chow's theorem. We use the description of the simple
singularities in \cite[Definition~4.12, Remark~4.13 and Theorem~4.14]{PereiraForms}.

In formal coordinates at a singular point the conormal over the fraction field has one of the
following generators, with $r=2$ or $3$,
\begin{align}
  &\sum_{i=1}^r\lambda_i\,\dlog x_i, \label{III:eq:simple}\\
  &\dlog m+\psi(m)\sum_{i=1}^r\lambda_i\,\dlog x_i,\qquad
             m=\prod_{i=1}^k x_i^{p_i}. \label{III:eq:saddle}
\end{align}
In \eqref{III:eq:simple} the weights satisfy
\[
        \sum_i n_i\lambda_i=0,\quad n_i\in\ZZ_{\ge0}
            \quad\Longrightarrow\quad n_i=0\ \text{for all }i .
\]
In \eqref{III:eq:saddle} this condition is imposed on the sublist $i>k$. Here $1\le k\le r$, the
$p_i$ are positive integers, and $\psi(t)=a_\nu t^\nu+\cdots$ with $a_\nu\ne0$ and $\nu\ge1$.
A zero series reduces to a logarithmic form in fewer variables or to \eqref{III:eq:simple}. Only
the active variables are counted in $r$. We allow the second
sum of \eqref{III:eq:saddle} to start at $1$. For the
equivalence of the two conventions see
\cite[Remark~8.3]{LBPRT} and \cite[Remark~4.13]{PereiraForms}.

Multiplication by $x_1\cdots x_r$ gives a primitive equation up to a unit. The reduced
singular set is the union of the pairwise intersections of the \emph{sheets} $x_i=0$. These
sheets are the only irreducible formal invariant surfaces through the point. Indeed, on
any other irreducible formal surface one can take a formal curve through the point with
generic point in the smooth locus of the surface and off the coordinate sheets. To do so
cut by a general parameter avoiding the finitely many curve germs in the unwanted locus,
take a one-dimensional component, and normalize. The orders of all the $x_i$ on the line are
positive and finite. The residue of \eqref{III:eq:simple} on this line is nonzero by the condition
on the weights, and that of \eqref{III:eq:saddle} is the positive order of $m$. Either conclusion
contradicts invariance.

We call the branches of the reduced singular curve \emph{axes}. Their completed description
shows that they are smooth analytic branches with independent tangent lines at a point with
$r=3$. Indeed normalization of a reduced analytic curve is finite and commutes with completion
by excellence. The points with $r=3$ are precisely the triple points of the axes, and are
finite in number.

At a point with $r=2$ the foliation is analytically a product with a smooth factor. The normal
form gives a nonsingular formal tangent vector field. The module of relations on the
coefficients of a holomorphic primitive form commutes with completion, so a holomorphic
tangent field is nonzero at the point. Straighten it. By integrability its Lie derivative on
the form is a multiple of the form. The multiplier is holomorphic since the form has no
divisorial zero. A change of frame now makes the form independent of the last coordinate. Thus
the transverse type and the indices with labeled branches are locally constant on the smooth
part of an axis.

\begin{definition}\leavevmode\label{III:def:axis}
An axis is \emph{ordinary} if both eigenvalues of its transverse vector field are nonzero.
Otherwise it is a \emph{saddle-node axis}. Of the two transverse branches at a saddle-node the
one tangent to the zero eigenvalue is called weak, and the other strong. We speak of an axis
as \emph{weak on a sheet} when that sheet cuts out the weak branch.
\end{definition}

All pairs in \eqref{III:eq:simple} are ordinary. In \eqref{III:eq:saddle} call $x_i=0$ strong for
$i\le k$ and weak for $i>k$ at the point in question. Two strong or two weak sheets give an
ordinary axis. A mixed pair gives a saddle-node with the indicated strong and weak branches.
In particular, a sheet called weak at a triple can also contain an ordinary axis.

To check these assertions at a triple, localize the completed equations along the axis and
complete in its transverse variables. Over the Laurent series field in the third variable the
leading logarithmic coefficients for two strong sheets are the two exponents. For two weak
sheets the strong monomial is a unit in this field, and the coefficients are proportional to
the two weak weights. For a mixed pair the coefficient at the weak logarithmic differential
vanishes to order $\nu p_j$ in the strong coordinate $x_j$. Letting the third variable vary on
a transverse graph adds regular terms to its logarithmic differential. This preserves the
transverse linear parts and the indicated order.

\subsection{Separating the sheets}\label{III:sub:separating-sheets}

\begin{samepage}
\begin{lemma}[Separation]\leavevmode\label{III:lem:separate}%
After further blowups with smooth centers, the singularities are still simple, the invariant
exceptional primes have simple normal crossings, and at most one sheet at each singular point
is not an invariant exceptional prime.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{III:proof:lem:separate}
Blow up the triple points. Then blow up the strict axes along which neither sheet is an
invariant exceptional prime. The first operation separates all the branches of the old axes,
including branches of a single global curve. The centers of the second operation are therefore
smooth disjoint compact curves. As verified below, every new axis already has an invariant
exceptional side. All the centers have normal crossings with the invariant exceptional primes.

The computations can be made in formal coordinates, since the completed ideal of each center
is the coordinate ideal in question. In a blowup chart the active coordinates pull back to
monomials times units. In \eqref{III:eq:simple} the new weight is the sum of the weights over the
center coordinates. The condition on nonnegative relations persists under this operation and
deletion of coordinates that become units. The contribution of units is an exact regular
differential, absorbed by multiplying a remaining coordinate by a unit.

For \eqref{III:eq:saddle} write $p_i=0$ on the weak sheets. The new exponent is again the sum over
the center coordinates. If this is zero, the new weight is a sum of weak weights and the same
nonrelation condition holds. Otherwise the new sheet is strong. At least one strong coordinate
remains over the point since $m$ vanishes there. First absorb any unit factor of $m$ by
rescaling a strong coordinate. After division by $\psi(m)$ the remaining extra term is
$\dd\Phi$ for a regular formal function $\Phi$ with zero constant term.

To absorb this term, multiply a strong coordinate $x_l$ by $\exp(v/p_l)$, where $v=m^\nu w$.
The required equation for $w$ is
\[
   \int_m^{m\exp(v)}\frac{\dd u}{u\psi(u)}
                   +\frac{\lambda_l}{p_l}v=\Phi .
\]
The integral means the difference of two formal antiderivative values, with logarithmic
difference $v$. After substitution the left side is regular and its derivative in $w$ at the
origin is $1/a_\nu$. The formal implicit function theorem gives the change of coordinates.

In both cases a single remaining active variable gives a regular point with invariant
coordinate divisor. Thus each new exceptional prime is invariant, and blowing up a common axis
separates the two old sheets. Any two remaining nonexceptional sheets would have a common axis
of the kind just separated.
\end{proof}

Denote the final model by $f\colon Y\to X$ and its saturated foliation by $\HH$.
Let $E=\sum E_i$ be the reduced union of \emph{all} invariant prime divisors, including
the strict transforms. It has simple normal crossings. Indeed, each invariant divisor is
reduced in the completed local rings by excellence, and its irreducible formal factors
are invariant by the product rule and reducedness. They are coordinate sheets at a
singularity by the preceding discussion. At a regular point the only local invariant
hypersurface through the point is the plaque, by a flow box. A strict transform cannot
have two formal branches at a singular point since all but at most one sheet there are
exceptional. Smoothness and transversality can be checked in the completed local rings.
The components $E_i$ will be called the compact sheets. A sheet other than an $E_i$ is
called external. An axis shared by $E_i$ and $E_j$ is a \emph{corner}, and an axis shared
by $E_i$ and an external sheet is a \emph{trace}.

Traces on the same $E_i$ are disjoint. Two traces on different primes can meet only at a
triple, where the third sheet is external. The labels are global. A branch generically
contained in a given $E_i$ stays in it under specialization, and the two axes in that $E_i$ at
a triple cannot both be traces. In particular a trace cannot return through the other trace at
a triple. Thus every global trace is smooth, even if it covers an old center with degree two.
The union of traces is a reduced nodal curve.
We call this a \emph{separated model}. If the original
threefold has no invariant hypersurface, any nonexceptional
invariant prime would map birationally onto one by tangency on
the isomorphism locus. In this special case $E$ consists
exactly of the invariant exceptional primes. All of the
following arguments about the graph and its indices apply
in particular to that situation.

\subsection{The external separatrix along a trace curve}\label{III:sub:external-separatrix-along-trace-curve}
Let $D=\bigcup_a D_a$ be a connected component of the union of traces. Write $i(a)$ for the
index of the prime containing $D_a$.

\begin{samepage}
\begin{lemma}[Gluing and density]\leavevmode\label{III:lem:graph}%
The external sheets glue to a smooth embedded invariant formal surface $S$ along $D$. Its
intersection with $E$ is $D$ with multiplicity one. Every complete local graph of $S$ is Zariski dense in $Y$.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{III:proof:lem:graph}
At a smooth point of $D$ the product description gives the other formal branch. We record its
recursion to control the extension through the nodes. Take coordinates with axis $y=w=0$ and
parameter $x$. Restrict a primitive form to $x=\text{constant}$ and take the transverse vector
field obtained by interchanging its coefficients and changing the sign of one of them. Its
linear part has two distinct eigenlines. Indeed at an ordinary axis the eigenvalue ratio is
outside $\QQ_{>0}$, and at a saddle-node just one eigenvalue is zero. The compact side is
known, so the other line too is defined over the axis field.

Choose $y$ projecting the external direction isomorphically to the $y$-line. Subtract its
linear graph from $w$. The components of the vector field are now
\[
             ay+bw+F(y,w),\qquad cw+G(y,w)
\]
where $F,G$ start in degree two and all coefficients depend on $x$. For the graph
$w=g(y)=\sum_{l\ge2}g_ly^l$ the tangency equation reads
\begin{equation}\label{III:eq:rec}
 (la-c)g_l=[y^l]\bigl\{G(y,g)-(bg+F(y,g))g'\bigr\}.
\end{equation}
The right side depends only on earlier coefficients.
In fact a degree-$l$ term of $g'$ is multiplied by a series
of order at least two, and a term involving $g_l$ in either
nonlinear series would have degree strictly greater than $l$. Either $a=0$ and $c\ne0$, or
$c/a\notin\QQ_{>0}$. The equation determines the graph uniquely and gives holomorphic
coefficients along the smooth part of $D$. Agreement with the formal sheet in the normal form
implies tangency to the full three-dimensional equation.

At a node choose coordinates with axes $y=w=0$ and $x=w=0$. Their tangent lines span the
tangent plane of the external sheet, whose complete graph is $w=G_0(x,y)$ with $xy\mid G_0$.
Along the first axis work over the field of meromorphic germs in $x$. The other eigenline
projects nontrivially to $y$ because it does so for the graph over $\CC((x))$. Its slope and
all subsequent coefficients from \eqref{III:eq:rec} are meromorphic in $x$. By uniqueness they
coincide with the coefficients of $G_0$ in $y$, which have no negative powers of $x$. Each of
these coefficients is therefore holomorphic. They are holomorphic
on a common axis disk. Indeed away from its center the only
divisions required are by fixed nonzero coefficients of the
linear part and the factors $la-c$. Shrink once so that the
fixed coefficients used as denominators have no zeros there.
If $a$ is nonzero the quotient $c/a$ is constant on the
punctured disk, and otherwise the varying factors reduce to
$-c$. The singularities at the center are removable by the
Laurent series comparison. Interchanging $x$ and $y$ gives the same
assertion along the second axis.

Modulo $(xy)^n$ the terms of $G_0$ have $x$-degree less than $n$ or $y$-degree less than $n$.
Summing these two convergent strips and counting their overlap just once gives a convergent
representative $G_{0,n}$. The ideals
\[
                    (w-G_{0,n},(xy)^n)
\]
agree on the punctured axes with the preceding graphs and are compatible as $n$ varies.
Equality on overlaps can be tested in the completed local rings. This gives the asserted
formal surface, with the indicated transverse cuts by the $E_i$.

For density, contract the height-one prime of a complete graph to the algebraic local ring of
$Y$. Its contraction has height at most one by flatness and going down. If nonzero, it defines
an irreducible algebraic divisor. A local equation of the divisor has the graph as a formal
factor and stays reduced by excellence. Wedging its differential with the primitive defining
form of $\HH$ gives zero modulo the graph factor by invariance. Contraction shows that the
algebraic divisor is invariant. This contradicts the choice of the external sheet, since all invariant primes have been included in $E$.
\end{proof}

We call $S$ the \emph{external separatrix} with boundary $D$.

\begin{samepage}
\begin{lemma}[Seminegativity]\leavevmode\label{III:lem:semineg}%
For each external separatrix the matrix $Q_S=(D_a\cdot D_b)_S$ is negative semidefinite. If
singular, it has a unique primitive positive null cycle $Z$.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{III:proof:lem:semineg}
If $Q_S$ had a positive eigenvalue, Perron--Frobenius and rational approximation would give an
integral cycle $B$ supported on all of $D$, with positive coefficients and $B\cdot D_a>0$ for
every $a$. Choose a very ample divisor $H'$ on $Y$. Restrict $H^0(Y,mH')$ to $S$ and filter it
by successive orders along $B$. The $j$-th graded piece injects into $H^0(B,mH'-jB)$.
Filtering the fixed cycle $B$ one component at a time gives lines on the $D_a$ of degrees
\[
                        mH'\cdot D_a-jB\cdot D_a+O(1).
\]
Only $O(m)$ levels contribute, each with dimension $O(m)$. The filtration is separated by
density. We obtain $h^0(Y,mH')=O(m^2)$, contradicting cubic growth. The assertion about the
kernel follows as in \sect{III:sec:curves}. More explicitly, density
gives an injective restriction on each finite-dimensional space
of sections. The intersection of all the filtered subspaces is
zero by separation of the completion. Since the filtration of
this space stabilizes, summing the graded dimensions recovers
its dimension.
\end{proof}

\subsection{Indices on the two sides of an axis}\label{III:sub:indices-sides-axis}
In the next lemma $P$ denotes an external separatrix or one of the projective surfaces $E_i$.
Write $N_P$ for its normal line in $Y$ and $N=N_{\HH}$. The axes $C$ on an external $P$ are
the components of its boundary. Numerical identities on $P$ are tested on those components in
the formal case and on arbitrary curves in the projective case.

Consider first the transverse equation with $r\ne0$
\[
                     x\,\dd t+r t\,\dd x=0,\qquad
                       P=(t=0),\quad C=(t=x=0).
\]
Two numbers enter the calculation on $P$. The coefficient of $\dd t$ on $P$ vanishes to order
one along $C$. On the other hand, the equation $\dd t/t=-r\,\dd x/x$ for the normal direction
has residue $-r$. Exchanging the two surfaces preserves the vanishing order and replaces the
residue by $-1/r$. At a saddle-node even the vanishing orders on the two sides differ.
For the indices of Camacho and Sad \cite{CS} and of G\'omez-Mont,
Seade and Verjovsky \cite{GSV}, we use the conventions for an
invariant curve in Brunella \cite[\S\S2--3]{BrIndices}.
We include the calculation because some of our transverse
branches are only formal.

\pagebreak[1]
\begin{samepage}
\begin{lemma}[The two indices and the polar primitive]\leavevmode\label{III:lem:indices}%
Let $c_{PC}$ be the transverse Camacho--Sad index on $P$ along $C$, and $g_{PC}$ the vanishing
order of the conormal map, or transverse GSV index. Then
\begin{equation}\label{III:eq:indices}
        N_P\equiv\sum_C c_{PC}C,\qquad
        N|_P=N_P+\sum_C g_{PC}C .
\end{equation}
The second equality is an isomorphism of line bundles. For an axis common to sheets $i,j$
write $c_{iC},g_{iC}$ for the data on side $i$. In the ordinary case set $r=r_{ij}=-c_{iC}$,
so $r\notin\QQ_{\le0}$ and $r_{ji}=1/r$. In the saddle-node case order the sheets so that $i$
is weak and $j$ strong, and put $k_{ij}=\nu p_j>0$. The indices are given by
\[
 \renewcommand{\arraystretch}{1.25}
 \begin{array}{lcccc}
 \hline
   \text{Transverse type}&c_{iC}&c_{jC}&g_{iC}&g_{jC}\\
 \hline
   \text{Ordinary}&-r&-1/r&1&1\\
   \text{Saddle-node}&c_{\mathrm{weak}}&0&1+k_{ij}&1\\
 \hline
 \end{array}
\]
where $c_{\mathrm{weak}}$ is the residue on the weak branch.
Define the \emph{irregular divisor} of $P$ by
\[
                  K_P=\sum_{C\ \text{weak on } P}(g_{PC}-1)C .
\]
Then $\OO_{K_P}(K_P)$ is trivial. In particular
\begin{equation}\label{III:eq:irreg}
          K_P\cdot C=0\quad(C\subset\Supp K_P),
\end{equation}
and $K_P$ is nef when $P$ is projective.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{III:proof:lem:indices}
For a local equation $t=0$ of $P$, write a primitive defining form as $\omega_0=b\,\dd
t+t\beta$. The conormal map has coefficient $b|_P$, nonzero except on the axes, giving the
second formula in \eqref{III:eq:indices}. The meromorphic form
\[
                            \sigma=-\frac{\beta|_P}{b|_P}
\]
is closed. Indeed divide the equation by $tb$ and use the coefficient of $\dd t/t$ in the
Frobenius equation. Replacing $t$ by $ut$ adds $\dlog u|_P$ to $\sigma$. This defines a flat
meromorphic connection on $N_P^\vee$ independent of the primitive frame and of the lift $b$.
We take $c_{PC}=\Res_C\sigma$. For example, on the graph in \eqref{III:eq:rec} the index is $c/a$
when $a\ne0$.

Reading off the coefficient of $\dlog x_i$ in \eqref{III:eq:simple} gives
$r_{ij}=\lambda_j/\lambda_i$. In \eqref{III:eq:saddle} the ratio for two strong sheets is
$p_j/p_i$ and for two weak sheets it is $\lambda_j/\lambda_i$. This proves the ordinary
assertions. The same calculation gives the stated vanishing orders and the zero index on the
strong side of a saddle-node. On the weak sheet $i$ it gives, up to a logarithmic derivative
of a unit,
\begin{equation}\label{III:eq:weakform}
      \sigma=-\frac1{\lambda_i}
        \left(\frac{\dlog m}{\psi(m)}
                     +\sum_{l\ne i}\lambda_l\,\dlog x_l\right).
\end{equation}
The pole order along $x_j=0$ is $1+\nu p_j$. The highest polar term of a primitive after
removal of logarithms is
\[
                          (\nu\lambda_i a_\nu)^{-1}m^{-\nu}.
\]
Thus multiplying the polar primitive by an equation of $K_P$ gives a unit along its support.
This remains true at a crossing with a second polar axis or with an ordinary axis of two weak
sheets.

We explain the principal part calculation on the whole surface, including a formal $P$. For
local branch equations $x_C$ one has
\[
        \sigma=\dd v+\sum_C c_{PC}\,\dlog x_C+\tau ,
          \qquad v\in\OO_P(K_P),\qquad \tau\text{ regular}.
\]
At a node expand in the basis $\dlog x,\dlog y$. Closedness makes the two coefficients in
bidegree $(a,b)\ne(0,0)$ proportional to $(a,b)$. For each term with a negative power
integrate by dividing by a negative exponent. Only finitely many negative exponents occur in
either variable, and their coefficients in the other variable converge by the finite
neighborhood construction in Lemma~\ref{III:lem:graph}. The constant pair gives the logarithmic
terms. At a smooth point the same calculation uses just one polar variable. On a compact sheet
it is an analytic Laurent expansion. The pole bounds and unit assertion can be tested in the
complete local rings using \eqref{III:eq:weakform}.

On overlaps the differences of the $v$ are regular because their differentials are regular.
They give a section of $\OO_P(K_P)/\OO_P=\OO_{K_P}(K_P)$ which is a generator everywhere by
the preceding unit calculation. This gives
a trivialization on the whole, possibly nonreduced $K_P$.
In particular its restrictions to the reduced curves agree
at all their crossings, which proves \eqref{III:eq:irreg}.
All other curves on a projective
$P$ have nonnegative intersection with $K_P$ by effectivity.

Finally take differences of the displayed expressions for $\sigma$ on overlaps and pull back
to the normalization of a test curve. Differences of the $\tau$ give a coboundary. The regular
differences of the $v$ form an additive cocycle whose differentials contribute zero, since
$\dd\colon H^1(\OO)\to H^1(\Omega^1)$ vanishes on a smooth projective complex curve by Hodge
theory. The remaining differences are $c_{PC}$ times the logarithmic derivatives of the
transition functions of local equations of $C$. Both $t$ and $x_C$ are frames of conormal
lines. This gives the plus sign in the first formula of \eqref{III:eq:indices}, also for a test
curve contained in the polar divisor.
\end{proof}

\begin{samepage}
\begin{corollary}[Propagation of weakness]\leavevmode\label{III:cor:weakall}%
If an external separatrix $S$ has a weak axis, all its axes are weak on $S$, the matrix $Q_S$
is singular, and $K_S$ is a positive multiple of the null cycle. In this case $N_S\cdot
K_S=0$. If $Q_S$ is negative definite, every ordinary ratio on $S$ is positive rational.
\end{corollary}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{III:proof:cor:weakall}
The vector of a nonzero $K_S$ has square zero by \eqref{III:eq:irreg}. Negative semidefiniteness
places it in the kernel, whose positive generator has full support. The assertion about $N_S$
now follows from \eqref{III:eq:indices}. If $Q_S$ is invertible, multiplying the integral vector
$(N_S\cdot D_a)_a$ by $Q_S^{-1}$ recovers the vector of indices. Rational ordinary ratios are
positive by Lemma~\ref{III:lem:indices}, cf.~\cite[\S7.2]{PereiraForms}.
\end{proof}

\subsection{Convergence and the field of definition}\label{III:sub:convergence-field-definition}

\begin{samepage}
\begin{lemma}[Convergence without weak axes]\leavevmode\label{III:lem:converge}%
If no axis is weak on $S$, then $S$ is the completion of a smooth analytic surface germ along
$D$. The algebraic data of the model and all the finite neighborhoods of $D$ on $S$ are
defined over a common finitely generated subfield $K\subset\CC$.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{III:proof:lem:converge}
In \eqref{III:eq:rec} we now have $a\ne0$ generically on every axis and $c/a$ constant outside
$\QQ_{>0}$. This includes $c=0$ on a strong saddle-node branch. Work on a small transverse
chart, or on a fixed circle in the axis parameter enclosing an exceptional point of the
calculation in a disk. The coefficients of $F/a,G/a$ in total degree $l$ are bounded there by
$C^{l+1}$. For $n\ge2$ we have $|n-c/a|\ge c_0 n$ with $c_0>0$.

Let $R(y,W)$ be a convergent series of order two with nonnegative coefficients majorizing both
nonlinear terms after division by $a$. Each derivative in the coefficient of degree $n$ in
\eqref{III:eq:rec} costs a factor at most $n$, absorbed by the divisor. A coefficientwise majorant
$W$ for $g$ is therefore given by
\[
        W=C_1\left(R(y,W)+(W+R(y,W))W/y\right)
\]
for $C_1$ large enough. Put $W=yV$ and divide by $y$. The right side has zero constant and
zero derivative in $V$ at the origin, so the implicit function theorem gives a convergent
majorant. The resulting exponential bounds on the circle hold inside by the maximum principle
since the coefficients are regular there by Lemma~\ref{III:lem:graph}. This proves convergence
also at the nodes.

The model, the forms, the axes with their marked points, the normal bundles of the axes and
the eigenlines use finitely much algebraic data. Take a common field of definition $K$ for
these data, enlarging it finitely as needed. In algebraic transverse coordinates all generic
graph coefficients are rational functions on the axis over $K$ by \eqref{III:eq:rec}. Adapted
parameters at a node can also be chosen algebraically. The ideal of the two axes is locally
generated by a smooth equation and, modulo it, the product of the branch equations, as one
sees by completion and Nakayama's lemma.

More intrinsically, each finite graph ideal is algebraic by GAGA. It is determined by its
generic ideals on the axes since the thickening is Cartier on a smooth surface and has no
embedded points. Taking the scheme-theoretic closures of the generic ideals over $K$ gives
descent to this same field at every order. On an affine chart
one can take the contraction by saturation away from the
finitely many omitted points, an operation commuting with
extension of the field. These descent statements use uniqueness
of the recurrence and regularity of the strips. Even if $a=0$
the divisor in \eqref{III:eq:rec} is the nonzero $-c$ at a general
point. Thus the field assertion for the finite ideals also
holds for weak graphs, with no assertion of convergence in
that case.
\end{proof}

\section{Incidences among compact sheets}\label{III:sec:weak}
\currentsection{Incidences among compact sheets}

In the next sections we assume that \emph{every external boundary matrix is negative
definite}. This is a hypothesis on the model. It implies by
Corollary~\ref{III:cor:weakall} that a weak side of an axis can
occur only on a compact sheet. In \sect{III:sec:mixed} we specify
which parts survive when this hypothesis is relaxed. Each $C_{ij}$ below denotes a single connected
intersection curve. We sum over all such curves if a pair of sheets meets more than once.

\subsection{Local rules for the indices}\label{III:sub:local-rules-indices}
Index all sheets, including each external separatrix with its own connected boundary. In this
section and the next $C_{ij}$ can also be a trace, viewed on sheet $i$ with opposite side $j$.
Put $N_i$ for the normal line of sheet $i$ and $K_i$ for its irregular divisor. At an ordinary
axis write $c_{iC}=-r_{ij}$ as in Lemma~\ref{III:lem:indices}. We call the incidence rational if
$r_{ij}\in\QQ$ and irrational otherwise, including nonreal ratios. Every rational ratio is
positive, and every ordinary trace is rational by Corollary~\ref{III:cor:weakall}. For $E_i$,
\eqref{III:eq:indices} reads
\begin{equation}\label{III:eq:self}
  E_i|_{E_i}\equiv
       -\sum_{\text{ordinary }ij}r_{ij}C_{ij}
       +\sum_{\text{weak on }i}c_{iC}C_{ij}.
\end{equation}
There is no strong term. In either sum the opposite sheet may be external.

At a fully ordinary triple the three weights have no nontrivial nonnegative integral relation
and $r_{ij}r_{jl}=r_{il}$. For three strong coordinates in \eqref{III:eq:saddle} the exponents
play the role of weights. At a triple containing saddle-node axes the two possibilities in
\eqref{III:eq:saddle} are
\begin{align}
    &\text{one weak sheet }i\text{ and two strong sheets }j,l,
                         && r_{jl}=k_{il}/k_{ij}, \label{III:eq:oneweak}\\
    &\text{two weak sheets }i,h\text{ and one strong sheet }j,
                         && k_{ij}=k_{hj}. \label{III:eq:twoweak}
\end{align}
These follow from $k_{ij}=\nu p_j$ with $\nu$ the order of the series in that normal form. In
particular if an ordinary $C_{ih}$ on $E_i$ meets $K_i$, the opposite sheet is weak on a
saddle-node axis there. It must be a compact invariant surface since an external weak
separatrix has only weak axes. Counting at each triple gives
\begin{equation}\label{III:eq:Kcompare}
                       K_i\cdot C_{ih}=K_h\cdot C_{hi}.
\end{equation}
A surface may be strong on one saddle-node axis and weak on another, but these two axes cannot
meet on it.

\subsection{Three sets of compact sheets}\label{III:sub:three-sets-compact-sheets}
Partition the compact invariant surfaces in the following order,
\[
 \begin{aligned}
 I_1&=\{i:K_i\ne0\},\\
 I_2&=\{i:K_i=0\text{ and some ordinary ratio on }E_i\text{ is irrational}\},\\
 I_0&=\{i:K_i=0\text{ and all ordinary ratios on }E_i\text{ are rational}\}.
 \end{aligned}
\]

On a surface in $I_2$ choose a rational linear functional on $\CC/\QQ$ that is nonzero
on one irrational ratio in \eqref{III:eq:self}. Applying it to the coefficients gives a
nontrivial numerical relation with rational coefficients among irrational corners. Both
effective parts occur by testing against an ample class, and both have nonnegative square
by numerical equivalence and absence of common components.

\section{Weights from the ordinary traces}\label{III:sec:weights}
\currentsection{Weights from the ordinary traces}

We now prove the numerical part of Proposition~\ref{III:prop:correction}. Here we assume that all external boundary matrices are negative definite.
By Corollary~\ref{III:cor:weakall} no external axis is weak. Weak axes on the compact primes
are still allowed.

Write $T_a$ for the ordinary traces, $i(a)$ for their compact sides, and $r_a$ for the
ordinary ratio on the compact side. The $r_a$ are positive rational. A \emph{trace block}
is a connected component of the union of the ordinary traces. Let $Q$ be the matrix of the
$T_a$ on their external separatrices, with one diagonal block for each trace block. It is
negative definite since it is a principal submatrix of the direct sum of the external boundary
matrices.

To see which correction $\Delta=\sum_i y_i E_i$ to seek, consider a surface $E_i$ with only
ordinary axes. By \eqref{III:eq:indices} we have
\[
 (L+\Delta)|_{E_i}\equiv
       \sum_j (y_j-r_{ij}y_i) C_{ij}
             +\sum_{a:\,i(a)=i}(1-r_a y_i)T_a .
\]
Making each coefficient vanish prescribes $y_i$ at a trace and propagates it along corners.
There are two issues. Propagation around a loop must return the original value, and
prescriptions from different traces must agree. We prove both assertions by allowing
independent variables on the trace blocks.

\subsection{Marking the compact surfaces}\label{III:sub:marking-compact-surfaces}
Begin by marking the surfaces in $I_1\cup I_2$ of \sect{III:sec:weak} and let $I$ be the set of
marked indices. We enlarge this set while preserving two properties.
\begin{enumerate}
\item Every unmarked surface belongs to $I_0$. Thus all its ordinary ratios are rational and
its saddle-node axes are strong on it.
\item Each marked surface carries a nonzero effective real divisor of nonnegative square
disjoint from the ordinary traces and from every ordinary corner to an unmarked surface.
\end{enumerate}
For $I_1$ the second property follows by using $K_i$ and \eqref{III:eq:Kcompare}, since no
external sheet is weak. For $I_2$ apply a rational functional to the coefficients of
\eqref{III:eq:self} modulo $\QQ$ as in \sect{III:sec:weak}, and take either part of a
nontrivial resulting relation. The two parts have nonnegative square by numerical equivalence.
An irrational corner cannot meet an ordinary trace since both trace ratios at the resulting
fully ordinary triple are rational. Nor can it meet an ordinary corner to $I_0$, by the ratio
product at a triple.

\subsection{Independent values on the trace blocks}\label{III:sub:independent-values-trace-blocks}
Give each unmarked surface a real variable $w_i$ and put $w_i=0$ on $I$. Give each trace block
its own real variable $z$, denoting its value on $T_a$ by $z_a$. Define on the compact
surfaces
\begin{equation}\label{III:eq:weightedD}
   D_i=w_i E_i|_{E_i}
        +\sum_{\substack{\text{ordinary }ij\\j\notin I}}
                         r_{ij}^{-1/2}w_j C_{ij}
        +\sum_{a:\,i(a)=i}r_a^{-1/2}z_aT_a ,
\end{equation}
where the first sum is over corners. On each external separatrix $S$ put
\[
          D_S=\sum_{T_a\subset S}\xi_aT_a,\qquad
                       \xi_a=\sqrt{r_a}\,w_{i(a)}-z_a/r_a .
\]
Here $D_i,D_S$ are auxiliary real divisors for this calculation.

\begin{samepage}
\begin{lemma}[Weighted intersection identity]\leavevmode\label{III:lem:weighted}%
For all choices of the variables one has
\begin{equation}\label{III:eq:weighted}
                            \sum_i D_i^2=-\xi^{\mathsf t} Q\xi ,
\end{equation}
where the sum runs over the compact invariant surfaces.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{III:proof:lem:weighted}
Expand the self term by \eqref{III:eq:self}, which contributes only on unmarked surfaces. On the
$i$ side of an ordinary corner with at least one unmarked end the coefficient is
$r_{ij}^{-1/2}w_j-r_{ij}w_i$. At an ordinary trace it is $r_a^{-1/2}z_a-r_aw_{i(a)}$. On the
external side the definition of $\xi_a$ is the same rule by reciprocity, taking $w_S=z_a$ on
that block. All other coefficients vanish. In particular, a corner with
irrational ratio has two marked ends, so no choice of square
root of a nonreal number enters the real divisors.

On every edge occurring here we have
\begin{equation}\label{III:eq:match}
               D_i\cdot C_{ij}=r_{ij}^{-1/2}D_j\cdot C_{ji},
\end{equation}
also for a trace with $j=S$. The endpoint terms agree by restriction of the other normal line
to the common curve. For this pairing on an external surface the sum of the terms $-z_a
T_a/r_a$ on a block is numerically $z_a$ times the normal line, by \eqref{III:eq:indices},
vanishing of the strong indices and disjointness from the other ordinary blocks. A third
variable contributes only at a fully ordinary triple. Its contributions agree by the ratio
product, and two meeting ordinary traces have the same $z$. This proves \eqref{III:eq:match}.
Pairing the two expanded coefficients with the respective intersections in $\sum_i
D_i^2+\sum_S D_S^2$ gives zero. Indeed, after factoring out $D_j\cdot C_{ji}$ the sum is
$r^{-1/2}(r^{-1/2}w_j-rw_i)+\sqrt r\,w_i-w_j/r=0$ where $r=r_{ij}$.
The result is \eqref{III:eq:weighted}.
\end{proof}

\begin{samepage}
\begin{lemma}[The rational weights]\leavevmode\label{III:lem:weights}%
There are nonnegative rational numbers $y_i$ on the compact primes with the following
properties.
\begin{enumerate}
\item Each surface of positive weight belongs to $I_0$. Every ordinary neighbor of such a
surface has positive weight and $y_j=r_{ij}y_i$ along their corner.
\item Every ordinary trace has $r_a y_{i(a)}=1$.
\item Each connected component of the union of the positive surfaces contains exactly one
trace block.
\end{enumerate}
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{III:proof:lem:weights}
At each stage keep the variables $w_i$ only in the connected components of the
ordinary graph on the unmarked surfaces which contain an ordinary trace. Set every other
$w_i$ equal to zero. On unmarked discarded components $D_i=0$.
If no ordinary trace occurs, zero weights already work. In
the other cases fix an ample $H_1$ and impose the square linear system
\[
                        D_i\cdot H_1=0
\]
for the retained vertices. For any solution, Hodge index gives $D_i^2\le0$ on the unmarked
surfaces. The same inequality holds on the marked ones by orthogonality to the divisor
in property (ii). Equation~\eqref{III:eq:weighted} and negative definiteness imply
\begin{equation}\label{III:eq:zeta}
                    \xi=0,\qquad D_i\equiv0\quad(i\notin I).
\end{equation}

If the matrix is singular, take a nonzero solution for $z=0$. Some unmarked $D_i$
has a nonzero coefficient in its expanded expression. Indeed if all coefficients vanished
then the $w_i$ would vanish at the traces and satisfy $w_j=r_{ij}^{3/2}w_i$ at every
ordinary edge between retained vertices. This would force the entire solution to be zero.
If the matrix is invertible, solve for arbitrary independent trace values $z$.

If for one such solution some unmarked $D_i$ has a nonzero coefficient in its expanded
expression, mark all such surfaces for this solution. We verify property (ii). The trace
coefficients are zero by \eqref{III:eq:zeta}. The remaining nonzero coefficients at a newly marked
$i$ give a nontrivial real numerical relation among ordinary corners. Both effective parts are
nonzero by intersection with an ample divisor, and each has nonnegative square by equivalence
to the other.

A corner $ij$ with nonzero coefficient cannot meet an ordinary trace. At that crossing the two
equations $\xi=0$ give $w_j=r_{ij}^{3/2}w_i$ by the triple rule, forcing its coefficient to
vanish. Nor can it meet an ordinary corner to a surface $l$ still unmarked after the
enlargement. At that fully ordinary triple the two zero coefficients out of $l$ again give
$w_j=r_{ij}^{3/2}w_i$. Thus either part of the relation supplies the required disjoint
divisor. Previously marked surfaces retain property (ii) as the unmarked set shrinks.

Repeat the test after every enlargement. The process terminates since the
number of surfaces is finite. At termination solutions exist for arbitrary $z$ and satisfy
\begin{equation}\label{III:eq:weightsw}
        w_j=r_{ij}^{3/2}w_i,\qquad
        z_a=r_a^{3/2}w_{i(a)} .
\end{equation}
The first identity holds on ordinary corners out of unmarked surfaces and the second at all
ordinary traces.

No ordinary trace can lie on a marked surface. In the graph of ordinary corners on the
unmarked surfaces, a component carrying a trace has no ordinary edge to a marked surface and
carries just one trace block. Indeed set $z=1$ on one block and zero on all others and
propagate \eqref{III:eq:weightsw}. Conversely all surfaces supporting one block lie in the same
graph component, since two meeting ordinary traces belong to a fully ordinary triple.

On each such component take $z=1$ on its block. Then $w_i>0$ throughout the component. Put
$y_i=w_i^{2/3}$ there, and $y_i=0$ outside these components. Equation~\eqref{III:eq:weightsw}
gives $y_j=r_{ij}y_i$ and $r_a y_{i(a)}=1$, proving rationality by propagation from a trace.
Two positive surfaces cannot meet along a saddle-node axis since one of them would be weak.
This proves (iii) for the union of surfaces as well as for the graph.
\end{proof}

\section{The corrected logarithmic normal line}\label{III:sec:corrected}
\currentsection{The corrected logarithmic normal line}

We now use the weights to compute restrictions to surfaces
and then the square on the threefold. These are different
computations. Restrictions alone test only the components
of the boundary.

\subsection{Restriction to the positive surfaces}\label{III:sub:restriction-positive-surfaces}
Call $E_i$ \emph{positive} when $y_i>0$. Put
\[
        \Delta=\sum_i y_iE_i,\qquad L=N-E,\qquad A=L+\Delta,
                \qquad T^{(i)}=\sum_{a:\,i(a)=i}T_a .
\]
At a saddle-node corner on a positive surface that surface is strong and the opposite surface
has weight zero. No saddle-node trace can occur on a positive surface, since an external
separatrix cannot be weak.

\begin{samepage}
\begin{proposition}[Restriction to a positive sheet]\leavevmode\label{III:prop:log}%
The zero set of $\alpha$ in $\Omega^1_Y(\log E)\otimes\OO_Y(L)$ has codimension at least
three. On each positive surface
\begin{equation}\label{III:eq:restrict}
 \begin{aligned}
       L|_{E_i}&=\OO_{E_i}(T^{(i)}),\\
       y_i E_i|_{E_i}+\sum_{j:\,y_j>0}y_j C_{ij}
                    &\equiv-T^{(i)},\qquad A|_{E_i}\equiv0.
 \end{aligned}
\end{equation}
Along each connected component $\Sigma$ of $\Supp\Delta$ there is a smooth hypersurface germ
$\TT$ transverse to $\Sigma$ in the normal crossings sense, with $\TT|_{E_i}=T^{(i)}$.
\end{proposition}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{III:proof:prop:log}
Away from the axes the form is nonzero in the logarithmic bundle, including at a regular point
of an invariant prime by saturation and invariance. It suffices to test general points of the
axes. At an ordinary corner division by the two compact equations leaves nonzero
logarithmic coefficients. At an ordinary trace division by just the compact equation
leaves a nonzero regular transverse coefficient. At a saddle-node corner the strong
logarithmic coefficient is a unit. At a saddle-node trace the external side is strong, so
division by the weak equation leaves the regular differential of the strong coordinate with
unit coefficient. These tests in the completed local rings prove the codimension assertion.

On a positive surface the residue of $\alpha$ has zero divisor the ordinary traces with
multiplicity one. Equivalently all the vanishing orders on this side in \eqref{III:eq:indices} are
one, and passage to $L$ subtracts the normal line and the corners. This gives the line
isomorphism in \eqref{III:eq:restrict}. Multiply \eqref{III:eq:self} by $y_i$ and use
Lemma~\ref{III:lem:weights}. The strong indices are zero, giving the second line.

Finally the convergent external sheets through the traces glue along the compact trace by
Lemmas~\ref{III:lem:graph} and~\ref{III:lem:converge}. Shrink their neighborhoods away from the rest
of $\Sigma$. The local coordinate descriptions give the asserted germ and transversality.
\end{proof}

\subsection{The square of the corrected class}\label{III:sub:square-corrected-class}

\begin{samepage}
\begin{proposition}[The threefold square]\leavevmode\label{III:prop:square}%
In numerical curve classes on $Y$ one has
\begin{equation}\label{III:eq:square}
                  L^2\equiv-L\Delta,\qquad A\Delta\equiv0,
                              \qquad A^2\equiv0 .
\end{equation}
\end{proposition}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{III:proof:prop:square}
Apply the localization formula of Baum and Bott \cite{BB},
as stated in \cite[Theorem~1.1]{CL}. With the transverse
residue formula of Corr\^ea and Louren\c{c}o
\cite[Theorem~1.2]{CL}, it gives
\[
                         N^2\equiv\sum_C\BB_C\,C ,
\]
where $\BB_C$ is the residue on a transverse section at a general point, a product point by
\sect{III:sec:model}. Here the polynomial is $c_1^2$, the
codimension of the foliation is one, and saturation excludes
divisorial singularities. Hence the relevant components of
the singular set have codimension two and their transverse
sections are two-dimensional. One can also apply the surface formula on a general very ample section. It
meets the axes transversely away from triples. Extra tangencies are isolated since incidence
and the specified tangent plane impose three conditions at a regular point. Thus the normal
line restricts unchanged. At an extra tangency Frobenius gives the form locally as a unit
times an exact differential. A Hamiltonian dual vector field has divergence zero and gives
zero residue. This computes the intersections with every very ample class.

Write $c_1,c_2$ and $g_1,g_2$ for the two indices and two vanishing orders at the axis in
question. We have
\begin{equation}\label{III:eq:bb}
                        \BB_C=c_1+c_2+2(g_1+g_2-1).
\end{equation}
At an ordinary axis this is the square of the trace divided by the determinant of the
transverse linear part, since $c_2=1/c_1$ and $g_1=g_2=1$. At a saddle-node the transverse
formal field can be taken as
\[
             u(x)\partial_x+y\partial_y,\qquad \ord_0u=k+1\ge2 ,
\]
by \eqref{III:eq:saddle} and multiplication by a unit. The weak index is $\Res_0(\dd x/u)$, the
strong one is zero and the vanishing orders are $k+1,1$. The Grothendieck residue is
\[
       \Res_0\frac{(u'+1)^2}{u}\,\dd x
                 =2(k+1)+\Res_0\frac{\dd x}{u},
\]
since $(u')^2/u$ is regular. Residues at an isolated zero depend on finite jets, allowing the
formal coordinates. Multiplication of the field by a unit scales its Jacobian modulo the
component ideal by the same unit, canceled by the denominator factors.

Expand $L^2=N^2-2NE+E^2$. By \eqref{III:eq:indices} each compact side of $C$ subtracts
$c_i+2g_i$ from \eqref{III:eq:bb}, and a corner adds back two. Corners thus contribute zero. At a
trace the external vanishing order is one, so the contribution is the external index. This is
zero on a strong branch and $-1/r_a=-y_{i(a)}$ on an ordinary trace. There is no axis with two
external sides. Hence
\[
                       L^2\equiv-\sum_a y_{i(a)}T_a\equiv-L\Delta
\]
by \eqref{III:eq:restrict}. To see the bookkeeping explicitly,
the contribution of a compact side to $-2NE+E^2$ is
$-2(c_i+g_i)+c_i$, before including the cross term of two
compact components. At a trace only this one summand is
present. The same restriction formula gives $A\Delta\equiv0$. Adding
$AL\equiv0$ proves the result.
\end{proof}

We have proved the numerical assertions. The next sections address the rounded divisors corresponding to the same $\Delta$.

\section{The trace and nef classes}\label{III:sec:trace}
\currentsection{The trace and nef classes}

If $\Delta=0$ the surjections \eqref{III:eq:lift} are immediate. Otherwise fix a connected
component $\Sigma$ of its reduced support. In \sects{III:sec:trace}{III:sec:lift} we include only
the surfaces of $\Sigma$ in the boundary, omitting all surfaces of weight zero. This
convention matters at saddle-node corners. Write
\[
                T=\TT\cap\Sigma,\qquad T^{(i)}=\TT|_{E_i}.
\]
The curve $T$ is the connected reduced union of the ordinary traces $T_a$ on these surfaces.
Let $Q$ now denote its negative definite matrix on $\TT$. We have
\[
   Q_{aa}=E_{i(a)}\cdot T_a,\qquad Q_{ab}=\#(T_a\cap T_b)\quad(a\ne b).
\]
The self-intersection of $T_a$ on $E_{i(a)}$, denoted $b_a$, satisfies
\begin{equation}\label{III:eq:ba}
                     b_a=-\sum_b Q_{ab}\,y_{i(b)} .
\end{equation}
Indeed it is the degree of the external normal line on $T_a$. Use \eqref{III:eq:indices},
$1/r_b=y_{i(b)}$ and the zero strong indices. All other ordinary blocks are disjoint.

There are two ways a class in $H^1$ of a union of surfaces can be nonzero. It can be detected
on a component, or it can come from the gluing of sections along the double curves. In
\sect{III:sec:lift} we handle the first possibility by a numerical vanishing lemma and the second
by restricting local systems to the trace. We prove the numerical assertion here and the assertion about local systems in
\sect{III:sec:oriented}.

\subsection{A numerical vanishing lemma}\label{III:sub:numerical-vanishing-lemma}
For real variables $u_i,z$, substitute $w_i=y_i^{3/2}u_i$ in \eqref{III:eq:weightedD} and give
this block the value $z$, with all other variables zero. Dividing $D_i$ by $\sqrt{y_i}$ and
using \eqref{III:eq:restrict} gives
\begin{equation}\label{III:eq:balance}
 \begin{aligned}
         P_i&=\sum_j y_j(u_j-u_i) C_{ij}+(z-u_i)T^{(i)},\\
         \sum_i y_i P_i^2&=-\xi^{\mathsf t}Q\xi,\qquad
                          \xi_a=y_{i(a)}(u_{i(a)}-z).
 \end{aligned}
\end{equation}
Indeed no ordinary corner out of the positive component goes to a surface outside it. The
vanishing below uses only agreement about which corner degrees are zero.

\begin{samepage}
\begin{lemma}[Vanishing of nef classes]\leavevmode\label{III:lem:nef}%
Let $\kappa_i$ be nef real numerical divisor classes on $E_i\subset\Sigma$ with $\kappa_i\cdot
T^{(i)}=0$. Suppose at every corner
\[
             \kappa_i\cdot C_{ij}>0\quad\Longrightarrow\quad\kappa_j\ne0 .
\]
Then all the $\kappa_i$ vanish.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{III:proof:lem:nef}
Suppose the set $J$ of indices with $\kappa_i\ne0$ is nonempty. Give the directed edge
$i\to j$ weight $y_i y_j(\kappa_i\cdot C_{ij})$, summing over parallel edges.
No positive weight leaves $J$. There are nonnegative numbers $s_i$ supported in $J$ with
sum one such that after multiplying each weight by the $s_i$ of its source, incoming and
outgoing sums agree at every vertex. Indeed form the rate matrix on $J$ by putting the
negative of each outgoing sum on the diagonal. Add a sufficiently small positive multiple
of this matrix to the identity to obtain a stochastic matrix
$P$. For a row probability vector $v$, take a limit point
of $N^{-1}\sum_{k=0}^{N-1}vP^k$. Multiplying these averages
by $P$ changes them by $(vP^N-v)/N$, which tends to zero.
The limit point is stationary. This works even when the
directed graph is reducible.
Put $K_i'=s_i\kappa_i$. Collecting the coefficients of each $u_i$ in \eqref{III:eq:balance} gives
\[
                         \sum_i y_i K_i'\cdot P_i=0
\]
for every choice of $u_i$ with $z=0$. Fix an ample divisor $H_1$ on $Y$. With $z=0$ choose
$u_i$ so that
\[
                       P_i\cdot H_1=K_i'\cdot H_1.
\]
The off-diagonal entries of this system are sums of $y_j(C_{ij}\cdot H_1)$. Each diagonal
entry is the negative sum of the other entries of its row minus $T^{(i)}\cdot H_1$. The graph
is connected, and at least one $T^{(i)}\cdot H_1$ is positive. At a nonnegative maximum of a
solution with nonnegative right sides the adjacent entries must all equal that maximum, and a
positive maximum is impossible at a trace. This maximum principle gives invertibility and
$u_i\le0$, with strict negativity everywhere if any right side is positive.

Hodge index, the balance identity and \eqref{III:eq:balance} give
\[
        0\ge \sum_i y_i(K_i'-P_i)^2
               =\sum_i y_i(K_i')^2-\xi^{\mathsf t}Q\xi\ge0 .
\]
Negative definiteness forces $\xi=0$, so $u_i=0$ on every surface with a trace. No right side
can therefore be positive. By choice of the $s_i$ at least one $K_i'$ is nonzero. A nonzero nef class has positive intersection with an ample class by Hodge index, a contradiction.
\end{proof}

\begin{corollary}[Paired vanishing]\leavevmode\label{III:cor:paired}
The same conclusion holds for nef real $(1,1)$-classes if
$\kappa_i\cdot T^{(i)}=0$ and at every corner
$\kappa_i\cdot C_{ij}=0$ exactly when
$\kappa_j\cdot C_{ji}=0$.
\end{corollary}
\begin{proof}\leavevmode\phantomsection\label{III:proof:cor:paired}
For this version there is a useful direct choice of weights.
Positive directions occur in pairs. On each connected component
of the positive edges the stochastic matrix obtained by adding
a small multiple of the rate matrix to the identity is
irreducible, so it has a strictly positive stationary vector.
Take any positive weight on isolated vertices. Thus one can
take every $s_i>0$ in the proof of Lemma~\ref{III:lem:nef}.
The Hodge index inequality used there holds on real
$H^{1,1}$ by the Hodge--Riemann relations. A nef class has
nonnegative square and is zero if it is orthogonal to an ample
class. The same maximum principle forces all $s_i\kappa_i$,
hence all $\kappa_i$, to be zero.
\end{proof}

\section{Restriction of flat sections to the trace}\label{III:sec:oriented}
\currentsection{Restriction of flat sections to the trace}

Our aim is to extend sections from the trace without first
identifying the fundamental groups. The finite-monodromy
case admits a positive definite norm. Once it is proved, a
specialization of matrices gives the relative statement for
arbitrary linear monodromy.

\subsection{The real oriented blowup}\label{III:sub:real-oriented-blowup}
In a neighborhood of $\Sigma$ let $b$ be the real oriented blowup of $\Sigma\cup\TT$. In local
coordinates this replaces each boundary coordinate by its radius and angle, keeping the angle
at radius zero. Set
\[
      U=b^{-1}(\Sigma),\quad U_i=b^{-1}(E_i),\qquad
      V=b^{-1}(T),\quad V_a=b^{-1}(T_a).
\]
The spaces $U,V$ are compact and connected, by connectedness of the underlying unions and of
the torus fibers. We use the face covers by the $U_i$ and $V_a$, taking intersection faces
component by component. They have the homotopy type of finite CW complexes. Compatible
triangulations of the compact manifolds with corners and their faces give the Mayer--Vietoris
complexes for these covers.

The interior of a face is a bundle of normal circles, one for each defining divisor, over the
open stratum. Inclusion of that interior is a homotopy equivalence by collars. Thus $U_i$ may
be treated as the normal circle bundle over the complement in $E_i$ of its corners in $\Sigma$
and its traces. On a double face there are two normal circles and at a triple point three.
Inclusion of a smaller face corresponds on a collar to approaching a missing divisor with a
prescribed angle. The same descriptions hold for $V$.

\begin{samepage}
\begin{theorem}[Restriction of flat sections]\leavevmode\label{III:thm:trace}%
For every finite-dimensional complex local system $\mathcal W$ of finite monodromy on $U$ the
restriction
\[
                        H^0(U,\mathcal W)\longrightarrow H^0(V,\mathcal W)
\]
is surjective. Consequently the image of $\pi_1(V)$ surjects onto every finite quotient of
$\pi_1(U)$.
\end{theorem}
\end{samepage}

We prove a version of \eqref{III:eq:balance} with vector coefficients. The main issue is that
these vectors are defined on the faces and can have monodromy about the curves missing from
the open strata.

\subsection{Minimization and intersection with local coefficients}\label{III:sub:minimization-intersection-local-coefficients}
Fix an invariant positive Hermitian form for the finite representation and let $z$ be a flat
section on $V$. Among flat sections $u_i$ on the individual faces $U_i$ minimize
\begin{equation}\label{III:eq:energy}
    \sum_{i<j} y_i y_j(H_1\cdot C_{ij})\|u_i-u_j\|^2
      +\sum_a y_{i(a)}(H_1\cdot T_a)\|u_{i(a)}-z\|^2 .
\end{equation}
Each difference is taken on the corresponding intersection face and its norm is constant
there. The sum over corners includes all components. A minimum exists by finite-dimensional
least squares. On $E_i$ use the expression
\begin{equation}\label{III:eq:vecP}
        P_i=\sum_j y_j(u_j-u_i)C_{ij}
                       +\sum_{a:\,i(a)=i}(z-u_i)T_a .
\end{equation}
The coefficient of each curve is flat on its face and fixed by its normal circles.

The part of $\mathcal W|_{U_i}$ invariant under the normal circle of $E_i$ descends to a
finite local system on the complementary open surface in $E_i$ by the homotopy exact sequence
of the circle bundle. Let $W_i$ be a fiber of that system and $\Gamma_i$ its finite monodromy
group. A flat section on $U_i$ is a vector in $W_i^{\Gamma_i}$. Every coefficient of
\eqref{III:eq:vecP} belongs to the descended system along its own curve and is invariant under the
meridian of that curve.

Take the finite Galois cover trivializing this descended system, normalize $E_i$ in the cover
and resolve equivariantly. For example, tensor all translates
of a very ample line on the normalization and use the resulting
equivariant embedding. Apply the equivariant embedded resolution
of \cite[Theorem~1.0.2]{Wlod} in characteristic zero. The
ambient blowups are projective. This gives a smooth projective surface and a generically finite map
$q\colon\wt E_i\to E_i$, since the finite cover of the open smooth quasi-projective
surface is algebraic by the Riemann existence theorem
\cite[Theorem~21.3]{Milne}. For a curve $C$ with coefficient $a_C$ in \eqref{III:eq:vecP} take its
total pullback with multiplicities, transporting $a_C$ to each branch in the trivializing
cover.

We justify the coefficient on exceptional curves over a crossing. In a bidisk at a crossing
the open complement is a product of punctured disks. Both meridians fix $a_C$, one by normal
invariance and the other by continuation along the punctured curve. Thus $a_C$ extends as a
flat value on that complement. On each connected local lift it is one constant vector in
$W_i$, which assigns the value to the entire corresponding exceptional configuration.
Normalization separates the different local branches. Away from crossings the same argument
uses the punctured normal disk. The prescription is compatible with continuation along a
lifted curve.

Denote the resulting vector-valued divisor by $\wt P_i$ and put $P_i^2=\wt P_i^2/\deg q$,
contracting coefficients with the real part of the Hermitian product. Two components of the
total pullback of the same curve which meet have the same coefficient. All coefficients over
that curve have the same norm. Thus the self term is $C^2\|a_C\|^2$ by projection. At a
crossing of different curves the two values are transported together, so the scalar pairing is
the same over the point by unitarity. The sum of the local intersection contributions is the
original contribution times $\deg q$. Indeed contracted curves of the second pullback have
zero intersection with the total first pullback. On curves dominating the second curve use
degrees on the normalizations and count all preimages of the given point. The degrees weighted
by the pullback multiplicities sum to $\deg q$. This also accounts for intersecting
exceptional parts.

\begin{samepage}
\begin{lemma}[Hodge index with coefficients]\leavevmode\label{III:lem:vecHodge}%
For a minimizing family in \eqref{III:eq:energy} each $P_i^2\le0$.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{III:proof:lem:vecHodge}
The vector $\wt P_i\cdot q^*H_1$ is invariant by equivariance. For $v\in W_i^{\Gamma_i}$ its
real pairing with $v$, divided by $\deg q$, is
\[
                    \sum_C(H_1\cdot C)\Rea\langle a_C,v\rangle
\]
by the preceding projection calculation. Multiplying by $-2y_i$ gives the derivative of
\eqref{III:eq:energy} under $u_i\mapsto u_i+t v$. It vanishes for every invariant test vector, so
$\wt P_i\cdot q^*H_1=0$. Each real scalar component is orthogonal to $q^*H_1$, a class of
positive square. Surface Hodge index gives the asserted inequality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{III:thm:trace}]\leavevmode\phantomsection\label{III:proof:thm:trace}
Expand $\sum_i y_iP_i^2$ using these pairings. On a corner $C=C_{ij}$ pair $P_i\cdot C$ with
$u_j-u_i$ on the common face. In this pairing $P_i\cdot C$ is given by
\begin{equation}\label{III:eq:cornervec}
 \begin{aligned}
       &y_i(E_i\cdot C)u_i+y_j(E_j\cdot C)u_j\\
       &\hspace{10mm}+\sum_{\substack{p\in C\cap E_l\\l\ne i,j}}y_l u_l(p)
                            +\sum_{p\in C\cap\TT}z(p).
 \end{aligned}
\end{equation}
To get this expression collect the $u_i$ terms using \eqref{III:eq:restrict} intersected with $C$.
Each point term is tested against the value of the testing vector on the corresponding torus.
This convention avoids identifying distinct fibers by arbitrary paths.
Formula~\eqref{III:eq:cornervec} is symmetric in $i,j$. In the square the other factors are $y_i
y_j(u_j-u_i)$ and its negative, so these contributions cancel.

Along $T_a$ put $\xi_a=y_{i(a)}(u_{i(a)}-z)$. The analogous expression for $P_{i(a)}\cdot T_a$
in the pairing with $\xi_a$ is
\[
                   Q_{aa}\xi_a+
                          \sum_{b\ne a}\sum_{p\in T_b\cap T_a}\xi_b(p)
\]
by \eqref{III:eq:ba}. Thus the identity with vector coefficients becomes
\[
   \sum_i y_iP_i^2=-\sum_a Q_{aa}\|\xi_a\|^2
       -2\sum_{a<b}\sum_{p\in T_a\cap T_b}
                    \Rea\langle\xi_a(p),\xi_b(p)\rangle .
\]
Cauchy--Schwarz bounds the right side below by $-v^{\mathsf t}Qv$ with $v_a=\|\xi_a\|$. By
Lemma~\ref{III:lem:vecHodge} and negative definiteness we have $\xi_a=0$ on every trace.

The minimizing equations express $u_i$ as a weighted average of the orthogonal projections of
neighboring values and trace values onto the subspaces of flat sections on $U_i$. The
coefficients are the incident weights in \eqref{III:eq:energy} divided by their sum. All
projections have norm at most one. By the maximum principle and connectedness, no $\|u_i\|$
exceeds $\|z\|$. Equality holds at a vertex with a trace. For $z\ne0$ equality in the average
forces every neighbor to have the same value on its common face, since both projection and
averaging must preserve the maximal norm. This propagates over the connected graph. For $z=0$
we may take all sections zero. The sections glue to the required flat extension.

Finally apply the result to the regular permutation representation of a finite quotient of
$\pi_1(U)$. A proper subgroup would have a space of invariants of dimension larger than one.
The extension statement therefore gives the claimed surjectivity.
\end{proof}

\subsection{Arbitrary linear monodromy}\label{III:sub:arbitrary-linear-monodromy}

\begin{samepage}
\begin{corollary}[Linear monodromy]\leavevmode\label{III:cor:relative}%
For every finite-dimensional complex local system $\VV$ on $U$ one has
\begin{equation}\label{III:eq:rel}
                             H^1(U,V;\VV)=0 .
\end{equation}
\end{corollary}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{III:proof:cor:relative}
For any complex linear representation of $\pi_1(U)$ a vector fixed by the image of $\pi_1(V)$
is fixed by the whole group. The same holds for a fixed point of an affine action by using
homogeneous coordinates, adjoining one last coordinate fixed
at $1$. Indeed take the finitely generated subring of $\CC$ generated by the
entries of a finite set of generators and their inverses and the coordinates of the specified
vector. If an element moves the vector, invert one nonzero component of the difference.
Specialize to a finite residue field of this nonzero finitely generated $\ZZ$-algebra. The
resulting finite quotient fixes the reduced vector on the subgroup but moves it on the full
group, contrary to Theorem~\ref{III:thm:trace}.

The linear assertion gives surjectivity in degree zero. A one-cocycle is the translation part
of an affine action with the prescribed linear part. Its restriction is a coboundary precisely
when the subgroup fixes an origin, hence so does the full group. This gives injectivity in
degree one. Here cohomology with local coefficients agrees with group cohomology in degree one
by the simply connected universal cover. The exact sequence of the pair proves \eqref{III:eq:rel}.
\end{proof}

\section{Cohomology of the rounded divisors}\label{III:sec:lift}
\currentsection{Cohomology of the rounded divisors}

We prove the lifting statement \eqref{III:eq:lift} by filtering each rounded divisor by reduced
unions of components. The first step is a vanishing theorem for one such union. We shall use
Kawamata's covering construction
\cite[Theorem~17]{Kaw81}, \cite[Lemma~3.17]{EV92} here
and in \sect{III:sec:connection}. We spell out the choice
of a common Galois cover for all the components.

\begin{samepage}
\begin{lemma}[Adapted cover]\leavevmode\label{III:lem:cover}%
Let $P$ be a smooth projective variety with a simple normal crossings divisor of smooth
components $F_l$. For every integer $m>0$ there is a finite Galois cover $q\colon P'\to P$
with smooth projective source such that every $q^*F_l$ is divisible by $m$.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{III:proof:lem:cover}
Put $n=\dim P$. For each $l$ choose $n$ general auxiliary divisors $H_{lj}$ in a very ample
system $|mH-F_l|$ with $H$ sufficiently positive. The whole collection together with the $F_l$
is simple normal crossings by Bertini. In particular no point of $F_l$ belongs to all $H_{lj}$
for this $l$. Take the normalization in the compositum obtained by adjoining $m$-th roots of
sections cutting out $F_l+H_{lj}$ in rational frames given by $m$-th powers of frames of
$\OO(H)$.

Locally in a small polydisk every unit has an $m$-th root. At a point of $F_l$ one auxiliary
equation in the group is a unit, giving the root of the $F_l$ coordinate separately. This then
gives each auxiliary coordinate root separately as well. Off $F_l$ the latter assertion is
immediate. The local normalized cover is thus a disjoint union of coordinate power maps,
proving smoothness and divisibility. The finite field extension is Galois since the roots of
unity lie in the ground field.
\end{proof}

\subsection{Vanishing on a reduced union}\label{III:sub:vanishing-reduced-union}
Continue to use $\Sigma,\TT,T$ from \sect{III:sec:trace}. A line near $\Sigma$ may be holomorphic,
since its restrictions to the projective strata and compact infinitesimal neighborhoods are
algebraic by GAGA.

\begin{samepage}
\begin{proposition}[A single reduced layer]\leavevmode\label{III:prop:layer}%
Let $M$ be a line bundle near $\Sigma$ and let $0<r\le1$, $0\le\delta_i<1$ be rational. Assume
\begin{equation}\label{III:eq:frac}
                  M+r\TT+\sum_i\delta_i E_i
\end{equation}
is numerically trivial on every $E_i$ of $\Sigma$. Put $S_0=\bigcup_{\delta_i=0}E_i$ with its
reduced structure. Then
\[
                               H^1(S_0,M|_{S_0})=0 .
\]
\end{proposition}
\end{samepage}

We separate the integral part of the trace coefficient. Set $\epsilon=1$ for $r=1$ and
$\epsilon=0$ otherwise. Write
\[
                     B=M+\epsilon\TT,\qquad r'=r-\epsilon .
\]
The fractions for $B$ now belong to $[0,1)$. There is nothing to prove if $S_0$ is empty. Let
$v\in H^1(S_0,M|_{S_0})$.

\begin{samepage}
\begin{lemma}[Component classes]\leavevmode\label{III:lem:classcomponent}%
The image $v_i$ of $v$ in $H^1(E_i,B|_{E_i})$ vanishes for every component $E_i$ of $S_0$.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{III:proof:lem:classcomponent}
Put
\[
                 \Theta_i=r'T^{(i)}+\sum_{j:\,\delta_j>0}\delta_j C_{ij}.
\]
This divisor has simple normal crossings support. Use Lemma~\ref{III:lem:cover} with a common
denominator to take a smooth finite Galois cover $p_i\colon S_i\to E_i$ for which
$p_i^*\Theta_i$ is integral. The line
\[
                    B_i'=p_i^*(B|_{E_i})+p_i^*\Theta_i
\]
is numerically trivial by \eqref{III:eq:frac} and admits a flat unitary metric. The map
\begin{equation}\label{III:eq:inject}
                 H^1(E_i,B|_{E_i})\longrightarrow H^1(S_i,B_i')
\end{equation}
is injective. Indeed the normalized trace splits the inclusion into the finite pushforward.
After removal of the $B$ factor, poles allowed upstairs have orders strictly smaller than the
respective ramification indices. An invariant average is regular since its order is divisible
by that index along each prime. Use normality in higher codimension. Since $p_i$ is finite
there is no higher direct image term, so the splitting of
sheaves gives the claimed injection on cohomology.

The conjugate of the image of $v_i$ is represented by a
holomorphic one-form $\beta_i$ with values in $(B_i')^\vee$,
closed in flat frames. Indeed take the harmonic $(0,1)$
representative on the compact K\"ahler surface $S_i$
\cite[VI, Theorems~7.2 and~8.5]{Dem}. In unitary parallel
frames the ordinary K\"ahler identity for the Laplacians
holds componentwise. Conjugation using the metric therefore
gives a harmonic $(1,0)$-form for the dual flat line.
Conversely, holomorphic one-forms in such frames are harmonic.
This also proves the functoriality used below, since their
pullbacks are holomorphic. Put
\[
          \kappa_i=\frac1{\deg p_i}(p_i)_*
                   [\ii\,\beta_i\wedge\overline{\beta_i}]
\]
using the flat metric for contraction. Set $\kappa_i=0$ for components outside $S_0$. These
are viewed as numerical divisor classes by orthogonal projection onto the real
N\'eron--Severi space. Their pairings with curves are unchanged and nonnegative by
pullback, so they are nef. If $\kappa_i=0$, integrating against the pullback of an ample class
gives $\beta_i=0$. Here projection is defined because
the intersection form on the real N\'eron--Severi space is
nondegenerate by Hodge index. In the special case in which
$E_i$ is exceptional for a composition of smooth blowups of
a threefold one can dispense with projection. It is birational
to a plane or a ruled surface, so $H^{2,0}(E_i)=0$, and the
Lefschetz theorem on $(1,1)$-classes gives the divisor class
directly.

At a curve with positive coefficient in $\Theta_i$ the intersection with $\kappa_i$ is zero.
The map of line bundles upstairs used in \eqref{III:eq:inject} vanishes on every curve over it.
Hence the cohomology class restricts to zero there, and the holomorphic form vanishes on its
normalization by functoriality of unitary Hodge decomposition. The same argument works on
$T^{(i)}$ when $r=1$, since $v_i$ comes from $B-\TT$. Thus $\kappa_i\cdot T^{(i)}=0$, and
vanishing on a corner with one end outside $S_0$ holds on both sides.

On a common corner of two components of $S_0$, compare the normalizations of curves upstairs
over the corner on a common smooth finite cover of it. Neither $\Theta_i$ nor $\Theta_j$
contains the common corner. The restricted twists come from the same line $B$ by adding the
same fractional point divisor, now with integral pullback. The points are the other boundary
crossings, with identical fractions on both sides. The two classes are images of the same
restriction of $v$. Thus their vanishing agrees, since further finite pullback of cohomology
on curves is injective by trace. Comparing every pair of covering components and using the
nonnegative integrals gives simultaneous vanishing of the two intersections. This uses no
choice of compatible metrics on different surfaces.

The hypotheses of Lemma~\ref{III:lem:nef} hold. Hence all $\kappa_i$ vanish, the forms $\beta_i$
are zero, and \eqref{III:eq:inject} proves that $v_i=0$.
\end{proof}

\subsection{A local system recording the fractions}\label{III:sub:local-system-recording-fractions}
Choose a common denominator $m$ and put
\[
                 G=mB+mr'\TT+\sum_i m\delta_iE_i .
\]
This line is numerically trivial on every component of $\Sigma$. It is the holomorphic line of
a local system on $\Sigma$ unitary on each component. Indeed take unitary flat structures on
the individual restrictions. The gluing isomorphisms are parallel on each compact connected
intersection, since a holomorphic isomorphism of unitary flat lines on a compact curve is
parallel. The cocycle condition holds at the triple points. Thus local parallel frames glue to
a local system, with no restriction on the moduli of its monodromy around cycles of
components.

Write $G$ multiplicatively as
\[
                  B^{\otimes m}\otimes\bigotimes_D\OO(D)^{a_D},
\]
where $D$ runs over the components of $\Sigma$ and the transverse hypersurface $\TT$, with
$a_D=m\delta_i$ or $mr'$. Choose smooth metrics. For the canonical section $s_D$ of $\OO(D)$
the angular section $s_D/\|s_D\|$ extends continuously and without a zero on the real oriented
blowup. Multiplying by the indicated powers of these angular sections identifies
$(b^*B)^{\otimes m}$ with $b^*G$ over $U$.

Give the root line the induced flat structure by taking local continuous $m$-th roots of flat
frames through this identification. Their changes are locally constant. This gives a rank-one
local system $\VV$ on $U$. Its monodromy about the normal circle of $D$ is
\begin{equation}\label{III:eq:circle}
                       \exp(-2\pi\ii\,a_D/m)
\end{equation}
since the corresponding base loop for $G$ is constant.

\pagebreak[1]
\begin{samepage}
\begin{lemma}[Flat sections on a face]\leavevmode\label{III:lem:face}%
Let $P$ be a compact connected component of an intersection stratum in $\Sigma$, with or
without $\TT$. If a divisor containing $P$ has nonzero fraction, $H^0(b^{-1}(P),\VV)=0$.
Otherwise there is a natural identification
\[
                    H^0(P,B|_P)=H^0(b^{-1}(P),\VV)
\]
compatible with restriction among strata whose containing fractions vanish.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{III:proof:lem:face}
In the first case use the normal circle and \eqref{III:eq:circle}. In the second case, if $P$
meets another divisor of positive fraction the same circle at the intersection kills all flat
sections. There are also no nonzero holomorphic sections on $P$, since $B|_P$ is numerically
the negative of a nonempty effective rational divisor. For a surface test against an ample
class. For a point this case cannot occur.

Otherwise $B|_P$ is numerically trivial and the isomorphism of its $m$-th power with $G|_P$
uses only nowhere zero $s_D$. It gives a unitary flat structure on $B|_P$, whose holomorphic
sections are exactly the parallel sections. To pass from the holomorphic identification to the
angular one multiply their pullbacks by
\[
                          \prod_{a_D>0}\|s_D\|^{a_D/m}.
\]
The factors here come from $P$, and the fibers of the face over $P$ are connected. This gives
exactly its flat sections and is compatible with every restriction where the sections can be
nonzero.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{III:prop:layer}]\leavevmode\phantomsection\label{III:proof:prop:layer}
If $\epsilon=0$, resolve $M|_{S_0}=B|_{S_0}$ by the alternating sequence of components, double
curves and triple points of the normal crossings union. If $\epsilon=1$, first use the
two-term complex
\[
                B|_{S_0}\longrightarrow B|_{S_0\cap\TT}
\]
with first term in degree zero. Its kernel is $M|_{S_0}$ and it is exact in degree one since
$\TT$ is transverse and Cartier there. Resolve each term in turn by the alternating sequence.
Exactness follows from the coordinate equations for a normal crossings union.

Let $C^\bullet$ be the complex of global sections of this resolution. Its terms are the
sections of $B$ on the components in degree zero, on their double curves in degree one and on
their triple points in degree two. For $\epsilon=1$ it also has sections on trace curves in
degree one and at trace crossings in degree two, with the sign of the mapping cone. The
hypercohomology spectral sequence gives an exact sequence
\[
 0\longrightarrow H^1(C^\bullet)\longrightarrow H^1(S_0,M|_{S_0})
   \longrightarrow\bigoplus_{E_i\subset S_0}H^1(E_i,B|_{E_i}).
\]
Indeed $E_2^{1,0}=H^1(C^\bullet)$ has no incoming or outgoing higher differential, and
$E_\infty^{0,1}$ is a subspace of $E_1^{0,1}$. Lemma~\ref{III:lem:classcomponent} kills the image
of $v$ on the right. We are left with $H^1(C^\bullet)$.

By Lemma~\ref{III:lem:face} the complex $C^\bullet$ is the row of flat sections for the face
covers of $(U,V)$ with coefficients $\VV$. Indeed $V\cap U_i$
is the disjoint union of the $V_a$ with $i(a)=i$, and the
alternating restriction maps on intersections agree with those
of the algebraic resolution. Faces containing a component of $\Sigma$ outside
$S_0$ have zero flat sections by their fractional meridian. For $\epsilon=0$ the trace faces
likewise contribute zero since $r'>0$. For $\epsilon=1$ their sections are the relative data
shifted up one degree. The Mayer--Vietoris spectral sequence of the face covers now gives
\[
                  H^1(C^\bullet)\lhook\joinrel\longrightarrow H^1(U,V;\VV),
\]
again because no higher differential touches $(1,0)$. More explicitly,
use the alternating complexes of cochains on the intersection
faces of $U$ and of $V$, placing the complex for $V$ one
column to the right in the cone of restriction. They compute
relative cohomology by the compatible triangulations.
Taking vertical cohomology first gives the stated row in
degree zero. This first-quadrant filtration gives the injection
without requiring any higher cohomology of a face to vanish.
The target is zero by
Corollary~\ref{III:cor:relative}. Hence $v=0$.
\end{proof}

\subsection{The two integral powers}\label{III:sub:integral-powers}

\begin{proof}[Proof of the cohomology assertion of Proposition~\ref{III:prop:correction}]\leavevmode\phantomsection\label{III:proof:prop:correction}
Propositions~\ref{III:prop:log} and~\ref{III:prop:square} prove the logarithmic and numerical
assertions. To prove \eqref{III:eq:lift} it suffices by the restriction sequence to show
\begin{equation}\label{III:eq:thick}
         H^1\bigl(\lceil j\Delta\rceil,\OO(-jL)\bigr)=0,\qquad j=1,2 .
\end{equation}
Different connected components of $\Supp\Delta$ can be treated independently. Work near one
$\Sigma$, suppressing the others.

Filter $\lceil j\Delta\rceil$ by the jumps of $\lceil t\Delta\rceil$ for $0\le t<j$.
Immediately to the right of a jump time $t$ the added reduced union is
$S_0=\bigcup_{ty_i\in\ZZ}E_i$. The kernel of restriction from the new thickening to the
preceding one, after tensoring with $\OO(-jL)$, is
\begin{equation}\label{III:eq:layer}
                    \OO_{S_0}(-jL-\lceil t\Delta\rceil).
\end{equation}
This is the sequence of the two effective Cartier divisors. Only finitely many jumps occur.
Whenever $0<j-t\le1$, apply Proposition~\ref{III:prop:layer} with
\[
                   r=j-t,\qquad\delta_i=\lceil ty_i\rceil-ty_i.
\]
Condition~\eqref{III:eq:frac} follows from $L|_{E_i}\equiv\TT|_{E_i}$ and
$\Delta|_{E_i}\equiv-\TT|_{E_i}$. This gives \eqref{III:eq:thick} for $j=1$. For $j=2$ the jumps
$1\le t<2$ give the vanishing for the kernel of restriction to $Z_0=\lceil\Delta\rceil$.

For the earlier jumps $0\le t<1$ add $\TT$ in \eqref{III:eq:layer} with $j=2$ and use $r=1-t$. We
obtain
\[
                         H^1(Z_0,\OO(-2L+\TT))=0.
\]
Since $\TT$ is Cartier on $Z_0$, removing it reduces the proof to
\begin{equation}\label{III:eq:rounded}
                 H^0(Z_0\cap\TT,\OO(-2L+\TT))=0 .
\end{equation}
The intersection is a possibly nonreduced curve on the smooth surface $\TT$. Put
$\Delta_T=\Delta|_{\TT}=\sum_a y_{i(a)}T_a$. Then $Z_0|_{\TT}=\lceil\Delta_T\rceil$. On every
$T_a$ the degree of $-2L+\TT$ equals $-b_a=\Delta_T\cdot T_a$ by \eqref{III:eq:restrict} and
\eqref{III:eq:ba}.

Suppose a nonzero section in \eqref{III:eq:rounded} exists. Denote its order at each generic point
by $v_a$, taking the full rounded multiplicity where it is zero. Put
\[
              V_0=\sum_a v_aT_a,\qquad R=\lceil\Delta_T\rceil-V_0 .
\]
The cycle $R$ is nonzero since a Cartier curve on a smooth surface has no embedded points. The
section vanishes on $V_0$ by the same purity, so the exact sequence of the two cycles gives a
section on $R$ after subtracting $V_0$ from the line bundle. Its restriction to every reduced
component of $R$ is generically nonzero. Hence
\[
             (\Delta_T-V_0)\cdot T_a\ge0 \qquad(T_a\subset\Supp R).
\]
The coefficients of $\Delta_T-V_0$ are strictly positive on $\Supp R$ and nonpositive
elsewhere. Deleting the nonpositive terms can only increase the indicated intersections, since
distinct curves intersect nonnegatively. The resulting nonzero effective divisor has
nonnegative square, contradicting negative definiteness of the corresponding principal
submatrix of $Q$. This proves \eqref{III:eq:rounded}, hence \eqref{III:eq:thick} and the surjections
\eqref{III:eq:lift}.
\end{proof}

\section{Logarithmic forms on the correction divisor}\label{III:sec:logvanish}
\currentsection{Logarithmic forms on the correction divisor}

The cohomology calculation controls changes of local splittings. We also need to control
a differential form constructed from them. In this section the poles of logarithmic
differentials are allowed along \emph{all} of $E$, including the components of weight zero.
For each jump $0\le t<1$ set
\[
  J=\lceil t\Delta\rceil,\qquad \delta_i=\lceil ty_i\rceil-ty_i,\qquad
  S_0=\bigcup_{\substack{y_i>0\\ \delta_i=0}} E_i,\qquad M=-L-J .
\]
As before work on one connected component $\Sigma$ at a time. On each component $E_i$ of
$S_0$,
\begin{equation}\label{III:eq:ThetaM}
 M|_{E_i}\equiv-\Theta_i,\qquad
 \Theta_i=(1-t)T^{(i)}+\sum_{j:\,\delta_j>0}\delta_j C_{ij}.
\end{equation}
The following argument uses absolute values of residues and allows the flat metrics on
different components to have unrelated normalizations.

\begin{lemma}[Absolute values of residues]\leavevmode\label{III:lem:resnef}
Let $P$ be a smooth projective surface, $B$ a numerically trivial line bundle, and $\beta$
a $B$-valued logarithmic differential along a simple normal crossings divisor. In a unitary
flat metric, write $c_C$ for the norm of its residue on each irreducible component $C$.
Then $\sum c_C C$ is nef.
\end{lemma}

\begin{proof}\leavevmode\phantomsection\label{III:proof:lem:resnef}
A holomorphic section of a unitary flat line on a compact curve is parallel, so $c_C$ is
constant. Consider a curve $C$ with $c_C>0$. Trivialize $B$ near $C$ in parallel frames
extending the unit frame given by its normalized residue. Such frames exist because the flat
character is trivial on $C$ and a small tubular neighborhood retracts onto it.
For local equations $x_\nu$ of $C$, restrict
$\beta-c_C\dlog x_\nu$ to $C$. The resulting meromorphic differentials have changes
$-c_C\dlog(x_\nu/x_\mu)$ and have residue at a crossing equal to the other residue in
the chosen frame. The residue theorem for this connection gives
\[
             c_C C^2+\sum_{p\in C\cap C',\, C'\ne C}
                               \Res_{C'}(\beta)(p)=0 .
\]
Indeed, subtract the logarithmic derivatives of a meromorphic trivialization of the
conormal of $C$, with the corresponding factor and sign, and apply the usual residue
theorem. Taking real parts and bounding the modulus of each crossing
residue by its norm gives
$c_C C^2+\sum_{C'\ne C} c_{C'}(C'\cdot C)\ge0$. The inequality on all
other curves follows by effectivity.
\end{proof}

\begin{proposition}[The twisted logarithmic vanishing]\leavevmode\label{III:prop:logvanish}
At every jump as above,
\[
             H^0\bigl(S_0,(\Omega^1_Y(\log E)\otimes\OO(M))|_{S_0}\bigr)=0 .
\]
Consequently
\begin{equation}\label{III:eq:biglogvanish}
 H^0\bigl(\lceil\Delta\rceil,
       (\Omega^1_Y(\log E)\otimes\OO(-L))|_{\lceil\Delta\rceil}\bigr)=0 .
\end{equation}
\end{proposition}

\begin{proof}\leavevmode\phantomsection\label{III:proof:prop:logvanish}
Let $\tau$ be a section in the first assertion. The residue of its restriction to $E_i$ in
the normal direction is $h_i\in H^0(E_i,M|_{E_i})$. By \eqref{III:eq:ThetaM}, $h_i\ne0$
implies $\Theta_i=0$ and $h_i$ is nowhere zero. In this case the residue $\rho_i$ of
$\alpha$ along $E_i$ is also nowhere zero by \eqref{III:eq:restrict}. On $E_i$ form the
tangential logarithmic differential
\[
          \beta_i=\tau|_{E_i}-(h_i/\rho_i)\alpha|_{E_i}
\]
with coefficient line $M|_{E_i}$. Use zero for the subtracted term when $h_i=0$.
The residue exact sequence along $E_i$ identifies the kernel of normal residue with
the cotangent bundle of $E_i$ with logarithmic poles at all the corners.

We describe the residues of $\beta_i$.
At a positive corner $C_{ij}$ with $i,j\in S_0$ (using indices for components), the
residue is
\begin{equation}\label{III:eq:resdiff}
                          h_j-(y_j/y_i)h_i .
\end{equation}
Indeed the two normal residues of $\tau$ are defined on the common stratum, and those
of $\alpha$ have ratio $y_j/y_i$ there. At a corner with a weight-zero surface the
subtracted term has zero residue because $E_i$ is strong there. At a corner with
$\delta_j>0$ we will remove the pole by the next operation.

Take a finite smooth adapted cover $p_i:P_i'\to E_i$ of the kind in
Lemma~\ref{III:lem:cover} for $\Theta_i$. Pull $\beta_i$ back and multiply by the canonical
section of $p_i^*\Theta_i$. This gives a logarithmic form $\wt\beta_i$ with values in the
unitary flat line $p_i^*(M|_{E_i}+\Theta_i)$. The cover can include all corner curves in
its coordinate description. A positive order along any curve removes its logarithmic pole.
Every remaining nonzero residue is parallel along its curve and hence nowhere zero.
The residue along its generic point is the pulled-back
residue multiplied by the ramification index and by the
canonical section just introduced. This equality holds along
the full normalized curve, by holomorphic extension. It
follows that such a curve misses the inverse image of $\Theta_i$. It also misses the
inverse image of every point where its original residue vanishes.

Apply Lemma~\ref{III:lem:resnef} to $\wt\beta_i$ and push the nef divisor down by $p_i$,
dividing by $\deg p_i$. Denote the resulting effective nef divisor by $V_i$. It is
supported exactly on the corner curves whose residues survive. It misses the trace and
the corners to components outside $S_0$ of positive weight. Put $V_i=0$ for the surfaces
of $\Sigma$ outside $S_0$.

We claim that on any positive corner
\begin{equation}\label{III:eq:weakmatch}
                   V_i\cdot C_{ij}>0\quad\Longrightarrow\quad V_j\ne0 .
\end{equation}
If $C_{ij}$ occurs in $V_i$, use \eqref{III:eq:resdiff} on the two sides. Otherwise some other
corner $C_{il}$ in $V_i$ crosses $C_{ij}$. At this point both $i,j$ are in $S_0$, and
$h_i/y_i=h_j/y_j$ on their common curve. If $l$ has positive weight then $l\in S_0$ and
\eqref{III:eq:resdiff} shows that the residue on $C_{jl}$ is nonzero at the point. If $l$ has
weight zero, the residue along $l$ is the same on the two sides by restriction of
$\tau$, since the subtracted terms have zero residue there. In either case it survives
on $C_{jl}$. Indeed this curve is distinct from each
component of $\Theta_j$, so multiplication by its canonical
section preserves a generically nonzero residue. This proves
\eqref{III:eq:weakmatch}. Lemma~\ref{III:lem:nef} now gives $V_i=0$ for
all $i$.

Thus \eqref{III:eq:resdiff} vanishes everywhere it applies. A nonzero $h_i$ would propagate
across every adjacent positive corner, since $\Theta_i=0$, until reaching a surface with
a trace. This is impossible. All $h_i$ vanish. The forms $\wt\beta_i$ are holomorphic.
As in the proof of Lemma~\ref{III:lem:classcomponent}, use
\[
       \kappa_i=(\deg p_i)^{-1}(p_i)_*
               [\ii\wt\beta_i\wedge\overline{\wt\beta_i}]
\]
as numerical classes on the active components and zero elsewhere. These classes have zero intersection with
the trace and with the corners to inactive positive components.
Indeed each such curve occurs in $\Theta_i$ with positive coefficient.
At a general point over it, with local equation $x=0$, the multiplier
is a unit times $x^a$ for $a\ge1$. The normal term can still contain
$x^{a-1}\dd x$, but its pullback to the curve vanishes, and all
tangential coefficients are divisible by $x^a$.
Along a common active
corner the tangential restrictions agree after pulling back to a common cover of the
curve and adding the same fractional point divisor. To check this, work first on the open stratum away
from the other boundary components and the branch values
of the auxiliary covers on the curve. Vanishing of the two
normal residues gives the same ordinary tangential differential
on both sides there. On the common cover the twisting point
divisors agree and the forms are holomorphic, so the equality
extends over the omitted points. Thus vanishing of the two intersections agrees.
Lemma~\ref{III:lem:nef} gives $\kappa_i=0$, hence $\wt\beta_i=0$. The original section
vanishes generically on every component and $S_0$ is reduced. This proves the first
assertion. Filtering by the same jumps as in \eqref{III:eq:layer} proves the second.
This finishes the proof of Proposition~\ref{III:prop:correction}.
\end{proof}

\section{Transverse structures and rational differential forms}\label{III:sec:structures}
\currentsection{Transverse structures and rational differential forms}

We work with rational differentials on a smooth complex projective threefold $Y$. Call the
following intermediate assertion \emph{the dichotomy}, with
no implication of mutual exclusivity. It means the existence of a singular transverse
projective structure or of a dominating family of algebraic curves tangent to the foliation.
We use this phrase only for the threefold assertion in
terms of curves. In \sect{III:sec:higher} we recall the passage from curves to a surface.

A transverse projective structure in the meromorphic sense is given by a nonzero rational
generator $\omega$ of the conormal and two rational differentials $\eta,\gamma$ satisfying
\begin{equation}\label{III:eq:TP}
   \dd\omega=\eta\wedge\omega,\qquad
   \dd\eta=\gamma\wedge\omega,\qquad
   \dd\gamma=-\eta\wedge\gamma .
\end{equation}
In fact these are the flatness equations for the meromorphic
connection
\[
              \dd+
              \begin{pmatrix}
                    -\eta/2 & \omega\\
                    -\gamma/2 & \eta/2
              \end{pmatrix}
\]
on the trivial rank-two bundle. The quotient of the first
coordinate by the second satisfies the Riccati equation
$\dd z+\omega-z\eta+z^2\gamma/2=0$. It restricts to $\omega=0$
on the zero section. Conversely, take a rational frame adapted to
the given section in a meromorphic projective structure and
remove the scalar part of the connection matrix. Projective flatness
then gives \eqref{III:eq:TP}. We shall often use just the first two equations.
Two changes preserving all three are
\begin{align}
 (\omega,\eta,\gamma)&\longmapsto
       (v\omega,\eta+\dlog v,\gamma/v),\label{III:eq:rescale}\\
 (\omega,\eta,\gamma)&\longmapsto
       (\omega,\eta+u\omega,\gamma+\dd u+u\eta+u^2\omega/2),\label{III:eq:gauge}
\end{align}
where $v$ is a nonzero rational function and $u$ is arbitrary.

Here is a useful verification of the passage from local first integrals
to these equations. Suppose local submersions $z$ on a dense open set
change by constant M\"obius maps. Fix rational $\omega,\eta$ satisfying
the first equation and write $\dd z=a\omega$. The triple
$(\omega,-\dlog a,0)$ solves \eqref{III:eq:TP}. Adjust its middle form
to $\eta$ by \eqref{III:eq:gauge} with $u\omega=\eta+\dlog a$.
To see that the resulting last form is independent of the
coordinate $z$, observe that on replacing $z$ by $M(z)$ one replaces $a$ by $M'a$ and $u$ by
$u+(M''/M')a$, so the change in the last form is
\[
         \left((M''/M')'-\tfrac12(M''/M')^2\right)a^2\omega=0 .
\]
If near a general point of each missing divisor a choice of $z$
makes $\dlog a$ meromorphic, so is the last form. Extension across
codimension at least two and projectivity give a rational triple.

\begin{lemma}[Finite descent]\leavevmode\label{III:lem:descentTP}
The dichotomy descends under a dominant generically finite map of smooth projective
threefolds.
\end{lemma}

\begin{proof}\leavevmode\phantomsection\label{III:proof:lem:descentTP}
The image of a general tangent curve in a covering family is a tangent curve, since
the map is generically \'etale. One can also argue over the function field of the
parameter space and use Lemma~\ref{III:lem:specialize}. In the projective case start with
a rational conormal generator $\omega$ downstairs and fix any rational $\eta$ solving
the first equation, available by exterior division. Use \eqref{III:eq:rescale} and then
\eqref{III:eq:gauge} to arrange that the first two forms upstairs are the pullbacks of
this fixed pair. The remaining equations are affine linear in $\gamma$. The average
over the embeddings of the finite field extension commutes with exterior differentiation
and gives a solution downstairs. In particular transverse
projectivity itself descends in this argument. The field
calculation for that conclusion is valid in all dimensions.
\end{proof}

\begin{lemma}[Two integrability tests]\leavevmode\label{III:lem:GV}
Suppose the first two equations of \eqref{III:eq:TP} hold. Each of the following suffices
for the dichotomy,
\[
       \omega\wedge\eta\wedge\gamma=0,\qquad
                    \text{or}\qquad  \gamma\wedge\dd\gamma=0 .
\]
\end{lemma}

\begin{proof}\leavevmode\phantomsection\label{III:proof:lem:GV}
The first assertion is the implication needed here from the
Godbillon--Vey criterion of Cerveau, Lins Neto, Loray, Pereira
and Touzet \cite[Theorem~1.3]{GV}. For a Godbillon--Vey sequence
they obtain a surface pullback or a transverse affine structure.
We give a direct proof using just the two differential equations.
If $\eta$ is proportional to $\omega$ then $\dd\omega=0$.
Otherwise write $\dd\eta=h\eta\wedge\omega$. If $h$ is constant,
$\eta-h\omega$ is closed and can be used as middle form with
last form zero. If $h$ is nonconstant, differentiation gives
\[
        \dd h=a\omega+b\eta,\qquad
       0=\dd a\wedge\omega+\dd b\wedge\eta+(a+bh)\eta\wedge\omega .
\]
Contract the second equation with vectors annihilated by both
$\omega$ and $\eta$. Independence shows that $\dd a,\dd b$ both
belong to their span. If either $a$ or $b$ is algebraically
independent of $h$, the common levels of this pair of functions
supply a dominating family of tangent curves. Indeed their
differentials span the given two-plane over the function field,
so a general fiber of the map to the plane is tangent.
Otherwise $\dd b\wedge\dd h=0$. If $b=0$, $h$ is a rational
first integral. If $b\ne0$, $\dd h/b$ is closed and
$\dd\omega=(\dd h/b)\wedge\omega$. This proves the first assertion.

For the second assertion we may suppose $\omega\wedge\gamma\ne0$, since otherwise
$\dd\eta=0$ gives \eqref{III:eq:TP} with last form zero. Differentiating $\dd\eta$ gives
$(\dd\gamma+\eta\wedge\gamma)\wedge\omega=0$. By the hypothesis the same two-form also
wedges to zero with $\gamma$. Thus
\[
               \dd\gamma=-\eta\wedge\gamma+h\gamma\wedge\omega .
\]
If $h=0$ the structure is projective. Otherwise differentiation gives
$(\dd h+h\eta)\wedge\gamma\wedge\omega=0$. Rescale by $v=h$ and apply the first assertion.
\end{proof}

\section{Invariant divisors and logarithmic integrability}\label{III:sec:integrability}
\currentsection{Invariant divisors and logarithmic integrability}

We first isolate a consequence of simple connectivity valid
in any dimension at least two. We then return to the threefold
case to prove two tests for twisted logarithmic forms.

\begin{proposition}[Invariant prime divisors]\leavevmode\label{III:prop:invariant}
Let $X$ be a simply connected smooth complex projective variety
of dimension at least two. Every transversely projective
codimension-one foliation on $X$ has an invariant prime divisor.
\end{proposition}
\begin{proof}\leavevmode\phantomsection\label{III:proof:prop:invariant}
Suppose there is no such divisor. The projective triple gives
an atlas of local submersions to $\PP^1$ with locally constant
projective changes on a dense Zariski open set. Indeed use a
flat frame of the connection where its coefficients are regular
and the section is transverse. Every hypersurface missing from
this open set must be generically transverse to the foliation.

We explain why the atlas extends across the general points
of such a hypersurface. Take a regular flow box with coordinates
$(t,y_1,\ldots,y_{n-1})$ in which the plaques are given by
$t=\mathrm{constant}$ and the missing set by $y_1=0$.
On a small transversal with $y_1$ a fixed nonzero constant
choose a projective coordinate $z=h(t)$. Shrinking the box
in $t$, use $h(t)$ on the whole box. It is compatible with
the given atlas off the hypersurface. In fact the punctured
plaque is connected, and along any path in it one can follow
a finite chain of charts. Each chart depends locally only
on $t$, so the germ at the other end differs from $h$ by
a constant M\"obius map. The extensions on overlapping boxes
are compatible by holomorphic continuation.

This gives a projective atlas outside a closed algebraic subset
of complex codimension at least two. Its complement is still
simply connected, by perturbing paths and bounding disks off
the strata of real codimension at least four. Continuation of
the charts thus gives a single holomorphic map to $\PP^1$
there. It extends as a meromorphic function by Hartogs
extension and is rational by projectivity. The extension
may be indeterminate in codimension two, which is harmless
for the general level. It is nonconstant
and constant on the plaques, so the closure of a general
level has an invariant prime component, a contradiction.
\end{proof}

\subsection{Positive divisor classes and logarithmic forms}\label{III:sub:positive-divisor-classes-logarithmic-forms}
We specify a consequence of the duality theorem of Boucksom,
Demailly, P\u{a}un and Peternell. Only squares of ample divisors
will occur in our tests.

\begin{lemma}[Testing by ample squares]\leavevmode\label{III:lem:squaretest}
A real numerical divisor class $D$ on a smooth projective
threefold $Y$ is pseudoeffective if
\[
                         \mu^*D\cdot H'^2\ge0
\]
for every composition $\mu:Y'\to Y$ of smooth blowups and
every ample class $H'$ on $Y'$.
\end{lemma}

\begin{proof}\leavevmode\phantomsection\label{III:proof:lem:squaretest}
We give the argument of \cite[\S5]{BDPP} in this form.
Fix an ample $H$ on $Y$, also writing $H$ for its pullbacks.
If $D$ is outside the closed pseudoeffective cone, let
$s>0$ be the smallest number with $D+sH$ in that cone.
For each $\delta>0$ the class $B=D+(s+\delta)H$ is big.
Take approximate Zariski decompositions
\[
           \mu^*B=U+E,\qquad U\ \text{nef},\quad E\ge0,\qquad
                         U^3\to\operatorname{vol}(B).
\]
Here $U^2E\to0$ by \cite[Theorem~4.1]{BDPP}. One may
dominate the models giving the approximations by sequences
of smooth blowups, pulling back both parts. For real classes
one can also take rational big approximations from below
with ample difference tending to zero. Add the pullback
of the difference to $E$, using continuity of volume and
the uniform orthogonality estimate. The resulting extra
term in $U^2 E$ tends to zero since $U^2H$ is bounded by
$C^2H^3$ when $CH-B$ is ample, by replacing each $U$
in turn with $CH$ against the other nef factors.

The hypothesis extends to nef squares by continuity. Thus
\[
 (s+\delta)(H^3)^{1/3}(U^3)^{2/3}
 \ \le\ (s+\delta)HU^2\ \le\ U^3+U^2E
\]
by the nef intersection inequality. Taking the limit for
fixed $\delta$ gives
$(s+\delta)^3 H^3\le\operatorname{vol}(B)$. But the right
side tends to zero as $\delta\downarrow0$ since $D+sH$
is on the boundary, a contradiction.
\end{proof}

\begin{lemma}[The isotropic case]\leavevmode\label{III:lem:cone}
Let $D$ be a rational numerical divisor class on a smooth projective threefold, with
$D^2\equiv0$ and $DH^2\ge0$ for some ample $H$. Then $D$ is pseudoeffective.
\end{lemma}

\begin{proof}\leavevmode\phantomsection\label{III:proof:lem:cone}
If $D\ne0$ the sign is strict by Hodge index for the form $UVH$. On every smooth
projective modification $q$ the class $q^*D$ also has square zero. Its pairing with the
square of an ample class never vanishes, and is positive by continuity from $q^*H$.
Apply Lemma~\ref{III:lem:squaretest}.
\end{proof}

\begin{proposition}[Nonpositive degree]\leavevmode\label{III:prop:negative}
Let $E$ be a reduced simple normal crossings invariant divisor. Put $L=N_{\HH}-E$,
and let $\Delta\ge0$ be a rational divisor. Suppose $A=L+\Delta$ has square zero and
$AH^2\le0$ for some ample $H$. Then $\HH$ is transversely projective.
\end{proposition}

\begin{proof}\leavevmode\phantomsection\label{III:proof:prop:negative}
By Lemma~\ref{III:lem:cone}, $-L=-A+\Delta$ is pseudoeffective. This is the logarithmic
conormal. More explicitly, the line is
$N_{\HH}^{\vee}\otimes\OO_Y(E)$, and every component of the
reduced normal crossings divisor $E$ is invariant. If its
Kodaira dimension is $-\infty$, the logarithmic structure theorem of
Touzet \cite[Theorem~2]{Touzet} makes the foliation a pullback of a tautological foliation
of a polydisk quotient, with the Baily--Borel compactification
allowed in the logarithmic case. We use the transverse hyperbolic structure
in the proof of that theorem, in particular the disk-valued first
integrals with transitions in the automorphism group of the disk
off the degeneracy divisor, cf.~\cite[\S10.2.3]{Touzet}.

Here is a direct check of the meromorphic extension needed in
\eqref{III:eq:TP}. Work near a general point of a missing divisor
$t=0$ in a product of disks. A branch $z$ of the developing map
on the universal cover of the punctured product changes by a single
disk automorphism about $t=0$. This automorphism cannot be hyperbolic.
Indeed it would have positive infimum of displacement in the
hyperbolic metric, whereas at fixed tangential coordinates the
generator of the punctured disk has arbitrarily small displacement
on its universal cover. Use Schwarz--Pick on the latter cover.
In the elliptic or identity case choose the disk coordinate so the
action is a rotation. Then $z=t^\theta v$, $0\le\theta<1$, with
$v$ single-valued and $|v|\le |t|^{-\theta}$. Thus $v$ extends
holomorphically by Laurent expansion and $\dd z/t^\theta$ is
meromorphic. In the parabolic case pass to the upper half-plane
so the action is translation by a nonzero real number $b$.
The function $\exp(2\pi\ii z/|b|)$ is bounded and single-valued,
so extends and has meromorphic logarithmic derivative. Thus
$\dd z$ is meromorphic in this coordinate. In both cases, writing
$\dd z=a\omega$ gives meromorphic $\dlog a$ as required in the
calculation following \eqref{III:eq:gauge}. This proves the assertion
when the logarithmic conormal has negative Kodaira dimension.

If a positive power has a nonzero section, extract the corresponding root on a finite cover.
Multiplying the pullback of the logarithmic defining form by that root gives an ordinary
logarithmic form after resolution. The poles are at most logarithmic since the pullback of a
local logarithmic derivative is again a logarithmic derivative. On a smooth projective resolution with simple normal crossing
boundary this form is closed by Deligne's theorem
\cite[Corollaire~3.2.14]{DelH}. For the argument with one-forms see
Pereira \cite[Corollary~5.4]{PereiraForms}. The descent argument in Lemma~\ref{III:lem:descentTP} now
gives the conclusion.
\end{proof}

\begin{lemma}[Logarithmic integrability]\leavevmode\label{III:lem:logint}
Suppose $B$ is an integral class on a smooth projective threefold with $BH^2\ge0$ and
$B^2H\ge0$ for every ample $H$. Every logarithmic one-form with simple normal crossing poles and
values in $\OO(-B)$ is Frobenius integrable.
\end{lemma}

\begin{proof}\leavevmode\phantomsection\label{III:proof:lem:logint}
Suppose the form is nonzero. If $B^2H>0$ for some ample class, perturb $H$ to a rational
ample class keeping this strict inequality. We also have
$BH^2>0$ by Hodge index. Take a general surface in a sufficiently
large very ample multiple of $H$. The restriction of the form is
nonzero, has simple normal crossing logarithmic poles, and the class $B$ on the surface is
big by Riemann--Roch and the sign of its degree. Bogomolov--Sommese vanishing
\cite[Corollary~6.9]{EV92} excludes a logarithmic one-form
with values in the inverse of a big line on a surface.
For a direct proof in this case, take three sections of
a common power of the big line giving two algebraically independent ratios. Extract their
roots on one generically finite cover and resolve. Multiplying by the roots gives three
ordinary closed logarithmic differentials
\cite[Corollaire~3.2.14]{DelH}, \cite[Corollary~5.4]{PereiraForms}. The ratios
of the roots therefore have differentials proportional to the same one-form, which is
impossible. Therefore $B^2\equiv0$.
Apply Lemma~\ref{III:lem:cone} and the logarithmic integrability theorem of Touzet
\cite[Corollary~7.6]{Touzet}. Its twisting line is $\OO(-B)$,
whose dual is now pseudoeffective. The source is compact
K\"ahler and the pole divisor is simple normal crossings.
The criterion allows zeros of the form along divisors.
\end{proof}

\section{Two sources of a transverse coordinate}\label{III:sec:coordinate}
\currentsection{Two sources of a transverse coordinate}

We give two versions of a calculation that will replace a global pencil. Let $W$ be a
smooth projective threefold, $D$ a simple normal crossings divisor, $B$ a line bundle and
\[
                  \lambda\in H^0(W,\Omega^1_W(\log D)\otimes B)
\]
a nonzero integrable form. Divisorial zeros are allowed.

\begin{proposition}[A projectively unitary extension]\leavevmode\label{III:prop:flat}
Suppose a rank-two bundle $V$ occurs in an exact sequence
\[
               0\longrightarrow\OO_W\longrightarrow V
                        \longrightarrow B^j\longrightarrow0
\]
with $j>0$. If $V$ admits a projectively unitary flat Chern connection, the dichotomy holds
for $\lambda$.
\end{proposition}

\begin{proof}\leavevmode\phantomsection\label{III:proof:prop:flat}
The distinguished line defines a section of the projective bundle of lines of $V$.
Its vertical tangent line is $\operatorname{Hom}(\OO_W,B^j)=B^j$. In local projectively
parallel frames write the section in an affine coordinate as a function $z$. The functions
change by constant unitary projective transformations. Their differentials form the
second fundamental form $\theta\in H^0(W,\Omega^1_W\otimes B^j)$.
If $\theta=0$ then $B^j$ is unitary flat, by the induced metric on the vertical tangent.
In this case the integrability hypothesis alone can be strengthened to parallel closedness
by the calculation below with an ordinary K\"ahler form in place of the curvature.
This gives a flat meromorphic affine structure, that is, a
triple with $\gamma=0$.
If $\theta\ne0$ and $\theta\wedge\lambda=0$, the flat projective bundle with this section
already gives the required structure.

Assume henceforth $\theta\wedge\lambda\ne0$. Choose local frames of $B$ whose $j$-th
powers are the frames of the vertical tangent given by the affine coordinates. Let $\lambda_i$
be the local forms and $z_i$ the coordinates. Write $g_{ij}$ for the transition factors, so
\[
    \lambda_i=g_{ij}\lambda_j,\qquad
    \dd z_i=g_{ij}^j\dd z_j,\qquad
    \dd g_{ij}\wedge\dd z_j=0 .
\]
Give $B$ the $j$-th root of the metric induced from the Fubini--Study metric on the
vertical tangent. In the chosen frames its Chern connection form is a smooth multiple of
$\dd z_i$ and its real curvature form $\Theta$ is locally a positive smooth function times
$\ii\,\dd z_i\wedge\dd\bar z_i$. In particular $\Theta^2=0$.

We claim
\begin{equation}\label{III:eq:closedalong}
                             \dd\lambda_i\wedge\dd z_i=0 .
\end{equation}
For a pole component $P$, let $b$ be the residue of $\lambda$ on $P$. It is a holomorphic
section of $B|_P$. Using $D'$ for the $(1,0)$ part of the appropriate Chern connection,
the formula for $\partial\bdel\|b\|^2$, integrated against $\Theta|_P$, gives
\[
             \int_P\ii\langle D'b,D'b\rangle\wedge\Theta=0 ,
\]
where the product pairs a form with its conjugate. The curvature term vanishes by
$\Theta^2=0$. The integrand is nonnegative, so
$\dd b_i\wedge\dd z_i=0$ on $P$ in the chosen frames. Thus
$\Phi=D'(\lambda\wedge\theta)$, locally $\dd\lambda_i\wedge\dd z_i$, has zero logarithmic
residues and is a holomorphic $B^{j+1}$-valued top form. This computation holds for currents
as well. In fact logarithmic forms here are locally integrable, and $\partial$ of a
logarithmic derivative of a coordinate is zero as a current. Put $\Lambda=\lambda\wedge\theta$. For the metric pairing
that includes exterior product, the identity of currents
\[
   \partial\langle\Lambda,\Phi\rangle
       =\langle D'\Lambda,\Phi\rangle
              +\langle\Lambda,\bdel\Phi\rangle
       =\langle\Phi,\Phi\rangle
\]
uses smoothness of $\Phi$ and compatibility of the Chern
connection with the metric. The first member integrates to
zero by Stokes. The last is a fixed nonzero complex constant
times the pointwise squared norm times volume. This proves
\eqref{III:eq:closedalong}.

For the flat case $\theta=0$ mentioned above, the same residue calculation against a
K\"ahler form says that every residue is parallel. The form $D'\lambda$ is holomorphic,
and pairing it with itself against the K\"ahler form gives $D'\lambda=0$. In a rational
frame the resulting flat connection is meromorphic by projectivity.

By \eqref{III:eq:closedalong} and Frobenius there is now a unique meromorphic form
$\eta_i=u_i\dd z_i$ with
\[
    \dd\lambda_i=\eta_i\wedge\lambda_i .
\]
Indeed, at a general point a two-form divisible by both independent covectors is a
multiple of their exterior product. The transformation law is
$\eta_i=\eta_j+\dlog g_{ij}$. Thus the $\eta_i$ define a meromorphic connection with
global curvature $\Xi=\dd\eta_i$. If it is zero we have an affine structure. Otherwise
\[
                \Xi=a_i\,\dd z_i\wedge\lambda_i,\qquad
                \dd a_i\wedge\dd z_i\wedge\lambda_i=0 .
\]
For the first equality use $\Xi\wedge\lambda_i=0$ and $\eta_i=u_i\dd z_i$.
For the second use $\dd\Xi=0$ and \eqref{III:eq:closedalong}.
The $a_i$ are coefficients of a meromorphic section of $B^{-j-1}$. On a generically
finite cover take its $(j+1)$-st root, a meromorphic section of $B^{-1}$ with coefficients
$v_i$. This operation is algebraic by GAGA, taking the root in a rational frame and
resolving. Then
\[
     \omega=v_i\lambda_i,\qquad
     \eta=\eta_i+\dlog v_i,\qquad
     \gamma=(a_i/v_i)\dd z_i
\]
are global meromorphic forms. They satisfy the first two equations of \eqref{III:eq:TP} and
$\omega\wedge\eta\wedge\gamma=0$. Apply Lemmas~\ref{III:lem:GV} and~\ref{III:lem:descentTP}.
\end{proof}

\begin{proposition}[Two disjoint divisors]\leavevmode\label{III:prop:disjoint}
If two nonzero effective divisors with disjoint support are each numerically equivalent to
a positive rational multiple of $B$, the dichotomy holds for $\lambda$.
\end{proposition}

\begin{proof}\leavevmode\phantomsection\label{III:proof:prop:disjoint}
Rescale the divisors to integral $D_1,D_2$ with $D_1\equiv D_2\equiv mB$ for one
integer $m>0$. Use unitary flat metrics on numerically trivial lines. The canonical
meromorphic section of $\OO(D_1-D_2)$ has logarithmic norm $u$ on
$W^\circ=W\setminus\Supp(D_1+D_2)$. This is a proper pluriharmonic function since the
supports are disjoint. Indeed $u$ tends uniformly to opposite
infinities near the two compact supports, and a bounded
closed interval has closed inverse image in $W$. Its logarithmic differential $\theta=2\partial u$ is a closed
meromorphic form on $W$, with nonzero residues. If proportional to $\lambda$ generically
it gives the assertion.

The canonical section of $\OO(D_1)$ and the flat metric on $mB-D_1$ give a unitary flat
metric on $B$ over $W^\circ$, by taking an $m$-th root. Its Chern connection extends
meromorphically to $W$, as is seen by taking logarithmic derivatives in a local frame.
We have
\[
                            D'(\lambda\wedge\theta)=0
                                  \quad\text{on }W^\circ .
\]
Indeed for a smooth nonnegative compactly supported function $\chi$ on $\RR$, integrate
the residue identity of the preceding proof against
$\chi(u)\ii\theta\wedge\overline\theta$. This is a closed form with compact support. There
is no curvature term, and varying $\chi$ proves that the logarithmic residues vanish.
Pair the resulting holomorphic top form with itself using the weight $\chi(u)$.
The boundary term in integration by parts contains
$\partial\chi(u)\wedge\lambda\wedge\theta=0$. This proves the claimed vanishing.

In local parallel frames write $\dd\lambda_i=g\theta\wedge\lambda_i$ as in the preceding
proof. The multiplier $g$ is global meromorphic on $W$ since $D'\lambda$ and $\theta$
are, and the equation determines it uniquely. If $\dd g\wedge\theta=0$ we have a
flat affine connection, obtained by adding the term $g\theta$ to the local equation
in parallel frames. Otherwise write $\dd g\wedge\theta=a_i\theta\wedge\lambda_i$.
The coefficients $a_i$ form a meromorphic section of $B^{-1}$ over $W$, by this same
equation. In parallel frames $\dd a_i\wedge\theta\wedge\lambda_i=0$. Use
$\omega=a_i\lambda_i$, $\eta=g\theta+\dlog a_i$ and $\gamma=\theta$.
These extend meromorphically across the two divisors by the meromorphic connection.
Lemma~\ref{III:lem:GV} concludes the proof.
\end{proof}

\section{A criterion in terms of two extensions}\label{III:sec:connection}
\currentsection{A criterion in terms of two extensions}

We now combine the numerical argument and the vanishing results. Throughout, a square zero
condition on a divisor on a threefold is an equality of numerical curve classes.
\begin{theorem}[Extension criterion]\leavevmode\label{III:thm:criterion}
Let $Y$ be a smooth projective threefold with a codimension-one foliation $\HH$ and a
simple normal crossings invariant divisor $E$. Suppose the logarithmic defining form
$\alpha$ with coefficient line $L=N_{\HH}-E$ has zero set of codimension at least three
in the logarithmic bundle. Suppose there is an effective rational divisor $\Delta$ supported
on $E$ such that $A=L+\Delta$ satisfies $A^2\equiv0$,
\[
     H^1(\lceil j\Delta\rceil,\OO(-jL))=0 \quad(j=1,2),
     \qquad
     H^0(\lceil\Delta\rceil,\Omega^1_Y(\log E)\otimes\OO(-L))=0 .
\]
Then there is a meromorphic transverse projective structure
or a dominating family of integral tangent curves.
\end{theorem}

By Proposition~\ref{III:prop:negative} we may suppose that $AH^2>0$ for every ample class
$H$. Pullback to any smooth generically finite cover preserves this positivity by Hodge
index and continuity.

\subsection{Two extension classes}\label{III:sub:extension-classes}
The following computation is also valid before imposing any
condition on a correction divisor. The subtraction of half a
square is what turns the second composition law into an additive
cocycle.

On the open set where the logarithmic covector is nonzero, choose
local frames $e_i=g_{ij}e_j$ of $\OO_Y(-L)$. Contracting $\alpha$
with $e_i$ gives ordinary logarithmic forms $\alpha_i=g_{ij}\alpha_j$. Exterior division in the
logarithmic bundle gives logarithmic one-forms $\eta_i,\gamma_i$ satisfying
\begin{equation}\label{III:eq:local}
               \dd\alpha_i=\eta_i\wedge\alpha_i,\qquad
               \dd\eta_i=\gamma_i\wedge\alpha_i .
\end{equation}
The wedge identities needed for the divisions follow from integrability and $\dd^2=0$. The
calculation can be made on algebraic open sets by completing the nonvanishing covector to a
local frame.

On an overlap put $g=g_{ij}$. There are regular functions $a_{ij},b_{ij}$ such that
\begin{equation}\label{III:eq:changes}
 \begin{aligned}
     \eta_i&=\eta_j+\dlog g+a_{ij}\alpha_j,\\
     g\gamma_i&=\gamma_j+\dd a_{ij}+a_{ij}\eta_j+b_{ij}\alpha_j .
 \end{aligned}
\end{equation}
The second formula follows by differentiating the first. On triple overlaps the composition
laws are
\[
 \begin{aligned}
      a_{ik}&=a_{jk}+g_{jk}a_{ij},\\
      b_{ik}&=b_{jk}+g_{jk}a_{ij}a_{jk}+g_{jk}^2 b_{ij}.
 \end{aligned}
\]
In particular $c_{ij}=b_{ij}-a_{ij}^2/2$ satisfies $c_{ik}=c_{jk}+g_{jk}^2c_{ij}$. Thus
$a_{ij}$ and $c_{ij}$, in frames indexed by $j$, give classes
\begin{equation}\label{III:eq:classes}
        e_1\in H^1(Y,\OO_Y(-L)),\qquad
        e_2\in H^1(Y,\OO_Y(-2L)).
\end{equation}
Restriction to the open set used here is an isomorphism on $H^1$ by depth, since the omitted
set has codimension at least three. In detail, the local
cohomology sheaves with that support vanish in degrees below
three for a locally free sheaf on the smooth threefold.
The restriction sequence gives the isomorphism. This explains
the role of the zero-set hypothesis.

A meromorphic splitting of either class is a solution, respectively, of
\begin{equation}\label{III:eq:splittings}
            f_j=a_{ij}+g_{ij}f_i,\qquad t_j=c_{ij}+g_{ij}^2 t_i .
\end{equation}
A solution with poles bounded by an effective divisor exists precisely when the class becomes
zero after adding the divisor to the coefficient bundle, by the coboundary equations. We need
a bound on the componentwise maximum of the two pole divisors, counting the first twice.

\subsection{Splittings to prescribed order}\label{III:sub:splittings-prescribed-order}
Let $Z_j=\lceil j\Delta\rceil$. Let $Y^*$ be the open set where the local data exist. On
$Z_j\cap Y^*$ the corresponding equation in \eqref{III:eq:splittings}
has a regular solution. Indeed the class represented by the
restricted cocycle is the restriction of $e_j$ from $Y$ via
$Z_j$, where the assumed $H^1$ is zero. This uses only the
vanishing on $Z_j$. An arbitrary class on the punctured surface
$Z_j\cap Y^*$ need not extend over the missing points.
Take regular lifts $f_i^0,t_i^0$ of these solutions on the ambient open sets, refining
the cover if necessary. Define
\begin{equation}\label{III:eq:flatforms}
  \eta_i(f)=\eta_i+f_i\alpha_i,\qquad
  \gamma_i(f,t)=\gamma_i+\dd f_i+f_i\eta_i+(f_i^2/2+t_i)\alpha_i .
\end{equation}
For actual solutions these expressions satisfy
\begin{equation}\label{III:eq:formed}
 \eta_i(f)=\eta_j(f)+\dlog g,\qquad
 g\gamma_i(f,t)=\gamma_j(f,t),\qquad
 \dd\eta_i(f)=\gamma_i(f,t)\wedge\alpha_i .
\end{equation}
Indeed the coefficient comparison for the second equality is
$b_{ij}+g f_i a_{ij}+g^2(f_i^2/2+t_i)=f_j^2/2+t_j$.
The same computation holds modulo the ideal of $Z_1$ for the chosen lifts, since
logarithmic differentiation preserves that ideal. Consequently $\gamma_i(f^0,t^0)$
defines a section on $Z_1$ of the logarithmic bundle with coefficient $-L$. The omitted
set is finite. Even if $Z_1$ is nonreduced its local rings
at closed points have depth two, being hypersurfaces in a
smooth threefold. The section of the restricted locally free
sheaf therefore extends uniquely.
The assumed $H^0$ vanishing gives
\begin{equation}\label{III:eq:approx}
  \gamma_i(f^0,t^0)\in \Omega^1_Y(\log E)(-Z_1)
                  \quad\text{in local frames}.
\end{equation}

Take a finite Galois cover $\pi:\wh Y\to Y$ as in Lemma~\ref{III:lem:cover} for $E$ and the
denominators in $\Delta$. Let $G$ be its group. Write $\wh\Delta=\pi^*\Delta$ and
$\wh A=\pi^* A$. The error cocycles
\[
        a_{ij}+g f_i^0-f_j^0,\qquad c_{ij}+g^2 t_i^0-t_j^0
\]
vanish on $Z_1$ and $Z_2$, respectively. They give classes with coefficient lines
$-jL-Z_j$ on $Y$ by depth. Pull them back and use the equivariant inclusions
$\OO(-j\pi^*L-\pi^*Z_j)\subset\OO(-j\wh A)$.
The resulting invariant classes define extensions
\begin{equation}\label{III:eq:extension}
       0\longrightarrow\OO_{\wh Y}\longrightarrow V_j
                \longrightarrow \OO_{\wh Y}(j\wh A)\longrightarrow 0 ,
                  \qquad j=1,2 .
\end{equation}
These are equivariant, for example by using the triangular transition matrices of the
displayed error cocycles after the inclusions. Equivalently take representatives on
$Y$ for the extended classes and use the pullback and inclusion on those representatives.
We have $c_2(V_j)=0$, $c_1(V_j)^2\equiv0$.

For each extension a rational splitting with poles at most $D_j$ gives a solution of
the corresponding original equation upstairs. In local frames the corrections
\[
                 f-f^0,\qquad t-t^0
\]
have divisors at least $\wh\Delta-D_1$ and $2\wh\Delta-D_2$, respectively.
This follows by multiplying the splitting cochains by the canonical sections of
$j\wh\Delta$ before adding them to the lifts. Regular changes of representatives of
the error classes do not affect these bounds.

\subsection{Splittings from lines in the extensions}\label{III:sub:splittings-lines-extensions}
Choose a $G$-invariant ample polarization by summing translates. If either $V_j$ is
polystable, apply the Hermitian--Einstein theorem \cite{UY} to its
stable summands of equal slope. For a numbered formulation
one can equally use \cite[Theorem~1.1]{CW} in the smooth
locally free case, taking the metric induced by a very ample
multiple of the polarization. This multiple preserves stability
and there is no singular set for the admissible metric. The resulting Chern connection is
projectively unitary flat by equality in L\"ubke's inequality
\cite[Theorem~4.4.7]{Kobayashi}, since
$(4c_2(V_j)-c_1(V_j)^2)$ has degree zero against the polarization.
The cover is smooth projective, so an ample polarization gives
a K\"ahler metric. Equal slopes give the same Einstein constant
on the summands and hence a Hermitian--Einstein metric on
their direct sum. Apply Proposition~\ref{III:prop:flat}
to $B=\OO(\wh A)$, using the pullback of $\alpha$ multiplied by the canonical section
of $\wh\Delta$. This is logarithmic since the reduced inverse image of $E$ has simple
normal crossings. Descent by Lemma~\ref{III:lem:descentTP} proves the theorem in this case.

For an unstable bundle take its maximal destabilizing subsheaf. For a semistable
nonpolystable bundle take a saturated subsheaf of rank one of the same slope. It is a
line bundle by reflexivity. Indeed, saturation makes the quotient torsion free and
the depth sequence gives depth at least two in codimension
at least two for the subsheaf. A rank-one reflexive sheaf on
a smooth variety is invertible. Its map to the quotient $\OO(j\wh A)$ is nonzero by positivity
of its slope, so the image identifies it with $\OO(j\wh A-D_j)$ for an effective divisor
$D_j$. The quotient by this line is $\II_{W_j}(D_j)$, where $W_j$ has codimension at least
two. Chern classes give
\begin{equation}\label{III:eq:defect}
              D_j(j\wh A-D_j)\equiv-[W_j]_2,\qquad
              (j\wh A-2D_j)^2\equiv4[W_j]_2 ,
\end{equation}
with $[W_j]_2$ the codimension-two cycle. In the equal-slope case Hodge index gives
$j\wh A-2D_j\equiv0$ and $[W_j]_2=0$. The ideal is locally generated by the two entries
of the line inclusion, so the height theorem gives $W_j=\varnothing$. This line is
unique, since any other line of the same slope maps isomorphically onto its quotient by
the slope equality and splits the bundle. Thus in both cases the chosen line is
$G$-invariant, though equivariance of the rational splitting will not be needed.

Dividing the line inclusion by its component in $\OO(j\wh A)$ gives a rational splitting
with poles bounded by $D_j$. This is the point of passing
to a line in each extension. The two individual bounds may
involve different prime divisors, so we need the following
componentwise inequality. For every prime $T$ of $D_j$ the inclusion maps the line into
the subbundle $\OO$ on restriction to $T$, generically nontrivially by saturation. Therefore
\begin{equation}\label{III:eq:comp}
                  (j\wh A-D_j)T P\le0
                       \qquad\text{for all ample }P .
\end{equation}
The slope of $j\wh A-2D_j$ is nonnegative for every ample polarization. If the class is
nonzero, \eqref{III:eq:defect} and Hodge index prevent the slope from vanishing, so its sign
cannot change.

\subsection{A common bound for the poles}\label{III:sub:common-bound-poles}
We prove that either the dichotomy already holds or
\begin{equation}\label{III:eq:max}
  B=\wh A-\max(2D_1,D_2)
  \qquad\text{satisfies}\qquad BP^2\ge0,\quad B^2P\ge0
\end{equation}
for every ample $P$, where the maximum is componentwise.
Fix $P$ and use $U\cdot V=UVP$ for divisors in this calculation.
Call the closed cone of classes $U$ with $U^2\ge0$ and $U\cdot P\ge0$ the positive cone.
By Hodge index, two nonzero classes in it have nonnegative pairing, with equality exactly
for proportional isotropic vectors.

Put
\[
 \begin{gathered}
       F_j=D_j/j,\qquad R_j=\wh A-F_j,\qquad F=\max(F_1,F_2),\\
                         R=\wh A-F,\qquad B=\wh A-2F .
 \end{gathered}
\]
Each $R_j$ is in the positive cone, being the average of $\wh A$ and $\wh A-2F_j$, both in it
by \eqref{III:eq:defect} and the slope assertion. Both $R_j$ are nonzero by the positivity of $\wh A$. For a component
$T$ of $F$ choose an index $j$ attaining its coefficient. Since $F-F_j$ is effective and does
not contain $T$, equation~\eqref{III:eq:comp} gives
\begin{equation}\label{III:eq:RF}
                      R\cdot T\le0,\qquad B^2=-4R\cdot F\ge0.
\end{equation}

We show that $B\cdot P\ge0$ unless the dichotomy holds. This is immediate if one $F_j$ dominates the other. Otherwise write
$F_2-F_1=U-V$ with nonzero effective rational divisors $U,V$ having no common components. Thus
$F=F_1+U=F_2+V$. By \eqref{III:eq:comp},
\begin{equation}\label{III:eq:UV}
       R_2\cdot U\le0,\qquad
       R_1\cdot U=R_2\cdot U+U^2-V\cdot U\le U^2.
\end{equation}

Suppose $U^2\ge0$. Effectivity puts $U$ in the positive cone. The first inequality in
\eqref{III:eq:UV} forces $U,R_2$ proportional and isotropic. The second gives the same conclusion
for $R_1$. The expression for $F_2-F_1$ makes $V$ proportional to $U$. Moreover $R_2$, an
isotropic average of two vectors of the positive cone including $\wh A$, is proportional to
$\wh A$. Thus $U,V$ are numerically positive rational multiples of $\wh A$, the constants
being rational by pairing with an integral ample class. Their supports are disjoint since they
meet properly and their intersection has zero ample degree.

Apply Proposition~\ref{III:prop:disjoint} with coefficient $\wh A$ after clearing denominators
in the two divisors. As before the form is the pullback of $\alpha$ multiplied by the
section of $\wh\Delta$. This proves the dichotomy in the indicated case.

If $U^2<0$, we have $R=R_1-U$ with $R_1\cdot U\le U^2<0$.
Expanding the square and pairing with $R_1$ gives
\[
                   R^2\ge R_1^2-U^2>0,\qquad R\cdot R_1>0 .
\]
Thus $R$ is in the positive cone. Since $B\cdot R=R^2-R\cdot F>0$, \eqref{III:eq:RF}
puts $B$ in the positive cone as well. This proves \eqref{III:eq:max}.

\begin{proof}[Conclusion of the proof of Theorem~\ref{III:thm:criterion}]\leavevmode\phantomsection\label{III:proof:thm:criterion}
Use the solutions given by the two line inclusions. Write $U=f-f^0$ and $V=t-t^0$
in a local frame upstairs. Then
\[
    \gamma_i(f,t)=\gamma_i(f^0,t^0)+\dd U+U\eta_i(f^0)
                               +(U^2/2+V)\alpha_i ,
\]
suppressing pullbacks. In the logarithmic cotangent bundle for the reduced inverse
image of $E$ the first term has order at least $\wh\Delta$ by \eqref{III:eq:approx}.
The remaining terms have order at least $\wh\Delta-\max(2D_1,D_2)$.
Indeed logarithmic differentiation preserves orders along the boundary, while away
from it differentiation raises a positive pole order $m$ to at most $m+1\le2m$.
At primes where $U$ is regular it remains regular under differentiation. Thus the
second equality in \eqref{III:eq:formed} gives a global section
\[
        \gamma'\in H^0\bigl(\wh Y,\Omega^1_{\wh Y}
           (\log(\pi^{-1}E)_{\rm red})\otimes\OO(-B)\bigr).
\]
Here the coefficient before accounting for the orders was $-\pi^* L$. Regularity in
codimension one suffices because the bundle is locally free. Lemma~\ref{III:lem:logint}
makes this form integrable. In a rational frame the equations \eqref{III:eq:formed}
and the first equation of \eqref{III:eq:local} give the first two equations of
\eqref{III:eq:TP} with an integrable last form, since rescaling preserves integrability.
Lemmas~\ref{III:lem:GV} and~\ref{III:lem:descentTP} complete the proof.
\end{proof}

\section{Passage to higher dimension}\label{III:sec:higher}
\currentsection{Passage to higher dimension}

Let $X$ be smooth projective of dimension $n\ge3$. We recall the construction of
the algebraic part, cf.~\cite[Definition~2.4]{AD}. A subvariety is tangent if it meets the
regular locus and its tangent space there is generically contained in the foliation.

\subsection{The maximal tangent subvariety}\label{III:sub:maximal-tangent-subvariety}

\begin{samepage}
\begin{lemma}[The algebraic part]\leavevmode\label{III:lem:maximal}%
There exist an integer $k\ge0$ and a dominant rational map $\psi\colon X\dashrightarrow B_0$
with geometrically integral generic fiber of dimension $k$ such that the following holds at a
very general point $x$. The fiber closure $W_x$ is tangent to $\FF$ and smooth at $x$. Every
integral tangent subvariety through $x$, including one singular there, is contained in $W_x$.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{III:proof:lem:maximal}
Integral tangent subvarieties, including points in $X^\circ$, are parametrized by countably
many locally closed irreducible strata of Hilbert schemes. Indeed geometric integrality is
open in the projective flat families under consideration. On the relative smooth locus,
nonvanishing of the defining form on vertical vectors is open and its projection is open.
Meeting $X^\circ$ is an open condition by flatness. Stratify the resulting loci and use
reduced structures. For each stratum let $J$ be the incidence of a member and a point of it in
$X^\circ$.

Let $k$ be the greatest dimension of a member of a stratum with dominant evaluation $J\to X$.
Points show that such strata exist. Outside a countable union of proper closed sets every
integral tangent variety through $x$ has dimension at most $k$, and there is one, say $W$, of
dimension $k$ smooth at $x$. Indeed the relative smooth locus of a dominant incidence has
dense constructible image. By generic flatness we may also require $x$ to be in a flatness
open set for each dominant evaluation.

Let $V$ be any integral tangent variety through such an $x$ and take its incidence $J$. In
\[
                         J\times_X(W\cap X^\circ)
\]
take a reduced irreducible component $B$ through $(V,x)$. It dominates $W$ because near $x$
this is the base change of a flat map, and under a flat map minimal primes contract to minimal
primes. The pullback of the universal family to $B$ is flat with geometrically integral
fibers, so its total space is irreducible. The closure $Z$ of its image contains $V$ and, by
dominance, $W$.

We check tangency of $Z$. The part in $X^\circ$ of an integral tangent variety lies in a
single leaf. Resolve the variety and restrict to the preimage of $X^\circ$. This open set is
connected and the defining form pulls back to zero there by generic tangency. Use flow boxes
along paths. Thus the members indexed by $B$ all have their regular-locus portions in the leaf
containing $W\cap X^\circ$, since each meets $W$ there. Constructibility gives a nonempty open
subset of $Z$ in this leaf. In a flow box a leaf has at most countably many plaques, by second
countability in its immersed manifold topology. Equivalently one can follow finite chains in a
countable atlas of boxes, using the countably many components of a plaque's intersection with
the next box. The transverse coordinate on a connected smooth patch of this open subset must
therefore be constant. This proves tangency. By the dimension bound at $x$, $Z=W$, whence
$V\subset W$.

There is consequently a unique dimension-$k$ member through a very general point. Choose a
dominant stratum of this dimension. Its incidence is birational to $X$, by generic uniqueness,
the reduced integral members and characteristic zero. Inverting this evaluation and projecting
to the closure $B_0$ of the stratum gives the map $\psi$. The universal family gives a
geometrically integral generic fiber. On a dense open set of smoothness the vertical tangent
spaces $K_x$ of $\psi$ vary algebraically and at very general $x$ equal $T_xW_x$.
\end{proof}

\subsection{Extension in a covering family}\label{III:sub:extension-covering-family}

We give the rational differential argument for the instance of
the extension theorem of Loray, Pereira and Touzet
\cite[Theorem~3.1 and the paragraph following it]{LPT-def} that we
use. It is important here that the general member of the family
have no rational first integral for the restricted foliation.

\begin{lemma}[Extension from the fibers]\leavevmode\label{III:lem:family}
Let $p:M\to B$ be dominant between smooth complex varieties with
geometrically integral generic fiber. Let $\omega$ be a rational
one-form defining a codimension-one foliation on $M$. Suppose
that on a very general fiber its restriction is nonzero, is the
first form of a rational triple \eqref{III:eq:TP} on that fiber, and
defines a foliation with no rational first integral.
Then $\omega$ admits a rational triple \eqref{III:eq:TP} on $M$.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{III:proof:lem:family}
Fix rational $\eta,\gamma_0$ satisfying the first two equations
on $M$ by exterior division. Put $\gamma=\gamma_0+q\omega$.
We first choose $q\in\CC(M)$ so that
\[
                 \Xi=\dd\gamma+\eta\wedge\gamma
\]
is zero in relative differentials. This is an affine linear
differential equation in $q$. On a very general fiber it has a
rational solution, since one can arrange the first two forms of
a projective triple to be the given restrictions using
\eqref{III:eq:rescale} and \eqref{III:eq:gauge}.

Here are details of the passage to the generic fiber. Define the
data including the fixed forms over a countable subfield $k$.
Choose a complex point of $B$ generic over $k$ satisfying the
hypotheses. Its fiber is the base change to $\CC$ of the generic
fiber over $k(B)$ through the corresponding embedding. A solution
over $\CC$ is a quotient of two finite expressions on an affine
open of this fiber. Spread their coefficients over a finitely
generated $k(B)$-subalgebra of $\CC$ and specialize to a closed
point with denominator still nonzero as a function. Indeed one
can express the numerator and denominator in a finite linearly
independent list over $k(B)$ and preserve a nonzero coefficient
of the denominator. The equation persists by clearing denominators,
as relative differentiation kills the coefficients. This gives
a solution after a finite extension of $k(B)$. Averaging its
conjugates gives a solution over $k(B)$, using geometric integrality
and affine linearity. Extend the constants to get the desired $q$.
Also, a rational function on $M$ constant along the restricted
foliation has zero relative differential. Otherwise its restrictions
on a general fiber would be nonconstant rational first integrals.

Take a transcendence basis $t_1,\ldots,t_b$ of $\CC(B)$.
We have $\Xi\wedge\omega=0$ and $\dd\Xi=-\eta\wedge\Xi$
by the first two equations. Since $\omega$ is nonzero relatively
and $\Xi$ is zero relatively, we can write
\[
    \Xi=\sum_j f_j\,\dd t_j\wedge\omega,\qquad
    \sum_j(\dd f_j+2 f_j\eta)\wedge\dd t_j\wedge\omega=0 .
\]
For the first equality, divide $\Xi$ by $\omega$ and
subtract from the resulting one-form a multiple of $\omega$
to kill its relative part. The second equality uses both
$\dd\omega=\eta\wedge\omega$ and $\dd\Xi=-\eta\wedge\Xi$,
which account for the factor two.
If $\Xi=0$ we are done. Otherwise take a nonzero coefficient $f_j=f$.
Comparing the terms with exactly one base differential gives
\[
              \eta+\tfrac12\dlog f=a\omega+\sum_j h_j\dd t_j .
\]
Use $\eta'=\eta-a\omega$ instead of $\eta$. Then
$\dd\eta'=\sum_j\dd h_j\wedge\dd t_j$ and
$\dd\eta'\wedge\omega=0$. Again comparing terms with one base
differential gives
$\dd_{\rel} h_j\wedge\omega_{\rel}=0$ for every $j$.
By the absence of first integrals all $\dd_{\rel}h_j$ vanish.
Thus $\dd\eta'$ is a combination of wedges of base differentials.
Wedging with $\omega$ is injective on these, so $\dd\eta'=0$.
The triple $(\omega,\eta',0)$ proves the lemma.
\end{proof}

\subsection{Restriction to threefolds}\label{III:sub:restriction-threefolds}

\begin{proposition}[Three-dimensional sections]\leavevmode\label{III:prop:reduce}
If the dichotomy holds on a very general smooth three-dimensional complete intersection of
very ample divisors in $X$, then $\FF$ is transversely projective or is a rational pullback
from a projective surface. On $\PP^n$ it suffices to use linear three-planes.
\end{proposition}

\begin{proof}\leavevmode\phantomsection\label{III:proof:prop:reduce}
If $k=n-1$ in Lemma~\ref{III:lem:maximal}, the map to a curve gives a rational first integral.
If $k=n-2$, the saturated vertical tangent sheaf of $\psi$ is contained in $T\FF$.
Let $u,v$ be a transcendence basis of $\CC(B_0)$ and identify the functions with their
pullbacks. A rational generator of the conormal, after scaling and interchanging the
coordinates if necessary, is
\[
                              \dd u+h\,\dd v .
\]
Frobenius gives $\dd h\wedge\dd u\wedge\dd v=0$. Hence $h$ is algebraic over
$\CC(B_0)$ and belongs to that field by geometric integrality of the generic fiber.
This gives descent to a smooth projective model of $B_0$ and equality after saturation.
Indeed on the model the descended rational form defines a
foliation by curves. On the common regular open set the two
conormal lines agree, and taking the saturated subsheaf
preserves that agreement on all of $X$.

Suppose $k\le n-3$. For a very general member $P$ of the indicated family and very
general $x\in P$, $T_xP$ is transverse to $K_x$ in the sense that $T_xP\cap K_x=0$.
Indeed through a fixed general $x$ the tangent planes vary dominantly in
$\Gr(3,T_xX)$ by very ampleness. Planes meeting $K_x$ nontrivially form a proper closed
subset, as do planes contained in $T_x\FF$. Apply the dimension of fibers theorem in
the incidence of pairs $(P,x)$, also to the countably many exceptional loci for $x$ in
Lemma~\ref{III:lem:maximal}. A tangent curve to the restriction through such an $x$ would
also be tangent in $X$ and thus be contained in $W_x$. Even a singular curve contributes
a nonzero tangent direction in $T_xP\cap T_xW_x$, which is impossible. In particular
the restriction has no rational first integral, since its algebraic leaves would be
covered by curves.

A pullback from a surface on $P$ would also give tangent curves
through a very general point, by taking closures of general fibers.
Hence the restriction is transversely projective. Apply
Lemma~\ref{III:lem:family} to the incidence variety of the family,
over the open set parametrizing smooth integral members, with
the foliation pulled back from $X$ by evaluation. The generic fiber
of evaluation over $X$ is an open subset of a product of projective
spaces, or of a Grassmannian in the linear case. It has dense
rational points over $\CC(X)$. Choose one avoiding the poles of
the resulting triple and pull the equations back along the
corresponding rational section. We have taken the first form on
the incidence variety to be the pullback of the original rational
form on $X$, so this gives a triple on $X$.
\end{proof}

\begin{corollary}[A plane target]\leavevmode\label{III:cor:plane}
In the surface case for projective space the surface may be taken to be $\PP^2$.
\end{corollary}
\begin{proof}\leavevmode\phantomsection\label{III:proof:cor:plane}
First one may always arrange that the generic fiber of
the surface map is geometrically integral. This is already
true of the map furnished by Lemma~\ref{III:lem:maximal}.
For any other dominant surface map take the relative
algebraic closure of its function field in $\CC(\PP^n)$.
This is a finite extension since the ambient extension is
finitely generated. Pull the surface foliation back to a
smooth projective model $B_0$ of that finite extension and
saturate. The composite distribution is unchanged at the
generic point, and the new ambient function field extension
is regular by characteristic zero.

A smooth projective model of $B_0$ is unirational. Indeed, take a point where the rational map
to this model has rank two. Its restriction to a general linear plane through the point still
has rank two there. Resolving the resulting map by point blowups gives a dominant morphism
from a rational surface. Castelnuovo's criterion \cite[Chapter~V]{Beauville} implies that the
model is rational (see also \cite[Corollary~1]{Kumar}). Choose a birational map
$B_0\dashrightarrow\PP^2$ and let $\varphi$ be its composition with $\psi$. Transport the
rational form on $B_0$ to the plane and saturate to obtain $\GG$. Its pullback agrees
generically with $\FF$ and hence agrees after saturation. The generic fiber remains
geometrically integral, hence so does a general fiber on a
suitable open set by generic flatness and openness of
geometric integrality for the projective graph.

\end{proof}

\subsection{From a covering family to a surface}\label{III:sec:assembly}
The following formulation will be useful even in situations
in which one knows nothing about the logarithmic form.

\begin{corollary}[Covering curves on a threefold]\leavevmode\label{III:cor:curvepull}
Let $X$ be a smooth projective threefold. A dominating family of
integral tangent curves gives either a rational first integral
or a surface pullback with geometrically integral generic fiber.
In either case every regular point belongs to an integral
projective tangent curve. The existence of such a family is
unchanged by passing to a smooth birational model.
\end{corollary}
\begin{proof}\leavevmode\phantomsection\label{III:proof:cor:curvepull}
The covering family gives $k\ge1$ in Lemma~\ref{III:lem:maximal}.
The first two cases of the proof of Proposition~\ref{III:prop:reduce}
give the assertion for $k=2,1$, respectively. In particular no
statement about all threefold foliations enters this implication.
The geometric generic member of the original family, over an
algebraic closure of the parameter field, has dense image over
$\CC$. Apply Lemma~\ref{III:lem:specialize}. Under a birational map
this member meets the common isomorphism locus densely. Taking
the reduced closure of its transform preserves integrality,
generic tangency and density over $\CC$. The Hilbert scheme
argument in the same lemma produces a dominating family there.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{III:thm:extensions}]\leavevmode\phantomsection\label{III:proof:thm:extensions}
Apply Theorem~\ref{III:thm:criterion} to the stated $E$ and
$\Delta$. In the curve case use Corollary~\ref{III:cor:curvepull}.
A first integral $h$ gives the triple $(\dd h,0,0)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{III:thm:definite}]\leavevmode\phantomsection\label{III:proof:thm:definite}
Propositions~\ref{III:prop:log} and~\ref{III:prop:square} give the
logarithmic zero condition and the numerical equalities.
For the same weights, \eqref{III:eq:thick} and
Proposition~\ref{III:prop:logvanish} give the three vanishings of
Theorem~\ref{III:thm:extensions}. If the correction is zero the
vanishing groups live on the empty scheme. Thus the conclusion
holds on $Y$. The common function field transports the triple
or the rational map to $X$, and agreement of distributions on
the common open set gives agreement after saturation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{III:thm:slicing}]\leavevmode\phantomsection\label{III:proof:thm:slicing}
A dominant rational map from the threefold section to a surface
provides a dominating family of tangent curves after taking
the relative algebraic closure of the surface field. Thus either
form of the hypothesis is sufficient for
Proposition~\ref{III:prop:reduce}. Apply Corollary~\ref{III:cor:plane}
in projective space.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{III:thm:regular}]\leavevmode\phantomsection\label{III:proof:thm:regular}
Take $\Delta=0$. The three groups vanish because $Z_1=Z_2=0$,
and the two remaining conditions are the hypotheses.
Theorem~\ref{III:thm:extensions} applies.
\end{proof}

\section{The correction in the presence of weak traces}\label{III:sec:mixed}
\currentsection{The correction in the presence of weak traces}

Return to the separated model of \sect{III:sec:model} and assume
that the foliation has no rational first integral. We relax
the hypothesis of Theorem~\ref{III:thm:definite} in just one respect.
Require $Q_S$ to be negative definite on every external surface
\emph{without} a weak axis. Allow arbitrary external surfaces
with a weak axis, convergent or divergent. By
Corollary~\ref{III:cor:weakall} all the axes of such a surface are
weak on it, and
\[
 K_S=\sum_a k_aD_a,\quad k_a>0,\quad Q_S k=0 .
\]
Call these curves weak traces. Set $b_a=\Rea c_{SD_a}$,
$B_S=\sum_a b_aD_a$. Here $b_a$ is an index on the external
side, unrelated to the self-intersections of ordinary traces
used in \sect{III:sec:trace}. An ordinary trace still has two
nonzero transverse eigenvalues.

\begin{lemma}[Mixed square]\leavevmode\label{III:lem:mixed}
Under these assumptions the weights of Lemma~\ref{III:lem:weights}
can be chosen with no positive compact sheet containing or
meeting a weak trace. Put $\Delta=\sum_i y_i E_i$ and
$A=N-E+\Delta$. Then $A\Delta\equiv0$ and
\begin{equation}\label{III:eq:weakBB}
   A^2\equiv\sum_{S}(B_S+2K_S),\qquad
   A\cdot D_a=N_S\cdot D_a=(Q_S b)_a .
\end{equation}
The sum runs over external weak surfaces. The restriction of
$A$ to every compact sheet is numerically equivalent to an
effective rational divisor, possibly zero.
\end{lemma}

\begin{proof}\leavevmode\phantomsection\label{III:proof:lem:mixed}
\emph{The ordinary weights.}
The only external matrices in \eqref{III:eq:weighted} are the
ordinary blocks, still negative definite. The added traces
are strong on the compact side, so have index zero there and
give no term in \eqref{III:eq:self}. They miss the irregular divisor
on the compact sheet. At a node of two such traces the intervening
ordinary corner is rational by \eqref{III:eq:oneweak}. An ordinary
corner meeting a compact irregular divisor still has a compact
opposite sheet by \eqref{III:eq:twoweak} and
Corollary~\ref{III:cor:weakall}. In particular the disjointness
properties in the marking argument are unchanged. These facts
justify the entire calculation through
Lemma~\ref{III:lem:weights} with the same ordinary trace variables.

\emph{Exclusion of weak traces from the positive sheets.}
Suppose some $D_a$ on an external weak $S$ lies on a positive
sheet. If $D_b$ meets it, the compact sides meet along an
ordinary corner and
\[
              y_{i(b)}/y_{i(a)}=r_{i(a)i(b)}=k_b/k_a
\]
by \eqref{III:eq:oneweak}. Connectedness propagates positivity
to the whole boundary of $S$ and gives $y_{i(a)}=c k_a$ there
with $c>0$. Work on the resulting positive connected component
and put $B_i=\sum_{a:\,i(a)=i}D_a$ for this $S$ only.

Use $P_i$ from \eqref{III:eq:balance} with $z=0$ and with only
the ordinary traces in $T^{(i)}$. We stress why this is
legitimate before disjointness has been proved. The identity
uses only the self-intersection relation
$y_iE_i|_{E_i}+\sum_{y_j>0}y_j C_{ij}\equiv-T^{(i)}$
and the ordinary edges. This relation follows directly from
\eqref{III:eq:self} and the weights, since every new trace has
zero compact index. The line identity for $L$ in
\eqref{III:eq:restrict} is not used here. We have
\[
 \sum_i y_iB_i^2=c\, N_S\cdot K_S=0,\qquad
 \sum_i y_i B_i\cdot P_i=0.
\]
For the first equality the $D_a$ on one compact sheet are
disjoint and $(D_a^2)_{E_{i(a)}}=N_S\cdot D_a$ by the transverse
cut. For the second, $B_i$ misses the ordinary traces and at a
corner $B_i\cdot C_{ij}=B_j\cdot C_{ji}$ counts the same nodes.
The two coefficients are $y_i y_j(u_j-u_i)$ and its negative.

Solve $P_i\cdot H_1=B_i\cdot H_1$ as in
Lemma~\ref{III:lem:nef}. All $u_i$ are strictly negative, since the
right sides are nonnegative and at least one is positive.
There is an ordinary trace in this connected component, so
$\xi\ne0$. Hodge index and \eqref{III:eq:balance} yield
\[
       0\ge\sum_i y_i(B_i-P_i)^2
                    =-\xi^{\mathsf t}Q\xi>0 .
\]
This contradiction proves the exclusion. A compact sheet
meeting a weak trace at a node contains the other weak trace
there, so disjointness holds as claimed.

\emph{Restrictions and the square.}
On each positive sheet \eqref{III:eq:restrict} now holds by the
same residue calculation, proving $A\Delta\equiv0$. On a
sheet of weight zero, \eqref{III:eq:indices} expresses $L$ as
the sum of all its traces and its irregular divisor, and
$\Delta$ restricts effectively. At a weak trace the compact
irregular divisor is disjoint and no positive component
meets it. Thus
\[
 A\cdot D_a=(D_a^2)_{E_{i(a)}}=N_S\cdot D_a=(Q_S b)_a
\]
by \eqref{III:eq:indices}, taking real parts in the last equality.
For the square, the trace contribution to $L^2$ after
subtracting the compact term from \eqref{III:eq:bb} is
$c_{SD_a}+2(g_{SD_a}-1)=c_{SD_a}+2k_a$. The ordinary terms
still sum to $-L\Delta$. Consequently
$A^2=L^2+L\Delta+A\Delta$ has precisely the extra terms
in \eqref{III:eq:weakBB} after taking real parts.
\end{proof}

For example, intersecting with $A$ gives
\[
             A^3=\sum_S b^{\mathsf t}Q_S b\le0.
\]
Even if each $b$ belongs to the corresponding kernel, this
last equality at zero need not eliminate the boundary cycles
in the formula for $A^2$. In addition the logarithmic
covector can vanish along a weak trace. Neither the numerical
nor the local hypothesis of Theorem~\ref{III:thm:extensions} can
simply be omitted from its proof.

\articlepart{IV}{Positive currents near divergent formal surfaces\\ and birational geometry}{Positive currents and formal surfaces}

\begin{synopsis}
We bound orders of positive metrics near a divergent formal
surface along a compact curve in a complex threefold. The
bound is independent of the metric and of the normal weight
in the order test. The proof compares periods of a mixed
curvature coefficient with the first obstruction to a formal
equation for the curve. It works on finite approximations and
allows singular currents. We pass to a weighted null cycle by
a root construction and descent on infinitesimal neighborhoods.
For projective threefolds the resulting bound gives a
little-$o$ estimate for spaces of sections of varying divisors,
and at most one movable ray orthogonal to the cycle on each
smooth model.
\end{synopsis}

\section{Local and projective estimates}\label{IV:sec:intro}
\currentsection{Local and projective estimates}
Consider two equations near a curve in a threefold. The first,
$x=0$, describes a smooth surface to high finite order. The
second, $t=0$ on this surface, describes the curve. We ask how
fast a plurisubharmonic weight can decrease in the regions
$|x|\le |t|^l$ as the integer or real number $l$ increases.
For a holomorphic surface the function $\log|x|$ itself gives
order $l$. For a divergent formal surface there is no such
holomorphic equation. A second obstruction, this time to a
global formal equation on the surface for the boundary curve,
will give a bound independent of $l$.

\subsection{Local setting}\label{IV:sub:local-setting}
A smooth embedded formal surface along $D$ is a compatible
system of smooth graph equations on the completion of the
ambient space along $D$. Smoothness means that the graph has
a transverse linear parameter, including at a node. Its finite
neighborhoods are analytic. The curve is an effective Cartier
divisor on the formal surface. At a smooth point of the curve
we may write a graph as
$X=\widehat g(q,t)=\sum_{j\ge0}g_j(q)t^j$, where the coefficients
are holomorphic on a common disk of the axis. At a double point
use the completion along the two axes, so the finite data are
taken modulo powers of their product. Convergence means that
the graph comes from an analytic germ. To take a truncation of
order $M$ on a smooth disk, use the actual holomorphic parameter
$x_M=X-\sum_{j=0}^M g_j(q)t^j$. Thus an inequality at order $M$
will be an inequality on an open set in $Y$. At a point of divergence
the formal graph in local parameters is not a convergent power
series. We write $N_{S/Y}$ for the dual of the conormal on the
formal surface.

Let $D$ be a compact connected reduced normal crossing curve on a
smooth embedded formal surface $S$ in a smooth complex threefold $Y$
near $D$. We also allow $D$ to be smooth. Assume
\begin{equation}\label{IV:eq:localhyp}
       \OO_D(D)\simeq\OO_D,\qquad \deg_D N_{S/Y}=0
\end{equation}
where $D$ in the first line bundle is taken on $S$, and the degree
is summed over the normalizations. Assume in addition
\begin{enumerate}
\item there is no formal function on $S$ of divisor $D$,
\item at some smooth point of $D$ the graph of $S$ is divergent.
\end{enumerate}
We take $\dd^c=\ii(\bdel-\partial)$, so that
$\dd^c h=-\dd h\circ J$ on functions. We use plurisubharmonic
weights $\varphi_i$ for a positive curvature metric on a line
bundle $G$, or a real combination of line bundles. The associated
current is $(2\pi)^{-1}\dd\dd^c\varphi_i$. For the current of
a divisor the weights are logarithms of absolute values of local
equations. A weight is locally integrable and may be $-\infty$
on a proper subset.

\begin{samepage}
\begin{mainthm}[Order estimate]\leavevmode\label{IV:thm:nodalcur}%
Under the preceding local hypotheses suppose $\deg_D G=0$. In a fixed patch on the smooth part of $D$
let $t$ cut out the boundary on $S$, and let $x$ cut out the
formal graph. Use local holomorphic coordinates to any finite
order in the graph equation. There is a finite constant $c$,
independent of the positive metric and of $l$ for all sufficiently
large $l$, with the following property. If on a smaller open patch
\begin{equation}\label{IV:eq:orderpatch}
     \varphi\le -a\rho+O(1)
           \qquad (|t|=\ee^{-\rho},\quad |x|\le\ee^{-l\rho},
                                      \quad \rho\to\infty),
\end{equation}
then $a\le c$. In this test take the graph equation to order
strictly greater than $l$. The bound in $O(1)$ may depend on
the metric and $l$. The threshold on $l$ and the upper
bound $c$ work for every sufficiently high truncation as
specified here.
\end{mainthm}
\end{samepage}

The data determining $c$ include the formal neighborhood and
the line $G$, as well as the component used in the test.
In particular the assertion does not bound all pseudoeffective
classes of degree zero simultaneously. If $G$ is trivial on
the formal surface we will obtain $c=0$. The curvature condition
is imposed on the actual ambient metric. We never restrict its
current to the divergent surface.

Here and below a patch is fixed in the parameter along the curve
as the radii shrink. We explain why two hypotheses are needed.
For a smooth $D$ the angular means of a weight at log radii
$-\rho,-l\rho$ determine a concave order function $\alpha(l)$.
At a differentiability point put $b(l)=\alpha'(l)$ and
$a(l)=\alpha(l)-l b(l)$. These are the two slopes in the
logarithmic variables. Divergence gives $\alpha(l)/l\to0$, by
testing a nonzero element of a multiplier ideal after substitution
of the formal graph. This alone allows growth such as $\sqrt l$.

To bound $a(l)$, we detect the first obstruction to a formal
defining function by a mixed coefficient of curvature. We average
in the normal circle of $S$ and integrate on a family of compact
real surfaces smoothing $D$. The total horizontal curvature is
very small by Stokes' theorem and the degree hypotheses. Positivity
then controls the mixed coefficient. A period of this coefficient
detects the obstruction multiplied by $a(l)$, up to terms from
the two line bundles. It follows that $a(l)$ has a finite limit
determined by fixed data. These two estimates together bound the
whole order function.

Nodes introduce two additional features. The normal lines may
have nonzero degree on individual components. We subtract real
multiples of the components to arrange degree zero on each.
Also, the first obstruction can come entirely from differences
of constants at the nodes. We will detect these differences
using all real periods, including those around the smoothing
cylinders.

\subsection{Projective consequences}\label{IV:sub:projective-consequences}
Suppose $Y$ is smooth projective. The weighted hypotheses in
\sect{IV:sec:face} concern a cycle $K=\sum k_aD_a$ with positive
integral coefficients, a negative semidefinite boundary matrix
$Q$ with kernel spanned by $(k_a)$, transverse ambient cuts,
two normal lines, and the two obstructions just described. In
particular we require $\OO_S(K)|_D$ trivial on the whole reduced
curve and $\deg_K N_{S/Y}=0$. Triviality on $D$ is compatible
with failure of a formal equation for $K$.

\begin{mainthm}[Growth and movable classes]\leavevmode\label{IV:thm:asymptotic}
Under the weighted hypotheses, if $B\cdot K=0$ and $L_m$ are
integral divisors with $\|[L_m]/m-B\|\le\epsilon_m\to0$ in
the real numerical divisor space, then
\[
                 h^0(Y,\OO_Y(L_m))=o(m^2(1+m\epsilon_m)).
\]
The assertion holds on smooth projective modifications with
the numerical pullback of $K$. On each smooth blowup model,
including the identity, the nonzero movable classes of degree
zero on that pullback, if any, span one ray.
\end{mainthm}

The varying error matters. The argument compares two systems
on successively higher resolutions. A bound for the rounding
of one fixed divisor would not by itself control these
systems. Theorem~\ref{IV:thm:weakgrowth} and
Lemma~\ref{IV:lem:oneray} below prove Theorem~\ref{IV:thm:asymptotic};
Lemma~\ref{IV:lem:movlimit} is a separate test for movability.
Existence of a nonzero limit requires additional data.

\subsection{A local example with a sharp bound}\label{IV:sub:local-example-sharp-bound}
\begin{example}[A divergent graph over an elliptic curve]\leavevmode\label{IV:ex:translation}
Let $C=\CC/(\ZZ+\tau_0\ZZ)$ with $\operatorname{Im}\tau_0>0$.
Suspend the following two commuting germs on a bidisk with
coordinates $(t,X)$ over its two periods,
\[
   (t,X)\longmapsto(t,X),\qquad
   (t,X)\longmapsto\bigl(t/(1+t),X+t^2\bigr).
\]
This defines a smooth threefold germ along the zero section $D$.
Indeed choose a finite cover of $C$ by small disks with lifts
to $\CC$, and use the indicated powers on their overlaps.
The cocycle identities hold as germs and only finitely many
changes occur on a relatively compact refinement. Shrinking
the transverse disks realizes a neighborhood of the section.

There is a unique $\widehat g\in t\CC[[t]]$ with
\[
         \widehat g(t/(1+t))-\widehat g(t)=t^2.
\]
The difference operator sends $t^j$ to $-j t^{j+1}$ plus
higher terms, giving existence and uniqueness recursively.
The graph $X=\widehat g(t)$ defines $S$ and
$X-\widehat g(t)$ is invariant, so $N_{S/Y}$ is trivial.
The normal of $D$ on $S$ is also trivial. If an equation of
$D$ existed on $S$, its linear coefficient would be a nonzero
constant. Normalize it to one. Over $\CC$ the quadratic term
$h(u)t^2$ would have
$h(u+1)=h(u)$ and $h(u+\tau_0)=h(u)+1$. Then $h'$ descends
to $C$, hence is constant. The first period forces it to be
zero, contradicting the second.

If $\widehat g$ converged, $F(s)=\widehat g(1/s)$ would be
holomorphic for $|s|$ sufficiently large, tend to zero at
infinity, and satisfy $F(s+1)-F(s)=s^{-2}$. Summing on a
right half-plane gives
\[
                      F(s)=-\sum_{j\ge0}(s+j)^{-2}.
\]
The right side continues meromorphically with double poles at
all nonpositive integers, by normal convergence away from those
points. Uniqueness of continuation on the exterior of a disk
contradicts holomorphy there. Thus the graph is divergent.

Take $G$ to be the line of the ambient divisor $t=0$.
It has degree zero along $D$ and its divisor metric has order
one at every slope. Remark~\ref{IV:rem:sign} and the proof of
Theorem~\ref{IV:thm:nodalcur} give $c=1$ for this very line.
Thus the local theorem can give a sharp nonzero bound even
when both normal lines are trivial.
\end{example}

\subsection{Order of the proof}\label{IV:sub:order-proof}
We construct the smoothing and the fiber Poisson inverse in
\sect{IV:sec:currents}. The real periods in \sect{IV:sec:periods}
detect both the normalization and the graph part of an
obstruction. Sections~\ref{IV:sec:nodalcur} and~\ref{IV:sec:slopes}
give the curvature estimates and the distributional period
identity. The weighted argument in \sect{IV:sec:face} takes two
successive cuts on each infinitesimal neighborhood.
Sections~\ref{IV:sec:growth} and~\ref{IV:sec:movable} give the
projective consequences. The last section computes two
related exceptional intersection classes.

\smallskip
Here is the order of the limits in the local proof. First
fix the first nonzero obstruction, say in degree $n$, and
the reference data for the two lines through degree $n$.
On each bounded interval of large slopes choose a finite
graph approximation, then hold it fixed while sending the
radial scale $T$ to infinity. This gives an identity for the
slopes on that interval. It is only after identifying these
limits on overlapping intervals that we send $l$ to infinity.
The proof does not require derivative estimates uniform in
the order of approximation.

\section{Finite approximations and the fiber Laplacian}\label{IV:sec:currents}
\currentsection{Finite approximations and the fiber Laplacian}

\subsection{The first additive obstruction}\label{IV:sec:obstruction}
Put $\II=\OO_S(-D)$. Triviality of $\OO_D(D)$ lets us choose
local parameters $t_i$ of $D$ with $t_i/t_j=1$ on $D$.
Suppose they agree modulo $\II^{n+1}$ for some $n\ge1$.
Then $t_i^{-n}-t_j^{-n}$ is regular on the formal surface.
If the additive cocycle
\begin{equation}\label{IV:eq:ob}
                 [(t_i^{-n}-t_j^{-n})|_D]\in H^1(D,\OO_D)
\end{equation}
vanishes, add regular local functions to the inverse powers
so that their differences vanish on $D$. Take inverse $n$-th
roots with the original leading terms. These roots are obtained
by the binomial series on units congruent to $1$ modulo $\II$.
The new $t_i$ differ from the old ones in order at least $n+1$
and agree modulo $\II^{n+2}$. Indeed the linear term in
$(1+v)^{-n}$ is $-nv$. All corrections can be made on a fixed
small Stein cover on which the local graph coordinates exist.
One may lift functions from the reduced curve there, using
the two branch values with their common value counted once at
a node.

If the process continued indefinitely its compatible jets
would give a global formal function of divisor $D$.
Thus \eqref{IV:eq:ob} is nonzero at a finite stage. In particular
we only need finite lifts of the local equations. The
normalization sequence
\[
 0\longrightarrow\OO_D\longrightarrow \nu_*\OO_{\widetilde D}
     \longrightarrow\bigoplus_{p\ {\rm a\ node}}\CC_p
     \longrightarrow0
\]
records the two sources of the obstruction. The last map is
the difference of the two branch values. Its contribution
to $H^1(D,\OO_D)$ is the first cohomology of the dual graph
with complex coefficients.

\subsection{The smooth four-dimensional model}\label{IV:sub:smooth-four-dimensional-model}
Use the finite stage just obtained in degree $n+1$.
Thus $n\ge1$ and holomorphic representatives $t_i$ of local
defining functions of $D$ on $S$ agree modulo $t_i^{n+1}$, but
the additive class of their first differences is nonzero in
$H^1(D,\OO_D)$. Every finite neighborhood in this construction
is analytic. Near a node take one inner bidisk with $t_i=u v$.
We use the two branch coordinates also in the ambient threefold
together with a graph equation $x_i$ to any desired order.
Indeed lift parameters on the smooth formal surface to
holomorphic representatives modulo a sufficiently high power of
the ideal of $D$, then use independence of their linear parts.
In particular the graph equation can be truncated in powers
of $u v$, since $D$ is Cartier on the formal surface.

Here is the order in which the choices are made. Fix $n$, the
defining functions through degree $n+1$, their lifts to ambient
coordinates, and the cover and cuts on the normalization. On
each prescribed smooth disk choose actual coordinates $(q,t,X)$
with $D=(t,X)$, using a lift of the chosen local equation for
$t$. Take the projection $(q,t)$ \'etale on the formal surface
along the disk. It identifies the formal graph with
$X=\wh g(q,t)$, with coefficients holomorphic on the disk.
Indeed the formal inverse is unique at each order and the
local inverses agree on overlaps. Replacing the disk by a
smaller one at this stage works for all coefficients. For each
order $M$ use $x=X-\wh g_{\le M}(q,t)$ on this disk. Thus the
actual coordinates $q,t,X$ are the same for all $M$. Convergence
of the graph as a germ is independent of this projection by
the analytic inverse function theorem.

Now take an arbitrarily large order $M$. On the inner node bidisk
use the graph $x_i=0$ to that order. On the cores, meaning the
complements of the smaller node disks in the normalization,
form a smooth approximating surface $S^{(M)}$ as follows.
Use a smooth tubular projection over each core, agreeing with
the branch projection in the collars. The formal graph specifies
the Taylor polynomial of a smooth graph over the two real
normal directions of $D$ in $S$. To see this, realize its
truncation in each adapted chart and express it as a graph
in the smooth tube. The graph polynomials agree through the
prescribed order by formal equality and smooth substitution.
Patch them by a smooth partition of unity keeping the node
graphs on their end collars. Thus $x_i|_{S^{(M)}}=O(|t_i|^{M+1})$
on these pieces, with the corresponding differentiated Taylor
estimates. Any fixed loss in the jet order can be absorbed by
increasing it at the outset. On prescribed disjoint small disks
of the smooth part one can keep the graph and projection of a
single chart unchanged.

Choose a smooth complementary complex line to the real tangent
planes, using the last coordinate direction in the node charts
and the prescribed smooth disks. Along $D$ the tangent planes
of the model are complex. There a choice of complement is a
complex-linear splitting of the tangent quotient. Such splittings
form an affine space in each fiber, so a partition of unity
extends the prescribed choices from the collars across the
cores. Extend the lines smoothly in the tube using a connection,
retaining the coordinate lines on the prescribed charts. Real
transversality is open and persists after shrinking. Let $J$ be the almost complex
structure on $S^{(M)}$ obtained by identifying its tangent space
with the quotient by this line. On the cores, the complex
structure pulled back using the tangential holomorphic coordinates
and $t_i$ differs from $J$ by $O(\epsilon^{M-2})$ in frames scaled
by $|t_i|\asymp\epsilon$. This follows by differentiating the
estimate for $x_i$. All the estimates below hold with derivatives
of any specified finite order in the scaled coordinates.

Use the notation
\[
                    z=\ee^{-\rho+\ii\theta},\qquad
                      \epsilon=\ee^{-\rho}
\]
for a smooth normal parameter on this model. It can be chosen
to satisfy
\begin{equation}\label{IV:eq:dbarz}
              \bdel_J\log z=z^n\eta+O(\epsilon^{n+1}),
\end{equation}
where $\eta$ is a fixed $(0,1)$-form supported on the interiors
of the cores representing a nonzero class in $H^1(D,\OO_D)$.
In fact use a partition of unity average of the $t_i$,
using only the node chart on each inner bidisk. On a core
$z=t_i+u_i t_i^{n+1}$ through this order. The differences of
$u_i|_D$ are the obstruction cocycle up to sign and a fixed
nonzero factor, so that $\eta=\bdel_D(u_i|_D)$ has the required
property. A normal differential of a smooth coefficient gains
a power of $\epsilon$ in the scaled coordinates. The same
construction keeps $z=t_i$ over the prescribed small disks.

For the sign and normalization, if $z=t_i+u_i t_i^{n+1}$
through that order, then
$t_i^{-n}=z^{-n}+n u_i+O(\epsilon)$ on the cores.
Thus the cocycle in \eqref{IV:eq:ob} is
$n(u_i-u_j)|_D$. We use the class represented by
$\eta=\bdel_D u_i$, with this factor divided out. The
choices of these leading terms are made once and are
independent of the approximation order.

\subsection{Reference geometry and conventions}\label{IV:sub:reference-geometry-conventions}
Use $z$ itself as parameter, with $\rho=-\log|z|$ and
$\theta=\arg z$ of period $2\pi$. If one used $W=z^{-n}$
instead, the log modulus and lifted argument of $W$ would be
$n\rho$ and $-n\theta$, respectively. We keep $\rho,\theta$
throughout. A core is a fixed component of the normalization
with the open end disks removed. Over it the two real
components of $z$ are submersion coordinates for large $\rho$.
Use smooth lifts, keeping the branch parameter fixed in end
collars, and integrate along radial segments to identify these
parts of a level with the fixed cores. Compactness allows a
uniform choice of small radius for a given model.

At a node $uv=z$. Cutting at $|u|,|v|=r_0$ gives the cylinder
\begin{equation}\label{IV:eq:cylinder}
  0\le s=-\log(|u|/r_0)\le L_e=\rho+2\log r_0,\qquad
       \alpha=\arg u,\qquad \arg v=\theta-\alpha .
\end{equation}
The cores with these cylinders inserted give a compact
connected oriented real surface $F=F_{\rho,\theta}$. Use the
complex structure of the cores and the annulus to define $J_0$
on $F$. Choose a conformal metric equal to
$\dd s^2+\dd\alpha^2$ on each cylinder and on the adjoining
fixed collars. There are $O(1+\rho)$ charts of uniform size with
bounded overlap and uniformly bounded derivatives of the metric.
Only the lengths and end twists vary.

Lift $\partial_\rho,\partial_\theta$ to $R,V$, holding the
point on each core fixed. On the cylinder let $R$ change $s$
at rate $\chi(s/L_e)$ and let $V$ change $\alpha$ at the
same rate, where $\chi=0$ near $0$ and $\chi=1$ near $1$.
The other one of $s,\alpha$ is held fixed. Thus
\[
  R(\log u,\log v)=(-\chi,-(1-\chi)),\qquad
  V(\log u,\log v)=\ii(\chi,1-\chi).
\]
These formulas keep $u$ fixed at the first end and $v$ at
the second. They give $JR=-V$ and $J(TF)=TF$ on the
cylinders. Transport derivatives of the fiber metric and star
operator are $O(1/\rho)$ there and vanish on the cores. The
bracket of the lifts is vertical and uniformly bounded with
derivatives.

On the cores, in the frames just chosen, $J$ differs from the
product structure by $O(\epsilon)$, and its block from $TF$
to the parameter plane is $O(\epsilon^n)$ by \eqref{IV:eq:dbarz}.
Indeed $\dd\log z$ vanishes on $TF$ and
$\dd\log z\circ J=\ii\,\dd\log z-2\ii\,\bdel_J\log z$.
The other estimates follow from smooth dependence on $z$
in the trivializations and the standard normal complex
structure at $z=0$. The reference family of cores, collars,
cylinders, twists and metrics may be kept identical as $M$
increases. Only the embedding of the model and its induced
almost complex structure depend on the higher approximation.

We write $O_{\rm pol}(\epsilon^j)$ for a bound by
$C(1+\rho)^b\epsilon^j$ in the uniform frames, including
derivatives of each prescribed fixed order. The exponent $b$
can depend on that order. Only finitely many differentiations
are required for a given estimate. We choose $M$ after fixing
the required powers of $\epsilon$ and a bounded slope interval.

\begin{lemma}[Exact Poisson inversion]\leavevmode\label{IV:lem:uniform}
Let $*\dd_F u=-\dd_Fu\circ J_0$ on functions. For any smooth
two-form $g$ of integral zero on $F$ the equation
\[
                         \dd_F(*\dd_F u)=g
\]
has a unique solution of area mean zero. One can prescribe zero
mean against a fixed core disk density of mass one instead.
For either choice the inverse preserves
$O_{\rm pol}(\epsilon^j)$ for every fixed real $j$, with all
fixed fiber and transport derivatives. Equivalently each fixed
output seminorm is controlled by a polynomial in $1+\rho$
times a finite higher input seminorm.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{IV:proof:lem:uniform}
With the displayed star convention the operator is minus the
nonnegative scalar Laplacian times the area form. Its kernel
consists exactly of the constants by connectedness, and the
integral condition gives solvability on the closed surface.
Here we need the inverse only for scalar functions. The
zero eigenvalue is removed exactly.

Use a connected cover by the uniform core charts and successive
overlapping cylinder patches of bounded length. The overlaps
along a connected spanning subgraph have area bounded below
independently of length. Poincar\'e on one patch compares a
function to its average with a uniform constant. On each such
overlap this bounds the difference of the two patch averages
by $C$ times the gradient norm on their union. Chaining along
at most $O(1+\rho)$ patches and summing gives, for example,
$\|u-\overline u\|_2\le C(1+\rho)^2\|\dd_Fu\|_2$.
Pair the equation with the mean-zero solution to bound its
gradient and then its norm with polynomial loss. Interior
elliptic estimates on fixed enlargements of the uniform charts
give the bounds for higher fiber derivatives.

After transport to a fixed fiber, add the projection onto
constants to the scalar Laplacian. The resulting invertible
elliptic operator depends smoothly on the parameters. On
differentiating the equation, the highest differentiated
solution is acted on by the original Laplacian. The other
terms contain lower parameter derivatives and uniformly
bounded coefficient derivatives. Differentiate the mean
condition as well to recover the constant. Induction gives
the parameter estimates. Subtracting a disk mean changes
only that constant. The factor $\epsilon^j$ is constant on
each fiber and its lift derivatives cost fixed factors,
which proves the last assertion.
\end{proof}

\section{Periods on the compact levels}\label{IV:sec:periods}
\currentsection{Periods on the compact levels}
A test supported on a handle sees ordinary cohomology of a
component. A test with nonzero angular period in a neck is
also needed when the obstruction is a difference of constants
at nodes. We use real harmonic forms for both purposes.

\subsection{Tests by real periods}\label{IV:sub:tests-real-periods}

Work locally in a bounded interval
of $\theta$ and use real closed one-forms $\beta$ on $F$ in transported
cohomology classes. We can choose them bounded with all fixed derivatives
in the uniform charts. Their angular periods around the cylinders are
$2\pi b_e$, with signed sum zero at every vertex. All such choices and
all handle periods on the cores are possible. To construct representatives
use closed forms on the cores agreeing with $b_e\dd\alpha$ in the end
collars, with signs at the two ends adjusted by orientation. Extend over
the cylinders by $b_e\dd\alpha$. Periods of paths crossing cylinders may
change under twists. Correct their periods by closed forms supported in
fixed collars, differentials of functions constant at either end of a
collar. The required corrections are bounded on the stated angle interval.
In particular a graph class, that is, one coming from $H^1$ of the dual
graph with real coefficients, has representatives supported in such collars.
Write $\beta_h$ for the harmonic representative with respect to $J_0$.
All its fixed derivatives, including parameter derivatives, have
polynomial bounds in $\rho$. Indeed $\beta_h-\beta$ is the
differential of a solution of the fiber Poisson equation with
right hand side the signed codifferential of $\beta$, so
Lemma~\ref{IV:lem:uniform} applies.

\begin{lemma}[Harmonic tests]\leavevmode\label{IV:lem:periods}
The following statements hold uniformly on bounded angle intervals.
\begin{enumerate}
\item On fixed cores $\beta_h$ converges smoothly to the real part of a
meromorphic differential on the normalization with at most simple poles
at the cuts continued to the punctures. The residues are purely imaginary
and opposite at the paired punctures. The limiting forms depend only on
the angular and core handle periods. Their $\rho$ and $\theta$ derivatives
in the fixed core coordinates, meaning the derivatives of $\beta_h$
before passage to the limit, tend to zero.
\item If $\xi$ is a smooth $(0,1)$-form supported in the interiors of the
cores representing a nonzero class of $H^1(D,\OO_D)$, then
\[
               J_\beta(\xi)=\lim_{\rho\to\infty}\int_F\xi\wedge\beta_h
\]
is nonzero for some $\beta$. For every graph test $\beta$, meaning a
class pulled back from the dual graph, $J_\beta(\xi)=0$. Such a test has zero
angular and handle periods.
\item Let $\delta$ be a fixed nonzero graph class with harmonic representative
$\delta_h$. With the fiber star operator $*$ put
$U_\beta=\int_F *\delta_h\wedge\beta_h$. Then
\[
               |\partial_\rho U_\beta|\le C/\rho^2,\qquad
               |\partial_\rho U_\delta|\ge c/\rho^2 .
\]
The last derivative has constant sign for large $\rho$.
\end{enumerate}
\end{lemma}

\begin{proof}\leavevmode\phantomsection\label{IV:proof:lem:periods}
Minimization of the norm shows that
$\|\beta_h\|_2^2\le2\pi\sum_e b_e^2 L_e+O(1)$ by the representatives
just constructed. The leading contribution is already required by the
angular means. On a cylinder write
\[
        \beta_h=a_e\dd s+b_e\dd\alpha+\beta_e^\perp .
\]
The two means are constant by closedness and coclosedness. The remainder
has bounded $L^2$ norm and decays exponentially with all fixed derivatives
in the middle of the cylinder, by expansion of the harmonic coefficients
in nonconstant Fourier modes from the two ends. More explicitly these
modes are linear combinations of $\exp(-|j|s)$ and
$\exp(-|j|(L_e-s))$, $j\ne0$, with coefficients bounded on fixed
end collars by interior elliptic estimates. This gives a bound independent
of $L_e$ for the integrals of the remainder along straight paths across
the cylinders. The same interior estimates give compactness on cores
with fixed end collars.

In fact $a_e=O(1/\rho)$. The vector of signed fluxes $(a_e)$ is a
circulation, by coclosedness on each core. For every graph cycle the
corresponding signed sum of $L_e a_e$ is bounded, by taking a path
through the indicated cylinders, closing it on the cores, and using
the prescribed periods. On the circulation space this bounds $\rho a_e$
since $L_e=\rho+O(1)$. The limiting forms now have the stated residues
and are determined by the periods, since two choices differ by a
harmonic form on a compact normalization with zero periods. For the
derivative assertion pull back by the chosen lifts. A derivative of
the harmonic representative is exact, as its cohomology class is fixed.
The first variation of the star operator on one-forms has norm
$O(1/\rho)$, supported in the cylinder interiors. Differentiate
orthogonality to exact forms as in Lemma~\ref{IV:lem:uniform}. The $L^2$
norm of the derivative is $O(\|\beta_h\|_2/\rho)=O(1/\sqrt{\rho})$,
giving the assertion on cores by interior estimates.

For (ii) the complex span of the $(1,0)$ parts of these limiting forms
is the space of sections of the dualizing line of $D$. Indeed the
holomorphic forms on the compact normalizations occur by prescribing
the handle periods. The allowed lists of residues are the complexified
circulations by the simple-pole, opposite-residue description of the
dualizing line. These occur by prescribing the angular periods.
Serre duality on the nodal curve is given by integrating against these
differentials for representatives supported off the nodes. This also
follows from the normalization exact sequence, by integration by parts
on the punctured branches for a representative exact on every component.
It gives the sum of the differences of primitive values at the nodes
times the corresponding residues. If the component classes vanish, the last pairing is
the evaluation of a graph cochain on all circulations. A
cochain vanishing on them is a vertex coboundary by the
incidence matrix. This proves (ii) also for an obstruction
supported entirely on the graph. The detecting tests in
that case have angular periods. They should be distinguished
from the graph tests themselves.

For (iii), $\|\delta_h\|_2^2=O(1/\rho)$ by spreading the jumps of
representatives over the cylinders, using multiples of
$\chi'(s/L_e)\dd s/L_e$. The derivative of the pairing in (iii)
uses only the derivative of the star operator. In fact the
two derivatives of the transported representatives are
exact and hence orthogonal to the harmonic forms. This is
why the calculation requires the harmonic representatives
on the actual levels, even though the test classes are fixed. In fact $U_\beta$ is the negative of the $L^2$ pairing.
In the pullback by the radial lift the two metric coefficients on a
cylinder change at rates $2\kappa_e,0$, with
$\kappa_e=\chi'(s/L_e)/L_e$. Hence the coefficients in the pairing
of covectors, including the area element, change at rates
$-\kappa_e,\kappa_e$. The support of $\kappa_e$ is at distance at least
$c_0 L_e$ from both ends, and $\int_0^{L_e}\kappa_e\dd s=1$.
Since $b_e(\delta)=0$, we obtain
\[
       \partial_\rho U_\beta=
           2\pi\sum_e a_e(\delta)a_e(\beta)+O(\ee^{-c_1\rho}).
\]
This proves the upper bound. Take a cycle with nonzero fixed graph
period $p$ of $\delta$. In the path computation above the contributions
from cores and nonconstant modes are now $O(\rho^{-1/2})$ by the
smaller norm. Thus
\[
             0<|p|\le C\rho\max_e |a_e(\delta)|+O(\rho^{-1/2}).
\]
For $\beta=\delta$ the sum of squares therefore gives the asserted
lower bound, with positive sign.
This proves the lemma.
\end{proof}

\subsection{Curvature and periods of the weights}\label{IV:sub:curvature-periods-weights}

Use two systems of transition functions on $S$. The first is
that of $G$ restricted to $S$. The second, denoted $U$, consists
of the linear changes $x_i/x_j$ of the normal coordinate,
restricted to $S$. Here the quotient means the leading multiplier modulo the
square of the formal ideal. This system has the degrees of $N_{S/Y}$
since the coordinates of a normal vector change by these
multipliers. We use real smooth weights with
$h_i^U-h_j^U=\log|x_i/x_j|$ and the analogous convention for $G$.

For either $V=G,U$ choose real numbers $d_a^V$ so that
\[
                         V-\sum_a d_a^V D_a
\]
on the formal surface has degree zero on every component. The intersection
matrix is the negative graph Laplacian since $D$ has trivial normal
line. Indeed its off-diagonal entries count mutual nodes and
the row sums vanish. A self-node contributes to the periods
but not to this Laplacian. Its image is the hyperplane of
vectors with sum zero by connectedness. This proves solvability by the total degree hypothesis. For an
integral line choose rational coefficients, and for real combinations
use linearity. Indeed a real combination of total degree zero is
a real linear combination of integral systems of total degree
zero, since the degree equation is rational. For $G$ trivial on
$S$ take zero coefficients.
Build weights for the system of degree zero on each component and add
back the terms $d_a^V\log|u_a|$ in local equations of the branches.
These terms have zero curvature off the divisor. This assertion holds
to arbitrarily high order on our model, using holomorphic equations near
the inner bidisks and their finite-order counterparts on the cores.

There are now three possibilities for the integer $j_V$.
\begin{enumerate}
\item On the normalization choose constant unitary changes of frames
for the degree-zero system restricted to $D$. The changes at the nodes
may have moduli different from one. A system with constant changes of
frames on $D$ itself is obtained by gluing the flat frames with these
constant identifications. If the logarithms of the moduli represent a
nonzero real graph class, set $j_V=0$.
\item Otherwise use unitary changes on $D$ and take $1\le j_V\le n$
at the first nonzero additive class. To define this class take
the transition logarithms after dividing out their constant
terms. They form an additive cocycle vanishing on $D$.
If it vanishes through degree $j-1$, its degree $j$ coefficients
give a cocycle in $\OO_D$ since $\OO_D(D)$ is trivial. A zero
class can be removed by changes of local holomorphic frames
to this order. Proceed successively up to degree $n$. Write
$\xi_V$ for a representative of that class supported on the fixed cores.
\item Use $j_V=n+1$ if neither obstruction occurs through order $n$.
\end{enumerate}
In (i) the sign of the graph class $\delta_V$ is specified by using
$\dd_F h_i^0$ as representative, where $h_i^0$ are smooth splittings of
the real constant changes of log modulus. They can be taken constant
over the long cylinders, with differentials supported on the cores.
Here and in what follows $j_V=0$ refers only to the
\emph{moduli} of constant transitions. Unitary holonomy
by itself contributes no such term.
In (ii) a smooth additive splitting with leading terms $v_i t_i^{j_V}$
gives $\xi_V=\bdel v_i|_D$. Use just one chart at each node and choose
the splitting zero on the inner bidisk there. These constructions use
the normalization and the same local unit on the two branches at
their attachment. Rational multiples of lines can be treated by
clearing denominators. For real combinations take sums of the
logarithms of moduli, and sums of the positive-order logarithmic
cocycles. Constant real coboundaries and the higher holomorphic
coboundaries for such a sum may be removed by local additions of
pluriharmonic weights. When using the original local frames
one adds back these local changes of weight. They have zero
curvature to the prescribed accuracy.

Make these choices through order $n$ once and for all on the
formal neighborhood, including the choices of $d_a^V$. The
graph periods, $j_V$, and the cohomology classes in orders at
most $n$ are then fixed. Only higher jets and the smooth
approximations to them need to be chosen again when $M$ is
increased. All these choices are independent of the positive metric.
For real combinations the preceding construction can also be
read as a calculation on additive transition data. Fix
constant unitary parts on the normalization for each integral
summand. A real linear combination of logarithms at positive
order has no ambiguity from multiples of $2\pi\ii$, since
the constants were divided out first. The smooth weights
need only their real parts.

\begin{lemma}[Curvature of the reference weights]\leavevmode\label{IV:lem:weightperiod}
Fix $K>2n+6$. The smooth weights $h_i^V$ can be chosen so
that their curvatures on the model differ from exact forms
$\Theta_V=\dd\lambda_V$ by $O_{\rm pol}(\epsilon^K)$ and
\begin{equation}\label{IV:eq:nodflat}
                        \Theta_V|_F=O_{\rm pol}(\epsilon^K).
\end{equation}
For $j_V>0$ we have $\Theta_V=O_{\rm pol}(\epsilon^{j_V})$.
For $j_V=0$ we have
\begin{equation}\label{IV:eq:nodezero}
          \|(\iota_R\Theta_V)|_F\|_2=O(\rho^{-3/2}).
\end{equation}
For the tests of Lemma~\ref{IV:lem:periods} put
\[
         H_{V,\beta}=\int_F(\iota_R\Theta_V)|_F\wedge\beta_h .
\]
Then
\begin{equation}\label{IV:eq:nodeHV}
 H_{V,\beta}=
 \begin{cases}
  \partial_\rho\int_F *(\delta_V)_h\wedge\beta_h
                                      +O_{\rm pol}(\epsilon),& j_V=0,\\
  2\Rea(-\ii j_V z^{j_V} J_\beta(\xi_V))+o(\epsilon^{j_V}),
                                                   &1\le j_V\le n,\\
  O_{\rm pol}(\epsilon^{n+1}),& j_V=n+1 .
 \end{cases}
\end{equation}
\end{lemma}

\begin{proof}\leavevmode\phantomsection\label{IV:proof:lem:weightperiod}
Form a smooth
additive splitting of the positive-order logarithms by partition
of unity. Take the real parts for the weights, together with
the previously described constant-term splittings and branch
logarithms. From $\dd^c_J$ of these weights with branch logarithms
omitted subtract the differential of the imaginary part of the
additive splitting. This gives a global one-form up to errors of
arbitrarily high order, as the subtracted differentials on
overlaps cancel $\dd^c$ of the real changes of logarithms because those
changes are holomorphic to that order. The differences in the
constant terms have zero differential. The branch logarithms
have zero curvature to the same accuracy away from the boundary.
One more partition of unity makes the one-form global with
differential equal to the desired curvature up to such errors.
Its differential has integral zero on each $F$. In particular
the uncorrected primitives on $F$ are
\[
 \begin{cases}
        *\delta_V+O_{\rm pol}(\epsilon),&j_V=0,\\
        2\Rea(\ii z^{j_V}\xi_V)+O_{\rm pol}(\epsilon^{j_V+1}),
                   &1\le j_V\le n,\\
        O_{\rm pol}(\epsilon^{n+1}),& j_V=n+1 .
 \end{cases}
\]
Here $*\dd h=-\dd h\circ J_0$. For the positive orders use
$\dd^c\Rea v-\dd\operatorname{Im}v=2\Rea(\ii\bdel v)$.
In positive order the full primitive, including its two
components in parameter directions, is
$O_{\rm pol}(\epsilon^{j_V})$. Indeed we have removed all
terms of lower order from the transition logarithms and are
using scaled differentials. This bound persists in the corrections
below and gives the full curvature estimate.

To get \eqref{IV:eq:nodflat} solve the Poisson equation on each
$F$ to cancel the fiber curvature by
$\dd_F(*\dd_F h)$, and add the global function $h$ to the weights.
Take zero area mean, or normalize on a fixed core disk. The
inverses and their parameter derivatives cost at most polynomial
factors by Lemma~\ref{IV:lem:uniform}. In applying $\dd\dd^c_J$
the error from $J$ in the two $F$ directions
has a factor $\epsilon$ on cores and vanishes on cylinders, since
$TF$ is complex there. Iterating a fixed number of times gives \eqref{IV:eq:nodflat}.
A correction by a global function $h$ adds
$*\dd_F h$ to the fiber primitive up to an error smaller by this
factor. This term pairs to zero against any harmonic $\beta_h$.

We give an additional bound in case (i). Use as the initial correction
a function $B$ with
\[
               \delta_V+\dd_F B=(\delta_V)_h ,
\]
normalized by mean zero on a fixed core patch. The leading curvature
on each fiber is then zero. The function $B$ is uniformly bounded.
Indeed the integrals of $(\delta_V)_h$ over paths of bounded length on
the cores and across the cylinders are bounded by the proof of
Lemma~\ref{IV:lem:periods}, including paths to an intermediate point on a
cylinder. The fiber gradient is $O(\rho^{-1/2})$ in uniform charts
away from the fixed support of $\delta_V$, by the smaller norm for a
graph class. For either lift $Z$ of a parameter field we have
\[
         \|\dd_F(ZB)\|_2=O(\rho^{-3/2}),\qquad
                         \|ZB\|_\infty=O(1/\rho).
\]
Indeed $\delta_V$ is fixed by transport, and the derivative of
$(\delta_V)_h$ has the first bound by the variation of the star
operator. The oscillation of $ZB$ is bounded by $O(\sqrt{\rho})$
times this bound. To see this, chain the means on $O(\rho)$
overlapping unit disks using local Poincar\'e and Cauchy--Schwarz.
The pointwise deviations are bounded by interior estimates for
the differentiated harmonic equation. Its inhomogeneous term uses
the derivative of the star operator, bounded with derivatives by
$O(1/\rho)$, and $(\delta_V)_h$, bounded with derivatives by
$O(\rho^{-1/2})$ in every uniform disk.
To obtain \eqref{IV:eq:nodezero}, differentiate $*(\delta_V)_h$ by $R$ and subtract
$\dd_F(\lambda_V(R))$, up to $O_{\rm pol}(\epsilon)$.
The first differentiated form has the asserted bound and
$\lambda_V(R)$ is the angular derivative of $B$ to this accuracy,
since $JR$ is minus the angular lift on the cylinders and to
$O(\epsilon)$ on the cores. The further Poisson corrections are
$O_{\rm pol}(\epsilon)$.

Finally $H_{V,\beta}$ is the derivative of $\int_F\lambda_V|_F\wedge\beta_h$
up to $O_{\rm pol}(\epsilon^K)$ by Cartan's formula. The derivative
of $\beta_h$ is exact with primitive of polynomial growth by
Lemma~\ref{IV:lem:uniform}, so its term can be integrated by parts
using \eqref{IV:eq:nodflat}. Use the primitive expansions, orthogonality
of $*\dd_F h$ to the tests in the wedge pairing, and the first part of
Lemma~\ref{IV:lem:periods}. All limits here are uniform on the stated
parameter ranges.
\end{proof}

\section{Averaging a positive current}\label{IV:sec:nodalcur}
\currentsection{Averaging a positive current}

We continue the proof of Theorem~\ref{IV:thm:nodalcur}.
Curvature forms in the estimates below are written without
the common positive factor $1/(2\pi)$. The parameter
$\rho$ controls the distance to the boundary inside the approximating
surface. A second parameter $\sigma$ measures distance normal to
this surface. Throughout the calculation a differential on the
four-dimensional model means a differential at fixed $\sigma$.

\subsection{Averaging in the normal line}\label{IV:sub:averaging-normal-line}
Choose a smooth tubular map on the complementary complex line of
\sect{IV:sec:currents}, with that inclusion as normal differential.
Use the holomorphic product on the inner node charts and the
chosen small disks. Write $x_i^{\rm lin}$ for the linear coordinate
induced by the differential of the graph parameter $x_i$ on this
line. The weights $h_i^U$ on the model give a metric for this
coordinate, correcting any discrepancy of arbitrarily high order
by a smooth partition of unity. Indeed the coordinate changes of
the differential agree with those of the formal normal line to
the specified order by differentiation of the graph equations.
Extend the weights $h_i^G$ to a metric on the ambient tube by
projection in each frame, adjusting by partition of unity for
the actual frame changes. These changes differ from their
restrictions by $O(|x_i^{\rm lin}|)$. On the chosen small disks
we keep the projected extension unchanged.

We use large intervals of logarithmic radii. Write
\[
               \sigma=\log|x_i^{\rm lin}|-h_i^U,\quad
            r=\rho/T,\quad s=-\sigma/T,\quad l=s/r .
\]
Here $s$ is a new parameter, independent of the cylinder length coordinate. Take $T\to\infty$
and work in compact subsets of
\[
                 1<r<2,\qquad l_0<l<l_1 ,
\]
where $l_0>K+10+\max_a|d_a^U|$ and $l_1$ is arbitrary and fixed.
Integrals in the parameters will use $\dd r\,\dd s\,\dd\theta$.
A distribution in the new coordinates is transported as a
scalar, so an ordinary function is evaluated at
$(\rho,\sigma)=(Tr,-Ts)$ with no additional factor. Equivalently
the measure in the original variables is
$T^{-2}\dd\rho\,\dd\sigma\,\dd\theta$ using positive densities.
Statements about distributions on this region use compactly supported
tests, with angle tests allowed on bounded lifted intervals. We also
use estimates on unit charts in $\rho,\sigma,\theta$ with the
unscaled differentials. An error of order
$O_{\rm pol,dist}(\epsilon^j)$ on these charts means that after
multiplication by $\epsilon^{-j}$ it is bounded by a polynomial in $T$
times a fixed smooth test seminorm. We can sum such errors at a
polynomial cost. An extra positive power of $\epsilon$ thus absorbs
all these losses. The notation also permits the fiber operators of
Lemma~\ref{IV:lem:uniform}, acting by duality with polynomial losses.
In particular we distinguish a distributional error from a
measure estimate. Absolute values of components will be used
only for measures, before adding the distributional errors.

We spell out two conventions concerning distributions. A restriction
to fiber directions is the vertical component on the total space of
the family. Integration in the fibers is pushforward against smooth
tests in the parameters. Neither operation requires restriction of a
singular measure to a prescribed level surface. In uniform charts,
after multiplication by $\epsilon^{-j}$ a distribution of the indicated
order satisfies bounds
\[
          |\langle \epsilon^{-j} T_0,\phi\rangle|
              \le C(1+T)^b\max_{|\nu|\le h}\|\partial^\nu\phi\|_\infty
\]
with fixed $b,h$. In the charts we may use the smooth volume densities
from the model. Differentiation a fixed number of times preserves
this order by duality. Passing between the normalized parameter boxes
and their unit charts costs only powers of $T$.

For example let $S_F$ be the self-adjoint inverse of the fiber
Laplacian on the orthogonal complement of constants, extended by zero
on constants. To specify zero mean for a fixed smooth disk density
$\chi_0\,\dd A$ of mass one, replace $S_Fh$ by
$S_Fh-\int_F\chi_0 S_Fh\,\dd A$. Its transpose on a test is
\[
                   S_F\left(\phi-\chi_0\int_F\phi\,\dd A\right).
\]
Lemma~\ref{IV:lem:uniform} bounds each fixed seminorm of this expression,
including derivatives with respect to the parameters, by a polynomial
in $T$ times a fixed test seminorm. A partition into $O(1+T)$
uniform fiber charts has the same property. Since the exponential
factor is constant on each fiber, the inverse preserves
$O_{\rm pol,dist}(\epsilon^j)$.

At fixed base point and fixed $\sigma$ let $f$ be the average of
the global potential $\varphi_i-h_i^G$ in the circle of the normal
line. These averages are taken almost everywhere, or equivalently by
pushforward of locally integrable functions. The metric on $U$
in the definition of $\sigma$ is chosen to give the curvature
term involving $f_\sigma$ below. In particular for a compact
slope interval we can, and do, take
\[
              M>l_1+\max_a|d_a^U|+K+10
\]
and increase it for all the finite jet calculations. Constants
in estimates that vanish as $T\to\infty$ may depend on this
choice and on the metric. We always let $T$ tend to infinity
with the interval and the approximation fixed.

\begin{lemma}[Normal average]\leavevmode\label{IV:lem:naverage}
For $M$ sufficiently large on a fixed interval of slopes, we have
\begin{equation}\label{IV:eq:nodeR}
       \mathcal R=\dd\dd^c_J f+\Theta_G-f_\sigma\Theta_U
              =\mathcal R^++O_{\rm pol,dist}(\epsilon^K)
\end{equation}
with $\mathcal R^+$ positive of type $(1,1)$ for $J$.
The $L^1$ norms of the local potentials in the uniform charts, and their
positive curvature masses there, are bounded by polynomials in $T$.
In addition, with parameter cutoffs on the above scale,
\begin{equation}\label{IV:eq:nodetrans}
  \int_{\rm cores}\mathcal R^+(R,JR)=O(1/T),\qquad
  \int_{\rm cylinders}\mathcal R^+(R,JR)=O(1).
\end{equation}
These integrals include the fiber area and the normalized parameter
measure. We use the same convention below with components in a unit
frame.
\end{lemma}

\begin{proof}\leavevmode\phantomsection\label{IV:proof:lem:naverage}
On each core
the log radius of $x_i$ is $\sigma-d_a^U\rho+O(1)$ and on a cylinder
it is $\sigma+d_a^U\log|u|+d_b^U\log|v|+O(1)$, up to the negligible
errors in the coordinates of the tube. The bounded terms and their
first derivatives are uniformly bounded by the weight construction.
Thus both $|x_i|$ and the ratio of the graph error to $|x_i|$ are
$O(\epsilon^{K+5})$ by increasing $M$. On the cylinders the tube uses
the holomorphic node coordinates, the smooth graph being the exact
zero section in these coordinates.

First consider a holomorphic product chart with fiber coordinate
$x_i^{\rm lin}$, and with the product complex structure on the
tube. Lift a base vector to the kernel of both $\dd\sigma$ and
$\dd^c\sigma$. The lifts are complex linear, project to the
chosen vectors and commute with circle rotations. Hence we
can average the potential before computing this part of its
curvature. In fact if $a$ is the normal angle and $X$ a base
vector, its product lift in the coordinates
$(\log|x_i^{\rm lin}|,a)$ has additional components
$\dd h_i^U(X),\dd^c_Jh_i^U(X)$. These are independent of $a$.
Rotation of the normal coordinate preserves the product structure
and carries the lift to itself. For a function of the base and $\sigma$, the chain
rule gives the base curvature plus the $\sigma$ derivative
times $\dd\dd^c\sigma=-\dd\dd^c_J h_i^U$, equal to
$-\Theta_U$ up to the error of Lemma~\ref{IV:lem:weightperiod}. Every other term contains
$\dd\sigma$ or $\dd^c\sigma$. Adding the curvature of the
reference metric on $G$ gives the left side of \eqref{IV:eq:nodeR}.
The computation works with an almost complex base using
$\dd^c_J h=-\dd h\circ J$. Explicitly, on the product the
differential of the averaged function splits as
$\dd_y f+f_\sigma\dd\sigma$, with $y$ a base variable and
$\dd_y$ evaluated at fixed $\sigma$. Apply the same splitting
to $\dd^c$, then take $\dd$ and restrict to the common
kernel. Only $\dd_y\dd^c_{J,y}f+f_\sigma\dd\dd^c\sigma$
remains. This calculation uses no integrability of $J$.

We compare with the ambient structure on unit charts in the
logarithmic variables. On a core the true coordinates tangential
to the graph change by $O(|x_i^{\rm lin}|)$ from their values
on the model. The true normal coordinate is
\[
         x_i=x_i^{\rm lin}+O(|x_i^{\rm lin}|^2)+O(\epsilon^{M+1}).
\]
In the scaled frames one divides tangential errors by at most a
constant times $\epsilon$ in the denominator, and normal errors
by $|x_i^{\rm lin}|$. Taylor estimates give the same orders for
derivatives on unit charts. In particular the difference of the
ambient structure from the product with $J$ in these coordinates
is $O_{\rm pol}(\epsilon^{K+2})$ for $M$ sufficiently large.
For clarity, put $w=x_i^{\rm lin}$ and use local branches of the
logarithms. In the target coordinates $(q,\log t_i,\log x_i)$
the three errors relative to the product parametrization are
bounded, with fixed derivatives, by a constant times
\[
   |w|,\qquad |w|/\epsilon,\qquad
   |w|+\epsilon^{M+1}/|w|,
\]
respectively. This follows by writing the last two logarithmic
differences as logarithms of units near one. The product map
in these scaled coordinates has a uniformly bounded inverse
differential. Pullback of the complex structure therefore costs
only these errors and the $O(\epsilon^{M-2})$ error on the base.
The extended $G$ metric differs from the projected metric to
the same accuracy. On the node charts the coordinate comparison
is exact. All these statements can be made with the same $M$
on the entire fixed interval of slopes.

For the positive term $\mathcal R^+$ take the actual lifts of
base vectors in the common kernel of $\dd\sigma,\dd^c\sigma$
for the ambient complex structure, replace the lifting map by
its complex linear part for $J$ and the ambient structure, and
average the contractions of the actual positive curvature.
Indeed projection to the base identifies this common
kernel with its tangent bundle. On the normal plane the two
defining covectors form a basis in the product calculation,
and their determinant stays away from zero under the
estimated perturbation. For a real lift $A$ the complex
linear part is $(A-J_Y A J)/2$. We take the positive contraction after this
projection, so positivity is exact. The projection changes coefficients
only by $O_{\rm pol}(\epsilon^{K+2})$. In any such chart, changes
of smooth coefficients in contractions of the positive current
cost this order times its local mass. Changes of differential
operators on potentials cost this order times a polynomial in
$T$ by integration by parts twice, provided the $L^1$ norms
have polynomial bounds. In these comparisons we use the
same pulled-back scalar distribution in the two operators.
There is no pointwise estimate of the effect of translating
a singular weight. The product lifts are used only in
individual charts. On overlaps the actual lifts, their
complex linear parts, the circle average and the resulting
positive measure all agree. We verify these bounds below.
More explicitly, let $P$ be the pulled-back ambient curvature
and $A^{\CC}$ the complex linear part of the lift. For smooth
base fields $X_1,X_2$ test $P(A^{\CC}X_1,A^{\CC}X_2)$ in
base, $\sigma$ and angle coordinates against the product of
the given test density with $\dd a/(2\pi)$. Changing the angular
origin by a function of the base leaves this prescription
unchanged. For $X_2=JX_1$ it is positive, since
$A^{\CC}JX_1=J_Y A^{\CC}X_1$. The tube map away from zero is
a local diffeomorphism. This is why the construction only
requires pullback of a distribution by a diffeomorphism.
These arguments apply to distributions by local smoothing and
duality, so \eqref{IV:eq:nodeR} requires no differentiability of
the plurisubharmonic weights.

For the mass estimates enlarge the local domains and use the
holomorphic coordinates $t,x$ on a core, averaging also over a fixed
patch in the remaining variable, or $u,v,x$ at a node. Integrate over
all the angles. The angular mean of a plurisubharmonic function is
convex and nondecreasing in the two or three logarithms, by restriction
to complex lines in logarithmic coordinates. After an additive constant
the means are nonpositive and bounded below by $-C T$ on boxes of
logarithms between $-C_1T$ and fixed upper bounds inside the charts.
Indeed use a supporting plane at fixed interior radii. The mean is
finite there, by local integrability, convexity and monotonicity.
This gives the asserted polynomial bounds by local integration by
parts and positivity on enlarged charts. More explicitly, a
local upper bound makes the potential nonpositive after a
constant shift, so its $L^1$ norm on any smaller box is bounded
by the integral of the negative angular mean on a larger box.
Testing the diagonal curvatures there against smooth cutoffs
moves two derivatives to the cutoffs. Positivity controls
the other coefficients by the trace measure. All local
regularizations can be taken in the holomorphic charts,
on slightly enlarged open sets before the estimates. No
regularized metric on all of $Y$ is needed. For the sharper estimates
the derivative in a log radius at most $-cT$ is bounded by a constant,
by a forward secant of length comparable to $T$. The diagonal
curvature in that complex log direction, integrated in the angles, is
a fixed multiple of the second derivative in this log radius. The
integral in the indicated radius therefore costs $O(1)$, with no
factor $T$. In detail, on the part $-C_1T\le y\le-cT$ of one
log radius take $h=cT/2$. The torus mean $m$ satisfies
\[
  0\le \partial_y^+ m(y)\le [m(y+h)-m(y)]/h\le C'.
\]
Here the other radii are fixed and, on a core, the remaining
coordinate is integrated with an enlarged disk cutoff. The mass
of $\partial_y^2 m$ on this interval is bounded by the difference
of the outside one-sided derivatives. We can enlarge the interval
slightly, so possible atoms at its ends cause no loss. Smooth
regularization on the enlarged charts gives the same estimate
in the limit.

In the lifted $R$ direction only the indicated small radii occur with
bounded coefficients, up to errors exponentially small in $T$. Indeed
on a core the coordinate along the curve varies at speed $O(\epsilon)$,
and on the cylinder the cutoff for the speed of $\log|u|$ vanishes
until $-\log|u|$ is comparable to $T$, with the analogous reversed
rule for $v$. The log-normal coefficient is bounded, by the first
derivative bounds of the weights. Cauchy--Schwarz bounds the positive
contractions by the sum of the corresponding diagonals. The changes
to the logarithmic variables, including the fiber coordinates and
normal angle, have uniformly bounded Jacobians and inverses. On a
cylinder this uses $\rho=-\log|uv|$, $\theta=\arg(uv)$, with one
logarithm and angle retained and the normal logarithm translated
by a function of the base. On the cores the remaining changes tend
smoothly to fixed coordinate changes or have bounded first derivatives
and bounded inverse derivatives. Enlarge to the boxes just considered.
The other log radii cost at most $O(T)$ on a core and $O(T^2)$ on
a cylinder. Dividing by $T^2$ proves \eqref{IV:eq:nodetrans}.
\end{proof}

\subsection{Estimates along the level surfaces}\label{IV:sub:estimates-along-level-surfaces}
\begin{samepage}
\begin{lemma}[Horizontal and mixed masses]\leavevmode\label{IV:lem:horizontalmass}%
In the above notation,
\begin{equation}\label{IV:eq:horizstrong}
            \mathcal R|_F=O_{\rm pol,dist}(\epsilon^{2n}).
\end{equation}
Moreover, with the same measures and cutoffs as in
\eqref{IV:eq:nodetrans},
\begin{equation}\label{IV:eq:nodemixed}
        \int\epsilon^{-n}
           \big|(\iota_R\mathcal R^+)|_{TF}\big|=O(1/\sqrt T).
\end{equation}
The absolute value means total variation in the uniform frames.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{IV:proof:lem:horizontalmass}
The restriction of $\mathcal R$ to $F$ has integral
$O_{\rm pol,dist}(\epsilon^K)$ by \eqref{IV:eq:nodflat} and Stokes.
Insert the additional weight $\epsilon^{-2n}$ in this integral. Write $X$ for a local unit
tangent to $F$. We can write $JX=cX+dJ_0X+N$, with
$d=1+O(\epsilon)$ and $N$ in the parameter directions of size
$O(\epsilon^n)$ on cores and zero on cylinders. Thus
\[
 \mathcal R^+(X,J_0 X)
       =d^{-1}\bigl(\mathcal R^+(X,JX)-\mathcal R^+(X,N)\bigr).
\]
Use Cauchy--Schwarz for the positive Hermitian form of densities
with respect to the trace measure to estimate the last term.
The other parameter direction has the same bound as $R$ in
\eqref{IV:eq:nodetrans} because $V=-JR$ up to $O(\epsilon)$
on cores and exactly on cylinders. Here one uses the polynomial
bound on the full mass before inserting any exponential weight.
Let $\zeta$ be a nonnegative smooth parameter cutoff. Define
$I$ using one half of the trace on $TF$ in the reference metric,
\[
 I=\tfrac12\int\zeta\epsilon^{-2n}
          \sum_{a=1}^2\mathcal R^+(X_a,JX_a),
             \qquad (X_1,X_2)=(X,J_0X).
\]
The trace is global. Apply the preceding formula for both
$X_a$ and average. Both vertical terms on the left are the
same oriented area coefficient. The error from $N$ is confined
to the cores and bounded, after integration, by
\[
 C\sqrt I\,
 \left(\int_{\rm cores}\zeta\bigl(\mathcal R^+(R,JR)
                    +\mathcal R^+(V,JV)\bigr)\right)^{1/2}.
\]
Indeed the factor $\epsilon^n$ in $N$ cancels one of the two
factors $\epsilon^{-n}$. Using the fiber integral and
\eqref{IV:eq:nodetrans} gives
\[
      (1-o(1))I\le C\sqrt{I/T}+O_{\rm pol}(\exp(-(K-2n)T)).
\]
We may enlarge the parameter cutoffs to work on any fixed
compact subset of the region of parameters. We obtain $I=O(1/T)$.
The same bound holds for the total variation of
$\epsilon^{-2n}\mathcal R^+|_F$ by the formula with $J_0 X$
and Cauchy--Schwarz. Passing to unit charts loses at most a
polynomial factor, so \eqref{IV:eq:nodeR} gives \eqref{IV:eq:horizstrong}.
One more Cauchy--Schwarz estimate with \eqref{IV:eq:nodetrans}
gives \eqref{IV:eq:nodemixed}.
\end{proof}

In particular we may test the mixed component of $\mathcal R$
against the uniformly bounded harmonic representatives $\beta_h$
of Lemma~\ref{IV:lem:periods}. After division by $\epsilon^n$ this
gives $o(1)$ against any fixed smooth parameter test, by
\eqref{IV:eq:nodeR}, \eqref{IV:eq:nodemixed} and the polynomial
derivative bounds.

\section{The order function and the period identity}\label{IV:sec:slopes}
\currentsection{The order function and the period identity}
The horizontal estimate has two uses. It makes the potential
constant along each level up to an exponentially small error
in distributions, and it lets us differentiate the periods
against moving harmonic tests. The zero Fourier mode of the
potential will retain the radial slopes.

\subsection{The common mean and the radial slopes}\label{IV:sub:common-mean-radial-slopes}

Fix a nonnegative smooth density of integral one in a small coordinate
disk in a core, and write $H$ for the mean of $f$ against it.

\begin{lemma}[One common mean]\leavevmode\label{IV:lem:fibermean}
One has
\begin{equation}\label{IV:eq:nodesmall}
            f_0=f-H=O_{\rm pol,dist}(\epsilon^n).
\end{equation}
In particular the disk used for $H$ does not affect any limit of
$H/T$ or its weak derivatives. This remains true for disks
on different components of the normalization.
\end{lemma}

\begin{proof}\leavevmode\phantomsection\label{IV:proof:lem:fibermean}
For a function $w$ put
$L_F w=\dd_F(*\dd_F w)$ and
$E_Fw=(\dd\dd^c_J w)|_F-L_Fw$.
In the vertical component of \eqref{IV:eq:nodeR} use
\eqref{IV:eq:nodflat} and \eqref{IV:eq:horizstrong} to obtain
\[
           L_F f_0=-E_F f_0-(\dd\dd^c_J H)|_F
                             +O_{\rm pol,dist}(\epsilon^{2n}).
\]
On the cores $E_F$ has coefficients $O_{\rm pol}(\epsilon)$,
with derivatives, by the block estimates on $J$.
The term in $H$ has coefficients $O_{\rm pol}(\epsilon^n)$
multiplying its parameter derivatives, since the block from
$TF$ to the parameter plane has this order. Both terms vanish
on cylinders. To see these facts directly restrict
$-\dd w\circ J$ to $TF$ before taking $\dd_F$.

By Lemma~\ref{IV:lem:naverage}, $f_0,H$ are initially
$O_{\rm pol,dist}(1)$. Apply the inverse normalized by the fixed
disk, subtracting the area mean on the right. The transpose
estimate above shows that a bound of order $j$ for $f_0$ improves
to one of order $\min(j+1,n)$. Iterating $n$ times proves
\eqref{IV:eq:nodesmall}.
\end{proof}

We may choose our original lifts on a smaller disk to have $t=z$,
the remaining coordinate $q$ fixed, and the product tube in the
holomorphic chart $(q,t,x)$. We can do this on finitely many disjoint
disks by using one chart on each inner disk for the smooth splittings.
In particular take one at a point of divergence and one in the patch of
Theorem~\ref{IV:thm:nodalcur}, shrinking the cuts if necessary. The
weights on such a disk have the form
\[
            h_i^V=-d_a^V\rho+c^V(q,\rho,\theta),\qquad
              |c^V|\le C,\quad |c^V_\rho|+|c^V_\theta|=o(1).
\]
Indeed the leading graph correction has the derivative bounds just
proved, and the other corrections decay exponentially up to polynomial
factors.

For a fixed disk on component $a$ let $m_a(y,v)$ be the torus mean
of $\varphi_i$ in $t,x$ at log radii $y,v$, averaged in $q$ with
the disk density. This is finite, convex and nondecreasing, as above.
Use the recession slope
\[
             \alpha_a(l)=\lim_{h\to\infty}-m_a(-h,-lh)/h .
\]
The subscript also allows dependence on the disk. The normal
approximations in this definition may be taken arbitrarily high,
and are immaterial once they have order strictly greater than the
bounded interval of slopes used. For example, keep $t,q$ fixed and
use a fixed original transverse parameter minus the truncated formal
graph for $x$. Between two such choices the change in the scaled
complex $x$ on the annuli is exponentially small with derivatives.
Integrated against a smooth test in the scaled log radii this has
negligible effect by change of variables and the polynomial $L^1$
bound. The slopes are continuous by convexity, so equality as
distributions suffices. More explicitly, on the overlap of two such ranges replacing
$x_M$ by $x_{M'}$ translates each complex normal coordinate by
$O(|t|^{1+\min(M,M')})$. On compact subcones the resulting
change of logarithmic polar coordinates, including the first
derivatives and the density, is $O(\exp(-cT))$ with $c>0$.
Transfer the change to a test function by substitution. Its
pairing with the potential changes by a polynomial in $T$ times
$\exp(-cT)$, by Lemma~\ref{IV:lem:naverage}. This gives equality
of the recession limits on every overlap. We have kept $q,t,X$
and the frame of $G$ fixed. Hence there is a single nondecreasing
concave function on a half-line.

\begin{lemma}[Radial slopes]\leavevmode\label{IV:lem:slopescur}
In the normalized parameters the following weak limits hold,
with first derivatives taken in unscaled variables,
\begin{align}
 H/T&\longrightarrow -r\alpha(l),
             &\alpha(l)&=\alpha_a(l+d_a^U)-d_a^G,\label{IV:eq:ndalpha}\\
 H_\rho&\longrightarrow -a(l),\qquad H_\theta\longrightarrow0,
             &H_\sigma&\longrightarrow b(l),\label{IV:eq:ndab}\\
 a(l)&=\alpha(l)-l\alpha'(l),
             &b(l)&=\alpha'(l)\ge0\quad\text{almost everywhere}.
             \nonumber
\end{align}
The first derivatives are locally bounded in total variation in
the normalized parameters and $H_\sigma$ is nonnegative. The same
$\alpha$ works for all the chosen disks. Moreover
\begin{equation}\label{IV:eq:ndsub}
                         \alpha(l)/l\longrightarrow0
                                   \quad(l\to\infty).
\end{equation}
\end{lemma}

\begin{proof}\leavevmode\phantomsection\label{IV:proof:lem:slopescur}

Here are details of the estimates needed for \eqref{IV:eq:ndalpha}
and \eqref{IV:eq:ndab}. Write $g(q,y,\theta,v)$ for the $x$-circle
mean of $\varphi_i(q,\exp(y+\ii\theta),x)$, with $|x|=e^v$.
We take this mean as a locally integrable function on the
product by Fubini. Statements on fixed slices hold almost
everywhere in the other variables. No value on a slice on
which the potential is identically $-\infty$ is needed.
The mean is nondecreasing in $v$ and subharmonic in $(y,\theta)$
on the cylinder, with the inequalities interpreted in
distributions. The integral of
$g_v$ over the enlarged boxes with normalized parameter measure and
the disk density is bounded by the secant argument of
\eqref{IV:eq:nodetrans}. A bounded shift of $v$ inside a smaller box
therefore changes $g$ by a bounded amount in averaged $L^1$,
by monotonicity. The derivative $g_v$ still has bounded integral
after the shift $c^U$, by translation in $v$ for fixed $q,y,\theta$.
In particular, for $|c^U|\le C$ the absolute change of the
circle mean is at most $g(v+C)-g(v-C)$ with the other
arguments fixed. The change of variables
$(y,\theta,v)\mapsto(y,\theta,v+c^U(q,-y,\theta))$
has determinant one. We apply it to the full integral before
taking derivatives in the parameters.

In these averages the oscillatory part of $g$ in $\theta$, together
with both its $(y,\theta)$ derivatives, has $L^1$ norm $O(1/T)$ on
smaller boxes. To verify this, its Laplacian is the positive Laplacian
of $g$ minus its angular mean, and has total variation $O(1/T)$
there and on slightly larger boxes by the same diagonal estimate.
Use the Green kernel on the infinite cylinder with constant angular
mode omitted. Up to fixed factors its modes are
$\exp(-|j||y|)\exp(\ii j\theta)/|j|$ for $j\ne0$. It and its first
derivatives are integrable, with exponential decay at infinity, by
summing the logarithmic series. Cut off in $y$ at distance comparable
to $T$ from the smaller box. The errors on differentiating the
cutoff can be written in divergence form using $g$ and its angular
mean with bounded coefficients. Their convolutions on the smaller
box are exponentially small by the polynomial $L^1$ bound, also
after one derivative. This proves the assertion, by integration in
$q,v$ as well. Translation in $v$ by the indicated variable shift
preserves these estimates on smaller boxes. The $y$ derivative of
the angular mean is nonnegative with bounded integral by convexity
in $y$. All of these arguments apply first to smooth regularizations.
The estimates pass by convergence in distributions on the log charts
and lower semicontinuity of variation.

Now $H$ is obtained from $g$ by the substitution
$y=-\rho,\ v=\sigma-d_a^U\rho+c^U$, subtraction of $h_i^G$ and
averaging on the disk. The preceding estimates prove the variation
bounds and $H_\theta\to0$, since the $\theta$ derivative of the shift
is $o(1)$. They show that $H/T$ has the same limit as the unshifted
double mean divided by $T$, plus $d_a^G r$. The recession limit of
the convex functions is locally uniform in the open cone, proving
\eqref{IV:eq:ndalpha}. Differentiation in $r,s$ gives the remaining weak
limits. Nonnegativity of $H_\sigma$ follows directly from the
$x$-circle mean.

The independence of the disk follows from \eqref{IV:eq:nodesmall}.
To prove \eqref{IV:eq:ndsub} use a disk at a point of divergence. For any $d>0$ there is a
nonzero holomorphic germ $F$ for which
$|F|^2\exp(-2d\varphi_i)$ is locally integrable. Indeed the multiplier ideal of $d\varphi_i$
is coherent and is the unit ideal at every point where the
weight is finite. At such a point the Lelong number
of $d\varphi_i$ is zero. We use Skoda's integrability lemma \cite{k-Skoda} and
Nadel's coherence theorem \cite{Nadel} in the local forms given
by Demailly \cite[Lemma~5.6 and Proposition~5.7]{k-DemLtwo}.
A zero stalk would force the coherent ideal to vanish in
a neighborhood. But the weight is locally integrable and
therefore finite almost everywhere in that neighborhood.

We check that the substitution of $F$ on the formal graph is
nonzero. Work in the original coordinates centered at the
point of divergence, with transverse variable $X$ and graph
$X=\wh g(t,q)$. Suppose $F(t,q,\wh g)=0$. Except for finitely
many $b\in\CC$ the germ $F(t,bt,X)$ is nonzero, as one sees
from one nonzero coefficient homogeneous in $(t,q)$. Its
formal root $u(t)=\wh g(t,bt)$ converges. Indeed take a
derivative $F_1(t,X)$ of this germ in $X$, possibly of order
zero, such that $F_1(t,u)=0$ and $(F_1)_X(t,u)$ has finite order
$h$. Such a derivative exists by formal translation by $u$.
Take $N>h$ and let $p$ be the truncation of $u$ below degree
$N$. Taylor expansion shows that
\[
                     t^{-N-h}F_1(t,p+t^N v)
\]
is holomorphic at $t=0$ near the constant term of
$(u-p)/t^N$, with nonzero derivative in $v$. The implicit
function theorem proves convergence. Now the coefficients
of $t^j$ in $\wh g(t,bt)$ are polynomials in $b$ of degree
at most $j$. On a closed disk avoiding the exceptions their
absolute values are bounded by $m^{j+1}$ for all $j$, with
some integer $m$ depending on the point. Baire's theorem
gives a single $m$ on a smaller open disk. Cauchy estimates
on that disk followed by translation of the polynomials
to the origin give exponential bounds on all coefficients
of $\wh g$. This contradicts divergence.

Shrink to a disk where the germ is defined.
A change of disk density is allowed by \eqref{IV:eq:nodesmall}.
The substitution at $x=0$ has initial term of order $j$ in $t$
independent of sufficiently high truncations, with nonzero
holomorphic coefficient in $q$. Here $F$ is fixed in the
coordinates $(q,t,X)$ before choosing the slope and increasing
the approximation order. In particular $j$ is independent of
the slope even though the implicit constants below may vary. Averaging $\log|F|$ first in $x$
and then in $t$ gives the lower bound $-j\rho-C$ after integration
in $q$, by Jensen's formula. Apply Jensen's inequality to
$|F|^2\exp(-2d\varphi_i)$ with the same normalized measures and with
both log radii also ranging over unit intervals centered at
$-\rho,-h\rho$. With $\langle\,\cdot\,\rangle$ denoting this
average, we get
\[
 -2j\rho-2d\langle\varphi_i\rangle-O(1)
 \le \log\langle |F|^2\exp(-2d\varphi_i)\rangle
 \le 2(1+h)\rho+O(1).
\]
The second inequality uses the two polar area factors and the
bounded disk density. The coordinate change from $X$ to $x$
is a translation at fixed $(q,t)$, with Jacobian one. For fixed
$d$ and $F$, take $h$ large and then a truncation above both
$h$ and $j$. Letting $\rho\to\infty$ first gives
$d\alpha_a(h)\le j+1+h$. Divide by $h$ and let $h\to\infty$
with the same $j$. By \eqref{IV:eq:ndalpha} the upper limit of
$\alpha(l)/l$ is at most $1/d$. The lower limit is nonnegative
by monotonicity. Now let $d\to\infty$ to prove \eqref{IV:eq:ndsub}.
In particular $b(l)\to0$ at differentiability points, since
the nonnegative derivative of a nondecreasing concave function
is nonincreasing where defined, and a positive limiting
derivative would contradict \eqref{IV:eq:ndsub}.
\end{proof}

\subsection{Extracting the obstruction}\label{IV:sub:extracting-obstruction}
For a positive integer $j$ abbreviate
\[
        P_{j,\beta}(\xi)=
                       2\Rea(-\ii j\exp(\ii j\theta)J_\beta(\xi)).
\]
\begin{lemma}[Period identity]\leavevmode\label{IV:lem:periodidentity}
When $j_G>0$ put $h=\min(j_G,n)$ and take $\xi_G=0$ in degree $n$
if $j_G>n$. Then
\begin{equation}\label{IV:eq:periodtest}
     \epsilon^{-h} H_{U,\beta}H_\sigma
         \ \longrightarrow\
       P_{h,\beta}\bigl(\xi_G+\mathbf 1_{\{h=n\}}a(l)\eta\bigr)
\end{equation}
as distributions in $r,s,\theta$. For $j_G=0$ we instead have
\begin{equation}\label{IV:eq:periodzero}
             \rho^2(H_{G,\beta}-H_{U,\beta}H_\sigma)
                                  \longrightarrow0 .
\end{equation}

\end{lemma}

\begin{proof}\leavevmode\phantomsection\label{IV:proof:lem:periodidentity}
Test \eqref{IV:eq:nodeR} by mixed radial contraction
and wedge with $\beta_h$ on $F$ as in \eqref{IV:eq:nodeHV}, then integrate
in the scaled parameters. By \eqref{IV:eq:nodemixed} the right side
contributes zero in the limit. For clarity put $\lambda=\dd^c_J f$
and write $\mathcal L_R\beta_h=\dd_F b$ in transport, with
$b$ normalized to have zero mean. Cartan's formula gives
\[
 \int_F(\iota_R\dd\lambda)|_F\wedge\beta_h
       =\partial_\rho\int_F\lambda|_F\wedge\beta_h
                    -\int_F b\,(\dd\lambda)|_F .
\]
In fact the differential of $\lambda(R)$ pairs to zero with
the closed test form. Integrating
$\lambda|_F\wedge\dd_F b$ by parts gives the displayed sign.
This is an identity of distributions by testing in the
parameters. The last term is $O_{\rm pol,dist}(\epsilon^{2n})$
by \eqref{IV:eq:horizstrong}, \eqref{IV:eq:nodflat} and the polynomial
bounds on $b$. In the primitive the contribution
$*\dd_F f_0$ drops out by harmonicity. All its errors gain an extra
factor $\epsilon$ in \eqref{IV:eq:nodesmall}. In the restriction of
$\dd^c_J H$ to $TF$ the coefficient of $-H_\rho$ is
\[
       (\dd^c_J\log|z|)|_F
          =2\Rea(\ii z^n\eta)+O_{\rm pol}(\epsilon^{n+1}),
\]
by \eqref{IV:eq:dbarz}, since $\dd\theta$ is zero on $TF$. The coefficient
of $H_\theta$ is $2\Rea(z^n\eta)+O_{\rm pol}(\epsilon^{n+1})$
on $TF$, by applying the same formula to $-\ii\log z$. Both are supported on the cores.
Take the $\rho$ derivative of this period and divide by $\epsilon^h$.
If $h<n$ it tends to zero. At $h=n$ we obtain
$P_{n,\beta}(a(l)\eta)$ by \eqref{IV:eq:ndab} and
Lemma~\ref{IV:lem:periods}(i). Explicitly the differentiation of
$\epsilon^n$ gives $-n$, and after integration by parts the derivative
of a test in the slow variables costs $1/T$. Indeed, for any scalar distribution $A_T$ in the normalized
parameters the expression being tested has the form
\[
           \epsilon^{-n}\partial_\rho(\epsilon^n A_T)
                      =-n A_T+T^{-1}\partial_r A_T
\]
at fixed $s,\theta$. Here $A_T$ is a sum of the first derivatives
of $H$ times bounded coefficients with uniform limits. Thus only
total variation bounds on the first derivatives are needed and
uniform $o(1)$ errors in the coefficients are harmless. With the factor
$\rho^2$ in place of $\epsilon^{-h}$ the entire term tends to zero.

It remains to justify replacing $f_\sigma$ by $H_\sigma$. If $j_U>0$
this follows from \eqref{IV:eq:nodesmall} since $\Theta_U$ has the extra
factor $\epsilon^{j_U}$ up to polynomial losses. For $j_U=0$ a little
more precision is needed at order $n$. In the proof of
\eqref{IV:eq:nodesmall} use the equation once more. Up to an error
$O_{\rm pol,dist}(\epsilon^{n+1})$, the function $f_0$ is the solution
with disk mean zero of
\[
    \dd_F(*\dd_F f_0)=-\dd_F((\dd^c_J H)|_F).
\]
Indeed the correction on $f_0$ gains a factor $\epsilon$ and $2n\ge n+1$.
For each of $H_\rho,H_\theta$ on the right the coefficient one-form
after division by $\epsilon^n$ has bounded smooth norms and fixed core
support. The corresponding scalar solution has bounded Dirichlet norm,
by integration by parts against the solution. Its sup norm is
$O(\sqrt{\rho})$ by the chain of disks and local interior estimates
used above. By \eqref{IV:eq:nodezero} and $\|\beta_h\|_2=O(\sqrt{\rho})$
the pairing of such a solution times $(\iota_R\Theta_U)|_F$ with
$\beta_h$ is $O(1/\sqrt{\rho})$. Indeed the three factors in the estimate
are $O(\sqrt{\rho})$, $O(\rho^{-3/2})$ and $O(\sqrt{\rho})$,
respectively. To make the last differentiation precise, let
$w_\rho,w_\theta$ be these disk-normalized solutions and let
$B_i=\int_F w_i(\iota_R\Theta_U)|_F\wedge\beta_h$ for
$i=\rho,\theta$. Thus, up to the stated error,
$f_0=\epsilon^n\sum_i w_i H_i$. All $B_i$ and the factor
$\epsilon$ are independent of $\sigma$. For a test $\psi$ on
the scaled parameters, the contribution of $(f_0)_\sigma$
after division by $\epsilon^n$ is therefore
\[
             T^{-1}\sum_i\langle H_i,B_i\partial_s\psi\rangle
                        +o(1).
\]
Indeed $\partial_\sigma=-T^{-1}\partial_s$ at fixed $\rho,\theta$.
The main term tends to zero by the variation bounds and
$B_i=O(\rho^{-1/2})$. The error before division has an extra
power of $\epsilon$, which absorbs the polynomial seminorms
in the tests. The same proof works with the smaller factors
$\epsilon^{-h}$ and $\rho^2$. This proves the replacement and
thus both claims by \eqref{IV:eq:nodeHV}.
\end{proof}

\subsection{Comparison of the leading terms}\label{IV:sub:comparison-leading-terms}
\begin{proof}[Proof of Theorem~\ref{IV:thm:nodalcur}]\leavevmode\phantomsection\label{IV:proof:thm:nodalcur}
We specify how to pass from parameter distributions to
almost-everywhere statements. On each compact interval in
$l$ we may use $s=rl$ and the smooth positive Jacobian $r$.
A locally integrable function of $l$ that is nonnegative
against all nonnegative smooth tests in $(r,l)$ is
nonnegative almost everywhere, by testing with a fixed
nonzero cutoff in $r$. Equalities for the angular modes
can be tested against sine and cosine, using a partition
on bounded lifted angle intervals. The transported classes
can be identified on each such interval. The limits
$J_\beta$ depend only on handle and angular periods,
unchanged by a complete twist. Thus a finite real basis
of test classes suffices for all resulting linear identities.

Suppose first that $j_G=0$. Take the graph test $\beta=\delta_G$
in \eqref{IV:eq:periodzero}. By part (iii) of Lemma~\ref{IV:lem:periods}
and \eqref{IV:eq:nodeHV}, for a fixed choice of sign we have
\[
       \pm\rho^2 H_{G,\beta}\ge c>0,\qquad
                         \rho^2|H_{U,\beta}|\le C
\]
for all large $\rho$. These constants are independent of the slope
interval. Test with a nonnegative function and use $H_\sigma\ge0$.
Passage to the limit gives $C b(l)\ge c$ almost everywhere on
every interval of sufficiently large $l$. This contradicts
\eqref{IV:eq:ndsub}. Thus $j_G>0$.

If $j_U=0$ take $\beta=\delta_U$ in \eqref{IV:eq:periodtest}. The right
side is zero by Lemma~\ref{IV:lem:periods}(ii). By the fixed sign and
lower bound on the coefficient,
$\epsilon^{-h}\rho^{-2}H_\sigma$ tends locally to zero as a positive
measure. The upper bound in (iii) then gives zero on the left in
\eqref{IV:eq:periodtest} for every $\beta$. If $0<j_U<h$, the same
right side must vanish for every test as well. Indeed suppose the
class inside $P_{h,\beta}$ is nonzero at a Lebesgue point of $a$.
Choose a real test class detecting both it and $\xi_U$, possible
by Lemma~\ref{IV:lem:periods}(ii) and avoidance of two proper linear
subspaces. The two nonzero real sinusoids with frequencies $h$ and
$j_U$ have opposite strict signs on some interval, by orthogonality.
Fix this test class. On a smaller angle interval $H_{U,\beta}$
has the sign of the second sinusoid for all large $\rho$.
Use a nonnegative angle test there, a nonzero nonnegative cutoff
in $r$ and an approximate identity in $l$ about the chosen point,
with $s=rl$ and $\dd r\,\dd s=r\,\dd r\,\dd l$. First pass to the
distributional limit with the tests fixed and then shrink the
$l$ interval. The left side has the second sign weakly since
$H_\sigma\ge0$, while the right side has the first sign strictly.
This is impossible.

If $j_U\ge h$, the right side in \eqref{IV:eq:periodtest} equals
$b(l)P_{h,\beta}(\xi_U)$ for $j_U=h$ and zero otherwise, by
\eqref{IV:eq:ndab}. Varying the angle and a basis of tests recovers the
complex cohomology classes. Thus $h<n$ is impossible in all cases,
by nonvanishing of $\xi_G$ in that case and $b(l)\to0$.
For $h=n$ we obtain almost everywhere
\[
              \xi_G+a(l)\eta=\mathbf 1_{\{j_U=n\}}b(l)\xi_U
                         \qquad\text{in }H^1(D,\OO_D),
\]
with absent coefficients taken to be zero. These identities
hold on the whole half-line, for a fixed positive metric, up to
one common null set, by exhaustion
by countably many overlapping compact slope intervals. More
precisely discard the nondifferentiability points of $\alpha$,
the non-Lebesgue points of the locally bounded $a,b$, and
the exceptional sets just obtained for the finitely many
basis tests on each interval. The sign argument with two
frequencies is made at a Lebesgue point with fixed test class
before localization. It therefore requires no intersection
of full-measure sets indexed by an uncountable set of
point-dependent tests. Both
the classes and the function $\alpha$ agree on the overlaps by
the fixed choices in \sects{IV:sec:currents}{IV:sec:periods} and the change of
variables preceding Lemma~\ref{IV:lem:slopescur}. It follows that $a(l)$
has a finite essential limit $a_*$ at infinity, uniquely determined
by $\xi_G+a_*\eta=0$. Equations \eqref{IV:eq:ndsub} and
\eqref{IV:eq:ndab} give $\alpha(l)/l=\int_l^\infty a(t)t^{-2}\dd t$.
Hence $\alpha(l)$ tends to $a_*$. In the specified patch the original
slope tends to $a_*+d_a^G$ by \eqref{IV:eq:ndalpha}. To see the last integration step,
$\alpha$ is locally absolutely continuous and
$(\alpha/l)'=-a(l)/l^2$ almost everywhere. The essential
limit of $a$ exists by applying a complex linear functional
taking value $1$ on $\eta$ to the class identity, since
$b(l)\to0$. This gives
$|\alpha(l)-a_*|\le\operatorname{ess\,sup}_{t\ge l}|a(t)-a_*|$.
The class equation determining $a_*$ and the number $d_a^G$
were fixed before choosing the positive metric. The null set
may vary with that metric. Since $a_*$ is uniquely determined
by fixed cohomology classes, no union of these null sets
over different metrics is needed. If there is no
positive metric the assertion is vacuous. Otherwise that
equation fixes a real value of $a_*$ uniquely. To relate this to \eqref{IV:eq:orderpatch}, denote the coordinates
in that hypothesis by $t',x'$. On a smaller disk the two equations
of the boundary on the graph differ by a unit, and the two equations
of the graph differ by a unit to the stated finite order. Keep a truncation of the order required in the hypothesis
for $x'$. For each auxiliary slope $l'>\max(l,1)$ choose
the truncation defining $x$ of order above $l'$. The difference
of graph equations after a change by a unit is divisible on
the reference graph by $t^m$ for some $m>l$ independent of
how much further the second equation was truncated.
Thus for fixed $c_1,c_2>0$ one has
\[
          c_1|t|\le |t'|\le c_2|t|,\qquad
                       |x'|\le c_2(|x|+|t|^m)
\]
when $|x|\le |t|^{l'}$ and $l'>\max(l,1)$, after shrinking.
Here the estimate of $t'$ uses the possible error $O(x)$ off the
graph. It follows that $|x'|\le |t'|^l$ for sufficiently small
$|t|$ at every such $l'$. Changes of the local frame give bounded
changes of the weight. Taking the angular means and then letting
$l'\to\infty$ gives $a\le a_*+d_a^G$. This proves the uniform
bound, with value zero for $G$ trivial on the formal surface.
\end{proof}

\begin{remark}\leavevmode\label{IV:rem:sign}
For a check on the sign, suppose $D$ is smooth and is the
transverse cut on $S$ of an ambient hypersurface. Take its
divisor metric on $G$, with local weights $\log|t_i|$.
We may arrange that the ambient equations restrict on the
graph to the chosen $t_i$ through order $n+1$, by multiplying
them by lifts of units on a finite neighborhood.
With $d^G=0$ we have $\alpha(l)=1$ for $l$ sufficiently large.
Indeed $\log(t_i/t_j)$ has first term $(u_j-u_i)z^n$ in the
notation of \eqref{IV:eq:dbarz}. Thus $\xi_G=-\eta$ and the period
equation gives $a_*=1$.
\end{remark}

\section{Weighted null cycles and descent}\label{IV:sec:face}
\currentsection{Weighted null cycles and descent}

We work with the following geometric data. No differential
equation for the surface is required.
\begin{enumerate}
\item $Y$ is a smooth complex threefold near the compact
connected nodal curve $D=\bigcup_aD_a$. The $D_a$ are smooth.
The curve is Cartier on a smooth embedded formal surface $S$
along $D$, with analytic finite neighborhoods as in
\sect{IV:sec:intro}. This surface does not come from a convergent
germ along $D$.
\item Each $D_a$ has a distinct smooth ambient divisor $E_a$
near $D$ cutting out exactly $D_a$ on $S$ with multiplicity
one. These divisors have simple normal crossings there. At a
node their two equations, together with a formal equation of
$S$, form formal parameters. At a smooth point the corresponding
pair is part of a parameter system.
\item Put $Q=(D_a\cdot D_b)_S$ and $K=\sum_a k_aD_a$ with
$k_a$ positive integers. Assume $Qk=0$. Thus $Q$ is negative
semidefinite with one-dimensional kernel, by the identity
\[
  v^{\mathsf t} Qv=-\sum_{a<b} Q_{ab}k_a k_b
                     (v_a/k_a-v_b/k_b)^2.
\]
We do not require $k$ primitive.
\item The line $\OO_S(K)|_D$ is trivial on the entire reduced
curve. The other normal line satisfies
$N_S\cdot K=0$, where $N_S=N_{S/Y}$. There is no formal
function on $S$ with divisor exactly $K$.
\end{enumerate}
We refer to these conditions as the weighted hypotheses.
All degrees are taken on compact curves. The last condition
concerns a generator of the ideal of $K$ on the completion.
A generator on the reduced curve alone need not lift.

\begin{proposition}[Order estimate with multiplicities]\leavevmode\label{IV:prop:ordersweak}
Under the weighted hypotheses, on a sufficiently small patch
of the smooth part of any $D_a$, the conclusion of
Theorem~\ref{IV:thm:nodalcur} holds for any fixed $G$ on $Y$ with
$G\cdot K=0$.
\end{proposition}

First $S$ must diverge at a smooth point. Otherwise take a
node with parameters $u,v$ and a fixed ambient projection
onto these coordinates. Its tangent determinant on the
formal graph is nonzero near the node on each axis. The
coefficients in $v$ glue at each finite order to holomorphic
functions on a common disk of the $u$ axis. Convergence about
a fixed circle in the punctured disk gives uniform exponential
bounds there by a finite covering and Cauchy estimates.
The maximum principle gives the same bounds on the disk.
The graph then converges at the node. The local convergent
graphs would agree on overlaps by equality of the completed
ideals, contrary to the first hypothesis.

\subsection{A root construction in the ambient space}\label{IV:sub:root-construction-ambient-space}
The Cartier divisor $Z=\sum_a k_a E_a$ restricts to $K$.
Triviality of $\OO_D(Z)$ gives local holomorphic equations
$t_i$ for $Z$ with $t_i/t_j=1$ on $D$. Indeed lift the local
units of a trivialization, shrinking once so that the lifts
are units. Let $q$ be a common multiple of the $k_a$. Take
the cover $w_i^q=t_i$, gluing by the $q$-th roots of the
ratios close to $1$. Triple products are locally constant
roots of unity equal to $1$ on $D$, hence equal to $1$ near
$D$ after shrinking. Normalize and resolve as follows. Denote
the map from the resulting smooth threefold by
$p:Y'\to Y$ and the root group by $\Gamma=\mu_q$.

At a smooth point of multiplicity $a$ use the branch equation
$u$ and absorb a unit. Each normalized branch has
$u=w^{q/a}$ up to a constant, leaving the other coordinates
free. At a node the equation is $w^q=u^a v^b$. Split the
$d=\gcd(a,b)$ branches and put
$a'=a/d$, $b'=b/d$, $h=(q/d)/(a'b')$, a positive integer.
The normalization on one branch, up to constant rescaling, is
\[
                UV=w^h,\qquad u=U^{b'},\quad v=V^{a'} .
\]
Indeed this is a finite map from a normal hypersurface,
and $U^{b'}=u$, $U^{a'}=w^{ha'}/v$ determine $U$ on the torus.
The extra ambient coordinate $X$ stays free throughout.
Resolving by the ideal $(U,w)$ and iteration gives charts
\begin{equation}\label{IV:eq:chain}
 U=s^j t^{j-1},\quad V=s^{h-j}t^{h-j+1},\quad w=st,
                         \qquad 1\le j\le h .
\end{equation}
The two axes have fixed labels. Under changes of branch
parameters and of the root by units, $U$ is multiplied by
a unit on corresponding normalized branches. This follows
by expressing $U$ on the torus by the two coprime powers
above, with integral exponents from B\'ezout. The same holds
for $V$ and for each successive ratio $U/w$. Hence the blowup
ideals glue, and the action of $\Gamma$ lifts. This also works
when the free coordinate is changed. Each center is over the
crossing and the modification is an isomorphism at the other
points of the normalized cover. These calculations describe a
proper map of germs near the compact inverse curve.

Let $S'$ be defined formally by pulling back the graph
equation. In the displayed charts this means substituting
monomials in its two branch parameters and retaining the free
coordinate. Thus $S'$ is smooth formal along the reduced
inverse boundary $D'$, with
\[
   p^*K=qD',\qquad N_{S'/Y'}=p^*N_S,\qquad
                     \OO_{D'}(D')\simeq\OO_{D'} .
\]
The last assertion uses $w_i$ and their ratios on $D'$.
The coordinate substitution commutes with taking finite
neighborhoods since the pulled-back branch monomial is a
unit times $(st)^q$ in a node chart.

Every connected component $D'_0$ covers all the axes. Each
inserted chain joins strict branches, and at every incident
node a path from one strict branch goes through a chain or
a crossing to a branch over its neighbor. Equivalently the
pushforward of $D'_0$ is a nonzero cycle on $D$ orthogonal to
every $D_a$. Indeed $D'_0$ has trivial normal restriction and
$p^*D_a$ is supported on $D'$, so this follows by the degree
projection formula on the formal surfaces. Consequently
$p_*D'_0$ is a positive multiple of $K$. The group acts
transitively on the connected components, since it acts
transitively on the normalized branches over a general point
of a fixed axis. Both required total degrees on $D'_0$ vanish.
The inverse image contains a point of divergence. In a smooth
patch one can use a branch parameter downstairs so the
substitution is exactly a power. Convergence after that
substitution implies exponential coefficient bounds and
convergence before it.

\subsection{Two cuts on compatible thickenings}\label{IV:sub:cuts-compatible-thickenings}

\begin{lemma}[Formal descent]\leavevmode\label{IV:lem:descent}
For each $m\ge1$, pullback induces an isomorphism
\begin{equation}\label{IV:eq:formalcut}
             \OO_{mK}\ \simeq\
                     (p_*\OO_{mqD'})^\Gamma .
\end{equation}
These isomorphisms are compatible with restriction in $m$.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{IV:proof:lem:descent}
We separate the ambient Cartier divisor from the graph cut.
First, on the actual ambient spaces,
\begin{equation}\label{IV:eq:direct}
      (p_*\OO_{Y'})^\Gamma=\OO_Y,\qquad
                   R^i p_*\OO_{Y'}=0\quad(i>0).
\end{equation}
For the invariant identity, the resolution has direct image
the structure sheaf of the normal space, by extension across
the codimension-two center. On the finite normalization
invariants are integral over the smooth base and agree with
the base off the branch divisor. Normality of the base gives
the assertion, including when the cover splits locally.

Here is a local verification of the vanishing with the extra
coordinate present. For one partial resolution of $UV=w^h$
with $h>1$ the two charts, both with $X$ free, are
\[
 (U,s,X),\quad w=Us,\quad V=U^{h-1}s^h,
 \qquad
 (v,V,w,X),\quad vV=w^{h-1},\quad U=vw,\quad v=1/s .
\]
Use small Stein neighborhoods of the two closed coordinate
disks of radius $R>1$ in the exceptional projective line.
They are polydisks or closed hypersurfaces in polydisks.
Every class in degree one is represented there by a
holomorphic function on the overlap, by the Mayer--Vietoris
sequence and Cartan's theorem B \cite[Expos\'es~18--19]{Car}. Here the sheaf is the coherent
structure sheaf on the two Stein charts, and it is enough
to compute the image of a class on a smaller neighborhood
of the fiber.
On a smaller full annulus $1/R'<|s|<R'$ with $1<R'<R$,
$|w|$ small and $X$ in a disk, expand in Laurent powers of
$s$ with holomorphic coefficients in $(w,X)$. The nonnegative
part extends on the first chart by $w=Us$ and the negative
part on the second by $s^{-1}=v$. The coefficients converge
normally on smaller disks by the Cauchy estimates on two
intermediate circles. Shrink about the two disks so the
overlap lies in this annulus and the splitting holds.
For higher cohomology one may first restrict the overlap to
such an annulus times a polydisk, which is Stein.
Properness ensures that the smaller union still contains
the inverse image of a neighborhood of the point. Passing
to stalks gives the vanishing for one step. Iterate by Leray,
then use exactness for the finite map. This proves
\eqref{IV:eq:direct} without any assumption of an analytic
surface realizing $S$.

The first cut is by $mZ$ in $Y$. Apply \eqref{IV:eq:direct} and
the projection formula to
\[
 0\longrightarrow p^*\OO_Y(-mZ)\longrightarrow\OO_{Y'}
     \longrightarrow\OO_{p^*(mZ)}\longrightarrow0 .
\]
Taking finite group invariants is exact, by averaging. Thus
$(p_*\OO_{p^*(mZ)})^\Gamma=\OO_{mZ}$, and all higher direct
images of $\OO_{p^*(mZ)}$ vanish.

For the second cut, work near a point of $D$ in a branch
chart. On $mZ$ the graph is given by an actual equation $x_m$.
Take the free coordinate $X$ minus a holomorphic representative
of the graph modulo $u^{ma}v^{mb}$, omitting the absent factor
at a smooth point. Such a representative exists because this
quotient uses a finite neighborhood of $D$ on $S$. The
coefficient of $X$ is one. Hence $x_m$ is a nonzerodivisor
on $mZ$, and remains one after pullback to $p^*(mZ)$ by the
same coordinate description. The quotient upstairs is exactly
$\OO_{mqD'}$. The second restriction sequence is therefore
\[
 0\longrightarrow\OO_{p^*(mZ)}
  \xrightarrow{\ \cdot p^*x_m\ }\OO_{p^*(mZ)}
  \longrightarrow\OO_{mqD'}\longrightarrow0 .
\]
Push down and take invariants. The vanishing just proved
identifies the invariant quotient with
$\OO_{mZ}/(x_m)=\OO_{mK}$. Although we used local lifts,
the map is pullback itself. Thus the isomorphisms glue and
commute with all restriction maps.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{IV:prop:ordersweak}]\leavevmode\phantomsection\label{IV:proof:prop:ordersweak}
If a formal equation existed on any connected inverse boundary,
translate to each of the other components and choose one such
equation on each. This gives a function $f'$ on the disjoint
formal germs, of divisor $D'$. Its norm
$\prod_{\gamma\in\Gamma}\gamma^* f'$ is invariant of divisor
$qD'=p^*K$. The systems of neighborhoods $mqD'$ and $mK$
are cofinal in the respective completions. By
Lemma~\ref{IV:lem:descent} the norm descends. In each chart
divide first upstairs by $p^*t_i$. Both this quotient and its
inverse are invariant formal functions and descend too.
Thus the norm downstairs is $t_i$ times a unit, so has divisor
exactly $K$, a contradiction. In particular the argument descends the
norm and the two local units as compatible systems of
functions. An extension theorem for bounded holomorphic
functions on a surface would require an analytic surface germ.

We can apply Theorem~\ref{IV:thm:nodalcur} along a connected
inverse boundary. The pullback of a plurisubharmonic weight
is defined because each ambient branch is dominant. We check the
orders even when the boundary parameter $t$ in the test is
not the ambient cut. Let $u$ cut out $E_a$ on the chosen
smooth patch and let $x_M$ be the given graph approximation
of order $M>l$. Together with a coordinate along $D_a$,
both $(t,x_M)$ and $(u,x_M)$ are local coordinates. Thus
$t=A u+B x_M$ with $A$ a unit, since the two boundary
parameters on $S$ differ by a unit. On the formal graph
$x_M$ is divisible by $u^{M+1}$.

Set $e=q/k_a$ and choose the root parameter so that $u=w^e$.
Keeping $x_M$ as the free ambient coordinate, the graph
upstairs is zero in this coordinate through order
$M'=e(M+1)-1$. For $l>1$ choose
\[
                       el<l'<M' .
\]
This is possible even for $e=1$. On $|x_M|\le |w|^{l'}$
we have $|t|\asymp |w|^e$ and hence $|x_M|\le |t|^l$
for $|w|$ sufficiently small. In the pullback frame
\eqref{IV:eq:orderpatch} now gives the same test upstairs
with coefficient $ea$ and slope $l'$, using only a finite
neighborhood. The upper bound upstairs is independent of
the positive metric and the slope once $l$ is sufficiently
large. Division by $e$ proves the result.
\end{proof}

\section{Sections of varying divisors}\label{IV:sec:growth}
\currentsection{Sections of varying divisors}
Assume the weighted hypotheses and now let $Y$ be smooth
projective. Write $N^1(Y)_{\RR}$ for divisors modulo numerical
equivalence with real coefficients and $N_1(Y)_{\RR}$ for its
dual curve space. We use $K$ also for the cycle pushed into
$Y$. For a modification $\pi$ we use the transpose of
pushforward of divisors to define $\pi^*$ on numerical
curves.

The cycle $K$ has nonnegative intersection with every
effective divisor on $Y$. Start at a smooth point of
divergence. A local equation of the effective divisor has
nonzero formal restriction there by the argument with $F$ in
Lemma~\ref{IV:lem:slopescur}. On overlaps two such equations
differ by a unit. Identical vanishing on any open patch of
one axis would extend along that axis by the identity
principle for every coefficient. At a node the expansion in
one branch parameter, with the other as coefficient variable,
determines the completed series and hence the other expansion.
Vanishing would therefore propagate back to the first patch
by connectedness. Divide by the generic boundary orders.
The residual divisor meets every $D_a$ nonnegatively, and
the boundary terms pair to zero with $K$. The same property
holds for $\pi^*K$ by pushforward of effective divisors.

\subsection{Orders on modifications}\label{IV:sub:orders-modifications}
We recall how to use a pseudoeffective divisor class in the
preceding estimate. A real pseudoeffective divisor class on a
smooth projective variety has a closed positive current representative,
by weak compactness from effective approximations. Indeed
their masses against a fixed K\"ahler polarization are bounded
by the degrees, and the numerical classes determine the real
cohomology classes by Hodge index. One may use weights on a
fixed real combination of line bundles representing the class.

Here is a justification for singular currents. Subtract the
smooth curvature of a reference metric, in the same normalization,
from the positive representative. The difference $R$ is an
exact real $(1,1)$-current. Choose a real distribution $u$
so that $R-(2\pi)^{-1}\dd\dd^c u$ has zero trace against the
K\"ahler form. This is the scalar Poisson equation with
right hand side of integral zero, solved by duality with
the mean-zero inverse. The remaining current is primitive
and closed, hence coclosed by the star formula for primitive
$(1,1)$-forms. It is harmonic, so smooth by elliptic regularity,
and zero by exactness. Adding $u$ to the reference weights
therefore gives local plurisubharmonic representatives
\cite[III, Proposition~1.19]{Dem}, up to the normalization
of $\dd^c$. Two local potentials for the same current differ
by a smooth pluriharmonic function.

\begin{lemma}[A metric below a modification]\leavevmode\label{IV:lem:pushmetric}
Let $\mu:Y'\to Y$ be a composition of smooth blowups, $B$ a
real divisor and $F$ a real exceptional divisor, allowing signed
coefficients. If $\mu^*B-F$ is pseudoeffective then there is
a positive current $T$ in $B$ such that $\mu^*T-[F]\ge0$.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{IV:proof:lem:pushmetric}
Push a positive representative of $\mu^*B-F$ down to $T$ and
pull it back by local potentials. The difference between the
pullback and the original current is a closed current of order
zero supported on the exceptional locus, hence a combination
of exceptional prime currents. Indeed multiplication by any
smooth function vanishing on the support kills this difference,
since its coefficients are measures. By closedness, wedging
with the differential of such a function also kills it.
Along the smooth part of a single prime these equations in
two real normal coordinates force the current to be its
integration current times a distribution on that prime.
The tangential derivatives of the distribution vanish, so
it is constant. Subtracting these terms leaves support in
complex codimension at least two, where the same argument
on successive smooth strata forces a degree-two current to
vanish. Cohomology determines the coefficients by independence
of the exceptional classes, proving the assertion.
\end{proof}

In particular near a smooth patch where the exceptional
divisor has local real equation $\sum_j a_j\log|u_j|$ in
weights, the pullback of a weight of $T$ is bounded above by
$\sum_j a_j\log|u_j|+O(1)$ off the exceptional set. This follows
by subtracting that expression to obtain a plurisubharmonic
weight. The estimate is local on $Y'$ and can be used on
compact sets by a finite cover.

\begin{theorem}[Varying divisors]\leavevmode\label{IV:thm:weakgrowth}
Fix a real numerical divisor class $B$ with $B\cdot K=0$.
Let $m$ tend to infinity through any sequence of positive integers
and let $L_m$ be integral divisors satisfying, in a fixed norm,
\[
            \|m^{-1}[L_m]-B\|\le \epsilon_m,\qquad
                        \epsilon_m\longrightarrow 0 .
\]
Then
\begin{equation}\label{IV:eq:weakgrowth}
            h^0(Y,\OO_Y(L_m))=o\bigl(m^2(1+m\epsilon_m)\bigr).
\end{equation}
In particular $h^0(Y,\OO_Y(\lfloor m B\rfloor+H))=o(m^2)$
for a real divisor representing $B$ and any fixed divisor $H$.
The same assertions hold on any smooth projective modification
$\pi:Y'\to Y$ with $K$ replaced by the numerical pullback $\pi^*K$.
\end{theorem}
\begin{proof}\leavevmode\phantomsection\label{IV:proof:thm:weakgrowth}
We give the counting argument since the degrees on the separate
components need not vanish. Choose real vectors $g,b'$ with
\[
             (Qg)_a=B\cdot D_a,\qquad
             (Qb')_a=\deg_{D_a}N_S ,
\]
using the two total degrees. Add multiples of $k$ to arrange
$g_a\ge0$ and $b'_a\le0$. For a large integer $l$ and an integer $J>0$
put $q=\lfloor J/l\rfloor$. Use the cycles
\[
       Z_j=\sum_a
           \lfloor m g_a-j b'_a+(J-lj)k_a\rfloor D_a,
                         \qquad 0\le j\le q .
\]
They are effective and decreasing for $l$ sufficiently large.
On a section of $\OO_Y(L_m)$ impose that the
coefficient of $x^j$ be divisible on $S$ by the equation of $Z_j$,
for $0\le j\le q$. Here $x$ is a local formal equation of $S$ and for
the coefficient calculation we keep the equations of the ambient
cuts as branch coordinates. In the completion along $D$ the
combined condition is membership, in a local frame, in the ideal
\[
   \II_S^{q+1}+\sum_{j=0}^q \II_S^j
           \prod_a\II_{E_a}^{\operatorname{mult}_{D_a}Z_j}.
\]
In local coordinates its generators are monomials. For the
conditions up to index $j$ use this formula with $q$ replaced
by $j$. Monotonicity of the cycles is essential for this
description.

In detail, after the conditions through $j-1$, the next coefficient
modulo $Z_j$ is a section on $Z_j$ of
\[
                     \OO_Y(L_m)|_S\otimes (N_S^\vee)^j .
\]
Indeed the earlier terms are divisible by the equation of $Z_j$ in
the ambient branch coordinates and remain so on changing coordinates.
Those coordinates change by units, since they cut out the same ambient divisors.
Modulo their indicated product and $x^{j+1}$ the term in $x^j$
transforms with the conormal multiplier to the power $j$. This gives
the assertion by induction and also shows that these conditions use
only finite neighborhoods.

For a fixed $j$ write $w=mg-jb'+(J-lj)k$. The degrees of the section
line on the components are $(Qw)_a+O(m\epsilon_m)$ by the
norm bound, with a uniform implied constant. Filter $Z_j$ by removing components successively. If $R$
is the vector already removed, take a component maximizing
$(w_a-R_a)/k_a$ among components still to be removed.
The degree at that step is $(Q(w-R))_a+O(m\epsilon_m)$ by the exact
sequence for subtracting $D_a$. Explicitly, if $W$ is the remaining
cycle and $P$ the section line twisted by the negative of the
components already removed, the sequence is
\[
 0\longrightarrow P(-D_a)|_{W-D_a}\longrightarrow P|_W
      \longrightarrow P|_{D_a}\longrightarrow 0 .
\]
This remains exact when $D_a$ also occurs in $W-D_a$, by
cancelling one local defining factor. We claim that
$(Q(w-R))_a$ is bounded above by a constant. Indeed the remaining components contribute nonpositively in
\[
    (Q(w-R))_a=\sum_{c\ne a}Q_{ac}k_c
          \left(\frac{w_c-R_c}{k_c}-\frac{w_a-R_a}{k_a}\right)
\]
and the finished components have $0\le w_c-R_c<1$. The number of
sections contributed at each step is therefore $O(1+m\epsilon_m)$.
In total the number of conditions is at most
\[
                   C(1+J/l)(1+m+J)(1+m\epsilon_m),
\]
with $C$ independent of $l,m,J$. This uses $q\le J$.

Suppose the number of sections is at least $c m^2(1+m\epsilon_m)$
along a subsequence with $c>0$. Take $J=\lfloor c' m\sqrt l\rfloor$.
For fixed $l$ the upper bound on conditions divided by
$m^2(1+m\epsilon_m)$ tends to $C(c'/\sqrt l+(c')^2)$ as $m\to\infty$.
Choose $c'>0$ small and then any sufficiently large $l$. For large
$m$ on the subsequence there is a nonzero section fulfilling all
conditions. On the smooth
part of $D_a$ every monomial $t^i x^j$ then satisfies
$i+l k_a j\ge k_a J$, also when $j>q$. For $j\le q$ the required inequality uses
$\lfloor w_a\rfloor\ge (J-lj)k_a$, since $mg_a-jb'_a\ge0$
and $(J-lj)k_a$ is integral. For $j>q$ the $x$ exponent
suffices. The exceptional prime for these
weights is obtained by the $l k_a$ successive blowups along this
component of the formal graph, each time taking the copy on the
strict transform. These are smooth projective centers determined
by finite jets of $S$, since each curve is Cartier on $S$ and
the formal surface itself is unchanged. More explicitly, at
each stage the next curve is the section in the exceptional ruled
surface given by the tangent direction in $S$ normal to $D_a$.
It is analytic on the compact curve by the finite neighborhoods,
and hence algebraic by GAGA \cite[Th\'eor\`emes~2--3]{Serre}. Denote the composite by
$\pi_l$ and the last exceptional prime by $F_l$. In the given
patch the substitution is $x=t^{l k_a}x'$ with a graph
approximation of order greater than $l k_a$. Thus the order
along $F_l$ is at least $k_a J$. Passing to the limit in $m$,
\[
                  \pi_l^*B-c' k_a\sqrt l\, F_l
                                  \quad\text{is pseudoeffective}.
\]
Use Lemma~\ref{IV:lem:pushmetric}. In the region
$|t|=\ee^{-\rho}$, $|x|\le \ee^{-l k_a\rho}$ one has $|x'|\le1$,
and the equation of $F_l$ in this chart is $t$. We obtain a
positive metric on $B$ with bound \eqref{IV:eq:orderpatch} for
$a=c' k_a\sqrt l$ and normal weight $l k_a$, contrary to
Proposition~\ref{IV:prop:ordersweak} for unbounded $l$.

For a modification the section spaces inject into the analogous
spaces for the pushed-down divisors by restriction off codimension
two and extension on the smooth target. Pushforward on numerical
divisor spaces is well defined and continuous. Indeed the
products of two divisors span the numerical curve space on the
target by Hodge index, and their pairings with a pushforward
are computed using the two pullbacks. We use $\pi^*$
on numerical curve spaces for the transpose of this pushforward.
In particular $\pi^*(D_1 D_2)=(\pi^*D_1)(\pi^*D_2)$ by the same
projection formula. Thus the pushed-down errors are
bounded by a constant times $\epsilon_m$ and the degree condition
holds by projection. This proves the last assertion.
\end{proof}

\section{Movable divisors of degree zero}\label{IV:sec:movable}
\currentsection{Movable divisors of degree zero}

\subsection{Uniqueness if a ray exists}\label{IV:sub:uniqueness-if-ray-exists}

A movable divisor class is a limit of nonnegative real multiples of
divisors moving without fixed components. We use the varying-divisor
form of \eqref{IV:eq:weakgrowth} to avoid any comparison of numerical
dimensions. In what follows $\pi:Y'\to Y$ is any smooth blowup model,
including the identity.

\begin{lemma}[Uniqueness of a movable ray]\leavevmode\label{IV:lem:oneray}
On $Y'$ any two nonzero movable divisor classes of degree zero on
$\pi^*K$ are positive multiples of one another.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{IV:proof:lem:oneray}
Let $P,Q$ be two such classes and normalize by $PH^2=QH^2=1$ for a
fixed ample $H$ on $Y'$. Approximate by rational movable divisors
$P_i,Q_i$ tending to these classes, with the same normalization,
taking $H$ integral. On a common resolution of base ideals write
the moving parts as nef classes $U_i,V_i$, divided by the multiples
used, so that they push forward to $P_i,Q_i$. We can choose the
approximations from systems without fixed divisors, using products
of systems for sums. Write $H$ also for its pullback.
Then
\[
                    (U_i+V_i)^2 H\longrightarrow0 .
\]
Otherwise on a subsequence the left side is at least $c>0$.
Choose rational $\delta_i>0$ tending to zero with
$\|P_i+Q_i-P-Q\|\le\delta_i$. On the corresponding resolutions
the semiample rational divisors $U_i+V_i+\delta_i H$ have cube
at least $3c\delta_i$. For each fixed $i$ a sufficiently divisible
multiple $m_i$ therefore has at least
$c\delta_i m_i^3/4$ independent sections. Indeed for divisible
multiples the leading coefficient is the cube divided by six,
by the Hilbert polynomial of the pushforward of the structure sheaf
under the generically finite map of a free multiple.
Adding the fixed exceptional parts gives an injection into the
sections on $Y'$ of
\[
                   L_{m_i}=m_i(P_i+Q_i+\delta_i H).
\]
Here we use actual divisors representing the systems, and choose
$m_i$ divisible by all denominators. We may make $m_i\delta_i$
tend to infinity. But $B=P+Q$ has degree zero on $\pi^*K$ and
the errors for these divisors are bounded by $(1+\|H\|)\delta_i$.
Thus \eqref{IV:eq:weakgrowth} gives $o(\delta_i m_i^3)$ sections, a
contradiction.
The three terms $U_i^2H$, $2U_iV_iH$ and $V_i^2H$ in the
expansion of the square are nonnegative. Hence
$(U_i-V_i)^2H\to0$. The exceptional part of $U_i-V_i$ is orthogonal
to pullbacks for the form with $H$ and has nonpositive square by Hodge
index, using continuity from ample polarizations. Therefore
\[
            0\ge (P_i-Q_i)^2H\ge (U_i-V_i)^2H .
\]
Hodge index on $Y'$ with its ample class $H$ gives $P=Q$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{IV:thm:asymptotic}]\leavevmode\phantomsection\label{IV:proof:thm:asymptotic}
Theorem~\ref{IV:thm:weakgrowth} proves the estimate with the
varying error on each stated model. Lemma~\ref{IV:lem:oneray}
applies to any two nonzero movable classes there in the
annihilator of the numerical pullback of $K$. No step of the
argument constructs such a class.
\end{proof}

\subsection{Two tests on higher models}\label{IV:sub:tests-higher-models}
The next two statements are independent of the formal surface.
They separate two issues that arise in taking limits of divisors,
pseudoeffectivity and movability. A nonnegative intersection
with ample squares is sufficient for the first conclusion.

\begin{lemma}[Ample squares]\leavevmode\label{IV:lem:squaretest}
A real numerical divisor class $D$ on a smooth projective
threefold $Y$ is pseudoeffective if
\[
                         \mu^*D\cdot H'^2\ge0
\]
for every composition $\mu:Y'\to Y$ of smooth blowups and
every ample class $H'$ on $Y'$.
\end{lemma}

\begin{proof}\leavevmode\phantomsection\label{IV:proof:lem:squaretest}
We give the argument of \cite[\S5]{BDPP} in this form.
Fix an ample $H$ on $Y$, also writing $H$ for its pullbacks.
If $D$ is outside the closed pseudoeffective cone, let
$s>0$ be the smallest number with $D+sH$ in that cone.
For each $\delta>0$ the class $B=D+(s+\delta)H$ is big.
Take approximate Zariski decompositions
\[
           \mu^*B=U+E,\qquad U\ \text{nef},\quad E\ge0,\qquad
                         U^3\to\operatorname{vol}(B).
\]
Here $U^2E\to0$ by \cite[Theorem~4.1]{BDPP}. One may
dominate the models giving the approximations by sequences
of smooth blowups, pulling back both parts. For real classes
one can also take rational big approximations from below
with ample difference tending to zero. Add the pullback
of the difference to $E$, using continuity of volume and
the uniform orthogonality estimate. The resulting extra
term in $U^2 E$ tends to zero since $U^2H$ is bounded by
$C^2H^3$ when $CH-B$ is ample, by replacing each $U$
in turn with $CH$ against the other nef factors.

The hypothesis extends to nef squares by continuity. Thus
\[
 (s+\delta)(H^3)^{1/3}(U^3)^{2/3}
 \ \le\ (s+\delta)HU^2\ \le\ U^3+U^2E
\]
by the nef intersection inequality. Taking the limit for
fixed $\delta$ gives
$(s+\delta)^3 H^3\le\operatorname{vol}(B)$. But the right
side tends to zero as $\delta\downarrow0$ since $D+sH$
is on the boundary, a contradiction.
\end{proof}

\begin{lemma}[A criterion for movability]\leavevmode\label{IV:lem:movlimit}
Let $P$ be a pseudoeffective divisor class on a smooth projective
threefold $X$. Suppose that for each smooth blowup model
$\mu:X'\to X$ there is a class
\[
             P'=\mu^*P-F,\qquad F\ge0\text{ exceptional},
\]
such that $P'\cdot Z\cdot U\ge0$ for every effective divisor $Z$
and nef class $U$ on $X'$. Then $P$ is movable.
\end{lemma}

\begin{proof}\leavevmode\phantomsection\label{IV:proof:lem:movlimit}
Let $H$ be ample and fix $\epsilon>0$. Use approximate Zariski
decompositions of $P+\epsilon H$ on smooth blowup models, denoting
pullbacks of $H$ by the same letter,
\[
           \mu^*(P+\epsilon H)=U+E,\quad U\text{ nef},\quad E\ge0,
       \qquad U^3\longrightarrow\operatorname{vol}(P+\epsilon H)>0 .
\]
We have $U^2 E=o(1)$ by the orthogonality estimate
\cite[Theorem~4.1]{BDPP} as in the proof of Lemma~\ref{IV:lem:squaretest}.
Take coefficientwise positive and negative parts $E-F=Z-W$.
Then $0\le Z\le E$, and
\[
                      U+Z=P'+\epsilon H+W .
\]
Multiplying by $UZ$ gives
\[
         o(1)+UZ^2\ge\epsilon UHZ .
\]
Indeed $W$ has no common component with $Z$. On the other hand,
$UZ^2\le (U^2 Z)^2/U^3=o(1)$ by Hodge index. Thus $UHZ=o(1)$.
Multiplying now by $HZ$ gives
\[
         o(1)+HZ^2\ge\epsilon H^2 Z,\qquad
            HZ^2\le (HUZ)^2/(HU^2)=o(1).
\]
The nef intersection inequality $HU^2\ge (H^3)^{1/3}(U^3)^{2/3}$
bounds the denominator from below. These index estimates apply by
continuity although the polarizations upstairs are only nef.
We conclude $H^2Z=o(1)$. Since $F$ is exceptional,
$\mu_*E=\mu_*Z$ and these effective classes tend to zero by testing
against the fixed ample square downstairs. Thus $\mu_*U$ tends to
$P+\epsilon H$. Here effective
classes with ample degree tending to zero have norm tending
to zero. Indeed fix an ample $H$ downstairs and a basis $A_j$
of divisor classes. For some $c>0$ the $cH\pm A_j$ are ample.
Testing an effective class against $H(cH\pm A_j)$ controls
its coordinates in the nondegenerate intersection pairing
with $H$. Each such pushforward is movable, by approximation
by ample divisors and absence of fixed prime components on pushforward.
Let $\epsilon$ tend to zero.
\end{proof}

\section{Two blowup ideals}\label{IV:sec:blowups}
\currentsection{Two blowup ideals}
Keep the projective weighted hypotheses and put
$e_a=N_S\cdot D_a$. The equation $Qb=e$ has a real solution
because $k^{\mathsf t}e=0$. Write $B_S=\sum_a b_aD_a$ on
$S$ for any such solution. A rational solution also exists
by rational elimination and all real solutions differ by a
multiple of $k$.

Use a single boundary for the next calculation and omit $S$ from
$K_S$. Choose
\[
           Z=\sum z_aD_a=B_S+t K
\]
with all $z_a$ positive rational. This is possible because $Qb$ is
integral and the kernel of $Q$ is spanned by the integral vector $k$.
Take $r$ clearing the denominators and use the ideal given formally by
\begin{equation}\label{IV:eq:weightedideal}
                       (x^r,\ \prod_a u_a^{r z_a}).
\end{equation}
Here $x$ defines the formal surface and $u_a$ are the ambient branch
coordinates supplied by the cuts. This is an intrinsic ideal. It
contains a sufficiently high power of the ideal of $D$, so it gives
an algebraic ideal on $Y$ by the coherent ideal on a finite thickening
and GAGA. It is a complete intersection, as may be checked in the
completed local rings. On a smooth principalization $\mu$ denote its
exceptional Cartier divisor divided by $r$ by $F_Z$.

A common principalization can
be taken by a sequence of smooth blowups over the union of
the zero sets. Apply principalization in characteristic zero
\cite[Theorem~1.0.1]{Wlod} to the product of the ideals. The
centers in the resolution of the marked ideal of order one
lie over its zero set. Each factor becomes invertible, since
locally the product of the other factors divided by a generator
of the product is its inverse as a fractional ideal. Thus the
resulting model maps to every individual blowup and is unchanged
off the indicated curves.

\begin{lemma}[Two intersection identities]\leavevmode\label{IV:lem:weightedblow}
If $G\cdot D_a=\lambda N_S\cdot D_a$ for all the components of this
boundary, then
\begin{equation}\label{IV:eq:weightedblow}
            (\mu^*G-\lambda F_Z)^2
                         \equiv\mu^*(G^2-\lambda^2[Z]).
\end{equation}
On a common smooth principalization with the ideal of $Z'=Z+lK$
for $l$ a positive integer, put $J_l=F_{Z'}-F_Z$. Then
\begin{equation}\label{IV:eq:blowcross}
           (\mu^*G-\lambda F_Z)J_l\equiv0,\qquad
                         J_l^2\equiv-l\mu^*[K].
\end{equation}
All equalities hold after further smooth modifications.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{IV:proof:lem:weightedblow}
On the blowup itself write $F$ for the undivided exceptional
divisor. Since the two generators form a regular sequence, their
associated graded algebra is the symmetric algebra of the
conormal bundle on the scheme-theoretic center. Thus $F$ is a
projective line bundle there and $\OO(F)|_F=\OO_F(-1)$
\cite[proof of Lemma~42.59.11, Tag~0FVA]{Stacks}. Intersect $[F]$ with this
line and push down. The result is minus the fundamental cycle of
the center by the projective bundle formula
\cite[Lemma~42.36.1, Tag~02TW]{Stacks}. Its length at the generic point of $D_a$ is $r^2z_a$,
as seen on the monomials $x^i u_a^j$ with $0\le i<r$
and $0\le j<rz_a$.
By projection from the principalization and division by $r^2$,
$\mu_*(F_Z^2)=-[Z]$. The mixed term with a pullback pushes to zero.

It remains to pair with exceptional primes. Over the reduced
curve $D_a$ its underlying ruled surface is the projective bundle
of lines of
\[
             (N_S|_{D_a})^{\otimes r}
                          \oplus\OO_S(rZ)|_{D_a}.
\]
This follows from the two conormal generators of the ideal modulo
its square restricted to the reduced curve. Their changes are units
of the two indicated dual lines, since the equations refer to the
same formal graph and the same ambient cuts. The restriction of
$\OO(F)$ to the ruled surface is the tautological subline, as seen
also on the two blowup charts. Thus on this surface the mixed
intersection with the pullback of $G$ is $-G\cdot D_a$, and the
square of $F$ is $-r(N_S\cdot D_a+Z\cdot D_a)$. Since
$Z\cdot D_a=N_S\cdot D_a$, the square on the left of
\eqref{IV:eq:weightedblow} has degree zero there. A prime on the
resolution over this surface gives the same equality multiplied by
its generic degree. An exceptional prime with lower dimensional
image on the blowup gives zero for the square of any pulled-back
divisor. These include the primes over the nodes since all fibers
of the blowup have dimension at most one. Explicitly, if $\Pi_a$ denotes the reduced ruled surface and
$e_a=\deg_{D_a}N_S$, the test on $\Pi_a$ is
\[
       0+\frac{2\lambda}{r}G\cdot D_a
            -\frac{\lambda^2}{r}(e_a+Z\cdot D_a)=0 .
\]
The numerical pullback on the right of \eqref{IV:eq:weightedblow}
also pairs to zero with exceptional divisors, by its definition.
Since the pullbacks of divisors and the exceptional primes span
the divisor space upstairs, this proves \eqref{IV:eq:weightedblow}.

We have $J_l\ge0$ by inclusion of ideals. On the first blowup its
support maps into the section of the ruled surfaces selected by the
second generator in \eqref{IV:eq:weightedideal}. Indeed the second
ideal is the first generator together with the second multiplied
by the extra branch factors. After removing the first exceptional
ideal their quotient has a unit wherever the first generator
generates the exceptional ideal. On the indicated section the
restriction of $F/r$ has degree $Z\cdot D_a$, by the tautological
subline or by using the second generator as equation. Thus
$\mu^*G-\lambda F_Z$ has degree zero over these sections, proving
the first identity in \eqref{IV:eq:blowcross}. The second follows by
subtraction of the two squares for $\lambda\ne0$. It is independent
of $G,\lambda$ and follows for $\lambda=0$ as well. If the
$E_a$ are global we can use $G=\sum_a z_aE_a$ and
$\lambda=1$ in this subtraction. For cuts defined only
near the boundary we give the direct calculation.
On the first blowup $J_l$ maps into the indicated sections
or into points. Use the local rational divisor
$G_0=\sum_a z_a E_a$, since $G_0|_S=Z$. Indeed
\[
 J_l^2=F_{Z'}^2-F_Z^2-2F_Z J_l .
\]
The pushforward of the last product is zero because $J_l$
maps on the first blowup into curves or points. The other
terms push to $-[Z']+[Z]=-l[K]$. For a test by an exceptional
prime over the boundary, the ruled-surface calculation gives
\[
   (F_W^2-2\mu^*G_0 F_W)\cdot T=0\quad(W=Z,Z'),
   \qquad
   (F_Z-\mu^*G_0)J_l\cdot T=0 .
\]
Here $T$ is compact over the boundary and all restrictions are
defined in its neighborhood. For the last equality each curve
in the support of $J_l$ maps to a section of degree zero for
$F_Z-\mu^*G_0$, or to a point. One may take the intersection
on $J_l$ first, also when $T$ is a component. The identities
give $J_l^2\cdot T=0$. There is no contribution away from
the boundary. Together with pushforward this proves the second
formula in full generality.
\end{proof}

\articlepart{V}{The Cerveau--Lins Neto alternative,\\ Brunella's conjecture, and their corollaries}{The projective alternatives}

\begin{synopsis}
We prove that a codimension-one foliation on a
smooth complex projective variety of dimension at least three
is transversely projective in the meromorphic sense or comes
from a surface. On projective space the surface can be taken
to be the plane. We reduce the argument to threefolds and
separate three cases by the intersection matrices and the
convergence of external separatrices. The divergent case uses
prime divisors of the curvature after reduction, a movable
class in characteristic zero and congruences for the orders
of the curvature. We also give an argument for the
invariant-hypersurface corollary on projective space which
avoids reduction to positive characteristic and yields tangent
subvarieties through every regular point in the absence of
an invariant hypersurface.
\end{synopsis}

\section{The projective alternatives}\label{V:sec:intro}
\currentsection{The projective alternatives}
A rational map to a surface produces algebraic subvarieties
inside the leaves of a pulled-back foliation. A flat projective
connection gives a different description, by local first
integrals related by constant M\"obius transformations.
We study the assertion that at least one of these descriptions
always applies. The two possibilities can occur together.

\subsection{The two projective statements}\label{V:sub:projective-statements}
A foliation in this part is a possibly singular codimension-one
holomorphic foliation. Its tangent sheaf is saturated and
involutive. A defining form in a local frame is primitive,
so its zeros have codimension at least two. A rational pullback
is always saturated. We use the following precise meaning of
a singular transverse projective structure. A rational generator
$\omega$ of the conormal over the function field extends to a
triple of rational one-forms satisfying
\begin{equation}\label{V:eq:TP}
 \dd\omega=\eta\wedge\omega,\qquad
 \dd\eta=\gamma\wedge\omega,\qquad
 \dd\gamma=-\eta\wedge\gamma .
\end{equation}
Equivalently one can require this of any generator, by rescaling.
We allow poles and do not assume regular singularities.

\begin{mainthm}[Brunella's conjecture on projective space]\leavevmode\label{V:thm:projective}
For a foliation $\FF$ on complex projective space $\PP^n$,
$n\ge3$, at least one of the following holds.
\begin{enumerate}
\item $\FF$ admits a singular transverse projective structure in
the meromorphic sense.
\item There is a dominant rational map
$\pi:\PP^n\dashrightarrow\PP^2$ and a foliation by curves $\GG$
on $\PP^2$ with $\FF=\pi^*\GG$ after saturation.
\end{enumerate}
\end{mainthm}

\begin{mainthm}[Cerveau--Lins Neto alternative]\leavevmode\label{V:thm:all}
Let $X$ be a smooth complex projective variety of dimension
$n\ge3$. Every foliation $\FF$ on $X$ admits a singular
transverse projective structure in the meromorphic sense or
is the saturated pullback of a foliation by curves on a smooth
projective surface under a dominant rational map.
\end{mainthm}

Theorem~\ref{V:thm:all} is the general projective statement.
The rationality of the surface target on $\PP^n$ follows
from Corollary~\ref{III:cor:plane}. The proof for
projective space also admits a simplification of the numerical
specialization argument. The separation and gluing in
Lemmas~\ref{III:lem:separate} and~\ref{III:lem:graph} allow us to use the
local results of Parts~\ref{part:I}, \ref{part:II} and~\ref{part:IV}
on the same threefold.

\subsection{Transverse projectivity and the historical terminology}\label{V:sub:transverse-projectivity-historical-terminology}
The flat connection attached to \eqref{V:eq:TP} is
\[
        \dd+\begin{pmatrix}-\eta/2&\omega\\
                           -\gamma/2&\eta/2\end{pmatrix}.
\]
The section $z=0$ of the projective bundle pulls its Riccati
equation $\dd z+\omega-z\eta+z^2\gamma/2=0$ back to
$\omega=0$. Conversely, in a rational frame adapted to a
meromorphic section of a rank-two bundle with a flat
meromorphic connection, subtract the scalar part. Flatness
of the trace-free matrix gives \eqref{V:eq:TP}. This is the
definition used in \cite[Definition~3.3]{LBPRT}. The calculation
and the two changes of frame are given in
\S\ref{III:sec:structures}.

The names of the conjectures have varied. Cerveau and Lins
Neto \cite[p.~2]{CLNPisa} record several attributions,
including Brunella and Lins Neto, for a plane pullback or
projective transverse structure with poles on an invariant
hypersurface. Their three forms in the displayed structure
equations are $(\omega,-\eta,\gamma)$ in our signs. For
example their middle equation is
$\dd(-\eta)=\omega\wedge\gamma$.
Cerveau \cite[arXiv version, p.~4]{Cerveau} distinguishes his alternatives I
and II and attributes the weaker one, with an invariant
hypersurface, to Brunella. Lo Bianco, Pereira, Rousseau and
Touzet \cite[p.~2]{LBPRT} ascribe the projective-manifold
formulation to Cerveau and Lins Neto. See also
\cite[Conjecture~1]{Oberwolfach} and
\cite[Conjecture~1.2]{Barbosa}. In the latter account the source
is the work of Cerveau, Lins Neto, Loray, Pereira and Touzet
\cite{GV}. Pereira \cite[Conjecture~1.2]{PereiraSep} also
credits those five authors for a compact complex formulation,
in which the second case asks for tangency to a foliation by
compact subvarieties of codimension two. Part~\ref{part:VI}
considers the K\"ahler case.
We use the names in Theorems
\ref{V:thm:projective} and~\ref{V:thm:all} and call the weaker
conclusion on $\PP^n$ the invariant-hypersurface corollary.

Here is the scope of the pole comparison. Intrinsically, say
that a divisor is a pole of the structure if it cannot be
removed at a general point by local meromorphic changes of
frame and section coordinate. In this sense divisorial poles
can occur only on invariant hypersurfaces. In fact take a
regular flow box $t,y_1,\ldots,y_{n-1}$ along a transverse
divisor, with plaques $t=\mathrm{constant}$ and divisor
$y_1=0$. A projective chart on a small transverse disk
$y=\mathrm{constant}$ off that divisor has the form $h(t)$.
It extends to the entire box and agrees with the original
atlas on the complement up to constant M\"obius changes.
Indeed each punctured plaque is connected and continuation
along a chain of boxes preserves the projective changes.

For a check in meromorphic frames, normalize the first form
to $\dd t$ and the second to zero by the rescaling and
translation in \S\ref{III:sec:structures}.
The last form for the chart $h$ is
\[
        \left(\left(\frac{h''}{h'}\right)'
                  -\frac12\left(\frac{h''}{h'}\right)^2\right)\dd t .
\]
It follows by starting with $(\dd h,0,0)$ in a flat frame.
The expression is unchanged by constant M\"obius changes
and is holomorphic in the box since $h$ is a submersion in a
suitable affine chart. The normalized original equations give
this same expression on the punctured box by using a local
flat frame there. Thus the new triple removes the apparent
pole. This is a local change of meromorphic frame, so it
also applies when different apparent poles require different
frames. There are only finitely many candidates for intrinsic
poles, namely the divisorial components where the initial
connection, section or transversality fails. Those that remain
are therefore supported on a finite union of invariant
hypersurfaces. Conversely a meromorphic projective connection whose
intrinsic poles are so supported gives \eqref{V:eq:TP} by the
rational frame calculation. This comparison concerns the
structure up to meromorphic changes. It does not assert that
the poles of every entry of a chosen global rational matrix
are invariant, or that a projective atlas on a complement
automatically extends meromorphically. On $\PP^n$ the
existence of an invariant hypersurface in the projective
branch follows separately from
Proposition~\ref{III:prop:invariant}.

\subsection{Tangent subvarieties and the corollaries}\label{V:sub:tangent-subvarieties-corollaries}
Write $X^\circ$ for the regular locus. An integral subvariety
is tangent if it meets $X^\circ$ and its tangent space at a
general smooth point is contained in the foliation. A tangent
prime divisor is called invariant. In projective space a
foliation of degree $d$ has a twisted defining form
\[
   \omega_0\in H^0(\PP^n,\Omega^1_{\PP^n}(d+2)),\qquad
    \omega_0\wedge\dd\omega_0=0,\qquad \codim Z(\omega_0)\ge2 .
\]

\begin{corollary}[Simply connected varieties]\leavevmode\label{V:cor:simply}
On a simply connected smooth complex projective variety of
dimension at least three, every foliation admits an invariant
hypersurface or is a rational pullback from a smooth projective
surface.
\end{corollary}
\begin{proof}\leavevmode\phantomsection\label{V:proof:cor:simply}
Use Theorem~\ref{V:thm:all}. In the transversely projective case
apply Proposition~\ref{III:prop:invariant}. Its hypotheses
are simple connectivity, projectivity, smoothness and dimension
at least two. In that proposition the absence of invariant
divisors allows the extension in transverse boxes just
described. Off a subset of codimension at least two the atlas
then develops to one map to $\PP^1$, which gives a rational
first integral and hence an invariant divisor.
\end{proof}

\begin{corollary}[Invariant-hypersurface corollary]\leavevmode\label{V:cor:invariant}
On $\PP^n$, $n\ge3$, there is an invariant algebraic hypersurface
or the foliation is a rational pullback from $\PP^2$.
\end{corollary}
\begin{proof}\leavevmode\phantomsection\label{V:proof:cor:invariant}
Projective space is simply connected. Apply the previous
corollary and Corollary~\ref{III:cor:plane}, or apply
Theorem~\ref{V:thm:projective} and
Proposition~\ref{III:prop:invariant} directly. Only the
implication from transverse projectivity is used.
\end{proof}

\begin{theorem}[Tangent curves on projective three-space]\leavevmode\label{V:b:thm:three}
If a foliation on $\PP^3$ has no invariant algebraic surface,
every regular point belongs to an irreducible projective
tangent curve.
\end{theorem}

\begin{theorem}[Plane pullback and all regular points]\leavevmode\label{V:b:thm:all}
Let $n\ge3$. If a foliation on $\PP^n$ has no invariant
algebraic hypersurface, it is the saturated pullback of a
foliation by curves by a dominant rational map
$\varphi:\PP^n\dashrightarrow\PP^2$ with geometrically integral
general fiber. Through \emph{every} regular point, including
any regular point of indeterminacy of $\varphi$, passes an
integral projective tangent subvariety of dimension $n-2$.
\end{theorem}
\begin{proof}[Proof of both refinements]\leavevmode\phantomsection\label{V:proof:b:thm:refinements}
By Corollary~\ref{V:cor:invariant} take a surface map. Use the
relative algebraic closure of the surface field in the
function field of the source and a smooth projective model.
Corollary~\ref{III:cor:plane} gives the plane and preserves
geometric integrality of the general fiber. Over an algebraic
closure of the parameter field the closure of the generic
fiber is integral, tangent and has dense image over $\CC$,
by dominance on the source of the graph. Apply
Lemma~\ref{III:lem:specialize} with $k=n-2$. Its proof
uses the proper incidence over the Hilbert scheme and takes
a reduced component of a special fiber through the given point.
Thus it does not require evaluating the map at that point.
For $n=3$ take the reduced irreducible curve obtained there.
On its normalization the preimage of the regular locus is
connected and plaque coordinates are locally constant. The
curve therefore lies in a single leaf away from the singular
set. Its genus need not be zero.
\end{proof}

In the pullback case the fibers give an algebraically
integrable subfoliation of codimension two. Take the kernel
of the differential on the open set of maximal rank and
saturate. Its sections are tangent to the given foliation,
since this holds at the generic point. Conversely such a subfoliation yields a
dominating family of tangent $(n-2)$-folds. The algebraic
part in Lemma~\ref{III:lem:maximal} then has dimension
$n-2$ or $n-1$. In the latter case there is a rational first
integral and invariant divisors. In the former use
Proposition~\ref{III:prop:reduce} and
Corollary~\ref{III:cor:plane}. This explains the formulation
of \cite[Conjecture~1.1]{PereiraSep}. For non-dicritical
foliations on $\PP^n$ with $n\ge4$ Pereira proves existence
of an invariant hypersurface \cite[Theorem~A]{PereiraSep}.
For degree three the four cases of \cite[Theorem~A]{CLP}
give the strong conclusion. A closed form or a first integral
gives a projective triple, a linear pullback already has the
required target, and the tangent subfoliation case is as above.

\begin{example}[Why transverse projectivity matters]\leavevmode\label{V:ex:projectivity}
A rational first integral gives the first alternative by
differentiation. The converse fails even after excluding
pullbacks from surfaces. On the dense torus in $\PP^n$ take
\[
              \omega_0=\sum_{j=1}^n\lambda_j\,\frac{\dd x_j}{x_j}
\]
with $\lambda_1,\ldots,\lambda_n$ linearly independent over
$\QQ$. This closed rational form gives a projective triple
with $\eta=\gamma=0$. It has no tangent algebraic curve meeting
the torus. Indeed on the smooth projective normalization of any
such curve the vanishing of the residues would give
$\sum_j\lambda_j\ord_p x_j=0$ at every point $p$. All the
$x_j$ would then be constant. Either a rational first integral
or a surface pullback in dimension at least three would supply
tangent curves through general points, by taking curves in the
fibers.
\end{example}

\subsection{Guide to the arguments}\label{V:sub:guide-arguments}
Section~\ref{V:sec:short} gives the proof in three cases and
states the convergent theorem. The geometric input on tangent
curves, separated models and logarithmic extensions is in
Part~\ref{part:III}. The local fibration and the torsion test in
Parts~\ref{part:I} and~\ref{part:II} give the short argument when a convergent
boundary matrix is singular. An alternative formal proof is
given in Appendix~\ref{V:sec:formal}.

The proof for a divergent surface occupies
\sects{V:sec:primes}{V:sec:exits}. We first find boundary primes
of the curvature, then use the order estimate and the
uniqueness theorem of Part~\ref{part:IV} to construct a movable
class. Orthogonality on the curves, arithmetic congruences and
the behavior at ordinary corners give the contradiction.
Section~\ref{V:sec:end} records the two versions of the final
passage. The remaining appendices prove the
invariant-hypersurface corollary and its refinements on
projective space without reduction to positive characteristic.
They include the exceptional trees, irrational corners, a
pencil, the pole bound on $\PP^3$ and the slicing argument.

\section{The three cases on a threefold}\label{V:sec:short}
\currentsection{The three cases on a threefold}

\subsection{Reduction and notation}\label{V:sub:reduction-notation}
We say that the \emph{threefold dichotomy} holds if there is
a projective triple or a dominating family of integral tangent
curves. Dominating means that the evaluation of the family
is dominant. A rational first integral $h$ gives the triple
$(\dd h,0,0)$. Fibers of a surface map give a dominating family,
and conversely Corollary~\ref{III:cor:curvepull} turns
such a family into a surface map or a first integral. The
dichotomy is thus equivalent to the required alternative on
threefolds and is birationally invariant. In higher dimensions
Theorem~\ref{III:thm:slicing} reduces the alternatives to
very general three-dimensional sections. Its proof uses the
maximal algebraic tangent subvariety and extension of projective
structures in a covering family, without assuming either main
theorem of this part.

We may now suppose that $X$ is a smooth projective threefold
and that $\FF$ has no rational first integral. Use the
separated model $f:Y\to X$ of
\S\ref{III:sec:model}. Thus $\HH$ is the
saturated transform, $E=\sum E_i$ is the reduced union of all
invariant prime divisors, $N=N_{\HH}$, and $L=N-E$.
There are only finitely many such primes. The $E_i$ are
called compact sheets. At a general point of a singular curve
there are two formal invariant surface germs. A corner has
two compact sides. A trace has one compact side and one
external side. For each connected component $D=\bigcup_a D_a$
of the union of traces, the external sides give a smooth
formal surface $S$ along $D$. We write $i(a)$ for the compact
side of $D_a$. The boundary is nodal and the matrix
\[
                       Q_S=(D_a\cdot D_b)_S
\]
is negative semidefinite by Lemma~\ref{III:lem:semineg}.
If singular it has a primitive positive integral kernel
generator, giving the null cycle $Z_S$. Here and below
additive notation is used for lines and divisors,
and $\equiv$ denotes numerical equivalence.

The word \emph{convergent} means that $S$ is the completion
of a holomorphic surface germ along the entire boundary.
A saddle-node has a weak branch, tangent to the zero
eigendirection. If one trace is weak on $S$, all are weak
on $S$ and the irregular divisor $K_S$ is a positive multiple
of $Z_S$, by Corollary~\ref{III:cor:weakall}. If none
is weak on $S$, Lemma~\ref{III:lem:converge} gives
convergence. This leaves open the possibility of a
\emph{convergent} weak surface.

\begin{mainthm}[Convergent external separatrices]\leavevmode\label{V:thm:three}
Suppose that a foliation on a smooth complex projective
threefold admits a separated model on which every external
separatrix converges. Then the Cerveau--Lins Neto alternative
holds. In particular this conclusion holds if no saddle-node
has an external weak sheet.
\end{mainthm}

\subsection{A short proof of the projective results}\label{V:sub:short-proof-projective-results}
Here is the proof with the needed propositions stated along
the way. The first test concerns one surface and the second
concerns all of them.

\emph{Case 1. A singular boundary matrix on a convergent
separatrix.} Proposition~\ref{V:prop:nonweak} below produces
a holomorphic equation of a positive multiple of $Z_S$.
Its completion gives a dominating family by the formal
function lemma, Lemma~\ref{III:lem:function}. No assumption
on the other boundary matrices or their convergence is needed.

\emph{Case 2. Every boundary matrix is negative definite.}
This includes the empty collection. Here is the precise
logarithmic criterion being used. By
Proposition~\ref{III:prop:correction}, for the reduced
simple normal crossings divisor of all invariant primes
the logarithmic defining form
$\alpha\in H^0(Y,\Omega^1_Y(\log E)\otimes\OO_Y(L))$ has
only isolated zeros or none. There is one effective rational
$\Delta$ supported on $E$ for which
\[
 \begin{gathered}
       A=L+\Delta,\qquad A^2\equiv0,\qquad
             A|_{E_i}\equiv0\quad(E_i\subset\Supp\Delta),\\
 Z_j=\lceil j\Delta\rceil,\qquad
 H^1(Z_j,\OO(-jL))=0\quad(j=1,2),\\
 H^0(Z_1,\Omega^1_Y(\log E)\otimes\OO(-L))=0.
 \end{gathered}
\]
These are the hypotheses of
Theorem~\ref{III:thm:criterion}. The dichotomy follows
on $Y$ and descends to $X$. When $\Delta=0$ one may use
Theorem~\ref{III:thm:regular} directly. That theorem
requires the uncorrected square to vanish. It does not
supply the correction when it is needed.

\emph{Case 3. Neither preceding test succeeds.}
Some matrix is singular by seminegativity. Every surface
with singular matrix is divergent since the first test
failed. Conversely any divergent surface has a weak axis,
and its irregular divisor forces the matrix to be singular. It must be weak on every axis. If the dichotomy
failed, Theorem~\ref{V:thm:noweak}, proved in
\sects{V:sec:primes}{V:sec:exits}, would exclude every external
weak surface. This contradiction proves the threefold assertion.
Using very general complete intersection threefolds proves
Theorem~\ref{V:thm:all}. On $\PP^n$ take linear three-planes
and use the plane-target corollary, giving
Theorem~\ref{V:thm:projective}. The details of the final
specialization and restriction are recorded in \sect{V:sec:end}.

\subsection{The analytic equation in the first case}\label{V:sub:analytic-equation-first-case}
\begin{proposition}[A convergent null boundary]\leavevmode\label{V:prop:nonweak}
Let $Q_S$ be singular and $S$ convergent on the separated
model above. There is a positive multiple $T$ of $Z_S$
and a holomorphic function on an analytic representative of
$(S,D)$ with divisor exactly $T$. Its completion is a formal
function with the same divisor. There is a dominating family
of integral tangent curves.
\end{proposition}
\begin{proof}\leavevmode\phantomsection\label{V:proof:prop:nonweak}
By Lemma~\ref{III:lem:graph} the graph germs glue,
are smooth and invariant, and every complete local graph
is Zariski dense in $Y$. Convergence gives an analytic
representative with these properties. Indeed the equations
of tangency vanish in the completions and hence analytically.
The graph projections have full rank along the compact
boundary, so the representative is smooth after shrinking.
A nonzero algebraic equation on an open part of the germ
would vanish in a complete local graph there, contradicting
density. The cuts by the $E_i$ are transverse with
multiplicity one.

Suppose first that no trace is weak on $S$. We verify the
data in \S\ref{II:sec:data}. The curve is
compact, connected and nodal, with smooth components and
positive kernel vector as required. All intersection numbers
are the degrees of the fixed finite restrictions to the curves,
so they do not change when we view this analytic graph through
its compatible jets. Different traces on the
same compact sheet are disjoint, so the same ambient cut
can be used on disjoint component neighborhoods. At a node
the two ambient cuts give parameters. In an algebraic transverse
chart the restricted form gives a field with linear terms
$(ay+bw,cw)$ after subtraction of the external slope. The
distinguished eigenline is algebraic because the other line
is the compact side and the two eigenvalues are distinct.
The nonzero eigenvalue $a$ on the external direction and
the constant ratio $c/a\notin\QQ_{>0}$ give exactly the
recursion of Lemma~\ref{III:lem:graph}. This includes
$c=0$ on a strong external saddle-node branch. Algebraic
coordinates and division by units give the algebraic inputs.
At omitted points the two strip expansions and removable
poles are those in that lemma.

The finite neighborhoods descend to one finitely generated
field by Lemma~\ref{III:lem:converge}. Enlarge it for
the marked axes, cuts, chosen charts and a general linear
projection from a very ample embedding to $\PP^3$. This
projection is dominant and generically finite. Choose the
denominator section nonzero at the nodes and generically on
each component. A relation between the three ratios on any
one graph would homogenize to a section vanishing there,
impossible by density and dominance. Thus the height and
gluing theorems apply. By Theorems~\ref{II:thm:height}
and~\ref{II:thm:torsion} choose $T=hZ_S$, $h>0$, with
$\OO_S(T)|_D\simeq\OO_D$. The latter theorem is needed to
match the trivializations at every node.

If a trace is weak on $S$, take $T=K_S$.
Lemma~\ref{III:lem:indices} gives
$\OO_{K_S}(K_S)\simeq\OO_{K_S}$ by the polar primitive.
Corollary~\ref{III:cor:weakall} says that $K_S$ is a
positive null cycle with full support. Restriction to $D$
therefore gives the same trivialization on the whole
reduced curve. In both cases the line computed on the
formal surface is the restriction of the analytic divisor
line because completion preserves the finite boundary data.

The inclusion into the projective threefold embeds
$\CC(Y)$ in the field of meromorphic germs along $D$.
Indeed represent a rational function as a quotient of
homogeneous sections of the same degree. Neither a nonzero
denominator nor a nonzero numerator can vanish identically
on the graph. Thus the transcendence degree is at least
three. All hypotheses of Corollary~\ref{I:cor:dense}
now hold for the divisor $T$ itself, with order $d=1$.
The disk parameter gives a holomorphic function of divisor
exactly $T$. This says nothing about convergence of a
previously specified formal series. Completion preserves
the local equations up to units, and
Lemma~\ref{III:lem:function} gives the required
dominating family on $X$.
\end{proof}

There is also a direct route to the surface map. The inclusion
of the analytic germ has generic rank two and is tangent.
It has dense image as a germ, so the proper-closure case of
Corollary~\ref{I:cor:fol} is excluded. In its dense case
one takes the minimal local fibration, whose nearby fibers
are connected, and obtains a covering family from the images
of its compact fibers. If the algebraic part has dimension
two on the threefold, one has a rational first integral,
already excluded here. Thus the dimension-one part gives
the surface pullback on $Y$. The common function field
identifies the surface map with a rational map from $X$,
and saturation gives equality on $X$. This argument does
not require connected nearby fibers for a nonminimal $T$.
Appendix~\ref{V:sec:formal} gives the older formal route to
the family, independently of analytic linearization.

\begin{proof}[Proof of Theorem~\ref{V:thm:three}]\leavevmode\phantomsection\label{V:proof:thm:three}
A first integral gives a projective structure. Otherwise
a singular matrix lies in Case~1 by the convergence hypothesis.
In its absence every matrix is negative definite, so Case~2
applies. The last assertion follows from
Lemma~\ref{III:lem:converge}. This proof does not use
the argument of Case~3.
\end{proof}

\subsection{How to check the divergent case}\label{V:sub:how-check-divergent-case}
We use only the exclusion of the first two cases under a
hypothetical failure of the dichotomy. Theorem~\ref{V:thm:noweak}
uses the multiplicities of the curvature on the compact
sides of a single weak boundary and their ordinary neighbors.
Theorems~\ref{V:thm:transfer} and~\ref{V:thm:exit} give the
intersection vanishings needed to compare these multiplicities.
Both use Theorem~\ref{V:thm:orth}, which depends on the
construction of the movable class in Theorem~\ref{V:thm:oneP}
and the metric bound of Proposition~\ref{IV:prop:ordersweak}.
In particular the proof of Case~3 never applies the analytic
fibration criterion to a divergent graph.

For reference, at an ordinary corner $C_{ij}$ let
$r_{ij}$ be minus the Camacho--Sad index on $E_i$, with
$r_{ji}=1/r_{ij}$. We count components separately.
$K_i$ is the irregular divisor on $E_i$.
As in \S\ref{III:sec:weak}, $I_1$ consists
of the surfaces with $K_i\ne0$, $I_2$ of those with $K_i=0$
and some irrational ordinary ratio, and $I_0$ of the remaining
surfaces. Irrational includes nonreal. For an external weak $S$
write $K_S=\sum k_aD_a$ and let $b_a$ be the real part of
its index along $D_a$. In particular $K_S$ always denotes
the irregular divisor throughout this part.
The numerical relation which replaces
the square-zero equation is
\begin{equation}\label{V:eq:weakBB}
       A^2\equiv\sum_{S,a}(b_a+2k_a)D_a,\qquad
                (A\cdot D_a)_{a\ {\rm on}\ S}=Q_S b .
\end{equation}
Here $A=L+\Delta$ uses the ordinary weights of
Lemma~\ref{III:lem:mixed}. Every external surface without
a weak axis converges and must have negative definite matrix
by exclusion of Case~1, as required there. We will check
these conditions again after blowing up the weak traces.

\section{Separation of the weak traces in finite characteristic}\label{V:sec:primes}
\currentsection{Separation of the weak traces in finite characteristic}

Assume the dichotomy fails on a smooth projective threefold $X$.
Work on a separated
model $Y$. By Theorem~\ref{V:thm:three} at least one external sheet
is divergent. Every such sheet has only weak axes, and every external
weak sheet is divergent by Proposition~\ref{V:prop:nonweak}. In the
rest of the proof a \emph{weak trace} is an axis weak on its external
side. The union of all these boundaries will be denoted by
$\mathcal D$.

Our first aim is to find divisors in the closed fibers that
contain a whole connected boundary and have prescribed
intersection numbers there. The curvature itself is a bundle
map. We factor its divisorial part as in \eqref{V:eq:pdeg}.
The finite jet detects a simple residual branch after a
blowup of each weak trace. Bounded degree would make that
branch the reduction of an old invariant divisor, contrary
to its local equation. This explains why normalizing the
new prime by its degree will erase its boundary intersections.

We spread the smooth projective model, the primitive form, the
tangent sheaf and the finitely many strata and incidence data over
a finitely generated integral $\ZZ$-subalgebra of $\CC$. We shrink
its spectrum as needed. A reduction means a geometric fiber at
a closed point, with residue characteristic $p$. Thus a property
holding on an open holds at every closed point of some nonempty
open, and in particular in arbitrarily large characteristic.
We can enlarge the base ring to include additional fixed data
since the image of any nonempty open of the enlarged base contains a
nonempty open of the previous one.

\subsection{The curvature and a finite jet}\label{V:sub:curvature-finite-jet}
Here is the local notation from \S\ref{III:sec:model}.
An active coordinate cuts out one of the formal invariant
sheets. There are two or three such coordinates at a singularity.
The two possible conormal generators over the fraction field
are a sum of constant multiples of logarithmic differentials
and
\[
  \dlog m+\psi(m)\sum_j\lambda_j\,\dlog x_j,\qquad
  m=\prod_j x_j^{p_j},\qquad \ord_0\psi=\nu\ge1 .
\]
Positive exponents mark strong coordinates and zero exponents
mark weak ones in the second expression. At a weak trace
there is one weak coordinate $x$, also at a node by
Corollary~\ref{III:cor:weakall}. The remaining active coordinates
are strong. Multiplying either form by the product of the
active coordinates gives the primitive form up to a unit.
The exponents $p_j$ are fixed integers, independent of the
residue characteristic $p$.

We use the $p$-curvature of the reduced foliation as in
Mendson and Pereira \cite[\S4, especially Definition~4.10]{MP}. In a frame of $N$ with
primitive equation $\omega$, it is the map
\[
       \Psi:\operatorname{Fr}^*T_{\HH}\longrightarrow N,\qquad
                          v\longmapsto\omega(v^p)
\]
where $v^p$ is the $p$-fold composition, again a derivation, and
$\operatorname{Fr}$ is absolute Frobenius. The notation means $\Psi(1\otimes v)$. Our use of the
term \emph{curvature} in characteristic $p$ refers to this
map, independently of the curvature of the metrics in
Part~\ref{part:IV}.
The map is Frobenius linear in $v$ by involutivity and the restricted Lie algebra
identities for derivations. Here $T_{\HH}$ is the tangent sheaf of the foliation,
locally free of rank two. In characteristic zero this can be checked in the
completions in \textup{(\ref{III:eq:simple})} and \textup{(\ref{III:eq:saddle})}. All active
coordinates are preserved as ideals by a tangent field, by the
primitive equation reduced modulo each coordinate. The logarithmic
coefficients of the field satisfy one relation with a unit coefficient,
and inactive coordinates are free. This bundle and its presentation
as kernel persist on shrinking the base by generic flatness.

\begin{lemma}[Curvature and a finite jet]\leavevmode\label{V:lem:jet}
At a point of $\mathcal D$ use $x$ for the weak and $t_i$ for the
one or two strong coordinates. In good reductions there are a
local tangent field $v$ and parameters for which the initial term
in the maximal ideal filtration is
\begin{equation}\label{V:eq:pjet}
                 \operatorname{in}\Psi(v)
                       =c\,x\prod_i t_i^{k_i+1},\qquad c\ne0.
\end{equation}
Here $k_i=\nu p_i$ are the fixed irregular multiplicities, with
$p_i$ the exponents of \textup{(\ref{III:eq:saddle})}. The same assertion holds
at a general point of an axis weak on a compact side, with $x$
a parameter of that side. Coordinates belonging to compact sides
can always be taken to cut out those sides.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{V:proof:lem:jet}
In the completed normal form choose the tangent field
\[
    v(x)=x,\qquad
    v(t_1)=-t_1\,\frac{\lambda_x\psi(m)}{p_1+\lambda_1\psi(m)},
             \qquad v(t_2)=0
\]
when $t_2$ occurs, setting any inactive component to zero. Fix $b$
at least $1+\sum_i(k_i+1)$ at every indicated type.
It suffices to use the jets of this calculation through order
$b+2$. Work after reduction in the quotient by
$\mathfrak m^{b+3}$. The field vanishes at the point, so it
preserves this ideal and iteration in the quotient is exact.
On the subalgebra generated by the $t_i$ its action increases
positive order by at least one. Thus $v^p(t_i)=0$ in the quotient
for $p>b+2$, whereas $v^p(x)=x$. Multiply
\textup{(\ref{III:eq:saddle})} by $x\prod_i t_i$ to obtain
the primitive form up to a unit. Its $\dd x$ coefficient is
$\lambda_x\psi(m)\prod_i t_i$. Its contraction with the surviving
component has lowest term a nonzero multiple of
$x\prod_i t_i^{k_i+1}$, since $\lambda_x a_\nu\ne0$ for the
leading coefficient $a_\nu$ of $\psi$. This gives \eqref{V:eq:pjet}. The
calculation uses regular coefficients throughout, so there is
no division by a parameter in the truncated ring.

The existence of these jets of parameters, units, forms and fields
is constructible on the smooth strata and the nodes. Indeed use
jets of the coefficients of $v$ in a local basis of
$T_{\HH}$, imposing the specified jets of its image in $T_Y$,
the normal form for the equation to the indicated order, and
invertibility of the coordinate change. Project the resulting
finite type schemes. A jet in the basis of $T_{\HH}$ lifts to
an actual local tangent field. This distinction is useful on
the singular locus, where a solution of a truncated tangency
equation in $T_Y$ need not lift. These conditions for spreading
involve no $p$-fold iteration. The iteration is performed in the
truncated ring \emph{after} reduction. One can fix
the integers of the normal form on the finitely many strata,
by the transverse product on each open axis. At a compact equation
take an arbitrary unit times that equation. Since the complement
of the constructible condition has no complex point, its image
misses the generic point of the base. Shrinking gives the assertion.
\end{proof}

In particular $\Psi\ne0$. If $\Psi(v)\ne0$, then $v^p$ and
the tangent fields span $T_Y$ generically. They all kill every
rational first integral, so each such integral has zero differential.
Thus the foliation is $p$-dense in the sense of
\cite[Definition~4.3]{MP}. We recall the argument for
horizontality, descent of the kernel and the divisor class
\cite[Proposition~4.8, Lemma~4.9 and Proposition~4.12]{MP}
to keep track of units at the boundary. For the descent,
see also Pereira and Touzet \cite[Proposition~6.1]{PTou}.

For two rational tangent fields $v,w$
with $\Psi(v)\ne0$, the ratio $\Psi(w)/\Psi(v)$ is a $p$-th power.
Indeed the normal classes of $v^p,w^p$ are horizontal for the Bott
connection, by $[v^p,u]=(\operatorname{ad}v)^p(u)$ for tangent
fields $u$. Hence the ratio is killed by all tangent derivations
and by $v^p$, which together span the ambient tangent space
generically. Over a perfect field the kernel of the differential
consists of $p$-th powers. Taking the root of the ratio at the
generic point and saturating the resulting kernel gives a map
$\tau_p:T_{\HH}\to M_p$ to the double dual of its rank-one quotient
with no divisorial zero, and
\begin{equation}\label{V:eq:pdeg}
                  \Psi=s_p\,\tau_p^{\,p},\qquad
                     0\ne s_p\in H^0(Y,N-pM_p).
\end{equation}
For example, in a rational basis $v,w$ with $\Psi(v)\ne0$,
put $a^p=\Psi(w)/\Psi(v)$. Then $w-av$ spans the kernel of
the resulting ordinary linear functional. Its saturated
extension has torsion-free quotient of rank one. At a
prime the quotient map to the double dual has a unit entry,
so dividing that curvature entry by its $p$-th power gives
a regular multiplier. The multipliers agree as a section
of $N-pM_p$ and extend everywhere by normality. At each point of Lemma~\ref{V:lem:jet}
the value $\tau_p(v)$ is a unit since the displayed order is
strictly smaller than $p$. Thus $s_p$ has the same initial
monomial, up to a scalar. In addition
\begin{equation}\label{V:eq:pclosed}
                          \dd(\omega/s_p)=0
\end{equation}
in any local frames. Indeed $\omega/\Psi(v)$ is closed because it
takes value one on $v^p$, vanishes on tangent fields and
$[v^p,T_{\HH}]\subset T_{\HH}$. Multiplication by $\tau_p(v)^p$
preserves closedness. This is the integrating factor in the proof
of Cerveau, Lins Neto, Loray, Pereira and Touzet
\cite[Theorem~6.2, case~(2)]{GV}, in the form of Mendson and
Pereira \cite[Proposition~4.4]{MP}. For the earlier use of commuting
$p$-power iterates of a vector field see Pereira
\cite[\S4]{PereiraPos}.

\subsection{A bounded degree observation}\label{V:sub:bounded-degree-observation}
\begin{lemma}[Exclusion of bounded-degree new invariant primes]\leavevmode\label{V:lem:unbounded}
Fix a very ample divisor $H$ on the model. For each fixed $d$,
on an open every invariant prime of degree at most $d$ is one
of the reductions of the $E_i$.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{V:proof:lem:unbounded}
We include an elementary boundedness argument. An integral surface
of degree at most $d$ in the given embedding lies on a hypersurface
of degree at most $d$ not containing $Y$. Indeed project linearly
to $\PP^3$ by a general system finite on the threefold. The image
of the surface has degree no greater than its degree. We can
raise the hypersurface degree to $d$ by multiplying by linear forms.

In the projective space of degree-$d$ equations over the spread,
consider the sections $g$ not identically zero on the fiber of
$Y$. On $Y\setminus E$ take the common zeros of $g$ and all its
successive derivatives by tangent fields up to order $d H^3$.
This is an algebraic condition using finitely many local generators,
independent of the choice of frame and generators. Indeed, on
an affine chart of the parameter space trivialize
the line of the universal section and take all words in the
generators of lengths from zero to $dH^3$. A change of frame
or generators expresses each new word applied to the section
as a linear combination of old words of no greater length.
These ideals therefore glue, also over the parameter space.
The condition that the zero set have dimension at least two
is constructible by the fiber dimension theorem.
Every additional invariant prime of the given degree bound supplies
such a section because its ideal is preserved. Conversely in
characteristic zero a two-dimensional component of this zero set
has invariant closure. At its generic point $g$ has multiplicity
$m\le d H^3$, and a transverse tangent field applied $m$ times
would give a nonzero value by the product rule. This contradicts
the definition of the zero set. Since $E$ contains every invariant
prime in characteristic zero, the image of the constructible
condition misses the generic point of the arithmetic base. This
proves the lemma.
\end{proof}

\subsection{Intersection numbers after reduction}\label{V:sub:intersection-numbers-after-reduction}

For a model of $\PP^3$ obtained by smooth blowups one can use the
hyperplane class and the total transforms of the exceptional
primes as coordinates for divisor classes in all the fibers. Indeed
one can spread out the tower with geometrically connected smooth
centers. Thus in the projective space case all the comparisons in the
next lemma follow from the blowup formula and constancy of intersection
numbers. The lemma permits us to use the same argument when the
Picard number can jump.

\begin{lemma}[Numerical classes in specialization]\leavevmode\label{V:lem:spec}
Let $Y$ be a smooth projective complex threefold, $H$ a very ample
divisor and $L_i$ integral divisors giving a basis of
$N^1(Y)_{\QQ}$. Spread these data as above. For a divisor $T$ in
a geometric closed fiber $Y_p$ define $[T]_0\in N^1(Y)_\RR$ by
\begin{equation}\label{V:eq:projclass}
                [T]_0\cdot H L_i=T\cdot H_p (L_i)_p
                              \qquad\text{for all }i .
\end{equation}
For any finite list of fixed curves $C$, or products of two fixed
divisors, after spreading the list and shrinking the base one has
\[
                         [T]_0\cdot C=T\cdot C_p
\]
for every $T$, with curve degrees calculated on normalizations.
The same comparison holds for a finite tower of smooth blowups.
In particular $[\pi_p^*T]_0=\pi^*[T]_0$ for any such $\pi:Y'\to Y$,
using \eqref{V:eq:projclass} on the two models with their own choices.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{V:proof:lem:spec}
The defining matrix is invertible by Hodge index. A rational
numerical relation among curves on $Y$ is a relation in rational
cohomology. Indeed the class in $H^4(Y,\QQ)$ of such a combination
is of type $(2,2)$. By hard Lefschetz it is $c_1(H)$ times a
rational $(1,1)$ class, hence a divisor class times $c_1(H)$
by the Lefschetz theorem on $(1,1)$ classes
\cite[pp.~2, 4]{Deligne}. Testing against all divisors proves
the assertion by the same invertible matrix. In particular the
functional on $H^2$ given by any fixed curve is a rational linear
combination of the tests $H L_i$.

For clarity, spread out smooth projective normalizations of the
fixed curves with their maps to $Y$. Fix an auxiliary prime $\ell$
and invert it on the base. On the locally constant $\ell$-adic
cohomology of degree two, twisted by one, the tests just used
are morphisms to the constant sheaf $\QQ_\ell$. For a curve use
pullback to the smooth curve and trace, and for divisors use cup
product with their two first Chern classes and trace. This follows
from smooth proper base change and the functoriality of pullback,
Chern classes and the trace map. For the mixed-characteristic base apply
\cite[Exp.~XVI, Corollaire~2.2]{SGA4} to the smooth
proper families, using the locally constant constructible
sheaves $\ZZ/\ell^n$ with the indicated Tate twists. Their
orders are invertible on the base. Take the compatible
pullback and cup-product maps at each level and pass to the inverse
limit and then to rational coefficients. For the comparison
on the complex fiber use \cite[Theorem~21.1 and \S\S22--23]{Milne}.
Explicitly, the top cohomology with its dimension twist is a
rank-one local system on each smooth proper family with
geometrically connected fibers used here. A fixed relative ample
line gives a generator by its top power. Dividing this power by
its constant fiber degree gives the element of trace one. This
also describes the compatibility of the numerical tests with
specialization. More explicitly, if $[C]=\sum q_i[HL_i]$
in rational cohomology on the complex fiber, then the map
\[
    \alpha\longmapsto
    \operatorname{Tr}_{\widetilde C}(\alpha|_{\widetilde C})
      -\sum_i q_i\operatorname{Tr}_{Y}
             \bigl(\alpha\,c_1(H)c_1(L_i)\bigr)
\]
of rational $\ell$-adic local systems vanishes at that geometric
point by comparison. Here $\widetilde C$ is the chosen smooth
model with its map to $Y$. A morphism of local systems on a
connected base is determined by one geometric stalk. Consequently
the map vanishes on the entire cohomology group of every
geometric closed fiber. Evaluating on $c_1(T)$ proves the
assertion, including for a divisor that exists
only in the closed fiber. All identities of numbers here are
rational. Real linear combinations of a finite list may then
be taken by ordinary linearity.

For the pullback assertion use tests on $Y'$ composed with pullback
on $H^2(Y)$. On the complex fiber these are the tests given by
the corresponding pushed-forward curve classes on $Y$, by
projection. The same argument with morphisms of local systems
applies. This proves the lemma.
\end{proof}

We shall use this convention also after enlarging the field of
definition. When taking a sequence or a limit only fixed tests
are transported. For example, if $G^2\equiv\sum b_a D_a$ on the
complex threefold with $G$ a fixed real divisor, then in all good
reductions
\[
                   G_p^2 T=\sum b_a (D_a)_p\cdot T .
\]
Indeed both sides can be evaluated using $[T]_0$. Here $G_p$
means the real combination with the same coefficients of the
specializations of fixed divisors. We suppress these subscripts
when the fiber is clear. We will never need an identity comparing
the square of a varying $T$ with the square of $[T]_0$.

\subsection{The primes through the boundary}\label{V:sub:primes-through-boundary}

Blow up the weak traces once each, in succession using strict
transforms. On the resulting model, still denoted $Y$, use the
primitive form and $s_p$ of that model. Apply Lemma~\ref{III:lem:mixed}
there as well. We keep all subscripts for the strict boundaries.
Let $\mathcal P_p$ consist of the prime components $W_p$
of $\Div(s_p)$ satisfying both conditions
\[
 W_p\ne (E_i)_p\quad\text{for every }i,\qquad
                   p\nmid\ord_{W_p}(s_p).
\] Fix a very ample $H$ on $Y$.

\begin{proposition}[The curvature primes through the boundary]\leavevmode\label{V:prop:limiting}
Each $D_a$ has its own compact side on $Y$. On an open of the
arithmetic base the following assertions hold.
\begin{enumerate}
\item For each external weak $S$, exactly one prime in
$\mathcal P_p$ meets its boundary. It contains that boundary,
is smooth there and has multiplicity one.
\item For $W_p\in\mathcal P_p$ meeting the boundary of $S$,
\begin{equation}\label{V:eq:cutdegree}
          W_p\cdot D_a=N_S\cdot D_a=(Q_S b)_a
                             \qquad(D_a\subset S).
\end{equation}
The intersection matrix of these curves on $W_p$ is $Q_S$.
A single $W_p$ may contain several boundaries.
\item Each $W_p\in\mathcal P_p$ is invariant. The degrees
$H^2 W_p$ tend uniformly to infinity, in the sense that any
fixed lower bound holds on some nonempty open for all such
primes.
\end{enumerate}
\end{proposition}

\begin{proof}\leavevmode\phantomsection\label{V:proof:prop:limiting}
The additional blowups preserve the model conditions by the same monomial
calculation as in Lemma~\ref{III:lem:separate}. On $S$ each center is Cartier,
so $S$ itself and its boundary are unchanged intrinsically. The new strong
coordinate has the old exponent. For example, at a node take $x=0$ weak and $u=0$,
$v=0$ strong. In the charts containing the strict graph,
the substitutions are $x=ux'$ and $x'=vx''$.
The graph is then $x''=0$ and its two cuts are the exceptional
divisors $u=0$ and $v=0$. In the complementary first chart
$u=xu'$ the strict weak sheet is absent and the new
coordinate $x$ has the former exponent of $u$. All remaining
sheets in that chart are compact. The complementary chart
of the second blowup has the same property. With one strong
coordinate only the first computation is needed. Thus no
further external sheet is introduced. This calculation uses
formal coordinates for the invariant graph. The blowup
centers themselves are algebraic curves. Thus the weak traces on the final model are
still the indicated curves. The construction is compatible with reduction.
The separated model conditions hold again. In characteristic
zero every nonweak external boundary still has negative
definite matrix by Lemma~\ref{III:lem:converge} and
Proposition~\ref{V:prop:nonweak}, since the threefold dichotomy
is birationally invariant. In particular the use of
Lemma~\ref{III:lem:mixed} on this new model is justified.

Write $n_i$ for the order of $s_p$ on $E_i$ on the new model.
At the exceptional component of a weak trace of multiplicity $k_a$
we have
\begin{equation}\label{V:eq:exceptionalorder}
                              n_{i(a)}=k_a+1 .
\end{equation}
Indeed before the blowup $s_p$ has order $k_a+2$ in the transverse
ideal at a general point of that trace by Lemma~\ref{V:lem:jet}.
To pass from the maximal ideal to the ideal of the trace,
work successively modulo its powers. In each degree below $k_a+2$
the class in the corresponding symmetric power of the conormal
vanishes in every fiber along the smooth open stratum by the
maximal ideal calculation. It therefore vanishes there. In degree
$k_a+2$ the displayed monomial in the transverse parameters is
nonzero. In using Lemma~\ref{V:lem:jet} we may require the two
transverse parameters to vanish on the axis, a condition on the
jets of elements of its ideal. The pullback of a primitive defining form acquires
order one on the exceptional component, by substituting $x=tx'$
in the normal form at a general point. This fixed-order calculation
persists on the spread. By \eqref{V:eq:pdeg} the order of the new
$s_p$ is thus congruent to $k_a+2-1$ modulo $p$. To see this,
use the same rational tangent derivation on the two models,
with nonzero curvature. Dividing out the exceptional equation
changes the order by $-1$, and changing the $\tau_p$ factor
changes it by a multiple of $p$. By Lemma~\ref{V:lem:jet} on the
new model the new order lies between zero and $k_a+2<p$. This
proves \eqref{V:eq:exceptionalorder}. The other blowups do not
affect the generic point in this calculation.

At each point of $\mathcal D$ remove the compact factors from
$s_p$. At a node, for example, the initial monomial is
$c x\,u^{k_a+1}v^{k_b+1}$ in the parameters of the new model.
We have already computed the exact divisorial orders in $u$
and $v$, so division leaves the term $c x$. By \eqref{V:eq:pjet} and \eqref{V:eq:exceptionalorder} the
remaining equation has nonzero linear term in the weak coordinate,
also at a node. Thus locally there is a single smooth branch,
of multiplicity one and transverse to the compact sides. It
contains the trace, since the residual equation vanishes at
every geometric point of it. The intersections of the residual
prime divisors with a given boundary form a finite closed cover
of that boundary. They are pairwise disjoint there, since
the residual equation is a parameter at every point. Connectedness
leaves exactly one nonempty member. Its multiplicity is one,
so it belongs to $\mathcal P_p$. This proves (i).

For (ii), $D_a$ is cut out near itself by its own compact
side, and the crossings are transverse both on $W_p$ and on $S$.
Thus the self-intersection on either surface is $E_{i(a)}\cdot D_a$,
giving the same matrix. Conversely $W_p$ cuts out $D_a$ on
that side near the curve, so
$W_p\cdot D_a=(D_a^2)_{E_{i(a)}}=N_S\cdot D_a$.
All degrees on the fixed strata persist under reduction.
Use \textup{(\ref{III:eq:indices})} to obtain \eqref{V:eq:cutdegree}.

Part (iii) uses one direction of the divisor criterion of
Mendson and Pereira \cite[Proposition~4.13]{MP}.
Write $s_p=u t^m$ near a general point of the prime,
with $u$ a unit and $t$ an equation. The coefficient of the possible
pole of order $m+1$ in \eqref{V:eq:pclosed} gives
$m\,\dd t\wedge\omega=0$ modulo $t$. As $p\nmid m$, this says
the prime is invariant. Lemma~\ref{V:lem:unbounded} gives the degree
assertion.
\end{proof}

\section{Construction of a movable limit}\label{V:sec:face}
\currentsection{Construction of a movable limit}

\subsection{The hypotheses on the formal surface}\label{V:sub:hypotheses-formal-surface}
Fix any external weak $S$ on the model of
Proposition~\ref{V:prop:limiting}. For clarity we check the
weighted hypotheses of \S\ref{IV:sec:face}
before taking a limit.
\begin{enumerate}
\item The ambient threefold is smooth and projective. The
connected boundary is nodal with smooth components. By
Lemma~\ref{III:lem:graph} its two finite strip expansions at a node
give compatible analytic neighborhoods of every finite order.
The graph is a smooth embedded formal surface. It cannot
converge along the entire boundary by
Proposition~\ref{V:prop:nonweak}. As in the beginning of
\S\ref{IV:sec:face}, convergence on the
smooth part would give exponential bounds on a circle and
then at the node by the maximum principle. In particular a
smooth point of divergence exists.
\item The exceptional sides in the preceding calculation are
distinct. Near $D$ each cuts precisely its own $D_a$ with
multiplicity one. The equations of the sides and the graph
are part of a regular formal parameter system.
\item For $K=K_S$ we have $k_a>0$ integral and $Q_S k=0$.
The polar primitive in Lemma~\ref{III:lem:indices} trivializes
$\OO_{K}(K)$, hence also $\OO_D(K)$ including its gluing.
The other normal line has $N_S\cdot K=b^{\mathsf t}Q_S k=0$.
\item A formal function of divisor $K$ on this surface
would give a dominating family by Lemma~\ref{III:lem:function},
contrary to the standing assumption.
\end{enumerate}
These checks apply to each separate boundary. The cycle $K$
is nonnegative on all effective divisors. Indeed restrict a
local equation to $S$, where it remains nonzero by algebraic
density. After removal of the generic orders along the axes,
the residual divisor has nonnegative degree on each axis.
The removed part has degree zero on $K$.

Throughout the rest of this part the pullback of a numerical
curve class by a smooth blowup model is the transpose of
pushforward on divisors. In particular $\pi^*K$ remains
nonnegative on effective divisors. The estimate of
Theorem~\ref{IV:thm:weakgrowth} applies on each such model to
integral divisors $L_m$ with
$\|[L_m]/m-B\|\le\epsilon_m\to0$ and $B\cdot\pi^*K=0$.
It gives $h^0(L_m)=o(m^2(1+m\epsilon_m))$. Through
Lemma~\ref{IV:lem:oneray} this gives uniqueness up to scale
among nonzero movable classes of degree zero there.
We next prove existence and identify the normalization.
No limit class was supplied by that lemma.

\subsection{The class of the primes in the limit}\label{V:sub:class-primes-limit}

For $W_p\in\mathcal P_p$ put $d_p=H^2 W_p$ with the fixed very
ample $H$ of \sect{V:sec:primes}. We use the term \emph{limit} in
the following sense. In each nonempty open of the arithmetic base
take the closure in the real numerical space of the set of classes
\[
                             \frac{[W_p]_0}{d_p}
\]
from geometric closed fibers there, allowing all choices of the
prime. This definition discards any phenomena confined to
a fixed proper closed subset of the base. A limit is a point common to all these closed sets.
We use the same convention for tuples of classes on a fixed
tower of smooth blowups, using strict transforms on all models
and the same denominator $d_p$ from $Y$.

\begin{theorem}[Existence and uniqueness of the normalized limit]\leavevmode\label{V:thm:oneP}
The normalized classes have a unique limit $P$, movable with
$PH^2=1$ and $P\cdot D_a=0$ for every weak trace. On each
smooth blowup model $\pi:Y'\to Y$ the strict transforms have
a unique limit $P'$. It is the only movable class pushing forward
to $P$, and
\begin{equation}\label{V:eq:movA}
            F_\pi=\pi^*P-P'\ge0\quad\text{is exceptional}.
\end{equation}
The image on $Y$ of every prime in $F_\pi$ misses every weak
boundary. For each neighborhood of any of these limits the
corresponding normalized classes lie in that neighborhood
on a nonempty open, uniformly over the primes on that fixed tower.
\end{theorem}

\begin{proof}\leavevmode\phantomsection\label{V:proof:thm:oneP}
\emph{Compactness.}
Work on any fixed finite tower. Choose finitely many integral ample
divisors on each model whose squares span the real numerical
curve space, possible by Hodge index and polarization. Their
pairings with divisors are coordinates in the sense that they
determine the numerical class. We can use them on all the
corresponding reductions by Lemma~\ref{V:lem:spec}. On $Y$ the
normalized pairings are bounded since a fixed multiple of $H$
dominates each chosen divisor in the ample cone. The same argument
bounds the normalized degree of the total transform on each
higher model, now by linearity of pullback in Lemma~\ref{V:lem:spec}.
Both the strict transform and the difference of total and strict
transforms are effective. Thus all normalized pairings on that
model are bounded, as are the normalized coefficients of the
differences on the fixed exceptional primes. Here all data for
the tower, including the exceptional primes, are spread after
enlargement and shrinking of the base.

After restriction to one good open all these sets lie in a
fixed compact box. Intersecting finitely many prescribed opens
still leaves a nonempty open. The closed sets in the definition
therefore have nonempty
intersection by compactness and irreducibility of the base,
since $\mathcal P_p$ is nonempty by
Proposition~\ref{V:prop:limiting}. Any given limiting tuple lifts
to a limiting tuple on each extended tower. Indeed impose also
that the old coordinates be arbitrarily close to the prescribed
ones. The image of any nonempty open of the enlarged base contains
an open of the old base, and a closed point there lifts to a
closed point with the same geometric data after extension of the
residue field. Thus these conditions still have the finite
intersection property. In this argument the list of primes on
the original fiber is unchanged by extending algebraically closed
residue fields. It is defined by the saturated curvature on
that fiber, with the reductions of the fixed compact sheets
removed. The spreading rings may always be enlarged inside
$\CC$, so the maps of bases used here are dominant and of
finite type. By Lemma~\ref{V:lem:spec} the difference
between a pullback entry and a strict transform entry is an
effective exceptional class. More precisely, on each model the fixed
exceptional prime classes are linearly independent, and the
normalized differences are sums of these classes with bounded
nonnegative coefficients. Thus the differences and their
coefficients have the stated interpretation even at the
limit. This proves \eqref{V:eq:movA} for every such tuple.

In particular a triple of entries $P,P',P''$ on
$Y\leftarrow Y'\xleftarrow{\mu}Y''$ satisfies
$\mu^*P'-P''\ge0$ with support exceptional over $Y'$.
To see the sign, take the total transform by $\mu_p$ of the
\emph{strict} transform on $Y'_p$ before passing to the limit.
Subtract the next strict transform and divide by the original
$d_p$. This gives nonnegative coefficients on the exceptional
primes of $\mu$ itself. This relative assertion is needed when
applying the movability criterion starting at $Y'$.

\emph{Movability and uniqueness.}
Let $P'$ be an entry on $Y'$. Its pairing with $ZU$ is nonnegative
for every effective divisor $Z$ and ample $U$ on $Y'$. Spread
out the tests and observe that $Z$ cannot contain the strict
transform on a suitable open. Indeed its image downstairs has
bounded degree, whereas $d_p$ tends uniformly to infinity.
Continuity gives the same inequality for nef $U$.
Also $P'$ is pseudoeffective. For every further blowup model
$\mu$ the pullback of $P'$ pairs nonnegatively with ample
squares, by lifting the tuple and adding the effective exceptional
difference. Apply Lemma~\ref{IV:lem:squaretest}. Thus Lemma~\ref{IV:lem:movlimit}
applies starting at every level of the tower.

On $Y$ the pairings $W_p\cdot D_a$ are bounded by
Proposition~\ref{V:prop:limiting}, giving $P\cdot D_a=0$ for
every limit. Indeed a prime missing the boundary has intersection
zero, and a prime meeting it has the fixed degrees
\eqref{V:eq:cutdegree}. All such limits have $P H^2=1$. By
Lemma~\ref{IV:lem:oneray} they coincide. The same lemma with the
numerical pullback of $K$ gives uniqueness among movable lifts
on every model, since a movable
lift pairs with $\pi^*K$ by its pushforward and that pushforward
already fixes the scale. If some neighborhood of the limit failed the
uniform assertion, restricting to tuples outside that
neighborhood would again give a limit by compactness, a
contradiction.

\emph{Exceptional components.}
Consider any exceptional valuation contributing
to $F_\pi$. The orders of $W_p$ along this valuation must be unbounded.
If its center on $Y$ meets any boundary in question, those orders
are bounded, since $W_p$ is either absent there or smooth along that
boundary. To verify the bound for a fixed divisor $F$ over a smooth
point of $W_p$, pull back a regular volume form in parameters starting
with an equation of $W_p$. If that equation has order $m$ at $F$, the
pullback vanishes there to order at least $m-1$, by differentiating it.
The relative canonical divisor of the fixed modification has bounded
coefficients in the spread. Use a neighborhood of any smooth point on
the center, since the generic point then lies in the same open. This
also works if one checks smoothness of $W_p$ at a point where the
center itself is singular.

Thus every component of $F_\pi$ has image disjoint from the
weak boundaries, as asserted. In using this argument for a
fixed center meeting a boundary, one can spread a point of
their intersection too. Properness then keeps the intersection
nonempty on the chosen open of the enlarged base.
\end{proof}

\section{An orthogonality constraint}\label{V:sec:orth}
\currentsection{An orthogonality constraint}

Start on the model of Theorem~\ref{V:thm:oneP}. For this section
we may also replace it by any smooth blowup model isomorphic
near all the weak boundaries, using the strict transforms of the
primes in $\mathcal P_p$, the unique movable lift of $P$ and
the pullback of $A$. These changes preserve
\eqref{V:eq:weakBB} by the projection formula, since the numerical
pullbacks of the boundary curves are their unchanged classes.
On this model we keep the notation $Y,P,A,W_p$. In particular
the $W_p$ used here always come from the original curvature
divisor. All numerical tests in positive characteristic use
Lemma~\ref{V:lem:spec}.
For an external weak $S$ put $B_S=\sum_a b_aD_a$ as a real cycle,
so $B_S\cdot D_a$ computed on $S$ is $N_S\cdot D_a$. We prove
\begin{theorem}[Orthogonality to the movable class]\leavevmode\label{V:thm:orth}
Suppose a real divisor class $G$ and real numbers $\lambda_S,c_S$
satisfy
\begin{align}
            G^2&\equiv\sum_S(\lambda_S^2 B_S+c_S K_S),
            &G\cdot D_a&=\lambda_S N_S\cdot D_a
                         \quad(D_a\subset S) . \label{V:eq:adaptedG}
\end{align}
Then $P G\equiv0$. In particular
\begin{equation}\label{V:eq:orthA}
                           P A\equiv0.
\end{equation}
\end{theorem}
Here and in this section we assume there is at least one external
weak $S$. The numbers on the separate components of its boundary
are important in \eqref{V:eq:adaptedG}. We cannot replace an arbitrary
combination of those components by a multiple of $K_S$.

\subsection{The two modifications of a boundary}\label{V:sub:modifications-boundary}
We spell out the input from Lemma~\ref{IV:lem:weightedblow}.
Fix $S$ and set $K=K_S$. For this construction write
$\widehat Z_S=B_S+t_S K$ with all coefficients $z_a$
positive rational. Such a choice exists since the rational
system $Qz=Qb$ has integral right side and all its solutions
differ by a real multiple of the positive kernel vector $k$.
This auxiliary cycle is different in purpose from the
primitive null cycle of \sect{V:sec:short}. Choose $r>0$
clearing the denominators. Use the ideal given formally by
\begin{equation}\label{V:eq:weightedideal}
                  (x^r,\ \prod_a u_a^{rz_a}),
\end{equation}
where $x$ is the graph equation and $u_a$ is an equation
of its ambient compact cut. The ideal contains a power of
the boundary ideal and is algebraic by finite descent and
GAGA, as proved in \S\ref{IV:sec:blowups}.
Denote its exceptional divisor on a principalization $\mu$,
divided by $r$, by $F_{\widehat Z_S}$. Use the same construction
for $\widehat Z_S+lK$ and let
$J_l=F_{\widehat Z_S+lK}-F_{\widehat Z_S}\ge0$.
Since $Qz=Qb$ and $G\cdot D_a=\lambda_S N_S\cdot D_a$,
the cited lemma gives, with $D_0=\mu^*G-\lambda_S F_{\widehat Z_S}$,
\begin{equation}\label{V:eq:weightedblow}
   D_0^2\equiv\mu^*(G^2-\lambda_S^2[\widehat Z_S]),\qquad
     D_0 J_l\equiv0,\qquad J_l^2\equiv-l\mu^*K .
\end{equation}
These identities also hold for $\lambda_S=0$ and for negative
$\lambda_S$. The coefficient $l^{-1/2}$ used below makes the
last square independent of $l$, while the corresponding local
order grows like $\sqrt l$.

Here and in \sect{V:sec:exits} a common principalization can
be taken by a sequence of smooth blowups over the union of
the zero sets. Apply principalization in characteristic zero
\cite[Theorem~1.0.1]{Wlod} to the product of the ideals. The
centers in the resolution of the marked ideal of order one
lie over its zero set. Each factor becomes invertible, since
locally the product of the other factors divided by a generator
of the product is its inverse as a fractional ideal. Thus the
resulting model maps to every individual blowup and is unchanged
off the indicated curves.

\subsection{Adding the movable direction}\label{V:sub:adding-movable-direction}

\begin{proof}[Proof of Theorem~\ref{V:thm:orth}]\leavevmode\phantomsection\label{V:proof:thm:orth}
Fix an external weak $S_*$. In each good reduction take the
prime $W_p$ through the boundary of $S_*$ and denote by
$\mathcal S_p$ the set of sheets whose weak boundaries it contains.
Resolve $W_p$ by a smooth projective surface $T_p$, preserving
the smooth locus near these curves. Indeed one can normalize
and use point blowups followed by normalization over the singular
points of the normal surface, by Lipman's theorem
\cite[Theorem~54.14.5, Tag~0BGP]{Stacks}. These surfaces are excellent,
projective over a perfect algebraically closed field. Their
normalizations are finite, and the regular models are smooth. By Proposition~\ref{V:prop:limiting}
every other weak boundary is missed. On $T_p$ consider the class
\[
               G_p'=G|_{T_p}-\sum_{S\in\mathcal S_p}\lambda_S B_S .
\]
Here $G|_{T_p}$ denotes pullback and the $B_S$ on $T_p$ use
the boundary curves themselves. On every such boundary the
intersection matrix on $T_p$ is $Q_S$. Hence $G_p'$ is
perpendicular to every boundary curve. Also \eqref{V:eq:adaptedG}
and \eqref{V:eq:cutdegree} give
\[
 \begin{aligned}
       G^2 W_p&=\sum_{S\in\mathcal S_p}
                   (\lambda_S^2 b+c_S k)^{\mathsf t} Q_S b
             =\sum_{S\in\mathcal S_p}\lambda_S^2 b^{\mathsf t}Q_S b,\\
       (G_p')^2&=0 .
 \end{aligned}
\]
We used $Q_S k=0$ in the first line, and canceled the squares
of the boundary terms in the second. On $T_p$ the effective
cycle $K_{S_*}$ has positive ample degree and square zero.
Choose an ample divisor $H_T$ there. Subtract from $G_p'$ the
multiple $(G_p'H_T)/(K_{S_*}H_T)$ of $K_{S_*}$. The difference
still has square zero and is now perpendicular to $H_T$.
By the algebraic Hodge index theorem on this smooth projective
surface it is numerically zero. This calculation is entirely
in the closed fiber. It gives
\begin{equation}\label{V:eq:exactprime}
       G|_{T_p}\equiv\sum_{S\in\mathcal S_p}\lambda_S B_S+u_p K_{S_*}
                    \qquad(u_p\in\RR).
\end{equation}
Push forward, divide by the original degree $d_p$ and pass to
the limit of Theorem~\ref{V:thm:oneP}. In the fixed real space
of numerical curve classes, the first sum divided by $d_p$
tends to zero. Here the pushforward is tested only with fixed divisor
classes, by Lemma~\ref{V:lem:spec}. We need no estimate on
$u_p$ itself. The line spanned by $K_{S_*}$ is closed, so
$PG$ is a multiple of $K_{S_*}$.
This holds for every $S_*$.

For a further model $\pi$ over the present $Y$, put
$F_\pi=\pi^*P-P'$ as before. We also have
\begin{equation}\label{V:eq:perpF}
                        \pi^*G\cdot F_\pi\equiv0 .
\end{equation}
Indeed the normalized orders of these same $W_p$ at each
component of $F_\pi$ tend to its positive coefficient by
Theorem~\ref{V:thm:oneP} and independence of exceptional classes.
Here $F_\pi$ is the difference relative to the present model.
Indeed the total transform of the \emph{strict} transform on
this model differs from its next strict transform by those
orders, and both normalized classes converge on the joint
tower. The center is disjoint from the boundaries by the same
relative canonical divisor bound as in
Theorem~\ref{V:thm:oneP}, since the present model has not changed
near the boundaries. If it is a curve
$C$, its reductions are therefore contained in $W_p$ on an
open. Take a curve of $T_p$ mapping onto it. The right hand side
of \eqref{V:eq:exactprime} has zero intersection with this curve,
so $G\cdot C=0$ by projection and constancy of the fixed
degrees. If the center is a point, $\pi^*G$ already restricts
numerically trivially to the component. This proves \eqref{V:eq:perpF}.

Suppose $PG\ne0$. All the $K_S$ are then positive multiples of a
single cycle class $K=K_{S_*}$, by positivity against ample divisors.
Replace $G$ and all $\lambda_S$ simultaneously by their negatives
if necessary so $PG=uK$ with $u>0$. Take the first ideal above at
all weak boundaries, with fixed choices of $t_S$, and at $S_*$ take
also the second ideal with parameter $l$. On a smooth common
principalization $\mu_l:X_l\to Y$, isomorphic away from the
boundaries, put
\[
              G_l=\mu_l^*G-\sum_S\lambda_S F_{\widehat Z_S}
                                  -l^{-1/2}J_l .
\]
The different boundaries are disjoint. By Lemma~\ref{IV:lem:weightedblow}
there is a fixed $c\in\RR$ with
\[
       G_l^2\equiv\mu_l^*\left(\sum_S(c_S-\lambda_S^2t_S)K_S-K\right)
                   \equiv c\mu_l^*K.
\]
For any further sequence of blowups $\nu:X'\to X_l$ write
$\pi=\mu_l\nu$ and use $P'$ of Theorem~\ref{V:thm:oneP}. Then
\begin{equation}\label{V:eq:crossG}
                  P'\cdot\nu^*G_l\equiv u\pi^*K .
\end{equation}
In fact the exceptional difference $F_\pi$ contributes zero by
\eqref{V:eq:perpF} and disjointness of its centers from the boundaries.
The pullback of $P$ has zero mixed intersection with the correction
divisors since it has degree zero on each $D_a$.

Here is the reason for proving \eqref{V:eq:crossG} on
\emph{every} higher model. Pseudoeffectivity will follow
from tests with ample squares after arbitrary blowups.
We use the movable lift at each level to prove those tests
with one coefficient $v$.

Choose a fixed $v>0$ with $c+2uv>0$ so large that $(G+vP)H^2>0$
for a fixed ample $H$ on $Y$. On $X'$ the class
$\nu^*G_l+vP'$ has strictly positive square against every ample
divisor. This follows from \eqref{V:eq:crossG}, nonnegative intersection
of $\pi^*K$ with effective divisors and $(P')^2$ with ample divisors.
For the latter, approximate $P'$ by positive multiples of
movable systems and intersect two general members, which have
no common prime component. The former is strictly positive on ample divisors as a nonzero linear
functional nonnegative on an open cone. Write
$D'=\nu^*G_l+vP'$. For any ample $H'$ the inequality
$(D')^2H'>0$ rules out $D'(H')^2=0$ by Hodge index.
The sign is constant on the connected ample cone. At its
boundary or in its interior we have
$D'(\pi^*H)^2=(G+vP)H^2>0$ by projection. Approximating
$\pi^*H$ by ample classes fixes the positive sign throughout.
Since $\pi^*P-P'$ is effective, the same positivity
against ample squares holds for the pullback of $G_l+v\mu_l^*P$.
Thus
\[
                         G_l+v\mu_l^*P\ \text{is pseudoeffective}
\]
by Lemma~\ref{IV:lem:squaretest}. Crucially $v$ is independent
of the choice of $l$ and of the higher model.

Push down a positive current to the fixed class $G+vP$ as in
Lemma~\ref{IV:lem:pushmetric}. Its pullback differs from the positive
current upstairs by the indicated exceptional corrections, now
allowing signed coefficients. At a smooth point of $D_a$ on $S_*$
substitute $|t|=\exp(-\rho)$ and
$|x|\le\exp(-L_l\rho)$ with $L_l>z_a+l k_a$. The logarithms of
the two ideal norms divided by $r$ are respectively
$-z_a\rho+O(1)$ and $-(z_a+l k_a)\rho+O(1)$, since their second
generators dominate there. Holomorphic approximations of the formal
graph may be used to higher order than either ideal requires. On
the resolution the ideal norms differ from the absolute values of
their local generators by bounded factors on compact sets. It follows
that the weight downstairs is bounded above in the patch by
\[
                -(\lambda_{S_*} z_a+\sqrt l\, k_a)\rho+O_l(1).
\]
Choose real divisors representing $G$ and $P$ once on the
present model. All the resulting positive currents can be
written as metrics on this same real combination of lines,
by the argument before Lemma~\ref{IV:lem:pushmetric}.
We have $G\cdot K=\lambda_{S_*} N_{S_*}\cdot K=0$ and
$P\cdot K=0$, so this is impossible by
Proposition~\ref{IV:prop:ordersweak}. Its bound is for the fixed
class $G+vP$, uniformly in the metric, the slope $L_l$ and
the sufficiently high truncation of the graph. The additive
constant here may depend on $l$. First let $\rho$ tend to
infinity for that $l$, then let $l$ increase.
This proves the theorem, with
\eqref{V:eq:orthA} following from Lemma~\ref{III:lem:mixed}.
\end{proof}

We now return to the original model of
Proposition~\ref{V:prop:limiting}.

\begin{corollary}[Excluding a closed block with a weak trace]\leavevmode\label{V:cor:block}
There is no connected set of compact sheets carrying a weak trace
such that all ordinary neighbors are included, there are no ordinary
traces in the set, all saddle-node axes on it are strong on the
selected side, and the ordinary ratios admit compatible positive
weights.
\end{corollary}
\begin{proof}\leavevmode\phantomsection\label{V:proof:cor:block}
The sum $R$ of the sheets with these weights restricts numerically
to zero on each by \textup{(\ref{III:eq:self})}, hence is nef. It has degree zero
on every irregular cycle of an external weak sheet. In fact any
compact side has this property by restriction to the formal surface.
Lemma~\ref{IV:lem:oneray} implies $R$ is proportional to $P$.
The correction has no support on this ordinary component, and
the trace terms in $L|_{E_i}$ include the specified trace.
Thus $AR$ is a nonzero effective numerical curve class, contradicting
\eqref{V:eq:orthA}.
\end{proof}

\section{Orders of the divisor of the curvature}\label{V:sec:arith}
\currentsection{Orders of the divisor of the curvature}

We now use the full divisor of $s_p$ in \eqref{V:eq:pdeg}. Throughout,
\emph{on an open} means after restricting the arithmetic base to
a nonempty open set. Estimates $o(p)$ mean that for each positive
tolerance the estimate with that tolerance holds on an open,
which may depend on the tolerance.

\subsection{Primes other than the compact sheets}\label{V:sub:primes-other-than-compact-sheets}

Every compact invariant prime $E_i$ divides $s_p$, by the other
direction of \cite[Proposition~4.13]{MP}. Indeed, every tangent
derivation preserves its ideal, so its $p$-th iterate does also.
Use saturation in \eqref{V:eq:pdeg}. Write
\begin{equation}\label{V:eq:fulldiv}
             \Div(s_p)=\sum_i n_i E_i+W+pV,\qquad \ell_i=n_i-1 ,
\end{equation}
where $W,V$ are effective with no compact components, and the
multiplicities in $W$ are less than $p$. Thus $W$ is the
sum of the new prime divisors with the least nonnegative
residues of their multiplicities. We use $W_p$ for one
such prime and $W$ for the whole sum in the given fiber. Here a compact component
means the reduction of one of the fixed $E_i$. The prime components of $W$ are exactly the members
of $\mathcal P_p$ of Proposition~\ref{V:prop:limiting}.

\begin{lemma}[Sublinear order on a perpendicular sheet]\leavevmode\label{V:lem:small}
For a compact sheet with $P E_i\equiv0$, and a fixed ample
divisor $H$, one has $W E_i H=o(p)$.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{V:proof:lem:small}
First $H^2 W=O(p)$ by \eqref{V:eq:pdeg}. A fixed ample twist makes
$T_{\HH}$ generated by global sections uniformly on the spread,
giving a lower bound on $M_p H^2$. More explicitly, for
a fixed twist $aH$ some section has nonzero image in
$M_p+aH$ since the quotient is generically nonzero. Thus
$M_p H^2\ge -aH^3$, so $\Div(s_p)H^2\le NH^2+paH^3$.

By Theorem~\ref{V:thm:oneP} and Lemma~\ref{V:lem:spec} the numbers
\[
                  \frac{W_p E_i H}{H^2 W_p},
                        \qquad W_p\in\mathcal P_p ,
\]
tend uniformly to zero on shrinking the base. In fact, with
$H_0$ the original very ample divisor, division of numerator
and denominator by $H_0^2W_p$ gives limits $PE_iH=0$
and $PH^2>0$, respectively. The latter follows by comparing
$H$ with a small positive multiple of $H_0$ against the
nonzero movable class $P$. Summing with
the multiplicities in $W$ proves the claim.
\end{proof}

\subsection{The equation at an ordinary corner}\label{V:sub:equation-ordinary-corner}

\begin{lemma}[The order congruence at an ordinary corner]\leavevmode\label{V:lem:cornerorder}
On an ordinary compact corner $C_{ij}$ set
$m_i=\ord_{C_{ij}}(W|_{E_i})$, and similarly for $m_j$. In the
residue field one has
\begin{equation}\label{V:eq:cornerorder}
                 -m_i=r_{ij}m_j=\ell_j-r_{ij}\ell_i .
\end{equation}
If the ratio is rational and $P E_i=P E_j=0$, then on an open
$m_i=m_j=0$ and $\ell_j=r_{ij}\ell_i$ modulo $p$.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{V:proof:lem:cornerorder}
Use coordinates $u,v$ cutting out the two sheets and a third
parameter along the curve. The logarithmic coefficients of
$\omega/(uv)$ in the first two coordinates have ratio $1:r$ on
the corner, with $r=r_{ij}$. Choose the tangent generator $Z$
obtained from these two coefficients, normalized to give
$r u\partial_u-v\partial_v$ in the transverse linear part and
zero in the third coordinate. Thus $Z$ vanishes along the curve.
From closedness of $\omega/s_p$,
\[
                  \mathcal L_Z\omega
                             =\frac{Z(s_p)}{s_p}\,\omega .
\]
The multiplier restricts to $r-1$ along the curve by the transverse
linear part of $\omega$, which is a unit times
$v\,\dd u+r u\,\dd v$. The first sum in \eqref{V:eq:fulldiv}
contributes $r n_i-n_j$, and $pV$ contributes zero.
The multiplier is regular, since the left side is regular and
the coefficients of the primitive form have no common prime
factor. Hence the same holds for the logarithmic derivative
of a local equation of $W$, after the other terms have been
subtracted. Restrict this derivative to each sheet. The equation restricts generically to a unit times
$v^{m_i}$ on the first and $u^{m_j}$ on the second. The unit
factors give zero on the axis. This proves \eqref{V:eq:cornerorder}.

When $r=a/b$ with $a,b$ positive integers, both $m_i,m_j$ are
$o(p)$ by Lemma~\ref{V:lem:small}. Indeed $m_i(C_{ij}\cdot H)\le W E_i H$ by
effectivity, and likewise on the other side. Thus $b m_i+a m_j$ is a
nonnegative integer smaller than $p$ on an open and divisible by
$p$. This proves the assertion.
\end{proof}

\subsection{Three values of the multiplicity}\label{V:sub:three-values-multiplicity}

\begin{lemma}[Three multiplicity rules]\leavevmode\label{V:lem:ends}
On the model of Proposition~\ref{V:prop:limiting} one has the
following rules.
\begin{enumerate}
\item The compact side $i=i(a)$ of an external weak trace $D_a$
belongs to $I_0$ and $\ell_i=k_a$ on an open.
\item If $i\in I_1$, then $\ell_i=0$ on an open.
\item For each $i\in I_2$ separately there is a dense set of
reductions with $\ell_i=0$.
\end{enumerate}
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{V:proof:lem:ends}
For (i), in the blowup of the trace the new component is strong,
with exponent that of the original strong side. The two
monomial charts show that its ordinary neighbors are strong coordinates with ratios of positive integral
exponents, also over nodes. At the nodes the second blowup has
the same description. Thus it belongs to $I_0$. Now use \eqref{V:eq:exceptionalorder}.

For (ii) use \eqref{V:eq:pjet} at a general point of a weak axis
on $E_i$. The initial monomial has exponent one in the compact
weak equation and $E_i$ divides $s_p$, so $n_i=1$.

For (iii), choose an irrational corner with ratio $r$ on $E_i$.
Such a ratio occurs on a compact corner, because an ordinary
trace belongs to an external surface without a weak axis and
its matrix is negative definite. Its ordinary ratios are
rational by Corollary~\ref{III:cor:weakall}.
At reductions where $r^p\ne r$, take the field of
Lemma~\ref{V:lem:cornerorder}. The value of $\Psi(Z)/(uv)$ on the
corner is a unit times $r^p-r$, by the action of the iterate on
the conormals of the two compact sheets. This gives $n_i=1$.
Indeed, if $Z(u)=a u$, then
$Z^{m+1}(u)/u=Z(Z^m(u)/u)+a Z^m(u)/u$. The first term vanishes
on the axis because $Z$ does. Induction gives
$Z^p(u)/u=r^p$ on the axis, and the analogous value for $v$
is $-1$.

For any one $r\notin\QQ$ the required reductions occur in every
nonempty open. In characteristic zero specialize the finitely
generated base to a number field keeping $r$ irrational. For
algebraic $r$ this is automatic, and for transcendental $r$ the
image in the affine line contains an open set, so one can first
specialize it to an algebraic irrational. In a finite Galois closure
choose an automorphism moving this number and take primes with
that Frobenius by Chebotarev's theorem \cite[Theorem~28.9]{Cheb},
choosing a prime above each rational prime to specify the conjugate.
Omit primes of bad reduction and divisors of the nonzero difference.
The specialization in characteristic zero may be taken inside
any prescribed open. Its coordinates and all the inverses
used to specify the open lie in the ring of integers of a
number field with finitely many primes inverted. Thus these
Frobenius choices really do give closed points of that open.
This proves (iii).
Only one irrational ratio is specified at a time. No simultaneous
Frobenius condition on different exits is being asserted.
\end{proof}

\begin{lemma}[Avoidance at irrational corners]\leavevmode\label{V:lem:irrmiss}
Let $C$ be an irrational corner with only fully ordinary triples.
For any sequence of blowups supported over $C$ the movable lift
of $P$ is its pullback. Also $P\cdot C=0$.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{V:proof:lem:irrmiss}
Choose the reductions for this ratio as in (iii). Every third
sheet through the corner is compact, since the two trace ratios
at a triple with an external sheet would be rational. We use
the entire curve in this argument. Away from the triples both
logarithmic coefficients along $C$ are units with constant ratio
$r$, and at a triple this is true after also dividing by the
third equation. These are conditions on regular sections on
the indicated strata. The common nonvanishing and the equalities
spread on one open by constructibility, since the list of strata
is finite. At a triple
divide the primitive form by all three compact equations and
use the first two logarithmic coefficients as before. Their ratio
is still $r$, and the field with zero third component again gives
a unit for the curvature divided by the three equations. Thus
after removing the compact components the divisor misses the
whole corner. In particular every selected prime of
Proposition~\ref{V:prop:limiting} misses it. On a fixed higher
tower spread the center as well. A nonzero limiting coefficient
over $C$ would bound the corresponding normalized order away
from zero on a nonempty open, by Theorem~\ref{V:thm:oneP}.
The dense set just constructed meets that open, and there the
order is zero. The same argument applied to the pairing with
$C$ gives $P\cdot C=0$. It follows also that on a tower with
other centers no component of $F_\pi$ can have center contained
in $C$. This last assertion can be applied separately to the
finitely many components of one exceptional divisor.
\end{proof}

\section{The ordinary components adjacent to a weak trace}\label{V:sec:transport}
\currentsection{The ordinary components adjacent to a weak trace}

We continue to assume failure of the dichotomy on $X$ and use the
model of Theorem~\ref{V:thm:oneP}. In particular each compact surface
containing a weak trace contains just one such trace. We use the
partition $I_0,I_1,I_2$ of \S\ref{III:sec:weak} and follow only ordinary
corners in the induced graph on $I_0$. We retain multiple edges.

\begin{theorem}[Transport to the ordinary neighbors]\leavevmode\label{V:thm:transfer}
Fix one external weak sheet $S$ and denote its traces by $D_a$.
By Lemma~\ref{V:lem:ends}, each compact side $i(a)$ of a $D_a$
belongs to $I_0$. All these sides lie in one connected component
$J$ of the graph by \textup{(\ref{III:eq:oneweak})} and connectedness of
the boundary. There is a rational
divisor
\[
                          R_S=\sum_{i\in J}w_i E_i,\qquad w_i>0 ,
\]
with the following properties. Put $w_i=0$ off $J$. For
a single real number $q_S$ one has
\begin{align}
  R_S|_{E_i}&\equiv-\sum_{a:i(a)=i}D_a
                                     &&(i\in I_0),\label{V:eq:trI0}\\
  w_{i(a)}+b_a&=q_S k_a              &&(D_a\subset S), \label{V:eq:shiftK}\\
  -R_S^2&\equiv\sum_a w_{i(a)}D_a, && P R_S\equiv0.\label{V:eq:transferR}
\end{align}
In particular $P E_i\equiv0$ for every $i\in J$.
\end{theorem}

The proof has two parts. To force a numerical equality of
divisors on a surface, we first impose just one equation by
intersecting with a fixed ample class. To recover the missing
equations we vary the coefficients holomorphically. On one
vertical line in the parameter strip the sum of the Hermitian
squares cancels edge by edge. Equality in the Hodge index
theorem then supplies the missing \emph{linear} equations.
They continue to $s=0$, where the coefficients are those of
an ambient divisor.

\subsection{A parameter in the intersection matrix}\label{V:sub:parameter-intersection-matrix}
Write $B_i=\sum_{a:i(a)=i}D_a$ on each compact sheet. For
$s\in\CC$ and variables $w_i$ supported on $J$ consider
\[
 \begin{split}
  V_i(s)&=w_i E_i|_{E_i}
          +\sum_{\text{ordinary }ij,\ j\in J} r_{ij}^{s}w_j C_{ij},\\
  B_i(s)&=\sum_{a:i(a)=i} k_a^{-s}D_a,\qquad
  U_i(s)=V_i(s)+B_i(s).
 \end{split}
\]
Use the real logarithm to raise positive rationals to complex
powers. An ordinary trace anywhere on $J$ would give a positive
correction weight there, hence at every vertex of $J$ by
Lemma~\ref{III:lem:weights}(i). This is excluded at $i(a)$ by
Lemma~\ref{III:lem:mixed}. Thus there is no ordinary trace on $J$.

\begin{lemma}[Solving the parameter-dependent system]\leavevmode\label{V:lem:interp}
For a fixed integral ample $H$ the equations
\[
                         U_i(s)H=0\qquad(i\in J)
\]
have a unique solution for $-1<\Rea s<1$, holomorphic there.
At $s=0$ it is rational and strictly positive throughout $J$.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{V:proof:lem:interp}
Consider one connected component. Put $d_i=-E_i^2H$ and let $M_s$
have off-diagonal entries $\sum r_{ij}^s C_{ij}H$ within the
component, with zero diagonal. By \textup{(\ref{III:eq:self})} the $d_i$ are the
row sums at $s=1$ including ordinary exits. They are positive. In
fact the only exception could be an isolated vertex without exits,
excluded by Corollary~\ref{V:cor:block}. Write $D=\operatorname{diag}(d_i)$.
The spectral radius of $D^{-1}M_1$ is at most one, strictly less
than one if there is an exit, by irreducibility and the row sums.
The radius is the same at $-1$ by transposition and similarity.

For completeness let $x^\pm$ be positive Perron vectors at the two
ends and put $\theta=(1+\Rea s)/2$. The zero matrix in dimension
one can be treated directly. For $x_i=(x_i^+)^\theta(x_i^-)^{1-\theta}$
H\"older's inequality, term by term over incident edges, bounds
$D^{-1}M_{\Rea s}x$ by the common radius times $x$.
If the radius is one and equality holds in every row, then
\[
               r_{ij}x_j^+/x_i^+
                   = r_{ij}^{-1}x_j^-/x_i^-
\]
on every edge. Thus $\sqrt{x_i^-/x_i^+}$ give compatible positive
weights. There are no exits in this case, contrary to
Corollary~\ref{V:cor:block}. A strict inequality in some row suffices
by irreducibility. The spectral radius in the open strip is therefore
strictly less than one, using entrywise domination for complex $s$.
This proves invertibility of $D-M_s$ and holomorphic dependence.
Its inverse at zero is strictly positive by the geometric series
and connectedness. The right side is nonnegative and nonzero in
each component. Rationality follows on taking $H$ integral.
\end{proof}

\subsection{A Hermitian identity}\label{V:sub:hermitian-identity}

\begin{lemma}[The Hermitian balance formula]\leavevmode\label{V:lem:transbalance}
For $\Rea s=-1/2$ and arbitrary complex $w_i$ supported on $J$ one has
\[
                    \sum_i U_i(s)\,\overline{U_i(s)}=0.
\]
The sum includes all compact sheets. Here the product on
each surface is extended bilinearly to complex classes, and
we conjugate only the displayed second factor.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{V:proof:lem:transbalance}
On an ordinary edge with at least one end in $J$,
\[
                  U_i(s)\cdot C_{ij}=r_{ij}^s U_j(s)\cdot C_{ji}.
\]
Indeed, writing $C=C_{ij}$, the two endpoint terms on the left
are $w_i E_i\cdot C+r_{ij}^s w_j E_j\cdot C$. Here the degree
of $C$ on itself on $E_i$ is $E_j\cdot C$, since the other
components of $E_i\cap E_j$ are disjoint from $C$. Interchanging
$i,j$ and multiplying by $r_{ij}^s$ gives the same expression.
Other variables occur only at ordinary triples
and match by multiplication of ratios. A contribution from a weak
trace gives $k_a^{-s}$ and $k_b^{-s}$ on the two sides of a node,
where $r_{ij}=k_b/k_a$. The same matching holds for the $V_i$ alone. In particular no
third variable has been lost at a mixed triple. If the ordinary
edge joins two strong coordinates, the third sheet is weak and
cannot belong to $J$. The only possible contribution from that
sheet is the stated boundary term. An ordinary edge joining two
weak coordinates has neither end in $J$.

Expand the first term of $V_i$ by \textup{(\ref{III:eq:self})}. The only nonzero
coefficients are on ordinary corners with at least one end in $J$.
In $\sum_i V_i\overline{U_i}$ the paired coefficient of
$\overline{U_j}\cdot C_{ji}$ is
\[
        (r^s w_j-rw_i) r^{\bar s}+r^{-s}w_i-w_j/r=0
                    \qquad(r=r_{ij}).
\]
This shows the sum is zero, likewise with $\overline{V_i}$ in place
of $\overline{U_i}$. Finally
\[
   \sum_i B_i(s)\overline{B_i(s)}
       =\sum_a k_a\deg_{D_a} N_S=0
\]
since the self-intersection on the strong sheet is this normal
degree. Expansion proves the identity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{V:thm:transfer}]\leavevmode\phantomsection\label{V:proof:thm:transfer}
Use the solution of Lemma~\ref{V:lem:interp}. Every summand of
Lemma~\ref{V:lem:transbalance} is nonpositive. For $I_0$ this follows
by Hodge index applied to the real and imaginary parts, since
$U_i$ vanishes off $J$ in this set. On $I_1$ the curves used in
$U_i$ miss the irregular divisor $K_i$. This follows from the triple
rules of \S\ref{III:sec:weak}, since an ordinary corner from $I_0$ cannot
meet $K_i$, and a strong and a weak axis on one sheet cannot meet.
On $I_2$ the curves used are disjoint from all irrational corners,
since an ordinary contribution from $I_0$ would propagate irrationality
by the triple rule, and the strong contribution forces rationality.
Thus they are perpendicular to both parts of a nontrivial numerical
relation from \S\ref{III:sec:weak}. Each part has nonnegative square.
These orthogonalities give the assertion by Hodge index.

Consequently each summand is zero. On $I_0$ this gives $U_i\equiv0$.
On $I_1$ it gives proportionality to $K_i$. On $I_2$ it gives
membership in the complexification of the radical of the form on
the orthogonal space to the chosen effective part of the relation.
This radical is zero or spanned by the chosen part. All these are
fixed complex linear conditions on the $U_i$. Project each
$U_i(s)$ to the quotient by the indicated linear space. The
coordinates of this projection are holomorphic and vanish on
the entire line $\Rea s=-1/2$ in the open strip. They vanish
identically, in particular at $s=0$. The identity theorem applies because the vertical line has
limit points inside the strip. The Hermitian identity was
used on that line only.

Take the resulting weights at zero. On $I_0$, two compact sheets of
this type meet only at ordinary corners, so $V_i(0)=R_S|_{E_i}$.
This proves \eqref{V:eq:trI0}. Every external weak trace, including those on
other external sheets, has its compact side in $I_0$.
Thus \eqref{V:eq:trI0} and disjointness of distinct traces on
each fixed compact side give
\[
 R_S\cdot D_a=-\deg_{D_a}N_S,\qquad
 R_S\cdot D'=0
\]
for each $D_a$ on $S$ and every weak trace $D'$ from a
different external sheet.
Restricting $R_S$ to $S$ gives $\sum w_{i(a)}D_a$. The kernel
description of $Q_S$ proves \eqref{V:eq:shiftK}.

Equation \eqref{V:eq:trI0} gives the assertion about $R_S^2$.
Finally, $R_S^2\equiv B_S-q_S K_S$ by \eqref{V:eq:shiftK}.
Apply Theorem~\ref{V:thm:orth} with $\lambda_S=-1$ and the other
$\lambda$'s zero. This gives $P R_S\equiv0$. All the $P E_i$ have
nonnegative degree on every ample class by movability. Strict
positivity of the weights gives the last assertion.
\end{proof}

\section{The adjacent surfaces}\label{V:sec:exits}
\currentsection{The adjacent surfaces}

Keep one external weak $S$ and the connected component $J$ of
Theorem~\ref{V:thm:transfer}. An \emph{exit} will mean
a compact surface outside $J$ joined to it by an ordinary edge.
All exits belong to $I_1\cup I_2$. We prove
\begin{theorem}[Orthogonality on every exit]\leavevmode\label{V:thm:exit}
For every exit $i$, $P E_i\equiv0$.
\end{theorem}
Here is the plan of the proof. On each exit we know a nef
class $U_i$ of square zero. Its positive intersections specify
which exits must be treated together. For one such connected
set $\mathcal B$ we seek an effective $R$ with strictly
positive coefficients on $\mathcal B$. Theorem~\ref{V:thm:orth}
will force $PR\equiv0$ if, on a suitable modification, the
corrected square is a multiple of $K_S$ and all the external
weak degrees vanish. We construct the coefficients in two
steps, using the ordinary corners first and then the weak
axes. Lemma~\ref{V:lem:ambienttransfer} identifies the resulting
sum of the $U_i$ with a multiple of $K_S$. We finally remove
the extra terms on irrational corners and on certain weak
axes by a single ideal. All its centers are away from the
external weak boundaries.

\subsection{Classes on the exits}\label{V:sub:classes-exits}
Retain the solution of Lemma~\ref{V:lem:interp}. On a surface
$i\notin J$ set
\[
                    U_i=\sum_{\text{ordinary }ij,\ j\in J}
                                           w_j C_{ij}.
\]
This is $U_i(0)$ in that calculation. It is nonzero exactly on
the exits. On each exit it is effective, nef and of square zero.
For $i\in I_1$ it is a positive multiple of $K_i$. For $i\in I_2$
it is proportional to either effective part of a relation in
\S\ref{III:sec:weak}, by equality in the index argument. Since these
parts have no common components, they are nef.

On an exit $i$ call an ordinary corner $C_{ih}$ horizontal if
$U_i\cdot C_{ih}>0$. This is just terminology for positive
intersection. On $I_1$ it is equivalent to $K_i\cdot C_{ih}>0$.

\begin{lemma}[Horizontal edges and rationality]\leavevmode\label{V:lem:horizontal}
A horizontal edge joins two exits of the same type, is rational,
and satisfies $U_i\cdot C_{ih}=U_h\cdot C_{hi}$. For each connected
component $\mathcal B$ of the exits joined by the horizontal
edges there are positive rational numbers $g_i$ with
\begin{equation}\label{V:eq:ghoriz}
                         g_h=r_{ih} g_i
                         \quad\text{on these edges}.
\end{equation}
An isolated exit is allowed.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{V:proof:lem:horizontal}
An edge to $J$ has degree zero by matching with the numerically
trivial $U_j(0)$ there. Otherwise a positive intersection comes
from a triple with a third vertex $j\in J$. The ratios from $j$
are rational. Thus $h$ is another exit and $r_{ih}$ is rational.
In fact, on this edge,
\[
                     U_i(s)\cdot C_{ih}
                           =r_{ih}^s U_h(s)\cdot C_{hi}
\]
by the ratio product at each such triple. At $s=0$ the two
positive degrees agree. If either end lies in $I_1$, its
irregular divisor has positive degree on this edge, since it
is proportional to the corresponding $U$. By
\textup{(\ref{III:eq:Kcompare})} the opposite end then lies
in $I_1$ as well. Otherwise both exits lie in $I_2$.

The proof of Theorem~\ref{V:thm:transfer} gives
$U_i(s)\equiv u_i(s)U_i$ with $u_i$ holomorphic and $u_i(0)=1$.
Thus $u_i(s)=r_{ih}^s u_h(s)$ on a horizontal edge. For every
circuit the product of the ratios raised to $s$ is identically
one near zero. The product is therefore one. Propagate a
positive rational value along paths to obtain \eqref{V:eq:ghoriz}.
\end{proof}

\begin{lemma}[The irrational blocks on an exit]\leavevmode\label{V:lem:irrblock}
On an exit $i$ every irrational corner misses $K_i$ and is
perpendicular to $U_i$. Each connected component of the union of
irrational corners on $E_i$ has a negative semidefinite intersection
matrix with one-dimensional kernel generated by a strictly positive
rational vector. The associated cycle is numerically proportional
to $U_i$. Consequently an ordinary rational edge meeting such a
component is horizontal.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{V:proof:lem:irrblock}
The orthogonality follows from the support of $U_i$ and the ratio
product at triples. If $i\in I_1$ use $K_i\parallel U_i$ to get
disjointness also from $K_i$. The matrix is negative semidefinite
by Hodge index. First intersect \textup{(\ref{III:eq:self})}
with each curve of this connected component. All intersection
numbers are integers, and the weak terms miss these curves.
On the rational span in $\CC/\QQ$ of the finitely many ratios
choose a rational linear functional nonzero on each irrational
one. Such choices exist since finitely many proper hyperplanes
cannot cover a vector space over $\QQ$. Apply it to the scalar
identities. Rational terms disappear and irrational curves in
other components do not meet the test curves. Thus the vector
of values on this block is in the kernel. The null cycle argument of
Lemma~\ref{III:lem:semineg} gives the positive generator. Its class
is proportional to $U_i$ by Hodge index. This proves the last
assertion as well.
\end{proof}

We can and do separate the two ends of any irrational corner both
of whose ends are exits, by blowing up the corner. Along it all
triples are fully ordinary, since a triple with two weak
sheets would meet $K_i$ and one with two strong sheets would
have rational ratio. There are no external sheets at these triples. The operation
is disjoint from all $I_0$ surfaces, by the ratio product, and
from every external weak boundary. The new component is of type
$I_2$, since its ratio on a former end is $1+r_{ih}$. It is
disjoint from $J$. The two ends retain their types, as do third
sheets (their existing corners persist). No new pair of exits is
joined by an irrational edge. These statements follow in the
ordinary monomial charts of Lemma~\ref{III:lem:separate}. Thus finitely
many operations suffice. The preceding arguments apply on the
resulting model, with the same $J$ and the same exits. To get the
result downstairs one can use Lemma~\ref{V:lem:irrmiss} at each
step and projection. More explicitly, on each new model the
weak boundaries and the graph jets there are unchanged. The new
foliation still satisfies the hypotheses of the argument of
\sects{V:sec:primes}{V:sec:arith}. Recomputing its curvature gives
a movable limit of degree zero on $K_S$. By
Lemma~\ref{IV:lem:oneray} this is the same ray as the movable lift
of the old limit, which is the pullback by
Lemma~\ref{V:lem:irrmiss} for the corner just blown up. Thus one
can repeat the argument for the next corner without requiring
one reduction to work for several irrational ratios. If
$\widetilde P\,\widetilde E_i\equiv0$ on the last model,
push forward at each step using $\widetilde P$ proportional
to the pullback of $P$ and the projection formula. This gives
$PE_i\equiv0$ on the model where the orders $\ell_i$ were
originally defined.
From now on the opposite end of any
irrational corner on an exit is outside the set of exits.

\subsection{The ordinary part of a test divisor}\label{V:sub:ordinary-part-test-divisor}
Fix $\mathcal B$ as in Lemma~\ref{V:lem:horizontal}. Call a connected
component of the ordinary graph on $I_0$ closed if it has no
ordinary neighbors outside it, no ordinary trace and admits
compatible positive weights. On all other components the inverse
of Lemma~\ref{V:lem:interp} exists, by exactly the same proof
including the ordinary traces in the row sums. In particular,
at $s=0$ the solution for a nonnegative, nonzero right hand side
is strictly positive throughout a component.

\begin{lemma}[The ordinary part of a test divisor]\leavevmode\label{V:lem:ordtest}
There are nonnegative rational $t_i$, equal to $g_i$ on
$\mathcal B$, zero on the other vertices of $I_1\cup I_2$, and
positive on $I_0$ precisely on the components meeting $\mathcal B$
along an ordinary corner, with the following properties. Set
\[
        V_i=\sum_{\text{rational ordinary }ij}
                                  (t_j-r_{ij}t_i) C_{ij}.
\]
Here and below external coefficients $t_j$ are zero. Then
\begin{enumerate}
\item $V_i\equiv0$ on $I_0$, $V_i$ is proportional to $K_i$ on
$I_1$, and to $U_i$ on $\mathcal B$.
\item On $I_2$, $V_i$ is perpendicular to every strong axis.
\item On $I_1$ the sum $\sum_{C_{ij}\ {\rm weak\ on}\ i} t_j C_{ij}$
is proportional to $K_i$.
\end{enumerate}
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{V:proof:lem:ordtest}
First put $t_i(s)=g_i^{1-s}$ on $\mathcal B$, zero on the other
vertices of $I_1\cup I_2$ and on closed components. Use
\[
       V_i(s)=\sum_{\text{rational ordinary }ij}
                  (r_{ij}^{s}t_j(s)-r_{ij}t_i(s)) C_{ij}
\]
and solve $V_i(s)H=0$ on the remaining $I_0$ for an integral ample
$H$. Components meeting $\mathcal B$ by ordinary edges have no
ordinary traces by Lemma~\ref{III:lem:mixed}. Only these components
receive a nonzero right hand side. Indeed a component meeting $\mathcal B$ in this way and
carrying an ordinary trace would have strictly positive
correction weights throughout, including at its ordinary
neighbor in $\mathcal B$, by Lemma~\ref{III:lem:weights}.
This is impossible since positive sheets belong to $I_0$.
The same argument excludes every ordinary trace on
$\mathcal B$ itself. On horizontal edges from $\mathcal B$ both
coefficients vanish by \eqref{V:eq:ghoriz}.

We verify the matching identity
\[
             V_i(s)\cdot C_{ij}=r_{ij}^s V_j(s)\cdot C_{ji}
\]
on every edge contributing a nonzero coefficient. On an end with
$t_i(s)\ne0$, expand by \textup{(\ref{III:eq:self})}. This gives
$t_i(s) E_i|_{E_i}+\sum r_{ij}^s t_j(s) C_{ij}$ up to terms
on weak and irrational axes. Such terms miss the edge under
consideration by Lemma~\ref{V:lem:irrblock} and the horizontal
condition. At the other end the same argument applies if its
variable is nonzero. Now compare the two endpoint terms by
restriction of ambient divisors. At a fully ordinary triple
a third variable contributes on both sides or neither,
since the two ratios to it differ by a rational factor. They
match by the ratio product. At a mixed triple the other two
incidences are both saddle-nodes, and neither contributes an
ordinary term.
This proves the identity.

Consequently $\sum_i V_i(s)\overline{V_i(s)}=0$ on
$\Rea s=-1/2$ by the pairing of Lemma~\ref{V:lem:transbalance}.
No unpaired term at an external edge remains, since every
ordinary trace has both endpoint variables zero. On
$I_0$ every summand is nonpositive by construction. On
$\mathcal B$ use perpendicularity to $U_i$, since all horizontal
terms cancel. On any other $I_1$ all terms miss $K_i$ by
\textup{(\ref{III:eq:Kcompare})} and the horizontal condition. On any other
$I_2$ they miss the irrational corners. Indeed a meeting there
would propagate irrationality to the opposite end with nonzero
variable, impossible on $I_0$, and forcing a horizontal edge
from $\mathcal B$ by Lemma~\ref{V:lem:irrblock}. Thus the Hodge
argument of Theorem~\ref{V:thm:transfer} works here as well.
Continuing to zero gives (i). On $I_2$ outside $\mathcal B$ it
also gives proportionality to an effective part of an irrational
relation, with the zero class allowed. For $i\in I_2\cap\mathcal B$
use (i) and the same description of $U_i$ at the start of
\S\ref{V:sub:classes-exits}. Such a part misses strong axes
by \textup{(\ref{III:eq:oneweak})}, proving (ii).

For (iii), take $C_{ij}$ weak on $i$, strong on $j$. If $j$ is
compact then $V_j\cdot C_{ji}=0$ by (i),(ii) and disjointness of
strong and weak axes. The weak and irrational terms in the
expansion of $t_j E_j|_{E_j}$ miss this axis. Any ordinary edge
on $j$ meeting it comes from a second strong sheet at a triple
with $i$ weak. Thus the intersection just calculated equals the
degree on $C_{ij}$ of $\sum_{\text{weak on }i}t_l C_{il}$.
The self term is $t_j E_j\cdot C_{ij}$ and the others are the
crossings just counted. If $j$ is external, its weight is zero
and any second strong sheet there has an ordinary trace and
coefficient zero. This gives degree zero on every component.
Hodge index proves (iii).
\end{proof}

\begin{lemma}[Transfer in numerical curve classes]\leavevmode\label{V:lem:ambienttransfer}
As a numerical curve class on the threefold,
\begin{equation}\label{V:eq:ambienttransfer}
                  \sum_{i\in\mathcal B}g_i U_i
                         \equiv\sum_a t_{i(a)}D_a
                         \equiv e K_S\qquad (e>0) .
\end{equation}
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{V:proof:lem:ambienttransfer}
For $j\in J$, expand the zero class $V_j$ as
\[
        t_j E_j|_{E_j}+\sum_{l\in J} t_l C_{jl}
                 +\sum_{\substack{i\in\mathcal B\\
                                  \text{ordinary }ji}}g_i C_{ji}
                        \equiv0.
\]
Only ordinary contacts with $\mathcal B$ are included. Multiply
by $w_j$ and sum in the threefold. The first two terms give
$\sum_{l\in J} t_l R_S|_{E_l}$ by interchanging indices.
Use \eqref{V:eq:trI0} to get the first equality.
For the second, intersect $V_{i(a)}$ with $D_a$. The self term
is $t_{i(a)} E_{i(a)}\cdot D_a$, and all crossings come from
the other strong coordinates at the nodes of $S$. Thus the
vector $(t_{i(a)})$ is in the kernel of $Q_S$. It is strictly
positive since $\mathcal B$ meets $J$ by ordinary edges.
\end{proof}

\subsection{The contribution of the weak axes}\label{V:sub:contribution-weak-axes}

\begin{lemma}[Contributions from weak axes]\leavevmode\label{V:lem:weaktest}
If $\mathcal B\subset I_2$, use all zero values below. Otherwise
there are nonnegative rational $v_i$ supported on the nonclosed
components of $I_0$ meeting an axis weak on $\mathcal B$, and
strictly positive throughout these components, with the following
properties. Define on each compact or external sheet $j$
\[
     W_j=v_j E_j|_{E_j}
          +\sum_{\text{ordinary }ji} v_i C_{ji}
          +\sum_{\substack{i\in\mathcal B\\ C_{ij}\text{ weak on }i}}
                        g_i C_{ji} .
\]
Omit the self term on external sheets. Then $W_j$ is numerically
zero on nonclosed $I_0$, zero as a divisor on the external sheets,
proportional to $K_j$ on $I_1$, and perpendicular to every strong
axis on $I_2$.
\end{lemma}

\begin{proof}\leavevmode\phantomsection\label{V:proof:lem:weaktest}
Suppose $\mathcal B\subset I_1$. We impose no condition on
$W_j$ for $j$ in a closed component. Omit these sheets from
all sums of intersection numbers in this proof. For the
remaining sheets replace the last sum by
\[
          B_j(s)=\sum_{i\in\mathcal B,\ C_{ij}\text{ weak on }i}
                                 g_i k_{ij}^{-s} C_{ji}
\]
and put
\[
   V_j(s)=v_j(s)N_j+
           \sum_{\substack{\text{ordinary }jl\\
                         l\in I_0\ \text{nonclosed}}}
                            r_{jl}^s v_l(s) C_{jl}.
\]
Here $N_j$ denotes the normal line of $j$. Set $v_j(s)=0$
except on nonclosed $I_0$. In particular on an external sheet
the second term includes the reciprocal contributions of
ordinary traces. Every power in this formula has a positive
rational base. There is no ordinary edge from a retained vertex
to an omitted one.

We claim that $\sum B_j(s)\overline{B_j(s)}=0$ for $\Rea s=-1/2$.
For a fixed $i$ the weak curves retained form a union of whole
connected components of $\Supp K_i$. Indeed a crossing of weak
curves on $i$ joins the two strong sides by an ordinary edge. Thus
the part of $K_i$ retained has degree zero on every weak curve on
$i$. The self terms in the sum of squares are $g_i^2$ times the
degree of $E_i|_{E_i}$ on this retained cycle, summed over $i$.
Using \textup{(\ref{III:eq:self})} leaves only the crossings with horizontal
corners. These are triples with $i,h$ weak and $j$ strong, and
$h\in\mathcal B$. At such a triple the two self terms and two cross
terms contribute
\[
            -k_{ij}\left(g_i^2r_{ih}+g_h^2/r_{ih}-2g_i g_h\right)=0
\]
since the two orders are the same. Here $k_{hj}=k_{ij}$, so the two complex powers in a cross
term have product $k_{ij}$ after conjugation. The two real
coefficients satisfy $g_h=r_{ih}g_i$. This proves the claim.

For each edge used in expanding $V_j(s)$ we have the matching
identity of Lemma~\ref{V:lem:transbalance}, also for an ordinary
trace. Indeed on the external sheet the self variable is zero
and the self-intersection of a trace is the degree of the normal
line of the opposite sheet. A contribution of $B_j(s)$ on
an ordinary edge $jl$ comes from a triple with $i$ weak and
$j,l$ strong. Both strong sides are retained, and
\[
               g_i k_{ij}^{-s}=r_{jl}^s g_i k_{il}^{-s}.
\]
Thus both $V_j(s)$ and $W_j(s)=V_j(s)+B_j(s)$ match across
each edge in the pairing. The sums of $V_j\overline V_j$ and
$V_j\overline W_j$ are zero by the paired coefficient calculation.
Subtracting shows that $\sum_j V_j\overline B_j=0$. Its
conjugate vanishes as well. Together with the sum for the
$B_j$ this gives $\sum_j W_j(s)\overline{W_j(s)}=0$ on the
same line.
Solve $W_j(s)H=0$ on the nonclosed $I_0$ by
Lemma~\ref{V:lem:interp} with the row sums specified above. At zero
the inverse on each component is strictly positive. The right
side is nonnegative and is nonzero exactly on the components
meeting one of the retained weak axes in question. On $I_1$ the divisors are perpendicular to $K_j$.
Indeed an ordinary curve meeting $K_j$ would have opposite
end in $I_1$, while a curve in $B_j(s)$ is strong on $j$
and therefore disjoint from $\Supp K_j$.
On $I_2$ they are perpendicular to the irrational relations, since
strong axes and edges to $I_0$ miss irrational corners. As in
Lemma~\ref{V:lem:ordtest} equality in Hodge index there implies
perpendicularity to all strong axes.
On external sheets either the matrix is negative definite or the
contribution is zero, since an external weak sheet has no ordinary
or strong axis on it. Thus the sum of squares, zero on the
vertical line, is a sum of nonpositive real numbers there.
For each negative definite external matrix this forces all
coefficients to vanish individually. The equality cases of Hodge index and
continuation to zero give the result. In particular no weak axis
from $\mathcal B$ has external strong side, by nonnegativity at zero.
\end{proof}

\subsection{Restriction of the test divisor}\label{V:sub:restriction-test-divisor}
Set
\[
                         R=\sum_i(t_i+v_i)E_i
\]
using Lemmas~\ref{V:lem:ordtest} and~\ref{V:lem:weaktest}.
On each nonclosed component of $I_0$ its restriction is
$V_i+W_i\equiv0$, the sum of the ordinary and strong contributions.
This includes the compact sides of \emph{all} external weak
boundaries by Corollary~\ref{V:cor:block} and Lemma~\ref{V:lem:ends}.
In particular $R\cdot D_a=0$ on those boundaries.

For $i\in\mathcal B$ let $Z_i^0$ be the following real divisor.
Use all irrational corners with coefficient $-g_i\Rea(r_{ij})$,
and all weak axes on $i$ with opposite side in a closed component
with coefficient $g_i\Rea(c_{iC})$. We refer to the latter curves
as the omitted weak axes. The two sets are disjoint by
Lemma~\ref{V:lem:irrblock}.

\begin{lemma}[Restriction of the test divisor]\leavevmode\label{V:lem:weakrem}
On $E_i$ for $i\in\mathcal B$,
\begin{equation}\label{V:eq:closedrem}
                       R|_{E_i}-Z_i^0\equiv d_i^0 U_i
\end{equation}
for a real number $d_i^0$.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{V:proof:lem:weakrem}
On every irrational corner here the opposite surface is outside
the exits and does not belong to $I_0$, so its coefficient in
$R$ is zero. Thus the irrational terms in $Z_i^0$ give exactly
the corresponding contributions in \textup{(\ref{III:eq:self})}, taking real
parts. If $\mathcal B\subset I_2$, there are no other corrections,
and the assertion follows from Lemma~\ref{V:lem:ordtest} since
$v=0$.

Suppose $\mathcal B\subset I_1$. After removing the irrational
terms, $R|_{E_i}$ is the sum of $V_i$, $W_i$ and the real part of
\[
                  \sum_{C_{ij}\text{ weak on }i}
                              (g_i c_{iC}+t_j+v_j) C_{ij}.
\]
Here $W_i$ accounts for the incidences that are strong on
$i$ and have weak opposite side in $\mathcal B$, as well as
the ordinary terms involving $v$. The first two divisors and
the $t_j$ sum are proportional to
$K_i$ by the two lemmas. Every strong side opposite these weak
axes is compact by Lemma~\ref{V:lem:weaktest}.
For $C_{ij}$ with strong side $j$ not on a closed component
intersect $W_j$ with $C_{ji}$. This gives zero. The part from
$v$ is the degree on $C_{ij}$ of the divisor with coefficients
$v_l$ on the weak axes of $i$, by the count in
Lemma~\ref{V:lem:ordtest}. The remaining part is
\[
              g_i E_i\cdot C_{ij}+\sum_h g_h\,\#(C_{ij}\cap C_{ih})
\]
where the sum is over triples with $i,h$ weak, $j$ strong.
At every such triple $K_i\cdot C_{ih}>0$, since it counts
the intersection with $C_{ij}$ with positive weight. Thus
$C_{ih}$ is horizontal. Lemma~\ref{V:lem:horizontal} gives
$h\in\mathcal B$ and $g_h=r_{ih}g_i$.
Expansion by \textup{(\ref{III:eq:self})} therefore leaves exactly the degree
on $C_{ij}$ of $\sum g_i c_{iC} C$ on the weak curves.
This proves that the sum with coefficients $g_i c_{iC}+v_j$
has degree zero on every retained component. Since the omitted
curves form a union of connected components of the weak divisor
and $v_j=0$ on the omitted sides, both the real and imaginary parts of the retained
sum have degree zero on its full support. Each therefore has
square zero and is perpendicular to $K_i$. Hodge index proves
\eqref{V:eq:closedrem}, using $K_i\parallel U_i$.
\end{proof}

\subsection{Correction along the omitted and irrational curves}\label{V:sub:correction-along-omitted-irrational-curves}

\begin{lemma}[Positive correction at omitted and irrational curves]\leavevmode\label{V:lem:exitweights}
There are divisors $Z_i$ on the indicated sets of curves with
strictly positive rational coefficients $z_{ij}$ and the following
properties.
\begin{enumerate}
\item At a triple where two sheets $i,h\in\mathcal B$ have
such a curve with $j$, one has $z_{ij}=z_{hj}$.
\item $R|_{E_i}-Z_i\equiv d U_i$ on $\mathcal B$ with a
common real $d$.
\end{enumerate}
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{V:proof:lem:exitweights}
First check agreement in (i) for $Z_i^0$. At a triple on an
irrational corner, the two sheets in $\mathcal B$ have rational
ratio by separation. Their common corner is horizontal by
Lemma~\ref{V:lem:irrblock}. Thus $g_i r_{ij}=g_h r_{hj}$.
At a triple on an omitted weak axis with a second sheet
$h\in\mathcal B$, the latter must be weak. Indeed a second
strong sheet would lie on the same closed component as $j$.
Here $k_{ij}=k_{hj}$ and $g_i c_{iC}=g_h c_{hC'}$.
In \textup{(\ref{III:eq:weakform})} the polar differentials in the strong
parameter are the same expression divided by $\lambda_i$ and
$\lambda_h$ respectively, and $g_h/g_i=\lambda_h/\lambda_i$.
The logarithm of the other weak coordinate does not affect
this residue.

Consider on each surface the equations
\begin{equation}\label{V:eq:exitdegree}
                Z_i\cdot C_{ij}=R\cdot C_{ij}
                      \qquad(C_{ij}\text{ in the indicated sets}).
\end{equation}
The $Z_i^0$ solve them by Lemma~\ref{V:lem:weakrem} and
perpendicularity to $U_i$. On any connected part on a fixed
surface the kernel of these equations has a strictly positive
generator, unique up to scale. For the weak part use the
multiplicities $k_{ij}$, and for the irrational part use
Lemma~\ref{V:lem:irrblock}. In either case the kernel cycle is
numerically proportional to $U_i$.

These shifts can be made while preserving (i). For the weak
part the multiplicities agree across a triple. For the
irrational part choose a single rational linear functional $f$
on $\CC/\QQ$ nonzero on every ratio under consideration.
Use the coefficients
\[
                           |f(g_i r_{ij})|.
\]
On each connected part before taking absolute values this is
a kernel vector by the proof of Lemma~\ref{V:lem:irrblock}.
All its entries there have the same sign, and the absolute
values agree across the triples by the equality just proved.
Thus one may add large positive shifts, giving a strictly
positive real solution of (i) and \eqref{V:eq:exitdegree}.
The coefficient matrix uses only intersection numbers and
equalities of coordinates. Its right hand side is rational
because $R$ is rational. Row reduction gives a rational
particular solution and a rational basis of the kernel.
Approximating the free parameters preserves all the strict
inequalities simultaneously. On each surface the difference
from the initial solution is a sum of kernel cycles, hence is
numerically proportional to $U_i$.

Finally, on a horizontal corner in $\mathcal B$ the degrees of
$Z_i$ and $Z_h$ agree. Each contributing triple occurs on both
sides with the same coefficient by (i) and the triple rules.
Compare the degrees of $R-Z_i$ and $R-Z_h$ on that corner,
using Lemma~\ref{V:lem:horizontal}. This gives the common $d$
in (ii).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{V:thm:exit}]\leavevmode\phantomsection\label{V:proof:thm:exit}
Choose an integer $r$ clearing the denominators of $R$ and the $z_{ij}$.
Near the curves of Lemma~\ref{V:lem:exitweights} use the ideal
\[
             \left(\prod_i x_i^{r g_i},\ \prod_j y_j^{r z_{ij}}\right)
\]
in local equations of the sheets in $\mathcal B$ and the opposite
sheets respectively, taking just the branches present. We check
that these monomials define an intrinsic ideal. At a triple on
an omitted weak axis a third sheet is either weak and in
$\mathcal B$ or strong on the same closed component as the first
strong sheet. At a triple on an irrational corner the third sheet
is either in $\mathcal B$ by horizontality if its ratio to $i$
is rational, or forms another irrational corner on $i$.
In the latter case it lies outside the exits and outside $I_0$.
Consequently the local sets of curves are exactly the pairwise
intersections between the two displayed groups. All sheets in
these coordinates are compact, the first monomial is a local
equation of $rR$, and the second is unambiguous by
Lemma~\ref{V:lem:exitweights}(i). Extend by the unit ideal off
the curves.

On a smooth principalization $\pi$ isomorphic outside these curves
let $F$ denote the exceptional divisor of the ideal divided by $r$.
If the set is empty take the identity and $F=0$. By the calculation
of Lemma~\ref{IV:lem:weightedblow},
\begin{align*}
                (\pi^*R-F)^2
      &\equiv\pi^*\Big(R^2-\sum_{i\in\mathcal B}g_i[Z_i]\Big)\\
      &\equiv d\,\pi^*\sum_{i\in\mathcal B}g_i U_i
                         \equiv d e\,\pi^* K_S .
\end{align*}
For the first equality the generic lengths are $r^2g_i z_{ij}$.
Over each reduced curve the two normal lines of the generators
have degrees $r R\cdot C_{ij}$ and $r Z_i\cdot C_{ij}$, equal
by \eqref{V:eq:exitdegree}. To see explicitly that the local
calculation applies, the two monomials have no common prime
factor and form a regular sequence. Their separate changes
by units give the two conormal summands even at a triple.
Over the reduced curve $C=C_{ij}$, the test on the ruled
surface in the blowup is therefore
\[
        \frac{2}{r}R\cdot C-\frac{1}{r}
                    (R\cdot C+Z_i\cdot C)=0 .
\]
Primes mapping to lower dimension give zero by projection.
Thus the square pairs to zero with each exceptional prime
as in that lemma. The second equality
uses the zero restrictions on the nonclosed $I_0$ and the fact
that $R$ has no other support outside $\mathcal B$. The last
one is Lemma~\ref{V:lem:ambienttransfer}.

All centers miss every external weak boundary. Indeed at a
point of such a boundary all compact sheets present are its
strong sides, in $I_0$, whereas each of the chosen curves lies
on a member of $\mathcal B$. Theorem~\ref{V:thm:orth}
therefore applies on this new model to $\pi^*R-F$ with all
$\lambda$'s zero, by its formulation for modifications away
from the boundaries. We get $P'(\pi^*R-F)\equiv0$.

Here $P'=\pi^*P$. For centers over irrational corners this follows
from Lemma~\ref{V:lem:irrmiss}, applied separately to each possible
center. If a closed component occurs, the sum of its sheets with
compatible positive weights restricts numerically to zero on each
by \textup{(\ref{III:eq:self})}, hence is nef. It has degree zero on $K_S$.
By Lemma~\ref{IV:lem:oneray} it is proportional to $P$, which is then
nef as well. Its pullbacks are movable and the uniqueness assertion
gives the equality on every modification.

Pushing down gives $P R\equiv0$. All terms $P E_i H$ for ample
$H$ are nonnegative and the coefficients of $R$ on $\mathcal B$
are strictly positive. Thus $P E_i=0$ on this component, proving
the theorem.
\end{proof}

\subsection{Returning to the orders of the curvature}\label{V:sub:returning-orders-curvature}

\begin{theorem}[The last contradiction on a weak sheet]\leavevmode\label{V:thm:noweak}
Under the standing assumption that the dichotomy fails on
$X$, no external weak separatrix exists.
\end{theorem}
\begin{proof}\leavevmode\phantomsection\label{V:proof:thm:noweak}
Suppose one exists. Choose $D_a$ on it. The compact side $i(a)$
is in $J$ and $\ell_{i(a)}=k_a>0$ by Lemma~\ref{V:lem:ends}.
On every ordinary edge inside $J$ or joining $J$ to an exit,
both compact surfaces have $P E_i=0$ by
Theorems~\ref{V:thm:transfer} and~\ref{V:thm:exit}. Their ratios
are rational. By Lemma~\ref{V:lem:cornerorder}, on an open we have
\[
                      \ell_j=r_{ij}\ell_i\pmod p
\]
simultaneously on all these edges. The graph on $J$ is connected.
Fix a spanning tree rooted at $i(a)$ and one incident edge
from $J$ to each exit. The value at every vertex so reached
is $k_a$ times the product of the positive rational ratios
on its chosen path, modulo $p$. Remove the finitely many
primes dividing any of the numerators or denominators, or
$k_a$. All these values are nonzero on the resulting open.
For each edge off the tree, the two path computations of
the same nonzero value show that the circuit product is one
modulo arbitrarily large primes. A fixed rational number
congruent to one for these primes equals one. These fundamental
circuits suffice, so $J$ has compatible positive weights.

The argument so far concerns only edges inside $J$ and
the first edges out of it. It has placed all their congruences
on one open without prescribing the Frobenius at any irrational
corner.

There must be an exit. Otherwise $J$ contradicts
Corollary~\ref{V:cor:block}, since there is no ordinary trace on
$J$ and every saddle-node on it is strong on the selected side.
Take just one exit. It is in $I_1$ or $I_2$, so
Lemma~\ref{V:lem:ends} gives reductions in this same open with
$\ell_i=0$ on the exit. In type $I_1$ intersect two
nonempty opens. In type $I_2$ use density for a single
irrational ratio. Either choice contradicts the nonzero
value on our chosen path.
\end{proof}

\section{Final passage to the projective theorems}\label{V:sec:end}
\currentsection{Final passage to the projective theorems}

\begin{proof}[Proof of Theorem~\ref{V:thm:projective}]\leavevmode\phantomsection\label{V:proof:thm:projective}
Suppose first $n=3$ and the two alternatives fail. A rational
first integral would give the first alternative, and a dominating
family of tangent curves would give one of the alternatives by
\S\ref{III:sec:higher}. Pass to a separated model as in
\S\ref{III:sec:model}. These exclusions persist under birational
modification, by the rational differential equations
\eqref{V:eq:TP} and dominance of the family.

Theorem~\ref{V:thm:three} now forces a divergent external
separatrix $S$. Indeed, a singular boundary matrix on any
convergent separatrix would give curves by
Proposition~\ref{V:prop:nonweak}, while negative definiteness
of all the matrices would give the dichotomy by
Proposition~\ref{III:prop:correction} and Theorem~\ref{III:thm:criterion}.
By Lemma~\ref{III:lem:converge} and Corollary~\ref{III:cor:weakall},
$S$ is weak on every axis and the irregular divisor $K_S$ is
a positive null cycle.

We are therefore in the situation of \sect{V:sec:primes}.
In the proof of Theorem~\ref{V:thm:oneP} the numerical
comparisons are immediate from the hyperplane and total
exceptional classes on each tower over $\PP^3$.
The resulting movable class $P$ satisfies $PA\equiv0$
by Theorem~\ref{V:thm:orth}. On the ordinary component $J$
containing the compact sides of the boundary of $S$, and
on all its exits, Theorems~\ref{V:thm:transfer} and
\ref{V:thm:exit} give $PE_i\equiv0$.
Thus on the relevant ordinary corners the orders satisfy
\[
              \ell_j=r_{ij}\ell_i\pmod p,\qquad
              \ell_{i(a)}=k_a\quad(D_a\subset S) .
\]
As proved in Theorem~\ref{V:thm:noweak}, the first relation
forces compatible weights around all circuits. A component
without exits is then excluded by $PA\equiv0$ and
Corollary~\ref{V:cor:block}. At any one exit the two displayed
relations force a nonzero value modulo $p$ on an open,
whereas Lemma~\ref{V:lem:ends} gives a zero value in some
reduction there. This contradiction proves the result
in dimension three.

For $n>3$ apply the three-dimensional result to the saturated
restriction on a very general linear three-plane. Use
Proposition~\ref{III:prop:reduce} and Corollary~\ref{III:cor:plane} to
conclude.

In particular, if there is no surface pullback on $\PP^n$,
Proposition~\ref{III:prop:invariant} gives an invariant algebraic
hypersurface. This proves the invariant-hypersurface
corollary, Corollary~\ref{V:cor:invariant}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{V:thm:all}]\leavevmode\phantomsection\label{V:proof:thm:all}
On any smooth projective threefold the geometric argument
applies unchanged. There is one distinction in the use of
positive characteristic. A prime $W_p$ through a weak
boundary may have a numerical class outside the span of
the specializations of the complex divisors. Use its class
$[W_p]_0$ from Lemma~\ref{V:lem:spec}
both on the separated model and on any fixed tower used in
Theorem~\ref{V:thm:oneP}. The restriction computation on a prime
of the curvature is made on its own resolved surface in the
closed fiber. Only its pairings with fixed curves and products
of fixed divisors enter the limit. Thus Theorem~\ref{V:thm:noweak}
again contradicts the existence of the divergent separatrix
forced by Theorem~\ref{V:thm:three}. For $n>3$ use
Proposition~\ref{III:prop:reduce} on very general complete intersection
threefolds.
\end{proof}

\partappendices
\section{A formal defining function without analytic linearization}\label{V:sec:formal}
\currentsection{A formal defining function without analytic linearization}

This appendix gives a second proof of the curve conclusion of
Proposition~\ref{V:prop:nonweak}. Its input from arithmetic is
the same. It gives an equation in the completion, which is
enough for Lemma~\ref{III:lem:function}. It does not pass from a
formal coordinate to a holomorphic one. We give the direct
proof with a harmonic correction of the boundary, to make
clear the smaller amount of local theory needed here. The
stronger growth results of Part~\ref{part:I} are unnecessary.

We first consider a reduced divisor. The next theorem belongs to the setting of Ueda's
neighborhood theory \cite{U83,U91}. For nodal curves, Koike \cite[Theorem~1.5]{Knodes}
constructs strictly plurisubharmonic functions in the finite-type case when the dual graph is
a tree and the first obstruction restricts nontrivially to every component. See also
\cite[Theorem~1.6]{Knodes} for a cycle with nonunitary normal line under additional
hypotheses, and \cite[Question~6.6]{Klin} for the more general problem for singular curves.

Here we need only a sequence of strictly pseudoconcave boundaries. We allow arbitrary dual
graphs and an obstruction that vanishes on every normalized component. The idea is to replace
each node by a cylinder of length comparable to $\rho$ and estimate the harmonic
representative of the obstruction on the resulting smooth surface. Its squared norm can tend
to zero. Lemma~\ref{V:lem:oblower} gives a lower bound of order $1/\rho$, sufficient to
determine the sign of the mean Levi form.

\begin{samepage}
\begin{theorem}[Pseudoconcavity for trivial normal line]\leavevmode\label{V:thm:ueda}%
Let $D$ be a compact connected reduced nodal divisor in a smooth complex surface $S$, with
$\OO_S(D)|_D$ trivial. If there is no formal function with divisor $D$ in the completion along
$D$, then $D$ has arbitrarily small relatively compact neighborhoods with smooth strictly
pseudoconcave boundary.
\end{theorem}
\end{samepage}

\subsection{The first nonzero obstruction}\label{V:sub:first-nonzero-obstruction}
Choose local equations $t_i$ of $D$ with transition ratios one on $D$. Write $\II=\OO_S(-D)$.
Suppose the equations agree modulo $\II^{n+1}$, where $n\ge1$. The differences
\[
                           t_i^{-n}-t_j^{-n}
\]
are regular and restrict to an additive cocycle on $D$. If its class vanishes, add regular
functions to the local $t_i^{-n}$ to make these differences vanish on $D$. Take the inverse
$n$-th roots with leading terms $t_i$. This changes the equations only in order $n+1$ and
makes them agree modulo $\II^{n+2}$. Local extensions from $D$ suffice for the corrections, so
each finite stage can be realized holomorphically after shrinking the charts. An indefinite
compatible sequence gives a formal defining function. Under the hypothesis of
Theorem~\ref{V:thm:ueda} there is consequently a stage $n$ at which
\begin{equation}\label{V:eq:ob}
                  [(t_i^{-n}-t_j^{-n})|_D]\ne0
                              \quad\text{in }H^1(D,\OO_D).
\end{equation}

At a node take one inner chart with $t_i=xy$, absorbing a unit in one coordinate. Choose a
smooth partition of unity $\chi_i$ on a finite system of charts, with just the node chart used
on each inner bidisk. Put
\[
                 W=\sum_i\chi_i t_i^{-n},\qquad
                           \phi_i=W-t_i^{-n}.
\]
Then $\phi_i$ is smooth up to $D$ in its chart and zero on the inner node bidisk. There is a
global smooth function $\tau$ near $D$ given by
\[
            \tau^{-n}=W,\qquad
            \tau=t_i(1+t_i^n\phi_i)^{-1/n}.
\]
Choose the root close to one. The local roots agree since their ratios are roots of unity
tending to one. In the node chart $\tau=xy$.

\subsection{The smoothing and its geometry}\label{V:sub:smoothing-geometry}
Write the nonzero values of $\tau$ as
\[
 \tau=\ee^{-(\rho+\ii\theta)/n},\qquad W=\ee^{\rho+\ii\theta},
 \qquad \theta\in\RR/(2\pi n\ZZ),\qquad r=\ee^\rho,\quad
 \lambda=\ee^{-\rho/n}.
\]
Thus the present $(\rho,\theta)$ are $(\log|W|,\arg W)$
with the angle lifted to the circle of length $2\pi n$.
In the convention $\tau=\exp(-\rho_0+\ii\theta_0)$ one has
$\rho=n\rho_0$ and $\theta=-n\theta_0$. In particular the
two lifted fields below have $JR=V$ on the exact cylinders.

Let $F=F_{\rho,\theta}$ be the level surface for this value of $\tau$. For large $\rho$ it is
a closed connected real surface. To see this, first fix a relatively compact neighborhood of
$D$ with closure in the domain of $\tau$ and with $|\tau|$ bounded away from zero on its
boundary. Outside the inner node bidisks, $\tau$ is a submersion along the smooth part of $D$.
A smooth trivialization identifies this part of $F$ with fixed compact surfaces with boundary,
called the cores, in the normalizations. In collars of the cuts keep the axis coordinate
fixed. Such a trivialization is obtained by lifting the two real coordinate fields of the
base, agreeing with this prescription on collars, and integrating along radial segments.

In an inner bidisk cut at $|x|,|y|=r_0$ the joining part of $F$ is the cylinder
\begin{equation}\label{V:eq:cylinder}
    0\le l=-\log(|x|/r_0)\le L=\rho/n+2\log r_0,\qquad
    \alpha=\arg x,\qquad \arg y=-\theta/n-\alpha .
\end{equation}
Connectedness follows from the graph of $D$. The fixed complex structures of the cores and the
annulus structures on the cylinders give a reference complex structure $J_0$ on $F$. Use a
conformal metric flat in $(l,\alpha)$ on the cylinders and on fixed collars in the cores. It
has area $O(1+\rho)$, with coordinate charts of uniform size and bounded derivatives of every
fixed order. Only cylinder lengths and the twists at the ends vary. The reference structure
does not require $F$ to be a holomorphic curve in $S$.

Let $R,V$ lift $\partial_\rho,\partial_\theta$ by the chosen core trivializations. On a
cylinder choose a smooth cutoff $\chi(l/L)$ equal to zero near $0$ and one near $1$. Under $R$
change $l$ at speed $\chi/n$ and keep $\alpha$ fixed. Under $V$ change $\alpha$ at speed
$-\chi/n$ and keep $l$ fixed. This fixes $x$ at the first cut and $y$ at the other. In
particular
\[
 \begin{split}
       R(\log x,\log y)&=(-\chi,-(1-\chi))/n,\\
       V(\log x,\log y)&=\ii(-\chi,-(1-\chi))/n .
 \end{split}
\]
For the ambient complex structure $J$ we have $JR=V$ on the cylinders. There the derivatives
by transport along $V$ of the fiber metric and $J_0$ are $O(1/\rho)$ by differentiation of the
cutoff. They vanish on the cores. The bracket $[R,V]$ is vertical with uniformly bounded
coefficients and derivatives.

Write $O_k(b)$ for a bound by $C_k b$ on tensor coefficients including up to $k$ derivatives
in the uniform fiber charts and in the lifted directions. We allow polynomial factors in
$\rho$, writing them as $(1+\rho)^{b_k}$ with exponents that may increase from line to line.
Estimates hold for every fixed finite order.

On a core in the normalization of a component $D_a$, put
\[
                      \eta_0=\bdel_{D_a}(\phi_i|_{D_a}).
\]
It is independent of the chart since the differences are holomorphic. It vanishes in the end
collars and extends by zero over the cylinders. Use the superscript $F$ for projection onto
$TF$ along $R,V$. For a vertical real vector $X$,
\begin{equation}\label{V:eq:ambient}
 \begin{aligned}
       (JX)^F&=J_0X+O_k(\lambda)|X|,\\
       \dd(\rho+\ii\theta)(JX)&=-2\ii W^{-1}\eta_0(X)
                                  +O_k(\lambda/r)|X|,\\
       JR&=V+O_k(\lambda),\qquad JV=-R+O_k(\lambda).
 \end{aligned}
\end{equation}
These identities are exact without the errors on the cylinders. On the cores use $\dd W(X)=0$
and
\[
      \dd W\circ J=\ii\,\dd W-2\ii\,\bdel W,\qquad \bdel W=\bdel\phi_i .
\]
In smooth core coordinates $R,V$ have size $O(\lambda)$. The induced complex structure on the
normal quotient along $D$ is the standard one in the coordinate $\tau$, since $\tau/t_i$ tends
smoothly to one. Consequently the horizontal components of their transforms agree with the
standard matrix up to $O(\lambda)$ in the lifted frame, and the vertical errors have the same
bound. Differentiated estimates follow by smooth dependence on the real and imaginary parts of
$\tau$.

\subsection{A harmonic representative on the fibers}\label{V:sub:harmonic-representative-fibers}
On the compact Riemann surface $(F,J_0)$ use the orthogonal decomposition
\begin{equation}\label{V:eq:hodgeF}
             \eta_0=\bdel_F B+\eta,\qquad
              \int_F B\,\dd A=0,\qquad \bdel_F^*\eta=0 ,
\end{equation}
where $\dd A$ denotes area. The $(0,1)$-form $\eta$ is harmonic, hence closed.

\begin{samepage}
\begin{lemma}[Uniform estimates on the smoothing]\leavevmode\label{V:lem:uniform}%
Uniformly in $\theta$, the following bounds hold for large $\rho$,
\begin{equation}\label{V:eq:upperF}
      \|\dd_F B\|_2+\|\eta\|_2\le C,\qquad
      \|\mathcal L_V\eta\|_2\le C/\rho .
\end{equation}
Here $\mathcal L_V$ denotes differentiation of forms by transport between fibers. The
derivatives of $B,\eta$ of any fixed order grow at most polynomially in $\rho$. The same
polynomial bounds hold for the mean-zero solution of a scalar Poisson equation with mean-zero
right side bounded polynomially with its derivatives. A factor $r^{-b}$ for fixed $b$ in those
bounds is preserved by the solution.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{V:proof:lem:uniform}
The Poincar\'e constant of the connected fiber is bounded by a polynomial in $1+\rho$. Cover
the fiber by $O(1+\rho)$ pieces of bounded overlap, using fixed charts on the cores and
overlapping cylinders of lengths between one and three. The graph of overlaps of area bounded
below by a fixed positive constant may be taken connected. Local Poincar\'e inequalities
control the differences from the local means by the $L^2$ norm of the gradient. Each
difference of adjacent means has the same bound up to a constant by the area of the overlap.
Chaining and summing give the claimed polynomial estimate.

Apply this inequality to the scalar Laplacian on functions of mean zero, then use interior
elliptic estimates on the uniform coordinate disks with fixed enlargements. This gives
polynomial bounds for all fiber derivatives. For \eqref{V:eq:hodgeF} use that $\bdel_F^*\bdel_F$
on functions is a constant multiple of the nonnegative Laplacian. Smooth parameter dependence
follows by adding the projection to constants to obtain an invertible operator.
Differentiation along a lift gives the same scalar operator on the differentiated solution,
with a right side involving lower parameter derivatives and bounded coefficients with their
derivatives. The differentiated mean is determined by differentiating the integral. Induction
proves the mixed estimates, also with the factor $r^{-b}$.

Orthogonality and the scalar identity $\|\dd_F B\|_2^2=2\|\bdel_F B\|_2^2$ prove the first
part of \eqref{V:eq:upperF}. For the second, use a dot for transport differentiation by $V$. The
projection to type $(0,1)$ varies by $O(1/\rho)$ and $\dot\eta_0=0$. Thus
\[
             \dot\eta=-\bdel_F\dot B+E,\qquad \|E\|_2\le C/\rho.
\]
Differentiate $\langle\eta,\bdel_F h\rangle=0$ with $h$ transported. The estimates on
variation of the metric and projection give
\[
       |\langle\dot\eta,\bdel_F h\rangle|\le (C/\rho)\|\dd_Fh\|_2 .
\]
Take $h=\dot B$ at the fiber under consideration. The scalar norm identity gives
$\|\bdel_F\dot B\|_2^2\le(C'/\rho)\|\bdel_F\dot B\|_2$, proving the assertion.
\end{proof}

\begin{samepage}
\begin{lemma}[The obstruction gives a lower bound]\leavevmode\label{V:lem:oblower}%
The obstruction \eqref{V:eq:ob} gives a constant $c>0$ such that
\begin{equation}\label{V:eq:lowerF}
                          \|\eta\|_2^2\ge c/(1+\rho)
\end{equation}
for all large $\rho$, uniformly in $\theta$.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{V:proof:lem:oblower}
Otherwise take a sequence with $\rho\to\infty$ and $\sqrt{\rho}\|\eta\|_2\to0$. On each core
subtract from $B$ its own mean $b_a$, continuing $B-b_a$ a fixed distance into each adjacent
cylinder. By \eqref{V:eq:upperF} and Poincar\'e these functions have bounded $H^1$ norm on each
such fixed region. Pass to weak limits and a diagonal subsequence as the distances increase.
On the punctured normalization of $D_a$ this gives a function $B_a$ of finite Dirichlet
integral satisfying $\bdel B_a=\eta_0$. It is smooth by the Cauchy--Riemann equation. Near the
punctures it is holomorphic and extends across them by finite Dirichlet integral, as seen by a
Laurent expansion.

We must compare these limits at the nodes. On a cylinder the difference of the two circle
means of $B$ at its ends is bounded by
\[
                    C\sqrt L\,\|\bdel_F B\|_{2,\mathrm{cyl}} .
\]
Indeed the derivative in $l$ of a circle mean is a constant multiple of the mean of a
Cauchy--Riemann derivative, since the angular derivative integrates to zero. Integrate in $l$
and use Cauchy--Schwarz. This bound tends to zero because $\bdel_F B=-\eta$ there. By weak
convergence on collars and the holomorphic mean value property the limiting circle means of
$B-b_a$ are the puncture values of $B_a$. Rotation or reversal at an end does not affect the
mean.

It follows that the differences $b_{a'}-b_a$ converge across every edge. Subtracting one fixed
core mean from all the means and using connectedness gives limiting constants to add to the
$B_a$ so their values match at every node. We obtain a continuous function on $D$, smooth on
the normalizations and holomorphic near the nodes. Subtract it from $\phi_i|_D$ in each chart.
The resulting functions are holomorphic on $D$, including at the nodes since their branch
values agree. Their differences split the cocycle in \eqref{V:eq:ob}, a contradiction.
\end{proof}

\subsection{The complex tangents of a perturbed boundary}\label{V:sub:complex-tangents-perturbed-boundary}
On a reference level of $\rho$ a two-plane field transverse to $V$ is the graph
\[
                        X\longmapsto X+\beta(X)V,\qquad X\in TF,
\]
of a real fiber one-form. Extend $\beta$ by $\beta(V)=0$ and set $\gamma=\dd\theta-\beta$.
Evaluating $\dd\gamma$ on two graph vectors gives the fiber two-form
\begin{equation}\label{V:eq:curv}
                 \mathcal K(\beta)=-\dd_F\beta-\beta\wedge\mathcal L_V\beta .
\end{equation}

For real functions $u,v$ on the reference level flow each point first by $u$ along $R$ and
then by $v$ along $V$. The new base coordinates are $\rho+u,\theta+v$. We use functions
bounded in every fixed order by $O_k((1+\rho)^{b_k}/r)$. For large $\rho$ this parametrization
is an embedding. The fields give uniform smooth flows for small times in a collar of the
reference level. Projection back along $R$ is a small $C^1$ perturbation of the identity,
hence a local diffeomorphism of degree one on the compact level.

\begin{samepage}
\begin{lemma}[Variation of the complex tangent planes]\leavevmode\label{V:lem:variation}%
Pull the complex tangent planes of the perturbed hypersurface back to the reference level.
They are transverse to $V$ and satisfy
\begin{equation}\label{V:eq:beta}
  \beta=2\Rea(-\ii\eta_0/W)-\dd_Fv-\dd_Fu\circ J_0
                            +O_k\bigl((1+\rho)^{b_k}\lambda/r\bigr).
\end{equation}
If $u$ is further changed by $h=O_k((1+\rho)^{b_k}a)$ at all fixed orders with $a\le1/r$, then
\begin{equation}\label{V:eq:betachange}
           \delta\beta=-\dd_Fh\circ J_0
                             +O_k\bigl((1+\rho)^{b_k}\lambda a\bigr).
\end{equation}
A positive $\mathcal K(\beta)$ in the fiber orientation means strict pseudoconcavity on the
side of increasing $\rho$.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{V:proof:lem:variation}
With $u=v=0$ the graph condition reads $\dd\rho(J(X+\beta(X)V))=0$. By \eqref{V:eq:ambient} the
coefficient of $\beta(X)$ is $-1+O(\lambda)$ and the inhomogeneous term is
$2\Rea(-\ii\eta_0/W)(X)+O_k(\lambda/r)|X|$.

Write $P$ for the differential of the parametrization on $TF\oplus\RR V$. The general graph
condition is the linear system
\[
      JP(X)+\beta(X)JP(V)=P(Y)+bP(V),\qquad Y\in TF .
\]
At zero displacement in the product complex structure its coefficient blocks in the unknowns
$\beta(X),Y,b$ are $-R$, minus the vertical identity, and $-V$. The system therefore has
uniformly bounded inverse by \eqref{V:eq:ambient}. The horizontal components of $P(X)$ are
$\dd_Fu(X),\dd_Fv(X)$ and those of $P(V)$ are $Vu,1+Vv$. To first order in the product
structure the radial component on the left is $-\dd_Fv(X)-\beta(X)$. On the right it is
$\dd_Fu(J_0X)$ since $Y=J_0X$ and $b=0$ at zero displacement. This gives the two derivative
terms.

For the error estimates, the coefficients of the system depend smoothly with bounded
derivatives on the displacements and their first derivatives in the chosen frames. The
vertical-to-horizontal block of $J$ and its derivatives at the displaced point are $O_k(1/r)$
by \eqref{V:eq:ambient}. Changes of the vertical component of $P$ do not enter the linearization
of the horizontal equation for the product structure. Hence the linearization at zero differs
from the one just computed by $O_k(\lambda)$. Taylor's formula gives \eqref{V:eq:beta} since
$1/r\le\lambda$. The same argument at the displaced graph, allowing polynomial factors, gives
\eqref{V:eq:betachange}. These bounds apply on the cylinders too, since the brackets of the
chosen fields and their derivatives are bounded independently of the length.

For the sign, take a local level function $f$ increasing radially, with the tube on the side
$f>0$. The restriction of $-\dd f\circ J$ pulls back to a positive multiple of $\gamma$, as
its value on the image of $V$ is positive by \eqref{V:eq:ambient}. Thus $\dd(-\dd f\circ J)$ on
complex tangents has the sign of \eqref{V:eq:curv} in the fiber orientation. The defining
function negative on the inside is $-f$, giving the asserted sign.
\end{proof}

\subsection{A positive mean and a pointwise inequality}\label{V:sub:positive-mean-pointwise-inequality}
Set $u+\ii v=B/W$. Since $2\bdel_F B=\dd_F B+\ii\,\dd_F B\circ J_0$ on real vectors, equations
\eqref{V:eq:hodgeF} and \eqref{V:eq:beta} give
\begin{equation}\label{V:eq:mainbeta}
    \beta=\beta_0+O_k\bigl((1+\rho)^{b_k}\lambda/r\bigr),
                 \qquad \beta_0=2\Rea(-\ii\eta/W).
\end{equation}
The main term is closed on each fiber. Further displacements of size at most a polynomial
times $\lambda/r$ preserve \eqref{V:eq:mainbeta}.

\begin{samepage}
\begin{lemma}[Positivity of the mean]\leavevmode\label{V:lem:mean}%
Write $\mathcal K(\beta)=K\,\dd A$. Every graph satisfying \eqref{V:eq:mainbeta} has
\begin{equation}\label{V:eq:mean}
                      \int_F K\,\dd A\ge\frac{c}{r^2(1+\rho)}
\end{equation}
for large $\rho$.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{V:proof:lem:mean}
The exact term in \eqref{V:eq:curv} integrates to zero. In the quadratic term use $VW=\ii W$.
Holding $\eta$ fixed, the phase derivative of $\beta_0$ is $2\Rea(-\eta/W)$. The negative
wedge of $\beta_0$ with this derivative is a positive constant times $|\eta|^2\dd A/r^2$. For
example at $W=r$ and $\eta=\dd x-\ii\,\dd y$ in a positive conformal chart the two real forms
are $-2\dd y/r$ and $-2\dd x/r$.

Variation of $\eta$ contributes at most $Cr^{-2}\|\eta\|_2/\rho$ by \eqref{V:eq:upperF}, which
is $o(r^{-2}\|\eta\|_2^2)$ by \eqref{V:eq:lowerF}. The error of \eqref{V:eq:mainbeta} contributes
at most $(1+\rho)^b\lambda/r^2$ up to a constant after integration. This too is negligible.
Apply \eqref{V:eq:lowerF} once more.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{V:thm:ueda}]\leavevmode\phantomsection\label{V:proof:thm:ueda}
We use the Laplacian on $F$ with the convention
\[
                 \dd_F(-\dd_Fh\circ J_0)=(\Delta_F h)\dd A.
\]
For a further displacement $h$ as in Lemma~\ref{V:lem:variation}, equations~\eqref{V:eq:curv} and
\eqref{V:eq:betachange} give
\begin{equation}\label{V:eq:Kchange}
           \delta K=-\Delta_F h+O_k\bigl((1+\rho)^{b_k}\lambda a\bigr).
\end{equation}
Indeed the change of the quadratic term has an additional factor bounded by a polynomial times
$1/r$.

Initially $K$ has bounds at every fixed order by a polynomial times $\lambda/r$, by
\eqref{V:eq:mainbeta} and closedness of $\beta_0$ on $F$. At each step write $\overline K$ for
the area mean on each fiber and solve
\[
                \Delta_F h=K-\overline K,\qquad \int_F h\,\dd A=0.
\]
Increase $u$ by $h$ and leave $v$ fixed. The solutions are global and smooth on the family
over the circle by uniqueness. If the bounds for $K-\overline K$ have factor $\lambda^j/r$,
Lemma~\ref{V:lem:uniform} gives that factor for $h$, and \eqref{V:eq:Kchange} gives the factor
$\lambda^{j+1}/r$ for the new oscillation. Taking a mean or differentiating it costs at most
polynomial factors. The total further displacement has factor $\lambda/r$, so
\eqref{V:eq:mainbeta} persists.

After $n$ steps the oscillation is bounded by a polynomial times
$\lambda^{n+1}/r=\lambda/r^2$. By Lemma~\ref{V:lem:mean} and the area bound the mean is at least
$c'r^{-2}(1+\rho)^{-2}$. Thus $K>0$ everywhere for large $\rho$. Lemma~\ref{V:lem:variation}
gives strict pseudoconcavity on the inside. The enclosing hypersurface is a small graph over a
level of the proper tube coordinate near $D$, and so bounds a relatively compact neighborhood
as small as desired.
\end{proof}

\subsection{Removing multiplicities and descending the function}\label{V:sub:removing-multiplicities-descending-function}
We now return to the external separatrix $S$ in $Y$ and a divisor $T$ supported on its boundary. We keep the multiplicities in the conclusion.

\begin{samepage}
\begin{proposition}[A formal equation without analytic linearization]\leavevmode\label{V:prop:formalonly}%
Suppose $Q_S$ is singular and $S$ is convergent. Then $S$ has a formal function
with divisor a positive multiple of its null cycle. More
precisely any positive such multiple $T$ with
$\OO_S(T)|_D\simeq\OO_D$ can be used. In particular there is
a dominating family of tangent curves.
\end{proposition}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{V:proof:prop:formalonly}
The data check up to the application of
Theorem~\ref{II:thm:torsion} in \sect{V:sec:short} uses no analytic
linearization. Thus if no axis is weak on $S$ we can use the
multiple furnished there. Otherwise take $T=K_S$, using
Lemma~\ref{III:lem:indices} and Corollary~\ref{III:cor:weakall}. In
both cases $\OO_S(T)|_D$ is trivial. The rest of the proof
applies to any $T$ as stated. Write $T=\sum a_iD_i$ and choose local equations $t_i$ of $T$ with ratios one on $D$. Let
$N_0$ be a common multiple of the $a_i$. Take the finite analytic cover given locally by
\[
                           w_i^{N_0}=t_i ,
\]
gluing by the $N_0$-th roots of $t_i/t_j$ close to one. Their products on triple overlaps are
roots of unity equal to one on $D$, so the cocycle relation holds after shrinking. Normalize
the cover and resolve its singularities over the nodes. Denote the resulting proper map of
germs by $p\colon S'\to S$, and the reduced inverse image of $D$ by $D'$.

We check that the $w_i$ are local equations of the reduced normal crossings divisor $D'$. At a
smooth point of multiplicity $a$ the normalized branches have parameter $w_i$ since $a\mid
N_0$. At a node the equation up to a unit root is $w^{N_0}=x^a y^b$. Put $d=\gcd(a,b)$ and
split off the $d$ branches. Write $a'=a/d,\ b'=b/d,\ N'=N_0/d$ and $k=N'/(a'b')$, an integer.
After a constant rescaling the normalization of each branch is
\[
              UV=w^k,\qquad x=U^{b'},\qquad y=V^{a'} .
\]
This map is finite, normal on the source and birational. On the torus the equations $U^{b'}=x$
and $U^{a'}=w^{ka'}/y$ determine $U$ since $a',b'$ are coprime. Resolving $UV=w^k$ gives
charts
\begin{equation}\label{V:eq:chain}
       U=p_1^j p_2^{j-1},\qquad V=p_1^{k-j}p_2^{k-j+1},
       \qquad w=p_1p_2,\qquad 1\le j\le k .
\end{equation}
These result by blowing up $(U,w)$, which gives one smooth end and the same equation with
exponent decreased by one, and iterating. Thus $p^*T=N_0D'$ and the $w_i$ have transition
ratios one on $D'$.

Work near one connected component of the compact divisor $D'$. Off the divisor the map has
open image locally. Fix a very ample line $H$ on $Y$ and
let $V_m=H^0(Y,mH)$. This space has dimension growing
cubically. Its sections pull back to independent sections on
any such neighborhood. Indeed a relation holds on an open
patch of the analytic graph, hence on the connected germ
by analytic continuation, contrary to density in
Lemma~\ref{III:lem:graph}. This works also in the convergent
weak case, with no height estimates in that case. Applying
Lemma~\ref{II:lem:concave} to the fixed pullback of $H$ would
give dimension $O(m^2)$ on a strictly pseudoconcave domain.
Thus arbitrarily small such neighborhoods are excluded. By Theorem~\ref{V:thm:ueda} this connected reduced divisor has a
formal defining function. Doing this on all connected components gives a formal function on
the disjoint germs with divisor $D'$.

It remains to descend without assuming convergence. The action of $\mu_{N_0}$ by constant
multiplication on root coordinates lifts to the resolution. Indeed it permutes the normalized
branches by constant rescalings in \eqref{V:eq:chain}, preserving the successive blowup ideals
if we fix the same ordering of the two original axes at each node. We have
\begin{equation}\label{V:eq:direct}
           (p_*\OO_{S'})^{\mu_{N_0}}=\OO_S,\qquad R^1p_*\OO_{S'}=0.
\end{equation}
For the first identity descend invariant functions off the branch divisor, then extend by
local boundedness and normality. The resolution leaves the direct image on the normalization
unchanged.

For the second identity it suffices to check the singularities $UV=w^k$ with $k>1$, since the
normalization map is finite. On their algebraic models the ideal $(U,V,w)$ pulls back to the
ideal of the reduced exceptional chain $Q$ by \eqref{V:eq:chain}. The chain consists of
projective lines and $\OO_Q(-Q)$ has nonnegative degree on each, since the pulled-back ideal
is generated by three functions. Its nonnegative powers have zero $H^1$ by removing end
components and evaluating at the attaching point. Filter the cycles $lQ$ and use the theorem
on formal functions \cite[Tag~02OC]{Stacks}. The higher direct image in question is supported
at the singular point and has zero completion, hence is zero. For the comparison one can take the analytic and algebraic
local completions at this point. They agree, and on each
exceptional thickening proper GAGA identifies the coherent
cohomology. One can also check the analytic vanishing directly. In
one step of the resolution of $UV=w^k$, the two charts are
\[
 (U,s),\quad w=Us,\quad V=U^{k-1}s^k,\qquad
 (v,V,w),\quad vV=w^{k-1},\quad U=vw,\quad v=1/s.
\]
Small neighborhoods of the two coordinate disks covering
the exceptional line are Stein. By Cartan's theorem~B
\cite[Expos\'es~18--19]{Car} a class in degree one is
represented on the overlap by a holomorphic function. After
shrinking, expand on a full annulus in $s$ with coefficients
holomorphic for $w$ in a disk. The nonnegative part extends
across $s=0$ by $w=Us$, and the negative part across $v=0$
by $s^{-1}=v$. The Cauchy estimates on two intermediate
circles give normal convergence on smaller charts. These
charts still cover the exceptional line, hence by properness
contain the inverse image of a smaller neighborhood.
This kills the stalk of the first higher direct image.
Iterating by Leray proves the second equality. Compare the
version with an extra coordinate in Lemma~\ref{IV:lem:descent}. The bounded extension
in the first identity is being used here on genuine analytic
germs.

By the exact sequence for $p^*(lT)$, the projection formula, \eqref{V:eq:direct} and exactness
of finite group invariants,
\[
                     (p_*\OO_{p^*(lT)})^{\mu_{N_0}}=\OO_{lT} .
\]
Multiply all $N_0$ translates of the formal function upstairs. The product is invariant with
divisor $N_0D'=p^*T$. Its compatible restrictions descend by the last identity. After division
by the pullback of a local equation of $T$, the invariant quotient and its inverse are formal
units upstairs and descend by the same argument. Thus the function downstairs has divisor
exactly $T$. Lemma~\ref{III:lem:function} proves the curve conclusion.
\end{proof}

\section{A second route on projective space}\label{V:b:sec:special}
\currentsection{A second route on projective space}

The remaining appendices to this part give a second proof of the two
refinements in Section~\ref{V:sec:intro}, Theorems~\ref{V:b:thm:three}
and~\ref{V:b:thm:all}. This argument proves the invariant-hypersurface
corollary. It makes no assertion of transverse projectivity
when an invariant hypersurface exists. It needs neither the
curvature in characteristic $p$ nor the movable class of
\sects{V:sec:primes}{V:sec:exits}. It does use heights and the
estimates at finite places in Part~\ref{part:II}.

\subsection{Three propositions on projective three-space}\label{V:sub:three-propositions-projective-three-space}
Let $X=\PP^3$, $f:Y\to X$ a composition of blowups with
smooth centers and $\HH$ the saturated pullback of $\FF$.
Use $E$ for the reduced simple normal crossings divisor of
invariant exceptional primes. For the boundary analysis we
take the separated model of \S\ref{III:sec:model}. If $X$ has
no invariant surface there is no first integral and every
invariant prime on $Y$ is exceptional. An invariant prime
with divisorial image would give an invariant surface on
$X$ by agreement on the isomorphism locus. Thus all the
results on graphs and indices in \S\ref{III:sec:model} apply.
We keep the notation $D_a,S,Q_S,N,L$ of \sect{V:sec:short}.

A transverse separatrix along a curve of singularities
can sometimes be continued to an invariant surface germ along the whole curve
\cite{PereiraSep,PereiraForms}. Two difficulties remain. A surface and a curve in a threefold
are in the borderline dimension for algebraization by continuation. Moreover, at a saddle-node
the separatrix tangent to the zero eigendirection can be merely formal.

Blowing up changes the poles in residue calculations. If a primitive form pulls back to
$h\omega'$ and $\dd\omega'=\eta'\wedge\omega'$, then
\[
              \dd(h\omega')=(\eta'+\dlog h)\wedge(h\omega').
\]
An exceptional divisor generically transverse to the transformed foliation is
\emph{dicritical}. Where a dicritical component of $(h=0)$ cuts an invariant surface
transversely, $\dlog h$ restricts with a pole along the intersection, even at regular points
of the foliation.

We therefore begin with the normal line of the invariant surface itself. Its connection has
poles only along singular curves. After studying their intersection matrix, we return to the
normal line of the transformed foliation and estimate degrees against the pullback of a
general line.

\begin{samepage}
\begin{proposition}[The boundary of a separatrix]\leavevmode\label{V:b:prop:boundary}%
Suppose that $\FF$ has no invariant algebraic surface. If $Q_S$ fails to be negative definite
for some external separatrix $S$, then the curve conclusion of Theorem~\ref{V:b:thm:three} holds.
\end{proposition}
\end{samepage}

The proof is in Appendices~\ref{V:b:sec:weak} and~\ref{V:b:sec:irrational}.
It uses the exceptional forest on a transverse slice. This
is the point at which the absence of nonexceptional invariant
primes matters. In particular that proof cannot be substituted
for the divergent case of the general theorem.

Let $N=N_{\HH}$ be the normal line of the transformed foliation and put $L=N-E$, in additive
notation. Dividing a primitive form by a reduced equation of $E$ gives a logarithmic covector
\[
              \alpha\in H^0(Y,\Omega^1_Y(\log E)\otimes\OO_Y(L)).
\]

\begin{samepage}
\begin{proposition}[Correction and lifting]\leavevmode\label{V:b:prop:correction}%
Suppose $\FF$ has no invariant surface and every $Q_S$ is negative definite. The zero set of
$\alpha$ in the logarithmic bundle has codimension at least three. There is an effective
rational divisor $\Delta$ supported on $E$ for which the class $A=L+\Delta$ satisfies
\begin{equation}\label{V:b:eq:num}
       A^2\equiv0,\qquad A|_{E_i}\equiv0
                  \quad\text{if } E_i\subset\Supp\Delta .
\end{equation}
For this same divisor the inclusions induce surjections
\begin{equation}\label{V:b:eq:lift}
 H^1\bigl(Y,\OO_Y(-jL-\lceil j\Delta\rceil)\bigr)
       \longrightarrow H^1\bigl(Y,\OO_Y(-jL)\bigr),\qquad j=1,2 .
\end{equation}
\end{proposition}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{V:proof:b:prop:correction}
Apply Proposition~\ref{III:prop:correction} to the
separated model just described. The negative definite
hypothesis is the same and every component of its correction
is exceptional here. This gives the zero condition and
\eqref{V:b:eq:num}. For $Z_j=\lceil j\Delta\rceil$ the cokernel
in \eqref{V:b:eq:lift} injects into
$H^1(Z_j,\OO_{Z_j}(-jL))$ by the restriction sequence.
This group vanishes for both $j$ by that proposition. The
additional logarithmic $H^0$ vanishing there is unnecessary
for this version of the conclusion. We give the exceptional
matrix proof of the weight step below in
\sect{V:b:sec:exceptionalweights}.
\end{proof}

The third proposition only requires the indicated data on a
smooth blowup model of $\PP^3$. The divisor $E$ in it may
be a reduced simple normal crossings union of invariant
exceptional primes.

\begin{samepage}
\begin{proposition}[The connection criterion]\leavevmode\label{V:b:prop:criterion}%
Suppose the zero set of $\alpha$ in the logarithmic bundle has codimension at least three. Let
$\Delta$ be an effective rational divisor supported on $E$ satisfying \eqref{V:b:eq:num} and
\eqref{V:b:eq:lift}. Then $\FF$ has an invariant algebraic surface or the curve conclusion of
Theorem~\ref{V:b:thm:three} holds.
\end{proposition}
\end{samepage}

The two exponents in \eqref{V:b:eq:lift} arise from the local equations
\[
        \dd\alpha_i=\eta_i\wedge\alpha_i,\qquad
        \dd\eta_i=\gamma_i\wedge\alpha_i .
\]
Their changes of frame define classes with coefficients in $-L$ and $-2L$. On a finite cover
clearing the denominators of $\Delta$, their lifts define rank-two bundles of discriminant
zero against every polarization. Semistability yields a pencil by
Proposition~\ref{V:b:prop:semistable}. In the unstable case, the correction to the second equation
involves the square of the first splitting. Thus we need a \emph{simultaneous} bound on the
two pole divisors $P_1',P_2'$ downstairs. Lemma~\ref{V:b:lem:max} gives, after projection,
\[
                         \deg\max(2P_1',P_2')\le d+2 .
\]
Here the maximum is taken prime by prime. The Euler sequence forces the resulting twisted form
on $\PP^3$ to vanish, giving a flat connection with an invariant polar divisor.

Appendix~\ref{V:b:sec:connection} proves this criterion and
combines the three propositions. Appendix~\ref{V:b:sec:higher}
proves the higher-dimensional statement by slicing. We start
with the two elementary alternatives used in the criterion.

\subsection{Flat connections and pencils of surfaces}\label{V:sub:flat-connections-pencils-surfaces}
We shall use the following pole calculation twice.

\begin{samepage}
\begin{lemma}[A pole forces an invariant hypersurface]\leavevmode\label{V:b:lem:pole}%
Suppose a rational generator $\lambda$ of the conormal of $\FF$ satisfies
\[
           \dd\lambda=\xi\wedge\lambda,\qquad \dd\xi=0
\]
for a rational one-form $\xi$ on $X$. Then $\FF$ has an invariant surface.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{V:proof:b:lem:pole}
When $\lambda$ is replaced by $v\lambda$, replace $\xi$ by $\xi+\dlog v$. The resulting forms
in local primitive holomorphic frames define a flat meromorphic connection on $\OO_X(-d-2)$.
This connection must have a pole, since a holomorphic flat connection would give zero first
Chern class.

Near a general point of a polar component with equation $x=0$, write the connection form as
$x^{-k}\beta$, with $k>0$ and $\beta$ holomorphic and nonzero at the point. Closedness gives
$\dd x\wedge\beta=0$ along $x=0$ as ambient covectors. If $\lambda_0$ denotes the local
primitive form, regularity of $\dd\lambda_0$ gives $\beta\wedge\lambda_0=0$ there as well. The
form $\lambda_0$ has no divisorial zero. Thus the polar component is invariant.
\end{proof}

Let $E$ be a reduced simple normal crossings divisor of invariant exceptional primes on $Y$.
Put $L=N_{\HH}-E$. If $x_i=0$ is a branch of $E$, invariance makes all coefficients of a
primitive form except the coefficient of $\dd x_i$ divisible by $x_i$. Thus division by an
equation of $E$ gives the logarithmic covector $\alpha$ used above.

\begin{samepage}
\begin{lemma}[Surface pencil]\leavevmode\label{V:b:lem:surface}%
Let $\Delta$ be a rational divisor supported on $E$, and suppose $A=L+\Delta$ restricts to a
numerically trivial class on every prime of $\Supp\Delta$. If an integral multiple $mA$,
$m>0$, has two independent sections without common zeros, then $\FF$ has an invariant surface
or satisfies the curve conclusion of Theorem~\ref{V:b:thm:three}.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{V:proof:b:lem:surface}
Let $p\colon Y\to\PP^1$ be the morphism given by the pencil, so $mA=p^*\OO_{\PP^1}(1)$. Every
component of $\Supp\Delta$ is vertical. Indeed a surface dominating the base contains a curve
mapping onto it, on which $mA$ has positive degree.

Over a nonempty open of the affine $t$-line we may therefore suppose that $mL$ is trivial, $p$
is smooth and $E$ has relative simple normal crossings. For the last two conditions apply
generic smoothness to $Y$ and the strata of $E$. Take a connected component of the finite
\'etale cover obtained by extracting an $m$-th root of the chosen trivialization of $mL$. On
this cover $\alpha$ becomes an ordinary logarithmic one-form. The fibers over the open curve
are still smooth and projective, and the map to $X$ is dominant and generically finite.

If $\alpha\wedge\dd t=0$, the closure of the image in $X$ of a general fiber component meeting
the \'etale locus of this last map is an invariant surface. Otherwise $\alpha$ and $\dd t$ are
independent over the function field. The restriction of $\alpha$ to each fiber is closed by
Deligne's theorem \cite[Corollaire~3.2.14]{DelH}, see also
\cite[Corollary~5.4]{PereiraForms}. Hence
\[
               \dd\alpha\wedge\dd t=0,\qquad
               \dd\alpha\wedge\alpha=0 ,
\]
the second equality being Frobenius. Completing $\dd t,\alpha$ to a basis of rational
one-forms gives a unique rational function $h$ with
\[
               \dd\alpha=h\,\dd t\wedge\alpha,\qquad
               \dd h\wedge\dd t\wedge\alpha=0 .
\]
The last identity follows by differentiation.

If $\dd h\wedge\dd t\ne0$, the two functions $t,h$ are algebraically independent and $\alpha$
is in the span of their differentials. On the open set where $(t,h)$ has rank two the fibers
are curves annihilated by $\alpha$. Consider the geometric generic fiber. At least one
component has dense image over $\CC$ in $X$, since the map to $X$ is dominant and there are
only finitely many components. Its generic point lies in the locus where the map to $X$ is
\'etale. Taking the reduced closure of its image and applying Lemma~\ref{III:lem:specialize} gives
the curve conclusion.

If $\dd h\wedge\dd t=0$, let $\lambda$ denote the pullback of a rational conormal frame on
$X$. Write $\alpha=u\lambda$ for a nonzero rational function $u$. Then
\[
       \dd\lambda=\xi'\wedge\lambda,\qquad
       \xi'=h\,\dd t-\dlog u,\qquad \dd\xi'=0 .
\]
Average $\xi'$ over the embeddings of the finite function field extension into a normal
closure over $\CC(X)$. Since differentials commute with separable algebraic extension, the
average is the pullback of a closed rational one-form on $X$. It still satisfies the displayed
equation with $\lambda$. Lemma~\ref{V:b:lem:pole} gives an invariant surface.
\end{proof}

\subsection{Two examples}\label{V:sub:examples}
The first example separates the existence of an invariant hypersurface from the existence of a
rational first integral. The second gives tangent curves of unbounded genus and exhibits the
function of Lemma~\ref{III:lem:function}.

\begin{example}[A logarithmic example]\leavevmode\label{V:b:ex:log}%
In the affine chart $T=1$ of $\PP^3$ set
\[
 f_1=x/y,\qquad f_2=z,\qquad f_3=1+x^2+y^2+z^2,\qquad
 \lambda=\dlog f_1+\sqrt2\,\dlog f_2+\sqrt3\,\dlog f_3 .
\]
The closed rational form $\lambda$ defines a foliation after saturation. Its polar components
are invariant, since at a general point of each the form has a simple logarithmic pole with
nonzero residue. Near a general point of $x=y=0$ the last two terms are $\dd u$ for a
holomorphic function $u$. On blowing up this line the first integral $\ee^u x/y$ varies along
a general exceptional fiber. Thus the exceptional divisor is dicritical.

If a tangent algebraic curve passed through a general point, at every point of its
normalization the residue equation would give
\[
          \ord(f_1)+\sqrt2\,\ord(f_2)+\sqrt3\,\ord(f_3)=0 .
\]
All three orders vanish by rational independence. Each $f_i$ is therefore constant on the
projective normalization. This is impossible since
\[
           y^2=\frac{f_3-1-f_2^2}{1+f_1^2},\qquad
                   x=f_1y,\qquad z=f_2
\]
on a dense open set. A rational first integral would give such curves by plane sections of its
general fibers. A pullback from a surface would give them as fiber closures. Thus neither
description applies to this foliation.
\end{example}

\begin{example}[Genus of the tangent curves]\leavevmode\label{V:b:ex:genus}%
Let $m\ge2$ and take three general forms $F_0,F_1,F_2$ of degree $m$ on $\PP^3$. Consider the
net
\[
                 \varphi=[F_0:F_1:F_2]\colon\PP^3\dashrightarrow\PP^2 .
\]
By Bertini and B\'ezout its base consists of $m^3$ transverse points. At each one the three
forms in a local frame are coordinates. Blowing up these points gives a morphism taking each
exceptional plane isomorphically onto $\PP^2$.

No surface maps to a point. Otherwise two independent forms in the net vanish on that surface
and a third cuts it in a curve of base points. Thus the general fiber closure $C$ is a
complete intersection of two surfaces of degree $m$. It is smooth away from the base by
generic smoothness and at the base by the local coordinates. The Koszul resolution gives
$H^0(C,\OO_C)=\CC$, so $C$ is integral. Adjunction gives
\[
                      \deg C=m^2,\qquad g(C)=1+(m-2)m^2 .
\]

Pull back a general projective translate of the Jouanolou foliation given by the homogeneous
field $(y^q,z^q,x^q)$, $q\ge2$. It has no invariant plane curve
by Jouanolou \cite[p.~157, equation~(E)]{JouBook}
(see also \cite[Example~6]{PereiraVector}). With Jouanolou's degree
parameter set to $q+1$, his coefficients are the cross product of
$(z^q,x^q,y^q)$ with $(x,y,z)$, and interchanging $y$ and $z$
gives our field. A surface dominating the plane has differential of rank two
at a general point and cannot be invariant. An invariant surface mapping onto a curve would
make that curve invariant. Thus there is no invariant surface. For the same reason a tangent
curve through a general point must be contracted, so it is the entire fiber closure $C$.

Here one can see the null cycle explicitly. Before translation the two eigenvalues at
$[1:1:1]$ are $(-(q+2)\pm\sqrt{-3}\,q)/2$, by subtracting the radial part in the chart $x=1$.
Move this singularity to a smooth value of the morphism. Either of the two analytic
separatrices at the singularity is a smooth disk, since the eigenvalue ratio is nonreal. Its
inverse image near $C$ is a smooth invariant surface. The disk parameter cuts out $C$ on that
surface, whence $C^2=0$. Blowing up $C$ to separate the two surfaces leaves each surface
unchanged, as $C$ is Cartier on it. The function required in Lemma~\ref{III:lem:function} is
already holomorphic in this example.
\end{example}

\section{Weak separatrices and exceptional curves}\label{V:b:sec:weak}
\currentsection{Weak separatrices and exceptional curves}

In this section and \sect{V:b:sec:irrational} we argue by contradiction. Assume that $\FF$ has no
invariant algebraic surface and that some regular point lies on no tangent projective curve.
If a separatrix without a weak axis had a singular matrix,
it would converge by Lemma~\ref{III:lem:converge}.
Proposition~\ref{V:prop:formalonly} and
Lemma~\ref{III:lem:specialize} would give the missing curve.
Thus every such matrix is negative definite by
Lemma~\ref{III:lem:semineg}. If an external separatrix has a weak axis, all its axes are weak and its
irregular divisor is a positive multiple of the null cycle by Corollary~\ref{III:cor:weakall}.
Some component of that cycle maps to a curve on $X$ by Lemma~\ref{III:lem:nullpencil} applied to
$H=f^*\OO_X(1)$. Indeed if all components were contracted,
two independent hyperplane sections would give a pencil of
degree zero on the null cycle. The cited lemma would give a
dominating family, hence curves through all regular points by
Lemma~\ref{III:lem:specialize}.

We shall exclude the second possibility by following curves over a general point of their
image. We begin with a weak axis on an external sheet and cross to its strong side. Our task
is to find a second axis there along which we can continue. The sum of squares in
Lemma~\ref{V:b:lem:transfer} will let us do this by Hodge index. Repeating the construction would
give a path without immediate reversal in a finite tree.

\subsection{An intersection matrix with reciprocal weights}\label{V:sub:intersection-matrix-reciprocal-weights}
We first record a fact about the exceptional surfaces, independent of the foliation. In sums
over intersections, $C_{ij}$ denotes a connected component of $E_i\cap E_j$, and data on the
two sides are indexed separately. A sum over $j$ includes all such components.

\begin{samepage}
\begin{lemma}[Exceptional matrices with reciprocal weights]\leavevmode\label{V:b:lem:matrix}%
Take any subset of the invariant exceptional surfaces and assign positive real numbers
$s_{ij},s_{ji}$ with $s_{ij}s_{ji}=1$ at each intersection curve of two chosen surfaces. An
edge may instead be omitted in both directions. There is an ample divisor $H_1$ on $Y$ for
which
\begin{equation}\label{V:b:eq:matrix}
       M_{ii}=-E_i^2H_1,\qquad
       M_{ij}=-\sum_{C_{ij}}s_{ij}\, C_{ij}\cdot H_1\quad(i\ne j)
\end{equation}
has positive principal minors. Its inverse is entrywise nonnegative, and strictly positive
within each connected component of the retained graph.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{V:proof:b:lem:matrix}
For a real matrix with nonpositive off-diagonal entries, positive principal minors imply a
nonnegative inverse by elimination with positive pivots. When each edge is present in both
directions, positivity propagates in the column solving $Mx=e_j$ throughout the component of
$j$. Conversely if $x>0$ and $Mx>0$ coordinatewise, scaling the columns by $x$ gives strict
row diagonal dominance with positive diagonal. All principal determinants are positive by
deforming the off-diagonal entries to zero. Taking $x=M^{-1}\mathbf1$ shows that we may omit
edges or pass to a principal submatrix.

Restore the omitted edges with arbitrary reciprocal weights. Induct on the blowups. Include
the last exceptional prime $F$ temporarily, even if it is outside the subset, with arbitrary
reciprocal weights on extra intersections. For the last blowup $\pi$ take $H_1=\pi^*H'-\eps F$
with $H'$ ample on the preceding model and $\eps>0$ small and rational. Scaling clears any
denominators.

First suppose the center is a curve $B$. Evaluate at $\eps=0$ and put $b=H'\cdot B$. The last
diagonal is $b$. At most two retained old surfaces contain $B$. For each such surface the
diagonal increases by $b$, and the two entries to and from $F$ are $-s_{iF}b,-s_{Fi}b$. The
intersections dominating $B$ are sections of the exceptional ruling. Other entries involving
$F$ vanish. If two old surfaces contain $B$, their mutual edge at $B$ has disappeared. These
facts follow either from the blowup formula or on a general transverse slice. Other old
degrees are unchanged since curves over points have degree zero at $\eps=0$.

The Schur complement of the last entry restores the old diagonals and, when appropriate, the
old edge with multiplier $s_{iF}s_{Fj}$ and its reciprocal. Choose $H'$ by induction for these
weights. Solving $Mx=\mathbf1$ by this elimination gives a strictly positive right side for
the old variables and then a positive last variable. The criterion above applies and persists
for small $\eps>0$.

For a point center the last diagonal is $\eps$ and the entries joining it to old surfaces are
$O(\eps)$. Its Schur complement tends to the old matrix. The same argument applies for small
positive $\eps$. This proves the induction, which uses only normal crossings of the centers
with the retained old surfaces.
\end{proof}

\subsection{A transverse forest}\label{V:sub:transverse-forest}
In these two appendices \emph{horizontal} refers to
dominance of a base curve on $X$. The usage is local to
this second proof and does not involve the divisor classes
on the exits of \sect{V:sec:exits}.

Fix an irreducible curve $B$ in $X$. An exceptional surface or an axis in the exceptional
locus is called \emph{horizontal over $B$} if it dominates $B$. Slice transversely at a
sufficiently general point of $B$. The visible blowups over that point are point blowups on a
smooth surface. Their exceptional curves have negative definite intersection matrix and their
incidence graph is a tree. Indeed in the basis of total
exceptional transforms on the slice the intersection form
is the negative identity. Each new point blowup adds a
leaf or subdivides an edge, starting from the first vertex. Retaining only the curves of the invariant exceptional surfaces
gives a forest. If one surface has several ruling fibers there, it is represented by separate
vertices. A horizontal curve on it meets every relevant general fiber.
Indeed the ruling base before the later blowups is the smooth
curve that was blown up. Its map to $B$ is finite over a
nonempty open, and the map of the horizontal curve onto
that base is surjective. Later point centers and the
exceptional fibers of later restrictions can be avoided
by the general choice of the slice. Thus a choice of another horizontal
intersection can be followed on the same slice. We can take the slice general for all the
finitely many surfaces and axes at once.

\subsection{Local rules for the indices}\label{V:sub:local-rules-indices}
Index all sheets, including each external separatrix with its own connected boundary. In this
section and the next $C_{ij}$ can also be a trace, viewed on sheet $i$ with opposite side $j$.
Put $N_i$ for the normal line of sheet $i$ and $K_i$ for its irregular divisor. At an ordinary
axis write $c_{iC}=-r_{ij}$ as in Lemma~\ref{III:lem:indices}. We call the incidence rational if
$r_{ij}\in\QQ$ and irrational otherwise, including nonreal ratios. Every rational ratio is
positive, and every ordinary trace is rational by Corollary~\ref{III:cor:weakall}. For $E_i$,
\textup{(\ref{III:eq:indices})} reads
\begin{equation}\label{V:b:eq:self}
  E_i|_{E_i}\equiv
       -\sum_{\text{ordinary }ij}r_{ij}C_{ij}
       +\sum_{\text{weak on }i}c_{iC}C_{ij}.
\end{equation}
There is no strong term. In either sum the opposite sheet may be external.

At a fully ordinary triple the three weights have no nontrivial nonnegative integral relation
and $r_{ij}r_{jl}=r_{il}$. For three strong coordinates in \textup{(\ref{III:eq:saddle})} the exponents
play the role of weights. At a triple containing saddle-node axes the two possibilities in
\textup{(\ref{III:eq:saddle})} are
\begin{align}
    &\text{one weak sheet }i\text{ and two strong sheets }j,l:
                         && r_{jl}=k_{il}/k_{ij}, \label{V:b:eq:oneweak}\\
    &\text{two weak sheets }i,h\text{ and one strong sheet }j:
                         && k_{ij}=k_{hj}. \label{V:b:eq:twoweak}
\end{align}
These follow from $k_{ij}=\nu p_j$ with $\nu$ the order of the series in that normal form. In
particular if an ordinary $C_{ih}$ on $E_i$ meets $K_i$, the opposite sheet is weak on a
saddle-node axis there. It must be a compact invariant surface since an external weak
separatrix has only weak axes. Counting at each triple gives
\begin{equation}\label{V:b:eq:Kcompare}
                       K_i\cdot C_{ih}=K_h\cdot C_{hi}.
\end{equation}
A surface may be strong on one saddle-node axis and weak on another, but these two axes cannot
meet on it.

\subsection{Transferring a polar divisor}\label{V:sub:transferring-polar-divisor}
We shall use two kinds of data, putting $t_i=0$ at all unselected sheets.
\begin{enumerate}
\item Select a single external weak separatrix with a horizontal axis and set $t_i=1$ on it.
\item Select a collection of compact invariant surfaces with $K_i\ne0$ and positive real
numbers $t_i$. At every ordinary $C_{ih}$ with $K_i\cdot C_{ih}>0$ on a selected surface,
require that $h$ also be selected and that
\begin{equation}\label{V:b:eq:transport}
                             t_h=r_{ih}t_i .
\end{equation}
At least one selected $K_i$ must have a horizontal component.
\end{enumerate}
For either choice put, on the strong side $j$ of each selected weak axis,
\begin{equation}\label{V:b:eq:transfer}
              B_j=\sum_{i:\,C_{ij}\subset\Supp K_i}
                                   t_i\sqrt{k_{ij}}\,C_{ji} .
\end{equation}
Empty sums are zero. The strong side may be projective or an external separatrix with negative
definite boundary.

\begin{samepage}
\begin{lemma}[Transfer of a polar divisor]\leavevmode\label{V:b:lem:transfer}%
For either choice of data one has
\begin{equation}\label{V:b:eq:transferid}
      \sum_j B_j^2=0,\qquad
      B_j\cdot C_{jl}=r_{jl}^{-1/2}B_l\cdot C_{lj}
\end{equation}
at each ordinary edge meeting the transferred divisors. Such an edge is rational. We always
take the positive square root.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{V:proof:b:lem:transfer}
At a point of $C_{jl}$ met by a summand of $B_j$, the third sheet $i$ is weak and $j,l$ are
strong. The contributions to the two intersection numbers are $t_i\sqrt{k_{ij}}$ and
$t_i\sqrt{k_{il}}$. Their ratio is $r_{jl}^{-1/2}$ by \eqref{V:b:eq:oneweak}, which also gives
rationality of $r_{jl}$. This explains the square roots in \eqref{V:b:eq:transfer}.

In the sum of the squares the individual self-intersections contribute
\[
                             \sum_i t_i^2 N_i\cdot K_i .
\]
Indeed the self-intersection of the curve on its strong side is the degree there of the normal
line of the opposite sheet, by transverse restriction of an equation. This also holds for a
formal sheet. For the first choice the sum vanishes by Corollary~\ref{III:cor:weakall}. There are
no cross terms because two distinct branches of the external sheet cannot occur on the same
strong sheet at a point of the separated model.

For the second choice use \eqref{V:b:eq:self} and \textup{(\ref{III:eq:irreg})}. The self terms become
\[
             -\sum_{i,h}t_i^2 r_{ih}(K_i\cdot C_{ih})
\]
over ordered ordinary incidences with nonzero intersection. The cross terms of the $B_j$ occur
at triples with two weak sheets $i,h$. The contribution at such a point, including the two
ordered self terms, is
\[
          -k_{ij}\bigl(t_i^2r_{ih}+t_h^2/r_{ih}-2t_it_h\bigr)=0
\]
by \eqref{V:b:eq:twoweak} and \eqref{V:b:eq:transport}.
\end{proof}

\subsection{Three sets of exceptional primes}\label{V:sub:three-sets-exceptional-primes}
Partition the compact invariant surfaces in the following order,
\[
 \begin{aligned}
 I_1&=\{i:K_i\ne0\},\\
 I_2&=\{i:K_i=0\text{ and some ordinary ratio on }E_i\text{ is irrational}\},\\
 I_0&=\{i:K_i=0\text{ and all ordinary ratios on }E_i\text{ are rational}\}.
 \end{aligned}
\]
Choose real numbers $w_i$ on $I_0$ and put $w_i=0$ elsewhere, including on external sheets. On
each sheet define
\begin{equation}\label{V:b:eq:Pi}
       P_i=w_i E_i|_{E_i}
               +\sum_{\substack{\text{ordinary }ij\\j\in I_0}}
                         r_{ij}^{-1/2}w_j C_{ij},
               \qquad U_i=P_i+B_i .
\end{equation}
Omit the first term when $w_i=0$. The formula on an external sheet therefore contains only the
sum. On an external weak sheet $U_i=0$.

\begin{samepage}
\begin{lemma}[The zero sum on exceptional primes]\leavevmode\label{V:b:lem:sumzero}%
For arbitrary $w_i$ one has
\begin{equation}\label{V:b:eq:sumzero}
       \sum_i U_i^2=0,\qquad U_i\cdot C_{ij}=r_{ij}^{-1/2}U_j\cdot C_{ji}
\end{equation}
where the second identity holds on every ordinary edge with at least one end in $I_0$. On an
ordinary edge with both ends outside $I_0$, a nonzero intersection with either $U_i$ or $U_j$
forces rationality and the same identity.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{V:proof:b:lem:sumzero}
For $B_i$ the intersection identity is \eqref{V:b:eq:transferid}, or both sides are zero. For
$P_i$ the terms in $w_i,w_j$ match by restriction of ambient divisors and reciprocity of the
ratios. A term involving a third $w_l$ occurs at a fully ordinary triple and matches by the
product rule for the ratios. Indeed a saddle-node triple has only one ordinary axis. If both
ends are outside $I_0$ a contribution of this last kind forces rationality of the edge because
both edges to $l\in I_0$ are rational. The same is true for a contribution from the $B_i$ by
Lemma~\ref{V:b:lem:transfer}.

Expand the self-restriction in $P_i$ by \eqref{V:b:eq:self} on $I_0$. At an ordinary edge with at
least one end in $I_0$ the resulting coefficient on side $i$ is $r_{ij}^{-1/2}w_j-r_{ij}w_i$.
In $\sum_i P_i\cdot U_i$, pair the two sides using the intersection identity just proved. With
$r=r_{ij}$ the combined coefficient of $U_j\cdot C_{ji}$ is
\[
             r^{-1/2}(r^{-1/2}w_j-rw_i)+\sqrt r\,w_i-w_j/r=0.
\]
There is no missing boundary term because the sum includes the external sheets. Taking $B_i=0$
gives $\sum_i P_i^2=0$ as well. Together with $\sum_i B_i^2=0$ these identities give $\sum_i
U_i^2=0$.
\end{proof}

Use Lemma~\ref{V:b:lem:matrix} on $I_0$ with weights $s_{ij}=r_{ij}^{-1/2}$ on ordinary edges,
omitting other edges. Solve
\begin{equation}\label{V:b:eq:Ui}
                           U_i\cdot H_1=0\qquad(i\in I_0).
\end{equation}
The matrix is \eqref{V:b:eq:matrix} and the right side is $B_i\cdot H_1\ge0$. Thus $w_i\ge0$,
strictly positive throughout each connected ordinary component of $I_0$ receiving some nonzero
$B_i$.

\begin{samepage}
\begin{proposition}[Equality in the Hodge index argument]\leavevmode\label{V:b:prop:Hodge}%
For the solution of \eqref{V:b:eq:Ui} all the squares $U_i^2$ are zero. More precisely,
\begin{enumerate}
\item $U_i\equiv0$ on $I_0$, and $U_i=0$ as a divisor on each external separatrix.
\item On $I_1$ a nonzero $U_i$ is numerically a positive multiple of $K_i$.
\item On $I_2$ a nonzero $U_i$ is nef. In any nonzero rational numerical relation obtained by
applying a rational linear functional to the coefficients of \eqref{V:b:eq:self} modulo $\QQ$, the
positive and negative parts are numerically positive multiples of $U_i$.
\end{enumerate}
\end{proposition}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{V:proof:b:prop:Hodge}
For $i\in I_0$ the Hodge index theorem gives $U_i^2\le0$ by \eqref{V:b:eq:Ui}. On external
separatrices we have negative definiteness or the zero divisor. For $i\in I_1$ the effective
divisor $U_i$ misses $\Supp K_i$. An incident ordinary edge from $I_0$ cannot meet that
support by \eqref{V:b:eq:Kcompare}, and a strong axis cannot meet a weak axis on the same surface.
Thus $U_i$ is orthogonal to the nonzero nef isotropic class $K_i$, giving $U_i^2\le0$.

For $i\in I_2$ the effective divisor $U_i$ is disjoint from every irrational corner. A strong
contribution meeting an ordinary edge forces rationality by \eqref{V:b:eq:oneweak}. An ordinary
edge from $I_0$ meeting an irrational edge would propagate irrationality to that $I_0$ surface
at a fully ordinary triple.

Reduce \eqref{V:b:eq:self} modulo $\QQ$ on the coefficients, that is, in the tensor product of the
rational numerical divisor space with $\CC/\QQ$ over $\QQ$. Choose a rational linear
functional on $\CC/\QQ$ nonzero on a given irrational ratio. The resulting nontrivial relation
has numerically equivalent nonzero effective positive and negative parts, since intersection
with an ample divisor forbids a relation of just one sign. Each part has nonnegative square by
intersection with the other. Orthogonality to such a class gives $U_i^2\le0$ by Hodge index.

The sum in \eqref{V:b:eq:sumzero} now forces every square to vanish. The equality cases on $I_0$
and on the external separatrices prove (i). On $I_1$ the equality case for the orthogonal
complement of $K_i$ gives (ii). On $I_2$ each nonzero part of a relation is orthogonal to the
nonzero isotropic $U_i$ and has nonnegative square, so is numerically proportional to $U_i$.
The factor is positive by ampleness. The effective representatives with no common components
imply nefness.
\end{proof}

\subsection{Continuing the path}\label{V:sub:continuing-path}
Suppose $i\in I_1$ receives $U_i\ne0$. Write $U_i\equiv u_iK_i$ with $u_i>0$. On any ordinary
$C_{ih}$ meeting $K_i$, equation~\eqref{V:b:eq:Kcompare} gives $h\in I_1$. By
Lemma~\ref{V:b:lem:sumzero}, this edge is rational and
\[
            u_i(K_i\cdot C_{ih})
              =r_{ih}^{-1/2}u_h(K_h\cdot C_{hi}),
                         \qquad u_h=\sqrt{r_{ih}}\,u_i .
\]
In particular $U_h\ne0$, as used here to write $u_h$. Thus all the surfaces in $I_1$ with
$U_i\ne0$ give data satisfying \eqref{V:b:eq:transport} with $t_i=u_i^2$. If $U_i$ contains a
horizontal curve, $K_i$ has a horizontal component by intersection with $H=f^*\OO_X(1)$. Its
image is the same curve $B$ since $E_i$ has image $B$. This gives the entire second choice of
data for \eqref{V:b:eq:transfer}, including any surfaces away from the slice.

Start now with a horizontal component on the assumed external weak separatrix. Use the first
choice of data and pass to its strong side $j$. This side is compact by
Proposition~\ref{V:b:prop:Hodge}(i), since all summands of $U_j$ on an external sheet are
nonnegative. The same holds for every subsequent transfer. If $j\notin I_0$, $U_j$ is
effective and contains this horizontal curve.

If $j\in I_0$, take the connected subtree of horizontal ordinary edges in $I_0$ containing the
vertex just reached on the slice. All its weights $w$ are positive. There must be a horizontal
ordinary edge from this subtree to a vertex outside it, allowing for the moment an external
sheet. Otherwise restrict \eqref{V:b:eq:self} to the general ruling fibers in the subtree. Only
ordinary edges of the subtree contribute since the saddle-node indices on these surfaces are
zero. Choose positive numbers $a_j$ on the vertices with $a_l=r_{jl}a_j$ along its edges,
possible because it is a tree. The restriction equations say that the intersection matrix of
these exceptional curves on the slice kills the vector $a$. Indeed the self-intersection of
the curve of $E_j$ is the degree of $E_j|_{E_j}$ on that fiber, and off-diagonal entries count
the ordinary intersections. There is no saddle-node edge between two $I_0$ vertices. This
contradicts negative definiteness of the principal submatrix of the exceptional intersection
matrix.

Follow the simple path in the subtree to such an exit. Its other end cannot be external since
the positive $w$ would give a nonzero contribution there. We arrive at a surface $i$ outside
$I_0$ with a horizontal component of $U_i$. At $i\in I_1$ we have just seen how to transfer
along a horizontal component of $K_i$. This cannot reverse the incoming edge, which was
ordinary or strong on $i$. At $i\in I_2$ choose a nonzero part of an irrational relation in
Proposition~\ref{V:b:prop:Hodge}(iii). It is proportional to $U_i$, so contains a horizontal
irrational corner. Again this edge is different from the incoming one.

We record the restriction on triples where we begin to follow an irrational corner.

\begin{samepage}
\begin{lemma}[Intersecting irrational corners]\leavevmode\label{V:b:lem:positive}%
Let $i\in I_2$ with $U_i\ne0$. At two intersecting irrational corners on $E_i$ the images of
their ratios in $\CC/\QQ$ are positive rational multiples of one another. Every triple on an
irrational corner of $E_i$ is fully ordinary and its three weights span a two-dimensional
rational vector space.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{V:proof:b:lem:positive}
Otherwise a rational linear functional gives opposite signs on the two images. The
corresponding parts of the relation intersect positively, impossible since both are
proportional to $U_i$ and $U_i^2=0$. This proves the first assertion by separation in the
rational span of the two images. A saddle-node triple with irrational ordinary ratio would
require $E_i$ to be weak by \eqref{V:b:eq:oneweak}, contrary to $i\in I_2$. At a fully ordinary
triple normalize the weight of $i$ to one. The first assertion gives rational rank two if both
other ratios are irrational, and the same rank is immediate if one is rational.
\end{proof}

The remaining difficulty is at the far end of a horizontal irrational edge. The class $U$
there can be zero, so Lemma~\ref{V:b:lem:positive} need not apply at that end. The next section
supplies a continuation rule in precisely this situation.

\section{Continuation across an irrational corner}\label{V:b:sec:irrational}
\currentsection{Continuation across an irrational corner}

We keep the hypotheses and notation of \sect{V:b:sec:weak}. Suppose we enter a horizontal
irrational corner on a surface where Lemma~\ref{V:b:lem:positive} applies. How can we leave the
surface at the other end, where $U_i$ may vanish? We shall attach an interval to the corner
and transport a condition from one endpoint to the other. All incidences refer to the fixed
threefold. The point blowups used to analyze numerical relations take place on individual
surfaces only.

\subsection{Intervals of rays}\label{V:sub:intervals-rays}
To each irrational ordinary corner $ij$ associate the rational plane
\[
                   V_{ij}=\QQ\,1+\QQ\,r_{ij}\subset\CC .
\]
In $V_{ij}\otimes_\QQ\RR$ take the closed interval of positive rays in the cone generated by
$1,r_{ij}$ with nonnegative coefficients. Its ends are labeled $i,j$. We use the scalar
extension of the abstract rational plane even for a real irrational ratio. Multiplication by
$r_{ji}$ identifies the two descriptions from the opposite ends. A ray is rational if it has a
generator in the rational plane.

At a fully ordinary triple of rational rank two identify the corresponding planes using the
three weights $\lambda_i,\lambda_j,\lambda_l$. Their nonnegative cone in the real scalar
extension is pointed. Indeed any nonzero nonnegative real relation there would give a nonzero
nonnegative rational relation by rational linear algebra, contrary to simplicity. Thus the
three rays are ordered in a common arc. If there are three different rays, pair the long
interval by equality of rays with the two successive shorter intervals on their respective
parts. If there are just two different rays, pair the two nontrivial intervals throughout. A
rational edge contributes only one ray. Each pairing is projective in rational coordinates and
is induced in the local descriptions by multiplication by a nonzero complex number.

\begin{samepage}
\begin{definition}[States on an interval of rays]\leavevmode\label{V:b:def:state}
A \emph{state} is a rational point of one interval with a choice of side in that interval,
that is, a one-sided germ. At an endpoint only the side into the interval is available. The
\emph{orbit} of a state consists of all germs obtainable from it by finitely many pairings.
Call it \emph{admissible} if it is finite and every triple incident with every interval used
by it is fully ordinary of rational rank two. An interval without triples is allowed.
\end{definition}
\end{samepage}

\begin{figure}[!ht]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(296,68)
 \put(22,48){\line(1,0){252}}
 \put(22,48){\circle*{3.3}}\put(274,48){\circle*{3.3}}
 \put(133,48){\circle{4.5}}
 \put(22,57){\makebox(0,0){$j$}}
 \put(133,57){\makebox(0,0){$i$}}
 \put(274,57){\makebox(0,0){$l$}}
 \put(22,19){\line(1,0){106}}\put(138,19){\line(1,0){136}}
 \put(22,19){\circle*{3.3}}\put(128,19){\circle*{3.3}}
 \put(138,19){\circle*{3.3}}\put(274,19){\circle*{3.3}}
 \put(22,8){\makebox(0,0){$j$}}\put(128,8){\makebox(0,0){$i$}}
 \put(138,8){\makebox(0,0){$i$}}\put(274,8){\makebox(0,0){$l$}}
 \put(73,33){\makebox(0,0){$\updownarrow$}}
 \put(208,33){\makebox(0,0){$\updownarrow$}}
 \put(128,48){\vector(-1,0){24}}\put(138,48){\vector(1,0){24}}
 \put(128,19){\vector(-1,0){24}}\put(138,19){\vector(1,0){24}}
\end{picture}
\caption{The middle ray $i$ on the interval $jl$. Its two sides pair with distinct endpoint
germs at $i$.}\label{V:b:fig:rays}
\end{figure}

At a rank-two triple each state has a unique partner. Figure~\ref{V:b:fig:rays} shows why one must
specify the side at a middle ray.

To give the rule at $i$ in coordinates, normalize the triple to $1,r_{ij},r_{il}$, assume
$r_{ij}$ irrational, and write
\begin{equation}\label{V:b:eq:ab}
                         r_{il}=a+b\,r_{ij},\qquad a,b\in\QQ .
\end{equation}
The three rays are generated in the abstract plane by $(1,0),(0,1),(a,b)$. The endpoint at $i$
on $ij$ has the following pairings.
\begin{enumerate}
\item If $b>0$, it pairs with the endpoint at $i$ on $il$. The other two rays are on the same
side of the first, including the case $a=0$ when they coincide. The two ratios on $i$ are
positive multiples modulo $\QQ$.
\item If $b=0$, necessarily $a>0$. The rays of $i,l$ coincide and the germ pairs with the
endpoint at $l$ on $lj$, where $r_{lj}=r_{ij}/a$. This is passage through a rational corner.
\item If $b<0$, necessarily $a>0$ by simplicity, and
\[
               (1,0)=\frac{-b}a(0,1)+\frac1a(a,b).
\]
The ray of $i$ lies strictly between the others. The endpoint at $i$ on $ij$ pairs with the
interior germ on $jl$ pointing toward $j$. The endpoint at $i$ on $il$ pairs with the other
side there. Changing the side on $jl$ exchanges the two opposite directions modulo $\QQ$ at
$i$.
\end{enumerate}
Away from the three labeled rays a pairing identifies neighborhoods of interior points.

\subsection{Motion to the next endpoint}\label{V:sub:motion-next-endpoint}

\begin{samepage}
\begin{lemma}[Advancing an admissible orbit]\leavevmode\label{V:b:lem:advance}%
Starting at an admissible state, one may move all states of the orbit simultaneously in their
indicated directions until at least one reaches an original endpoint. At the limiting
positions the germs pointing back form an admissible orbit. On a fixed interval there are only
finitely many such limiting positions, even as the initial state varies.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{V:proof:b:lem:advance}
First, there is no ambiguity of parameters around a closed sequence of pairings. The composite
is induced by multiplication by some nonzero complex number in the original rational plane. It
fixes a rational ray. For a rational generator $v\in\CC^*$ the image is $qv$ with $q$ positive
rational, since both vectors are rational and on the same ray. The multiplier itself is
therefore $q$, so the projective map is the identity. Here
we have used $v\ne0$ in $\CC$ before extending scalars.
This argument also covers real irrational ratios, for which
the abstract real plane should not be identified with its
image under the map to $\CC$. Any two paths to one state give the same
projective germ.

Use position in the initial interval as a parameter and transport it by these maps to every
member of the finite orbit. Initially all pairings hold on a common one-sided interval.
Continue the finitely many projective maps along the ray arcs until one reaches the end of a
required paired subinterval or of a whole interval. This occurs at positive distance in the
initial parameter, since the list is finite, and no later than its own endpoint. A split at
the middle of a long interval is an endpoint of one of the paired short intervals. Thus an
original endpoint is always reached and all positions at this time are rational.

Take the germs pointing back. The pairings on the open arcs just traversed show that these
limiting germs are closed under every pairing and connected by those pairings. The choice of
side handles coinciding positions. One keeps the finitely many
transported copies until the limiting germs are taken. Coincidence
of positions along the way need not define a new rule of
transport. At the limit every incident triple still pairs the
backward germ along the same last open subarc. Thus the resulting
germs form an admissible orbit.

Finally every such orbit contains an original endpoint with its unique inward germ. There are
finitely many such germs. The union of the finite orbits among them is finite, proving the
last assertion.
\end{proof}

It remains to show that at an interior stopping position we can change the side and preserve
admissibility. Finiteness of the backward orbit by itself does not imply this.

\begin{samepage}
\begin{lemma}[Initial admissibility]\leavevmode\label{V:b:lem:initial}%
If $i\in I_2$ and $U_i\ne0$, every irrational endpoint germ at $i$ has admissible orbit.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{V:proof:b:lem:initial}
By Lemma~\ref{V:b:lem:positive} all triples in question are fully ordinary of rank two. At a
crossing with another irrational edge on $i$, the two ratios are positive multiples modulo
$\QQ$, so the paired germ is again at $i$. At a crossing with a rational edge $ih$ it is an
irrational endpoint at $h$.

In the latter case $U_i\cdot C_{ih}>0$. Indeed a part of an irrational relation containing the
first irrational edge is proportional to $U_i$ by Proposition~\ref{V:b:prop:Hodge} and meets the
corner $C_{ih}$ without containing it. Recall that rationality here refers to the index, with
no condition on the genus of $C_{ih}$. The end $h$ is neither external nor in $I_0$ since it
is incident with an irrational edge. Lemma~\ref{V:b:lem:sumzero} gives $U_h\cdot C_{hi}>0$. If
$h\in I_1$, Proposition~\ref{V:b:prop:Hodge}(ii) would give $K_h\cdot C_{hi}>0$, forcing $i\in
I_1$ by \eqref{V:b:eq:Kcompare}. Thus $h\in I_2$ with $U_h\ne0$. Repeating the argument keeps
every pairing among this finite set of endpoints.
\end{proof}

\subsection{The numerical relation at an arbitrary admissible endpoint}\label{V:sub:numerical-relation-arbitrary-admissible-endpoint}
Let an admissible orbit contain an endpoint at $i$. Necessarily $i\in I_1\cup I_2$. Write
$v_j$ for the image of $r_{ij}$ in the rational vector space $\CC/\QQ$. On $E_i$ start with
the corresponding irrational curve and form its connected block of irrational curves joined by
crossings at which the two $v_j$ are positive multiples of each other. Every endpoint of this
block at $i$ is in the orbit, by the first rule of \eqref{V:b:eq:ab}. In particular all triples on
these curves are fully ordinary of rank two, and the block misses $\Supp K_i$.

Each crossing of this block with an irrational curve outside it has vectors that are negative
rational multiples of each other. We call it an \emph{opposite crossing}. By the third rule of
\eqref{V:b:eq:ab} it pairs an endpoint at $i$ with an interior germ of the opposite edge.

\begin{samepage}
\begin{lemma}[Restrictions at an admissible endpoint]\leavevmode\label{V:b:lem:blocks}%
For a block reached in this way the following assertions hold.
\begin{enumerate}
\item If $i\in I_1$ there is no opposite crossing. The divisor of the block, weighted by the
positive rational multiples of a common direction, is numerically a positive multiple of
$K_i$.
\item If $i\in I_2$, after separating the opposite crossings of the reached block by point
blowups on $E_i$, all connected blocks of nonzero coefficient vectors have proportional
numerical classes with their corresponding positive weights. Each contains an original curve.
There are at least two blocks.
\item In (ii), if any separation was necessary there are exactly two blocks. The original
irrational ratios on $i$ belong to one rational plane containing $1$ and occur in two opposite
directions modulo $\QQ$. Each sign on the original surface is connected through same-sign
crossings. If no separation was necessary, all intersecting irrational ratios on $i$ are
positive multiples modulo $\QQ$.
\end{enumerate}
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{V:proof:b:lem:blocks}
Reduce \eqref{V:b:eq:self} modulo $\QQ$ on its coefficients and change sign. The resulting
numerical relation has vector coefficients $v_j$ on the irrational axes, and its other
possible terms are on $K_i$. Blow up the opposite crossings of the reached block on this
surface alone, pulling back the relation. A new exceptional curve has coefficient vector the
sum of the two incident vectors. Continue at opposite crossings until a zero vector separates
the signs. This terminates by the subtractive Euclidean algorithm on the two rational absolute
coefficients after clearing denominators. The last exceptional curve has coefficient zero and
meets one curve of each sign. Operations at different original crossings are disjoint.

Take the strict curves of the original block and the attached exceptional curves of its sign.
Their vectors are positive rational multiples of a single vector. Denote by $P$ the connected
effective divisor with these scalar multiplicities. All other curves with nonzero coefficient
vector are disjoint from $P$, by the rank-two condition at the original axes and the
separation just performed. Intersect the pulled-back vector relation with each component of
$P$. We obtain
\begin{equation}\label{V:b:eq:block}
                  P\cdot C=0\quad(C\subset\Supp P),\qquad P^2=0 .
\end{equation}
In particular $P$ is nef.

For $i\in I_1$ the total pullback of $K_i$ is nonzero, isotropic and orthogonal to $P$. By
Hodge index it is numerically proportional to $P$. If any separation had been necessary, $P$
would meet the last zero-coefficient exceptional curve positively, whereas a total pullback
has degree zero on it. This proves (i).

For $i\in I_2$ apply arbitrary rational linear functionals to the pulled-back vector relation.
Every curve with nonzero coefficient vector is orthogonal to $P$ by disjointness or
\eqref{V:b:eq:block}. The positive and negative parts of any nonzero resulting relation are
effective with nonnegative square. Hodge index makes each proportional to $P$. Therefore any
two intersecting nonzero vectors must be positive multiples of each other. A functional
separating their signs would otherwise give two parts with positive intersection. As in
\eqref{V:b:eq:block}, every connected block of nonzero vectors, with scalar weights along its own
direction, has zero intersection with all its components. Its class is consequently
proportional to $P$.

There must be at least two blocks, since a nonzero effective divisor in a single direction
cannot give the zero vector relation. Every block contains an original curve, as the nonzero
exceptional curves introduced during separation are attached to strict curves of their sign.
If a separation occurred, every block meets the last zero-coefficient exceptional curve there
by proportionality to $P$. This curve meets only the two sides, so there are exactly two
blocks, in opposite directions. The separating chains cannot join distinct original curves of
the same sign. This proves all the assertions, including the last one when there was no
modification.
\end{proof}

\begin{samepage}
\begin{lemma}[Paired passages through a rational corner]\leavevmode\label{V:b:lem:contact}%
At a paired passage through a rational corner $ih$ the two endpoints have the same type $I_1$
or $I_2$. In type $I_2$ a rational corner meeting one block meets every block on the same
surface. In type $I_1$ it meets every reached block on that surface.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{V:proof:b:lem:contact}
The contact of a rational corner with a block is unaffected by the separations, which occur
only at crossings of two irrational curves. The assertions about meeting all the indicated
blocks follow by numerical proportionality in Lemma~\ref{V:b:lem:blocks}. A meeting of a reached
block with $C_{ih}$ gives a paired endpoint on $h$ since the rays of $i$ and $h$ coincide.
Thus the same analysis applies at $h$. If $i\in I_1$, then $K_i\cdot C_{ih}>0$, giving $h\in
I_1$ by \eqref{V:b:eq:Kcompare}. The reverse implication is identical.
\end{proof}

\subsection{Reversing the side at an interior position}\label{V:sub:reversing-side-interior-position}
The numerical information now has a precise use. At a middle ray, switching sides replaces an
endpoint on one block by an endpoint on a block of the opposite sign. We must check that the
new endpoints still belong to finite orbits.

\begin{samepage}
\begin{proposition}[Reversal at an interior germ]\leavevmode\label{V:b:prop:reverse}%
Suppose an admissible orbit contains an endpoint and an interior germ. Reversing the side of
any interior germ in the orbit gives a germ with admissible orbit. In particular the opposite
endpoint of an interval starting at an admissible endpoint is admissible.
\end{proposition}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{V:proof:b:prop:reverse}
Join the endpoint germs of the orbit using only pairings between endpoints. Each connected
part so obtained has a pairing to an interior germ, since the entire orbit is connected and
contains an interior germ. This pairing occurs at an opposite crossing. By
Lemmas~\ref{V:b:lem:blocks} and~\ref{V:b:lem:contact} every endpoint in the part has type $I_2$.

On the surface of the opposite crossing, all irrational ratios have one direction up to sign
modulo $\QQ$. All endpoint germs of the reached sign are in the same connected part by the
two-block conclusion of Lemma~\ref{V:b:lem:blocks}. We claim that these two properties propagate
throughout the part. Indeed, at a paired passage through a rational corner $ih$, all blocks on
$h$ meet $C_{hi}$ by Lemma~\ref{V:b:lem:contact}. At every such meeting the ratio on $h$ is the
corresponding ratio on $i$ divided by the positive rational $r_{ih}$. Thus all directions on
$h$ coincide up to sign with the direction on $i$. Every block on $h$ of the transported sign
has a contact with a block on $i$ of that sign. The endpoint germs at this contact are paired.
Within each block all its endpoints at the given surface are connected by same-sign crossings.
This proves the claim by induction along the part. Both signs are allowed to occur in the
orbit by different paths.

Form a finite set of germs by the following two rules.
\begin{enumerate}
\item For every interior germ of the original orbit take the opposite side at the same
position.
\item For each sign of endpoint germs of the original orbit on a surface take all endpoint
germs there of the opposite sign.
\end{enumerate}
Both signs occur among the irrational curves of each such surface by the vector relation and
the common direction up to sign. The intervals of the new set have only fully ordinary
rank-two triples. For the added endpoints this follows from the common rational plane and
$i\in I_2$, since a saddle-node triple with irrational ordinary ratio would require $i$ to
have a weak axis.

We check closure under every pairing. At paired interior positions both sides change together.
At a middle ray, reversing the side of the long interval pairs it to the opposite sign at the
same middle vertex. Conversely a new endpoint pairing to an interior position comes from such
a middle ray, since every endpoint of the old sign was present. A same-sign pairing within a
surface remains in the new set. Finally, at a rational contact every block of the old sign met
that contact by proportionality. Thus the opposite surface was reached with the old sign and
all the required germs of the opposite sign there have been included. These exhaust the local
rules. The finite set is closed, so every germ in it has admissible orbit.

Starting at the initial endpoint apply Lemma~\ref{V:b:lem:advance}. Whenever the chosen interval
stops at an interior position, its backward orbit contains both an interior germ and an
endpoint. The result just proved allows us to reverse the side and move forward again.
Position increases strictly in the chosen orientation, and there are only finitely many
stopping positions. We reach the other endpoint with admissible orbit.
\end{proof}

\subsection{The next horizontal edge}\label{V:sub:next-horizontal-edge}
We now return to the exceptional curves on the transverse slice. At the far end of the edge
just crossed we must either resume the transfer of a polar divisor or continue along another
irrational corner.

\pagebreak[1]
\begin{samepage}
\begin{lemma}[Arrival along a horizontal edge]\leavevmode\label{V:b:lem:arrival}%
Arrive along a horizontal irrational corner at an admissible endpoint on $E_i$.
\begin{enumerate}
\item If $i\in I_1$, there are data of the second kind in \eqref{V:b:eq:transport} with a
horizontal component of $K_i$.
\item If $i\in I_2$, there is a different horizontal irrational corner with admissible
endpoint at $i$.
\end{enumerate}
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{V:proof:b:lem:arrival}
For (i) the orbit consists only of endpoints on $I_1$. Indeed Lemma~\ref{V:b:lem:blocks} excludes
opposite crossings, and Lemma~\ref{V:b:lem:contact} preserves the type. The local rules imply that
the directions modulo $\QQ$ are all positive multiples of one fixed vector. At each surface
$h$ in the orbit let $P'_h$ be the divisor of all its reached axes, with weights measured
relative to this \emph{same} vector. By Lemma~\ref{V:b:lem:blocks}(i) we have $P'_h\equiv u_hK_h$
with $u_h>0$, adding the multiples for separate blocks.

Every ordinary edge $C_{hl}$ meeting $K_h$ also meets $P'_h$. It must be rational. In fact a
contact with an irrational edge would either place that edge in the same reached block, which
misses the polar support, or give an opposite crossing. Both are impossible. At a rational
contact the paired endpoint lies on $l$. The ratios in the paired contributions differ by the
factor $r_{hl}$, by \eqref{V:b:eq:ab} with $b=0$. Pairing in both directions therefore gives
\[
               P'_h\cdot C_{hl}=r_{hl}P'_l\cdot C_{lh}.
\]
By \eqref{V:b:eq:Kcompare} we have $u_h=r_{hl}u_l$. Taking $t_h=1/u_h$ gives \eqref{V:b:eq:transport}
on the whole selected collection. A horizontal curve occurs in $P'_i$, hence also in $K_i$ by
intersection with $H$.

For (ii) suppose first that the orbit contains an interior position. The proof of
Proposition~\ref{V:b:prop:reverse} gives admissibility of the endpoints of the opposite sign on
$i$, and such a sign occurs. On the modified surface every block of that sign is numerically
proportional to the incoming block. Pair with the pullback of $H$. The incoming block contains
a horizontal curve, and the added exceptional curves map to points. Thus an opposite block
contains an original horizontal curve. Its edge differs from the incoming one.

If the orbit contains only endpoints there are no opposite crossings on the reached blocks. No
modification is needed in Lemma~\ref{V:b:lem:blocks}, so on every reached surface all intersecting
irrational ratios are positive multiples modulo $\QQ$. In fact every irrational endpoint there
is admissible. Pairings within a surface stay at endpoints. For passage through a rational
contact the originally reached block meets the same rational corner by proportionality, so the
other surface was reached in the original orbit and has the same properties. All pairings
remain among the finitely many endpoints on these surfaces. Choose a horizontal curve in any
other block by the same numerical argument as before. Such a block exists by
Lemma~\ref{V:b:lem:blocks}(ii).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{V:b:prop:boundary}]\leavevmode\phantomsection\label{V:proof:b:prop:boundary}
Assume there is no invariant algebraic surface and the curve conclusion fails. Any external
separatrix whose matrix is not negative definite has a weak axis by
Lemma~\ref{III:lem:semineg}, Lemma~\ref{III:lem:converge},
Proposition~\ref{V:prop:formalonly} and
Lemma~\ref{III:lem:specialize}. Choose a horizontal component of
its irregular divisor and the corresponding transverse forest of \sect{V:b:sec:weak}. The first
transfer enters a compact surface. No later transfer can end on an external sheet by
Proposition~\ref{V:b:prop:Hodge}.

In $I_0$ follow the simple path to an exit constructed in \sect{V:b:sec:weak}. At $I_1$ use a
horizontal weak axis for the new transfer, by \sect{V:b:sec:weak} or Lemma~\ref{V:b:lem:arrival}(i).
The incoming axis was strong or ordinary there. At $I_2$ the first horizontal irrational edge
differs from the strong or rational ordinary incoming edge and has admissible endpoint by
Lemma~\ref{V:b:lem:initial}. Each passage across an irrational edge is justified by
Proposition~\ref{V:b:prop:reverse}. At its far end Lemma~\ref{V:b:lem:arrival} supplies a further edge
distinct from the incoming one. Movement in the interval is only the justification for
crossing that single edge of the forest.

These choices would give an infinite path without immediate reversal in a finite forest. This
contradiction excludes the external weak separatrix and proves the proposition.
\end{proof}

\section{The correction on exceptional primes}\label{V:b:sec:exceptionalweights}
\currentsection{The correction on exceptional primes}

For clarity we give the variant of the proof of
Lemma~\ref{III:lem:weights} obtained using
Lemma~\ref{V:b:lem:matrix}. This makes explicit how the exceptional
case fits into Proposition~\ref{V:b:prop:correction}.
Assume there is no invariant surface on $\PP^3$ and all
the external matrices are negative definite. Take the
notation of \S\ref{III:sec:weights}.
The ordinary traces $T_a$ have positive rational ratios
$r_a$ on their compact sides. A block is a connected
component of their union. Their external intersection matrix
$Q$ is negative definite. Give each block one variable $z$
and denote its value at $a$ by $z_a$.

Write $I$ for the set of marked surfaces, initially
$I_1\cup I_2$. During the construction we maintain the
following condition. Every marked surface carries an effective
nonzero divisor of nonnegative square disjoint from ordinary
traces and from ordinary edges to the unmarked surfaces. For $I_1$ take $K_i$ by
\eqref{V:b:eq:Kcompare}. For $I_2$ take either part of the
irrational relation as in the proof of
Proposition~\ref{V:b:prop:Hodge}. There is no need for a
nonzero $U_i$ in this observation. The ratio product excludes
the indicated crossings. Put $w_i=0$ on marked surfaces
and use free $w_i$ on the other surfaces. Write
\[
\begin{aligned}
 D_i&=w_i E_i|_{E_i}
       +\sum_{\text{ordinary corners }ij,\ j\text{ unmarked}}
                       r_{ij}^{-1/2}w_j C_{ij}
       +\sum_{a:i(a)=i} r_a^{-1/2} z_aT_a,\\
 \xi_a&=\sqrt{r_a}\,w_{i(a)}-z_a/r_a .
\end{aligned}
\]
Lemma~\ref{III:lem:weighted} gives
$\sum D_i^2=-\xi^{\mathsf t}Q\xi$ by pairing the two
directions at each incidence, including the exterior side
of a trace. The cancellation is the same as in
Lemma~\ref{V:b:lem:sumzero}. Here is the resulting weight
calculation when all compact primes are exceptional.

\begin{samepage}
\begin{lemma}[Weights for the exceptional surfaces]\leavevmode\label{V:b:lem:weights}%
There are nonnegative rational numbers $y_i$ on the exceptional primes with the following
properties.
\begin{enumerate}
\item Each surface of positive weight belongs to $I_0$. Every ordinary neighbor of such a
surface has positive weight and $y_j=r_{ij}y_i$ along their corner.
\item Every ordinary trace has $r_a y_{i(a)}=1$.
\item Each connected component of the union of the positive surfaces contains exactly one
trace block.
\end{enumerate}
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{V:proof:b:lem:weights}
Impose $D_i\cdot H_1=0$ at each unmarked surface using Lemma~\ref{V:b:lem:matrix} with multipliers
$r_{ij}^{-1/2}$ on ordinary edges between unmarked surfaces. This is solvable for arbitrary
independent $z$ on the blocks. Hodge index gives $D_i^2\le0$ on unmarked surfaces and the same
inequality on marked surfaces by orthogonality to the divisor provided by the marking.
Equation~\textup{(\ref{III:eq:weighted})} and negative definiteness imply
\begin{equation}\label{V:b:eq:zeta}
                    \xi=0,\qquad D_i\equiv0\quad(i\notin I).
\end{equation}

If for one such solution some unmarked $D_i$ has a nonzero coefficient in its expanded
expression, mark all such surfaces for this solution. We verify the marking condition on the enlarged set. The trace
coefficients are zero by \eqref{V:b:eq:zeta}. The remaining nonzero coefficients at a newly marked
$i$ give a nontrivial real numerical relation among ordinary corners. Both effective parts are
nonzero by intersection with an ample divisor, and each has nonnegative square by equivalence
to the other.

A corner $ij$ with nonzero coefficient cannot meet an ordinary trace. At that crossing the two
equations $\xi=0$ give $w_j=r_{ij}^{3/2}w_i$ by the triple rule, forcing its coefficient to
vanish. Nor can it meet an ordinary corner to a surface $l$ still unmarked after the
enlargement. At that fully ordinary triple the two zero coefficients out of $l$ again give
$w_j=r_{ij}^{3/2}w_i$. Thus either part of the relation supplies the required disjoint
divisor. Previously marked surfaces retain the condition as the
unmarked set shrinks.

Repeat, choosing the ample divisor afresh when necessary. The process terminates since the
number of surfaces is finite. At termination solutions exist for arbitrary $z$ and satisfy
\begin{equation}\label{V:b:eq:weightsw}
        w_j=r_{ij}^{3/2}w_i,\qquad
        z_a=r_a^{3/2}w_{i(a)} .
\end{equation}
The first identity holds on ordinary corners out of unmarked surfaces and the second at all
ordinary traces.

No ordinary trace can lie on a marked surface. In the graph of ordinary corners on the
unmarked surfaces, a component carrying a trace has no ordinary edge to a marked surface and
carries just one trace block. Indeed set $z=1$ on one block and zero on all others and
propagate \eqref{V:b:eq:weightsw}. Conversely all surfaces supporting one block lie in the same
graph component, since two meeting ordinary traces belong to a fully ordinary triple.

On each such component take $z=1$ on its block. Then $w_i>0$ throughout the component. Put
$y_i=w_i^{2/3}$ there, and $y_i=0$ outside these components. Equation~\eqref{V:b:eq:weightsw}
gives $y_j=r_{ij}y_i$ and $r_a y_{i(a)}=1$, proving rationality by propagation from a trace.
Two positive surfaces cannot meet along a saddle-node axis since one of them would be weak.
This proves (iii) for the union of surfaces as well as for the graph.
\end{proof}

Use $\Delta=\sum y_i E_i$. The restriction and residue
calculations of Propositions~\ref{III:prop:log}
and~\ref{III:prop:square} now give the zero condition
and \eqref{V:b:eq:num} for these particular weights. Indeed
those calculations use exactly the three properties in
Lemma~\ref{V:b:lem:weights}. To see that the ensuing vanishing
also applies to these weights, use
\S\S\ref{III:sec:trace}--\ref{III:sec:lift}
on each connected positive component. The trace there
is one nonempty block, the corner ratios are $y_j/y_i$ and
the trace ratios are $1/y_{i(a)}$. These are the data of
the flat-section argument, including the paired case
of Corollary~\ref{III:cor:paired}. On exceptional surfaces
the real $(1,1)$ classes in the argument are divisor classes
already, since the surfaces are birational to a ruled surface
or a plane and have $H^{2,0}=0$. The rounded layers yield
$H^1(Z_j,\OO(-jL))=0$ for the same $Z_j=\lceil j\Delta\rceil$.
This recovers \eqref{V:b:eq:lift} by the restriction sequence.

\section{The connection criterion and the proof in dimension three}\label{V:b:sec:connection}
\currentsection{The connection criterion and the proof in dimension three}

Return to the whole divisor $E$, including its components of weight zero. We now use exactly
the hypotheses of Proposition~\ref{V:b:prop:criterion}. Thus $\alpha$ is nonvanishing in the
logarithmic bundle outside codimension at least three, and $A=L+\Delta$ satisfies
\eqref{V:b:eq:num} and \eqref{V:b:eq:lift}. For $H=f^*\OO_X(1)$ we have
\begin{equation}\label{V:b:eq:degreeA}
                         AH^2=LH^2=d+2>0
\end{equation}
since $f$ is an isomorphism along the inverse image of a general line. If an integral multiple
$mA$ with $m>0$ has two independent sections without common zeros, Lemma~\ref{V:b:lem:surface}
proves the criterion. We assume in this section that no such pencil exists.

\subsection{The classes to be lifted}\label{V:sub:classes-be-lifted}
Use the computation preceding
\textup{(\ref{III:eq:splittings})} in \S\ref{III:sec:connection}.
It needs only the codimension-three bound for the zeros.
In frames $\alpha_i=g_{ij}\alpha_j$, exterior division gives
$\dd\alpha_i=\eta_i\wedge\alpha_i$ and
$\dd\eta_i=\gamma_i\wedge\alpha_i$. With $g=g_{ij}$, the
regular coefficients $a=a_{ij}$ and $b=b_{ij}$ are given by
\[
 \eta_i-\eta_j-\dlog g=a\alpha_j,\qquad
 g\gamma_i-\gamma_j=\dd a+a\eta_j+b\alpha_j .
\]
The composition law makes $a_{ij}$ and $c_{ij}=b_{ij}-a_{ij}^2/2$
additive cocycles in frames indexed by $j$, of the lines
$-L$ and $-2L$, respectively. Depth extends their classes
$e_1,e_2$ to the smooth threefold. We want solutions
$f_j=a_{ij}+g f_i$, $t_j=c_{ij}+g^2 t_i$ with a bound on
both pole divisors together. Here the surjections
\eqref{V:b:eq:lift} by themselves suffice.

\subsection{Passing to integral coefficients}\label{V:sub:passing-integral-coefficients}
Use Lemma~\ref{III:lem:cover} on $Y$ to take a smooth projective finite Galois cover $\pi\colon\wh
Y\to Y$ adapted to the denominators in $\Delta$, with group $G$. Use the identity cover if the
coefficients are integral. The line $\wh A=\pi^* A$ is integral and $\wh A^2\equiv0$ by
projection. The actions on pullbacks and invariant divisors are the natural ones.

Lift $e_j$ by \eqref{V:b:eq:lift} to $H^1(Y,\OO_Y(-jL-\lceil j\Delta\rceil))$, pull back, and use
the equivariant inclusion
\[
               \pi^*\OO_Y(-jL-\lceil j\Delta\rceil)
                       \subset\OO_{\wh Y}(-j\wh A).
\]
The invariant classes so obtained give equivariant extensions
\begin{equation}\label{V:b:eq:extension}
        0\longrightarrow\OO_{\wh Y}\longrightarrow V_j
           \longrightarrow\OO_{\wh Y}(j\wh A)\longrightarrow0,
                      \qquad j=1,2 .
\end{equation}
For example, use cocycles of the lifted classes downstairs and the indicated inclusion in the
triangular transition matrices on the inverse image cover. This makes the section and quotient
map equivariant.

Choose an open $X_0\subset X$ with complement of codimension at least two over which $f$ is an
isomorphism, avoiding also the singular set and the images of the zeros of the logarithmic
covector. Over $X_0$ the extensions are equivariantly isomorphic to the pullbacks of the
original extensions of \textup{(\ref{III:eq:classes})}, since the coboundary identifications already hold
downstairs. A stabilizer above $X_0$ acts trivially on the fiber of each bundle, including at
branch points.

Choose an invariant integral ample class $H'$ on $\wh Y$ by summing translates. Put $\wh
H=\pi^*H$ and $P_n=H'+n\wh H$. For large $n$ these ample classes satisfy $\wh A P_n^2>0$ by
\eqref{V:b:eq:degreeA}. In \eqref{V:b:eq:extension} we have
\begin{equation}\label{V:b:eq:discr}
                     c_2(V_j)=0,\qquad c_1(V_j)^2\equiv0.
\end{equation}
Slopes below are with respect to $P_n^2$.

\subsection{The semistable case}\label{V:sub:semistable-case}

\begin{samepage}
\begin{lemma}[Descent of an equivariant unitary bundle]\leavevmode\label{V:b:lem:flatdescent}%
A $G$-equivariant unitary flat bundle on $\wh Y$ whose stabilizers act trivially on the fibers
above $X_0$ is equivariantly trivial as a flat bundle. Here the equivariant structure need
only be holomorphic.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{V:proof:b:lem:flatdescent}
Holomorphic maps of unitary flat bundles on a compact K\"ahler manifold are parallel, by the
Bochner identity for the flat Hom bundle. Hence $G$ preserves the flat structure. On a
sufficiently small invariant ball about a point above $X_0$ the stabilizer fixes the parallel
frame through its value at the point. Taking translates to the other points of the orbit gives
descent of the local system across the branch locus as well.

The descended local system on $X_0$ is constant. Indeed $X_0$ is simply connected by general
position, since a complex subset of codimension at least two has been removed from $\PP^3$.
Every loop upstairs can be moved off the deleted analytic set, so the invariant parallel frame
extends to $\wh Y$. Its equivariance extends by continuity.
\end{proof}

\begin{samepage}
\begin{proposition}[Semistability of either extension]\leavevmode\label{V:b:prop:semistable}%
If either $V_j$ is slope semistable for one of these polarizations, an integral positive
multiple of $A$ has two independent sections without common zeros.
\end{proposition}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{V:proof:b:prop:semistable}
Suppose first that $V_j$ is polystable. By the Hermitian--Einstein theorem \cite{UY}, the
stable summands admit Hermitian--Einstein metrics with the same Einstein constant. For a
projective formulation see \cite[Theorem~1.1]{CW}, using a very ample multiple of the
polarization. For the direct sum metric, \eqref{V:b:eq:discr} is the equality case of the
discriminant inequality. The Chern connection is therefore projectively flat
\cite[Theorem~4.4.7]{Kobayashi}. In particular $\End(V_j)$ is unitary flat. By
Lemma~\ref{V:b:lem:flatdescent} its full matrix algebra is parallel and $G$-invariant. Matrix
units give an equivariant isomorphism $V_j\simeq B\oplus B$
for a line bundle $B$. Explicitly the two diagonal idempotents
split the bundle into invariant image lines. The two off-diagonal
units identify these lines equivariantly. The algebra relations
hold everywhere since they are parallel and hold in one fiber.

We show that a semistable nonpolystable $V_j$ is impossible. In that case choose a saturated
rank-one subsheaf $B_1$ of equal slope. It is a line bundle since it is reflexive of rank one on a smooth
variety. Reflexivity follows from saturation and the depth
sequence for the torsion-free quotient. The quotient is $\II_Z B_2$ for its double dual $B_2$ and a subscheme $Z$ of
codimension at least two. The Chern classes give
\[
                     (B_1-B_2)^2 P_n=4[Z]_2 P_n
\]
where $[Z]_2$ is the codimension-two cycle. Equal slopes and Hodge index make the left side
nonpositive, so $B_1\equiv B_2$ and $[Z]_2=0$. The ideal of $Z$ is locally generated by the
two entries of the line inclusion, using the determinant map to $B_2$. The height bound for a
two-generated ideal therefore gives $Z=\varnothing$.

The equal-slope line is unique. A different such line would map nontrivially to $B_2$ and
hence isomorphically by equality of slopes, splitting the bundle. Thus both $B_1,B_2$ have
induced $G$-actions. Their numerically trivial ratio admits a unitary flat structure. The
stabilizers over $X_0$ act trivially on both lines, so Lemma~\ref{V:b:lem:flatdescent} makes the
ratio equivariantly trivial. The extension class now belongs to
\[
           H^1(\wh Y,\OO_{\wh Y})^G=H^1(Y,\OO_Y)=0 .
\]
The first equality uses finiteness and exactness of invariants, the second the vanishing of $H^1(Y,\OO_Y)$. For the latter,
a holomorphic one-form on $Y$ restricts to $X_0$, extends
to $\PP^3$ across the omitted set by Hartogs and is zero by
the Euler sequence. Apply Hodge symmetry on the smooth
projective $Y$. This forces the excluded splitting.

It remains to use $V_j=B\oplus B$. The nowhere vanishing invariant section from
\eqref{V:b:eq:extension} has independent components, since dependence would give a nowhere
vanishing section of $B$ and thus $j\wh A=2B\equiv0$. Their squares are invariant sections of
$\OO(j\wh A)$ by the equivariant determinant identification. Raise both to the same positive
power making the corresponding multiple of $A$ integral downstairs. Independence persists
because the ratio is nonconstant. The invariant sections of this pulled-back line descend
under the finite quotient and still have no common zeros.
\end{proof}

\subsection{Splittings in the unstable case}\label{V:sub:splittings-unstable-case}
Since a pencil has been excluded, Proposition~\ref{V:b:prop:semistable} implies instability for
all the indicated polarizations. For a split extension choose an equivariant splitting by
averaging and set $D_j=0$. For each nonsplit extension fix one sufficiently large $n$ and take
its maximal destabilizing subsheaf for $P_n$. This is a saturated line, invariant under $G$ by
uniqueness. Its slope is positive, so it maps nontrivially to the quotient $\OO(j\wh A)$ of
\eqref{V:b:eq:extension}. Its image identifies it with $\OO(j\wh A-D_j)$ for an effective
invariant divisor $D_j$. Dividing the inclusion in $V_j$ by its component in the quotient
gives a rational splitting with poles bounded by $D_j$.

The quotient by the destabilizing line has the form $\II_{Z_j}(D_j)$. Thus
\begin{equation}\label{V:b:eq:defect}
 \begin{aligned}
          D_j(j\wh A-D_j)&\equiv-[Z_j]_2,\\
                 (j\wh A-2D_j)^2&\equiv4[Z_j]_2 .
 \end{aligned}
\end{equation}
The class $j\wh A-2D_j$ is nonzero and pairs positively with $P_n^2$ by strict
destabilization. Its square pairs nonnegatively with every ample class by \eqref{V:b:eq:defect}.
Hodge index implies that its slope cannot vanish for any ample polarization, so the sign stays
positive by continuity. We can therefore use the same $D_j$ while letting $n$ increase.

For each prime $T$ in $D_j$ the destabilizing line maps into the subbundle $\OO$ on
restriction to $T$, generically nontrivially by saturation. Restricting further to a general
ample section, or working on the normalization, gives
\begin{equation}\label{V:b:eq:comp}
               (j\wh A-D_j)T P\le0\qquad\text{for every ample }P.
\end{equation}

\begin{samepage}
\begin{lemma}[A simultaneous pole bound]\leavevmode\label{V:b:lem:max}%
With the same two splittings and the maximum taken prime by prime,
\begin{equation}\label{V:b:eq:max}
              \bigl(\wh A-\max(2D_1,D_2)\bigr)\wh H^2\ge0 .
\end{equation}
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{V:proof:b:lem:max}
Fix any sufficiently large $n$ and abbreviate $P=P_n$. In this proof write $U\cdot V=UVP$ and
$U^2=U\cdot U$. Hodge index gives a form of signature $(1,\rho-1)$ on the numerical divisor
space of dimension $\rho$. Call the nonzero vectors of nonnegative square pairing positively
with $P$ the positive cone, including its nonzero boundary. Two vectors in it have nonnegative
mutual pairing, with equality only for proportional isotropic vectors.

Put
\[
 \begin{gathered}
       F_j=D_j/j,\qquad R_j=\wh A-F_j,\qquad F=\max(F_1,F_2),\\
                         R=\wh A-F,\qquad B=\wh A-2F .
 \end{gathered}
\]
Each $R_j$ is in the positive cone, being the average of $\wh A$ and $\wh A-2F_j$, both in it
by \eqref{V:b:eq:defect} and the slope assertion. This includes a split extension. For a component
$T$ of $F$ choose an index $j$ attaining its coefficient. Since $F-F_j$ is effective and does
not contain $T$, equation~\eqref{V:b:eq:comp} gives
\begin{equation}\label{V:b:eq:RF}
                      R\cdot T\le0,\qquad B^2=-4R\cdot F\ge0.
\end{equation}

We show that $B\cdot P>0$. This is immediate if one $F_j$ dominates the other. Otherwise write
$F_2-F_1=U-V$ with nonzero effective rational divisors $U,V$ having no common components. Thus
$F=F_1+U=F_2+V$. By \eqref{V:b:eq:comp},
\begin{equation}\label{V:b:eq:UV}
       R_2\cdot U\le0,\qquad
       R_1\cdot U=R_2\cdot U+U^2-V\cdot U\le U^2.
\end{equation}

Suppose $U^2\ge0$. Effectivity puts $U$ in the positive cone. The first inequality in
\eqref{V:b:eq:UV} forces $U,R_2$ proportional and isotropic. The second gives the same conclusion
for $R_1$. The expression for $F_2-F_1$ makes $V$ proportional to $U$. Moreover $R_2$, an
isotropic average of two vectors of the positive cone including $\wh A$, is proportional to
$\wh A$. Thus $U,V$ are numerically positive rational multiples of $\wh A$, the constants
being rational by pairing with an integral ample class. Their supports are disjoint since they
meet properly and their intersection has zero ample degree.

Both $U,V$ are invariant under $G$. Hence each is the pullback of its pushforward divided by
$\deg\pi$ as a rational divisor, by the ramification and residue degree formula. These
downstairs divisors are disjoint and numerically proportional to $A$ by projection. They are
also rationally linearly proportional to $A$ since the Picard group of $Y$ is freely generated
by the hyperplane and the successive exceptional classes with no numerically trivial part.
Taking integral multiples gives two disjoint members of the same positive multiple of $A$,
contrary to the exclusion of a pencil.

Thus $U^2<0$. Using $R=R_1-U$ and \eqref{V:b:eq:UV} we get
\[
                    R^2\ge R_1^2-U^2>0,\qquad R\cdot R_1>0 .
\]
Hence $R$ belongs to the positive cone. By \eqref{V:b:eq:RF}, $B\cdot R=R^2-R\cdot F>0$, so $B$
also lies in that cone. This holds for all large $n$ with fixed divisors. Since
$2F=\max(2D_1,D_2)$, we conclude
\[
               B\wh H^2=\lim_{n\to\infty}n^{-2}BP_n^2\ge0 .
\]
\end{proof}

\subsection{Descent of the splittings}\label{V:sub:descent-splittings}

\begin{proof}[Proof of Proposition~\ref{V:b:prop:criterion}]\leavevmode\phantomsection\label{V:proof:b:prop:criterion}
If there is a pencil as at the start of the section, use Lemma~\ref{V:b:lem:surface}. Otherwise
take the splittings just constructed. They may be averaged over $G$ without changing the
bounds $D_1,D_2$. Use the equivariant identifications over $X_0$ to descend their rational
functions in the original frames. They solve \textup{(\ref{III:eq:splittings})} there. At a prime of
ramification index $e$, a pole of order $m$ downstairs
pulls back with order $em$. Thus the pulled-back maximum
is bounded by the maximum upstairs. Indeed at each prime
the two inequalities are $em_1\le D_1(T)$ and
$em_2\le D_2(T)$, writing $D_j(T)$ for the coefficient at
the chosen prime $T$ and $m_j$ for the pole order downstairs.
Multiply the first inequality by two before taking the maximum.

Let $P_1',P_2'$ denote the actual polar divisors of the two systems on $X_0$, closed up in
$X$. These are well defined because the additive changes of frame are regular and the
multiplicative factors are units. Put $P'=\max(2P_1',P_2')$. Projection and \eqref{V:b:eq:max}
give
\begin{equation}\label{V:b:eq:degpoles}
         \deg P'\le\frac{\max(2D_1,D_2)\wh H^2}{\deg\pi}
                           \le d+2 .
\end{equation}
Divisors exceptional over $X$ have zero degree against the pulled-back square of a hyperplane.

On $X_0$ put
\begin{equation}\label{V:b:eq:flat}
 \begin{aligned}
        \eta_i'&=\eta_i+f_i\alpha_i,\\
        \gamma_i'&=\gamma_i+\dd f_i+f_i\eta_i+
                              (f_i^2/2+t_i)\alpha_i .
 \end{aligned}
\end{equation}
Substituting \textup{(\ref{III:eq:changes})} and \textup{(\ref{III:eq:splittings})} gives
\[
       \eta_i'=\eta_j'+\dlog g_{ij},\qquad
       g_{ij}\gamma_i'=\gamma_j',\qquad
       \dd\eta_i'=\gamma_i'\wedge\alpha_i .
\]
In particular the coefficient comparison for the middle equality is
\[
   b_{ij}+g_{ij}f_i a_{ij}+g_{ij}^2(f_i^2/2+t_i)=f_j^2/2+t_j,
\]
which explains the quadratic correction in the second class. A derivative raises a positive
pole order $m$ to at most $m+1\le2m$. Thus \eqref{V:b:eq:flat} gives from the $\gamma_i'$ a
section on $X_0$ of
\[
                    \Omega_X^1\otimes\OO_X(P'-(d+2)H_X),
                            \qquad H_X=\OO_X(1).
\]
It extends over $X$ by reflexivity. Its twist has nonpositive degree by \eqref{V:b:eq:degpoles},
so the Euler sequence forces the section to vanish.
Indeed for $a=\deg P'-(d+2)\le0$ it embeds
$\Omega^1_{\PP^3}(a)$ into $\OO_{\PP^3}(a-1)^{\oplus4}$,
which has no nonzero global sections. Hence $\dd\eta_i'=0$. The first forms in
\eqref{V:b:eq:flat} give a flat meromorphic connection and still satisfy
$\dd\alpha_i=\eta_i'\wedge\alpha_i$. Passing to a rational conormal frame gives the equation
of Lemma~\ref{V:b:lem:pole} and therefore an invariant surface.
\end{proof}

\begin{proof}[Second proof of Theorem~\ref{V:b:thm:three}]\leavevmode\phantomsection\label{V:proof:b:thm:three}
Let $\FF$ have no invariant algebraic surface and take the model of Lemma~\ref{III:lem:separate}.
If some external matrix fails to be negative definite, Proposition~\ref{V:b:prop:boundary} gives
the required curves. Otherwise Proposition~\ref{V:b:prop:correction} supplies the logarithmic
codimension bound and a divisor $\Delta$ satisfying \eqref{V:b:eq:num} and \eqref{V:b:eq:lift}.
Proposition~\ref{V:b:prop:criterion} gives the curve conclusion since an invariant surface was
excluded. The specialization in Lemma~\ref{III:lem:specialize} includes every regular point.
\end{proof}

\section{The reduction to a foliation on the plane}\label{V:b:sec:higher}
\currentsection{The reduction to a foliation on the plane}

In this section $X=\PP^n$ with $n\ge3$. We use Theorem~\ref{V:b:thm:three} and the specialization
lemma of \S\ref{III:sec:curves}.
Recall the conclusion of Lemma~\ref{III:lem:maximal}. Through a
very general $x$ every integral tangent subvariety, even one
singular at $x$, lies in the same maximal tangent variety
$W_x$. This is the closure of a fiber of a dominant rational
map $\psi:X\dashrightarrow B_0$ with geometrically integral
generic fiber of dimension $k$. It is smooth at $x$. Write
$K_x=T_xW_x$ there. The proof in
\S\ref{III:sec:higher} uses only the
Hilbert scheme and the leaf through $x$. We use it before
applying the following slicing argument, whose key point is
to rule out an invariant surface on the three-plane itself.

\subsection{Linear three-spaces}\label{V:sub:linear-three-spaces}

\begin{samepage}
\begin{lemma}[Dimension of the maximal tangent subvariety]\leavevmode\label{V:b:lem:dimension}%
If $\FF$ has no invariant algebraic hypersurface, then $k=n-2$ in Lemma~\ref{III:lem:maximal}.
\end{lemma}
\end{samepage}

\begin{proof}\leavevmode\phantomsection\label{V:proof:b:lem:dimension}
Absence of such a hypersurface gives $k\le n-2$. Consider the incidence of pairs $(x,\Lambda)$
where $\Lambda$ is a linear projective three-space through $x$. For fixed $x$ this is the
Grassmannian $\Gr(3,T_xX)$. On the open set of definition of $K_x$, for $r=1,2$ the condition
\begin{equation}\label{V:b:eq:grass}
                       \dim(T_x\Lambda\cap K_x)\ge r
\end{equation}
has codimension at least $r(n-3-k+r)$ in the Grassmannian. Indeed choosing an $r$-plane in
$K_x$ and then a three-plane containing it gives dimension at most
\[
                        r(k-r)+(3-r)(n-3)
\]
against $3(n-3)$. The locus is empty when $r>k$. In particular $r=2$ costs at least two
dimensions, so the locus on a general $\Lambda$ has dimension at most one by the dimension of
fibers.

The restricted form on a general $\Lambda$ has no divisorial zero. The ambient singular set
cuts dimension at most one, and over a regular point $T_x\Lambda\subset T_x\FF$ costs three
dimensions or is impossible. The extra zeros are thus at most zero-dimensional on a general
three-space. Frobenius restricts, so Theorem~\ref{V:b:thm:three} applies.

Choose a countable collection of proper irreducible closed subsets of $X$ outside which the
conclusions of Lemma~\ref{III:lem:maximal} and the description of $K_x$ hold. On a very general
$\Lambda$ each cuts dimension at most one except possibly a hypersurface $H$. For such an $H$
no surface component of $H\cap\Lambda$ is tangent. Indeed at a general smooth point $x$ of $H$
the ambient form is nonzero on $T_xH$ by noninvariance. For general $\Lambda$ through $x$ the
intersection $T_xH\cap T_x\Lambda$ is a two-plane on which the form is still nonzero. The bad
pairs occupy a subset of smaller dimension in the irreducible incidence over $H$, hence have
dimension at most one in the general two-dimensional section. We can impose this
simultaneously for the countable collection over $\CC$.

Suppose the restricted foliation on this very general $\Lambda$ has an invariant surface. It
is tangent in $X$ and has a smooth point $x$ outside the indicated exceptional sets and the
locus \eqref{V:b:eq:grass} for $r=2$. Here we use that an irreducible complex variety is not a
countable union of proper closed subvarieties. By Lemma~\ref{III:lem:maximal} the surface lies in
$W_x$, forcing its tangent plane into $T_x\Lambda\cap K_x$. This is impossible.

Theorem~\ref{V:b:thm:three} therefore gives a tangent curve through every regular point of the
restriction. If $k\le n-3$, the estimate \eqref{V:b:eq:grass} for $r=1$ gives $T_x\Lambda\cap
K_x=0$ at a very general point of our very general $\Lambda$. Yet the curve there lies in both
$\Lambda$ and the smooth germ of $W_x$. Even for a singular curve a line of its tangent cone
gives a nonzero direction in the intersection. This proves $k=n-2$.
\end{proof}

\subsection{Descent and specialization}\label{V:sub:descent-specialization}

\begin{proof}[Second proof of Theorem~\ref{V:b:thm:all}]\leavevmode\phantomsection\label{V:proof:b:thm:all}
By Lemma~\ref{V:b:lem:dimension} the target $B_0$ of Lemma~\ref{III:lem:maximal} is a surface. The
saturated vertical tangent sheaf is contained in $T\FF$ by generic containment and saturation
of $T\FF$. Let $u,v$ be a transcendence basis of $\CC(B_0)$, identified with its pullback.
After scaling and possibly interchanging $u,v$, a rational conormal form of $\FF$ is
\[
                         \dd u+h\,\dd v .
\]
Frobenius gives $\dd h\wedge\dd u\wedge\dd v=0$. Thus $h$ is algebraic over $\CC(B_0)$ and
belongs to that field by geometric integrality of the generic fiber.

A smooth projective model of $B_0$ is unirational. Indeed, take a point where the rational map
to this model has rank two. Its restriction to a general linear plane through the point still
has rank two there. Resolving the resulting map by point blowups gives a dominant morphism
from a rational surface. Castelnuovo's criterion \cite[Chapter~V]{Beauville} implies that the
model is rational (see also \cite[Corollary~1]{Kumar}). Choose a birational map
$B_0\dashrightarrow\PP^2$ and let $\varphi$ be its composition with $\psi$. Transport the
rational form on $B_0$ to the plane and saturate to obtain $\GG$. Its pullback agrees
generically with $\FF$ and hence agrees after saturation. The general fiber remains
geometrically integral, by openness on a flat open of
the projective graph, as in Corollary~\ref{III:cor:plane}.

Finally, take the geometric generic member of the family over $B_0$ in
Lemma~\ref{III:lem:maximal}. It is integral of dimension $n-2$ and tangent to $\FF$. Its image is
dense over $\CC$ since evaluation of the incidence dominates $X$. Lemma~\ref{III:lem:specialize}
therefore supplies a tangent integral $(n-2)$-fold through every point of $X^\circ$, including
any point where $\varphi$ is undefined.
\end{proof}

We have thus recovered the invariant-hypersurface corollary
and the two refinements without using Theorems
\ref{V:thm:projective} and~\ref{V:thm:all}.
The distinction is essential for the last proof. The absence
of invariant hypersurfaces was used both in the exceptional
forest and in the three-plane argument.

\articlepart{VI}{The compact K\"ahler alternative\\ and algebraic reduction}{The compact K\"ahler alternative}

\begin{synopsis}
Every codimension-one foliation on a connected compact K\"ahler
manifold is transversely affine or descends to the algebraic
reduction. Combined with the Cerveau--Lins Neto alternative, this
gives the compact K\"ahler alternative in dimension at least three.
For towers with $\dim V-a(V)\leq3$ on each very general fiber $V$,
we prove the first assertion without higher-dimensional termination.
In arbitrary dimension we give a volume criterion and two proofs
of the covering property for simple manifolds. The second proof
also yields nonvanishing and rigidity in Kodaira dimension zero.
\end{synopsis}

\section{The compact K\"ahler problem}\label{VI:k:sec:intro}
\currentsection{The compact K\"ahler problem}

On a compact K\"ahler manifold there may be too few meromorphic
functions to trivialize the normal line of a foliation. This
distinguishes two problems. Can one put a transverse structure
on the foliation intrinsically? If this cannot be done, does
the foliation come from the variety that accounts for all the
meromorphic functions? We first address these questions and
then pass to the following alternative.

\begin{kahlerthm}[Compact K\"ahler alternative]\leavevmode\label{VI:k:thm:alternative}
Let $X$ be a connected compact K\"ahler manifold of arbitrary
dimension $n\geq3$ and let $\FF$ be a possibly singular
holomorphic foliation of codimension one on $X$. Then at
least one of the following holds.
\begin{enumerate}
\item $\FF$ admits a singular transverse projective structure
in the meromorphic sense of \sect{VI:k:sec:descent}.
\item There exist a smooth compact complex surface $S$, a
dominant meromorphic map \mbox{$\pi:X\dashrightarrow S$} and a
holomorphic foliation by curves $\GG$ on $S$ such that
\[
                             \FF=\pi^*\GG .
\]
\end{enumerate}
Moreover, in this alternative one can require $S$ to be
projective.
\end{kahlerthm}

The alternatives may overlap. We require no condition on the
poles beyond meromorphicity. We explain the equivalence of the
two choices of surface in Corollary~\ref{VI:k:cor:upgrade}.

Let $X$ be a connected compact K\"ahler manifold. Its algebraic
reduction is a meromorphic fibration
\[
               a_X:X\dashrightarrow A,\qquad
        \CC(A)\simeq\mat(X),\qquad \dim A=a(X),
\]
where $A$ is smooth projective and $\mat(X)$ denotes the field
of meromorphic functions. We write $d(X)=\dim X-a(X)$.
All foliations are holomorphic, possibly singular, saturated
and of codimension one. Pullbacks are saturated.

\noindent\emph{Structure of the proof.}
We use Theorem~\ref{V:thm:all} only in the case of descent
with $a(X)\geq3$. The tower criterion of
Theorem~\ref{VI:k:thm:low} and the nonprojective threefold
case below are independent of both Part~\ref{part:V} and
the higher-dimensional minimal model theorems.

\begin{proof}[Proof of Theorem~\ref{VI:k:thm:alternative}]\leavevmode\phantomsection\label{VI:proof:k:thm:alternative}
Let $U$ be a simple compact K\"ahler manifold of dimension
at least two. Thus through a very general point there is no proper
positive-dimensional compact irreducible analytic subset.
By Corollary~\ref{VI:k:cor:hw}, $U$ is bimeromorphic to a
normal compact K\"ahler space with Kawamata log terminal
\textup{(klt)} singularities and no prime divisors. We apply
the good minimal model theorem of Hacon and Wang
\cite[Corollary~1.2]{k-HW} twice. Since $U$ is not uniruled,
$K_U$ is pseudo-effective. The first application gives a
nonzero section of a positive multiple of $K_U$. For the
second we add a small boundary supported on all prime
divisors of $U$.
On the resulting good minimal model the semiample adjoint
is rationally trivial since the algebraic dimension is zero.
The transform of the effective canonical representative and
the surviving boundary must therefore both vanish.

Apply Theorem~\ref{VI:k:thm:reduction} to the one-step tower
$X\dashrightarrow A$. The preceding paragraph supplies the
required models in every dimension. Consequently either $\FF$
is transversely affine or $\FF=a_X^*\HH$ for a foliation $\HH$
on $A$. An affine structure gives a projective one by the
triangular connection in \sect{VI:k:sec:descent}.

In the descent case $A$ cannot be a point. A curve gives a
meromorphic first integral, and for $a(X)=2$ we take $S=A$.
If $a(X)\geq3$, apply Theorem~\ref{V:thm:all} to $(A,\HH)$.
Pulling back the projective structure or composing the two maps
gives the conclusion, as detailed in the proof of
Theorem~\ref{VI:k:thm:general}.
\end{proof}

Theorem~\ref{VI:n:thm:main} gives a second proof of the assertion
about simple manifolds. It uses termination with scaling by
Hacon and Wang \cite[Theorem~1.1]{k-HW} and the projective
good minimal model theorem of Hu, Ji and Liu
\cite[Theorem~1.1]{k-HJL}. Both proofs use the minimal model
program and the same passage from covers to transverse structures.
In the second, an induction on dimension takes the place of
\cite[Corollary~1.2]{k-HW}.

\subsection{The reduction and its range}\label{VI:sub:reduction-range}
Consider a tower of meromorphic fibrations
\begin{equation}\label{VI:k:eq:tower}
          X_0\dashrightarrow X_1\dashrightarrow\cdots
                   \dashrightarrow X_l
\end{equation}
on smooth compact K\"ahler manifolds. We require $X_l$ to be
projective, possibly a point, and a dominant meromorphic map
$X_0\dashrightarrow X$, possibly the identity. Let $V_i$ denote
a very general smooth fiber of $X_i\dashrightarrow X_{i+1}$
on resolutions. We allow $l=0$. One may take $X_0=X$ and
choose the composite to be $a_X$. We call this special case
a factorization of the algebraic reduction. In general we
impose no compatibility with $a_X$.

\begin{mainthm}[Tower criterion]\leavevmode\label{VI:k:thm:low}
Suppose there is a tower \eqref{VI:k:eq:tower} with
\[
                        \dim V_i-a(V_i)\leq3
                       \quad\text{for every step}.
\]
For every foliation $\FF$ on $X$, at least one of the following holds.
\begin{enumerate}
\item $\FF$ admits a singular transverse affine structure.
\item There is a foliation $\GG$ on $A$ such that $\FF=a_X^*\GG$.
\end{enumerate}
\end{mainthm}

This includes $d(X)\leq3$ and, more generally, the case where
the very general fiber $V$ of $a_X$ itself satisfies $d(V)\leq3$.
The fiber can have meromorphic functions which do not extend
to the total space. Thus $d(V)$ can be much smaller than $d(X)$.

\begin{corollary}[Nonprojective K\"ahler threefolds]\leavevmode\label{VI:k:cor:three}
On a nonprojective compact K\"ahler threefold, every foliation
is transversely affine or is a meromorphic pullback from a smooth
projective surface. If the algebraic dimension is at most one,
every such foliation is transversely affine.
\end{corollary}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:cor:three}
Since $d(X)\leq3$, the one-step tower given by $a_X$
satisfies Theorem~\ref{VI:k:thm:low}. A compact K\"ahler
Moishezon manifold is projective. Thus $a(X)\leq2$.
A foliation pulled back from a curve has a meromorphic first integral
and is defined by a closed meromorphic form. A point carries no
codimension-one foliation.
\end{proof}

A compact K\"ahler manifold $U$ of dimension at least two is
\emph{simple} if through a very general point there is no proper
positive-dimensional compact irreducible analytic subvariety.
In particular $a(U)=0$. Very general means outside a countable
union of proper analytic subsets. Spaces are called commensurable
when they have a common generically finite meromorphic cover.
Consider the following conditions on a simple manifold $U$.
\begin{description}[leftmargin=3em,style=multiline,font=\normalfont]
\item[$(\Mcond)$]
There is a dominant generically finite meromorphic map
$U_0\dashrightarrow U$, where $U_0$ is a normal compact
K\"ahler space with Kawamata log terminal \textup{(klt)}
singularities and no prime divisors.
\item[$(\Scond)$]
If $U$ carries a foliation, it is dominated generically finitely
and meromorphically by a complex torus.
\end{description}
We write $(\Mcond_d)$ and $(\Scond_d)$ for the respective
statements on all simple manifolds of dimension at most $d$.

\begin{mainthm}[Reduction by covers]\leavevmode\label{VI:k:thm:reduction}
The alternatives of Theorem~\ref{VI:k:thm:low} hold if there is a
tower \eqref{VI:k:eq:tower} such that every step has very
general fiber of one of the following kinds.
\begin{enumerate}
\item A projective manifold.
\item A manifold dominated meromorphically by a compact K\"ahler
manifold $W$ admitting a generically finite dominant meromorphic
map to a product
\begin{equation}\label{VI:k:eq:products}
                    T_0\times U_1\times\cdots\times U_s ,
\end{equation}
where $T_0$ is a complex torus of algebraic dimension zero,
possibly a point, and the $U_j$ are simple manifolds satisfying
$(\Mcond)$. The case $s=0$ is allowed.
\end{enumerate}
In particular, $(\Mcond_d)$ suffices if each $d(V_i)\leq d$.
\end{mainthm}

The dimension bound in the last assertion concerns each
step separately. The maps from $W$ and the factors of
\eqref{VI:k:eq:products} need only exist on the very general
fiber. No simultaneous choice in a family is required.

In \sect{VI:k:sec:low} we verify the two inputs for $d\leq3$ using
surface theory and the theorem of Das and Ou on simple
K\"ahler threefolds. For arbitrary $d$, \sect{VI:k:sec:volume}
gives a volume criterion for $(\Mcond_d)$ and derives it
from \cite{k-OAILog,k-OAIOrb}. More precisely,
on a simple manifold $U$ let $D$ be the reduced sum of its
finitely many prime divisors. By Theorem~\ref{VI:k:thm:volume} the
existence of the required cover is equivalent to
\[
              \sup_{t\geq0}\operatorname{vol}(\omega+t[D])<\infty
\]
for a K\"ahler class $\omega$. A negative definite intersection
matrix for the prime divisors with respect to some K\"ahler
class suffices by Corollary~\ref{VI:k:cor:negative}.

In Appendix~\ref{VI:k:app:line} we also supply the volume argument from
\cite[\S5.3]{k-OAINum} needed to deduce $(\Scond_d)$ from
$(\Mcond_d)$. The argument proves more generally that if a
line maps nontrivially to a tensor power of the cotangent bundle
on a simple manifold, a positive power of the line has a nonzero
meromorphic section. The proof of Theorem~\ref{VI:k:thm:low}
is independent of the decomposition and subadditivity results
of \cite{k-OAILog,k-OAIOrb} and of this volume argument.
Corollary~\ref{VI:k:cor:four} also covers every nonsimple compact
K\"ahler fourfold of algebraic dimension zero without using
termination in dimension four. Proposition~\ref{VI:k:prop:hk}
verifies the covering assertion
in arbitrary dimension for simple manifolds commensurable
with tori or smooth irreducible hyperk\"ahler manifolds.

\subsection{Adjunction and the fourfold case}\label{VI:sub:second-approach-additional-dimension}
Adjunction reduces the covering problem in dimension $n$ to
nonvanishing for certain pairs of dimension $n-1$.

\begin{mainthm}[Adjunction in one lower dimension]\leavevmode\label{VI:k:thm:NVintro}
Let $n\geq4$. If nef log canonical
bundles of compact K\"ahler semi-log canonical pairs of dimension
$n-1$ with effective rational boundary have a section in some
positive Cartier multiple, then every simple compact K\"ahler
manifold of dimension $n$ satisfies $(\Mcond)$.
In particular, the bound in Theorem~\ref{VI:k:thm:low} can be
increased to four.
\end{mainthm}

In \sect{VI:k:sec:adjunction} we use the termination theorem of
Hacon and Wang \cite[Theorem~1.1]{k-HW}. The fourfold case
then follows from the threefold theorem
\cite[Theorem~1.3, version~2]{k-SDas}.
On a smooth model we choose two boundaries simultaneously.
One gives a klt pair, the other a divisorial log terminal
pair with a prescribed reduced part. The two adjoints stay
proportional throughout the same program. If any prime survives,
the reduced boundary on the final model is nonempty and must
carry a section by the stated nonvanishing. An extension argument forces this section to
come from the ambient space in high degree. This is impossible
since any such ambient section must vanish along the boundary.
The key observation in the effective case is eventual
injectivity on a first cohomology group by stabilization of
spaces of twisted forms. Appendix~\ref{VI:k:app:metric} gives the
metric estimate from \cite[\S5]{k-OAICB} used with hard Lefschetz.
If all the primes on the simple manifold are Moishezon, projective
log abundance suffices for the boundary, in every dimension.
Corollary~\ref{VI:k:cor:moishezon} explains the gluing in this case.

\subsection{The projective step}\label{VI:sub:projective-step}
We recall the one result needed from Part~\ref{part:V}. The base
$A$ can be any smooth projective variety, so Brunella's
conjecture on projective space alone would be insufficient.

\begin{projectivecase}[Cerveau--Lins Neto alternative]\leavevmode\label{VI:k:projectivecase}
On a smooth complex projective variety of dimension at least
three, a possibly singular codimension-one holomorphic foliation
admits a singular transverse projective structure in the
meromorphic sense or is the saturated rational pullback
of a foliation by curves on a smooth projective surface
(Theorem~\ref{V:thm:all}).
\end{projectivecase}

\begin{mainthm}[Passage to the compact K\"ahler alternative]\leavevmode\label{VI:k:thm:general}
Let $\dim X\geq3$. Either a meromorphic transverse affine
structure on $\FF$ or descent of $\FF$ to $A$ implies the
alternative
\begin{equation}\label{VI:k:eq:answer}
 \begin{gathered}
 \FF\text{ admits a singular transverse projective structure, or }
                  \FF=\pi^*\HH,\\
 \pi:X\dashrightarrow S\text{ dominant meromorphic},\qquad
 S\text{ a smooth projective surface}.
 \end{gathered}
\end{equation}
Here $\HH$ is a foliation on $S$. In particular,
\eqref{VI:k:eq:answer} holds under the hypotheses of
Theorem~\ref{VI:k:thm:low} or Theorem~\ref{VI:k:thm:reduction}.
The projective alternative in dimension $a(X)$ is needed only
for descent with $a(X)\geq3$. The covering property $(\Mcond)$
for all simple manifolds gives \eqref{VI:k:eq:answer}
without any restriction on the fibers.
\end{mainthm}

For the last assertion, Corollary~\ref{VI:k:cor:hw} establishes
$(\Mcond)$ by applying the good minimal model theorem of Hacon
and Wang \cite[Corollary~1.2]{k-HW} first to the canonical
divisor and then after adding a small boundary supported on all
prime divisors. The passage from nefness to semiampleness uses
decomposition and subadditivity, as explained in
Remark~\ref{VI:k:rem:inputs}. For Theorem~\ref{VI:k:thm:NVintro}
we need only the termination part of their work
\cite[Theorem~1.1]{k-HW}.

\subsection{Idea of proof}\label{VI:sub:idea-proof}
We refine \eqref{VI:k:eq:tower} using relative algebraic reduction
\cite{k-FujikiRelative} and the minimal fibration theorem of
Campana, Oguiso and Peternell \cite{k-COP}. This gives the two
types of fiber in Theorem~\ref{VI:k:thm:reduction} under its dimension
hypothesis and $(\Mcond_d)$. We then insert the algebraic
reduction of $X_0$ by taking Stein factorizations of joint
maps. A step with projective fibers still has projective fibers.
A step with fibers of algebraic dimension zero changes only
by generically finite covers on the very general fiber.
This gives a factorization of the algebraic reduction, along
which we argue by induction.
At a step where $\FF$ is tangent to the fibers it descends and
we use induction. Otherwise there are two cases.

When the general fiber is projective, we allow its embedding
to vary. On the parameter space of embeddings with one marked
point, the coordinates of the point give meromorphic vector
fields along the fibers. The theorem of Cerveau,
Lins Neto, Loray, Pereira and Touzet \cite{GV} now gives a
projective triple unless the lifted foliation comes from a projective
variety. The latter conclusion descends. A projective triple gives
a meromorphic $\glie$-valued Maurer--Cartan form. Our main task is
to exclude rank three on the fibers of the algebraic reduction.

Suppose the rank is three. We descend the associated flat Lie
algebra bundle through a succession of fibrations. One nonzero
relative horizontal section in any nontrivial irreducible
representation suffices. The full connection preserves the space
obtained by evaluation of such sections. Its classifying map
is constant along the algebraic reduction, so rank three and
irreducibility force a full relative horizontal frame.

On projective fibers we find the first horizontal section by
applying the pointed embedding construction to a compactification
of the Lie algebra bundle with its extra structure. On the other fibers the covers
in $(\Mcond)$ allow us to avoid the poles in codimension one. Virtual
abelianity of linear monodromy gives the required section.
At the end we would have descent to a projective base, in
contradiction with rank three. Here an important point is that
the factorization of the original algebraic reduction lifts to
the auxiliary space with only generically finite changes in the
remaining fibers. The proof uses projective parameters for the
images of fibers in the auxiliary algebraic reduction.

In the second case we restrict the foliation to a cover of the
product \eqref{VI:k:eq:products}. Each simple factor in a direction
transverse to the foliation can be replaced by a torus.
For this we first obtain a meromorphic one-form on a generically
finite cover of a simple manifold with a foliation, independently
of $(\Mcond)$. The cover in $(\Mcond)$ then makes it possible to
extend this form holomorphically on a resolution.
After the torus replacements, the pulled-back foliation is
defined by a constant linear combination of invariant forms.
A tensor power of the defining form on the fiber is then locally
the power of a closed form at a general point. Integrability promotes
this relative assertion to a flat meromorphic connection on the
normal line. This also explains why the proof needs no global
meromorphic trivialization of that line.

\medskip
\noindent\emph{Guide to the dependencies.}
Sections~\ref{VI:k:sec:descent}--\ref{VI:k:sec:symmetry} use neither
$(\Mcond_d)$ nor $(\Scond_d)$. Sections~\ref{VI:k:sec:cy} and
\ref{VI:k:sec:rank} use the indicated covers in $(\Mcond)$.
Section~\ref{VI:k:sec:torus} uses $(\Scond)$ on simple manifolds
commensurable with the factors that occur. Only the last step of Theorem~\ref{VI:k:thm:general}
uses the Cerveau--Lins Neto alternative. Theorems
\ref{VI:n:thm:main} and~\ref{VI:n:thm:NV}, stated in
\sect{VI:n:sec:intro}, give the second approach to $(\Mcond)$.
The latter theorem identifies the pullback of a log canonical
line with its divisorial negative part when the Kodaira
dimension is zero.

\section{Meromorphic descent}\label{VI:k:sec:descent}
\currentsection{Meromorphic descent}

A fibration is a dominant meromorphic map with connected general
fiber on a resolution of its graph. We work on smooth compact K\"ahler
models. Images and cycle parameters in Fujiki's class $\mc C$ admit
such models. We use resolution, Stein factorization, the proper
mapping theorem and coherent analytic direct images. A statement
about a generic rank or a meromorphic identity is unchanged by these
modifications. We give details for the descent of structures, since
a meromorphic section of an arbitrary line bundle need not exist.

\subsection{The structures used here}\label{VI:sub:structures-used-here}

Write $N=N_{\FF}$ for the normal line. The defining form is
$\theta\in H^0(X,\Omega_X^1\otimes N)$, with zero set of
codimension at least two. In a local frame we write $\theta_i$
for its scalar representative. A singular transverse affine
structure is a flat meromorphic connection on $N$ making $\theta$
covariantly closed \cite[Definition~3.2]{LBPRT}. Equivalently one
has meromorphic one-forms $\eta_i$ satisfying
\begin{equation}\label{VI:k:eq:aff}
 \dd\theta_i=\eta_i\wedge\theta_i,\qquad \dd\eta_i=0,\qquad
 \eta_j=\eta_i+\dlog u_{ij}\quad\text{if }\theta_j=u_{ij}\theta_i.
\end{equation}
The rule holds also for meromorphic changes of generator.

For transverse projectivity we use \cite[Definition~3.3]{LBPRT}.
There must be a rank-two holomorphic vector bundle with a flat
meromorphic connection and a meromorphic section of its
projectivization pulling the horizontal foliation back to $\FF$.
For \eqref{VI:k:eq:aff} use $N\oplus\OO_X$ with the connection
\[
 \dd+\begin{pmatrix}-\eta_i&\theta_i\\0&0\end{pmatrix}
\]
and the section of lines given by the second summand.
Flatness follows from \eqref{VI:k:eq:aff} and the transition rule is
the connection rule on $N\oplus\OO_X$.

On a smooth projective variety meromorphic frames exist by GAGA.
Adapting the frame to the given line and subtracting the scalar
part of the connection gives a trace-free flat matrix
\begin{equation}\label{VI:k:eq:mc}
 C=\begin{pmatrix}-\eta/2&\omega\\-\gamma/2&\eta/2\end{pmatrix},
 \qquad \dd C+C\wedge C=0 .
\end{equation}
Indeed the trace of the original connection matrix is closed.
Here $\omega$ is a meromorphic generator of the conormal and
\begin{equation}\label{VI:k:eq:tp}
 \dd\omega=\eta\wedge\omega,\qquad
 \dd\eta=\gamma\wedge\omega,\qquad
 \dd\gamma=-\eta\wedge\gamma .
\end{equation}
Conversely, on any manifold a \emph{global meromorphic triple}
\eqref{VI:k:eq:tp} gives the required structure on the trivial bundle.
In the proof we use this direction on auxiliary K\"ahler manifolds.
We never assume that every transverse projective structure on one
of these manifolds has a global triple. When pulling back a
structure from a projective base we first write its rational
triple there. This avoids any extension question for a
holomorphic bundle across the indeterminacy locus. In this
description a
projective point is a line. For the positivity arguments of
Appendix~\ref{VI:k:app:line} we use the quotient convention,
equivalently lines in the dual.

\subsection{Basic meromorphic objects}\label{VI:sub:basic-meromorphic-objects}

\begin{lemma}[Basic functions, forms and foliations]\leavevmode\label{VI:k:lem:basic}
Let $p:M\to B$ be a proper surjective morphism of connected complex
manifolds with connected general fiber.
\begin{enumerate}
\item A meromorphic function whose relative differential vanishes
is pulled back from $B$.
\item A meromorphic one-form annihilating the vertical tangent spaces
whose differential has zero contraction with every vertical vector
is pulled back from $B$.
\item A foliation tangent to the general fibers descends to $B$.
\end{enumerate}
The first two assertions are local over $B$.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:lem:basic}
For the first assertion take the proper image of the graph in
$B\times\PP^1$. It is generically a single point over $B$ because
the general fiber is connected and smooth. The graph therefore
defines a meromorphic function. For the second assertion write the
form as $\sum h_i\,p^*\dd b_i$ for local coordinates $b_i$.
The coefficients are meromorphic, as one sees by solving with a
nonzero minor of the differential, and satisfy (i).

For (iii) write a local generator as $\sum h_i\,p^*\dd b_i$.
The ratios to a nonzero coefficient are meromorphic on the whole
inverse image of the coordinate set, since changing a generator
multiplies all coefficients by the same function.
Contraction of the Frobenius equation with a vertical vector
shows that the relative differentials of the ratios vanish.
Consequently the conormal direction descends. Clearing denominators
and saturating gives a holomorphic foliation, since integrability
can be checked after dominant pullback.
\end{proof}

\begin{lemma}[Descent of a transverse affine connection]\leavevmode\label{VI:k:lem:trace}
Let $e:Z\dashrightarrow X$ be a dominant meromorphic map of
compact complex manifolds. If $e^*\FF$ is transversely affine,
then $\FF$ is transversely affine.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:lem:trace}
Pull the affine connection to a graph resolution and use
\eqref{VI:k:eq:aff} with generators $e^*\theta_i$. This change is
meromorphic even when saturation removed a divisor.
For a vertical vector $v$, contraction of the first equation gives
$\eta_i(v)e^*\theta_i=0$. By closedness the forms are basic along
the connected part of the Stein factorization. Thus over a general
point of the base we obtain finitely many closed one-forms.

Their average is meromorphic across the branch and exceptional
sets. More explicitly, write each coefficient in base coordinates
on $Z$. Its relative differential vanishes, so its graph over the
base has generically finite projection. On the normal Stein space
it defines a meromorphic function by the graph argument above, and
the normalized field trace along the finite map is meromorphic.
Equivalently one takes the mean on the sheets with their degrees.
The equations for a fixed $\theta_i$ and the change rule in
\eqref{VI:k:eq:aff} are affine linear. They persist under this average,
first off the branch locus and then everywhere as meromorphic
identities.
\end{proof}

\subsection{Parametrizing images in a projective variety}\label{VI:sub:parametrizing-images-projective-variety}
We record the particular use of cycle parameters in the argument.

\begin{lemma}[Coding images by cycles]\leavevmode\label{VI:k:lem:code}
Let $P\to M$ be proper and surjective, with $P$ irreducible and
$M$ smooth. Suppose that $h:P\dashrightarrow Q$ is meromorphic
with $Q$ projective. The closures of the images of the general
fibers are parametrized by a meromorphic map from $M$ to a
projective variety. Equality of parameters implies equality of
the corresponding closed sets. If $M$ is compact this parameter
map factors meromorphically through $a_M$.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:lem:code}
Embed $Q$ in $\PP^l$. Take the image of the closed graph under
the proper map to $M\times\PP^l$, with its reduced structure.
Its general fibers are the required closures. To see this,
resolve the graph. The complement of the domain on which it
is the original graph is a proper analytic subset. Each of its
components either misses a general fiber or meets it in smaller
dimension by the fiber dimension theorem. Thus the original
graph is dense on each general fiber. The same dimension theorem
applied to the reduced joint image gives pure dimension $k$
for its general fibers.

For clarity, their Chow coordinates can be obtained by taking the
incidence of $k+1$ hyperplanes having a common point on the image.
This is an irreducible divisor in
$M\times(\PP^{l*})^{k+1}$, by properness and the usual dimension
count for the Chow form. Its defining section is a multihomogeneous
polynomial in the hyperplanes with coefficients in a line on $M$.
Indeed a line bundle on a product with projective spaces, after
removing its multidegree, comes from the base by direct image
and evaluation. These coefficients give the asserted meromorphic
map. To recover the support, a point of $\PP^l$ belongs to it
exactly when every tuple of $k+1$ hyperplanes through that point
belongs to the incidence. For a point outside the support the
hyperplane system through it is base point free on the support,
so $k+1$ general members have no common zero there. The case of
a point as target is immediate. Finally the coordinate
ratios of a meromorphic map to a projective variety belong to
$\mat(M)$.
\end{proof}

We may use the same construction on smooth models of the bases.
In a family of graphs of embeddings, the graph determines the map.
For a fixed smooth projective variety $V$, graphs of automorphisms
form an open set in the graph component near the identity. We
identify the connected component of the identity with its graph
locus there. These are the usual descriptions by graphs in the
Hilbert or cycle space \cite[Proposition~3.1]{k-FujikiGraphs}. On the smooth graph
locus the reduced parameter spaces agree.

\begin{proposition}[Descent to the algebraic reduction]\leavevmode\label{VI:k:prop:projectivedescent}
Suppose $e:Z\dashrightarrow X$ is dominant, with $Z,X$ compact
K\"ahler. If $e^*\FF=r^*\HH$ for a dominant meromorphic map
$r:Z\dashrightarrow P$ to a projective manifold, then
$\FF$ descends to $a_X$.
\end{proposition}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:prop:projectivedescent}
Use resolutions so that $e,r,a_X$ are holomorphic. Let
$\Gamma\subset X\times P$ be the joint image. By
Lemma~\ref{VI:k:lem:code} the set $\Gamma_x$ is constant as $x$ varies
generally in a general fiber of $a_X$. At a general smooth point
$(x,y)$ of $\Gamma$, this gives
\[
          \ker(\dd a_X)_x\times\{0\}\subset T_{(x,y)}\Gamma.
\]
Indeed one can keep $y$ fixed on a relatively open neighborhood
of $x$ in the fiber where the parameter is defined and constant.
The differential of $(e,r)$ surjects onto this tangent space at
a general point above it. Lifting a vector $(v,0)$ gives a vector
in $\ker\dd r$, hence in $e^*\FF$. Thus $v\in T_x\FF$.
Apply Lemma~\ref{VI:k:lem:basic}(iii).
\end{proof}

\section{Families of pointed embeddings}\label{VI:k:sec:embed}
\currentsection{Families of pointed embeddings}

On a compact K\"ahler manifold there are countably many
irreducible components of the space of compact cycles. Each is
compact and belongs to Fujiki's class $\mc C$. Campana
\cite[Corollary~3, p.~9]{k-FujikiCycles} and Fujiki \cite[p.~189]{FujCycle82}
obtained the assertion for irreducible components independently.
For compactness see also \cite[Theorem~2.13]{k-FujikiGraphs}.
Magn\'usson \cite[Theorems~11.2.3 and 11.2.4]{k-Mag}
states the result on the class $\mc C$ and the theorem of Varouchas
that gives a compact K\"ahler model. For cycles contained in fibers
one uses the relative cycle space, equivalently the closed incidence
of pairs $(b,C)$ with $\Supp C\subset p^{-1}(b)$. The graph condition
for embeddings of a smooth fiber is open in the locus of smooth
cycles of multiplicity one. In fact each projection that is an
isomorphism onto the fiber stays so locally, by compactness and
the inverse function theorem, and being an embedding is open for
the other projection.

Here is a more detailed justification of genericity in this
construction. Pass to a smooth compact parameter model of a
component containing a good graph. Over a ball of good parameters
the incidence is smooth over the ball and has connected fibers.
Its dominating component maps bimeromorphically to the main
fiber product of the source with the parameters, since it does
so over that ball. The other incidence components have proper
image in the parameter space. After omitting a further proper
analytic subset the bimeromorphic map is an isomorphism over the
whole fiber product there. Indeed the exceptional locus on the
target has proper projection to the parameter space, missing
the good ball. Over this open set the second projection is a
holomorphic family of maps. Failures of immersion and of
injectivity are detected by the critical locus on each fiber
and by the closure of the off-diagonal equality locus on the
fiber square. These closures are analytic on the compact
incidence models, by taking the components of the determinantal
and equality loci meeting the open conditions. Their projections
miss the good ball by local injectivity and compactness, so are
proper. This gives embeddings on a dense analytic Zariski open
set. The cycle multiplicity there is one by constancy of the
degree of the first projection.

A fibration is \emph{minimal} if it has no factorization into
fibrations through a base of strictly intermediate dimension.
Transversality to the fibers means throughout that at a general
point their tangent space is not contained in $T\FF$.

\begin{proposition}[A pointed embedding with moving fibers]\leavevmode\label{VI:k:prop:embedding}
Let $f:X\to B$ be a fibration of smooth compact K\"ahler manifolds
whose very general fiber is smooth projective of positive dimension.
Suppose $a_X$ factors through $f$, and $\FF$ is generically
transverse to the fibers. There exists a dominant meromorphic
map $e:Z\dashrightarrow X$ from a smooth compact K\"ahler manifold
such that
\begin{enumerate}
\item $e^*\FF$ admits a generically transverse global meromorphic
vector field,
\item the algebraic reduction $r:Z\dashrightarrow T$ factors
into fibrations on smooth models
\begin{equation}\label{VI:k:eq:rq}
           Z\xrightarrow{p}Y\xrightarrow{q}T
\end{equation}
with projective general $p$-fiber, possibly a point. Here
$Y$ is a smooth model of the Stein factor of $(f\circ e,r)$.
\end{enumerate}
\end{proposition}

\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:prop:embedding}
\emph{Constructing the family.}
For each $N$ consider the relative cycles in $X\times\PP^N$
over $B$ that are graphs of embeddings $\phi:X_b\hookrightarrow\PP^N$.
Every very general $X_b$ has such an embedding for some $N$.
By countability, compactness and the proper mapping theorem,
some component of the relative cycle space dominates $B$ and
has a general member of this kind. Choose a smooth compact
K\"ahler model $S$ of it. Take $Z$ to be a resolution of the
component of $X\times_B S$ dominating $S$. It is unique since
the general fiber is smooth and connected.
A general point is
\[
                  z=(x,\phi),\qquad x\in X_b.
\]
Here and below the identifications with parameters are made
on loci where the modifications are isomorphisms.
Write $e(z)=x$. Evaluation $z\mapsto\phi(x)$ is meromorphic,
as seen from the universal graph.

Let $m=\dim X_b$. Choose $m$ affine coordinates of $\phi(x)$
independent on a general fiber over $S$. On $Z$ these are
global meromorphic functions. Their relative differentials
give a meromorphic frame of the relative cotangent bundle
at a general point. Inverting the matrix locally gives global
meromorphic vertical vector fields, since the inverse is unique
and the entries are quotients of minors. One of the fields is
transverse to $e^*\FF$.

\emph{The intermediate quotient.}
Resolve $r=a_Z$ and take the Stein factorization of
$(f\circ e,r)$ onto its image in $B\times T$. Use a smooth
compact K\"ahler model $Y$ of the Stein space and resolve the
induced maps. This gives \eqref{VI:k:eq:rq}. The map $q$ has connected
general fibers because $r$ does. Further, $q$ is the algebraic
reduction of $Y$, by the inclusions of fields of meromorphic
functions.

We will show in Lemma~\ref{VI:k:lem:lift} that if we have a factorization
of the algebraic reduction of $B$, its steps can be used to factor
$q$ as well.

\emph{Projectivity of the fiber.}
Both the image $V=\phi(X_b)$ and the marked point $v=\phi(x)$
are determined by $r(z)$ for general $z$. For the first use
Lemma~\ref{VI:k:lem:code} on the universal family over the embedding
parameters, and for the second use evaluation. Fix a general
$p$-fiber $R$ and a good point $(x,\phi)$ on it. For a variable
good point $(x_1,\phi_1)$ of $R$, the graph of
\[
                  \phi_1\phi^{-1}:V\longrightarrow V
\]
is projective data varying meromorphically on $R$. Indeed $b$
is fixed and the graph is the image of $X_b$ under
$(\phi,\phi_1)$. Apply Lemma~\ref{VI:k:lem:code} to the evaluation
graph over $R\times X_b$, using the original incidence family
to extend across bad parameters. The graph determines $\phi_1$
and then $x_1=\phi_1^{-1}(v)$. Thus the resulting map to a
projective space is generically injective. The smooth compact
K\"ahler manifold $R$ is Moishezon and hence projective.
\end{proof}

\begin{lemma}[Lifting a tower of fibrations]\leavevmode\label{VI:k:lem:lift}
Let $g:M\dashrightarrow B$ be dominant between smooth compact
K\"ahler manifolds and let $r:M\dashrightarrow T$ be the algebraic
reduction. Consider a tower of fibrations
\[
              B=B_1\dashrightarrow B_2\dashrightarrow\cdots
                         \dashrightarrow B_l
\]
with $B_l$ projective, on smooth compact K\"ahler models.
Let $g_i:M\dashrightarrow B_i$ be the composite and $Y_i$ the
Stein space of $(g_i,r)$ over its image, on smooth models.
There is a factorization
\[
           M\dashrightarrow Y_1\dashrightarrow\cdots
                      \dashrightarrow Y_l=T
\]
of $r$. For each $i<l$ the following assertions hold.
\begin{enumerate}
\item The very general fiber of $Y_i\dashrightarrow Y_{i+1}$
maps generically finitely onto a subvariety of a very general
fiber of $B_i\dashrightarrow B_{i+1}$. In particular if the latter
is projective, so is the former.
\item If $a_{B_i}$ factors through $B_{i+1}$, this map of
fibers is dominant. This holds in particular if the very general
fiber of $B_i\dashrightarrow B_{i+1}$ has algebraic dimension
zero, or if the tower factors $a_B$.
\end{enumerate}
Here and below a step with point fibers may be omitted.
\end{lemma}

\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:lem:lift}
Resolve all maps. The maps between the Stein spaces exist by
functoriality, or by constancy on connected fibers. Their
general fibers are connected since they are images of connected
fibers of $M\to Y_{i+1}$. As $B_l$ is projective, $g_l$ factors
through $r$, giving $Y_l=T$. These assertions remain true
on simultaneous smooth models, since modifications are
isomorphisms at general points and restrict to modifications
on general fibers.

Write $\Gamma_i\subset B_i\times T$ for the joint image of
$(g_i,r)$. On a general fiber of $Y_i\to Y_{i+1}$ the coordinate
in $T$ is fixed. Since $Y_i\to\Gamma_i$ is generically finite,
the map of this fiber to $B_i$ is generically finite onto its
image in the corresponding fiber of $B_i\to B_{i+1}$. That
fiber is very general for a very general parameter since
$Y_{i+1}\to B_{i+1}$ is dominant. A smooth compact K\"ahler
manifold mapping generically finitely to a projective variety
is Moishezon, hence projective. This proves (i).

Put $A_i=a_{B_i}(B_i)$ on a projective model. As
$\mat(B_i)\subset\mat(M)$, the map $a_{B_i}\circ g_i$ factors
through $r$. Thus the two coordinates of $\Gamma_i$ have the
same image in $A_i$, giving
\[
                       \dim\Gamma_i\leq
                     \dim T+\dim B_i-\dim A_i .
\]
For the reverse inequality apply Lemma~\ref{VI:k:lem:code} with base
$B_i$ and projective target $T$. The closed set of possible
second coordinates over $b_i$ is constant as $b_i$ varies
generally in its fiber over $A_i$. At a general smooth point of
$\Gamma_i$ the kernel of projection to $T$ therefore contains
the tangent space to that fiber in the first coordinate. This
gives equality. In particular
\begin{equation}\label{VI:k:eq:dimension}
                      \dim Y_i-\dim T=\dim B_i-\dim A_i .
\end{equation}

If $a_{B_i}$ factors through $B_{i+1}$, then
$\mat(B_i)=\mat(B_{i+1})$. Hence the two fibers in (i)
have equal dimension by \eqref{VI:k:eq:dimension}, giving dominance
since the target fiber is irreducible. For fibers of algebraic
dimension zero every meromorphic function is constant on the
very general fiber and so descends by Lemma~\ref{VI:k:lem:basic}.
In a factorization of $a_B$, equality of the meromorphic
fields follows by inclusion at both ends. This proves (ii).
\end{proof}

\subsection{Pointed embeddings of a bundle}\label{VI:sub:pointed-embeddings-bundle}

Here is a second use of the same construction. Write
$\g=\glie(\CC)$. By a meromorphic flat Lie algebra bundle of
type $\g$ we mean a rank-three holomorphic vector bundle $E$ with
a flat meromorphic connection $\nabla$ and a parallel meromorphic
Lie bracket isomorphic to $\g$ off a divisor. The polar set and
the degeneracy locus of the Killing form can be included in the
divisor.

\begin{lemma}[Symmetries of a pointed bundle]\leavevmode\label{VI:k:lem:opensym}
Let $h:Y\to B$ be a fibration of smooth compact K\"ahler
manifolds with projective very general fiber $V$. Suppose the
algebraic reduction of $Y$ factors through $h$. For a meromorphic
flat Lie algebra bundle of type $\g$ on $Y$, the group of
algebraic bundle automorphisms of $E|_V$ covering automorphisms
of $V$ and preserving the restricted bracket and connection
contains a connected algebraic group with an open orbit on $V$.
\end{lemma}

\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:lem:opensym}
We use the convention of lines to compactify the total space of
$E$ by $\widehat Y=\PP(\OO_Y\oplus E)$. This is compact K\"ahler
and its fiber $\widehat V$ over a very general $b\in B$ is
projective by GAGA. Choose a component of embeddings of
$\widehat V$ into a fixed $\PP^N$, as in the preceding
proposition, with smooth parameter model $S$ dominating $B$.
Use the main component of $Y\times_B S$ as parameter space of
pairs $(y,j)$, where $y\in V$ is marked on the zero section and
$j:\widehat V\hookrightarrow\PP^N$ is the embedding. Denote a
smooth model of this space by $Z$ and its map to $Y$ by $e$.

We encode the following data in a fixed product of projective
spaces, writing $l:\widehat V\to V$ for the bundle projection
and $o:V\to\widehat V$ for the zero section.
\begin{enumerate}
\item The embedded variety, the zero section, the hyperplane at
infinity, the graph of $o\circ l$ and the point $j(o(y))$.
\item The closure of the graph of the bracket on pairs of vectors
over the same point, in the product of three copies of the
embedded variety.
\item The graph of the horizontal subspaces of the restricted
connection in the tangent bundle of the embedded variety on the
ordinary locus, using the Grassmann bundle of $\dim V$-planes
in $T\PP^N$.
\end{enumerate}
These data define a meromorphic map $c:Z\dashrightarrow P$ with
projective target. For (i) and (ii) use Lemma~\ref{VI:k:lem:code}
on the universal images and graphs. The bracket is bilinear with
meromorphic coefficients, so its graph has a proper closure by
homogenizing in the vector variables. For (iii) the connection
gives horizontal lifts by a matrix of meromorphic functions.
The vertical tangent spaces of $\widehat Y\to B$ are given
generically by the minors of the differential. The derivative
of the universal embedding in these directions is meromorphic.
Consequently the indicated Grassmannian graph is obtained by
meromorphic minors on the main family, and the same lemma applies.
One may resolve all these graphs before taking images. We include
the zero section and the graph of the projection to ensure that
a comparison preserves the vector bundle structure.

Consider the joint image of $(e,c)$ in $Y\times P$ after
resolution. As in Proposition~\ref{VI:k:prop:projectivedescent},
the fiber of this image over $y$ is locally constant as $y$
varies generally in $V$. At a general $(y,j)$ the joint map
is a submersion to the smooth part of its image. We can thus
vary $y$ in a neighborhood in $V$ while keeping $c$ fixed and
remaining in the good parameter locus. Comparing $j$ with another
such embedding $j'$ gives an automorphism $(j')^{-1}j$ of
$\widehat V$ taking the first marked point to the second and
preserving (i)--(iii). It covers an automorphism of $V$. On each
fiber a projective transformation preserving infinity and zero is
linear on the affine chart. Thus it preserves the bracket and
the meromorphic connection as a vector bundle automorphism.

For a fixed embedding, intersect $\Aut^0(\widehat V)$ with the
stabilizers of the data other than the marked point, interpreted
intrinsically on $\widehat V$. This is an algebraic subgroup.
Indeed $\widehat V$ is projective, and stabilizing any of the
closed graph supports, including the one in the tangent
Grassmann bundle, is an algebraic condition. The comparisons
above vary from the identity by taking local sections of the
submersion through $(y,j)$. The identity component of the
stabilizer therefore has an orbit containing an analytic
neighborhood in $V$. Its orbit is Zariski open by algebraicity.
\end{proof}

\section{Horizontal sections and descent}\label{VI:k:sec:symmetry}
\currentsection{Horizontal sections and descent}

\subsection{Representations of the adjoint group}\label{VI:sub:representations-adjoint-group}
Put $G=\Aut(\g)=\PGL_2(\CC)$ and
$V_k=\Sym^{2k}\CC^2$ for $k\geq1$, with the action induced
from $\SL_2$. Thus $V_1\simeq\g$ and $V_k$ is a nontrivial
irreducible $G$-module. Multiplication of binary quadratics gives
\[
       V_k\simeq
       \Sym^k\g\,/\,Q\,\Sym^{k-2}\g ,
\]
where $Q\in\Sym^2\g$ is dual to the Killing form and the
denominator is zero for $k=1$. Indeed the map is onto by
monomials and its kernel is generated by the single conic
relation. This presentation defines the associated bundles and
connections meromorphically in terms of the Lie bracket.

\begin{lemma}[Invariants of virtually abelian subgroups]\leavevmode\label{VI:k:lem:binary}
If $\Lambda\subset G$ is virtually abelian then
$V_k^\Lambda\ne0$ for some $k\geq1$.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:lem:binary}
The identity component of its Zariski closure is abelian. If
positive-dimensional it fixes a nonzero element of its own Lie
algebra in $\g$. If trivial take any nonzero element of $\g$.
In either case the corresponding binary quadratic has a finite
orbit under $\Lambda$. The product of the distinct quadratics in
the orbit is an invariant nonzero binary form of positive even
degree.
\end{proof}

For a bundle $E$ as in Lemma~\ref{VI:k:lem:opensym} write $E_k$ for
the associated bundle on the ordinary locus. Its meromorphic
sections can be represented by trace-free tensors in $\Sym^k E$.
Indeed contraction by the Killing form has kernel complementary
to the multiples of $Q$. The projection is meromorphic since it
uses the form and its inverse. In particular the multiplication
maps $E_k\otimes E_l\to E_{k+l}$ are meromorphic and parallel.
The product of two nonzero vectors in the ordinary fibers is
nonzero, by the description as binary forms.

\begin{lemma}[Horizontal section on a projective fiber]\leavevmode\label{VI:k:lem:projectivehorizontal}
In the situation of Lemma~\ref{VI:k:lem:opensym}, for a general
projective fiber $V$ there is a $k\geq1$ such that $E_k|_V$
has a nonzero meromorphic horizontal section.
\end{lemma}

\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:lem:projectivehorizontal}
Write $L$ for the connected group of the lemma. Over a simply
connected ball of the ordinary locus on $V$, take a parallel
Lie algebra frame. An infinitesimal action on the bundle has
the form
\[
                         (w(x),A(x)u)
\]
in base and linear fiber coordinates $(x,u)$. Preservation of
the bracket gives $A(x)\in\operatorname{Der}(\g)=\ad\g$.
Preservation of the horizontal distribution gives $\dd A=0$,
by bracketing with the constant horizontal coordinate fields.
The difference from the horizontal lift of $w$ is defined
intrinsically and is meromorphic, since the action is algebraic
and the connection meromorphic. Inverting $\ad$ on its image
is likewise meromorphic. If some such difference is nonzero we
have a meromorphic horizontal section of $E_1|_V$.

Otherwise every infinitesimal action is horizontal.
Take $x$ in the open orbit at an ordinary point. The identity
component of its stabilizer $L_x$ acts trivially on $E_x$ by
the infinitesimal assertion. Thus $L_x$ acts through a finite
group. Lemma~\ref{VI:k:lem:binary} supplies a nonzero fixed vector
$a\in (E_k)_x$ for some $k$. On the open orbit set
\[
                            s(gx)=g a,\qquad g\in L .
\]
The action preserves the ordinary locus for the intrinsic
restricted data. This formula is well defined and algebraic on
that orbit by descent along $L\to L/L_x$. One can also take the
closure of the graph of $g\mapsto(gx,ga)$, which is generically
single valued over $V$. In trace-free tensor coordinates it
therefore gives a meromorphic section on $V$. The action is
horizontal infinitesimally in every associated representation,
so the section is horizontal. Here algebraicity gives meromorphic
extension even when the original connection has irregular poles.
\end{proof}

\subsection{From a single relative section to full descent}\label{VI:sub:single-relative-section-full-descent}

Let $r:M\to T$ be a holomorphic model of an algebraic reduction
and suppose that a meromorphic one-form $C$ on $M$ satisfies
\begin{equation}\label{VI:k:eq:rank3}
 C\in\Omega^1_M(*D)\otimes\g,\qquad \dd C+C\wedge C=0,\qquad
                  C(\ker\dd r)=\g
\end{equation}
at a general point, with $D$ an effective divisor bounding its
poles. The connection $\dd+\ad C$ on the trivial bundle with
fiber $\g$ induces $\nabla_k=\dd+\rho_{k*}(C)$ on $M\times V_k$,
where $\rho_k$ denotes the above representation.

\begin{proposition}[Descent of a flat Lie algebra bundle]\leavevmode\label{VI:k:prop:flatdescent}
Suppose $r$ factors through a fibration $p:M\to Y$ of smooth
compact K\"ahler manifolds. Assume that for a very general
$p$-fiber $R$ there exists $k\geq1$, possibly depending on $R$,
such that $\nabla_k|_R$ admits a nonzero meromorphic horizontal
section. Then, after modifications, $\dd+\ad C$ with its bracket
is meromorphically isomorphic to the pullback by $p$ of a
meromorphic flat Lie algebra bundle of type $\g$ on $Y$.
\end{proposition}

\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:prop:flatdescent}
For positive integers $k,j$ take
\begin{equation}\label{VI:k:eq:direct}
 \cE_{k,j}=\ker\left(
 p_*(\OO_M(jD)\otimes V_k)\xrightarrow{(\nabla_k)_{M/Y}}
 p_*\big((\Omega^1_{M/Y}/\mathrm{tors})((j+1)D)\otimes V_k\big)
 \right).
\end{equation}
The relative derivative is $p^{-1}\OO_Y$-linear, so the displayed
kernel is coherent. Differentiation raises the pole order by at
most one on each component. On a dense open of $Y$ both direct
images commute with base change and the displayed map has
constant rank. Here is the precise base change argument, also
used in \sect{VI:k:sec:torus}. The higher direct images of the
two coherent sheaves are coherent by properness
\cite[\S6, Hauptsatz~I]{k-Gra}. Shrink to the submersion
locus where these sheaves on $M$ are bundles and their higher
direct images, including degree zero, are locally free. One
can do this by removing a proper analytic subset of $Y$.
Successively cut a base ball by its coordinate hyperplanes
through the chosen point. At each cut, multiplication by
the coordinate is injective on the current bundle and on
each direct image. The long exact sequence therefore
identifies all the new direct images with the restrictions
of the old ones. At the last cut this gives base change.
Applying the constant rank condition to the map now identifies
the kernel as well. Its kernel on $R$ is precisely the space of
horizontal sections with the prescribed pole bound.

Any meromorphic horizontal section on $R$ is holomorphic outside
$D|_R$, by using local flat frames. Thus its poles are bounded
by $jD|_R$ for some $j$. Choose a fiber satisfying the hypothesis
and all the countably many base change conditions. For some
$k,j$ the generic rank in \eqref{VI:k:eq:direct} is positive.
For fixed $k$ these ranks increase weakly with $j$ and are
bounded by $\dim V_k$, by injectivity of evaluation on solutions
at an ordinary point and connectedness of the complement of the
poles. Fix a $j$ after stabilization. Evaluation of
$p^*\cE_{k,j}$ defines a nonzero meromorphic subspace
$U\subset M\times V_k$ of the stabilized rank.

The full connection preserves $U$. Indeed over a ball of
submersion in the base with coordinates $y_i$, take a section
$s$ of $\cE_{k,j}$. Since it is relatively horizontal one has
\[
                \nabla_k s=\sum_i s_i\,p^*\dd y_i.
\]
In submersion coordinates the $s_i$ have poles bounded by
$(j+1)D$. Uniqueness identifies these coefficients on the
whole inverse image of the ball. Contracting $\nabla_k^2s=0$
with a vertical field shows that the $s_i$ are relatively
horizontal, so they belong to $\cE_{k,j+1}$. Stabilization gives
the assertion as an identity of meromorphic subspaces.

The classifying map of $U$ to a Grassmannian factors through
$T$. Its ordinary derivative along $\ker\dd r$ vanishes. Hence
preservation by $\nabla_k$ implies
\[
                     \rho_{k*}(C(\ker\dd r))U\subset U.
\]
By \eqref{VI:k:eq:rank3} and irreducibility, $U=V_k$.
We have thus obtained a full relative meromorphic horizontal
frame in one nontrivial representation.

This also gives a full frame for $k=1$. In fact $\rho_{k*}$
identifies the adjoint module with a submodule of $\End V_k$.
There is an equivariant projection onto it by complete
reducibility. The matrix units of a relative horizontal frame
give a relative horizontal frame of $\End V_k$. Project and
apply $\rho_{k*}^{-1}$ to get horizontal sections spanning the
adjoint module. On any general fiber these are meromorphic,
and their poles again lie in $D|_R$. The same countable base
change argument gives $\rank\cE_{1,j}=3$ for some $j$.

We now have a meromorphic evaluation isomorphism
$p^*\cE_{1,j}\simeq M\times\g$. Take local meromorphic frames of
$\cE_{1,j}$ given by three generically independent holomorphic
sections. In their evaluation frames the connection matrix
has no vertical component. Flatness gives zero vertical
contractions of its exterior derivative, so Lemma~\ref{VI:k:lem:basic}
gives a meromorphic connection matrix on $Y$. This works also on
a ball meeting the discriminant, since the frame and its inverse
are meromorphic there. The matrices transform by the connection
rule and are flat by dominant pullback. The bracket is parallel,
so its coefficients in these frames descend in the same way.
Over the smooth locus of the construction it is the usual bracket
of $\g$ up to isomorphism.

Finally one may take a smooth modification of $Y$ on which the
pullback of $\cE_{1,j}$ modulo torsion is locally free.
For instance on the locally free locus take the identity
rank-three quotient of this sheaf, close its graph in the
relative Grassmannian and resolve. Locally this is the graph
of the quotient of a free presentation by the column space
of its relation matrix, hence is given by minors. The
tautological quotient on the modification has generically
zero kernel, necessarily the full torsion subsheaf. Resolve
the main component of the source over this modification. The connection and
bracket remain meromorphic. After including the poles and the
degeneracy of the Killing form in a divisor, the bracket is
isomorphic pointwise to $\glie$ on the complement, by the
classification of three-dimensional complex semisimple Lie
algebras.
\end{proof}

\section{Horizontal sections in algebraic dimension zero}\label{VI:k:sec:cy}
\currentsection{Horizontal sections in algebraic dimension zero}

Two compact manifolds are \emph{commensurable} if they admit
a common generically finite meromorphic cover. This relation is
transitive by taking dominating components of fiber products.
Algebraic dimension is preserved. Indeed along a generically
finite map a meromorphic function upstairs satisfies a monic
polynomial over the meromorphic field downstairs, by taking the
symmetric functions on the sheets of the finite Stein part.
The following arguments allow smooth compact K\"ahler models of
these covers.

\begin{lemma}[Virtual abelianity of linear monodromy]\leavevmode\label{VI:k:lem:virt}
Let $V_0$ be a normal compact K\"ahler klt space of algebraic
dimension zero. Every finite-dimensional complex linear
representation of $\pi_1((V_0)_{\sreg})$ has virtually abelian image.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:lem:virt}
Take a maximally quasi-\'etale cover $V'\to V_0$.
The compact analytic case is due to Guenancia
\cite[Corollary~3.6]{Gue} and Fu and Ou \cite[Theorem~2.5]{FuOu}.
For the quasi-projective case see Greb, Kebekus and Peternell
\cite[Theorem~1.5]{GGKP}. We use the formulation for linear
representations in Cao, Deng and Matsumura
\cite[Theorem~2.9]{k-CDM}. This is a finite cover, \'etale off
sets of codimension at least two. Removing such sets from the
smooth loci does not change their fundamental groups, so we have
passed to a finite-index subgroup. On the smooth locus of $V'$
the representation factors through $\pi_1(V')$. Indeed the map
on profinite completions is an isomorphism and finitely generated
linear groups are residually finite. The groups here are finitely
generated by triangulation of the compact analytic pairs.

A smooth compact K\"ahler resolution $\widetilde V'$ maps
surjectively on fundamental groups to $V'$, since loops can be
taken in the smooth locus. It has algebraic dimension zero. The
same holds on every finite \'etale cover, by the argument
preceding this lemma. None of these covers admits a fibration
onto a positive-dimensional variety of general type, as the
latter is Moishezon. Thus the resolution is weakly special
in the sense of \cite[Definition~6.24]{k-Campana}. Its
linear images are virtually abelian by
\cite[Theorem~7.10]{k-Campana}.

One can also use \cite[Theorem~1 and Corollary~4.2]{k-CCE}.
Pass to a finite \'etale cover to make the Zariski closure
connected. In its quotient by the solvable radical, take a
faithful linear representation and pass again to a cover so
that the image is torsion-free. If that semisimple quotient
were nontrivial, the Shafarevich morphism of the cited theorem
would have positive-dimensional projective base, since a
point base would give finite monodromy. Hence the closure
is solvable. The cited corollary now applies since no finite
\'etale cover admits a fibration onto a positive-dimensional
variety of general type.
\end{proof}

\begin{lemma}[Stability of the covering condition]\leavevmode\label{VI:k:lem:power}
Let $V$ have the description in Theorem~\ref{VI:k:thm:reduction}(ii).
Then $a(V)=0$ and $V$ is dominated meromorphically by a normal
compact K\"ahler klt space $W_0$ without prime divisors.
The description in (ii) persists on any smooth compact K\"ahler
generically finite cover of $V$.

In particular, a simple manifold commensurable with one satisfying
$(\Mcond)$ also satisfies $(\Mcond)$.
\end{lemma}

\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:lem:power}
Each simple factor of \eqref{VI:k:eq:products} has algebraic dimension
zero. The product has this property by restriction to slices.
So does $W$ by generic finiteness, and hence $V$ by dominance.
For a generically finite cover $V'\dashrightarrow V$ take a
smooth compact K\"ahler model of a component of $W\times_V V'$
dominating $W$ and $V'$, using graph resolutions. Such a
component exists, as one sees over a finite \'etale locus.
It is generically finite over $W$.

Replace each $U_j$ in \eqref{VI:k:eq:products} by a cover
$U_{j,0}$ from $(\Mcond)$, keeping $T_0$. This new product $P$
is klt, by the product of log resolutions. A torus of algebraic
dimension zero has no prime divisor. Indeed for a divisor
$D>0$ the theorem of the square gives
$t_x^*D+t_{-x}^*D\sim 2D$ for the translations $t_x$. These
divisors cannot all agree, since translates of $D$ cover the
torus. Their ratios would give a nonconstant meromorphic
function. The product $P$ also has no prime divisor. At a
general smooth point of a hypothetical divisor in the product
of the smooth loci, some factor direction is transverse.
Fixing the other coordinates gives a compact analytic hypersurface
in that factor, a contradiction.

Use a dominating component of the fiber product of $W$ and $P$
over \eqref{VI:k:eq:products} and resolve. The resulting common cover
maps generically finitely to $P$. Its finite Stein part $W_0\to P$
is quasi-\'etale by purity on the smooth locus. No divisor can
occur upstairs since a finite map preserves dimension. The space
$W_0$ is K\"ahler by finiteness \cite[Proposition~3.5]{k-GrafK}
and klt by the discrepancy
formula for finite quasi-\'etale maps. Indeed the canonical
class pulls back in codimension one. Over a divisorial valuation,
normalization after base change multiplies the log discrepancy
by the ramification index, by the ramification formula at the
generic point. Thus positivity is preserved. The meromorphic map
$W_0\dashrightarrow V$ is dominant, and is generically finite
when the original map $W\dashrightarrow V$ was. The last
assertion follows by taking just one simple factor.
\end{proof}

\begin{lemma}[Taking norms of horizontal or closed tensors]\leavevmode\label{VI:k:lem:norm}
Let $c:P\to V$ be a surjective map of smooth compact K\"ahler
manifolds. The following two assertions hold.
\begin{enumerate}
\item If $c^*E_l$ has a nonzero meromorphic horizontal section
for a meromorphic flat Lie algebra bundle $E$ on $V$, then
$E_k$ does for some $k\geq1$.
\item Suppose $c^*\HH$ for a foliation $\HH$ on $V$ is defined
by a closed meromorphic one-form. Some positive tensor power of
the conormal of $\HH$ has a nonzero meromorphic section which
locally at a general point is a power of a closed one-form.
\end{enumerate}
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:lem:norm}
Take the Stein factorization $P\to V'\to V$. In (i), using
meromorphic frames locally in the base, the coefficients of the
horizontal tensor are constant along connected fibers. Indeed,
the pullback connection has zero matrix in the vertical
directions. In (ii) the defining form vanishes on vertical
directions and is closed, so is basic over the submersion locus.
To extend over $V'$ write the form in pulled-back coordinate
differentials from $V$. The coefficients are meromorphic and
constant on connected general fibers. In both cases they
define meromorphic functions on the normal Stein base by the
graph argument of Lemma~\ref{VI:k:lem:basic}.

Let $m$ be the degree of $V'\to V$. In (i) multiply the $m$
values over an ordinary point using multiplication of binary
forms. The result is a nonzero horizontal section of $E_{ml}$.
In (ii) the forms on the sheets are proportional, as they all
define $\HH$. Their tensor product is a section in conormal
degree $m$. Locally write them as $h_i\alpha$, with $\alpha$
the first of the closed forms. Then $\dd h_i\wedge\alpha=0$,
so $(\prod h_i)^{1/m}\alpha$ is closed where a branch can
be chosen.

Both products are invariant under permutations of the sheets.
For extension take a resolution of the normalization of the
closure of a connected component of the ordered distinct sheets
in the $m$-fold fiber product of the finite cover. The products
there have meromorphic coefficients in local frames from $V$,
and these descend by normalized trace as in Lemma~\ref{VI:k:lem:trace}.
\end{proof}

\begin{proposition}[Horizontal section in algebraic dimension zero]\leavevmode\label{VI:k:prop:horizontal}
Let $V$ be as in Theorem~\ref{VI:k:thm:reduction}(ii). Let $E$ be a meromorphic flat Lie
algebra bundle of type $\g$ on $V$. Then $E_k$ has a nonzero
meromorphic horizontal section for some $k\geq1$.
\end{proposition}

\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:prop:horizontal}
Take the cover from Lemma~\ref{VI:k:lem:power} and a resolution of
its graph
\[
                       W_0\xleftarrow{b}P\xrightarrow{c}V.
\]
Since $W_0$ has no divisors, there is a big open set
$W^\circ\subset (W_0)_{\sreg}$ over which $b$ is an isomorphism
and $c$ avoids the poles, degeneracies and singularities of the
given structure. Indeed their inverse images are proper analytic
subsets of $P$, whose images under $b$ are proper and hence of
codimension at least two in $W_0$. The fundamental group of
$W^\circ$ is that of $(W_0)_{\sreg}$. The space $W_0$ has
algebraic dimension zero, since any nonconstant meromorphic
function has a divisorial pole on a compact normal space.
By Lemmas~\ref{VI:k:lem:virt} and \ref{VI:k:lem:binary}, for some $l\geq1$
there is a single-valued nonzero horizontal holomorphic section
of $c^*E_l$ over $W^\circ$.

We explain why it has meromorphic extension. View it as a
trace-free tensor in $c^*\Sym^l E$. The sheaf
$(b_*c^*\Sym^l E)^{**}$ on $W_0$ is reflexive and agrees with
that tensor bundle on the indicated big open set. The section
extends by Hartogs for reflexive sheaves, and pulls back
meromorphically to $P$. Indeed the double dual agrees with the
original direct image after multiplying local sections by a
suitable nonzero local denominator, and the evaluation map is an
isomorphism over $W^\circ$. Trace-freeness and horizontality
persist by meromorphic continuation.

Apply Lemma~\ref{VI:k:lem:norm}(i) to $c$. This avoids any assumption
on the growth of solutions at irregular poles.
\end{proof}

\section{Rank of a projective triple}\label{VI:k:sec:rank}
\currentsection{Rank of a projective triple}

\begin{proposition}[Exclusion of relative rank three]\leavevmode\label{VI:k:prop:rank}
Let $r:M\to T$ be an algebraic reduction with a factorization
of $r$ having fibers of types \textup{(i)} and \textup{(ii)}
of Theorem~\ref{VI:k:thm:reduction}. If $C$ is a meromorphic
$\g$-valued one-form satisfying \eqref{VI:k:eq:mc}, then
\[
                    \rank(C|_{\ker\dd r})\leq2
\]
at a general point.
\end{proposition}

\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:prop:rank}
Suppose the rank is three. Write the given factorization on
smooth models as
\[
                M=M_0\longrightarrow M_1\longrightarrow\cdots
                                     \longrightarrow M_l=T .
\]
Use induction on $i$ to descend the trivial Lie algebra bundle
with connection $\dd+\ad C$ from $M$ to $M_i$. The assertion
at $i=0$ is immediate. Write $E$ for the descended bundle at
stage $i$. The map $M_i\to T$ is its algebraic reduction by
inclusion of function fields. For $i<l$ let $V$ be a very
general fiber of $M_i\to M_{i+1}$. If $V$ is projective, use
Lemma~\ref{VI:k:lem:projectivehorizontal}. In the second case of
Theorem~\ref{VI:k:thm:reduction} use Proposition~\ref{VI:k:prop:horizontal}.
In either case some $E_k|_V$ has a nonzero meromorphic horizontal
section.

Pull that section back to the corresponding very general fiber
of $M\to M_{i+1}$ and use the meromorphic descent isomorphism.
The fiber is connected and maps onto $V$. The isomorphism is
defined generically on it, so the resulting section for
$\nabla_k$ is nonzero, meromorphic and horizontal.
Proposition~\ref{VI:k:prop:flatdescent}, applied on $M$ to the
composite $M\to M_{i+1}$, gives the next descent. We may
resolve the finite diagram again after each step. The very
general fibers change only by modifications, which preserve
both fiber conditions.

At the last stage the bundle on $T$ has a nonzero meromorphic
section by projectivity and GAGA. Its pullback under the descent
isomorphism is a meromorphic function $s:M\dashrightarrow\g$
satisfying
\[
                    \dd s(v)+[C(v),s]=0
                              \qquad(v\in\ker\dd r).
\]
Every coordinate of $s$ comes from $T$, so $\dd s(v)=0$.
Equation~\eqref{VI:k:eq:rank3} makes $s$ central in $\g$, a
contradiction.
\end{proof}

\begin{lemma}[Lower relative ranks]\leavevmode\label{VI:k:lem:ranktwo}
Let $r:M\to T$ be an algebraic reduction. Suppose that a global
meromorphic triple \eqref{VI:k:eq:tp} defines a foliation $\HH$ on $M$,
with $\rank(C|_{\ker\dd r})\leq2$ at a general point. Then
$\HH$ descends to $T$ or is transversely affine.
\end{lemma}

\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:lem:ranktwo}
If $\omega$ vanishes on the general fibers, apply
Lemma~\ref{VI:k:lem:basic}. Otherwise put
$H=C(\ker\dd r)$. It factors meromorphically through $T$ as a
subspace of $\g$. On a general fiber it is constant, and the
Maurer--Cartan equation on pairs of vertical fields makes it a
Lie subalgebra.

In rank one, $\eta$ restricted to vertical directions is a
multiple $b\omega$ there. The factor $b$ is a meromorphic function
on $M$. The form $\eta-b\omega$ is horizontal. Express it in the
pullback of a rational coframe on $T$. Its coefficients are global
meromorphic functions, hence it is $r^*\beta$ for a rational
one-form $\beta$. We have
$\dd\omega=r^*\beta\wedge\omega$, so
$r^*\dd\beta\wedge\omega=0$. Evaluating on a vertical vector
where $\omega$ is nonzero gives $\dd\beta=0$.
This is an affine structure.

Suppose now that the rank is two. We show that $H$ is preserved
by $\dd+\ad C$. On the generic locus the class of $C$ modulo $H$
is a one-form in base directions with values in $\g/H$.
Choose a rational coframe on $T$ and a rational frame of the
quotient on $T$, which exists because the subspace map is rational
on this projective base. All the coefficients in these frames
are global meromorphic functions on $M$ and come from $T$.
In particular, if $w$ is a projectable local field and $u$ is
vertical, then $u(C(w))\in H$. The equation
\[
    w(C(u))+[C(w),C(u)] = u(C(w))+C([w,u])
\]
now proves preservation, since the $C(u)$ generate $H$ and
projectable fields span the tangent bundle on the submersion
locus.

Every two-dimensional subalgebra of $\glie$ is the stabilizer
of a unique line in $\CC^2$. This line depends algebraically on
the subalgebra, for it is the kernel of any nonzero element of
its derived algebra. It therefore gives a meromorphic line $\ell$
which is parallel for $\dd+C$, by preservation of $H$.
The defining section of $\HH$ is the second coordinate line,
which cannot coincide generically with $\ell$ because $\omega$
is nonzero. A meromorphic change of frame keeping the defining
line and taking the first coordinate line to $\ell$ puts the
connection in upper triangular form
\[
                  \dd+\begin{pmatrix}a&\omega'\\0&b\end{pmatrix}.
\]
Its diagonal entries are closed and
$\dd\omega'=(b-a)\wedge\omega'$, as required.
\end{proof}

\begin{corollary}[The step with projective fibers]\leavevmode\label{VI:k:cor:projectivefibers}
Let $f:X\to B$ be as in Proposition~\ref{VI:k:prop:embedding}.
Suppose $a_B$ has a factorization as in
Theorem~\ref{VI:k:thm:reduction}. Then $\FF$ is transversely affine
or descends to $a_X$.
\end{corollary}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:cor:projectivefibers}
Use Proposition~\ref{VI:k:prop:embedding}. Apply Lemma~\ref{VI:k:lem:lift}
to $g=f\circ e:Z\dashrightarrow B$. This factors $q$ in
\eqref{VI:k:eq:rq} with generically finite covers of the fibers
of the given steps. A smooth compact K\"ahler generically finite
cover of a projective manifold is Moishezon and hence projective.
The second fiber condition is preserved by Lemma~\ref{VI:k:lem:power}.
Prepending the projective-fiber map $p$ now gives the required
factorization for $r=a_Z$.

On $Z$ the lifted foliation is generically transverse to
a global meromorphic vector field by the pointed embedding
construction. This is the hypothesis of
\cite[Corollary~1.2]{GV} on the compact complex
manifold $Z$. The pulled-back
foliation either comes from the algebraic reduction or admits
a global meromorphic triple. In the notation of
\cite[(4)]{GV} take
$(\omega,\eta,\gamma)=(\omega_0,-\omega_1,\omega_2)$.
In the alternative normalization of \cite[\S2.3]{GV},
where $\dd\omega_1=2\omega_0\wedge\omega_2$, take
$\gamma=2\omega_2$. In the triple case apply Proposition~\ref{VI:k:prop:rank} and
Lemma~\ref{VI:k:lem:ranktwo}. Thus in all cases the lifted foliation
is transversely affine or comes from a projective variety. Apply
Lemma~\ref{VI:k:lem:trace} or Proposition~\ref{VI:k:prop:projectivedescent}
to $Z\dashrightarrow X$.
\end{proof}

\section{Fibers of algebraic dimension zero}\label{VI:k:sec:torus}
\currentsection{Fibers of algebraic dimension zero}

The following finiteness theorem is due to Krasnov
\cite[p.~120]{Krasnov}, extending the surface result of
Kodaira \cite{Kod60}. Fischer and Forster
\cite[pp.~88--89]{FischFor} prove more generally that a
compact complex space has only finitely many irreducible
hypersurfaces which are contained in no polar set of a
meromorphic function. We give the short argument by
logarithmic differentials for the case needed here.

\begin{lemma}[Finiteness of prime divisors]\leavevmode\label{VI:k:lem:torus}
Every smooth compact complex manifold $V$ of algebraic dimension
zero has only finitely many prime divisors.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:lem:torus}
Send the free complex vector
space on the primes to $H^1(V,\Omega_V^1)$ by sending a divisor
to the logarithmic differentials of its change of local equation.
Every element of the kernel is a residue vector of a global
meromorphic one-form. Indeed form the corresponding linear
combinations of local logarithmic differentials and correct
them by holomorphic one-forms on the charts. The vanishing
of the class permits the correction, and taking the residue
at a general smooth point of each prime recovers the coefficient.
Linearly independent kernel vectors thus give linearly independent
meromorphic one-forms. There can be at most $\dim V$ such forms.
A dependence at a general point on a maximal generically
independent subfamily would have global meromorphic coefficients,
by ratios of minors, and these are constants. Since the target
cohomology space is finite-dimensional, so is the free space.
\end{proof}

\begin{lemma}[Replacing active simple factors by tori]\leavevmode\label{VI:k:lem:slices}
Suppose $V$ is as in Theorem~\ref{VI:k:thm:reduction}(ii) and $\HH$
is a foliation on $V$. Suppose $(\Scond)$ holds for each simple
manifold commensurable with one of the factors $U_j$ in
\eqref{VI:k:eq:products}. Then some positive tensor power of the
conormal of $\HH$ has a nonzero meromorphic section which locally
at a general point is a power of a closed one-form.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:lem:slices}
Resolve the two maps from $W$ in that theorem, writing them
\[
     V\xleftarrow{c} W\xrightarrow{\phi}
                     T_0\times U_1\times\cdots\times U_s .
\]
Let $\HH'=c^*\HH$. At a general point $\phi$ is \'etale.
Call a simple factor $U_j$ active if the tangent space to that
factor, lifted by $\dd\phi$, is not contained in $T\HH'$ at a
general point. This is a generic rank condition.

For an active factor project away from $U_j$. On a suitable
connected component of a general fiber of the resulting map
from $W$, the restriction of $\HH'$ is a foliation. That
component maps generically finitely onto $U_j$ and is simple.
Indeed a proper positive-dimensional subvariety through a very
general point in the finite unramified locus would have an
image of the same dimension through a very general point of
$U_j$. Apply $(\Scond)$ to this component. We obtain a torus
mapping generically finitely and meromorphically to $U_j$.
It has algebraic dimension zero.

Replace the active factors by these tori and take a smooth
model $W'$ of a dominating component of the resulting fiber
product. We have a generically finite map
\[
                  W'\longrightarrow
                    T'\times\prod_{j\ \mathrm{inactive}} U_j ,
\]
where $T'$ includes $T_0$. The pullback of $\HH'$ annihilates
all the inactive directions in the sense that its conormal
vanishes on them. Thus the conormal is a line in the span
of the pullbacks of the translation-invariant one-forms of $T'$.
The dimension of $T'$ must be positive, since the pullback
conormal is nonzero. The map assigning this line in a fixed
projective space is meromorphic, by taking minors of the
differential on the locus of generic finiteness. It is constant
because $a(W')=0$. This last equality follows from $a(W)=0$
and generic finiteness. Hence the foliation on $W'$ is given
by one closed form, a constant linear combination of those
invariant forms. Apply Lemma~\ref{VI:k:lem:norm}(ii) to $W'\to V$.
\end{proof}

\begin{lemma}[Spreading the poles on the fibers]\leavevmode\label{VI:k:lem:poles}
Let $f:X\to B$ be a fibration of smooth compact K\"ahler manifolds
whose very general fiber $V$ has only finitely many prime divisors.
There is a countable collection of divisors on $X$ whose
restrictions to a very general $V$ contain every prime divisor
of $V$ among their components.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:lem:poles}
Use the relative cycle space in dimension $\dim V-1$.
Discard the countably many proper images of components that do
not dominate $B$. For every remaining compact component, take
the proper image in $X$ of its incidence. On a very general fiber
the supports are contained in the finite union of prime divisors,
so this image is proper. A component dominating $B$ whose fiber
contains a divisor at a very general point of $B$ has codimension
one in $X$ by the fiber dimension theorem. Retaining all such
components proves the assertion. Fiber dimension jumps and images
of nondominating incidence components may all be discarded in the
same countable exceptional union.
\end{proof}

\begin{proposition}[The intrinsic affine connection]\leavevmode\label{VI:k:prop:affinetorus}
Let $f:X\to B$ be a fibration of smooth compact K\"ahler manifolds.
Suppose its very general fiber $V$ has algebraic dimension zero.
Let $\FF$ be generically transverse to the fibers. Assume the
conclusion of Lemma~\ref{VI:k:lem:slices} for the induced foliation on
$V$. Then $\FF$ is transversely affine.
\end{proposition}

\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:prop:affinetorus}
Write $\cL=N_{\FF}^{-1}\hookrightarrow\Omega_X^1$.
Restriction gives a meromorphic identification of $\cL|_V$
with the conormal of the restricted foliation. Its saturation
on $V$ may differ along a divisor. By hypothesis there is a
meromorphic section of $\cL^{\otimes m}|_V$ for some $m>0$,
locally a power of a closed form under relative restriction
at general points. By Lemmas~\ref{VI:k:lem:torus} and \ref{VI:k:lem:poles}
its poles can be bounded by the restriction
of a divisor $D$ in a fixed countable collection of effective
divisors on $X$, allowing all finite sums and multiplicities.

For some pair $(m,D)$ the direct image
\[
                    f_*\big(\cL^{\otimes m}(D)\big)
\]
has positive generic rank, by taking a very general fiber where
base change holds for every pair, as in the proof of
Proposition~\ref{VI:k:prop:flatdescent}. Indeed, if all generic ranks
were zero, countability would give a common very general
fiber with no such section. The chosen direct image has rank one, since a ratio of two
nonzero sections of a line bundle on $V$ is constant. A local
generic generator over a ball of $B$ gives a meromorphic section
$s$ of $\cL^{\otimes m}$ over the full inverse image of that ball.
At a jumping point use any local coherent generator
that is nonzero generically. Indeed the direct image is
torsion-free, since multiplication by the pullback of any
nonzero local function is injective on the line bundle.
Finitely many local generators span its rank-one generic
fiber, so at least one suffices. On overlaps
any two choices differ by the pullback of a meromorphic function
on $B$.

In a local scalar generator $\theta$ of $\cL$ write
$s=h\theta^{\otimes m}$. Put
\[
              C_\theta=\dd\theta+\frac1m\dlog h\wedge\theta .
\]
This two-form restricts to zero on the general fibers.
Indeed, on any very general $V$, let $s_0$ be a tensor in
degree $m_0$ as in the hypothesis. The ratio
$(s|_V)^{\otimes m_0}/s_0^{\otimes m}$ is a nonzero meromorphic
function on $V$, hence constant. Local roots of $s|_V$ are
therefore constant multiples of local roots of $s_0$. Thus
$h^{1/m}\theta$ is relatively closed at ordinary points. Vanishing on very general fibers suffices for
the relative meromorphic identity.

Integrability gives $C_\theta\wedge\theta=0$. Since $\theta$
is nonzero in the relative cotangent space, there is a unique
meromorphic form $\beta$ annihilating the vertical tangent spaces
such that
\begin{equation}\label{VI:k:eq:beta}
                         C_\theta=\beta\wedge\theta.
\end{equation}
In fact divide $C_\theta$ by $\theta$. Its relative vanishing
says that the relative part of the quotient is a multiple of the
relative part of $\theta$. Subtract that multiple of $\theta$.
Uniqueness follows from the same transversality. Under
$\theta\mapsto u\theta$ we have $h\mapsto h/u^m$ and
$C_\theta\mapsto u C_\theta$, so $\beta$ is defined on the
whole inverse image of the ball.

In base coordinates write $\beta=\sum b_i f^*\dd y_i$.
The $b_i$ are meromorphic and constant on very general fibers
because $a(V)=0$. They descend by Lemma~\ref{VI:k:lem:basic}.
Thus $\beta=f^*\lambda$. Taking the exterior derivative in
\[
         \dd\theta=
           \left(f^*\lambda-\tfrac1m\dlog h\right)\wedge\theta
\]
gives $f^*\dd\lambda\wedge\theta=0$, whence $\dd\lambda=0$
by transversality. Replacing $s$ by $f^*v\,s$ changes $\beta$
by $\tfrac1m f^*\dlog v$. Consequently
$\eta=\beta-\tfrac1m\dlog h$ is independent of this choice and
transforms by $+\dlog u$ under $\theta\mapsto u\theta$.
These are exactly \eqref{VI:k:eq:aff}, including meromorphic extension
over the discriminant.
\end{proof}

\section{Proof of the reduction}\label{VI:k:sec:proof}
\currentsection{Proof of the reduction}

\begin{lemma}[Minimal factors of the relative algebraic reduction]\leavevmode\label{VI:k:lem:refine}
Let $p:X'\dashrightarrow B$ be a fibration of smooth compact
K\"ahler manifolds. Suppose that its very general fiber $V$
satisfies $d(V)\leq d$. There is a factorization of $p$ into
fibrations with very general fibers of the following kinds.
\begin{enumerate}
\item A projective manifold.
\item A manifold commensurable with a power $U^r$ of a simple
compact K\"ahler manifold $U$ of dimension at most $d$.
\end{enumerate}
\end{lemma}

\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:lem:refine}
Take a holomorphic model of $p$. By relative algebraic reduction
\cite[\S2.5, Proposition~4]{k-FujikiRelative} we may factor it as
\[
                         X'\dashrightarrow R\dashrightarrow B
\]
so the first map induces the algebraic reduction of the very
general fiber over $B$. The second map has Moishezon very general
fiber, hence projective on a smooth compact K\"ahler model.
The first map has relative dimension $\dim V-a(V)\leq d$.

Refine the first map into minimal fibrations, by inserting
intermediate fibrations whenever possible. This stops because
the dimensions strictly decrease. We allow bimeromorphic
changes throughout. The new bases have models in class $\mc C$,
since they are meromorphic images of compact K\"ahler manifolds.
By the minimal fibration theorem of Campana, Oguiso and Peternell
\cite[Theorem~2.4(1), preprint numbering]{k-COP}, each very general
fiber is Moishezon or has algebraic dimension zero and is
commensurable with a power of a simple manifold. In the latter
case smooth compact K\"ahler models can be used for the simple
factor as well, by dominance from a space in class $\mc C$.
Here the term \emph{isotypically semi-simple} in the cited
theorem means commensurable with a product of copies of one
simple factor. The total relative dimension available for these steps is
at most $d$. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{VI:k:thm:reduction}]\leavevmode\phantomsection\label{VI:proof:k:thm:reduction}
First suppose $X_0=X$ and that the tower is a factorization
of $a_X$ with the specified two kinds of fiber. We use $(\Scond)$ for simple manifolds
commensurable with the factors in (ii). Indeed, these manifolds
satisfy $(\Mcond)$ by Lemma~\ref{VI:k:lem:power}, and we prove
$(\Mcond)\Rightarrow(\Scond)$ in Corollary~\ref{VI:k:prop:sd}.
For factors of dimension at most three we can use
Proposition~\ref{VI:k:prop:sthree} instead, independently of the
argument in the appendix.

Induct on the number of steps. With no steps the conclusion
is immediate. Resolve the maps and take the first step to be
$f:X\to B$. The rest of the factorization represents the
algebraic reduction $b:B\to A$ of $B$, since
\[
                \CC(A)\subset\mat(B)\subset\mat(X)=\CC(A).
\]
If $\FF$ is tangent to the fibers of $f$, it descends to $B$
by Lemma~\ref{VI:k:lem:basic}. Apply induction. An affine structure
pulls back by \eqref{VI:k:eq:aff}, and descent to $A$ gives the same
descent on $X$.

Otherwise $\FF$ induces a foliation on the very general fiber.
In case (i) Corollary~\ref{VI:k:cor:projectivefibers} gives the
result. In case (ii) use Lemmas~\ref{VI:k:lem:power} and
\ref{VI:k:lem:slices}, and then Proposition~\ref{VI:k:prop:affinetorus}.
This gives a transverse affine structure. In either case the
conclusions on the resolution descend by Lemma~\ref{VI:k:lem:trace}
or Proposition~\ref{VI:k:prop:projectivedescent}.

Consider now a general tower \eqref{VI:k:eq:tower} with these two
types of fiber. Apply Lemma~\ref{VI:k:lem:lift} with $M=B=X_0$
and $g$ the identity. The first Stein space is $X_0$ up to
modification, and the last one is the algebraic reduction
base of $X_0$. Projective fibers remain projective. For a
fiber of type (ii), algebraic dimension is zero by
Lemma~\ref{VI:k:lem:power}, so the new fiber is a generically
finite cover of it. By the same lemma the new fiber still
has type (ii). Apply the case just proved to the pullback
of $\FF$ on $X_0$. Descend by Lemma~\ref{VI:k:lem:trace} or
Proposition~\ref{VI:k:prop:projectivedescent} along $X_0\dashrightarrow X$.

Finally, if $d(V_i)\leq d$ for the steps of a given tower,
apply Lemma~\ref{VI:k:lem:refine} separately to each
step. Under $(\Mcond_d)$ every resulting step has one of the
two required types, so the preceding proof applies.
\end{proof}

\begin{corollary}[Products of tori and simple factors]\leavevmode\label{VI:k:cor:productcover}
Let $P$ be smooth projective, $T$ any complex torus, and
$U_j$ simple compact K\"ahler manifolds satisfying $(\Mcond)$.
If $X$ is dominated meromorphically by a compact K\"ahler
manifold $M$ admitting a generically finite dominant
meromorphic map
\[
                 M\dashrightarrow P\times T\times
                                        \prod_{j=1}^s U_j ,
\]
then $\FF$ is transversely affine or descends to $a_X$.
In particular the assertion for meromorphic images of
generically finite covers of arbitrary complex tori has no
dimension bound and uses no hypothesis on simple manifolds.
\end{corollary}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:cor:productcover}
The product on the right has a tower to a point as in
Theorem~\ref{VI:k:thm:reduction}. For the torus, use induction
on dimension. If $a(T)=0$ it is already an allowed fiber.
Otherwise take a nonzero effective divisor, and average its
current of integration over translations. This gives an
invariant semipositive representative of a nonzero integral
class. Its kernel is a complex subspace rational for the
lattice, by integrality of the alternating form. Dividing
by the corresponding subtorus gives a projective torus by
the positive integral class on the quotient. Apply induction
to the kernel, inserting the intermediate quotients of $T$
by the successive subtori. The other factors of the product
can be projected away one at a time.

Apply Lemma~\ref{VI:k:lem:lift} to the given generically finite
map and this tower. The first Stein space is bimeromorphic
to $M$ by generic finiteness. As in the preceding proof the
lifted tower satisfies the same conditions. Use
Theorem~\ref{VI:k:thm:reduction} with the map to $X$.
\end{proof}

\begin{corollary}[One more dimension under a condition on the fiber]\leavevmode\label{VI:k:cor:four}
Assume $(\Mcond_d)$, with $d\geq1$. The alternatives of
Theorem~\ref{VI:k:thm:low} hold if the steps of a tower \eqref{VI:k:eq:tower}
have $d(V_i)\leq d+1$ and satisfy the following additional
condition for each $d(V_i)=d+1$. The very general fiber of
the relative algebraic reduction $X_i\dashrightarrow R_i$
of the step is either non-simple or simple satisfying
$(\Mcond)$. In particular this applies with $d=3$ to a
non-simple compact K\"ahler fourfold of algebraic dimension zero.
\end{corollary}

\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:cor:four}
In the proof of Lemma~\ref{VI:k:lem:refine} the only new case occurs
if one simple factor has dimension $d+1$. Then the entire
first map has relative dimension $d+1$, there is just one
minimal step, and the power is one. Its very general fiber
is simple. Indeed simplicity is preserved by generically finite
correspondences, by lifting and projecting subvarieties through
very general points in the finite unramified loci. By hypothesis
this fiber satisfies $(\Mcond)$ and can be used as the single
factor in \eqref{VI:k:eq:products}. The assertion in dimension four
uses Proposition~\ref{VI:k:prop:mthree} below.
\end{proof}

\subsection{From descent to the compact K\"ahler alternative}\label{VI:sub:descent-compact-kahler-alternative}

\begin{proof}[Proof of Theorem~\ref{VI:k:thm:general}]\leavevmode\phantomsection\label{VI:proof:k:thm:general}
Under the hypotheses of Theorem~\ref{VI:k:thm:low} or
Theorem~\ref{VI:k:thm:reduction} we have the required affine
structure or descent. In the affine case the triangular
connection on $N_{\FF}\oplus\OO_X$ in \sect{VI:k:sec:descent}
gives a projective structure. In the descent case write
$\FF=a_X^*\HH$.

\emph{Algebraic dimension zero.} The base is a point. Its
cotangent space admits no line, so this branch is impossible.

\emph{Algebraic dimension one.} A nonconstant $h\in\CC(A)$
gives the meromorphic first integral $h\circ a_X$. Its
differential is nonzero at a general point and defines $\FF$
after saturation, since the conormal on the curve has rank
one. This closed differential gives a transverse affine
structure, also over the zeros and poles by meromorphic
change of generator in \eqref{VI:k:eq:aff}.

\emph{Algebraic dimension two.} Use $S=A$, $\pi=a_X$ and
$\GG=\HH$. The foliation on $S$ has rank one.

\emph{Algebraic dimension at least three.} Apply Theorem~\ref{V:thm:all} to $(A,\HH)$, in
dimension $a(X)$. In the projective-structure case take a
rational triple \eqref{VI:k:eq:tp} on $A$. Its first form remains
generically nonzero because $a_X$ is dominant and generically
submersive. All three pullbacks are meromorphic on $X$.
Indeed one can compute them on a smooth graph resolution
and descend the coefficients in local coordinate differentials
by Lemma~\ref{VI:k:lem:basic}. The equations hold by meromorphic
continuation. The triple therefore gives the required
structure on the trivial rank-two bundle.
In the surface case compose $a_X$ with the dominant rational
map $f:A\dashrightarrow S$ of that theorem. On the common
open set of submersions the two pullbacks have the same
tangent spaces, so
\[
                     \FF=(f\circ a_X)^*\GG .
\]
Here and in the preceding cases equality extends by saturation.
Locally a saturated subsheaf of the tangent sheaf is its
intersection with its meromorphic span inside the meromorphic
tangent sheaf.

For the last assertion use Corollary~\ref{VI:k:cor:hw} below
and apply Theorem~\ref{VI:k:thm:reduction} to $X\dashrightarrow A$.
\end{proof}

\section{Covers and the low-dimensional cases}\label{VI:k:sec:low}
\currentsection{Covers and the low-dimensional cases}

\begin{lemma}[Contracting every prime divisor]\leavevmode\label{VI:k:lem:contract}
Let $W$ be smooth compact K\"ahler of algebraic dimension zero
with $K_W$ $\QQ$-effective. Let $D$ be a reduced divisor containing
every prime divisor of $W$. Suppose $(W,\epsilon D)$ is klt for
some rational $\epsilon>0$ and has a good K\"ahler minimal model
given by flips and divisorial contractions. Then this model is
klt, has no prime divisors, and its canonical bundle is
$\QQ$-linearly trivial.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:lem:contract}
On the model $W_0$ write $D_0$ for the image cycle.
Since $a(W_0)=a(W)=0$, ratios of sections are constant.
Thus a globally generated Cartier multiple of
$K_{W_0}+\epsilon D_0$ is generated by one nowhere vanishing
section and is trivial. Push forward
an effective $\QQ$-divisor representing $K_W$. Since the program
extracts no divisor, the result represents $K_{W_0}$. Adding
$\epsilon D_0$ gives an effective rational divisor linearly
trivial over $\QQ$, hence zero by compactness. Thus $D_0=0$ and
$K_{W_0}\sim_{\QQ}0$. The pair remains klt. Every divisor on
$W_0$ would have a strict transform on $W$ and hence would occur
in $D_0$.
\end{proof}

\begin{corollary}[The covering property from good minimal models]\leavevmode\label{VI:k:cor:hw}
Every simple compact K\"ahler manifold is bimeromorphic to a
normal compact K\"ahler klt space without prime divisors.
In particular it satisfies $(\Mcond)$.
\end{corollary}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:cor:hw}
Let $W$ be simple and let $D$ be the reduced sum of the
prime divisors on $W$. The sum is finite by
Lemma~\ref{VI:k:lem:torus}. Simplicity excludes uniruledness,
so $K_W$ is \psef\ by \cite[Theorem~1.1]{k-Ou}. Hacon and
Wang \cite[Corollary~1.2]{k-HW} applied with zero boundary give
$K_W\sim_\QQ G$ for an effective rational divisor $G$.
Choose a small rational $\epsilon>0$ such that $(W,\epsilon D)$
is klt. Since $K_W+\epsilon D$ is again \psef, the same corollary
gives a good minimal model for this pair.

We specify why this model can be taken to extract no divisor,
as required in Lemma~\ref{VI:k:lem:contract}. Follow the proof
of \cite[Corollary~1.2, p.~22]{k-HW}. The source is smooth,
hence strongly $\QQ$-factorial. Choose a K\"ahler class $\omega$
large enough that $K_W+\epsilon D+\omega$ is nef. Run the
ordinary program with scaling of $\omega$ as in
\sect{VI:n:sec:program}. It terminates by Hacon and Wang
\cite[Theorem~1.1]{k-HW} and consists of flips and divisorial
contractions. On the nef model semiampleness follows from
\cite[Theorem~1.2]{k-OAILog}, whose subadditivity hypothesis
is supplied by \cite[Corollary~6.2]{k-OAIOrb} (see
Remark~\ref{VI:k:rem:inputs}). Lemma~\ref{VI:k:lem:contract}
now gives the assertion.
\end{proof}

\begin{proposition}[Covering property in dimensions two and three]\leavevmode\label{VI:k:prop:mthree}
Statement $(\Mcond_3)$ holds.
\end{proposition}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:prop:mthree}
A simple compact K\"ahler threefold is bimeromorphic to a
quotient of a complex torus by a finite group
\cite[Corollary~1.4]{k-DOII}. The torus has algebraic dimension
zero and hence no divisors by the translation argument in
Lemma~\ref{VI:k:lem:power}.

A simple compact K\"ahler surface is bimeromorphic to a torus
or a K3 surface of algebraic dimension zero \cite[\S1, p.~2]{k-CDV}.
In the K3 case, pass to the smooth K3 model $W$. It has only
finitely many prime divisors. Indeed $\Pic^0(W)=0$, so a
rational dependence among their classes would give, after
clearing denominators and torsion, a nonconstant meromorphic
function. The classes are therefore independent in the
finite-dimensional N\'eron--Severi space. Take $D$ to be their
reduced sum and choose $\epsilon>0$ rational and small so that
$(W,\epsilon D)$ is klt, as one sees on a log resolution.
Since $K_W\sim0$, the surface minimal model program and abundance
\cite[Theorems~6.1--6.3]{k-DOI} give a good minimal model.
Here $W$ is non-uniruled and the adjoint is effective. Each
contraction drops the Picard number, and abundance applies to
the nef adjoint on the final normal K\"ahler surface.
Lemma~\ref{VI:k:lem:contract} applies.
\end{proof}

The following argument also works in higher dimensions.

\begin{lemma}[Torus domination from a meromorphic one-form]\leavevmode\label{VI:k:lem:toruscriterion}
Let $U$ be simple and satisfy $(\Mcond)$.
Suppose a smooth compact K\"ahler generically finite cover of $U$
carries a nonzero meromorphic one-form. Then a complex torus
dominates $U$ generically finitely. The same conclusion holds
if the normal line $N$ of a foliation on $U$ has some positive
power with a nonzero meromorphic section.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:lem:toruscriterion}
For the last assertion extract a root of the section on a
generically finite cover. More explicitly, in the projective
completion of the total space of $N$ take the closure of the
equation $v^m=s$ for a nonzero meromorphic section $s$ of
$N^m$, clearing local denominators. Resolve a dominating component.
The tautological meromorphic section divides the pulled-back
$N$-valued form and gives a nonzero meromorphic one-form.

Now let $V$ be the generically finite cover carrying the form.
Since $V$ is simple and commensurable with $U$,
Lemma~\ref{VI:k:lem:power} gives a generically finite normal
klt cover of $V$ without prime divisors. The form pulls back
holomorphically on a big open subset of its smooth locus, as
in Proposition~\ref{VI:k:prop:horizontal}. It extends over the rest
of the smooth locus by Hartogs,
and on a resolution by \cite[Corollary~1.8]{k-KS}. Here we use that
klt singularities are rational.

The resolution is simple with positive irregularity. We recall
the argument for this case of Ueno's Albanese results
\cite[Lemma~13.1, p.~157, and Corollary~13.7, p.~159]{Ueno},
following his Stein factorization argument on p.~159. See also
\cite[\S1, p.~2]{k-CDV} and \cite[Proposition~6.28]{k-Campana}.

Let $V'$ be any simple compact K\"ahler manifold of positive
irregularity and let $\alpha:V'\to A$ be its Albanese map.
A basis of holomorphic one-forms on $V'$ is pointwise independent
at a general point. Indeed, as in Lemma~\ref{VI:k:lem:torus},
a dependence on a maximal generically independent subfamily
would have global meromorphic coefficients, hence constant ones.
Thus $\alpha$ has rank $\dim A$ and is surjective. Simplicity
makes it generically finite. Since $a(A)=0$, the torus $A$ has
no divisors by Lemma~\ref{VI:k:lem:torus} and translation.
The finite map in the Stein factorization is therefore
\'etale by purity of the branch locus. Its connected source
is a torus $A'$ and the map $A'\to A$ is an isogeny after a
choice of origins. The factorization $V'\to A'\to A$ and the
universal property of $A$ give a section of this isogeny.
It is consequently an isomorphism, so $\alpha$ is bimeromorphic.
Applying this to the resolution proves the claim.
\end{proof}

\begin{proposition}[Torus conclusion in dimensions two and three]\leavevmode\label{VI:k:prop:sthree}
Statement $(\Scond_3)$ holds.
\end{proposition}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:prop:sthree}
The threefold statement follows from \cite[Corollary~1.4]{k-DOII},
which gives a bimeromorphic torus quotient without a foliation
hypothesis. By surface classification a simple surface is
bimeromorphic to a torus or a K3 surface of algebraic dimension
zero \cite[\S1, p.~2]{k-CDV}. We can transfer a foliation to the smooth minimal
surface by saturation or Lemma~\ref{VI:k:lem:basic}. It remains to
consider a K3 surface $U$ of algebraic dimension zero.

Let $N$ be the normal line on $U$. For every K\"ahler class
$\alpha$ we have
\begin{equation}\label{VI:k:eq:k3degree}
                       c_1(N)\cdot\alpha\geq0 .
\end{equation}
Indeed choose the Ricci-flat K\"ahler metric in $\alpha$
\cite[Theorem~1]{k-YauPN}, \cite{k-Yau}. Its cotangent bundle has a Hermitian--Einstein metric
of slope zero, so the subsheaf $N^{-1}\subset\Omega^1_U$ has
nonpositive degree by the subbundle inequality.

We include the numerical argument. The N\'eron--Severi space
$P=\mathrm{NS}(U)_{\RR}$ is negative definite. Otherwise there
is a nonzero integral class of nonnegative square, by density
in the positive case and rationality of the kernel in the
degenerate case. Riemann--Roch and Serre duality then give at
least two sections of it or its inverse, since both signs cannot
be effective. This contradicts $a(U)=0$.
The irreducible curves have square $-2$ by adjunction and form a
finite set, since the lattice is negative definite and two
distinct curves have nonnegative intersection.

We claim $c_1(N)$ lies in the cone spanned by their classes.
Otherwise choose $\nu\in P$ nonnegative on all curves and
negative on $c_1(N)$, by separation and nondegeneracy on $P$.
For a K\"ahler class $\alpha_0$ write $\alpha_0=b+c$ with
$b\perp P$ and $c\in P$. Then $b^2>0$ and $b$ is in the
positive component of $\alpha_0$. For small $\delta>0$ the class
$\nu+\delta c$ pairs strictly positively with every curve and
still negatively with $c_1(N)$. For small $t>0$,
\[
                        b+t(\nu+\delta c)
\]
is K\"ahler by the surface K\"ahler cone criterion
\cite[Main Theorem~0.1]{k-DP}. Indeed the open component of
positive square is convex on a K3 surface. Its intersection
with the half-spaces of positive curve degrees is still
convex, and contains $\alpha_0$.
This contradicts \eqref{VI:k:eq:k3degree}. The cone is rational
polyhedral, so a positive multiple of $c_1(N)$ is an integral
effective combination of curve classes. Since $\Pic^0(U)=0$
and $H^2(U,\ZZ)$ has no torsion, the same holds for the line
bundle. Lemma~\ref{VI:k:lem:toruscriterion} and
Proposition~\ref{VI:k:prop:mthree} finish the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{VI:k:thm:low}]\leavevmode\phantomsection\label{VI:proof:k:thm:low}
Apply Theorem~\ref{VI:k:thm:reduction} with
Propositions~\ref{VI:k:prop:mthree} and \ref{VI:k:prop:sthree}.
\end{proof}

\begin{corollary}[Equivalence of the two surface targets]\leavevmode\label{VI:k:cor:upgrade}
For a compact K\"ahler source in any dimension, allowing a
compact complex surface or requiring a smooth projective surface
in the compact K\"ahler alternative gives equivalent alternatives.
\end{corollary}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:cor:upgrade}
If there is a dominant meromorphic map to a compact surface,
a smooth model of the surface belongs to class $\mc C$, hence
is K\"ahler. Pass to such a model and pull the foliation up to it.
If it is nonprojective its algebraic dimension is at most one.
Theorem~\ref{VI:k:thm:low} in dimension two implies that the surface
foliation is transversely affine in either case of that theorem.
Pull this structure back to the source and apply
Lemma~\ref{VI:k:lem:trace} on a graph resolution. This gives the
projective structure in Theorem~\ref{VI:k:thm:alternative}. A projective model gives
the required second alternative directly.
\end{proof}

\section{Cotangent tensors on simple manifolds}\label{VI:k:sec:inputs}
\currentsection{Cotangent tensors on simple manifolds}

The next theorem supplies a meromorphic form before invoking a
minimal model. It also explains the role of the line-bundle
estimate in the appendix.

\begin{theorem}[Lines mapping to cotangent tensors]\leavevmode\label{VI:k:thm:oneform}
Let $U$ be a simple compact K\"ahler manifold of dimension $m$.
If $H$ is a line bundle with a nonzero morphism
$H\to(\Omega^1_U)^{\otimes a}$ for some $a\geq0$, then some
positive power of $H$ has a nonzero meromorphic section.
In particular this holds for $K_U$. If $U$ carries a foliation,
some positive power of its normal line has a nonzero meromorphic
section, and a smooth compact K\"ahler generically finite cover
of $U$ carries a nonzero meromorphic one-form.
\end{theorem}

\begin{lemma}[Correspondences on the square]\leavevmode\label{VI:k:lem:correspondences}
Let $U$ be as above. Suppose there is no smooth
compact K\"ahler generically finite cover on which the pullback
of $TU$ admits a meromorphic frame. Then $q(U)=0$ and the only proper positive-dimensional
irreducible compact analytic subsets through a very general
point of $U^2$ are the two factor slices.
\end{lemma}

\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:lem:correspondences}
We use the moving-correspondence argument of
\cite[Lemma~6.4, p.~119]{k-OAILog}, stopping at the construction
of a meromorphic frame. Compare \cite[Lemma~5.4]{k-OAINum},
which uses a two-form and a different hypothesis on covers.

If $q(U)>0$, the Albanese argument in the proof of
Lemma~\ref{VI:k:lem:toruscriterion} gives the bimeromorphism
to a torus \cite[Corollary~13.7]{Ueno}. Its tangent frame transfers to a
meromorphic frame on $U$.

By simplicity
each projection of a subvariety through a very general pair is
a point or all of $U$. If both are dominant and the subvariety
is proper, it has dimension $m$. Indeed its fibers through general
points must be zero-dimensional, since otherwise simplicity in
the other factor would force the whole product.

If such correspondences cover $U^2$, a compact cycle component
already covers it, by countability. We use here the components
whose general member is reduced irreducible and generically
finite over the two factors. These conditions persist generically
in a component containing such a member. For the projections
one may test positivity of the integrals of pullbacks of a
K\"ahler volume form. Resolve the parameter component and its
incidence, getting a family $h:Y\to S$ with maps $F_i:Y\to U$,
$i=1,2$. At a general point $\dd(F_1,F_2)$ is onto, and
$\dd(F_i,h)$ are isomorphisms.

Fix a general $s$. On the smooth compact fiber $Y_s$ a vector
$v\in T_s S$ gives a meromorphic section of $F_2^*TU|_{Y_s}$
by the formula
\[
                  w_v=\dd F_2\big(\dd(F_1,h)^{-1}(0,v)\big).
\]
This is meromorphic by inversion of a matrix of bundle maps.
These sections span at a general point by surjectivity of
$\dd(F_1,F_2)$. Choosing $m$ of them independent at one point yields
a meromorphic frame of $(F_2|_{Y_s})^*TU$. This is a
contradiction. Each such family therefore has proper incidence
image, proving the assertion outside a countable union.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{VI:k:thm:oneform}]\leavevmode\phantomsection\label{VI:proof:k:thm:oneform}
If the pullback of $TU$ to a smooth generically finite cover
admits a meromorphic frame, take one nonzero component of
the given line map in the dual tensor frame. This gives a
nonzero meromorphic section of the pulled-back $H^{-1}$.
Taking the product over the sheets, as in
Lemma~\ref{VI:k:lem:norm}, and inverting gives the claim.

Otherwise Lemma~\ref{VI:k:lem:correspondences} applies. We verify
the hypotheses of Theorem~\ref{VI:k:thm:line} of the appendix, following
\cite[Lemma~5.5 and Proposition~5.6]{k-OAINum}.
Put $K=c_1(K_U)$ and use the \psef\ order on real $(1,1)$-classes.

First $K\geq0$ by \cite[Theorem~1.1]{k-Ou}. The cotangent slope estimate of
\cite[Lemma~5.5]{k-OAINum} gives
\begin{equation}\label{VI:k:eq:slope}
     c_1(H)\leq jK
       \quad\text{for every nonzero }H\to(\Omega_U^1)^{\otimes j}
\end{equation}
from a line bundle, with $j\geq0$.
We recall the reasoning. For a movable curve class, in the sense
of the dual of the \psef\ cone, a negative minimal slope of
$\Omega_U^1$ would give a positive first Harder--Narasimhan
piece of $TU$. The bracket vanishes in the quotient by the
tensor slope inequality \cite[Lemmas~4.3 and 4.4]{k-Ou}.
In detail, take the saturated first piece $F$ of slope
$\lambda>0$. Its minimal slope is $\lambda$ and the maximal
slope of $TU/F$ is strictly smaller. The obstruction to
integrability is an $\OO$-linear map from $\bigwedge^2F$
to $TU/F$. It vanishes since $F\otimes F$ modulo torsion
has minimal slope $2\lambda$, by duality. Its rank is strictly smaller than $m$
because $K\geq0$. Its dual has negative maximal slope.
Ou's algebraicity criterion
\cite[Theorem~1.4(2)]{k-Ou} then gives positive-dimensional
proper compact general leaf closures, contradicting simplicity.
The cotangent slopes are therefore nonnegative, with maximum
bounded by the degree of $K$. Tensor slopes and duality give
\eqref{VI:k:eq:slope}.

For a very general point $x$, let $\sigma:\widehat U\to U$
be the blowup with exceptional divisor $E$. For all nonzero
line maps
$H'\to(\sigma^*\Omega_U^1)^{\otimes j}$ one has
\begin{equation}\label{VI:k:eq:slopeblow}
                       c_1(H')\leq j\sigma^*K .
\end{equation}
In fact write $H'=\sigma^*H\otimes\OO(bE)$. The induced
section downstairs extends across $x$ by Hartogs. If $b>0$ it
vanishes there. Since $a(U)=0$, a basis of sections of any
vector bundle is pointwise independent on a dense open set.
Otherwise the coefficients expressing a dependent section in a
maximal generically independent subset are meromorphic functions,
hence constants. Since $q(U)=0$, $\Pic(U)$ is countable by the
exponential sequence. We may thus choose $x$ so that evaluation
is injective simultaneously for all $H^{-1}\otimes
(\Omega_U^1)^{\otimes j}$. This forces $b\leq0$, proving
\eqref{VI:k:eq:slopeblow}.

Apply \eqref{VI:k:eq:slope} to the given line $H$. Then
\[
            \cL=K_U^{\otimes(a+1)}\otimes H^{-1},
             \qquad c_1(\cL)\geq K\geq0 .
\]
Thus the two bounds \eqref{VI:k:eq:slope} and \eqref{VI:k:eq:slopeblow}
hold also with $K$ replaced by $c_1(\cL)$. Apply
Theorem~\ref{VI:k:thm:line} to $K_U$ and $\cL$. Taking a common
power and dividing gives the desired meromorphic section.
For the canonical line use antisymmetrization. For a foliation
take $H=N_{\FF}^{-1}$, invert and extract a root as in the first
paragraph of Lemma~\ref{VI:k:lem:toruscriterion}. This root
construction needs no hypothesis on a model of $U$.
\end{proof}

\begin{corollary}[From the covering property to torus domination]\leavevmode\label{VI:k:prop:sd}
For every simple manifold, $(\Mcond)$ implies $(\Scond)$.
In particular $(\Mcond_d)$ implies $(\Scond_d)$.
\end{corollary}

\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:prop:sd}
Apply Theorem~\ref{VI:k:thm:oneform} and Lemma~\ref{VI:k:lem:toruscriterion}.
\end{proof}

\subsection{Tori and irreducible hyperk\"ahler manifolds}\label{VI:sub:tori-irreducible-hyperkahler-manifolds}

\begin{proposition}[The hyperk\"ahler contraction]\leavevmode\label{VI:k:prop:hk}
A smooth compact irreducible hyperk\"ahler manifold $H$ of
algebraic dimension zero admits a bimeromorphic contraction to a
normal compact K\"ahler space with canonical singularities and
no prime divisors. Consequently the covering assertion in
$(\Mcond_d)$ holds for any simple manifold commensurable
with a torus or with a smooth irreducible hyperk\"ahler manifold,
in any dimension.
\end{proposition}

\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:prop:hk}
Write $q$ for the Beauville--Bogomolov form on $H^2(H,\RR)$,
and $P=\mathrm{NS}(H)_{\RR}$. We first check that $P$ is negative
definite. It contains no positive class by the projectivity
criterion recalled in \cite[\S1]{k-COP}. If the restriction were
degenerate, its radical would contain a nonzero integral class
$u$ since the form is rational. Choose its sign so that $u$ is
in the closure of the positive component containing the K\"ahler
cone. For every curve $C$ its degree functional $v\mapsto\int_C v$
has $q$-dual in $\mathrm{NS}(H)_{\QQ}$. Indeed it is rational
and annihilates $H^{2,0}\oplus H^{0,2}$. Thus $u$ has degree
zero on every curve. By the K\"ahler cone criterion
\cite[Proposition~3.2]{k-Huy}, $u$ is nef. The hyperk\"ahler SYZ
theorem \cite[Theorem~1.2]{k-EM} now gives a fibration onto a
positive-dimensional projective variety, contrary to $a(H)=0$.

Take a K\"ahler class $\omega$ and decompose it as
$\omega=b+c$ with $b\perp_q P$ and $c\in P$.
Then $q(b)>0$ and $q(b,\omega)>0$, so $b$ is in the positive
component. As above it vanishes on every curve and is nef.
If $\dim H=2t$, the Fujiki identity gives
\[
               \int_H b^{2t}=c_H q(b)^t>0,\qquad
               \int_D b^{2t-1}
                  =c_H q(b)^{t-1}q(b,[D])=0
\]
for every prime divisor $D$. The first identity makes $b$ big
by the nef bigness criterion \cite[Theorem~0.4]{k-DP}.

Apply the transcendental base-point-free theorem
\cite[Theorem~1.4]{k-HX} to the smooth space $H$ with zero
boundary and nef part $b$ on $H$ itself. This is a generalized
klt pair, the nef part is big, and the adjoint class is $b$
since $K_H$ is trivial. The modified bigness required there follows by using the
identity modification in \cite[Definition~2.8]{k-HX}. We get a contraction $g:H\to H_0$
to a normal compact K\"ahler space with $b=g^*\gamma$ for a
K\"ahler class $\gamma$. The nonzero top power and connected
fibers imply that $g$ is bimeromorphic. The second identity
forces every prime divisor to be contracted. Hence $H_0$ has
no prime divisors. A nowhere vanishing top form on $H$ identifies
the reflexive canonical sheaf of $H_0$ with the structure sheaf
on a big open set and therefore everywhere. It pulls back to
the given top form, so the resolution is crepant and $H_0$ has
canonical singularities.

Algebraic dimension zero is preserved under commensurability.
For a torus use the translation argument in Lemma~\ref{VI:k:lem:power}.
In both cases the common generically finite cover and that lemma
give $(\Mcond)$ for the simple manifold.
\end{proof}

\begin{corollary}[Torus and hyperk\"ahler factors]\leavevmode\label{VI:k:cor:factorcases}
Suppose that in a tower \eqref{VI:k:eq:tower} every
nonprojective very general fiber is commensurable with a product of
tori of algebraic dimension zero and simple manifolds. Suppose
that each simple factor has dimension at most three, or is
commensurable with a complex torus or a smooth irreducible
hyperk\"ahler manifold. Then the affine or algebraic-reduction
alternative holds with no bound on the number or total
dimension of the factors.
\end{corollary}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:cor:factorcases}
Apply Theorem~\ref{VI:k:thm:reduction} with
Propositions~\ref{VI:k:prop:mthree} and \ref{VI:k:prop:hk}.
\end{proof}

\section{A volume criterion for the covering property}\label{VI:k:sec:volume}
\currentsection{A volume criterion for the covering property}

Let $U$ be simple of dimension $n$. It has only finitely many
prime divisors by Lemma~\ref{VI:k:lem:torus}. Let $D$ be the reduced sum of these
prime divisors, with $D=0$ allowed. Write $V$ for the volume of
a real $(1,1)$-class, as in the appendix.

For a \psef\ class $\alpha$ let
$N(\alpha)=\sum_E\nu_E(\alpha) E$ denote its divisorial
negative part \cite[\S3]{k-BouZD}. Here the minimal multiplicity at
a prime $E$ is
\[
       \nu_E(\alpha)=\lim_{\delta\downarrow0}
       \inf\{\nu_E(T): T\in\alpha,\ T\geq-\delta\omega\},
\]
with $\omega$ a fixed K\"ahler form. In particular $N$ is
homogeneous and subadditive in the divisor order. For any
effective divisor $G$ one has $N([G])\leq G$.

\begin{theorem}[The volume criterion]\leavevmode\label{VI:k:thm:volume}
The following properties of $U$ are equivalent.
\begin{enumerate}
\item There is a generically finite dominant meromorphic map
$U_0\dashrightarrow U$ from a normal compact K\"ahler klt
space without prime divisors.
\item For some K\"ahler class $\omega$ on $U$ one has
\begin{equation}\label{VI:k:eq:bounded}
                      \sup_{t\geq0} V(\omega+t[D])<\infty .
\end{equation}
\item $N([D])=D$.
\item $U$ is bimeromorphic to a normal compact K\"ahler klt
space without prime divisors.
\end{enumerate}
If the bound holds for one K\"ahler class, it holds for all.
\end{theorem}

\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:thm:volume}
The last assertion follows by homogeneity and monotonicity,
since any two K\"ahler forms are bounded above by constant
multiples of each other.

\emph{From (i) to (ii).}
Use a smooth compact K\"ahler resolution
$U_0\xleftarrow{p}P\xrightarrow{g}U$ of the graph, with $p$
bimeromorphic and $g$ generically finite of degree $m$.
The divisor $F=g^*D$ is exceptional for $p$. For a K\"ahler
class $\eta$ on $U_0$, the class $p^*\eta$ is nef and big by
its positive top power. Hence $g^*\omega\leq C p^*\eta$ in
\psef\ order for $C$ large. We have
\begin{equation}\label{VI:k:eq:pullvolume}
 m V(\omega+t[D])\ \leq\ V(g^*\omega+t[F])
       \ \leq\ V(C p^*\eta+t[F])=V(C p^*\eta).
\end{equation}
For the first inequality pull back positive currents computing
volume. Away from branch and exceptional loci the integral of
the absolutely continuous top power is multiplied by $m$.

We justify the last equality also when $U_0$ is singular.
Choose a smooth K\"ahler representative $\theta$ of $C\eta$
in local embeddings. Every positive current $T$ in the class
$p^*[\theta]+t[F]$ can be written as
\[
                   T=p^*\theta+t[F]+\dd\dd^c\varphi .
\]
Off the exceptional locus, the potential $\varphi$ transfers to
a $\theta$-plurisubharmonic function on a big open set of $U_0$.
It extends across the omitted set of codimension at least two.
Indeed, after adding a local potential for $\theta$, local
boundedness above follows by a finite projection to a polydisc.
Take the maximum on the sheets. It is plurisubharmonic off the
image of the omitted set, including across ordinary branching by
local boundedness. It extends across that image by the
codimension-two extension theorem on the polydisc. The extension
upstairs then follows by normality. Pull back the extended
potential to $P$. It agrees with $\varphi$ almost everywhere.
Consequently $T-t[F]$ is positive and has the same absolutely
continuous part as $T$. This proves \eqref{VI:k:eq:pullvolume}.

\emph{From (ii) to (iii).}
Write $D=\sum_iD_i$. Choose currents $T_j\in[D]$ with analytic
singularities and $T_j\geq-\delta_j\omega$ for $\delta_j\downarrow0$,
such that $\nu_{D_i}(T_j)\to\nu_{D_i}([D])$ simultaneously.
For instance take currents with minimal singularities in
$[D]+\delta_j[\omega]/2$ and regularize with the remaining error,
subtracting the smooth perturbation. The Lelong numbers of the
regularizations are bounded above by those of the currents
regularized and below by the infima with the enlarged error.
Here we use Demailly's regularization theorem, in the form given
by Boucksom \cite[Theorem~2.1(ii)]{k-BouZD}.

Resolve the singularities of $T_j$ by $\mu_j:P_j\to U$ and
write
\[
 \mu_j^*(T_j+\delta_j\omega)=S_j+[B_j],
\]
where $S_j$ is positive with locally bounded potentials and
$B_j\geq0$. Its residual class $\beta_j=\{S_j\}$ is nef by
regularization. By pushforward of the divisor part,
\[
 \int_{P_j}\beta_j(\mu_j^*\omega)^{n-1}
 \longrightarrow
       \int_U\big([D]-[N([D])]\big)\omega^{n-1}.
\]
All primes on $U$ have been included, and exceptional components
contribute zero. If (iii) fails this limit is positive. Monotonicity
of volume and the nef intersection formula now give
\[
 \begin{split}
 V([D]+2\delta_j\omega)
 &\geq \int_{P_j}(\beta_j+\delta_j\mu_j^*\omega)^n\\
 &\geq n\delta_j^{n-1}
              \int_{P_j}\beta_j(\mu_j^*\omega)^{n-1}.
 \end{split}
\]
This contradicts the $O(\delta_j^n)$ upper bound from (ii).

\emph{From (iii) to (iv).}
For every effective real divisor $G$ supported on $D$ one has
$N([G])=G$. Indeed take $c$ with $cD\geq G$ and apply
subadditivity to $G+(cD-G)$. Moreover $[G]$ is the only positive
current in its class. Any such current has divisorial part at
least $G$, and the positive remainder has zero mass.

By Theorem~\ref{VI:k:thm:oneform} applied to the canonical line,
$K_U\sim_{\QQ}G_+-G_-$ with $G_\pm$ effective of disjoint
prime supports. Since $U$ is simple, $K_U$ is \psef\ by
\cite[Theorem~1.1]{k-Ou}. A positive representative plus $[G_-]$ must therefore
equal $[G_+]$. This forces $G_-=0$. Choose a rational $\epsilon>0$
small enough that $(U,\epsilon D)$ is klt. The class
$J=c_1(K_U)+\epsilon[D]$ satisfies
\[
               N(J)=G_++\epsilon D .
\]
Thus for some sufficiently small $\delta>0$ every $D_i$ has
strictly positive minimal multiplicity in $J+\delta\omega$.
This follows directly from the limit defining $\nu_{D_i}(J)$
and finiteness of the set of primes.

Apply \cite[Theorems~1.1(2) and 1.5, Definitions~2.15--2.16]{k-HX} to the
generalized klt pair with boundary $\epsilon D$ and nef part
$\delta\omega$ on $U$ itself. The sum of the boundary and
the nef part is big, and the adjoint $J+\delta\omega$ is big.
The source is smooth. In the version with scaling take a
sufficiently large multiple of $\omega$ as scaling class.
There is a good log terminal model $U\dashrightarrow U'$
in the compact K\"ahler category, extracting no divisor.

On a common smooth resolution $U\xleftarrow{a}P\xrightarrow{b}U'$
the negative-step comparisons give
\[
           a^*(J+\delta\omega)=b^*\alpha'+[E],
            \qquad E\geq0\text{ exceptional for }b ,
\]
where $\alpha'$ is the adjoint on the model. For a good model
it is pulled back from a K\"ahler class on the base of the
semiample contraction. In particular $b^*\alpha'$ has a smooth
semipositive representative. If a $D_i$ survived, pushing that
representative plus $[E]$ down to $U$ would give a positive
current in $J+\delta\omega$ with zero generic Lelong number on
$D_i$, a contradiction. Every prime is therefore contracted.

We spell out ordinary klt on the result. The transformed boundary
is zero. The space $U'$ is $\QQ$-Gorenstein, since a meromorphic
pluricanonical section transfers from $U$, and on a normal space
without prime divisors it trivializes the corresponding reflexive
power by extension in codimension two. On the common resolution
write
\[
       K_P+\Delta_P=b^*K_{U'},\qquad
       K_P+B_P+\delta a^*\omega=b^*(K_{U'}+\beta_{U'}),
\]
the latter equality in generalized pair notation, with
$\beta_{U'}$ the trace of the nef part. The difference
$\Delta_P-B_P$ is exceptional for $b$ and has class
$\delta a^*\omega-b^*\beta_{U'}$, nef over $U'$. The negativity
lemma gives $\Delta_P\leq B_P$. The generalized klt condition
gives coefficients of $B_P$ strictly less than one. This proves
ordinary klt. Finally (iv) implies (i).
\end{proof}

\begin{corollary}[The negative definite intersection test]\leavevmode\label{VI:k:cor:negative}
Suppose $D=\sum_i D_i$ on the simple manifold $U$. If there
exists a K\"ahler class $\omega$ with
\[
                  (D_i\cdot D_j\cdot\omega^{n-2})_{ij}
                    \quad\text{negative definite},
\]
then the conditions of Theorem~\ref{VI:k:thm:volume} hold. More
generally, failure of \eqref{VI:k:eq:bounded} produces a nonzero
effective real divisor $B$ on $U$ whose class restricts to a
\psef\ class on a resolution of each $D_i$.
\end{corollary}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:cor:negative}
Put $B=D-N([D])$. In the proof of Theorem~\ref{VI:k:thm:volume}
take the approximating currents $T_j$ before modification and
subtract all divisorial parts of $T_j+\delta_j\omega$ on $U$.
The remainder is positive with analytic singularities that do
not contain any $D_i$ in their polar locus. Indeed, dividing
out the common divisorial factors of the local logarithmic
ideals leaves ideals supported in codimension at least two.
Thus the currents pull back to positive currents on a resolution
of each $D_i$. Taking limits of the classes shows
$[B]|_{\widetilde D_i}\geq0$ there, in \psef\ order.
If $B\ne0$, then $B\cdot D_i\cdot\omega^{n-2}\geq0$ for every
$i$, so $B^2\cdot\omega^{n-2}\geq0$ and the indicated matrix
cannot be negative definite. Use the equivalence of (ii) and
(iii) in Theorem~\ref{VI:k:thm:volume}.
\end{proof}

\subsection{Divisorial decomposition and abundance}\label{VI:sub:decomposition-abundance}

\begin{proposition}[A sufficient decomposition on a modification]\leavevmode\label{VI:k:prop:md}
The following assertion suffices for $(\Mcond_d)$. For every
simple compact K\"ahler $W$ of dimension at most $d$ and every
reduced simple normal crossing divisor $D_W$ on $W$, there
exists a smooth compact K\"ahler modification $\mu:Z\to W$ with
\begin{equation}\label{VI:k:eq:neginput}
       \mu^*(K_W+D_W)\sim_{\QQ} N\big(c_1(\mu^*(K_W+D_W))\big).
\end{equation}
In fact equality of cohomology classes on the two sides suffices.
\end{proposition}

\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:prop:md}
For $U,D$ as in Theorem~\ref{VI:k:thm:volume}, take a log resolution
$f:W\to U$ of $D$ and let $D_W$ be its reduced total transform
including all exceptional divisors. Then $W$ is simple and
$K_W$ is \psef. In particular there is a positive current
$T$ representing $c_1(K_W)$. After applying
\eqref{VI:k:eq:neginput}, the current
$\mu^*T+[\mu^*D_W]$ must equal the current of integration of
the indicated negative part, since the residual positive current
has zero mass. Denote that divisor by $G$. Thus $G\geq\mu^*D_W$
and $N([G])=G$. A positive multiple of $G$ dominates
$\mu^* f^*D$, so subadditivity as above gives
\[
                   N([\mu^* f^*D])=\mu^* f^*D .
\]
At the strict transform of each $D_i$, the minimal multiplicity
of the pullback is at most the original one. Pull back nearly
positive currents on $U$ to see this. Their lower bounds are
multiplied by at most a fixed constant, and their generic Lelong
numbers are unchanged at the strict transforms. We get
$N([D])=D$ on $U$. Apply Theorem~\ref{VI:k:thm:volume}.
\end{proof}

\begin{remark}[Termination, subadditivity and abundance]\leavevmode\label{VI:k:rem:inputs}
Equation~\eqref{VI:k:eq:neginput} is the reduced-boundary case of
\cite[Proposition~2.12]{k-OAILog}. The adjoint is \psef\ since
the simple manifold $W$ is not uniruled. That proposition
requires the lower-dimensional good decompositions of
\cite[Definition~2.1]{k-OAILog}. They follow from
\cite[Theorem~2.13]{k-OAILog} under the logarithmic Iitaka
inequality in \cite[Assumption~1.1]{k-OAILog}. The latter is
the projective assertion of \cite[Corollary~6.2]{k-OAIOrb},
with reduced boundaries, including the zero boundary, and the
same containment of supports.

For precision, consider a surjective morphism $f:X\to Y$
with connected fibers between smooth complex projective
varieties. The divisors $D_X,D_Y$ are reduced with simple
normal crossings, $\Supp f^*D_Y\subseteq\Supp D_X$, and
$D_F=D_X|_F$ on a very general smooth fiber. The required
inequality is
\[
 \kappa(X,K_X+D_X)\geq
 \kappa(F,K_F+D_F)+\kappa(Y,K_Y+D_Y).
\]
The version for the very general fiber in
\cite[Corollary~6.2]{k-OAIOrb} suffices. The logarithmic
hypothesis of \cite[Theorem~1.2]{k-OAILog} is therefore
supplied without passing to a geometric generic fiber.

Hacon and Wang \cite[p.~3]{k-HW} credit two earlier
preprints for their termination argument. Their [OAI1] is
\cite{OAIgen}, whose local phase assertion
\cite[Theorem~3.1]{OAIgen} appears as
\cite[Theorem~4.1]{k-HW}. Their [OAI2] is \cite{OAIfour}.
The termination theorem in \cite[Theorem~1.2]{OAIfour}
concerns fourfolds. The result used here in arbitrary
dimension is \cite[Theorem~1.1]{k-HW}.

For the passage from nefness to semiampleness, [OAI3] and
[OAI4] in
\cite[Corollary~1.2, p.~22]{k-HW} are respectively
\cite{k-OAILog} and \cite{k-OAIChar} here. The first
gives semiampleness on the nef model. For its subadditivity
hypothesis, \cite[Theorem~1.2, p.~6]{k-OAIChar}
cites \cite[Corollary~6.2, pp.~40--41]{k-OAIOrb}. For the narrower use in
the resolved Albanese fibration in
\cite[Lemma~6.1]{k-OAIChar}, compare
\cite[p.~3 and Proposition~2.10]{k-OAILog}.
The boundary there is zero and the smooth base has maximal
Albanese dimension, being generically finite onto its image
in an abelian variety. Thus the theorem of Cao and P\u{a}un
for an abelian base \cite[Theorem~1.1]{CaoPaun}, in the
maximal-Albanese-dimension form proved by Hacon, Popa and Schnell
\cite[Theorem~1.1]{k-HPS}, suffices in that instance. As the discussion after
\cite[Theorem~1.2]{k-OAIChar} explicitly observes, this
substitution works for the particular application. The
suggestion on p.~22 of \cite{k-HW} should be read with
this qualification. The maximal-Albanese-dimension theorem
alone does not yield the general logarithmic assertion above.

Hu, Ji and Liu \cite[Theorem~1.1]{k-HJL} and Hashizume
\cite[Theorem~1.2]{k-Hashizume} give another proof of this
projective inequality. For a very general
smooth fiber $F$ of the projective morphism in
\cite[Assumption~1.1]{k-OAILog}, let $D_F$ be its induced reduced
normal crossing boundary. If $\kappa(F,K_F+D_F)=-\infty$
the inequality is automatic. Otherwise $K_F+D_F$ is
\psef\ and the pair is log canonical. Taking the base to be a point
in \cite[Theorem~1.1]{k-HJL} gives a good minimal model.
Here the log canonical case is needed. In the induction of
\sect{VI:n:sec:intro} the klt case suffices. Hashizume's theorem
applies with precisely the given containment of supports. This
proves the inequality in \cite[Assumption~1.1]{k-OAILog}.
The fibration argument in \cite[\S5]{k-OAILog} continues to
use auxiliary results of \cite{k-OAIOrb} in either proof.
\end{remark}

\begin{conclusion}\leavevmode\label{VI:k:conclusion}
The bound \eqref{VI:k:eq:bounded} on all simple compact
K\"ahler manifolds implies the affine or algebraic-reduction
alternative in every dimension and, in dimensions at least
three, the compact K\"ahler alternative with a smooth
projective surface.
\end{conclusion}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:conclusion}
Combine Theorem~\ref{VI:k:thm:volume} with
Theorems~\ref{VI:k:thm:reduction} and \ref{VI:k:thm:general}.
\end{proof}

\section{An alternative reduction by adjunction}\label{VI:k:sec:adjunction}
\currentsection{An alternative reduction by adjunction}

Here we give a second approach to $(\Mcond)$. It does not use
the general decomposition theorem of \cite{k-OAILog}. The required
existence result on a boundary of dimension $n-1$ is only
nonvanishing. We use the klt termination theorem of Hacon and
Wang \cite[Theorem~1.1]{k-HW} and the estimate of
\cite[\S5]{k-OAICB}, proved in Appendix~\ref{VI:k:app:metric} below.
The argument requires no abundance theorem on the nef model
of the ambient pair.

\begin{theorem}[Nonvanishing one dimension lower]\leavevmode\label{VI:k:thm:boundary}
Let $n\geq4$. Assume that for every compact K\"ahler semi-log
canonical pair $(S,\Theta)$ of pure dimension $n-1$ with effective
rational boundary and nef log canonical bundle, some positive
Cartier multiple of $K_S+\Theta$ has a nonzero section.
Then every simple compact K\"ahler manifold of dimension $n$
satisfies $(\Mcond)$. It suffices to assume this for the reduced
boundaries with their differents arising in the proof.
\end{theorem}

We first prove the extension statement we need. Write $\sim_\QQ$
for equality of rational lines, hence equality of line bundles
after taking a common positive multiple. This is important on
nonprojective spaces.

\begin{lemma}[Vanishing of boundary sections]\leavevmode\label{VI:k:lem:extension}
Let $(Z,\Delta)$ be a compact K\"ahler divisorial log terminal
\textup{(dlt)} pair of algebraic dimension zero, with rational
boundary and $S=\lfloor\Delta\rfloor\ne0$. Set $J=K_Z+\Delta$.
On a log resolution $u:M\to Z$ suppose $P=u^*J$ has a singular
Hermitian metric of semipositive curvature with all Lelong
numbers zero. If every section of every sufficiently divisible
positive multiple of $J$ vanishes along $S$, then
\[
                       H^0(S,\OO_S(mJ))=0
\]
for all sufficiently large and divisible $m$.
\end{lemma}

\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:lem:extension}
Write $K_M+F=u^*(K_Z+\Delta)$ in log pullback notation. The
divisor $F$ can have negative coefficients. Its support is
simple normal crossing, its coefficients are at most one, and
its negative part is exceptional. For $m$ clearing the index of
$J$ one has
\begin{equation}\label{VI:k:eq:floor}
         u_*\OO_M(mP-\lfloor F\rfloor)
                         =\II_S\otimes\OO_Z(mJ).
\end{equation}
Indeed, after projection formula, a meromorphic function with
the permitted poles only on exceptional divisors descends
holomorphically by normality. The coefficient-one components
include all strict transforms of $S$. Every other coefficient-one
component maps into $S$ since the pair is klt off $S$. Thus
vanishing on the reduced subspace $S$ is necessary and sufficient.

By Leray the group $H^1(Z,\II_S(mJ))$ injects into
$H^1(M,\OO_M(mP-\lfloor F\rfloor))$. Put
\[
             L_m=mP-\lfloor F\rfloor-K_M
                       \sim_\QQ (m-1)P+\{F\},
\]
where $\{F\}$ denotes the fractional part, including on the
negative components. Give $L_m$ the metric induced from the
metric in the hypothesis and the divisor metric of $\{F\}$,
taking roots in a fixed line-bundle identification. Its multiplier
ideal is trivial. Indeed the first weight has all finite local
exponential moments by Skoda integrability
\cite{k-Skoda}, in the form \cite[1.4(8)]{k-DK}, and the second
has an integrability exponent strictly greater than one by
normal crossings. Apply H\"older's inequality. Hard Lefschetz
with multiplier ideals \cite[Theorem~2.1.1]{k-DPS}, with a fixed
K\"ahler form $\omega$ on $M$, gives surjections
\begin{equation}\label{VI:k:eq:lef}
 H^0(M,\Omega^{n-1}_M\otimes L_m)
     \ \xrightarrow{\ \omega\wedge\ }\
 H^1(M,\OO_M(mP-\lfloor F\rfloor)),\qquad n=\dim M.
\end{equation}
Their sources have dimension at most $n$ since $a(M)=0$,
by the minors argument in Lemma~\ref{VI:k:lem:torus}.

Suppose first that no positive Cartier multiple of $J$ has a
nonzero section. The sources in \eqref{VI:k:eq:lef} then vanish
eventually. We use the determinant argument of
\cite[Lemma~9.2]{k-OAICB}. In that lemma the hypothesis on
irregularity is used to control the prime divisors. Here
Lemma~\ref{VI:k:lem:torus} supplies the requisite finiteness
without that hypothesis. Write the sources as spaces of sections of
$E\otimes\OO_M(mP)$ for a fixed bundle $E$. If infinitely many
are nonzero, take a maximal generically independent list of
maps $\OO_M(-m_iP)\to E$ among all indices. Saturate the span and
take its determinant $H$, a line bundle on the smooth $M$.
Every further map factors through this saturation. For infinitely
many distinct $m$ one fixed member of the list can be replaced
by a map from $\OO_M(-mP)$ while preserving independence. Taking
determinants gives effective divisors of lines $H+(b+m)P$
with $b$ fixed. There are finitely many primes by
Lemma~\ref{VI:k:lem:torus}. In an increasing sequence of these indices
we can pass to a subsequence on which each multiplicity is
nondecreasing, one prime at a time. Subtracting two such divisors
gives a section of a positive multiple of $P$, hence of $J$ by
normality. This is a contradiction. It follows from
\eqref{VI:k:eq:floor}--\eqref{VI:k:eq:lef} that $H^1(Z,\II_S(mJ))=0$
for large divisible $m$ in this case.

There remains the case of a nonzero section
$s\in H^0(Z,\OO_Z(bJ))$. Take a power so that $b$ clears
the index and $s$ vanishes along $S$. Consider \eqref{VI:k:eq:lef}
for $m$ running through positive multiples of $b$.
Multiplication by $u^*s$ from index $m$ to $m+b$ is injective
on the sources, hence eventually an isomorphism by their uniform
dimension bound. Wedge with the fixed $\omega$ commutes with
this multiplication. The maps on the targets are therefore
eventually surjective and, by stabilization of their dimensions,
eventually injective as well. By naturality of the Leray
injections, multiplication by $s$ gives injections
\[
            H^1(Z,\II_S(mJ))\lhook\joinrel\longrightarrow
                         H^1(Z,\II_S((m+b)J))
\]
for all sufficiently large such $m$. This multiplication factors
through $H^1(Z,\OO_Z(mJ))$ because $s$ vanishes along $S$.
Consequently the map to that intermediate group is injective.

In both cases the ideal sequence now gives surjectivity of
restriction of sections from $Z$ to $S$ for sufficiently large
divisible $m$. The image is zero by hypothesis.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{VI:k:thm:boundary}]\leavevmode\phantomsection\label{VI:proof:k:thm:boundary}
Let $U$ be simple. Resolve the reduced sum of all its prime
divisors. On the resulting smooth compact K\"ahler manifold $W$
let $D=\sum D_i$ consist of the strict transforms and every
exceptional prime. This is a reduced simple normal crossing
divisor and contains all prime divisors. If $D=0$ we are done.
Simplicity persists on $W$. Theorem~\ref{VI:k:thm:oneform} gives
\[
                    K_W\sim_\QQ\sum_i c_iD_i,\qquad c_i\in\QQ.
\]
No sign condition on the $c_i$ is needed.

We choose two boundaries at once. Put
\begin{equation}\label{VI:k:eq:coeff}
 \begin{split}
 d_i&=\begin{cases}1&\text{if }c_i>-1,\\
                  1/2&\text{if }c_i\leq-1,\end{cases}
       \qquad g_i=c_i+d_i,\\
 \Delta_W&=\sum d_i D_i,\qquad
 G_W=\sum g_i D_i,\qquad B_W=\Delta_W-\epsilon G_W .
 \end{split}
\end{equation}
The positive support of $G_W$ is exactly the floor of
$\Delta_W$. All coefficients of $B_W$ lie strictly between zero
and one for a sufficiently small positive rational $\epsilon$.
Indeed at a component with $d_i=1$ we subtract a strictly
positive multiple of $\epsilon$. Elsewhere we start strictly
inside the interval. Thus $(W,\Delta_W)$ is dlt, $(W,B_W)$
is klt, and
\[
 K_W+\Delta_W\sim_\QQ G_W,\qquad
 K_W+B_W\sim_\QQ(1-\epsilon)(K_W+\Delta_W).
\]

Run the ordinary program for $(W,B_W)$ as detailed in
\sect{VI:n:sec:program}, using \cite[Theorem~1.1]{k-HW} for
termination, with
scaling of a sufficiently large K\"ahler class. The source is
smooth, hence strongly $\QQ$-factorial. The adjoint is \psef\
by \cite[Theorem~1.1]{k-Ou}. The program ends in a compact K\"ahler klt
minimal model $(Z,B)$, extracting no divisor. On each model
the signed equivalence transfers by taking the same meromorphic
pluricanonical section at the generic points of the remaining
primes and extending reflexively. The global prime divisors are
rational Cartier by strong $\QQ$-factoriality.

In particular the same sequence is a sequence of negative
steps for $K_W+\Delta_W$. On the contracting side the two
adjoints are positively proportional, and the same holds for
their transforms on the flipped side. It follows that the
transform $(Z,\Delta)$ is dlt. Here are the details of the discrepancy comparison. On the
normalized graph of a step, with projections $p,q$ to the two
models, let $E$ be the pullback of the earlier adjoint by $p$
minus that of the later adjoint by $q$, using compatible
canonical sections. This is $q$-exceptional. Its negative is
ample relative to the common contraction base, since the graph
is finite over its image in the fiber product and the two
relative signs are strict. For a divisorial contraction the
second model is the base itself. Negativity gives $E\geq0$.

Every point of the graph over the exceptional locus of the
contraction on the first side lies in $\Supp E$. Indeed its
fiber over the common base has positive dimension. This fiber
is connected by proper birationality and normality of the base.
It is projective, so a curve in that fiber passes through the
point. Its degree against $E$ is strictly negative. Hence log
discrepancies do not decrease and increase strictly for centers
in the contracted locus. Any valuation of log discrepancy zero
on the new side therefore has generic center in the isomorphism
locus on the old side, where the simple normal crossing condition
at log canonical centers is retained. This proves preservation
of dlt at every step.

Let $D'_i$ be the surviving primes, indexed by $I$. On $Z$ we
have $a(Z)=0$ and
\[
 \begin{split}
 \Delta&=\sum_{i\in I}d_iD'_i,\qquad
 G=\sum_{i\in I}g_iD'_i,\qquad S=\lfloor\Delta\rfloor,\\
 J&=K_Z+\Delta\sim_\QQ G,\qquad
 L=K_Z+B\sim_\QQ(1-\epsilon)J \quad\text{nef}.
 \end{split}
\]
If $I$ is empty then $Z$ has no prime divisors and proves
$(\Mcond)$. Suppose $I$ is nonempty.

On a smooth compact K\"ahler resolution $v:R\to Z$ the class
of $v^*K_Z$ is \psef. In fact $K_R$ is \psef\ by simplicity.
Write $K_R=v^*K_Z+E^+-E^-$ with $E^\pm$ effective exceptional
divisors. A positive current in $c_1(K_R)$ plus $[E^-]$
represents $v^*c_1(K_Z)+[E^+]$. We can subtract $[E^+]$ and
keep positivity by the extension of potentials used in
\eqref{VI:k:eq:pullvolume}. There one needs only local potentials
for the downstairs representative, here the curvature of a
smooth metric on a Cartier multiple divided by that multiple.
Hence $v^*J$ has strictly positive degree against a K\"ahler
power on $R$, since $\Delta$ is nonzero effective. It follows
that some $g_i>0$ with $i\in I$. In particular $S\ne0$.

Apply Theorem~\ref{VI:k:thm:metric} of Appendix~\ref{VI:k:app:metric}
to the \emph{klt} pair $(Z,B)$ and its nef adjoint $L$.
On a log resolution a positive rational rescaling of the
resulting metric gives the metric required for $J$ in
Lemma~\ref{VI:k:lem:extension}. For sufficiently divisible $m$ a
meromorphic section with divisor $mG$ represents $mJ$.
Any other nonzero meromorphic section is a constant multiple
since $a(Z)=0$. If $G$ has a negative coefficient there is
no holomorphic section. Otherwise every holomorphic section
vanishes along $S$, by the choice of the $d_i$. Thus
Lemma~\ref{VI:k:lem:extension} applies.

We need adjunction to the \emph{whole} reduced divisor of a dlt
pair. By Fujino's analytic adjunction lemma
\cite[Definition~2.6 and Lemma~2.8]{k-FujAd}, $(S,\Theta)$ is
semi-divisorial log terminal, in particular semi-log canonical.
For a related use of adjunction see \cite[pp.~27--28]{k-SDas}.
Here $\Theta$ is the effective rational different and we have
an identity of rational lines
\[
                         K_S+\Theta\sim_\QQ J|_S .
\]
Indeed the components are normal and at a general point of a
double locus the boundary is simple normal crossing.
The divisor $S$ is $S_2$. Locally one may take the index cover
of the rational Cartier divisor $S$ on the klt ambient space.
It is quasi-\'etale, hence klt and Cohen--Macaulay. The
Cartier pullback of $S$ is Cohen--Macaulay and generically
reduced. Taking invariants gives the assertion downstairs,
using the finite trace splitting and local cohomology.
On each component dlt adjunction gives a log canonical pair.
Its different includes the reduced double locus with coefficient
one. The remaining coefficients give $\Theta$. The adjunction
isomorphisms for even divisible powers agree across generic
double loci by the residue sign rule. They extend in codimension
two by $S_2$ and reflexivity, giving the stated identity on $S$.

Now $S$ is a closed subspace of a compact K\"ahler space,
and $J|_S$ is nef. The nonvanishing hypothesis of the theorem
gives a nonzero section on $S$. Its positive powers remain
nonzero since $S$ is reduced. This contradicts
Lemma~\ref{VI:k:lem:extension}. Hence no prime survives, as required.
\end{proof}

\begin{corollary}[Nonprojective fourfolds]\leavevmode\label{VI:k:cor:fourfull}
The covering property $(\Mcond_4)$ holds. Consequently the bound three in
Theorem~\ref{VI:k:thm:low} can be increased to four. In particular
every nonprojective compact K\"ahler fourfold satisfies the
affine or algebraic-reduction alternative.
\end{corollary}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:cor:fourfull}
In dimension four the boundary has pure dimension three.
Restriction of local K\"ahler potentials from $Z$ gives a
K\"ahler structure on the reduced space $S$ itself. In particular
the compact K\"ahler hypothesis of \cite[Theorem~1.3, version~2]{k-SDas}
holds, even when the boundary is reducible. The nef rational
adjoint $J|_S$ is therefore semiample on each connected component
and has a nonzero section after multiplication. Apply Theorem~\ref{VI:k:thm:boundary},
Proposition~\ref{VI:k:prop:mthree} and Theorem~\ref{VI:k:thm:reduction}.
This completes the proof of Theorem~\ref{VI:k:thm:NVintro}.
\end{proof}

\subsection{A case in all dimensions}\label{VI:sub:case-dimensions}

\begin{corollary}[The case of Moishezon prime divisors]\leavevmode\label{VI:k:cor:moishezon}
A simple compact K\"ahler
manifold all of whose prime divisors are Moishezon satisfies
$(\Mcond)$, in any dimension. More generally, it suffices that
on the log resolution $W$ used above all the primes with
$c_i\geq0$ are Moishezon.
\end{corollary}

\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:cor:moishezon}
If all original divisors are Moishezon we can arrange that all
the $D_i$ are Moishezon. Indeed we resolve by blowups with smooth
centers in the successive total transforms. A subspace of a
Moishezon space is Moishezon, and a projective bundle over a
smooth Moishezon center is Moishezon, as is seen after a
projective modification of the base.

Under the more general hypothesis change the choice in
\eqref{VI:k:eq:coeff} to
\[
        d_i=1\quad(c_i\geq0),\qquad
        0<d_i<\min\{1,-c_i\}\quad(c_i<0),
\]
taking rational numbers. Again every coefficient of $B_W$
is in $(0,1)$ for small $\epsilon>0$, and the floor is exactly
the positive support of $G_W$. The argument of
Theorem~\ref{VI:k:thm:boundary} applies up to its final appeal to
nonvanishing. If a prime survives we have a nonempty reduced
boundary $S$, and each component of $S$ is bimeromorphic to
a Moishezon $D_i$.

Let $\nu:S^\nu\to S$ be the normalization and write
$K_{S^\nu}+\Theta^\nu=\nu^*(K_S+\Theta)$, with the conductor
included. The pair upstairs is dlt by adjunction. Its components
are normal compact K\"ahler Moishezon spaces with rational
singularities, since decreasing the boundary on the ambient dlt
pair away from the chosen component gives plt adjunction there.
Equivalently one can use the usual klt singularities of the
strata of a dlt pair. Each component is therefore projective
by \cite[Corollary~6$'$]{k-Nam}. Each component with its different
is an algebraic log canonical pair. Its adjoint is nef on
algebraic curves by analytic nefness. Thus the log canonical
case of Hu, Ji and Liu \cite[Theorem~1.1]{k-HJL}, over a point,
gives semiampleness of $K_{S^\nu}+\Theta^\nu$.

One must still obtain a section on the union. Apply
\cite[Definition~2.25 and Lemma~4.10]{k-FujAd} to the disjoint
union $S^\nu$ over a point. This is a projective dlt pair
with semiample adjoint. In the relative statement take
the open set and the Stein compact both to be the point.
The compact has Noetherian ring of functions. For some positive
multiple the adjoint is generated by admissible sections. Raise
a nonzero one to a power making the degree even and divisible
by the Cartier index of $K_S+\Theta$ on $S$. Admissibility is
preserved by taking powers, directly from the restriction and
invariance conditions. On the two branches over a double
stratum its residues agree under the identification of those
strata. Indeed this is a crepant identification by iterated dlt
adjunction, and admissibility imposes invariance under such
maps on the reduced floor. Thus the two values of the section
of the pulled-back line agree there, since the residue sign
is removed by even degree. This descends the section across
the double crossings and then across codimension two by $S_2$,
as in the proof of \cite[Lemma~2.29]{k-FujAd}. Only the
normalization was required to be projective. We obtain the
same contradiction to Lemma~\ref{VI:k:lem:extension}.
\end{proof}

\section{Nonvanishing and simple manifolds}\label{VI:n:sec:intro}
\currentsection{Nonvanishing and simple manifolds}

We give the second proof of $(\Mcond)$. In
\sect{VI:k:sec:adjunction}, lower-dimensional abundance supplied
a section on the reduced boundary in special cases. For an
arbitrary reduced boundary we construct compatible sections
on its strata. This construction also gives nonvanishing for
klt pairs in the next dimension and determines the negative
part in Kodaira dimension zero. We recall the two results
used in the induction.

\begin{mmresults}\leavevmode\label{VI:n:minimal}
\begin{enumerate}
\item[\textup{(K)}] \emph{Hacon and Wang \cite[Theorem~1.1]{k-HW}.}
Let $(X,B)$ be a strongly $\QQ$-factorial compact K\"ahler
klt pair with effective rational boundary. If $\omega$ is a
K\"ahler class such that $K_X+B+\omega$ is nef, then every
minimal model program for $K_X+B$ with scaling of $\omega$
terminates.
\item[\textup{(P)}] \emph{Hu, Ji and Liu \cite[Theorem~1.1]{k-HJL}.}
Let $(X,B)$ be a complex projective klt pair with effective
rational boundary. If $K_X+B$ is \psef, then $(X,B)$ has a
good minimal model.
\end{enumerate}
\end{mmresults}

In applying \textup{(K)} we take a sufficiently large multiple
of a K\"ahler class as the initial scaling class. The cone,
contraction and flip theorems of \cite{k-HX} give the steps
of the program, as explained in \sect{VI:n:sec:program}.
The induction uses only termination from \cite{k-HW}.
For \textup{(P)}
we have taken the base to be a point and restricted the log
canonical theorem to klt pairs with rational boundary.

The absolute log canonical case is also proved in
\cite[Theorem~11.1]{k-OAIChar}. Hu, Ji and Liu
\cite[p.~1]{k-HJL} give another proof using
the extension theorem for dlt pairs of Cao and P\u{a}un
\cite[Theorem~1.1]{CPext}. The latter authors trace their
jet argument \cite[p.~3 and \S4]{CPext} to the projective
metric theorem \cite[Theorem~1.1]{OAImet}. Its K\"ahler
analogue in \cite[Lemma~5.1]{k-OAICB} is the subject of
Appendix~\ref{VI:k:app:metric}.

\begin{mainthm}[A model without divisors]\leavevmode\label{VI:n:thm:main}
Every simple compact K\"ahler manifold is bimeromorphic to
a normal compact K\"ahler klt space
with no prime divisor. Consequently, on every connected compact
K\"ahler manifold $X$, a singular holomorphic foliation of
codimension one is transversely affine in the meromorphic sense
or is pulled back from the algebraic reduction of $X$.
\end{mainthm}

For $\dim X\geq3$, Theorem~\ref{VI:k:thm:general} now gives
the compact K\"ahler alternative with a smooth projective
surface. In the descent case with $a(X)\geq3$, the result on
the base is Theorem~\ref{V:thm:all} on projective foliations.
The role of \textup{(P)} is to supply good minimal models for
projective pairs in the induction.

Here is the auxiliary assertion used in the induction. For a
\psef\ rational line $J$ on a smooth compact K\"ahler manifold
we denote its divisorial negative part by $N(J)$, in the sense of
Boucksom \cite[\S3]{k-BouZD}. The notation $J\qsim G$ means that, after
clearing denominators and taking a further positive multiple if
necessary, the line is isomorphic to the line of the indicated
divisor. An effective divisor on the right thus gives an actual
section.

\begin{mainthm}[Nonvanishing and rigidity]\leavevmode\label{VI:n:thm:NV}
Let $(X,B)$ be a compact K\"ahler klt pair with effective
rational boundary $B$ and \psef\ adjoint $J=K_X+B$. Then
$\kappa(X,J)\geq0$. If
$\kappa(X,J)=0$, on every smooth compact K\"ahler resolution
$u:Y\to X$ one has
\[
                   u^*J\qsim N(u^*J).
\]
In particular the latter divisor is rational. If in addition $J$
is nef, then $J\qsim0$ in this case.
\end{mainthm}

Write $\RRR_d$ for the assertion of Theorem~\ref{VI:n:thm:NV} in
dimensions at most $d$. We take pseudo-effectivity on a singular
space to mean pseudo-effectivity after pullback to a smooth
compact K\"ahler resolution. We use normal spaces, and varieties
and manifolds are connected unless explicitly decomposed. For the
induction we work on holomorphic models. A fibration there
is proper and surjective with connected fibers. Very general
means outside a countable union of proper closed analytic sets.

\subsection{Induction and sources}\label{VI:sub:induction-sources}
The results \hyperref[VI:n:minimal]{\textup{(K)} and \textup{(P)}}
enter at different steps. For a pseudo-effective adjoint,
termination of the K\"ahler program gives a nef model.
On a projective base the good minimal model theorem gives
nonvanishing and rigidity. The analytic estimates are proved
in Appendices~\ref{VI:k:app:line} and~\ref{VI:k:app:metric}.
We adapt the arguments of \cite[\S2]{k-OAIOrb} and
\cite[\S\S2--6]{k-OAILog}, giving the details needed here.
The induction does not invoke their general decomposition,
logarithmic subadditivity or adjoint positivity theorems.

Suppose $\RRR_{d-1}$ has been established. There are two steps.
\begin{enumerate}
\item On a nonsimple $d$-fold, algebraic reduction or a covering
family leads to a fibration with very general fiber of log Kodaira
dimension zero. When there are no nonconstant meromorphic functions,
a projective fiber carries enough vector fields tangent to the
boundary to give this conclusion. The rank-one direct image yields
an adjoint on the base with an additional Hodge line. We compare
the orders by an integral over a disk. On a projective base we
use a relative minimal model and the infinitesimal argument of
Ambro \cite{n-AmbroModuli}. The resulting local isomorphisms can be
compactified as graphs, even for nonprojective fibers.
This gives a big and nef line on a quotient. On a base of algebraic
dimension zero we use Villadsen's period rank bound \cite{n-Vill}.
\item On a simple $d$-fold the extension argument of \sect{VI:k:sec:adjunction}
reduces the question to a section on a reduced boundary. We use
the method of \cite[\S4]{k-OAILog}, with a change to avoid assuming
semiampleness in lower dimensions. We start at a stratum of
largest dimension admitting an integrable pluriform. Above it,
a contraction to a Mori fiber space and torsion freeness allow
unique extension after at most one comparison per stratum. In
transporting residues, a bimeromorphic multisection of degree
one replaces the map of a semiample linear system. The only
finiteness needed is for finitely generated groups acting on
integrable forms. The construction of torsion canonical models
used in that finiteness argument takes place in dimensions
strictly less than $d$.
\end{enumerate}
Thus the two arguments meet only through $\RRR_{d-1}$. In the
simple case the model without divisors also gives $\RRR_d$ on
the original manifold by the volume criterion in Theorem~\ref{VI:k:thm:volume}.
Only the easy direction from a model without prime divisors
to $N([D])=D$ is needed there. In particular no result in
this induction about a $d$-fold is used to produce the
model on that same $d$-fold.

\section{Negative parts and changes of model}\label{VI:n:sec:neg}
\currentsection{Negative parts and changes of model}

We extend the notation of \sect{VI:k:sec:volume} to arbitrary
smooth models. We give the comparison facts we need, following
\cite[\S2]{k-OAILog}. For a \psef\ class $\alpha$ on a smooth
compact K\"ahler manifold $Y$ write
\[
 N(\alpha)=\sum_F\nu_F(\alpha) F,\qquad
 \nu_F(\alpha)=\lim_{\epsilon\downarrow0}\inf_T\nu_F(T),
 \qquad T\in\alpha,\quad T\geq-\epsilon\omega,
\]
where $F$ runs through prime divisors and $\omega$ is K\"ahler.
We use brackets for divisor classes and, where unambiguous, for
currents of integration. In this definition it suffices to use
currents with analytic singularities by regularization. We use
the following properties from \cite[\S3]{k-BouZD}. The negative
part is homogeneous and subadditive in the divisor order.
Every positive current in the class contains $[N(\alpha)]$.
The class $\alpha-[N(\alpha)]$ is modified nef, meaning its
divisorial minimal multiplicities vanish. No nonzero effective
real divisor supported on $N(\alpha)$ has modified nef class.

A modified nef class restricts to a \psef\ class on a resolution
of every prime divisor $P$. Indeed take tests $T_j$ with analytic
singularities and negative error $\epsilon_j\omega$ such that
$\epsilon_j\to0$ and $\nu_P(T_j)\to0$. Removing
$\nu_P(T_j)[P]$ preserves the lower bound by Siu decomposition.
The residual potentials are finite at general points of $P$ and
can be pulled back to a resolution of $P$. The classes of the
resulting currents, after restoring the errors, tend to the
restricted class. For a \psef\ class on a fibration, take one
sequence of tests with errors tending to zero. On the smooth
locus of the fibration omit the parameters whose fibers lie
in the polar set of any test. For each test these parameters
are contained in a proper closed analytic set, by the fiber
dimension theorem for the proper map on its polar set. Direct
restriction then proves pseudo-effectivity on very general fibers.

\begin{lemma}[Effective exceptional errors]\leavevmode\label{VI:n:lem:exc}
Let $u:Y\to X$ be a modification from a smooth compact K\"ahler
manifold to a normal compact K\"ahler space. Let $A$ be a rational
line on $X$, and $E\geq0$ an exceptional rational divisor.
\begin{enumerate}
\item If $\alpha=c_1(u^*A)+[E]$ is \psef, then $u^*A$ is
\psef\ and $E\leq N(\alpha)$.
\item If $X$ is smooth and $A\qsim G=N(A)$, then
$N(u^*A)=u^*G$. In this case $N(\alpha)=u^*G+E$.
\end{enumerate}
\end{lemma}

\begin{proof}\leavevmode\phantomsection\label{VI:proof:n:lem:exc}
Put $E-N(\alpha)=U-V$ with $U,V$ effective and with no common
prime. If $U\ne0$, put $l=\max\dim u(U_i)$ over its components,
$h=\dim Y$, and $\eta=u^*\eta_X$ for a K\"ahler class on $X$.
The pairing
\begin{equation}\label{VI:n:eq:index}
         Q_l(x,y)=\int_Y xy\,\eta^l\omega^{h-l-2}
\end{equation}
has at most one positive direction by the mixed Hodge index
theorem \cite[Theorem~A]{n-DN}, applied in bidegree
$(1,1)$ first with $\eta+\epsilon\omega$. Its restriction
to a primitive hyperplane is negative definite. Letting
$\epsilon$ decrease to zero cannot create a second positive
direction, since positivity on a fixed two-plane is open.
Here $l\leq h-2$, so $Q_l(\eta,\eta)>0$, while
$Q_l(U,\eta)=Q_l(U,u^*A)=0$ by image dimension.
Since $Q_l(U,\omega)>0$, $U$ is outside the radical and
$Q_l(U,U)<0$. On the other hand the restriction property gives
\[
          0\leq Q_l(\alpha-[N(\alpha)],U)
             =Q_l(U,U)-Q_l(V,U)\leq Q_l(U,U).
\]
This is impossible. Subtracting $[E]$ from a positive
representative proves the remaining assertion of (i).

For (ii), take first $E=0$. At the strict transform of a prime
the minimal multiplicity is unchanged by a smooth modification.
Pulling back testing currents gives one inequality. In the other
direction push forward the positive currents after adding their
small K\"ahler errors. More precisely, if $\theta$ represents
$u_*[\omega]$ smoothly on $X$, choose a K\"ahler form $\xi$
on $X$ and $c$ with $c\xi-\theta>0$. Adding
$\epsilon(c\xi-\theta)$ to $u_*(T+\epsilon\omega)$ gives a
positive test in $c_1(A)+c\epsilon[\xi]$. The orders are
unchanged at the general point of the prime. Consequently
$u^*G-N(u^*A)$ is effective exceptional and its class is modified
nef. Part (i), applied with the zero line, shows that this
difference is zero. The same proof works with effective real
exceptional divisors. With $E$ present the same pushforward
shows that $u^*G+E-N(\alpha)$ is effective exceptional and the
argument applies once more.
\end{proof}

We will also use the following simple consequence. If $J$ is
\psef\ on a normal compact K\"ahler $X$ and, on a smooth
resolution $u$, one has
\[
                u^*J+E\qsim R=N(u^*J+E)
\]
with $E$ effective exceptional, then $u^*J\qsim R-E=N(u^*J)$.
Indeed $E\leq R$ and subadditivity gives
$R\leq N(u^*J)+E\leq R$. This assertion on one resolution
implies it on every resolution, by Lemma~\ref{VI:n:lem:exc}(ii)
on a common refinement and the strict-transform formula.
The effective divisor and corresponding section descend to a
lower smooth model by normality.

\begin{lemma}[Descent under a generically finite map]\leavevmode\label{VI:n:lem:finite}
Let $e:Y\to X$ be a generically finite surjection of smooth
compact K\"ahler manifolds, $J$ a \psef\ rational line,
$F\geq0$ a rational divisor and $L=e^*J+F$. If
$L\qsim N(L)$, then $J\qsim N(J)$.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:n:lem:finite}
A positive current in the class of $L$ is unique, since it
contains $[N(L)]$ and the difference has zero mass. Pulling up
any positive representative for $J$ and adding $[F]$ shows
$F\leq N(L)$. Subadditivity as above gives
\[
                e^*J\qsim G=N(e^*J)=N(L)-F.
\]
Take the norm of the corresponding section through the finite
Stein factor of degree $a$. The section descends to that factor
by normality. The product on the sheets is holomorphic by
boundedness at branching, and its orders are the pushforward
orders by the elementary local norm formula. Thus
$J\qsim D=a^{-1}e_*G$. The two effective divisors $e^*D,G$
are equal by uniqueness of the positive current upstairs.
If $\nu_P(J)<\operatorname{coeff}_P D$ at some prime $P$,
choose almost-positive tests with analytic singularities and
pull them back at a prime dominating $P$. Factoring a local
equation of $P$ from the defining ideal at the generic point
shows that each order is multiplied by the ramification
index. The pullbacks of the smooth errors tend to zero. This
contradicts $N(e^*J)=e^*D$.
\end{proof}

\subsection{Conventions for klt pairs}\label{VI:sub:conventions-klt-pairs}

On resolving a klt pair we take the strict boundary and assign
all exceptional primes coefficients sufficiently close to one
from below. By positivity of the finitely many log discrepancies
on that resolution, the new adjoint is the pullback of the old
one plus an effective exceptional divisor. This preserves sections
in sufficiently divisible degrees by normality. It also preserves
pseudo-effectivity in both directions by Lemma~\ref{VI:n:lem:exc}.
Thus a proof of $\RRR_d$ on smooth log resolutions proves it for
klt pairs. When the adjoint is nef its pullback has zero negative
part, so the identity upstairs gives rational triviality
downstairs by the projection formula.

We also need a generically finite change of a smooth klt pair
$(X,B)$, only when $a(X)=0$. On a smooth model with map
$e:Y\to X$ write $K_Y+B^*=e^*(K_X+B)$ by the canonical
Jacobian comparison. The coefficients of $B^*$ are less than
one. In fact the finite Stein part multiplies each divisorial
log discrepancy by its ramification index, as is seen after
normalizing over a model realizing the downstairs valuation.
The resulting pair is sub-klt and remains so under resolution.
Resolve the relevant divisors and enlarge the boundary to an
effective simple normal crossing (SNC) boundary with coefficients
less than one. This gives $L=e^*J+F$ as in Lemma~\ref{VI:n:lem:finite}.
The algebraic dimension remains zero, since a meromorphic function
on the finite cover satisfies the characteristic polynomial
obtained from its values on the sheets. The coefficients extend
meromorphically by clearing local denominators. Nonvanishing
upstairs therefore gives $\kappa(L)=0$. For descent we must
also prove $L\qsim N(L)$ upstairs. In the application this is
the conclusion of the vertical divisor argument at the end
of Proposition~\ref{VI:n:prop:lift}, before returning through
the generically finite map by Lemma~\ref{VI:n:lem:finite}.

\subsection{The projective case}\label{VI:sub:projective-case}
Let $(X,B)$ be a projective klt pair over $\CC$ with effective
rational boundary and \psef\ adjoint $J=K_X+B$. Then
Hu, Ji and Liu \cite[Theorem~1.1]{k-HJL} give a good minimal
model. On a common smooth resolution the pullback of $J$ is
the pullback of a semiample rational line plus an effective
divisor exceptional over the good model, by the negativity
lemma. This gives nonvanishing. If $\kappa(J)=0$, the semiample
line is rationally trivial. Lemma~\ref{VI:n:lem:exc}(i)
identifies the exceptional divisor with the negative part
on that resolution. The strict-transform formula on a common
refinement gives the same conclusion on every resolution.
Thus $\RRR_d$
holds for projective pairs in every dimension.

\section{Finding the fibration}\label{VI:n:sec:split}
\currentsection{Finding the fibration}

Assume $\RRR_{d-1}$ for the rest of the induction step. We
can take $(X,B)$ smooth SNC klt of dimension $d$, with
$J=K_X+B$ \psef. The case of curves is projective. Suppose
$X$ is neither projective nor simple.

\begin{lemma}[An open orbit on a projective fiber]\leavevmode\label{VI:n:lem:sym}
Suppose $a(X)=0$ and $f:X\to W$ is a fibration with projective
very general smooth fiber $F$. For a fixed reduced divisor $D$
on $X$ whose horizontal support has relative normal crossings
over a dense open, the connected automorphism group of
$(F,D|_F)$ has an open orbit on $F$. In particular if $D=\Supp B$
and $\kappa(F,K_F+B_F)\geq0$, then $B_F=0$ and $\kappa(F,K_F)=0$.
\end{lemma}

\begin{proof}\leavevmode\phantomsection\label{VI:proof:n:lem:sym}
We recall the pointed embedding argument in \sect{VI:k:sec:embed}.
For some $N$, a compact component of the relative cycle space
of $X\times\PP^N$ over $W$ parametrizes, on a dense open,
graphs of embeddings $j:F\hookrightarrow\PP^N$ and dominates
$W$. Indeed the graphs form an open set among the smooth
cycles of multiplicity one, and the cycle components are
countably many and compact. On resolving a component meeting
this open, the universal graph projects isomorphically to the
family of sources over a dense Zariski open. The exceptional,
critical and double point loci are detected by proper projections
from the graph and its fiber square, as in \sect{VI:k:sec:embed}.
All parameter models may be taken compact K\"ahler by the
cycle space theorems \cite[Theorems~11.2.3--11.2.4]{k-Mag}.

Mark $x\in F$ and associate to $(x,j)$ the data
\[
                  \big(j(F),\,j(D|_F),\,j(x)\big)
\]
in Chow spaces and projective space. Use the empty cycle if
necessary. For the first two coordinates apply
Lemma~\ref{VI:k:lem:code} to the universal graph and, separately,
to the closures of its horizontal marked components. We can
retain their image supports as separate coordinates. The last
coordinate is evaluation on the graph. Take the joint image
with the projection to $X$ on a compact resolution of the
pointed family. By the same lemma the support of its general
fiber over $x$ is constant, say $P$, since $a(X)=0$. Hence
the reduced joint image is $X\times P$, by irreducibility
and closure. At a general good parameter the joint map to
this product is submersive, so it has a local holomorphic
section through that parameter. Vary $x$ locally in $F$, keeping the
three data fixed. Comparing the resulting embeddings with
the first one gives a local family of automorphisms of the
marked pair beginning at the identity and moving $x$ over a
neighborhood. On the projective fiber the stabilizer of the
marked divisor in $\Aut^0(F)$ is algebraic. Its identity
component therefore has an open orbit.

Wedge $\dim F$ generically independent infinitesimal
automorphisms. The result is a nonzero section of
$-K_F-D|_F$, since the fields are tangent to the reduced
divisor. Regard it as a section of $-K_F$ vanishing on
$D|_F$. Its $m$-th power times a nonzero section of
$m(K_F+B_F)$ is a nonzero holomorphic function, vanishing
along $m(D|_F-B_F)$. Compactness and the strict coefficient
inequalities imply $B_F=0$. Multiplication by the fixed power
also embeds each such section space in the constants.
\end{proof}

\begin{proposition}[Choosing a fibration for induction]\leavevmode\label{VI:n:prop:fib}
To prove $\RRR_d$ in this case, it suffices to treat a fibration
$f:X\to W$ of smooth compact K\"ahler manifolds with
$0<k=\dim W<d$, where either $W$ is projective or $a(W)=0$,
and where the very general fiber $F$ satisfies
\[
              \kappa(F,J_F)=0,\qquad J_F\qsim N(J_F).
\]
Here $J_F=K_F+B_F$.
\end{proposition}

\begin{proof}\leavevmode\phantomsection\label{VI:proof:n:prop:fib}
When $0<a(X)<d$, take a holomorphic model of the algebraic
reduction with smooth projective base, changing the pair as
in \sect{VI:n:sec:neg}. Restriction gives pseudo-effectivity on
a very general fiber, so $\RRR_{d-1}$ gives nonvanishing.
Two independent sections in any fixed divisible degree on a
very general fiber would yield a nonconstant meromorphic
function along a general fiber of the algebraic reduction.
Indeed take the coherent direct image, apply generic base
change and generate it with global sections after an ample
twist on the projective base. Take the ratio of two sections
with independent restrictions. Here the twist exists
by GAGA for the direct image on the projective base, even
though $X$ is nonprojective. Applying base change for
countably many degrees proves $\kappa(F,J_F)=0$.

When $a(X)=0$, use a maximal covering family as in
\cite[Lemma~17(1) and Corollary~18]{n-Cam26}.
Since $X$ is nonsimple we may take the members of positive
dimension. The incidence space is generically finite over
$X$ and admits a fibration with positive-dimensional fibers
over a positive-dimensional parameter space. We use the
incidence space to retain both strict dimension inequalities.
Take smooth compact K\"ahler models and the generically finite
change of pair of \sect{VI:n:sec:neg}. Among all meromorphic
fibrations of this source dominating the parameter fibration,
choose one of maximal base dimension strictly less than $d$.
There is such a dimension, and a further intermediate fibration
would increase it. Resolve the maps, taking connected fibers
by Stein factorization. The new base has a compact K\"ahler
model, since it is dominated by a compact K\"ahler manifold.
This gives a minimal fibration also in the meromorphic sense,
as required below. Use it as $f:X\to W$, relabeling the source
and again making the resolution comparison. The target has
$a(W)=0$ by dominance.

By \cite[Theorem~2.4]{k-COP}, the very general smooth fiber has
algebraic dimension zero or is projective. In the first case
two independent plurisections are impossible. In the second
case apply Lemma~\ref{VI:n:lem:sym}. Again $\RRR_{d-1}$ supplies
nonvanishing and then identifies the adjoint on the fiber
with its negative part.
\end{proof}

\subsection{A model over a projective base}\label{VI:sub:model-over-projective-base}

\begin{lemma}[A minimal model over the projective base]\leavevmode\label{VI:n:lem:relmm}
In the projective-base case of Proposition~\ref{VI:n:prop:fib}
we may replace the pair over $W$ by a normal
compact K\"ahler klt pair $(X_0,B_0)$, with $J_0=K_{X_0}+B_0$,
so that over a dense Zariski open of $W$ a positive multiple
of $J_0$ is pulled back from $W$. Nonvanishing and the assertion
for $\kappa=0$ transfer back from this pair.
\end{lemma}

\begin{proof}\leavevmode\phantomsection\label{VI:proof:n:lem:relmm}
Let $H$ be very ample on $W$ and $b>4d$ an integer. Add to $B$
a representative of $bf^*H$ consisting of many general members
with small equal coefficients, keeping the pair klt by Bertini.
Run the ordinary program for the augmented pair with scaling
of a K\"ahler class large enough to make the initial sum nef.
The source is smooth, so Hacon and Wang
\cite[Theorem~1.1]{k-HW} give termination. On each working model
the ray is negative for the adjoint with the added boundary,
hence negative also for the unaugmented adjoint as long as the
map to $W$ persists. The length bound for this latter klt pair
\cite[Theorem~1.3]{k-HX} gives a rational curve on the ray of negative adjoint
degree of absolute value at most $2d$, so the chosen bound $4d$ suffices. Its degree against
$f^*H$ must be zero. The contraction therefore factors the
map to $W$ by connectedness and normality, since all curves on
its projective fibers are contracted by that map. More explicitly, the degree of $f^*H$ is a nonnegative
integer on the chosen curve. A positive value would make
the augmented degree at least $b-2d>0$. Its vanishing on
the whole ray follows by linearity. The image of the graph
in the product of the contraction base with $W$ is then
finite and bimeromorphic over that normal base. Hence the
map to $W$ factors there. The added divisor remains the
pullback from $W$ on the next model.
The unaugmented steps are negative and preserve klt.
The augmented adjoint is \psef, so the result is a minimal
model with $J_0+bf_0^*H$ nef.

For the maps $p,q$ from a common smooth model to $X,X_0$,
respectively, we have
\begin{equation}\label{VI:n:eq:MMP}
                  p^*J=q^*J_0+E,\qquad E\geq0
                       \ \text{$q$-exceptional}
\end{equation}
in the meromorphic adjoint identification. This is negativity
at each step, with the base terms canceling. In particular $J_0$
is \psef\ by Lemma~\ref{VI:n:lem:exc}. The section spaces agree in
divisible degrees. If $q^*J_0\qsim N(q^*J_0)$, the negative
part of $p^*J$ is exactly $N(q^*J_0)+E$. We justify the
exceptional coefficients as well as those on strict transforms.

In fact for any \psef\ class $\beta$ and divisor
$0\leq A\leq N(\beta)$ we have
$N(\beta-[A])=N(\beta)-A$. Put
$A_\epsilon=\min(A,N(\beta+\epsilon[\omega]))$
coefficientwise and take a positive current with minimal
singularities in the big class $\beta+\epsilon[\omega]$.
Its divisorial orders are exactly the minimal multiplicities,
so we can subtract $[A_\epsilon]$. The new class differs from
$\beta-[A]$ by $\epsilon[\omega]+[A-A_\epsilon]$. Since
$A_\epsilon\to A$ on the fixed finite support of $A$, choose
smooth representatives of this error tending uniformly to zero.
Subtracting them gives tests with a vanishing negative bound
and with the same divisorial orders. Passing to the limit gives
the upper bound, and subadditivity gives the other one.
Apply this formula with $\beta=c_1(p^*J)$,
$A=E$, using Lemma~\ref{VI:n:lem:exc}(i). Descent to $X$ now follows
as in \sect{VI:n:sec:neg}.

Over a very general point the final fiber is normal klt with
adjoint the restriction of $J_0$. One may restrict a log
resolution and the discrepancy identities, using generic
smoothness on all strata and generic normality of the fibers
of a normal source. Equivalently, over a dense open the fibers
are Cohen--Macaulay by flatness and the klt property, and
smooth in codimension one by the dimension bound on the
singular locus and generic smoothness. The comparison
\eqref{VI:n:eq:MMP} restricts to a comparison with effective
exceptional error since horizontal exceptional centers still
have codimension at least two on a general fiber. Thus the
fiber adjoint is nef of Kodaira dimension zero. It is rationally
trivial by $\RRR_{d-1}$. To fix the exponent, work on the flat
locus over the base and consider all multiples $m$ of the
Cartier index. Outside countably many proper analytic sets
base change holds and the dimensions of the spaces of sections
of both $mJ_0$ and $-mJ_0$ are generic, simultaneously for
all these $m$. Pick one such fiber with torsion adjoint and
fix an exponent trivializing it. In that degree both direct
images have generic rank one. On the open where base change
holds and the fibers are normal and connected, the product
of two nonzero opposite sections on a fiber is a nonzero
constant. Thus evaluation trivializes the line along the
fiber. Shrinking the base by properness gives the claimed
isomorphism from the pullback of the direct image.
\end{proof}

\section{A rank-one comparison}\label{VI:n:sec:compare}
\currentsection{A rank-one comparison}

Let $(X_0,B_0)\to W_0$ denote the reference fibration. In the
projective-base case we use Lemma~\ref{VI:n:lem:relmm}. In the other
case we use the fibration between smooth manifolds of
Proposition~\ref{VI:n:prop:fib}, allowing singular fibers.
Throughout the section the relative dimension is $e=d-k$.
There are two orders to compute over a prime on the base.
Regularity of sections is governed by $\alpha_D$ in
\eqref{VI:n:eq:orders}, while integrability of the fiber volume
gives $\beta_D$. Their difference will be the coefficient
of an effective klt boundary. Orders above sets of codimension
two require a separate check on the original total space.

\subsection{Choice of models}\label{VI:sub:choice-models}
After modification of the smooth base and resolution of the
main transform of the source we have a diagram
\[
\begin{array}{ccc}
 X&\xrightarrow{\ u\ }&X_0\\
 {\scriptstyle g}\downarrow &&\downarrow{\scriptstyle f_0}\\
 W&\xrightarrow{\ \mu\ }&W_0 .
\end{array}
\]
We require every prime of $X$ mapping into codimension at least
two on $W$ to be $u$-exceptional. For this, first flatten by
modifying the base. Apply analytic flattening to the structure
sheaf of the proper map over the reduced space $W_0$
\cite{n-Hir}, in the form of \cite[\S1.4, pp.~7--8]{n-FujD}.
The flat main transform has pure relative dimension $e$.
Thus the inverse image of a subset of dimension at most $k-2$
has dimension at most $e+k-2=d-2$. Its map to $X_0$ is a
modification. On resolving, a prime mapping to such a subset
is exceptional already over this transform and hence over
$X_0$. Further base modifications are allowed by pulling up
the flat family before resolving, since flatness and the
fiber dimension bound persist under base change. In particular
one can dominate the flattening by a projective modification
of $W_0$. Use Hironaka's Corollary~2 \cite{n-Hir} for the
meromorphic inverse of the flattening map, as in
\cite[proof of Lemma~4.6(1), p.~35]{n-FujD}, and resolve by blowups. Thus
$W$ remains projective if $W_0$ was projective.

Put $J=K_X+B$ with the effective SNC klt convention of
\sect{VI:n:sec:neg}. On very general fibers the resolution comparison
retains Kodaira dimension zero. By $\RRR_{d-1}$ the fiber adjoint
is rationally equivalent to its negative part. Fix a divisible
degree $m$ for which
\[
 \cE=\big(g_*\OO_X(m(K_{X/W}+B))\big)^{**}
\]
has rank one. Such a degree exists by countability and generic
base change, and $\cE$ is invertible on $W$. The same rank
holds in every multiple of $m$. In the projective-base case we
take $m$ also divisible by the index needed in
Lemma~\ref{VI:n:lem:relmm}. A local frame $s$ of $\cE$ is viewed
as a meromorphic relative $m$-canonical form. Indeed the
direct image and its double dual agree after multiplying
by a suitable local holomorphic denominator. A change of frame
multiplies this form by a unit from the base.

We specify the prepared locus used below. Over the complement
$W^\circ$ of an SNC divisor, $g$ is smooth and the horizontal
zeros, poles and boundary have relative SNC support. All vertical
components occur over the omitted divisor. Resolve the union of
the indicated divisors and the inverse image of the omitted
divisor on the source as well. These choices are possible in the
following order. On the first smooth source take a generating
form and resolve its horizontal divisor together with the
boundary. The local supports glue, since frames change by units.
Remove the critical images of the strata, the exceptional images
on the base and the exceptional set for the rank-one evaluation.
Include all proper images of vertical components. Resolve this
closed set on the base, then take the main transform and resolve
on the source, leaving the prepared open unchanged. Over the
open, a new generator differs from a power of the old one only
by a base unit. Indeed all source modifications have effective
exceptional discrepancy error in cleared degree and preserve
the direct image by normality. On the prepared open the old
generator has no vertical zero as a log section. Neither does
its power. A meromorphic base coefficient with a pole along
a prime would therefore give a pole upstairs. Rank one and
the double dual on the smooth base now give the assertion.
We can thus increase $m$ at the end to clear new denominators.
In the projective-base case take the horizontal resolution of
$X_0$ to be an isomorphism where the pair is already relatively
smooth with disjoint smooth markings, away from a set of
codimension at least two over $W^\circ$.

\begin{proposition}[Comparison of orders and the highest Hodge line]\leavevmode\label{VI:n:prop:rankone}
On these models there are an SNC boundary $T$ on $W$ with
coefficients in $[0,1)$ and a nef rational line $M$ such that,
putting $H=K_W+T+M$, one has
\begin{equation}\label{VI:n:eq:compare}
              J\qsim g^*H+A_*,
      \qquad H^0(X,qJ)\simeq H^0(W,qH)
\end{equation}
for every sufficiently divisible $q$. Here $A_*$ is a rational
divisor with the following properties.
\begin{enumerate}
\item Its horizontal part is effective, restricting on the very
general fiber to $N(J_F)$.
\item Over each base prime, the coefficients at primes dominating
it are nonnegative and at least one is zero.
\end{enumerate}
The line $mM$ on $W^\circ$ is the highest Hodge line of a
complex direct summand of an integral pure variation polarizable
over $\RR$. Its Hodge metric, in frames of a sufficiently
divisible multiple of $M$ on $W$, has weights bounded in absolute
value near the boundary by
\begin{equation}\label{VI:n:eq:loglog}
                    C\left(1+\sum_i\log(-\log |t_i|)\right)
\end{equation}
in small charts with boundary coordinates $t_i$.
\end{proposition}

We prove the comparison directly for klt pairs. The root and
descent construction follows \cite[Proposition~2.7]{k-OAIOrb}.
The calculation by transverse integrals below uses that all
horizontal coefficients are strictly less than one.

\subsection{The variation and its metric}\label{VI:sub:variation-metric}
On base charts form the normalized cyclic cover of the $m$-th
roots of $s$ and resolve equivariantly. This makes sense even
along the omitted divisor. In a local meromorphic frame take
the normalization defined by $y^m=a$ for the coefficient $a$,
clearing denominators by an $m$-th power. On overlaps the
normalizations are identified after choosing a root of a base
unit. Use the whole cover with its deck action, allowing
disconnected fibers. Resolve functorially
\cite[Theorem~1.1(3) and the analytic case on p.~611]{n-BM}. Over the
relative SNC locus this can be done smoothly over the base, as
the local normalized equations there are products of fixed
monomial covers with smooth parameters. On a good fiber the
tautological relative top form $\tau$ is holomorphic on the
resolution. In fact
\[
                    \int|\tau|^2=m\int_F |s|^{2/m}<\infty .
\]
Here $|s|^{2/m}$ is the positive volume density obtained by
taking the $m$-th root of the squared absolute value in
coordinates. Its integrability follows from the horizontal
SNC condition and the klt inequalities. A pole of a meromorphic
top form is incompatible with finite squared integral.

Let $\chi$ be the character of $\tau$. The $\chi$-part of the
top Hodge space of the resolved cover is one-dimensional.
The ratio of another form of this character to $\tau$ descends
to a meromorphic function $v$ on $F$, since the deck group
acts transitively on a general set of sheets even when the
cover is disconnected. At any prime with boundary coefficient
$\delta$ (possibly zero) where the log section has no zero,
the order of $\tau$ at a covering prime of ramification index
$j$ is $j(1-\delta)-1$, an integer between $0$ and $j-1$.
A pole of $v$ would pull back to order at least $j$ in absolute
value. Thus its poles are supported on the zeros of the log
section. For $b$ large, $s^b$ and $v s^b$ are both sections
of $bm(K_F+B_F)$, so Kodaira dimension zero forces $v$ to
be constant. This argument on very general
fibers suffices by local constancy of the Hodge numbers on
the smooth locus.

We recall why real polarizations and an integral local system
are available simultaneously. On each chart take the middle
cohomology of the smooth compact resolved fibers modulo torsion.
There are compatible flat real K\"ahler classes on the fibers.
Start with the pullback class from $X$ at the finite stage and
use relatively ample classes for the projective resolutions.
More explicitly take finitely many charts relatively compact
in larger ones. The resolution ideals and the tautological
lines of the successive blowups agree under root changes by
functoriality, after omitting empty centers. To see that the
weights can be chosen compatibly, first restrict to the good
locus of each chart, taken connected. By the local product
description and smooth functoriality each center there is
smooth over the base. It is proper over the chart, hence is
either empty or meets every fiber. Thus the sequence remaining
after empty steps are deleted has the same indexing on every
overlap. In forming a relatively ample combination of the
tautological classes, choose weights from the last step
backwards, taking each earlier weight sufficiently large.
Steps confined to the boundary can be handled separately
in their respective charts since their classes restrict to
zero on the good locus. At each common step take one weight
large enough for all the finitely many charts. At the initial
finite normalization the pullback
of a K\"ahler class is K\"ahler on the finite cover, including
over the branch locus \cite[Proposition~3.5]{k-GrafK}.
On the resolution choose a representative of the relatively
ample class positive in the vertical directions. Adding a
sufficiently large multiple of the pullback class gives
positivity on the compact preimages of all the closures
\cite[Lemma~4.4(2) and its proof]{n-FujD}. These classes are
flat because they restrict from the total spaces. They are
invariant under the deck action. Lefschetz decomposition and
cup product give compatible real polarizations.

Write $V_i$ for these local integral systems of degree $e$.
The systems
\[
                       (V_i^{\otimes m})^{\mu_m}
\]
glue. Indeed the ambiguity on overlaps and the defect on
triple overlaps are diagonal deck actions. The invariants
are the common kernel of the integral operators $\gamma-1$
for deck elements $\gamma$. They give a lattice in the
invariant real system, on which the tensor polarizations
restrict to polarizations. After complexification apply the
$\chi$-projector in every tensor factor. These projectors
commute with the root changes, and their tensor product has
image in the invariants since $\chi^m=1$. We thus obtain a
global complex subvariation.
Its top line is the $m$-fold tensor of the line of $\tau$,
identified on $W^\circ$ with $\cE$ by $s\mapsto\tau^{\otimes m}$.
The metric of this frame is, up to a fixed normalization,
\begin{equation}\label{VI:n:eq:norm}
                 \|s(w)\|^2=\left(\int_{F_w}|s|^{2/m}\right)^m .
\end{equation}
The top form is primitive, so no polarization-dependent
K\"ahler factors occur in this formula.

Use the parabolic extension of the highest line, dividing by
$m$ to define $M$. We spell out the interpretation. The integral
monodromy theorem gives quasi-unipotent local monodromies.
On a local power cover in the boundary coordinates the monodromies
are unipotent. The extended filtration is by subbundles and
the Hodge norm and its inverse on a local highest-line frame
are bounded by powers of the product of the $-\log|t_i|$
\cite{n-Schmid,n-CKS}. We use the logarithmic upper estimate
of Popa, Taji and Wu \cite[Lemma~3.2]{PTW}, also proved by
Deng \cite[Theorem~1.5]{n-Deng}. After the power change the
upper and lower canonical extensions coincide. Apply the
bound to the top graded line and to the corresponding
graded piece of the dual variation. If $e$ is the chosen frame, the dual graded piece contains a
local section $e^\vee$ pairing to one with $e$. The inequality
$1\leq\|e^\vee\|\|e\|$ gives the required upper bound for
$\|e\|^{-1}$. This applies to the projected summand since
the flat idempotent preserves the filtration and extends in
unipotent frames. In particular the estimates hold in a full
punctured polydisc, with no prescribed ordering of the rates
at which its coordinates tend to zero. Take a tensor exponent divisible by all orders of
the stabilizers of the finite power covers in a finite
system of charts. The isotropy then acts trivially on each
line fiber. Locally at a point, averaging a nonvanishing
frame over its stabilizer now gives an invariant frame
nonzero at the point. Translate it to the other sheets.
This descends the line with \eqref{VI:n:eq:loglog}. Equivalently, frames
with both norm and inverse of at most logarithmic power growth
give the extension in these divisible degrees. The ratios of
any two such frames and their inverses extend holomorphically.
Indeed, multiplying a ratio by the product of the boundary
coordinates gives a bounded function tending to zero on each
coordinate divisor. The extension is divisible by their product.
This gives gluing and independence of the power covers.
We write $mM$ for the rational extension
before dividing by $m$.

The highest-line curvature is nonnegative by Griffiths'
curvature formula \cite[Theorem~5.2]{Griff}. Its rank is the generic rank of the map
recording the line in a flat trivialization. Indeed its value
in a direction is the squared norm of the second fundamental
form applied to a unit vector in the line. In particular the
null distribution on the rank-constant open is integrable.
The weight is plurisubharmonic on the complement and extends
as such by \eqref{VI:n:eq:loglog}. To see the upper boundedness,
on a polydisc add $\epsilon\sum\log|t_i|$ to the weight.
The result tends to minus infinity at the coordinate divisors,
and the maximum principle on successive coordinate disks gives
an upper bound from the outer torus, uniform as $\epsilon$
decreases to zero. At a boundary point, approach along a ray
on which all vanishing coordinates have the same modulus $r$.
The lower bound in \eqref{VI:n:eq:loglog} bounds the loss there
by $O(1+\log(-\log r))$. The supremum on balls thus has zero
logarithmic slope. All Lelong numbers vanish and regularization
gives nefness \cite[Main Theorem~1.1]{k-DemReg}.
On a resolution of an irreducible pullback meeting $W^\circ$,
make the pulled-back boundary SNC. Each boundary coordinate
pulls back to a unit times a monomial, so the same bounds and
the same extension argument apply.

\subsection{Orders from a transverse integral}\label{VI:sub:orders-transverse-integral}
Let $D$ be a prime divisor of $W$, $s$ a holomorphic frame
of $\cE$ near a general point of $D$, and $\xi$ a base volume
frame. For a prime $E$ dominating $D$ set
\[
 a_E=\ord_E(g^*D),\quad
 l_E=m^{-1}\ord_E(s\wedge g^*\xi^{\otimes m}),\quad
 \delta_E=\operatorname{coeff}_E B .
\]
The wedge notation uses the relative-to-absolute canonical
identification in tensor degree $m$. Put
\begin{equation}\label{VI:n:eq:orders}
 \alpha_D=\min_{E\to D}\frac{l_E+\delta_E}{a_E},\qquad
 \beta_D=\min_{E\to D}\frac{l_E+1-a_E}{a_E}.
\end{equation}
We claim that in the identification on the open,
\[
                  M\qsim m^{-1}\cE+\sum_D\beta_D D .
\]
With a local equation $t$ for $D$ let
$V_s(w)=\int_{F_w}|s|^{2/m}$. For a sufficiently small
neighborhood of a general point of $D$ the convergence threshold
in $c$ for
\begin{equation}\label{VI:n:eq:integral}
               \int |t|^{-2c} V_s(w)\,|\xi|^2
\end{equation}
is $1+\beta_D$. In fact by change of variables the integral
is that of the absolute pluriform upstairs with the indicated
factor. At a vertical component its one-variable exponent
divided by two is $l_E-ca_E$, which must exceed $-1$.
At horizontal components integrability already holds. These
are all conditions by SNC and properness after avoiding smaller
images on the base.

Take $b$ such that $bmM$ is a line with the indicated metric
bounds. On the punctured polydisc write $s^{\otimes b}=v e_0$
in a frame $e_0$ of this line. In these frames
\[
                 V_s=|v|^{2/(bm)}\|e_0\|^{2/(bm)}
\]
up to a fixed positive factor by \eqref{VI:n:eq:norm}. Thus
\eqref{VI:n:eq:loglog} and convergence of \eqref{VI:n:eq:integral}
for sufficiently negative $c$ show that $t^N v$ is locally
integrable to power $2/(bm)$ for some integer $N$. One can
absorb any logarithmic factor by increasing $N$. This gives
a meromorphic extension of $v$, for the submean inequality
on balls of radius proportional to $|t|$ gives a polynomial
bound and a further power of $t$ removes the singularity.
If $h=\ord_D v$, the same metric bounds now show that the
supremum of the convergent exponents in
\eqref{VI:n:eq:integral} is $1+h/(bm)$. Indeed logarithmic
powers affect neither strict power test. No assertion at
equality is needed. Hence $h=bm\beta_D$. This proves the
claimed line identity, including its sign. On $W^\circ$ the
orders vanish. In fact $a_E=1$
and the relative generator has neither a vertical zero nor a
vertical pole there.
The isomorphism in a cleared degree and its inverse extend
over the remaining codimension two by Hartogs.

Set $T=\sum_D(\alpha_D-\beta_D)D$. For $x_E=(l_E+\delta_E)/a_E$
and $z_E=1-(1-\delta_E)/a_E$ the difference of the minima
in \eqref{VI:n:eq:orders} is $\min x_E-\min(x_E-z_E)$. It lies
between $\min z_E$ and $\max z_E$, hence in $[0,1)$. In
particular $(W,T)$ is klt. Evaluation of the original frame
gives \eqref{VI:n:eq:compare} as a line identity, with
\[
                 (A_*)_E=l_E+\delta_E-a_E\alpha_D
                          \qquad(E\to D).
\]
Horizontally the divisor is that of the fiber log section,
normalized by $m$. Its very general restriction is $N(J_F)$
since $J_F\qsim N(J_F)$ and $\kappa(J_F)=0$.

For a cleared degree $q$, the order condition on a meromorphic
coefficient $\varphi$ in the base frame made from $\xi$ and $s$
is $\ord_D\varphi+q\alpha_D\geq0$. This is equivalent to
\[
          a_E\ord_D\varphi+q(l_E+\delta_E)\geq0
                             \quad\hbox{for all }E\to D .
\]
Any upstairs section is a multiple of the indicated power of
the generator on general fibers. The ratio in a local frame
is meromorphic upstairs and constant on these fibers. Project
its closed graph to the product of the base chart with $\PP^1$.
The projection is proper and its image is generically a
single-valued graph, hence defines a meromorphic coefficient
on the base. The inequalities and normality make the resulting
section regular. Conversely a base section so lifted has possible
poles only on primes over codimension at least two. They are all
$u$-exceptional. Transfer the meromorphic pluriform to $X_0$
and use normality to extend the section there. Pulling back
with the effective discrepancy error gives a regular section
on $X$, coinciding with the one constructed on the ordinary
locus. This proves Proposition~\ref{VI:n:prop:rankone}.

\section{Isomorphisms along the null directions}\label{VI:n:sec:ambro}
\currentsection{Isomorphisms along the null directions}

We prove the additional positivity required on the two types
of base in Proposition~\ref{VI:n:prop:fib}.

\begin{proposition}[The moduli line on the two types of base]\leavevmode\label{VI:n:prop:moduli}
With the choices of \sect{VI:n:sec:compare}, if $a(W)=0$, then
$M\qsim0$. If $W$ is projective, there are a smooth projective
modification $\rho:W'\to W$, a fibration $p:W'\to S$ to a
smooth projective variety, and a rational line $P$ such that
\[
                 \rho^*M\qsim p^*P.
\]
Either $S$ is a point or $P$ is nef and big.
\end{proposition}

For $a(W)=0$ apply \cite[Corollary~2.22]{n-Vill} to the full
integral real-polarizable variation constructed in
\sect{VI:n:sec:compare}. Here $W$ is smooth compact K\"ahler and $W^\circ$
is Zariski open. Applying the result to the entire invariant
tensor system retains the integral structure, even though
the individual character projector need not be rational.
The period map of that integral system has rank at most
$a(W)=0$. A constant period makes the monodromy unitary for a
fixed Hodge metric, hence finite by the integral lattice.
A power of the highest line therefore has a nowhere vanishing
flat frame. The growth bounds \eqref{VI:n:eq:loglog} extend it and
its inverse, proving the assertion.

For the rest of this section $W$ is projective. We use the
relative model over $W_0$ of Lemma~\ref{VI:n:lem:relmm}. We identify
the bases over a common good open and work with the family
of normal klt pairs there. Shrink this open so that each fiber
is normal, its adjoint is locally pulled back in a fixed
degree $m$, and the source resolution has the last property
specified in \sect{VI:n:sec:compare}. A relative $m$-adjoint
generator on the minimal family gives the frame $s$ there.
Indeed the resolution adds only effective exceptional error,
and the direct image identifies both frames. Call $r$ the
generic curvature rank of $M$. Inside this good Zariski open
the rank-$r$ locus of the line map is open in the ordinary
topology. Only the local integration below requires constant
rank. For compactification we retain the whole good family.

\subsection{Lifting the kernel}\label{VI:sub:lifting-kernel}
\begin{lemma}[Integrating the kernel of the line map]\leavevmode\label{VI:n:lem:KS}
Locally on this rank-$r$ locus, fibers of the normal family, with
their marked boundaries, are analytically isomorphic in
families along the leaves of the kernel of the line map.
\end{lemma}

\begin{proof}\leavevmode\phantomsection\label{VI:proof:n:lem:KS}
This is an analytic version of the infinitesimal calculation
in Ambro \cite[Proposition~2.1]{n-AmbroModuli}. Ambro identifies
the kernels of the period and Kodaira--Spencer maps in the
projective setting. We give details since the fibers
need not be projective and need not be smooth.

The essential point is to lift each vector field tangent
to the kernel to a field on the normal family that respects
the boundary. Contraction by a top form first gives a
cohomological obstruction. The character calculation below
turns its vanishing into an actual lift.

Over a small Stein ball $U$ let $h:\widetilde Y\to U$ be the
smooth proper resolved cyclic family, $\tau$ its relative
holomorphic top form. Take a holomorphic vector field $v$
in the kernel. The second fundamental form of the top line
sends $v$ to zero, also before the tensor power since the
differential of the Veronese map is injective. The infinitesimal
period formula identifies this value with contraction of the
Kodaira--Spencer class by $\tau$. In detail, take local
holomorphic lifts $v_i$ of $v$ on $\widetilde Y$. The cocycle
\[
                    \iota_{v_i-v_j}\tau
                   \ \in\ \Omega^{e-1}_{\widetilde Y/U}
\]
represents zero on each fiber in $H^1(\Omega^{e-1})$.
Indeed the differential of the Hodge line modulo the line
is obtained by lifting $\tau$ to absolute $e$-forms modulo
terms with two base differentials and taking their differences.
Evaluation of the single base differential on $v$ gives the
displayed cocycle up to the common sign convention. The
relative Hodge groups commute with base change on this smooth
K\"ahler family. Leray and Cartan's theorem~B on $U$ identify
$H^1(\widetilde Y,\Omega^{e-1}_{\widetilde Y/U})$ with
$H^0(U,R^1h_*\Omega^{e-1}_{\widetilde Y/U})$. The section
of this vector bundle is zero at every point, hence the
original class vanishes. After refinement it is a
coboundary. Equivalently, local lifts can each be assigned
relative $(e-1)$-forms $b_i$ with
\begin{equation}\label{VI:n:eq:cob}
                 b_i-b_j=\iota_{v_i-v_j}\tau .
\end{equation}
This assertion is independent of the choice of lifts. To a
new lift $v'$ assign $b_i+\iota_{v'-v_i}\tau$ wherever defined.

Let $X^\circ_0$ be the open in $f_0^{-1}(U)$ where the total
space and map are smooth and there is at most one smooth
relative marking. Remove also the images of the nonisomorphism
locus of the horizontal resolution. The complement has
codimension at least two. Over this open the normalized root
cover is smooth, the equivariant resolution can be taken to
be an isomorphism and we denote the finite map by $\pi$.
Locally lift $v$ on $X^\circ_0$ tangent to the marked divisors.
These lifts have invariant holomorphic lifts to the cover.
For a fixed invariant lift the rule following
\eqref{VI:n:eq:cob} gives a single assigned form on its whole
domain. Indeed the two expressions from overlapping charts
differ by $b_i-b_j-\iota_{v_i-v_j}\tau=0$. We can therefore
apply the projector $m^{-1}\sum_{\gamma\in\mu_m}
\chi(\gamma)^{-1}\gamma^*$ on the inverse image of a chart
downstairs. Differences of assigned forms for two invariant
lifts are already of character $\chi$ by \eqref{VI:n:eq:cob},
so this operation preserves their differences.

On this open contraction with $\tau$ identifies
\begin{equation}\label{VI:n:eq:chi}
 T_{X^\circ_0/U}(-\log\Supp B_0)
   \ \simeq\
        \big(\pi_*\Omega^{e-1}_{\widetilde Y/U}\big)_\chi .
\end{equation}
Away from the markings this follows by \'etale descent. Near
a marking of coefficient $\delta\in(0,1)$ use the normal
coordinate $z=y^j$ and tangential coordinates $x$. On one
branch, up to a unit pulled back from the base of the finite
map, the form is
\[
               \tau=y^a\,\dd y\wedge\dd x,\qquad
               a=j(1-\delta)-1,\qquad 0\leq a\leq j-2.
\]
Indeed $j$ is the denominator of $\delta$ in lowest terms.
The factor $z^{-\delta}$ on the cover contributes $-j\delta$
and $\dd z$ contributes $j-1$. For a stabilizer element acting
on $y$ by a root of unity the character is its $(a+1)$-st power. A term
containing $\dd y$ in a form of this character has coefficient
in $y^a\OO_{X^\circ_0}$, and one without $\dd y$ has coefficient
in $y^{a+1}\OO_{X^\circ_0}$. These are exactly the contractions
by the tangential fields and by $z\partial_z$, the latter
lifting to $j^{-1}y\partial_y$. The other branches are determined
by equivariance. This proves \eqref{VI:n:eq:chi}.

Subtract the vertical logarithmic fields corresponding to the
assigned forms. Equation~\eqref{VI:n:eq:cob} says the corrected
lifts glue to a holomorphic vector field on $X^\circ_0$.
It extends on the normal total space by Hartogs applied to
its values on local functions. The derivation rule, projection
to $v$ and preservation of the reduced marking ideals persist
by density. Such a field has a local flow on the analytic space.
In local embeddings one extends its coordinate coefficients
and uses the holomorphic differential equation, whose flow
preserves the defining ideal because the derivation does.
Properness allows a common time interval in a neighborhood of
a compact fiber. The inverse flow gives isomorphisms.

Take coordinates in which the kernel leaves are plaques.
Lift the coordinate fields in the leaf directions and apply
the flows in a fixed order. This gives a holomorphic family
of isomorphisms from the fixed fiber to all fibers on a small
plaque, preserving their boundaries. Commutation of the lifted
fields is unnecessary.
\end{proof}

\subsection{Compactifying the local families}\label{VI:sub:compactifying-local-families}
\begin{lemma}[Compactifying graphs of isomorphisms]\leavevmode\label{VI:n:lem:cl}
Through each general $w$ on the rank-$r$ locus there is an
irreducible closed subvariety $C_w\subset W$ of dimension $k-r$
on whose resolution the pullback of $M$ is rationally trivial.
\end{lemma}

\begin{proof}\leavevmode\phantomsection\label{VI:proof:n:lem:cl}
Let $F_0$ be the normal fiber at $w$. Use the graphs of
Lemma~\ref{VI:n:lem:KS}, with the target parameter retained, in
the relative space of cycles of $F_0\times X_0$ over $W$.
Here we use the closed incidence imposing that the second
projection lie in the fiber over $\mu(w')$. For clarity, in
the compact cycle component times $W$ this is an analytic
condition. In the universal incidence impose that equality
at the marked point. A parameter fails the condition precisely
when its incidence fiber has a point outside this closed
analytic subset. The failing locus is open by continuity
of cycles. On any irreducible closed parameter subspace it
is either empty or contains a dense Zariski open subset.
Indeed a failure outside the images of nondominating components
is detected on a dominating component by the fiber dimension
theorem applied to the equality locus there. If the failure
locus is nonempty, its openness guarantees such a point.
Induction on the dimension of the remaining closed parameter
subset proves analyticity of the required locus. The
graphs vary holomorphically since they are a locally trivial
family of compact cycles. The product $F_0\times X_0$ is a
compact K\"ahler space, possibly singular. Its cycle space
has compact connected components by
\cite[Corollary~11.1.5]{k-Mag}. Here the volume criterion
of Lieberman \cite[Theorem~1.1 and corollary, p.~145]{Lieberman},
in the relative compactness form of
\cite[Theorem~11.1.3]{k-Mag}, comes from Bishop compactness.
A connected component is closed and its volumes against a
K\"ahler power are constant. The incidence condition is closed
in the product of this compact component with $W$. In the
incidence take a minimal irreducible closed analytic
subset $T_0$ containing the germ of this family of graphs.
Thus the germ is contained in no proper closed analytic
subset of $T_0$. Write $C$ for its image in $W$, meaning
the image of $T_0$. This is an irreducible projective
subvariety containing the plaque.

We justify that over a dense analytic Zariski open of $T_0$
the cycles are graphs of isomorphisms of pairs. The projections
of the universal incidence are finite on the individual
cycles outside a proper analytic locus of parameters. Use
the dimension-of-fibers theorem followed by proper projection,
and the original good graphs. On this locus each irreducible
component maps onto both normal fibers by dimension. Each
projection has degree one counting multiplicities. Indeed
integration of the pullback of the appropriate K\"ahler
volume power gives the degree times the volume of the target.
These cycle integrals involve closed forms. Compute first on
a dense open of a smooth parameter
model by resolving the dominating incidence components and
integrating on their smooth fibers with the cycle multiplicities.
The integrals are constant there by Stokes, and continuity
of integration on the cycle space gives the same values at
the original graphs. The target volumes are constant over
the connected good base by the smooth resolved family, using
the pullback of a fixed K\"ahler form on $X_0$. Thus there
is one component, with multiplicity one, and both projections
are isomorphisms by normality. After
taking a smooth parameter model, the first projection of the
reduced incidence gives the family of maps itself over a
dense open, by finiteness and normality of the product with
$F_0$. The other projection gives the inverse family by the
same argument. Indeed the target family after base change
is flat with normal fibers over a smooth base there, hence
normal. We discard any nondominating incidence components
before applying the finite bimeromorphic criterion.

For the markings, group the horizontal divisors by coefficient.
Intersect the compact incidence with the inverse image of the
fixed marked set of one coefficient on $F_0$. Each irreducible
component dominating $T_0$ must map into the corresponding
closed marked set on $X_0$. Otherwise its intersection with
the prescribed inverse image would have strictly smaller
general fiber dimension, making the marking condition fail
outside a proper analytic subset. This contradicts the choice
of the graph germ. Components not dominating $T_0$ can be
discarded over a dense open. In fact all the proper analytic
exceptional sets just used are obtained by proper projection
on the compact models. A finite union of them cannot contain
the irreducible germ by minimality of $T_0$. Apply the same
argument with the two sides reversed. This proves the assertion,
including the boundary coefficients.

On a smooth compact resolution $T_1$ of $T_0$, also resolving
the map to a resolution of $C$, the isomorphisms give a
nowhere vanishing frame of the pulled-back $mM$ over the
ordinary open. Fix an $m$-adjoint generator on $F_0$ and
transport it by these isomorphisms. Its dependence is
holomorphic, as may be checked by evaluation in a relative
smooth chart where the generator does not vanish. Its norm
in \eqref{VI:n:eq:norm} is constant by change of variables, since
the exceptional sets of the resolutions have measure zero.
After taking a divisible power, both the frame and its
inverse extend. Indeed resolve the omitted locus to SNC.
The coefficient and its inverse grow at most as powers of
logarithms by \eqref{VI:n:eq:loglog}, so have removable
singularities. Thus $M$ is rationally trivial on $T_1$.
By Stein factorization and the finite norm the same holds
on the resolved $C$.

Consequently the curvature vanishes along $C$ on the good
smooth locus. For instance the pulled-back positive curvature
on its projective resolution has zero degree against a
K\"ahler power, hence vanishes. At a general point in the
rank-$r$ locus we get $\dim C\leq k-r$. Since $C$ contains
the plaque, equality holds.
\end{proof}

\subsection{The quotient}\label{VI:sub:quotient}
\begin{proof}[Completion of the proof of Proposition~\ref{VI:n:prop:moduli}]\leavevmode\phantomsection\label{VI:proof:n:prop:moduli}
If $r=0$ take $C=W$ in the lemma. If $r=k$ use the identity
quotient. Otherwise put $a=k-r$ and fix a very ample class
$H_1$ on $W$. In the projective Chow spaces take a covering
component of cycles with irreducible reduced general member
$C$ of dimension $a$ satisfying
\[
                        M\cdot H_1^{a-1}\cdot C=0.
\]
To see existence, consider the countably many Chow components
containing a member as in Lemma~\ref{VI:n:lem:cl}. The intersection
number is constant on each. Integral cycles form a dense open
there, since the nonintegral cycles of fixed degree are the
finite union of the closed addition images in positive degrees.
Use the incidence only over these integral opens. Their
constructible images in $W$ cover a ball of the rank-$r$ locus
by that lemma. The closures cannot all be proper, by Baire's
theorem. Thus one of these images contains a Zariski open of $W$.

Every integral member through a point of the good rank locus
is tangent to the kernel there. Indeed pull the curvature
to its resolution and pair with the pulled-back $H_1^{a-1}$.
Positivity and the degree equality force vanishing on the
smooth part in the good locus. In a small ball each irreducible
local branch therefore lies in a plaque, since the transverse
coordinates are constant on its smooth locus. Equality of
dimensions makes the germ the whole plaque. Two such members
through a good point coincide by irreducibility.
Take the closure of the incidence over the integral open.
This incidence is irreducible since the supports are irreducible
and of constant dimension, and every point of a limiting
support is approached by points of the moving supports.
In particular there is no extra component over a proper
parameter subset. Over the rank-$r$ locus the evaluation
on the integral open has fibers of size at most one, since
a reduced irreducible cycle is determined by its support.
It is dominant, hence generically finite. The complement
of the integral open in the closure now has smaller-dimensional
image, and the generic degree is one in characteristic zero.
We get a rational quotient with generically connected
fibers of dimension $a$ and base of dimension $r$. On a general
fiber $M$ is rationally trivial after resolution by uniqueness
and Lemma~\ref{VI:n:lem:cl}.

Here are details of the line descent. Resolve the quotient,
flatten over a smooth projective base $S$, normalize the main
flat model and call it $V$. It is normal, projective, and
equidimensional over $S$ since normalization is finite.
No prime of $V$ has image of codimension greater than one.
The Stein base is still $S$, since the general fiber is
connected and $S$ is normal. On a resolution the general
fiber is bimeromorphic to the corresponding integral member.
For fibers meeting the rank-$r$ locus Lemma~\ref{VI:n:lem:cl}
and uniqueness give rational triviality. Over the smooth
parameter open, the locus of triviality of a fixed power
on the fibers is closed analytic by semicontinuity applied
to that power and its inverse. These countably many analytic
sets cover a nonempty ordinary open. By Baire and analytic
continuation one contains the whole connected parameter open.
One exponent suffices. The
pullback of $M$ to $V$ is thus rationally linearly equivalent
to a signed vertical divisor $G$. To see this, use a rational
section of the rank-one direct image on a resolution and
evaluate. It is a generator on general fibers, so its divisor
is vertical and pushes down to give $G$.

Let $p:W'\to S$ be the map on a smooth projective resolution
of $V$, $\rho:W'\to W$ the composite modification. For a prime
$D$ of $S$ let $E_i$ be all primes on $W'$ dominating $D$,
with $a_i=\ord_{E_i}p^*D$. Use ample classes $H_S,H'$ and put
\[
                 C_{ij}=\int_{W'} E_i E_j\,
                         p^*H_S^{r-1}(H')^{k-r-1}.
\]
The matrix has nonnegative off-diagonal entries and kills
$(a_i)$ by projection formula. Its graph is connected by
connectedness over a general point of $D$, since an intersection
dominant over $D$ contributes positively. For a real vector $x$
\begin{equation}\label{VI:n:eq:matrix}
       x^{\mathsf t}Cx=-\sum_{i<j}C_{ij}a_i a_j
                          (x_i/a_i-x_j/a_j)^2 .
\end{equation}
Use for $x$ the coefficients of the pullback of $G$ over $D$.
Then $Cx\geq0$ by nefness of the pullback of $M$, since
terms over other base primes or over smaller images give
zero by the $r-1$ base factors. As $\sum_i a_i(Cx)_i=0$,
we have $Cx=0$. The square identity and connectedness make
$x_i/a_i$ a single rational number $p_D$. Read this first
on the strict transforms of the primes on $V$. There are
no untested vertical primes on $V$, so $G$ equals the pullback
of $P=\sum_D p_D\,D$, a finite sum. Pulling this equality of
rational Cartier divisors back to $W'$ accounts also for primes
on $W'$ over smaller base sets. To test nefness of $P$, lift
a curve by cutting a dominating component of its inverse
image with general very ample divisors down to a curve
and use the projection formula.

Finally $\int_W c_1(M)^r H_1^{k-r}>0$ if $r>0$. For clarity,
a positive current $\Theta$ smooth of rank $r$ on a nonempty
open gives the desired lower bound here because its class is
nef. Indeed fix a ball compactly contained in that open
and a K\"ahler form $\omega$ in $H_1$. Write
$\Theta+\epsilon\omega=\theta_\epsilon+\dd\dd^c u$ with
$\theta_\epsilon$ smooth positive by nefness. Replace $u$
by $\max(u,-C_\epsilon)$, choosing the constant so large that
nothing changes on the ball. The bounded-potential product
of order $r$ paired with $\omega^{k-r}$ has total mass equal
to the perturbed intersection by Stokes. Indeed the bounded
potential permits successive integration by parts against the
closed lower powers, or one can use the minimal singularities
of a bounded potential in a K\"ahler class
\cite[Definition~1.17 and the discussion on pp.~17--18]{k-BEGZ}. Its mass
on the ball has a strictly positive lower bound independent of
$\epsilon$. Let $\epsilon$ tend to zero. Thus the integral
is positive. Equivalently apply that comparison upstairs with
$\rho^*M$ and an ample class on $W'$. The projection formula
then gives $P^r>0$, so $P$ is big. This also treats $r=k$.
\end{proof}

\section{Nonvanishing in the fibration case}\label{VI:n:sec:lift}
\currentsection{Nonvanishing in the fibration case}

We return to $J\qsim g^*H+A_*$ in \eqref{VI:n:eq:compare}.
The following comparison is adapted from \cite[\S5]{k-OAILog}.

\begin{lemma}[Positivity on the base]\leavevmode\label{VI:n:lem:pos}
One has $A_{*,\rm hor}\leq N(J)$ and $H$ is \psef.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:n:lem:pos}
For each prime in the horizontal part choose almost-positive
tests with analytic singularities and orders approaching its
minimal multiplicity. Restrict these countably many tests to
a common very general fiber. The order at every component of
the restricted prime equals the generic order upstairs.
Indeed divide out the generic order in each logarithmic ideal.
The residual bad locus has proper intersection with every
component of the very general restriction by the dimension
formula. Since $A_{*,\rm hor}|_F=N(J_F)$, passage to the limit
gives the first assertion.

From a positive metric on $J$ subtract the indicated horizontal
divisor metric. The curvature remains positive. Over the
ordinary locus with all vertical data removed we now have a
metric on $g^*H$. Its weight in a pulled-back frame is
plurisubharmonic, hence constant along compact connected
fibers, allowing the value $-\infty$. Local sections of the
submersion give a plurisubharmonic weight on $H$ there.

At a general point of any missing divisor $D$ choose a prime
$E\to D$ with $(A_*)_E=0$. Near a general point of $E$ away
from the other comparison divisors the map has coordinates
\[
             (u,z_2,\ldots,z_k,x)\longmapsto
                         (u^{a_E},z_2,\ldots,z_k).
\]
This follows by taking a root of a unit and using the full
tangential rank along $E$. The comparison in these frames is
a unit. The upper bound of the upstairs plurisubharmonic
weight on a small chart therefore bounds the downstairs
weight on a neighborhood. More precisely, over the smooth
part of $D$ omit the parameters where the entire fiber of
$E\to D$ lies in the union of the other divisors, the singular
locus of $E$ and the rank drop locus of $E_{\rm reg}\to D$.
This costs only a proper
analytic subset of $D$ by the fiber dimension theorem. The
finite power map in the chart covers a smaller polydisc.
Extend by removability there and then by Hartogs over the
remaining codimension two. The weights still agree under
changes of frame, giving pseudo-effectivity.
\end{proof}

\begin{lemma}[Nonvanishing and rigidity on the base]\leavevmode\label{VI:n:lem:base}
Under $\RRR_{d-1}$ one has $\kappa(W,H)\geq0$.
If $\kappa(W,H)=0$, then $H\qsim N(H)$.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:n:lem:base}
If $M\qsim0$ use $\RRR_{d-1}$ on $(W,T)$. Otherwise apply
Proposition~\ref{VI:n:prop:moduli} in the projective case. On the
smooth modification $W'$ choose the effective klt transform
$T'$ so that
\[
       K_{W'}+T'+p^*P\qsim \rho^*H+E,\qquad
                         E\geq0\ \text{exceptional}.
\]
Write $P\qsim A+G$ with $A$ ample and $G$ effective rational.
For a sufficiently small positive rational $\epsilon$, the pair
$(W',T'+\epsilon p^*G)$ is klt by the log resolution criterion.
The rational line $(1-\epsilon)P+\epsilon A$ is ample. Add to
this boundary the pullback of a general member in a sufficiently
high multiple of this ample line, divided by the multiple.
The resulting pair is klt by base point freeness on a log
resolution. Its adjoint is rationally equivalent to
$\rho^*H+E$, which is \psef\ by Lemma~\ref{VI:n:lem:pos}.
The projective case of \sect{VI:sub:projective-case} applies
to this pair. Descent gives the assertion on $W$.
\end{proof}

\begin{proposition}[The induction step for nonsimple sources]\leavevmode\label{VI:n:prop:lift}
Assume $\RRR_{d-1}$. Then Theorem~\ref{VI:n:thm:NV} holds
in dimension $d$ on every smooth nonsimple compact K\"ahler
manifold with effective SNC klt boundary and \psef\ adjoint.
\end{proposition}

\begin{proof}\leavevmode\phantomsection\label{VI:proof:n:prop:lift}
We need only treat Proposition~\ref{VI:n:prop:fib}. Nonvanishing
follows from Proposition~\ref{VI:n:prop:rankone} and
Lemma~\ref{VI:n:lem:base}. If $\kappa(J)=0$, the same equality holds
for $H$. Put
\[
          E_W=N(H),\qquad A=A_*+g^*E_W,\qquad J\qsim A .
\]
Then $A\geq0$, including over codimension two, since the
section with normalized divisor $E_W$ gives a regular section
under the comparison. Consequently
\[
                   Q=A-N(J)\geq0
\]
is vertical by Lemma~\ref{VI:n:lem:pos}, and its class is modified
nef. We show $Q=0$.

Suppose $Q\ne0$. Let $l$ be the maximum dimension of an image
of a component of $Q$. In \eqref{VI:n:eq:index} use $g$ in place
of $u$, a K\"ahler class on $W$, and a K\"ahler form $\omega$
on $X$. Since $[Q]$ restricts to a \psef\ class on a resolution
of each component, $Q_l(Q,Q)\geq0$. If $l\leq k-2$ the same
index argument gives $Q_l(Q,Q)<0$. If $l=k-1$ the square is a
sum of blocks over the different divisorial images. All cross
terms and smaller images contribute zero by dimension. For
each block use \eqref{VI:n:eq:matrix} with K\"ahler classes in
place of ample ones. The same proof applies by connectedness
of $g$. Each square is nonpositive, so every block is a
multiple of the full vector of multiplicities over the base
prime. Each nonzero block of $Q$ therefore contains every
component dominating that prime. Since $A_*$ has a zero
coefficient there, the base prime must occur in $E_W$.

But the class
\[
                       g_*\big([Q]\,[\omega]^e\big)
\]
is modified nef on $W$. Indeed take positive representatives
in classes approaching $[Q]$ with zero generic divisorial
orders, wedge with $\omega^e$ and push forward. Use a current with minimal
singularities in the big class $[Q]+\epsilon[\omega]$.
At every prime its generic Lelong number realizes the minimal
multiplicity of that big class, which is zero by subadditivity
and modified nefness of $[Q]$. Thus a single current works
simultaneously at all primes, for each $\epsilon>0$. Write
$T_\epsilon$ for this current and $\xi$ for a K\"ahler form on
$W$. The trace measure downstairs is the pushforward of
\[
       T_\epsilon\wedge\omega^e\wedge g^*\xi^{k-1}
             \ \leq\ C T_\epsilon\wedge\omega^{d-1}.
\]
The measure on the right gives zero mass to a proper analytic
set. Indeed a positive closed $(1,1)$-current has no trace
mass on sets of codimension at least two, and its mass on a
prime is accounted for by its divisorial part. Apply this to
the inverse image of each base prime. Thus the pushed currents
have no divisorial part. The resulting classes converge to
the indicated one, and the modified nef cone is closed. On the
other hand pushing forward the
divisor current itself gives a nonzero effective combination
of primes of $E_W$. Its class cannot be modified nef by
exceptionality of the negative part \cite[Theorem~3.12]{k-BouZD}.
This contradiction proves $Q=0$.

We obtain $J\qsim N(J)$ on the prepared smooth model.
\sect{VI:n:sec:neg}, Lemma~\ref{VI:n:lem:relmm} and, where necessary,
Lemma~\ref{VI:n:lem:finite} transfer the result to the original pair.
\end{proof}

\section{Two consequences of the ordinary program}\label{VI:n:sec:program}
\currentsection{Two consequences of the ordinary program}

We now turn to the boundary argument. We record the facts about
ordinary programs used here and in Lemma~\ref{VI:n:lem:relmm}. Strong
$\QQ$-factoriality says that a global rank-one reflexive sheaf
has an invertible reflexive power. In particular all global
prime divisors are rational Cartier.

We use the cone and contraction theorems and the program
with scaling of \cite[Theorem~1.3, Lemma~2.37 and Proposition~4.3]{k-HX}.
Hacon and Wang \cite[Theorem~1.1]{k-HW} give termination.
The working spaces in an ordinary klt program are strongly
$\QQ$-factorial compact K\"ahler. Contractions have normal
targets with rational singularities. They are projective in
our applications. To see this, start from local projectivity.
We check that the negative ordinary rational adjoint is relatively
ample by applying the curve criterion on the projective fibers.
All vertical curves lie on the same ray in the total space. Thus
on these curves the negative adjoint is a fixed positive
multiple of a K\"ahler class on the total space. On each
projective fiber, subtracting a sufficiently small positive
multiple of an ample class from the latter class preserves
positivity. The negative adjoint thus bounds the degrees of
an ample line from below up to a positive factor. It is
ample on each fiber by the projective curve criterion, hence
relatively ample. On the flipped side the adjoint itself
is relatively ample. An extremal
ray negative for an ordinary klt adjoint on an $h$-fold has
a rational curve generator with negative degree of absolute
value at most $2h$. For a non-\psef\ adjoint apply
\cite[Theorem~5.16(2)]{k-HX} with the initial morphism
$X\to S$ taken over $S=\{\mathrm{pt}\}$. The program ends in
a Mori fiber contraction, whose target may have positive dimension.
For clarity, that theorem handles the non-\psef\ case
without a bigness assumption on the boundary. For a
\psef\ adjoint with effective rational boundary we use
\cite[Proposition~4.3]{k-HX} and termination in
\cite[Theorem~1.1]{k-HW}. Here is why a scaled step exists
even in the absence of bigness at scale zero.

Write $J_i=K_{X_i}+B_i$, let $\omega_i$ be the transform of
the initial scaling class, and suppose $J_i+s\omega_i$ is
nef at the last scale $s>0$. Regard $t\omega_i$ as the trace
of the generalized nef part given by $t$ times the initial
K\"ahler class. For $0<t\leq s$ the generalized pair remains
klt. Indeed it was so initially and all previous steps are
nonpositive for this adjoint by linearity between scale zero
and their respective thresholds. Equivalently their discrepancy
comparisons are effective at zero and crepant at the threshold.
The trace is big for $t>0$, by pullback and pushforward on the
common projective resolutions
\cite[Definition~2.8 and Remark~2.9]{k-HX}.

If $J_i$ is not nef, take $0<\delta<s$ with $J_i+\delta\omega_i$
still not nef. The cone theorem at $\delta$ gives finitely
many negative extremal rays. On the remaining nonnegative
cone the adjoints at both endpoints $\delta,s$ are nonnegative.
Thus the first nef value $\lambda$ in $[\delta,s]$ gives
equality on one of these rays. It is $J_i$-negative. Contract
it. By \cite[Theorem~1.4]{k-HX} the nef class at $\lambda$
is pulled back from a K\"ahler class by a morphism. This
morphism contracts the ray and hence factors through its
contraction, since the fibers are connected and projective.
The threshold class therefore stays nef on the next model
and its pullbacks agree on the graph. This proves the
inductive assertion with $s$ replaced by $\lambda$.

The effective exceptional
comparison preserves pseudo-effectivity at each step by
Lemma~\ref{VI:n:lem:exc}. On a Mori fiber a negative ample
restriction would contradict pseudo-effectivity on very
general fibers. Hence in this case the output is nef. In applying
Proposition~4.3 and Theorem~5.16 of \cite{k-HX} we use
their hypotheses on contraction and on lower dimensions
as supplied by Theorems~1.4 and 1.1 of that same paper.
We use common resolutions projective over both models. For a finite chain of such
steps take the main component in the successive fiber
products and resolve.

\begin{lemma}[Descent of a Cartier line trivial on the ray]\leavevmode\label{VI:n:lem:descline}
For a projective contraction $f:Y\to V$ of an ordinary
klt-negative ray, including a Mori contraction, every Cartier
line $L$ of degree zero on the ray is the pullback of an
invertible line on $V$.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:n:lem:descline}
The relative base point free theorem
\cite[Theorem~6.2]{n-FujA} gives generation of all sufficiently
high powers locally on the base. The hypothesis holds since
$L$ has zero degrees on the fibers and the negative adjoint
is relatively ample. Indeed the numerical test on the fibers
also makes $L-(K_Y+B)$ relatively ample for the klt boundary
$B$ defining the ray. Work over a small Stein neighborhood
and shrink to a relatively compact one. Represent $L$ there
by a Cartier divisor, using a quotient of nonzero sections
of $L\otimes A^q$ and $A^q$ for a relatively very ample $A$
and large $q$. For each of two consecutive sufficiently large
powers choose finitely many generators over the smaller
neighborhood. Their maps to projective spaces are constant
on each connected projective fiber, since a positive-dimensional
image would admit a
curve detected by $L$. By properness and normality they factor
through the base. Descend two consecutive powers and divide.
The descended line is $f_*L$ by projection formula, so the
local identifications glue. This is the Cartier exponent
argument of \cite[Lemma~7.4]{k-OAICB} in the bimeromorphic case.
The same proof here includes the Mori contraction.
\end{proof}

\begin{lemma}[Crepant comparison with a Mori fiber space]\leavevmode\label{VI:n:lem:trivial}
Let $(Z,B)$ be a compact K\"ahler divisorial log terminal
\textup{(dlt)} pair, $B$ an effective rational boundary and
$P=K_Z+B$ nef. Suppose $D$ is an effective rational Cartier
divisor with support the reduced floor $C=\floor B\ne0$.
Suppose $P-tD$ is not \psef\ for any positive $t$. There is a
diagram
\[
                Z\dashrightarrow Z^+\xrightarrow{f} V
\]
obtained by first taking a small model, then a finite series
of ordinary steps and a Mori fiber contraction. It has the
following properties.
\begin{enumerate}
\item The bimeromorphic map extracts no divisors and is crepant
for the full pair. Some Cartier multiple of the full adjoint
is pulled back from $V$ on $Z^+$, and on a common resolution
the same is true of the adjoint of $Z$.
\item The full pair $(Z^+,B^+)$ is log canonical (lc), klt off
$C^+=\floor{B^+}$, and $C^+$ supports an effective relatively
ample rational divisor over $V$.
\end{enumerate}
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:n:lem:trivial}
Choose a rational $t_0>0$ small enough that $B-t_0D$ is
effective klt. Use \cite[Theorem~1.5]{n-HLX} for a projective
small strongly $\QQ$-factorialization. It is K\"ahler and
crepant also for the full pair by smallness. Pull back $D$
and keep the same notation. Take $m$ with $mP$ Cartier.
For a small rational $0<\lambda<1$ satisfying
\[
                   (1-\lambda)/m>2\lambda\dim Z
\]
run the ordinary klt program with scaling for
\[
       P-\lambda t_0 D=(1-\lambda)P+\lambda(P-t_0D).
\]
It ends with a Mori fiber contraction. All rays in this
program are $P$-trivial, including the last one.

Indeed inductively $P$ has nonnegative curve degrees, $mP$
is Cartier, and the pair with the larger subtraction $t_0D$
is klt. The next negative ray is negative for $P-t_0D$.
Apply the length bound to this latter pair. A strictly positive
degree of $P$ on the resulting curve is at least $1/m$, which
is impossible by the displayed inequality. Use
Lemma~\ref{VI:n:lem:descline} for the line $mP$ and, in a flip,
pull it to the positive side. It retains nonnegative curve
degrees, since curves on the base can be lifted up to finite
degree through a projective surjection. More explicitly the
descended line, pulled to the new model in a flip, agrees
with the reflexive $m$-adjoint off a set of codimension at
least two. Normality identifies them everywhere. Thus this
same $m$ works at the next step. On the graph the meromorphic
adjoint comparison is the identification by that line on
the common open. Any discrepancy of the identifications
would be a meromorphic function with divisor exceptional
over the new model. Both the function and its inverse
descend across codimension two by normality, so the divisor
is zero. This proves crepancy as a meromorphic identity.
The step is negative for the larger subtraction as well,
with positive flipped sign since the full line descends.
This proves the inductive assertions.

At the end, the full pair is lc by crepancy. It agrees with
the klt pair off the support of the trace of $D$. This trace
has support precisely $C^+$, since there is no extraction.
Its restriction is relatively ample because the full adjoint
descends and the lowered adjoint is relatively antiample.
\end{proof}

\begin{lemma}[Terminal models one dimension lower]\leavevmode\label{VI:n:lem:terminal}
Assume $\RRR_{d-1}$. A smooth compact K\"ahler manifold $U$
of dimension less than $d$ with $\kappa(U,K_U)=0$ has a
terminal compact K\"ahler model $Y$ obtained by an ordinary
program, with $K_Y\qsim0$. On a resolution
$p:R\to Y$ projective over $Y$ one has
\begin{equation}\label{VI:n:eq:coh}
 H^{1,1}(R,\RR)=p^*H^{1,1}_{\BC}(Y,\RR)\oplus
                    \bigoplus_{E\ {\rm exceptional}}\RR[E].
\end{equation}
Here $\BC$ denotes Bott--Chern cohomology.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:n:lem:terminal}
Run the ordinary program on $U$ with zero boundary and
sufficiently large K\"ahler scaling. It terminates by
Hacon and Wang \cite[Theorem~1.1]{k-HW}. The model is
terminal by strict discrepancy increase for contracted
divisors. Its canonical line is nef of Kodaira dimension zero
and hence rationally trivial by $\RRR_{d-1}$.

For \eqref{VI:n:eq:coh} we use the argument of
\cite[Lemma~3.9, equation~(3.4)]{k-OAILog}. Over a smooth
starting space, push a closed $(1,1)$-form forward as a
current and pull its cohomology class back. The difference
from the original class vanishes over the isomorphism locus.
Degree-two cohomology with supports then expresses the
difference as a combination of exceptional prime classes.
Indeed strata of complex codimension at least two contribute
nothing in degree two, and on the smooth disjoint parts of
the divisors the Thom isomorphism gives the fundamental
classes. For a step subtract from any Bott--Chern
class a real multiple of the negative adjoint to annihilate
the ray. The remainder is pulled back from the contraction
base by \cite[Lemma~2.37 and proof of Proposition~4.3]{k-HX}.
The contractions are bimeromorphic with rational singularities
on both sides, so the higher direct images of the structure
sheaf vanish, by taking a common resolution. On the new model
use this same base class and add back the multiple of the new
adjoint. On a common resolution the difference is exceptional
over the new model. In a flip the two sets of exceptional
primes coincide. For a divisorial contraction the new exceptional
list includes the earlier one. Thus the displayed spaces span
on the new side. The sum is direct by negativity applied in
both signs to an exceptional divisor of degree zero on every
contracted curve. Pullback is injective for these rational
singularities \cite[Lemma~2.37]{k-HX}. Higher smooth refinements add only
exceptional classes, so the assertion passes to any projective
resolution by comparison on a common one.
\end{proof}

\section{Adjunction and comparison of restrictions}\label{VI:n:sec:adj}
\currentsection{Adjunction and comparison of restrictions}

Here is the statement needed on a boundary, with the hypotheses
used below. We will prove it in \sect{VI:n:sec:boundary}.

\begin{goal}\leavevmode\label{VI:n:goal}
Let $(Y,\Delta)$ be a strongly $\QQ$-factorial compact
K\"ahler dlt pair of dimension $d$ with effective rational
boundary. Suppose $J=K_Y+\Delta$ is nef and the reduced
divisor $S=\floor\Delta$ is nonempty. Under $\RRR_{d-1}$,
some positive Cartier multiple of $J$ has a nonzero section
on $S$.
\end{goal}

We use the induction hypothesis $\RRR_{d-1}$ throughout
\sects{VI:n:sec:adj}{VI:n:sec:boundary}. We describe the
argument in detail, since a tuple of arbitrary nonzero
sections on components need not define a section on the union. The comparisons and the use of logarithmic residues
follow \cite[Lemmas~4.2--4.5]{k-OAILog}. A stratum here means an irreducible
component of a nonempty intersection of floor primes, including
a single prime. We use reduced structures.

\begin{lemma}[Connectedness over the reduced floor]\leavevmode\label{VI:n:lem:floor}
On a projective resolution $u:R\to Z$ of an effective lc
pair $(Z,B)$ with rational boundary and rational Cartier adjoint,
klt off $C=\floor B$, suppose the crepant subboundary has
SNC support. Write
\[
            K_R+F=u^*(K_Z+B),\qquad
            U=\sum_{F_i=1}D_i,\qquad E=U-\floor F .
\]
Here $F_i$ denotes the coefficient at $D_i$. Then $E$ is
effective exceptional, $u(U)=C$, and
\[
                      u_*\OO_U=\OO_C .
\]
In particular $U\to C$ has connected fibers.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:n:lem:floor}
We use the argument of \cite[Lemma~2.1]{n-OAIBL}. The
statements about the divisors follow from the coefficients
of the strict transforms and the klt locus. Put $P=K_Z+B$.
The ideal calculation gives
$u_*\OO_R(-\floor F)=\II_C$. Indeed permitted poles are
exceptional, and a holomorphic function vanishes on the floor
if and only if its pullback vanishes on all the unit components.
Relative Kawamata--Viehweg vanishing
\cite[Theorem~5.1]{n-FujA} gives
$R^1u_*\OO_R(-\floor F)=0$. Locally the rational divisor
$-K_R-F$ is pulled back from $-P$ in the rational line
sense, hence relatively nef and big for a bimeromorphic map
(the general fiber is a point). Its fractional support is
SNC and $K_R+\lceil -K_R-F\rceil=-\floor F$.
One may choose a meromorphic
canonical frame locally over the base as in
Lemma~\ref{VI:n:lem:descline}. The exact sequence from $E-U$ to
$E$ shows $u_*\OO_U(E)=\OO_C$, since $u_*\OO_R(E)=\OO_Z$.
The inclusion $\OO_U\hookrightarrow\OO_U(E)$ is injective
as no unit component is in $E$. All the sections just obtained
come from $\OO_Z$, so the inclusion is an equality on direct
images. Apply Stein factorization.
\end{proof}

\subsection{The different}\label{VI:sub:different}
Each stratum $Z$ is normal compact K\"ahler and has an effective
rational dlt boundary $B_Z$ with
\begin{equation}\label{VI:n:eq:res}
           J_Z=K_Z+B_Z,\qquad
           \OO_Z(qJ_Z)\simeq\OO_Y(qJ)|_Z
\end{equation}
by iterated residues in every sufficiently divisible even degree
$q$. The floor $C_Z$ consists of the immediate lower strata.
When nonempty it is supported by an effective rational Cartier
divisor $D_Z$, the restriction of the sum of the $S_i$ not
containing $Z$, where the $S_i$ are the floor primes of $Y$.
These assertions include support equality, without a claim on
the individual Cartier indices of the components on $Z$.

We recall the resolution argument. Fix a projective
resolution witnessing dlt as in
\cite[Definition~3.7 and Remark~3.8]{n-FujA}, with SNC
exceptional support and no exceptional coefficient one.
The intersections of unit components meet the isomorphism
locus generically, since the exceptional divisors are among
the components of the SNC configuration.
They give the strata birationally. To check this inductively,
retain any desired subset of the $S_i$ with coefficient one
and decrease the others to $1/2$. The pullback boundary decreases
by an effective divisor because the $S_i$ are rational Cartier.
All exceptional coefficients stay below one. On the resolution
take ordinary SNC residues along the retained intersections,
in any order. The ordering sign disappears in even degree.

Inductively let $Z$ be the current normal stratum. For every
choice of the unused weights retain the effective different
and its crepant comparison on the smooth stratum upstairs.
The pair is klt away from the images of the remaining unit
divisors. The induction starts on $Y$. For each unused index
$i$, the corresponding unit divisors
on its resolved stratum, when that index is kept, are the
intersections with the strict transform of $S_i$. They
are disjoint for a given index. Their images are precisely
$Z\cap S_i$. These facts hold to start with on $Z=Y$.
Keep just one further index $i$ at full weight. By
Lemma~\ref{VI:n:lem:floor} the images of its unit divisors
are disjoint, and each is normal, since the direct image of
the structure sheaf is the structure sheaf of the reduced
image and the map factors through its normalization. Take
one such image $Z'$ and the corresponding resolved component.

For another unused index $j$, keep exactly $i,j$ at full
weight among the remaining ones on $Z$. At any point of
$Z'\cap S_j$ the fiber of the unit union is connected by
Lemma~\ref{VI:n:lem:floor}. It contains points on the component
over $Z'$ and on a component from $j$. Components belonging
to $i$ are disjoint and their images are disjoint. Hence
there is a point in the intersection of the two markings
over the given point. This proves the assertion about
supports on $Z'$. On its resolved component the unit divisors
after adjunction are exactly these intersections, by the
SNC formula. This proves the incidence assertion successively
at all depths.

For clarity, the boundary used at each induction step is
obtained by pushing the SNC different forward. In codimension
one the residue of a local adjoint frame gives the corresponding
meromorphic identification with the restricted line. Normality
extends it reflexively, and its pullback agrees on the
resolution by the meromorphic identity. The different is
effective. We recall the transverse surface test of
\cite[Lemma~6.2]{n-OAIBL}. At a general point of a prime
on the new stratum take parameters along that prime, extended
to local functions on the parent of dimension $n$. Use a
general nearby level of these $n-2$ functions through a good
point of the prime. More precisely its smooth locus maps
submersively near that point, and one may take a regular
value for the finitely many local strata downstairs and
upstairs, avoiding the images of strata of dimension less
than $n-2$. The parent is klt after lowering all its remaining
unit markings and hence Cohen--Macaulay. The level has pure
dimension two, so these functions, shifted by their levels,
form a regular sequence. It is Cohen--Macaulay and smooth
away from isolated points, since the singular locus of the
parent has codimension at least two. It is therefore normal.
The cut of the chosen marking is smooth there by normality
of that marking and the general choice of point. The smooth
parameters enter the residue as a nonvanishing
volume factor and do not change its order. On a minimal
resolution of the surface write the crepant boundary as
the strict effective part plus an exceptional divisor $A$.
Each exceptional curve $L$ has $K\cdot L=2p_a(L)-2-L^2\geq0$
by minimality. Thus $A\cdot L\leq0$, and the negative
definite exceptional matrix gives $A\geq0$. Adjunction to
the strict transform of the smooth marked curve now gives
nonnegative order for the different. That strict transform
maps isomorphically to the curve, since it maps finitely and
birationally to a normal curve.

The unit components are precisely the intersections with
the remaining full markings. The comparison on a resolved
stratum witnesses dlt, since the unit intersections meet
the isomorphism locus, and every exceptional coefficient is
less than one. Further resolution away from the generic
points of the unit intersections preserves these properties.
Indeed in SNC coordinates normal to a valuation center the
log discrepancy satisfies
\begin{equation}\label{VI:n:eq:discrep}
              A(v)\ \geq\ \sum_j(1-b_j)v(x_j),
\end{equation}
where an unmarked parameter has weight $b_j=0$. This follows
by pulling back the product of normal logarithmic differentials,
which has at most a simple pole at the valuation. A center
of discrepancy zero must therefore be a unit intersection.
Decreasing all remaining markings makes the induced pair klt.
This completes the induction for \eqref{VI:n:eq:res}.

Sections on the components of $C_Z$ agreeing on their common
lower strata give a unique section on $C_Z$. Pull them to
the unit divisors of the dlt resolution, where they agree by
\eqref{VI:n:eq:res} and glue by the coordinate ideals of an SNC
union. Push down by Lemma~\ref{VI:n:lem:floor} and the projection
formula. The argument also applies to $S$ itself.

\subsection{Comparisons}\label{VI:sub:comparisons}
Fix a K\"ahler class $c$ on $Y$, with restrictions $c_Z$.
A comparison from $Z$ to $Z'$ will mean a bimeromorphic map
with a common smooth resolution by projective maps $p:T\to Z$,
$p':T\to Z'$ on which
\begin{enumerate}
\item the pullbacks in \eqref{VI:n:eq:res} in a common even
degree are equal as lines of meromorphic pluricanonical forms,
\item $p^*c_Z-(p')^*c_{Z'}\in\NS(T)_\RR$, the real span of
Chern classes of holomorphic lines.
\end{enumerate}
Here projective refers to the maps of the resolution. The
smooth source is compact K\"ahler. Conditions (i) and (ii)
are preserved under composition and inversion using common
refinements. They give actual transport of sections by
pullback to the graph and descent by normality. We next
verify how this transport acts on all lower restrictions.

\begin{lemma}[A unit stratum detecting restrictions]\leavevmode\label{VI:n:lem:unit}
Let $p:T\to Z$ be any projective log resolution of a dlt
pair, with crepant SNC subboundary and a stratum $R$ of
its unit divisors. Its image $D=p(R)$ is a stratum. There
is a unit stratum $R_0\subseteq R$ mapping bimeromorphically
onto $D$, with normal logarithmic residue determinant $\pm1$.
In particular restriction from $R$ to $R_0$ is injective
on the sections of every line pulled back from $D$.
\end{lemma}

\begin{proof}\leavevmode\phantomsection\label{VI:proof:n:lem:unit}
The assertion on the center follows by blowing up the stratum
to realize a zero-discrepancy place and using dlt. Work over
the general SNC part of $D$, with unit normal coordinates
$x_1,\ldots,x_b$. We recall the local argument with cones
from \cite[Lemma~4.4]{k-OAILog}. All orders concern germs
along divisors on modifications. A place may be compared
on two models by taking the same prime on a resolution of
their graph. This uses local meromorphic functions and does
not require global functions separating points of $Z$.

In an SNC pair the normalized divisorial valuations of log
discrepancy zero with a prescribed unit center are the primitive
monomial rays with positive integral normal orders. Indeed
\eqref{VI:n:eq:discrep} forces each successive center to be a unit
stratum. Blow up this center. In a chart corresponding to a
smallest positive order, retain that order and replace the
others by their differences with it, omitting zero differences.
Their sum strictly decreases while at least two are positive.
Eventually the center is a single divisor and the order is
one by normalization. Reversal gives the monomial description
and uniqueness. Conversely this algorithm realizes every
primitive vector by a sequence of blowups of strata.

On $T$ send the coordinate vector of each unit prime $E$
meeting the inverse image of the general part of $D$ to
$(\ord_E x_i)_i$. For an intersection use the linear map
on its positive orthant given by these vectors. At its general
point no other component of the total transform passes through
the intersection, by SNC. Each $x_i$ therefore pulls back to
a monomial times a unit, proving the formula for the orders
of monomial valuations. Over the interior of the downstairs
orthant the relative interiors of distinct cones are disjoint
and the maps are injective. Indeed for rational vectors clear
denominators, remembering the scale of the valuation. The
downstairs monomial description gives a unique place with
that scale. Its center on $T$ and the orders of the local
equations of the unit primes recover the stratum and the
vector upstairs. The assertions for real cones follow by
rational polyhedrality. Every rational ray downstairs occurs,
by taking its center on $T$. There are
only finitely many cones after restricting to the general
part of $D$.

Take a rational ray in the relative interior of the cone
of $R$. Its image is strictly positive. Approximate it by
rational rays missing the spans of all lower-dimensional
cones. A subsequence comes from one full-dimensional cone.
The face containing the limiting ray in its relative interior
must be the cone of $R$, by the same uniqueness. Thus the
corresponding full stratum $R_0$ is contained in $R$.
Indeed passing to a face forgets some of the unit equations,
so reverses inclusion of the associated strata. The center
of the limiting monomial valuation selects the correct
component of this larger intersection. The square matrix
$A=(\ord_{E_j}x_i)$ of the full cone of $R_0$ is unimodular.
It sends every strictly positive primitive integral vector
to a primitive vector, since the same place on both models
has value group $\mathbb Z$. If a prime divided the
determinant, lift a nonzero kernel vector modulo that prime
to a positive vector and divide by its greatest common
divisor, still obtaining a nonzero kernel vector modulo the
prime. This is impossible.

The map $R_0\to D$ is generically finite. At a general
unramified point over $D$ the normal equations are monomials
with matrix $A$ times units. Using $A^{-1}$, absorb the
units into the upstairs coordinates. Together with the
pulled-back coordinates along $D$ they form a coordinate
system. If there were two such points over a general point
of $D$, choose a vector $v$ with $A^{-1}v$ strictly positive.
For nearby tangential parameters and normal coordinates with
$-\log|x_i|$ in a small open cone about $v$ and of sufficiently
large norm, the inverse monomials give small normal coordinates
in both charts. Thus an ordinary open set has two lifts.
It meets the isomorphism locus,
contrary to bimeromorphicity. Hence $R_0\to D$ is
bimeromorphic. The normal wedge of logarithmic differentials
has residue determinant $\det A=\pm1$.

Finally $R\to D$ has connected fibers. Indeed in its Stein
factorization the irreducible finite intermediate space must
have degree one, since it is dominated by $R_0$ mapping
bimeromorphically to $D$. The center $D$ is normal. Every
section on $R$ of a pulled-back line therefore comes from
$D$, and is detected on $R_0$.
\end{proof}

\begin{lemma}[Transport and lower restrictions]\leavevmode\label{VI:n:lem:transport}
For one comparison $Z\dashrightarrow Z'$ a finite list of
comparisons of smaller strata suffices for the following.
If assigned sections agree under restriction to every lower
stratum on each side and are invariant under the list, the
section transported from $Z$ has the assigned restriction on
every component of $C_{Z'}$.
\end{lemma}

\begin{proof}\leavevmode\phantomsection\label{VI:proof:n:lem:transport}
Take a common log resolution of the comparison. Its crepant
subboundaries coincide by the meromorphic identification.
For a component of $C_{Z'}$ start with its strict transform
$R$ there. If its map to the center on $Z$ is not
bimeromorphic, replace it by the smaller stratum of
Lemma~\ref{VI:n:lem:unit}. Next do the same for the center on
$Z'$, and alternate. Each necessary replacement decreases
dimension. The final stratum maps bimeromorphically onto
lower strata on both sides. For each side it is itself the
full-dimensional cone stratum furnished by
Lemma~\ref{VI:n:lem:unit}, since no proper subvariety of it
can still dominate its center. In the normal logarithmic
wedge the coefficient of the full residue is the determinant
of the order matrix. Both determinants are $\pm1$, and
their signs disappear in even degree. This gives (i) for
the induced comparison and restricting the class congruence
gives (ii). Include this comparison
in the list.

The two pulled-back sections agree on the final stratum by
lower invariance. At each replacement the common line on
the larger stratum came from the center on the side then
used. The last assertion of Lemma~\ref{VI:n:lem:unit} therefore
propagates equality back to $R$. This works for each of the
finitely many target components. In particular no semiample
map is required.
\end{proof}

\section{Extension from a stratum boundary}\label{VI:n:sec:link}
\currentsection{Extension from a stratum boundary}

For a boundary section to extend, its values must agree
on each fiber of a contraction from which the adjoint is
pulled back. On a general fiber this condition is automatic
except in the case of a rational curve with two marked points.
We record exactly the identification these values must satisfy.

Fix a stratum $Z$ with $C=C_Z\ne0$, and write $P=J_Z$,
$D=D_Z$, $B=B_Z$. In this section suppose that
\begin{equation}\label{VI:n:eq:nonp}
                    P-tD\quad\hbox{is not \psef\ for any }t>0 .
\end{equation}
The next argument uses the Mori comparison in
\cite[Lemma~4.3]{k-OAILog} with the contraction from
Lemma~\ref{VI:n:lem:trivial} in place of a map given by sections.

\begin{proposition}[Extension from the reduced floor]\leavevmode\label{VI:n:prop:restrict}
In all sufficiently divisible even degrees $m$ the restriction
\[
              H^0(Z,mP)\longrightarrow H^0(C,mP|_C)
\]
is injective. There is at most one prescribed comparison between
components of $C$, possibly a self-comparison, such that every
section agreeing under it extends to $Z$. If no comparison is
prescribed every section extends.
\end{proposition}

\begin{proof}\leavevmode\phantomsection\label{VI:proof:n:prop:restrict}
Injectivity follows directly from \eqref{VI:n:eq:nonp}.
The divisor of a nonzero section vanishing on $C$ would
dominate a small positive multiple of $D$.

Use Lemma~\ref{VI:n:lem:trivial} and resolve both ends on a common
smooth compact K\"ahler space $R$, writing
\[
 Z\xleftarrow{u}R\xrightarrow{v}Z^+\xrightarrow{f}V,\qquad
 q=fv,\qquad K_R+F=u^*P=v^*(K_{Z^+}+B^+)\qsim q^*L .
\]
Here $L$ is a rational line on $V$. Fix the line identification
on the contraction and pull it back in a cleared degree.
Let $U$ be the unit union of $F$, and $E=U-\floor F$.
By Lemma~\ref{VI:n:lem:floor} the maps $U\to C$ and $U\to C^+$
are surjective with connected fibers. The divisor $E$ is
effective exceptional for both projections. We have
$q_*\OO_R(E)=\OO_V$ by normality and the connected fibers
of $f$.

\emph{The extension obstruction.}
We claim
\begin{equation}\label{VI:n:eq:tfree}
                    R^1q_*\OO_R(E-U)
                     \quad\hbox{is torsion-free}.
\end{equation}
Here are the details of the cyclic cover argument as used
in \cite[Lemma~7.1]{n-OAIBL}. For the restriction criterion
on strata of dimension at most three see also
\cite[Proposition~7.3]{n-OAIBL}. Put
$G=\OO_R(E-U)\otimes\omega_R^{-1}$, in additive notation
$G=E-U-K_R$. Since $E-U=-\floor F$ we have
$G\qsim\{F\}-q^*L$, with the fractional part taken also for
negative coefficients. On a small connected base neighborhood
choose $b\geq2$ divisible enough to realize the isomorphism
and trivialize $bL$. Then $bG$ has a section with divisor
$b\{F\}$. Take its normalized cyclic root cover and
resolve, writing $\pi:R'\to R$ locally over this neighborhood.
The sheaf $\OO_R(K_R+G)$ is a direct summand of
$\pi_*\omega_{R'}$. Indeed the eigensheaves of functions on
the normalization are
\[
               \OO_R(-iG+\floor{i\{F\}}),\qquad 0\leq i<b,
\]
by integral closure at the divisors and normality. Indeed if
the local root satisfies $y^b=t^c$ up to a unit, a coefficient
of $y^i$ may have a pole of order at most $\lfloor ic/b\rfloor$.
The term $i=1$ is $\OO_R(-G)$, since $0\leq c<b$.
The normalization has quotient
singularities since the branch equation is a monomial in
SNC coordinates. Locally each normalized branch is the
quotient of a polydisc, obtained by taking $b$-th roots of
the coordinates, by a subgroup of the diagonal finite group.
It has rational singularities, so the resolved canonical
direct image agrees with its canonical sheaf. Finite duality
gives the asserted summand.

The resolution is K\"ahler over a smaller neighborhood since
the cover is finite and the resolution projective over a
K\"ahler space, using relatively compact preimages over
the smaller base. The inverse image in $R$ of a connected
base neighborhood is connected since $q$ is proper with
connected fibers. It is smooth, hence irreducible. Every
component of the normalized cover dominates it, as one sees
already on the dense unbranched open or from the monic
equation before normalization. Thus every resolved component
surjects onto the neighborhood. Takegoshi's torsion-freeness theorem
\cite[Theorem, part~II, pp.~390--391]{Takegoshi}, in the
form stated by Fujino \cite[Theorem~21.1]{n-FujA}, applies to $q\pi$ on each component.
Leray injects $R^1q_*\pi_*\omega_{R'}$ into
$R^1(q\pi)_*\omega_{R'}$. Taking the summand proves
\eqref{VI:n:eq:tfree}.

Consequently the cokernel of
\[
               \OO_V\longrightarrow q_*\OO_U(E)
\]
is torsion-free by the ideal sequence. The map is injective
since $U$ dominates $V$ and no component of $U$ occurs in
$E$. In fact $C^+$ supports a relatively ample divisor and
the Mori fibers have positive dimension. Given a section
on $C$, pull it to $U$ and multiply by the section of $E$.
Use the identification with $q^*(mL)$ on $R$. If before
multiplying it takes one constant value in the fiber of
$mL$ on a general fiber of $U\to V$, the resulting section
extends. Indeed tensor the displayed injection and its
cokernel by $\OO_V(mL)$. Shrink temporarily to a dense open
where the direct images commute with base change and the
cokernel is locally free. This is possible by properness
and generic base change, using also generic smoothness on the
SNC strata. On each such fiber the prescribed value is a scalar
multiple of the image of the section of $E$. The cokernel
section is zero there, and so is zero everywhere by torsion
freeness. The local lifts are unique by injectivity, hence
give a global section of $mL$ on $V$. Pull back and cancel
the factor of $E$ on $U$,
which is permitted by the same injection as in
Lemma~\ref{VI:n:lem:floor}. Normality descends the resulting
section on $R$ to $Z$ and its restriction is the prescribed
one since $U\to C$ is surjective and $C$ is reduced.

\emph{The general Mori fiber.}
Its underlying space $F_0$ is irreducible. A resolution of
$Z^+$ has connected general fiber over $V$ by Stein
factorization, and that fiber is smooth and surjects onto
$F_0$. If $\dim F_0\geq2$, the support of the ample divisor
on $F_0$ is connected. Otherwise split a Cartier multiple
into two nonzero parts with disjoint supports. These are
Cartier by locality. Cut to an integral projective surface
by general hyperplanes, preserving both nonempty parts.
On its resolution their pullbacks are orthogonal, and
each has positive square since its square equals its
intersection with the pullback of the ample sum. This
contradicts the surface Hodge index theorem. Thus the
general fiber of $U\to V$ is connected by
Lemma~\ref{VI:n:lem:floor}, and a holomorphic function on this
compact reduced fiber is constant.

In relative dimension one take a smooth general fiber avoiding
the singular locus and all intersections and ramification of
the horizontal markings. The degree formula
\[
                 2g(F_0)-2+\deg(B^+|_{F_0})=0
\]
and the presence of a unit point give $F_0\simeq\PP^1$
with one or two unit points. One point again gives connectedness.
Two points exhaust the boundary on that fiber. Over a dense
open the two points therefore supply the only equality that
has to be imposed.

\emph{The two residues.}
If there are two horizontal unit primes they are bimeromorphic
to $V$, giving a comparison of them by their main fiber
product. For a single prime, the normalization has Stein
space of degree two over $V$. On the finite unramified
locus exchange the sheets. On a local holomorphic function
$h$ this exchange acts by $\operatorname{Tr}(h)-h$.
The trace is locally bounded by finiteness and extends by
normality of $V$. Thus this formula extends the involution
of the finite algebra, giving a bimeromorphic self-comparison
of the prime. In either case this is an analytic graph
with projective projections, by the fiber
product construction and finiteness. Both primes survive from
the original model, as the program extracts none. Transfer the
graph to the corresponding components of $C$ using strict
transforms and a common resolution.

Order the two points over a small smooth base open, using
a local \'etale cover if needed. The line of either section
has degree one on each smooth rational fiber. Its direct
image is locally free of rank two by base change and its
evaluation gives the local projective bundle description.
In a coordinate $z$ placing the two sections at zero and
infinity, the pullback of a frame of $mL$ is of the
form
\[
          a(w)\,(\dd z/z)^{\otimes m}\otimes\xi^{\otimes m}
\]
for a base volume frame $\xi$. Indeed this expression without
$a$ generates the relative log line and the ratio is constant
on the compact fiber. The two residues agree in even degree.
Both actual restricted lines on the resolved comparison are
pulled back from $mL$, and their embeddings as meromorphic
forms agree on the ordinary open by this computation. Thus
they agree everywhere, as in the residue comparison of
\cite[\S3]{n-Kol}. Equality of the prescribed sections under
this comparison gives precisely the equality of the two
values needed above.

Finally the comparison preserves the K\"ahler class modulo
line classes. On a smooth resolved branch graph let $a,b$
be the maps to $R$ along the two marked points. The resolution
$R\to Z^+$ is an isomorphism along a general entire ruled
fiber, since its exceptional images have codimension at least
two. A holomorphic two-form on $R$ is pulled back from the
ruling base over that open. The terms with a vertical
differential vanish since $\PP^1$ has no holomorphic
one-form, and the rest have constant coefficients along
the fibers. Hence $a^*-b^*$ kills $H^{2,0}$ and $H^{0,2}$.
This rational Hodge map in degree two has image of type
$(1,1)$, so its real image lies in $\NS_\RR$ by the Lefschetz
$(1,1)$ theorem. Apply this to $u^*c_Z$. This verifies
the second comparison condition as well.
\end{proof}

\section{The scalar of a top form}\label{VI:n:sec:scalar}
\currentsection{The scalar of a top form}

This section supplies the finiteness needed for gluing.
We adapt the argument of
\cite[Proposition~4.7 and Lemmas~4.8--4.10]{k-OAILog} to a single
top form, using Lemma~\ref{VI:n:lem:terminal} and the ordinary
pluricanonical map. This avoids finite generation of the
canonical ring. The class condition in the next proposition
is important on nonprojective tori. First we show that a power
of the map acts trivially on a pluricanonical image. This
reduces the problem to a general fiber of Kodaira dimension
zero. After a finite cover we compute the scalar on each
factor, using integrality in degrees two and one on the
symplectic and torus factors respectively.

\begin{proposition}[Finiteness of the scalar of a top form]\leavevmode\label{VI:n:prop:scalar}
Assume $\RRR_{d-1}$. Let $U$ be smooth compact
K\"ahler of dimension $h<d$, let $g:U\dashrightarrow U$ be
bimeromorphic and suppose the two pullbacks of a K\"ahler
class to a resolved graph differ by a class in $\NS_\RR$.
If a nonzero holomorphic top form satisfies
$g^*\alpha=\lambda\alpha$, then $\lambda$ is a root of unity.
\end{proposition}

\subsection{Reduction to Kodaira dimension zero}\label{VI:sub:reduction-kodaira-dimension-zero}

Take a pluricanonical map of maximal image dimension. We may
take its general fibers connected. Indeed on a smooth resolution
$U'$ of the map, the Stein base $Y_1$ is finite over the
projective image, hence projective. With $f_1:U'\to Y_1$,
in the chosen degree $m$ we have
$mK_{U'}\sim f_1^*A+E$ for $A$ ample and $E\geq0$.
All these complete systems are unchanged on passing to
the smooth modification. A large multiple contains the
system of a very ample multiple of $A$ multiplied by a
fixed section. The full map is constant along connected
general fibers of $f_1$ by maximality of the dimension, and
the subsystem separates general such fibers. Thus after
increasing $m$, the complete image $Y$ has the required
property. Resolve once more, writing
\[
       \pi:U'\to U,\qquad f:U'\to Y\subset\PP^N .
\]
For a very general smooth fiber $F$, $\kappa(F,K_F)=0$.
Dividing $\pi^*\alpha$ by a local base volume gives a nonzero
section of $K_F$. Suppose that $h^0(F,jK_F)>1$ for some
$j>0$. Choose the point outside the exceptional sets for
base change for all these countably many $j$. By generation
of the coherent sheaf $f_*\OO_{U'}(jK_{U'})$ after a large
twist $k$ on the projective base, two sections in degree
$jK_{U'}+kf^*\OO_Y(1)$ have nonconstant ratio on a general
fiber. Multiply both by the $k$-th power of the fixed section
of $mK_{U'}-f^*\OO_Y(1)$. In this same degree $j+km$ we
also have the pullbacks of degree $k$ hyperplanes with this
fixed factor and $(\pi^*\alpha)^j$. The resulting ratios
recover $Y$ and vary along its fibers, contradicting maximality.
In particular $h^0(F,K_F)=1$. This Hodge number is locally
constant on the smooth locus
of the family.

The map $g$ acts by a projective linear transformation $h_0$
on $Y$. We show that $h_0$ has finite order. The integral
$\int_U|s|^{2/m}$ on the pluricanonical space is continuous,
strictly positive off zero and invariant by change of variables.
Comparison on a unit sphere shows that all integral powers
of the linear action are bounded. Hence it is diagonalizable
with eigenvalues of modulus one. Similarly $|\lambda|=1$.
The finite measure
\[
              \nu=f_*(\ii^{h^2}\pi^*\alpha
                                      \wedge\overline{\pi^*\alpha})
\]
is $h_0$-invariant. On a dense smooth Zariski open $Y^\circ$
its density in a holomorphic volume frame $\xi$ is smooth
positive and given by the squared Hodge norm of the relative
form $\pi^*\alpha/\xi$.

Suppose $h_0$ has infinite order. The identity component of the algebraic
closure of the group generated by $h_0$ contains a one-parameter group
$\CC^*$ acting nontrivially on $Y$, since the closure of
a diagonal group has torus identity component. The open
$Y^*=\bigcup_{j\in\ZZ}h_0^jY^\circ$ is invariant under this
torus. Its algebraic complement is invariant under the
cyclic group and hence its algebraic closure. The measure has
a smooth positive density throughout $Y^*$ by invariance.

We explain why the logarithm of this density, in a holomorphic
volume frame, is harmonic on each orbit in $Y^*$. Over a
simply connected open of $Y^\circ$, take the smallest real
flat Hodge subvariation of the middle cohomology of the
fibers containing the top line and its conjugate. It exists
by finite intersections. In flat coordinates invariance
under the Hodge projections and containment of the top
line are real analytic identities. They continue on the
universal cover, so this construction commutes with restriction.
It lies in the kernel of cup product with the restriction of
a total K\"ahler class. Indeed that kernel is flat, is stable
under the Hodge projections and contains the top line by
type. On this primitive part the polarization is the signed
middle cup product. Its restriction to our subvariation is
nondegenerate by positivity of the Hodge metric and does
not involve the choice of K\"ahler class.

The associated horizontal period metric agrees on the
overlaps of the translates by $h_0$. Indeed over a smaller
dense open of each overlap one may resolve the graph of
the corresponding power of $g$ in a smooth family. Both
pullbacks embed the middle cohomologies in the same family
and identify the top lines. The smallest subvariation on
that family lies in both images. Taking inverse images
shows that it is the image of the smallest subvariation on
each side. The polarizations agree by the projection formula.
Continuity proves agreement on the full overlap. Thus we
have a metric on $Y^*$, possibly degenerate, locally given
by horizontal period maps. In relative dimension zero this
metric is identically zero.

On pulling back by $\CC\to\CC^*$ and the orbit map, this
metric vanishes. In fact where it is positive the curvature
is at most a negative constant. Use the horizontal bound of
\cite[Theorem~9.1]{n-GS} and the subbundle curvature inequality
for the tangent line of the immersed disk. The polarized
Hodge numbers are the same in all the translated charts,
so the bound is uniform. For the coefficient $\chi(z)$
on a disk of radius $R$ this gives
$\partial_z\partial_{\bar z}\log\chi\geq c\chi/2$ with $c>0$.
At a positive maximum of its ratio to
$4R^2/(c(R^2-|z|^2)^2)$ the maximum principle bounds the
ratio by one. Zeros cause no obstruction to the comparison.
Let $R$ tend to infinity at any center. The local periods are
therefore constant along the orbit. The relative top form is
there a holomorphic multiple of a flat generator. Its squared
norm has harmonic logarithm, proving the assertion for
$\nu$ also in translated charts.

Choose two nonzero projective coordinates with different
weights at a general point, and denote the weight difference
by $b\ne0$. On a small transverse slice $Q$ where the ratio
of these coordinates is one, the action map
\[
                    \CC^*\times Q\longrightarrow Y^*
\]
is locally biholomorphic, of multiplicity at most $|b|$
because the ratio becomes $z^b$. Write the pulled-back
density as $\rho(z,t)$ in the frame $(\dd z/z)\wedge\dd t$.
The circular mean of $\log\rho$ at radius $\exp u$ is
$A(t)u+B(t)$ by harmonicity. Jensen's inequality bounds
the integral in $z$ below by a positive constant times
$\int_\RR\exp(A(t)u+B(t))\,\dd u=\infty$. Tonelli's
theorem contradicts the finite mass and bounded multiplicity.
Thus $h_0$ has finite order.

After a power the map $g$ acts fiberwise over $Y$ and on
a very general $F$ scales the top form by that power of
$\lambda$. For a point fiber the scalar is one. Otherwise
the class $\beta_F=(\pi|_F)^*\omega_U$ of the given K\"ahler
form is represented by a smooth semipositive form strictly
positive on a dense open. The congruence modulo $\NS_\RR$
passes to the graph on $F$, by resolving the comparison and
restricting over a very general point of $Y$.

\subsection{The terminal model and its factors}\label{VI:sub:terminal-model-factors}

By Lemma~\ref{VI:n:lem:terminal} take the terminal model $Y_0$ of
$F$ with torsion canonical class. On the smooth locus the
transformed form is holomorphic by passage to a common
resolution. Its reflexive power, in a trivialization of a
Cartier multiple, extends by normality as a holomorphic
function and hence is a nonzero constant. Thus the form
trivializes the canonical sheaf on the smooth locus and,
by reflexivity, on $Y_0$. On a resolution of the self-map
the two pullbacks of the form have the same divisor.
Terminality says that its support consists exactly of the
exceptional primes for either projection. Thus the map is
an isomorphism in codimension one.

By the decomposition theorem \cite[Definition~1.1 and Theorem~A]{n-BGL} take a
connected finite quasi-\'etale cover
\[
         P_0=T\times\prod_i H_i\times C\longrightarrow Y_0 ,
\]
with $T$ a torus, $H_i$ irreducible holomorphic symplectic
factors of dimension $2a_i$, and $C$ the product of the
irreducible Calabi--Yau factors of dimension at least three.
We group elliptic factors with the torus and symplectic
surfaces with the $H_i$. A power of the self-map lifts.
Indeed over the regular locus the cover is \'etale by purity,
and the small map acts on the fundamental group up to inner
automorphism since deleting codimension two there does
not affect it. This fundamental group is finitely generated
by triangulation of the compact analytic pair. It has only
finitely many subgroups of a given finite index. A power
preserves the conjugacy class of the covering subgroup.
The lift on the ordinary open extends bimeromorphically by
taking the corresponding component of the finite preimage
of the compact graph. Passing to powers does not affect
the desired conclusion.

Here a further power separates the factors. Compute forms
on resolutions by \cite[Corollary~1.8]{k-KS}. All one-forms
come from $T$, so the torus coordinate depends only on $T$.
Modulo the ideal of positive-degree torus forms the two-forms
have basis the symplectic forms $\sigma_i$. The highest
nonzero power of a linear combination has exponent
$\sum_{z_i\ne0}a_i$ for coefficients $z_i$. The locus where
the power of exponent $\sum a_i$ vanishes is the union of
coordinate hyperplanes. A linear automorphism preserving the
union permutes its irreducible components, and therefore also
their intersections giving the coordinate lines. For one
factor the line is automatic. Preservation of the graded
algebra matches the nilpotence exponents.
No torus two-form can be added to the image of a $\sigma_i$,
since its wedge with the top power of the corresponding
symplectic form would be nonzero. Remove the permutation by
taking a power. The kernels of the $\sigma_i$ show that the
$i$-th symplectic coordinate depends only on that factor.

If $C$ has positive dimension $c$, it has no form of degree
$c-1$ by the form algebras of its factors. Thus the pullback
of its volume has zero component with one differential from
outside $C$ and $c-1$ inside. The derivative in the $C$
directions is invertible generically by the preceding block
decomposition of the other coordinates. Its cofactors force
the outside derivatives of the $C$ coordinate to vanish.
These statements on a dense open give bimeromorphic maps
of the factors by restriction and proper projection of the
graphs. The product map has degree one. The scalar for $C$
is a root of unity. In fact its smooth compact K\"ahler
resolution has $H^{2,0}=0$ and so is projective by rational
approximation and Kodaira's theorem. Apply finiteness of the
projective pluricanonical representation to this smooth
model \cite[Proposition~3.5 and Theorem~3.9]{n-FG}.
Use the zero boundary and degree one. A bimeromorphic
self-map here is birational by projectivity and preserves
the holomorphic top forms by smooth birational invariance.
This is precisely the enlarged group used there.

We record precisely the positivity inherited by each other
factor. The class congruence persists on taking powers. On a
resolution of the successive graphs the differences add
by telescoping, and pullback preserves real line classes.
We shall need a little more, since the restricted positive
form on a fiber need no longer be a K\"ahler form.

Let $P_1$ be the product of smooth compact K\"ahler
resolutions projective over their respective factors, keeping the torus unchanged.
Take a smooth model $R$ of the cover with a modification
$v:R\to P_1$ and a generically finite map $b:R\to F$.
Then
\[
         \beta=b^*\beta_F,\qquad [\beta]=v^*c_1'+[E_v],
                      \qquad c_1'=v_*[\beta]
\]
with $E_v$ a real exceptional divisor, by the degree-two
modification formula. The form is semipositive and strictly
positive on a dense open. The congruence on $F$ pulls to
the resolved graph on this cover. It therefore holds for
$c_1'$ on the product of smooth factor graphs. Indeed the
exceptional differences are line classes and a common
smooth refinement can be removed by pushforward, which
sends real line classes to real line classes by the
Lefschetz $(1,1)$ theorem. Restrict to a general factor
slice, keeping the other graph coordinates fixed in the
isomorphism locus. The two remaining slices may be based at
different points, but the class on a factor is independent
of these points by K\"unneth. This proves the factor
congruence. For the positivity assertion take general fixed
coordinates in $P_1$. Every exceptional center is then missed
or cut in codimension at least two by the fiber dimension
formula. The slice also meets the open where $v$ is an
isomorphism and $\beta$ is positive. On resolving the strict
transform, the restriction of $E_v$ is thus exceptional over
the slice and the pulled-back form is positive on an open.
These two conclusions will be used separately.

\subsection{The symplectic scalar}\label{VI:sub:symplectic-scalar}

For a symplectic factor use Lemma~\ref{VI:n:lem:terminal} starting
on its resolution. It has Kodaira dimension zero by canonical
singularities and trivial canonical line. Denote this further
terminal model by $Y_s$, of dimension $2a$. Its two-form
$\sigma$ is unique up to scalar, and $\sigma^a$ trivializes
the canonical line as above. Indeed holomorphic forms on
smooth resolutions are bimeromorphic invariants and agree
with reflexive forms on these klt models. The extension of
$\sigma$ to a K\"ahler resolution is closed, and on the
regular locus $\sigma^a$ has no zeros. There are no
one-forms on the resolution, hence $H^1(Y_s,\OO_{Y_s})=0$
by Hodge symmetry and rational singularities. This gives
primitivity in the sense of Bakker and Lehn
\cite[Definition~3.1]{n-BL}. We use their results on the pure
Hodge structure in degree two and the Beauville--Bogomolov
form $Q$, rational up to scale
\cite[Definition~5.2, Lemmas~2.1, 5.3 and 5.7 and Corollary~3.5]{n-BL}.
The real symplectic plane is positive and the form on the
real $(1,1)$ space has signature $(1,*)$. In the projective
case see also Schwald \cite[Definition~1(3) and Theorem~2(2)]{Schwald},
who uses the term \emph{irreducible} for this hypothesis.

On a smooth resolution $p:R_s\to Y_s$ projective over $Y_s$, combining
\eqref{VI:n:eq:coh} with extension of two-forms gives
\begin{equation}\label{VI:n:eq:H2}
 H^2(R_s,\QQ)=p^*H^2(Y_s,\QQ)\oplus
                       \bigoplus_{E\ {\rm exceptional}}\QQ[E].
\end{equation}
Indeed $p^*$ is injective and respects the pure Hodge
structures. Its image contains the $(2,0)$ and $(0,2)$
spaces by the form identification after
\cite[Definition~2.2]{n-BL}. It contains the pullbacks of
Bott--Chern classes by naturality. Thus the indicated rational
spaces span over $\RR$. No exceptional combination can come
from $Y_s$ unless it vanishes, by testing on contracted curves
and applying negativity in both signs.

We explain the use of this splitting on graphs. For a smooth
K\"ahler modification $w:R'\to R_s$, let $D_p$ be the rational
exceptional span for $p$, and similarly for the other maps.
Then
\[
 D_{pw}= w^*D_p\oplus D_w,\qquad
 x-w^*w_*x\in D_w\quad (x\in H^2(R',\QQ)).
\]
The first identity follows by taking strict transforms and
the second by the smooth modification formula. Moreover
$w_*$ is integral by Poincar\'e duality and $w_*w^*=1$.
Thus the splitting passes up and down between resolutions,
and the image of integral cohomology in the quotient by the
exceptional span is unchanged. This image is a full lattice,
since the span is rational and the kernel on the torsion-free
lattice is saturated. Comparison on a common smooth K\"ahler
refinement therefore gives the same lattice in $H^2(Y_s,\QQ)$
on any smooth K\"ahler resolution. In particular we need no
simultaneous projectivity of the two graph projections.

As above the two lists of exceptional primes agree on a
resolved self-map graph by terminality and the volume form.
Thus \eqref{VI:n:eq:H2} gives a rational Hodge automorphism $A$
preserving this lattice. Write $\sigma\mapsto z\sigma$.
Then $|z|=1$ by integration of the volume. The map $A$
preserves $Q$. Indeed on $(1,1)$ the pairing is a positive
constant times integration against
$W=(\sigma\overline\sigma)^{a-1}$, with the positive sign
convention. Its two pullbacks coincide. When comparing a
product of two classes under the two projections, change
one factor at a time. The difference is exceptional for
both projections, so the integral with the remaining
pulled-back factors is zero by projection formula.
On the orthogonal symplectic plane preservation follows
from $|z|=1$.

Take a resolution $p$ projective over $Y_s$ carrying the
positive form from the factor slice, denoted $\beta_s$.
For this, resolve $Y_s$ and then dominate the graph of the
meromorphic map to the resolved slice by a projective
modification of this resolution, as in
\cite[proof of Lemma~4.6(1)]{n-FujD}. By \eqref{VI:n:eq:coh}
we may write
\[
                   p^*c=[\beta_s]+[E]
\]
for an exceptional real divisor $E$. On the graph, use a
further common resolution to compare the two pulled-back
identities. The difference of the two classes of $\beta_s$
is a real combination of line classes by the slice congruence
and the exceptional errors there. The same holds after
adding the terms from $E$. Projecting by \eqref{VI:n:eq:H2}
takes each rational $(1,1)$ class to a rational $(1,1)$
class, since the splitting is one of Hodge structures.
Consequently $Ac-c\in D_\RR$ for the $A$-invariant space
$D_\QQ=H^2(Y_s,\QQ)\cap H^{1,1}(Y_s,\CC)$.
Since $-E$ is relatively nef, negativity gives $E\geq0$.
Projection formula then gives
\[
             Q(c,c)=C_a\left(
               \int_{R_s}\beta_s^2 p^*W+
               \int_{E}\beta_s p^*W\right)>0,\qquad C_a>0.
\]
The first integral is positive on a common open and both
integrands have nonnegative sign.

If $D_\RR$ is negative definite, project $c$ orthogonally
to $D_\RR^\perp$. The result is fixed and has positive
square. Together with the symplectic plane this accounts
for all positive directions in that complement. If $D_\RR$
contains a positive vector, its orthogonal complement already
has only the symplectic plane as positive directions. In
both cases $A$ on $H^2/D$ has all eigenvalues of modulus one.
In the remaining case the radical of $D_\RR$ is a rational
isotropic line $\ell$. The action on $\ell$ is $\pm1$ by
the lattice. On $\ell^\perp/\ell$ the symplectic plane has
negative definite orthogonal complement and the last quotient
is dual to $\ell$. The same eigenvalue conclusion follows.
Write $\Lambda$ for the invariant lattice above. The image
of the symplectic line in the complexification of
$H^2(Y_s,\QQ)/D_\QQ$ is nonzero by type. On this quotient
the lattice is $\Lambda/(\Lambda\cap D_\QQ)$. Thus $z$ is an
algebraic integer and all of its conjugates occur among the
unit-modulus eigenvalues. Kronecker's theorem makes $z$ a
root of unity. The scalar on the volume of this factor is
$z^a$.

\subsection{The torus scalar}\label{VI:sub:torus-scalar}

A bimeromorphic self-map of $T$ pulls invariant one-forms
back to invariant forms, by extension across its indeterminacy
set. Thus on its domain it has constant derivative in flat
coordinates. Every period can be represented by a loop in
that domain by general position. The derivative therefore
preserves the period lattice, and the inverse gives equality.
Integrating and fixing one value gives the affine automorphism.
The class on the torus slice is represented by a positive definite
invariant Hermitian form, by pushing forward the semipositive
form on the resolved slice and averaging by translations.
Strict positivity on an open gives positivity in every nonzero
invariant direction after averaging. Write $c$ for this class,
$V=H^1(T,\QQ)$ and $A$ for the integral Hodge action on $V$.
Then
\[
                   (\wedge^2 A)c-c\in\NS(T)_\RR .
\]
For each eigenvalue $\theta$ let $V_\theta$ be its generalized
eigenspace, $d_\theta=\dim V_\theta$ and
$p_\theta=\dim(V_\theta\cap H^{1,0})$. Conjugation gives
$p_\theta+p_{\bar\theta}=d_\theta$.

For $|\theta|\ne1$ project the displayed congruence onto
$V_\theta\wedge V_{\bar\theta}$, using $\wedge^2 V_\theta$
when $\theta$ is real. This projection preserves
$\NS(T)_{\overline\QQ}$. Indeed the two slot projectors
are polynomials in $A$ with algebraic coefficients, and
alternating after applying integral powers of $A$ to the
two slots gives rational Hodge maps. In particular, the
projection separates the desired pair even if a different
pair has the same product of eigenvalues. On this block
$\wedge^2 A$ has just the generalized eigenvalue $|\theta|^2$,
so $\wedge^2 A-1$ has a polynomial inverse there, by the
finite geometric series in its nilpotent part. Hence the
indicated block of $c$ lies in
$\NS(T)_\CC$. It is a perfect tensor, pairing opposite
Hodge types. This follows from the positive definite principal
Hermitian blocks in a basis of $H^{1,0}$ adapted to the
generalized eigenspaces.

This intersection of vector spaces is defined over
$\overline\QQ$. It thus contains a perfect tensor defined
over $\overline\QQ$, since nondegeneracy is an open
determinant condition. Applying any Galois automorphism
$\gamma$, the tensor remains in $\NS(T)_{\overline\QQ}$
and is still perfect, now on the conjugated blocks. Its
type is still $(1,1)$, so
\[
            p_{\gamma(\theta)}+p_{\gamma(\bar\theta)}
                           =d_\theta\qquad(|\theta|\ne1).
\]
For real $\theta$ the perfect alternating tensor on the
single transformed block gives $2p_{\gamma(\theta)}=d_\theta$.
For nonreal $\theta$ the two transformed blocks need not
be complex conjugates. The equality follows from their
perfect pairing of opposite types.
For the determinant $z=\prod_\theta\theta^{p_\theta}$ on
$H^{1,0}$, reindex the logarithm of $|\delta z|$ by
$\theta\mapsto\delta(\theta)$ and average the resulting sum
with its reindexing by complex conjugation. The dimension
identity applies with $\gamma=\delta^{-1}$ to all terms of
nonzero weight. Thus for every Galois automorphism $\delta$
\[
 \log|\delta z|
  =\tfrac12\sum_\theta
        (p_{\delta^{-1}(\theta)}+p_{\delta^{-1}(\bar\theta)})
                                                   \log|\theta|
  =\tfrac12\log|\det A|=0 .
\]
The determinant $z$ is an algebraic integer, hence a root of
unity. This completes the factor calculations. Their product
is a positive power of the original $\lambda$, proving
Proposition~\ref{VI:n:prop:scalar}.

\section{Construction of the boundary section}\label{VI:n:sec:boundary}
\currentsection{Construction of the boundary section}

For a stratum $Z$ and a sufficiently divisible even degree $m$
write
\begin{equation}\label{VI:n:eq:Em}
 I_m(Z)=\left\{ s\in H^0(Z,mJ_Z):
                    \int_{Z_{\sreg}}|s|^{2/m}<\infty\right\},
\end{equation}
using \eqref{VI:n:eq:res} to regard $s$ as a meromorphic
pluricanonical form. For a point we use the usual absolute value.
The integral is unchanged on passing to a smooth proper
bimeromorphic model by change of variables. On a dlt resolution
one checks integrability by writing the form locally as
\[
                  h(x)\frac{(\dd x_1\wedge\cdots\wedge
                         \dd x_l)^{\otimes m}}{\prod x_i^{m b_i}} .
\]
The $b_i$ are the crepant coefficients, including any negative
ones. With $k_i=\ord_{x_i=0}h$, radial integration at a
general point gives the strict inequality $k_i/m-b_i>-1$.
These inequalities are also sufficient, by factoring out
the monomials and applying Fubini. Only factors of coefficient
one require vanishing. On a dlt resolution these are the
strict transforms of the floor, so by normality and the
reduced structure $I_m(Z)$ is the kernel of restriction to
$C_Z$. This includes the case of empty floor. The statement is
invariant under every comparison, since we use the actual
meromorphic identifications.

\begin{lemma}[Integrability or extension]\leavevmode\label{VI:n:lem:decision}
One of the following holds on each stratum.
\begin{enumerate}
\item $I_m(Z)\ne0$ for some divisible $m$.
\item $C_Z\ne\varnothing$ and \eqref{VI:n:eq:nonp} holds, so
Proposition~\ref{VI:n:prop:restrict} applies.
\end{enumerate}
They exclude one another.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:n:lem:decision}
If $C_Z$ is empty use $\RRR_{d-1}$ on the klt pair with
nef adjoint, or use the constants on a point. Otherwise, if
$J_Z-tD_Z$ is \psef\ for some $t>0$, it is so for every
smaller positive $t$ by convexity. Choose $t$ rational and
small enough that $B_Z-tD_Z$ is effective. All unit
coefficients decrease strictly on a dlt resolution and all
others can only decrease, so this pair is klt.
Apply $\RRR_{d-1}$ and multiply its nonzero section by the
defining section of
a multiple of $tD_Z$. This gives (i). Conversely a nonzero
integrable section vanishes on $C_Z$, ruling out (ii) by
the divisor argument of Proposition~\ref{VI:n:prop:restrict}.
\end{proof}

Compare \cite[Proposition~4.6]{k-OAILog}, which treats the
whole space of sections for a vertical boundary. Here it
suffices to consider integrable forms and a finitely generated
group. This allows a bound on the orders of eigenvalues
using the field generated by finitely many matrices.

\begin{lemma}[Finite image of the action on integrable forms]\leavevmode\label{VI:n:lem:finiteaction}
Any finitely generated group of self-comparisons of $Z$
has finite image on the vector space $I_m(Z)$.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:n:lem:finiteaction}
Change of variables preserves the integral in \eqref{VI:n:eq:Em}.
It is continuous, by domination on bounded sets by a constant
times the sum of the densities of an integrable basis.
It is positive away from zero. Comparing on a unit sphere
shows that the action and inverses are uniformly bounded.
In particular each operator is diagonalizable with eigenvalues
of modulus one.

We may suppose $\dim Z>0$ and $I_m(Z)\ne0$, the other
cases being immediate. Let $s$ be a nonzero eigenform,
writing $g^*s=\lambda s$ for the bimeromorphic map or its
inverse. Take the full cyclic cover of $m$-th roots of
$s$ on a smooth resolution projective over $Z$. In a local
volume frame $\eta$ write $s=f\eta^m$. Where $f$ is
invertible the equation is $r^m=f$. Across the divisor
choose $a$ holomorphic with $a^mf$ holomorphic and normalize
$(ar)^m=a^mf$, regarding $ar$ as the new coordinate. The
normal finite extensions agree by uniqueness of normalization.
Resolve equivariantly for the finite deck action
as in \sect{VI:n:sec:compare}. On the resulting compact K\"ahler
manifold, possibly disconnected, the tautological top form
$\alpha$ is holomorphic by the integral criterion
\[
                  \int|\alpha|^2=m\int|s|^{2/m}<\infty .
\]
Indeed the tautological form is meromorphic and an integral
pole along a prime would make this integral infinite. Choose
$\mu$ with $\mu^m=\lambda$. On the ordinary locus send a
root to the root at the image whose pullback is $\mu$ times
the first. To extend this rule, work over a resolved graph
of $g$, with two pulled-back finite covers. In the volume
frames the rule is linear in the root coordinate, with
meromorphic coefficient given by $\mu$ divided by the
Jacobian factor. Hence its graph closes as a union of the
dominating components cut out by the cleared equation. The
inverse rule uses $\mu^{-1}$. This gives a bimeromorphic
lift with multiplier $\mu$, which can permute the connected
components. Take a power fixing one of them.

The map $q$ to $Z$ is projective, being a composite of
resolutions by blowups and a finite map. Choose a relatively
ample line with curvature positive on $\ker\dd q$. Such a
metric is obtained from relative
embeddings by patching weights with a partition of unity
from the base. Adding a sufficiently large multiple of the
pullback of $c_Z$ gives a K\"ahler class by compactness.
The comparison modulo $\NS_\RR$ follows. Indeed
it holds on a common refinement for the pulled-back $c_Z$
by the comparison, and all other changes are line classes.
Proposition~\ref{VI:n:prop:scalar} applies since $\dim Z<d$.
Thus $\mu$, and hence $\lambda$, is a root of unity.

Every element of the image now has finite order. For
completeness, take the finitely generated field $K$ over
$\QQ$ generated by the entries of the generating matrices
and their inverses. If $b$ is its degree over a purely
transcendental subfield $\QQ(t_1,\ldots,t_l)$ for a
transcendence basis, and $N=\dim I_m(Z)$, any eigenvalue
has degree at most $bN$ over this subfield. A root of
unity has the same degree there as over $\QQ$. Only
finitely many orders are possible. The bounded image
has compact closure in $\GL_N(\CC)$, since the inverses
are bounded as well. The characteristic polynomials on this
closure still belong to a finite set. Near the identity the
polynomial must therefore be $(t-1)^N$. A unipotent matrix
with bounded powers is the identity, so this compact group
is discrete and hence finite.
\end{proof}

\begin{proof}[Proof of Boundary assertion~\ref{VI:n:goal}]\leavevmode\phantomsection\label{VI:proof:n:goal}
We use the construction of compatible tuples in
\cite[Proposition~4.11]{k-OAILog}. One tuple with a nonzero
component suffices here. There are finitely many strata.
Prepare a finite collection
of required comparisons in decreasing order of dimension.
Include for each stratum of type (ii) in
Lemma~\ref{VI:n:lem:decision} its possible comparison from
Proposition~\ref{VI:n:prop:restrict}. For every required comparison
include the finite lower list in Lemma~\ref{VI:n:lem:transport},
in both orientations. This procedure is finite since new
lists always have strictly smaller dimension. Invariance under
these maps will give invariance along every path made from
them. We need no finiteness assertion for all bimeromorphic
maps of a stratum.

Let $l$ be the largest dimension of a stratum of type (i).
There is at least one, since a minimal stratum has empty
floor. Choose one such $Z$ of dimension $l$ and a nonzero
$s\in I_m(Z)$, taking powers so all divisibility requirements
hold throughout the finite collection. Set all sections
below dimension $l$ equal to zero.

On the finite graph of strata of dimension $l$ connected to
$Z$ by the required comparisons, loops based at $Z$ act
through a finitely generated group. One sees this by choosing
a spanning tree and using the finitely many remaining edges.
By Lemma~\ref{VI:n:lem:finiteaction} its image $G$ on $I_m(Z)$
is finite. Use the section
\[
                          s_0=\prod_{\gamma\in G}\gamma s .
\]
It is nonzero since $Z$ is irreducible. The actual action
on meromorphic forms is multiplicative, so loops permute
its factors even when different loops have the same image
on $I_m(Z)$. The product is invariant and still vanishes
on the floor. Transport it along paths to the other strata
in this connected component, independently of the path by
loop invariance. The transported products vanish on the
corresponding floors by \eqref{VI:n:eq:Em}. Use zero on
the remaining strata of dimension $l$. We have assigned
compatible sections in degree $m|G|$, invariant under all
required comparisons in these dimensions.

Proceed in order of increasing dimension above $l$. On a
stratum $Z'$ of that dimension the lower sections glue on
$C_{Z'}$ by \sect{VI:n:sec:adj}. They satisfy the possible Mori
comparison by construction, so Proposition~\ref{VI:n:prop:restrict}
extends them uniquely to $Z'$. A comparison in this dimension
transports the extension to one with the assigned lower
restrictions by Lemma~\ref{VI:n:lem:transport}. Injectivity makes
it the assigned extension. Agreement on further intersections
follows by transitivity of even residues. This proves the
induction. Finally glue on the entire reduced $S$ by
\sect{VI:n:sec:adj}. Restriction along a chain from any
component containing $Z$ recovers $s_0\ne0$ on $Z$, so the
result is nonzero.
\end{proof}

\section{Completion of the induction}\label{VI:n:sec:end}
\currentsection{Completion of the induction}

\begin{proof}[Proof of Theorems~\ref{VI:n:thm:main} and \ref{VI:n:thm:NV}]\leavevmode\phantomsection\label{VI:proof:n:thm:main}
At this point the use of dimension in the induction can
be made explicit. The terminal models in \sect{VI:n:sec:scalar}
are attached to varieties of dimension at most that of a
proper boundary stratum. Thus the only rigidity used there
is $\RRR_{d-1}$. The ambient $d$-dimensional assertion has
yet to be proved.

The assertion $\RRR_0$ is immediate. Compact K\"ahler curves
are projective, so \sect{VI:sub:projective-case} gives $\RRR_1$.
In dimension $d$ the reduction of \sect{VI:n:sec:neg}
allows us to take a smooth source with an effective SNC
klt boundary. Proposition~\ref{VI:n:prop:lift} handles all
nonsimple sources under $\RRR_{d-1}$.

Let $U$ be simple. We recall the precise point of application
of the boundary assertion. Resolve the finitely many prime
divisors of $U$. On the resulting smooth model $W$ their
total support with the exceptional primes is SNC and contains
all prime divisors $D_i$. The cotangent tensor argument
of Theorem~\ref{VI:k:thm:oneform} and Appendix~\ref{VI:k:app:line} gives
$K_W\qsim\sum c_i D_i$. As in \sect{VI:k:sec:adjunction}, put
\[
   b_i=\begin{cases}1&c_i>-1,\\1/2&c_i\leq-1,\end{cases}
   \qquad
   \Delta_W=\sum b_i D_i,\qquad G_W=\sum(c_i+b_i)D_i .
\]
For sufficiently small rational $\epsilon>0$ the pair with
For sufficiently small rational $\epsilon>0$ the boundary
$\Delta_W-\epsilon G_W$ is effective and the pair is klt.
Its adjoint equals $(1-\epsilon)(K_W+\Delta_W)$ up to rational
linear equivalence and is \psef\ by non-uniruledness
\cite[Theorem~1.1]{k-Ou}. Run the ordinary program from the
smooth source with sufficiently large K\"ahler scaling.
It terminates by Hacon and Wang \cite[Theorem~1.1]{k-HW}.
The same steps are negative for the dlt adjoint. Thus on
the resulting strongly $\QQ$-factorial compact K\"ahler
model $Y$ the full pair $(Y,\Delta)$ is dlt and
$J=K_Y+\Delta\qsim G$ is nef, with $G$ the trace of $G_W$.

If any prime survives, take a smooth compact K\"ahler
resolution $v:R\to Y$ with K\"ahler form $\omega_R$.
The class of $v^*K_Y$ is \psef\ by simplicity on $R$ and
removal of effective exceptional error, as in
\sect{VI:k:sec:adjunction}. The effective divisor
$v^*\Delta$ is nonzero. Consequently
\[
 (v^*G)\cdot[\omega_R]^{d-1}
 =(v^*K_Y+v^*\Delta)\cdot[\omega_R]^{d-1}>0 ,
\]
so $G$ has a positive coefficient. Its positive support
is exactly $S=\floor\Delta$. Since $a(Y)=0$, every section
of a sufficiently divisible multiple of $J$ vanishes on $S$.
Indeed it is a constant multiple of the meromorphic section
with divisor the same multiple of $G$, or it is zero.
Apply Theorem~\ref{VI:k:thm:metric} on a common log resolution
of both boundaries to the nef klt adjoint. Dividing its
weights by $1-\epsilon$ via the rational line identification
gives a semipositive metric with zero Lelong numbers on the
pullback of $J$. Lemma~\ref{VI:k:lem:extension} now gives
\[
                H^0(S,\OO_S(mJ))=0
                \quad\text{for all large divisible }m .
\]
This is impossible by Boundary assertion~\ref{VI:n:goal}, since a nonzero
section on a reduced space has nonzero powers. Thus the klt
model $Y$ has no prime divisor. This proves the first assertion
of Theorem~\ref{VI:n:thm:main} in dimension $d$.

To complete $\RRR_d$ on $U$, Theorem~\ref{VI:k:thm:volume} \textup{(i)}$\Rightarrow$\textup{(iii)} gives
$N([D])=D$ on $U$ for the reduced sum of all primes.
For an effective real divisor $A$ choose $r>0$ with $rD\ge A$.
Subadditivity and the divisorial representatives give
\[
 rD=N([rD])\le N([A])+N([rD-A])\le A+(rD-A).
\]
So both upper bounds are attained coefficient by coefficient.
Every positive current in $[A]$ contains the integration
current of $A$, by its generic Lelong numbers and Siu
decomposition. The residual positive current has zero
K\"ahler mass and vanishes. Write
$K_U\qsim G^+-G^-$ with disjoint effective parts using
Theorem~\ref{VI:k:thm:oneform}. Add $[G^-]$ to a positive current
of the canonical class. The result must equal $[G^+]$,
forcing $G^-=0$. For every effective rational boundary $B$
we therefore have
\[
                 K_U+B\qsim G^++B=N(K_U+B).
\]
For every smooth K\"ahler resolution $u$ of $U$,
Lemma~\ref{VI:n:lem:exc}\textup{(ii)} now gives
$N(u^*(K_U+B))=u^*(G^++B)$. This step uses the comparison
of minimal multiplicities with arbitrarily small negative
errors. Uniqueness of a positive representative alone would
not give this comparison. This proves $\RRR_d$, closing the
induction. Finally use the first assertion of Theorem~\ref{VI:n:thm:main} in
Theorem~\ref{VI:k:thm:reduction}, with the one-step algebraic reduction.
The resulting foliation statement and the projective
consequence follow by Theorems~\ref{VI:k:thm:reduction}
and~\ref{VI:k:thm:general}. The only projective foliation input
is Theorem~\ref{V:thm:all} on the
algebraic reduction base when $a(X)\geq3$.
\end{proof}

\partappendices
\section{The line-bundle argument on a simple manifold}\label{VI:k:app:line}
\currentsection{The line-bundle argument on a simple manifold}

This appendix supplies the line-bundle implication used in
Theorem~\ref{VI:k:thm:oneform}. The statement is the line-bundle form
of the two-diagonal argument in \cite[\S6]{k-OAILog}, given
in \cite[Proposition~5.6 and \S5.3]{k-OAINum}. We present it
here to specify the uniformity required in the two slope bounds.
For the direct image estimate we test on the base, using
Tosatti's transcendental Morse inequality
\cite[Theorem~1.1]{k-Morse}, conjectured by Boucksom,
Demailly, P\u{a}un and Peternell \cite[Conjecture~10.1(ii)]{BDPP}.
This proof requires no nef model of the pushforward current.

\begin{theorem}[The line-bundle argument with two diagonals]\leavevmode\label{VI:k:thm:line}
Let $U$ be a simple smooth compact K\"ahler $n$-fold, $n\geq2$,
of irregularity zero. Suppose that the factor slices are the only
proper positive-dimensional irreducible compact subvarieties
through a very general point of $U^2$. Write $L=c_1(\cL)\geq0$
for the class of a holomorphic line bundle, in the \psef\ order.
Suppose
\[
 \begin{array}{ll}
 H\longrightarrow(\Omega^1_U)^{\otimes k}
    &\Longrightarrow\ c_1(H)\leq kL,\\
 H'\longrightarrow(a^*\Omega^1_U)^{\otimes k}
    &\Longrightarrow\ c_1(H')\leq ka^*L .
 \end{array}
\]
These are nonzero maps from lines, $k\geq0$, and the second
inequality is required on the blowup $a:Y\to U$ at a very general
point, simultaneously for all such maps. Then $\cL^m$ has a
nonzero meromorphic section for some $m>0$.
\end{theorem}

The strategy is to assume that no power has a meromorphic
section and vary a parameter $Q$. A first blowup finds a direct image
whose rank divided by $j^{2n}$ has order $s^{2n}$,
with $s$ of order $Q^{1/(2n+1)}$. A second incidence forces
many rows to vanish. Dividing out this common vanishing on a
slice contradicts a bound on orders at a very general point.
The limit in the symmetric degree is always taken first.

\subsection{Volume estimates}\label{VI:sub:volume-estimates}
We use the quotient convention for projective bundles. We write
$V(\alpha)$ for volume, extended by zero outside the big cone,
and $[D]$ for a divisor class. We use continuity up to the
boundary of the \psef\ cone and the equality of integral
class volume with the asymptotic section volume, as recalled
in \cite[Theorem~2.5]{k-Vu}. On an $h$-fold the divisorial
derivative for a big class is
\begin{equation}\label{VI:k:eq:appder}
  -\frac{\dd}{\dd u}V(\alpha-u[D])
       =h\,V_{|D}(\alpha-u[D]).
\end{equation}
We use \cite[Theorem~1.1]{k-Vu} for this formula and the
vanishing of the right hand side when the prime divisor lies
in the non-K\"ahler locus. For a smooth divisor outside that
case the restricted volume is the supremum of integrals
on $D$ of the top powers of the absolutely continuous
parts of restrictions of K\"ahler currents with analytic
singularities \cite[Lemma~2.7]{k-CT}. Only currents whose
singular sets do not contain $D$ enter this supremum. The
result is bounded by the volume of the restriction.

We recall the approximation conventions. For positive products,
monotonicity and continuity on the big cone see
\cite[Definition~1.17 and pp.~17--18]{k-BEGZ}. The volume of a
big class is approximated by top powers of K\"ahler parts on
smooth projective modifications
\cite[Theorem~4.15]{k-BouVolume}, \cite[Proposition~1.19]{k-BEGZ}.
It is unchanged under modification. Indeed potentials of
minimal singularities pull back to potentials of minimal
singularities by \cite[Proposition~1.12]{k-BEGZ}, and their
non-pluripolar masses are computed on the isomorphism locus.
For concavity of the $h$-th root, approximate the two classes
and pull both decompositions to a common resolution. The two
pullbacks of the K\"ahler parts are nef. Apply the mixed
intersection inequalities to them by continuity, use their
sum as a lower bound for the sum of the two classes and pass
to the limit. For a restricted mass resolve
the logarithmic ideals on the divisor itself. The residual
current has locally bounded potentials and dominates a positive
multiple of the pullback of a K\"ahler form. Indeed one
can subtract this smooth lower bound before removing the
divisorial part by Siu decomposition. Its class after subtracting
that multiple is nef by Demailly's regularization with zero
Lelong numbers \cite[Main Theorem~1.1]{k-DemReg}. Use a
sequence of blowups with smooth centers to resolve the
ideals. There is an effective exceptional divisor with
relatively ample negative, by successively adding the new
exceptional divisor to a sufficiently large multiple of
the pullback of the previous one. Subtract a sufficiently
small positive multiple of this class from the residual
class and add it to the divisor part. The reserved pullback
of a K\"ahler form minus this small multiple is K\"ahler.
We can then round the divisor
coefficients slightly upwards to rational numbers, keeping the
residual class K\"ahler by openness. Thus one obtains
\[
                  h^*(\alpha|_D)=\beta+[B]
\]
with $h$ a smooth modification, $\beta$ K\"ahler and $B$ rational
effective. The top power of $\beta$ can be taken at least
the restricted mass of the chosen current minus an arbitrarily
small error. Indeed the mass of the absolutely continuous top
power is bounded above by the full bounded-potential product
on the resolution. To see the local inequality, use radial
convolutions of a bounded plurisubharmonic potential on
smaller balls. The smoothed coefficient matrices converge
almost everywhere to the absolutely continuous densities by
differentiation of measures. Apply Fatou to the determinants
against a nonnegative test function and use monotone
convergence of the products \cite[Theorem~2.1]{BT82}.
The full product has mass the top intersection of the
residual class by Stokes. Every divisorial order of
the logarithmic ideals, including after further pullback, is
retained as a lower bound for the corresponding coefficient of
$B$. Only the divisor part has been rounded.

For two big classes on different factors one has
\begin{equation}\label{VI:k:eq:prodvol}
 V(\alpha_1+\alpha_2)=\binom{h_1+h_2}{h_1}
                         V(\alpha_1)V(\alpha_2)
\end{equation}
on the product, with pullbacks implicit. In fact the normalized
upper envelope for the sum of representatives is the sum of
the envelopes. To see the upper bound, restrict each admissible
potential to a slice in the first variable, bound by the first
envelope, then subtract this bound on each slice in the second
variable. The reverse inequality is immediate. The product
formula follows by expanding the non-pluripolar top power
\cite[Proposition~1.4 and Definition~1.17]{k-BEGZ}.

We give the point estimate of \cite[Lemma~5.7]{k-OAINum}.
For a big class on an $h$-fold with $h\geq2$ and the blowup
$b$ at $z$ with exceptional divisor $F$ put
\[
           \tau(\alpha,z)=\sup\{u:b^*\alpha-u[F]\geq0\}.
\]
Suppose an approximation of $\alpha$ is an isomorphism near $z$,
its effective part misses $z$ and its K\"ahler part has Seshadri
constant at least $a_0>0$ there. Then, for $u_0=a_0/2$,
\begin{equation}\label{VI:k:eq:appthreshold}
         \tau(\alpha,z)\leq u_0+V(\alpha)/u_0^{h-1}.
\end{equation}
Indeed the blowup of the approximation has a K\"ahler part after
subtracting $u_0[F]$, with the effective part disjoint from
$F$. Push down a K\"ahler representative plus this effective
part. The result is a K\"ahler current smooth near $F$, since
the modification is an isomorphism there. Regularize with
analytic singularities, keeping a smaller positive lower bound
and zero Lelong numbers near $F$ \cite[Theorem~2.1]{k-BouZD}.
The resulting current is smooth there. Its restriction has
class $u_0 c_1(\OO_{\PP^{h-1}}(1))$, so the restricted
volume at $F$ is $u_0^{h-1}$, the full volume of the restriction.
The function $g(u)=V(b^*\alpha-u[F])^{1/h}$ is positive strictly
below the threshold for $u\geq0$ by convexity of the \psef\ cone. By
\eqref{VI:k:eq:appder} its derivative at $u_0$ equals
$-u_0^{h-1}/g(u_0)^{h-1}$. Its tangent line is an upper
bound and reaches zero at $u_0+g(u_0)^h/u_0^{h-1}$. This
proves \eqref{VI:k:eq:appthreshold} by monotonicity.
For the Seshadri constant of a K\"ahler class $H$ we use
\cite[Theorem~2.8]{k-TosSesh}
\begin{equation}\label{VI:k:eq:appsesh}
        \epsilon(H,z)=\inf_{S\ni z}
             \left(\frac{\int_S H^{\dim S}}{\operatorname{mult}_z S}
             \right)^{1/\dim S}
\end{equation}
over positive-dimensional irreducible analytic sets.
All applications below are to K\"ahler parts on a modification.
In particular the Seshadri constant is taken at a point
where the exceptional and fixed divisors of the approximation
are absent.

\subsection{Testing a direct image}\label{VI:sub:testing-direct-image}
Let $f:P\to B$ be a surjective projective morphism of smooth
compact K\"ahler manifolds of dimensions $b+e$ and $b$, with
$e,b\geq1$. Suppose $\beta=f^*G+c_1(\Lambda)$ is K\"ahler for
a real class $G$ and a rational line $\Lambda$. Let $w$ be
the top power of $\beta$ on a general fiber. Write
$\mc F_j=f_*\OO_P(j\Lambda)$, $R_j=\rank\mc F_j$, for sufficiently
divisible $j$.

The following estimate is
\cite[Lemma~6.6]{k-OAILog} and \cite[Lemma~5.11]{k-OAINum}.
We give the base test for its last inequality below.

\begin{lemma}[A direct image tested on the base]\leavevmode\label{VI:k:lem:appdirect}
One has
\begin{align}
 R_j&=w j^e/e!+O(j^{e-1}),\nonumber\\
 B_0&=G+\lim_j\frac{c_1(\det\mc F_j)}{jR_j}
     =\frac{f_*\beta^{e+1}}{(e+1)w}\geq0,\label{VI:k:eq:appGRR}\\
 \int_P\beta^{b+e}&\leq(e+1)^b w\,V(B_0).\label{VI:k:eq:appKT}
\end{align}
\end{lemma}

\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:lem:appdirect}
On any fiber, including one of larger dimension, a Cartier
multiple of $\Lambda$ has strictly positive top degree on
every positive-dimensional irreducible subvariety. Indeed
$f^*G$ restricts to zero there. By the Nakai--Moishezon
criterion on these projective fibers and the fiber criterion
for relative ampleness, this line is relatively ample.
Ampleness on a fiber is tested on its reduction. Apply
relative Serre vanishing and analytic Riemann--Roch
\cite[Theorem~1.1]{k-BSW}. The leading terms of the rank and
first Chern class are $f_*c_1(\Lambda)^e j^e/e!$ and
$f_*c_1(\Lambda)^{e+1} j^{e+1}/(e+1)!$, respectively. Expanding
$\beta^{e+1}$ gives \eqref{VI:k:eq:appGRR}, and positivity follows
by pushing forward a positive form. Here the direct image
is torsion-free. Its first Chern class is that of its determinant,
as is seen on the locally free locus and in degree two across
codimension at least two.

To prove \eqref{VI:k:eq:appKT} it suffices to control one mixed
intersection on each of a sequence of modifications of the base. For any big class
$B_1$ on $B$ take approximations $\mu_i^*B_1=H_i+[D_i]$ with
$H_i$ K\"ahler, $D_i$ effective and $\int H_i^b\to V(B_1)$.
Then
\begin{equation}\label{VI:k:eq:test}
          \int H_i^{b-1}\mu_i^*B_1\longrightarrow V(B_1).
\end{equation}
For a direct verification, write $B_1=A_1-A_2$ with the $A_i$
K\"ahler. For $0<t<1$, monotonicity and the transcendental
Morse inequality \cite[Theorem~1.1]{k-Morse} for the two
nef classes $H_i+t\mu_i^*A_1$ and $t\mu_i^*A_2$ give the
following estimate. Their difference is
$(1+t)\mu_i^*B_1-[D_i]$, so
\[
 (1+t)^b V(B_1)\geq\int H_i^b+
       bt\int H_i^{b-1}\mu_i^*B_1-O(t^2).
\]
The error is uniform in $i$ since every mixed intersection
of $H_i$ and the two pulled-back classes of total degree $b$
is bounded by $V(B_1+A_1+A_2)$, by nefness and monotonicity.
Take the upper limit in $i$, then let $t$ decrease to zero.
The lower bound follows from $D_i\geq0$.

Set $B_1=B_0+\delta H$ with $H$ K\"ahler and $\delta>0$.
Resolve the main transform of $f$ over each $\mu_i$ and denote
the new map by $f_i$ and the pullback of $\beta$ by $\beta_i$.
The log-concave sequence of mixed nef intersections
\[
               I_k=\int\beta_i^{e+k} f_i^*H_i^{b-k},
                   \qquad 0\leq k\leq b ,
\]
has $I_0=w\int H_i^b$. In using \eqref{VI:k:eq:appGRR} upstairs
one must account for exceptional divisors. We claim
\begin{equation}\label{VI:k:eq:appexc}
         (f_i)_*\beta_i^{e+1}
                \leq(e+1)w\,\mu_i^*B_0 .
\end{equation}
Indeed take a smooth positive representative of $\beta$. The
positive closed current obtained by pushing its $(e+1)$-st
power down to $B$ pulls back as a positive $(1,1)$-current by
local potentials. It coincides with the new pushforward away
from the exceptional locus. Indeed even a further resolution
there does not change integrals of pulled-back smooth forms
under a modification. The new pushforward charges no divisor.
Its trace measure is obtained by pushing a smooth form of
top degree forward, and the inverse image of a divisor is a
proper analytic set of measure zero. Thus on the exceptional
set the coefficient measures of the difference are just those
of the positive pullback. This proves \eqref{VI:k:eq:appexc}.
It follows that
$I_1\leq(e+1)w\int H_i^{b-1}\mu_i^*B_1$.
Here $I_b=\int_P\beta^{b+e}$ by degree one. All terms are
positive since the maps have full rank on a common open.
Log-concavity makes $I_k/I_{k-1}$ nonincreasing, whence
$I_b\leq I_0(I_1/I_0)^b$ also for $b=1$. Now
\eqref{VI:k:eq:test} gives
$\int_P\beta^{b+e}\leq(e+1)^b w V(B_1)$.
Let $\delta$ decrease to zero by continuity, including at
the boundary of the \psef\ cone.
\end{proof}

\begin{corollary}[From tensor inequalities to projective bundles]\leavevmode\label{VI:k:cor:appslope}
Let $E$ be a holomorphic vector bundle of positive rank
on a smooth compact K\"ahler base $B$, and let $G,D_0$ be
real $(1,1)$-classes there. If for all $k\geq0$ every
nonzero map from a line $H$ to $E^{\otimes k}$ satisfies $c_1(H)\leq kD_0$, then, for
$\pi:\PP(E)\to B$, $\xi=c_1(\OO(1))$ and $u\geq0$,
\[
                    \pi^*G+u\xi\geq0
                   \quad\Longrightarrow\quad G+uD_0\geq0 .
\]
\end{corollary}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:cor:appslope}
For rank one apply the hypothesis to the identity of $E$
and use $\xi=\pi^*c_1(E)$. Otherwise choose a K\"ahler
form $H_0$ large enough that $\xi+\pi^*H_0$ is K\"ahler.
Add $\eta(\xi+\pi^*H_0)$ for $\eta>0$ tending to zero
through values for which $u+\eta$ is rational. The conclusion
passes to the limit by closedness. Thus we may take the class
big and $u$ rational. Approximate on a modification $h$ as above by
$\beta+[D']$, with $D'$ rational effective. For
$f=\pi h$ take $\Lambda=u h^*\OO(1)-D'$ in additive notation.
Then $\mc F_j$ injects into $\Sym^{ju}E$.
Taking determinants gives a nonzero map
$\det\mc F_j\to E^{\otimes juR_j}$ by alternating and
symmetrizing in characteristic zero, first off codimension
two and then everywhere. Thus
$uD_0-c_1(\det\mc F_j)/(jR_j)\geq0$. Add the limit of this
inequality to $B_0\geq0$ in \eqref{VI:k:eq:appGRR}.
\end{proof}

\subsection{A projective bundle with two distinguished sections}\label{VI:sub:projective-bundle-distinguished-sections}
Suppose, to the contrary, that no positive power of $\cL$ admits
a nonzero meromorphic section. Let $Q$ be a large positive
integer. Throughout the proof $c,C$ are positive constants
depending only on $n$, allowed to change between inequalities.
Fix a K\"ahler class $\omega$ on $U$. Since there are no
nonzero holomorphic sections in any positive degree,
$V(L)=0$ by \cite[Theorem~2.5(iii)]{k-Vu}. The class
$L+t\omega$ is big for every $t>0$. Choose $t$ so small that
\[
        r=V(L+t\omega)^{-1/n}\geq Q^2,\qquad
        P=r(L+t\omega).
\]
Thus $V(P)=1$ and $0\leq L\leq P/r$. Take a modification with
$\mu^*P=P'+[D_P]$, where $P'$ is K\"ahler, $D_P\geq0$ and
$v=\int(P')^n>1/2$. By simplicity the only positive-dimensional
subvariety through a very general point of the modification is
the entire manifold. By \eqref{VI:k:eq:appsesh} the Seshadri constant of $P'$ is
$v^{1/n}>2^{-1/n}$ there. Taking $a_0=2^{-1/n}$ in
\eqref{VI:k:eq:appthreshold} gives
\begin{equation}\label{VI:k:eq:pointP}
                         \tau(P,x)\leq C
\end{equation}
for very general $x\in U$.

Use subscripts for pullbacks from the two factors and set
\[
 \begin{gathered}
 \pi:Z=\PP_{U^2}(\cL_1\oplus\cL_2)\longrightarrow U^2,\qquad
 \xi=c_1(\OO_Z(1)),\\
 h=2n+1,\qquad M=P_1+P_2+Q\xi,\qquad A=Q^{1/h}.
 \end{gathered}
\]
We follow \cite[Lemmas~5.8--5.9]{k-OAINum}. The vanishing
of the map from the $i$-th summand to the universal quotient
defines $A_i$ of class $\xi-L_i$. These sections are disjoint
and $\xi\geq0$. Through a very general point of $Z$
the only positive-dimensional irreducible analytic subvarieties
are the projective line fiber, the inverse images of factor
slices, and $Z$. In fact the hypothesis on $U^2$ lists the
possible images. Over a positive-dimensional image the
subvariety either fills its inverse image or is a divisor in
the restricted projective bundle, generically finite over
the image. In the latter case its divisor line is a positive
power of the tautological line times the pullback of a base
line, by the projective bundle formula. The defining section
is therefore a homogeneous polynomial in the two summands
with a common twist. A single monomial cannot define it off
the two sections. The ratio of two nonzero coefficients
would give a meromorphic section of a nonzero power of
$\cL_1\otimes\cL_2^{-1}$. On a general factor slice this
contradicts the assumption, taking a reciprocal if necessary.

\begin{lemma}[Volume and point thresholds on the auxiliary bundle]\leavevmode\label{VI:k:lem:appM}
At a very general $z\in Z$ one has
\[
           cQ\leq V(M)\leq CQ,\qquad \tau(M,z)\leq CA .
\]
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:lem:appM}
Pull back to the bundle over the product of the two models of
$P$ and put $H=P'_1+P'_2$ there. We claim there is a
modification, an isomorphism near an entire general vertical
line, on which $M$ has a K\"ahler part
\[
                        K=H/2+\Theta,
\]
where $\Theta$ is K\"ahler of degree $Q$ on the line and the
effective remainder misses it. Pullback symbols are suppressed.
Indeed reserve a small K\"ahler class $\delta(\xi+c_0 H)$
for $c_0$ large. Write the remaining $(Q-\delta)\xi$ in
$H/2+Q\xi$ in the two ways $(Q-\delta)([A_i]+L_i)$.
Regularize $L_i$ on the base with arbitrarily small negative
error absorbed by $(1/2-\delta c_0)H$. The two resulting
K\"ahler currents are smooth away from their respective sections
and the inverse image of a proper analytic subset of the base.
The maximum of the two potentials relative to one representative
retains a common positive lower bound and is locally bounded near
a general line. Regularize with analytic singularities
\cite[Theorem~2.1]{k-BouZD} preserving a smaller positive bound
and zero Lelong numbers there. The regularized ideal is
then trivial near that line. Resolve it with centers over its
support and make the small exceptional adjustment above.
This gives $\Theta$ whose degree on the line is still $Q$.
Add $H/2$ and include the original divisors of $P$ in the
remainder, taking the line away from their images.

The top intersections of $K$ on the three types of subvariety
listed above are bounded below, respectively, by
\[
        Q,\qquad (n+1)2^{-n}Qv,\qquad
         h\,2^{-2n}\binom{2n}{n}Qv^2 .
\]
Indeed it suffices to keep the term linear in $\Theta$ and
push forward along the projective lines. The pushforward
of $\Theta$ to the pulled-back base belongs to $H^0$
and is the constant $Q$ by
integration over a general fiber. This works also over either
factor slice, using its strict transform. At a very general
point the modification is an isomorphism, so all the
subvarieties through that point are just these strict
transforms and have multiplicity one there. The three lower
bounds give $V(M)\geq cQ$ and Seshadri bounds of orders
$Q$, $Q^{1/(n+1)}$ and $Q^{1/h}$, respectively. Thus
$\epsilon(K,z')\geq c A$ by \eqref{VI:k:eq:appsesh}.

For the upper bound subtract $u[A_1]$ from $M$ with
$0\leq u\leq Q$. At $Q$ the result is pulled back from $U^2$,
of volume zero, and before that it is big by convexity.
On $A_1$ the restricted class is
$(P+uL)_1+(P+(Q-u)L)_2$. Its volume is bounded independently
of $Q$ by \eqref{VI:k:eq:prodvol} and $L\leq P/r$. Integration of
\eqref{VI:k:eq:appder} gives $V(M)\leq CQ$. Apply
\eqref{VI:k:eq:appthreshold} with $a_0=cA$.
\end{proof}

\subsection{The first diagonal and a rank estimate}\label{VI:sub:first-diagonal-rank-estimate}
Blow up $\Delta_Z$ in $Z\times Z$, with blowup map $b:B\to Z^2$
and exceptional divisor $E=\PP_Z(\Omega_Z^1)$.
Use bracketed subscripts for the two copies of $Z$. Write
\[
   C_s=b^*(M_{[1]}+M_{[2]})-s[E],\qquad
   \sigma=\sup\{s:C_s\geq0\}.
\]
The class $C_0$ is big. For any positive rational
$s<\sigma$ the class $C_s$ is big by convexity. Restrict a
K\"ahler current with analytic singularities to a general
fiber of the first projection, which is the blowup of $Z$ at
the fixed first point $z$. The resulting class is the
pullback of $M$ minus $s$ times the exceptional divisor.
Choose $z$ very general for these countably many
restrictions and for Lemma~\ref{VI:k:lem:appM}. This proves
$\sigma\leq CA$, even without assuming finiteness in advance.
On $E$ the class is
$2M+s\zeta$, where $\zeta=c_1(\OO_E(1))$.

For rational $s\in(0,\sigma)$ with $V_{|E}(C_s)>0$, consider an
approximation to the restriction of one of the currents computing
this volume, as above,
\[
        h_0^*(2M+s\zeta)=\beta+[D'],\qquad
        h_0:P_0\to E,\quad f:P_0\to Z .
\]
Apply Lemma~\ref{VI:k:lem:appdirect} with $G=2M$ and
$\Lambda=s h_0^*\OO_E(1)-D'$. We obtain
$\mc F_j\subset\Sym^{js}\Omega_Z^1$. On a general fiber
the decomposition is a modification of the class of $s$
times a hyperplane in $\PP^{h-1}$. Its effective term
restricts effectively, so monotonicity gives $w\leq s^{h-1}$.

In the next calculation we follow
\cite[Lemmas~5.13--5.14]{k-OAINum}.
A line $H_1$ mapping nontrivially to
$(\Omega_Z^1)^{\otimes k}$ has the form
$H_1=\pi^*(B_1\boxtimes B_2)\otimes\OO_Z(l)$, since
$q(U)=0$ and $\Pic(U^2)$ splits. Indeed the exponential
sequence makes the first Chern class injective, and
$H^1(U,\ZZ)=0$. Integral K\"unneth in degree two now has
only the two factor summands, detected by restriction to the
slices. It follows that $H_1$ satisfies
\begin{equation}\label{VI:k:eq:linesZ}
       l\leq0,\qquad
       c_1(B_1)_1+c_1(B_2)_2\leq(k-l)(L_1+L_2).
\end{equation}
Indeed filter using the cotangent sequence of $\pi$, whose
relative term is $\OO_Z(-2)\otimes\pi^*(\cL_1\otimes\cL_2)$.
In a nonzero graded component with $i$ relative factors, pushing
down gives a polynomial of degree $-2i-l\geq0$. For a nonzero
monomial let $m_1,m_2$ be its exponents and let $k_1,k_2$
count the cotangent factors from the two bases. Thus
$m_1+m_2=-2i-l$ and $k_1+k_2=k-i$. Restrict to general
slices, take a nonzero component in each constant tensor
space, and move the line twists to the source. The first
slope hypothesis then gives
$c_1(B_j)\leq(i+m_j+k_j)L$ for $j=1,2$.
Both coefficients are at most $k-l$ and $L\geq0$.

Apply \eqref{VI:k:eq:linesZ} to $\det\mc F_j$ with $k=jsR_j$.
The limits after division by $jR_j$ of the horizontal and
vertical parts exist separately by \eqref{VI:k:eq:appGRR} and the
projective bundle formula. Denote them by $B'$ and $l'$.
We have
\[
 \begin{split}
       0&\leq B_0=2(P_1+P_2)+(2Q+l')\xi+B',\\
       l'&\leq0,\qquad B'\leq(s-l')(L_1+L_2).
 \end{split}
\]
Testing $B_0$ on a general vertical line gives $l'\geq-2Q$.
Since $s\leq CA$ and $r\geq Q^2$, it follows that $B_0\leq CM$.
By \eqref{VI:k:eq:appKT} we obtain
\begin{equation}\label{VI:k:eq:appmass}
       \int_{P_0}\beta^{2h-1}\leq CwQ,\qquad
       V_{|E}(C_s)\leq CQ s^{h-1}.
\end{equation}
The second bound follows by approximation and extends to real
$s$ by continuity. More explicitly, on the open interval
of bigness the function $V(C_s)^{1/(2h)}$ is concave and
differentiable. Its derivative is therefore continuous.
Equation~\eqref{VI:k:eq:appder} gives the required continuity
of the restricted volume there.

Equations~\eqref{VI:k:eq:appder} and \eqref{VI:k:eq:prodvol} give
\[
       2h\int_0^\sigma V_{|E}(C_s)\,\dd s
               =\binom{2h}{h} V(M)^2\geq cQ^2 .
\]
Here $C_\sigma$ has zero volume, since bigness is open
and $\sigma$ is finite. The contribution below $\delta A$
is at most $C\delta^h Q^2$ by \eqref{VI:k:eq:appmass} and
$A^h=Q$. Choose $\delta>0$ fixed and small so that at least
half the lower bound remains. On the remaining interval
the integral of $Qs^{h-1}$ is at most $CQ^2$ since
$\sigma\leq CA$. By continuity there is therefore a rational
$s$ between $\delta A$ and $\sigma$ with
$V_{|E}(C_s)\geq cQs^{h-1}$, decreasing $c$ if necessary.
We may therefore fix a K\"ahler current $T$ in $C_s$ with
analytic singularities and an approximation of its restriction
to $E$ retaining the logarithmic orders and at least half that
restricted volume. For these choices \eqref{VI:k:eq:appmass} gives
\begin{equation}\label{VI:k:eq:apprank}
           cA\leq s\leq CA,\qquad w\geq c s^{h-1}.
\end{equation}

\subsection{The incidence over the second diagonal}\label{VI:sub:incidence-over-second-diagonal}
On $U_0=\pi^{-1}(\Delta_U)$ the two summands of the defining
bundle agree, so $U_0=U\times\PP^1$. Put
$D_\lambda=U\times\{\lambda\}\subset U_0$. Let $I\subset B$
be the strict transform of the incidence
\[
        \{((x,x,\lambda),(y,y,\lambda)): x,y\in U,\
                           \lambda\in\PP^1\}.
\]
It is the blowup of $U^2\times\PP^1$ along
$\Delta_U\times\PP^1$. It is smooth, and its fiber over the
first point $(x,x,\lambda)$ is $a:Y=\operatorname{Bl}_x U\to U$.
Write $F$ for its exceptional divisor. The generic order of $T$
along $I$, measured on the exceptional divisor of the blowup of
$I$, will be denoted by $b_I$.

\begin{lemma}[Vanishing along the incidence]\leavevmode\label{VI:k:lem:appinc}
One has $b_I\geq s-C$.
\end{lemma}
\begin{proof}\leavevmode\phantomsection\label{VI:proof:k:lem:appinc}
We use the incidence calculation of
\cite[Lemma~5.15]{k-OAINum}. Pull $T$ to the blowup of $I$
and subtract the generic divisorial pole there. The residual
positive current has a local potential finite at general
points of the exceptional divisor, since the analytic ideal
after division by the generic power does not vanish there
identically. Restrict first to this divisor and then to its
part over a general fiber $Y$. Choose $(x,\lambda)$ so that
both restrictions exist and $x$ satisfies the second slope
hypothesis and \eqref{VI:k:eq:pointP}. We obtain a \psef\
class on $\PP_Y(N^*_{I/B}|_Y)$ of the form
\[
             a^*(2P+QL)-s[F]+b_I\zeta_I ,
\]
using the hyperplane class $\zeta_I$ there. Indeed $E|_Y=F$,
$M|_{D_\lambda}=2P+QL$, and the normal of the new exceptional
divisor has class $-\zeta_I$.

The conormal has the two filtrations
\[
\begin{split}
 0\longrightarrow\OO_Y^n\longrightarrow N^*_{I/B}|_Y
     &\longrightarrow a^*N^*_{D_\lambda/Z}\otimes\OO_Y(F)
         \longrightarrow0,\\
 0\longrightarrow\Omega^1_U\longrightarrow N^*_{D_\lambda/Z}
     &\longrightarrow\OO_U\longrightarrow0 .
\end{split}
\]
Both $B\to Z$ and $I\to U_0$ are smooth families of
blowups at a moving point. Factor the inclusion through
the inverse image of $U_0$ under the first projection.
Its conormal contributes the constant space
$N^*_{U_0/Z,(x,x,\lambda)}$. The remaining conormal restricts
to the conormal of the strict transform of $D_\lambda$ in
the blowup of $Z$ at that point, by smoothness over $U_0$.
Each normal equation is divided by the exceptional
parameter, explaining the positive twist of the conormal.
The second sequence is the conormal sequence of
$D_\lambda\subset U_0\subset Z$.

A graded piece of the $k$-fold tensor is thus, up to multiplicity,
$\OO_Y(iF)\otimes(a^*\Omega_U^1)^{\otimes j}$ with
$0\leq j\leq i\leq k$. The second slope hypothesis bounds a line
mapping to the tensor by $k([F]+a^*L)$. Corollary~\ref{VI:k:cor:appslope}
now gives
\[
            a^*(2P+(Q+b_I)L)-(s-b_I)[F]\geq0 .
\]
If $b_I<s$, then $b_I\leq CA$, so \eqref{VI:k:eq:pointP} and
$L\leq P/r$ give $s-b_I\leq C(2+(Q+b_I)/r)\leq C$.
\end{proof}

\subsection{A common order in the determinant}\label{VI:sub:common-order-determinant}
Blow up $U_0$ in $Z$, writing $p_+:Z^+\to Z$ and $J$ for the
exceptional divisor. Put $E^+=\PP_{Z^+}(p_+^*\Omega_Z^1)$.
On $E^+$ take the extension of the ideal of $I$ restricted
first to $E$. Take a common smooth resolution dominating its
blowup and the chosen approximation $P_0\to E$. It can be
made by blowups with smooth centers from $P_0$. Principalize
the inverse image of the center of $E^+\to E$, use the
universal property of the blowup, and then principalize the
indicated ideal. The resulting map to $E^+$ is projective,
since the whole modification is projective over $E$ and its
graph over $E^+$ is closed. Pull back the decomposition from
$P_0$ and make the same small exceptional adjustment to get
\[
             2p_+^*M+s\zeta=\beta^++[D^+]
\]
on the resolution, with pullbacks implicit, $\beta^+$ K\"ahler,
$D^+$ effective rational, and all prescribed orders retained.
Before the adjustment the top intersection on a general
fiber over $Z^+$ is unchanged by degree one. For fixed $Q,s$
choose the adjustment and upward rounding small enough that
the new fiber volume is at least $w/2$. Let $\mc F_j^+$
denote the new direct images as in \eqref{VI:k:eq:appGRR},
of rank $R_j^+$. For $m=js$, we have
\begin{equation}\label{VI:k:eq:appfraction}
       \mc F_j^+\subset\Sym^m p_+^*\Omega_Z^1,\qquad
       R_j^+\geq c\binom{m+2n}{2n}
\end{equation}
for large divisible $j$ by \eqref{VI:k:eq:apprank}. In fact
the lower limit of the rank ratio is at least
$w/(2s^{2n})$ by the two leading coefficients. This last
quantity is bounded below by a positive constant depending
only on $n$. The threshold for $j$ may depend on the fixed
approximation.
We claim that the determinant of this injection has a common
zero along $J$ of order at least $c mR_j^+$, as in
\cite[Lemma~6.10]{k-OAILog} and \cite[Lemma~5.16]{k-OAINum}.

Use coordinates $(x,a,\lambda)$ on $Z$ with $U_0=(a=0)$ and
$x,a$ each of length $n$. In the second copy use
$(x+h',a+k',\lambda+\mu)$. In the diagonal blowup chart put
$h'_1=v$, $h'_i=v\alpha_i$ for $i>1$, $k'_i=vy_i$ and
$\mu=vy_{n+1}$. Then $E=(v=0)$ and $I=(a=0,y=0)$.
On the chart $a_1=u$, $a_i=u\tau_i$ of the base blowup
the ideal on $E^+$ becomes
\[
                        (u,y_1,\ldots,y_{n+1}).
\]
The order of $D^+$ along the blowup of this ideal is at least
$b_I$. To see it, write a local potential of $T$ as
$\lambda_0\log|\mathfrak a|+O(1)$ using the divisorial
normalization of the logarithm. If $\mathfrak a$ has order $k$
generically along $I$, it is contained in the $k$-th power of
the ideal of $I$ locally at the incidence with $E$. This follows
by vanishing of the lower normal Taylor coefficients along the
smooth $I$. Restriction and pullback preserve the inclusion,
and $\lambda_0 k=b_I$. The rational approximations retained
these orders.

Write $H_1,\ldots,H_n$ for the variables tangent to $D_\lambda$
and $Y_1,\ldots,Y_{n+1}$ for the transverse variables.
A local section in
\eqref{VI:k:eq:appfraction} has polynomial image
$\sum c_{\alpha\gamma} H^\alpha Y^\gamma$ satisfying
\[
        \ord_u c_{\alpha\gamma}\ \geq\
               \max(0,\lceil jb_I\rceil-|\gamma|).
\]
Indeed a section upstairs is divisible by the local equation
of $jD^+$. The valuation of the exceptional divisor of
the displayed ideal on the polynomial image is therefore
at least $\lceil jb_I\rceil$. At its smooth center this
valuation is total degree in $u,y_1,\ldots,y_{n+1}$ of the
first nonzero homogeneous normal term, as is seen in a
blowup chart. In the chart $H_1=1$ the normal monomials are
independent. For fixed $\gamma$ the tangential monomials in
$H_i/H_1$, $i>1$, are distinct since $|\alpha|=m-|\gamma|$.
This proves
the inequality without any assumption about individual
generators of the direct image.

There are at most
\[
           \binom{m+n}{n}\binom{\lceil\delta m\rceil+n}{n}
\]
monomials with transverse degree greater than $(1-\delta)m$.
Indeed if the tangential degree is $i<\delta m$, the
number is $\binom{i+n-1}{n-1}\binom{m-i+n}{n}$ for that $i$.
Bound the second factor by its value at zero and sum the
first by Pascal's identity. Their proportion among all
$\binom{m+2n}{2n}$ monomials has upper limit at most $\binom{2n}{n}\delta^n$.
Fix $\delta>0$ so small that fewer than $R_j^+/2$ monomials
are of this kind for large $j$. In every other row of the
matrix of the inclusion the coefficients vanish to order
at least $j(\delta s-C)\geq\delta m/2$ by
Lemma~\ref{VI:k:lem:appinc}, for $Q$ sufficiently large.
At a general point of $J$ localize the analytic local ring at
the height-one prime $(u)$. Over this discrete valuation ring
the torsion-free source is free. Every maximal minor uses at
least $R_j^+/2$ of the latter rows, so its order is at least
$\delta mR_j^+/4$. This proves the claimed common order.

\subsection{The final cancellation}\label{VI:sub:final-cancellation}
Let $h_j\geq cjsR_j^+$ be the common order just obtained.
Divide the determinant map by this power of the equation of $J$.
This enlarges its source by $h_jJ$. The resulting map extends
in codimension two, hence is holomorphic. Restrict to a very
general slice of $Z^+$ above $x$ in the first copy of $U$.
It is
\[
         S=\PP_Y(\OO_Y\oplus a^*\cL),\qquad J|_S=\pi_S^*F .
\]
Write $(\det\mc F_j^+)|_S=\pi_S^*B_j\otimes\OO_S(l_j)$.
The divided map goes into a tensor power of
$(p_+^*\Omega_Z^1)|_S$, whose cotangent filtration has terms
\[
     \pi_S^*(\OO_Y^n\oplus a^*\Omega_U^1),\qquad
     \OO_S(-2)\otimes\pi_S^*a^*\cL.
\]
In particular the cotangent bundle here is pulled back from the
original $Z$. The monomial computation of \eqref{VI:k:eq:linesZ}
with the second slope hypothesis gives
\[
    l_j\leq0,\qquad
    c_1(B_j)+h_j[F]\leq(jsR_j^+-l_j)a^*L .
\]
Denote the limits of $c_1(B_j)/(jR_j^+)$ and $l_j/(jR_j^+)$
by $B_*$ and $l_*$. They exist by \eqref{VI:k:eq:appGRR}
and the projective bundle formula. Before taking the limit
we can replace $h_j/(jR_j^+)$ by its lower bound $cs$,
since $[F]\geq0$. No convergence of these orders is needed.
We have
\[
 B_*+cs[F]\leq(s-l_*)a^*L,\qquad
        \pi_S^*(B_*+2a^*P)+(l_*+2Q)\xi\geq0 .
\]
The second inequality is the positive direct image class in
\eqref{VI:k:eq:appGRR} restricted to a general slice.
Indeed apply the restriction property of \sect{VI:n:sec:neg}
to $Z^+\to U$ for the first coordinate. Choose $x$ after
the approximations and the countably many divided maps
have been fixed. We can require that none of the maps
vanishes identically on the slice and impose simultaneously
the second slope hypothesis and \eqref{VI:k:eq:pointP}.
Testing on a fiber gives $l_*+2Q\geq0$. Apply
Corollary~\ref{VI:k:cor:appslope} to
$\OO_Y\oplus a^*\cL$ with bound $a^*L$, immediate from its
tensor decomposition. This gives
\[
                  B_*+2a^*P+(l_*+2Q)a^*L\geq0 .
\]
Adding the upper bound on $B_*$ cancels $l_*$ and yields
\[
                 2a^*P+(s+2Q)a^*L-cs[F]\geq0 .
\]
Since $L\leq P/r$, \eqref{VI:k:eq:pointP} implies
$cs\leq C(2+(s+2Q)/r)$. This is impossible by
$r\geq Q^2$ and \eqref{VI:k:eq:apprank} as $Q$ tends to infinity.
The limits in $j$ were taken with $Q$ and the chosen current
fixed. The constants in the last inequality are independent
of those choices. This proves Theorem~\ref{VI:k:thm:line}.

\section{Metrics on nef klt adjoints}\label{VI:k:app:metric}
\currentsection{Metrics on nef klt adjoints}

We include the analytic estimate used in \sect{VI:k:sec:adjunction}.
The method, including the varying Monge--Amp\`ere equation,
the weighted $\bar\partial$ estimate and the cancellation
of a small amount of mass, is due to
\cite[Lemma~5.1 and its proof]{k-OAICB}.
We give details because the extension argument requires a
metric in the unperturbed class. Nefness alone for an arbitrary
line would not justify that conclusion.

\begin{theorem}[Zero Lelong numbers for a nef klt adjoint]\leavevmode\label{VI:k:thm:metric}
Let $p:M\to Y$ be a compact K\"ahler log resolution of a compact
K\"ahler klt pair $(Y,B)$ with effective rational boundary.
If $K_Y+B$ is nef, the metric with minimal singularities on
$P=p^*(K_Y+B)$ has zero Lelong numbers everywhere.
\end{theorem}

We work on one connected component at a time. The assertion
is immediate in dimension zero, so assume $n=\dim M\geq1$.
We use $\dd\dd^c=\ii\partial\bar\partial$ in this appendix and
measure curvature in units of $2\pi c_1$. The weight of a metric
means minus the logarithm of the squared norm in a local frame.
Rational powers are interpreted by taking roots of Cartier powers.
We normalize Lelong numbers so that $\log|z|^2$ has number one
at the origin. Fix a K\"ahler form $\omega$ on $M$ and a smooth
positive probability measure $\dd V$.

We argue by contradiction from a positive Lelong number.
First a capacity estimate gives comparison with constants
independent of the volume. We then vary an exponential weight
from $c=0$ to $c=c_0$. A weighted estimate bounds the change
of the mass of a superlevel set. With this bound we can use
the comparison again. We combine the two calculations of
\cite[equations~(60) and (89)]{k-OAICB} into one comparison
below. The last step takes two limits in a fixed order and
gives incompatible bounds on a single Lelong number.

\subsection{A comparison for a family of small volumes}\label{VI:sub:comparison-family-small-volumes}

For a smooth representative $\beta\leq C\omega$ of a K\"ahler
class set
\[
    V_\beta=\int_M\beta^n,\qquad
    \mu_\beta(v)=\frac{(\beta+\dd\dd^c v)^n}{V_\beta},
    \qquad n=\dim M ,
\]
where $v$ is a bounded $\beta$-plurisubharmonic function. We use
the abbreviation $\beta$-psh. Denote by $E_\beta$ the upper
regularized supremum of the nonpositive $\beta$-psh functions.
It is bounded for each such class, since a potential for a
positive representative shifted to have supremum zero
is admissible. Thus $\sup E_\beta=0$. Its lower bound can
depend on the class. Our estimates must be uniform even
as $V_\beta$ tends to zero.

We use Ko\l odziej's method of sublevel capacities
\cite[\S2.3]{Kolodziej}, in the envelope formulation of
\cite[\S4]{k-BEGZ}. For the varying classes we divide by
the total mass throughout. Write $E=E_\beta$. The capacity is
\[
       C_\beta(H)=\sup_{E-1\leq w\leq E}
                      \int_H\mu_\beta(w)
\]
with $w$ bounded $\beta$-psh. Suppose $\lambda$ is a positive
measure whose density with respect to $\dd V$ is bounded in
$L^p$ for a fixed $p>1$. Uniformly under the indicated bounds
one has
\begin{equation}\label{VI:k:eq:capa}
           \lambda(H)\leq C_1\exp(-a C_\beta(H)^{-1/n})
\end{equation}
for some $a>0$. Here and below constants can increase from
one inequality to the next.

To recall the normalization, normalized quasi-psh functions
$v$ with $\dd\dd^c v\geq-C\omega$ and $\sup v=0$ satisfy
\begin{equation}\label{VI:k:eq:skoda}
                      \int e^{-a v}\dd V\leq C_2
\end{equation}
for small uniform $a>0$. Indeed this family is compact in
$L^1$. At any limit, local Skoda integrability holds for
some positive exponent on finitely many coordinate balls
covering $M$. Use a smaller exponent and semicontinuity of
singularity exponents \cite{k-Skoda},
\cite[Main Theorem~0.2 and 1.4(8)]{k-DK} to obtain a bound in
a neighborhood of that limit. Take a finite subcover.

For a nonpluripolar compact set $H$ let $F$ be the upper
regularized supremum of $\beta$-psh functions nonpositive
on $H$. We adapt the proof of \cite[Theorem~4.2]{k-GZ},
since $\beta$ itself can have either sign. The admissible
family contains $E$ and has a common upper bound for this
fixed $\beta,H$. Otherwise take members $v_j$ with
$\sup v_j\geq2^j$. The sum of $2^{-j}(v_j-\sup v_j)$ is
quasi-psh and integrable by the uniform $L^1$ bound, yet
equals $-\infty$ on $H$. This contradicts the choice of $H$.
Thus with $b=\sup F\geq0$ we have $E\leq F\leq E+b$.

By Choquet's lemma and taking finite maxima with $E$ choose
increasing admissible $F_j\geq E$ converging to $F$ almost
everywhere. In particular $F\leq0$ almost everywhere on
$H$ for $\dd V$. On a small ball disjoint from $H$, replace
each $F_j$ by its maximal majorant, leaving it unchanged off
the ball. To use \cite[Theorem~2.12]{k-GZ}, first subtract
$\phi$ with $\beta+\dd\dd^c\phi$ K\"ahler and then add
$\phi$ back. These replacements are increasing, still
admissible and squeezed between $F_j$ and $F$. They have
zero Monge--Amp\`ere measure in the ball. Local continuity
for bounded increasing sequences \cite[Proposition~5.2]{BT82}
gives the same for $F$. Thus $\mu_\beta(F)$ is carried by $H$.

Use the capacity test
$E+(F-E)/\max(1,b)-1$. Positivity of mixed products shows
$C_\beta(H)\geq\max(1,b)^{-n}$, as the normalized mass of
$F$ is one. Apply \eqref{VI:k:eq:skoda} to $F-b$ to get
$\int_H\dd V\leq C_2e^{-ab}$. For capacity strictly below
one we have $b\geq C_\beta(H)^{-1/n}$. For capacity one use
the total mass bound. H\"older's inequality now gives
\eqref{VI:k:eq:capa}, with the exponent reduced by the
factor $1-1/p$, for compact sets including pluripolar ones,
and hence for Borel sets by inner
regularity. In particular these constants involve only the
fixed upper bound for $\beta$ and the density bounds. No
lower estimate for $V_\beta$ has been used.

Here is the comparison in the form used twice below.
Let $u,v$ be smooth $\beta$-psh functions, $0\leq r\leq r_*<1$,
and $v_*=rv+(1-r)E$. For $l\geq0$ put
$H_l=\{u<v_*-l\}$. Let $\lambda$ have the uniform $L^p$ bound above.
Suppose on $H_l$, for every sufficiently large $l$ with
a common starting level, that
\begin{equation}\label{VI:k:eq:resmass}
            \mu_\beta(u)\leq C_3\lambda+r^n\mu_\beta(v).
\end{equation}
If $\lambda(H_l)$ tends uniformly to zero for $l\to\infty$,
then $u\geq v_*-C_4$ uniformly. The same conclusion holds
if the first term in \eqref{VI:k:eq:resmass} is $C_3 e^{-l}\lambda$
and the total masses of $\lambda$ are bounded.

Indeed, for a capacity test $w$ and $0<\tau\leq1-r_*$ put
$w_\tau=rv+(1-r-\tau)E+\tau w$. The intermediate set
$H'=\{u<w_\tau-l\}$ lies between $H_{l+\tau}$ and $H_l$.
Apply the Bedford--Taylor comparison principle
\cite[Theorem~4.1]{BT82} in its global form
\cite[Corollary~2.3]{k-BEGZ}. The potentials are bounded
and have full mass, so the error term there is zero. We obtain
\[
 \int_{H'}\big(r^n\mu_\beta(v)+\tau^n\mu_\beta(w)\big)
 \ \leq\ \int_{H'}\mu_\beta(w_\tau)
 \ \leq\ \int_{H'}\mu_\beta(u).
\]
Use \eqref{VI:k:eq:resmass} on precisely $H'$ and cancel the
$v$-mass. Thus $\tau^n C_\beta(H_{l+\tau})\leq C_3\lambda(H_l)$,
with the additional decay factor in the second case. A fixed
$\tau$ first gives uniform smallness of $g(l)=C_\beta(H_l)^{1/n}$
for large $l$. By \eqref{VI:k:eq:capa},
$\tau g(l+\tau)\leq C_5g(l)^2$, since the exponential of
$-a/(ng)$ is $O(g^2)$ as $g\downarrow0$. Start with
$2C_5g(l_0)\leq1-r_*$. If $g(l)>0$, take
$\tau=2C_5g(l)$ to halve its value at the next step.
The successive increments sum to at most $4C_5g(l_0)$.
By monotonicity the capacity above this level is zero,
including the case when the iteration stops early.
Apply \eqref{VI:k:eq:capa} with $\lambda=\dd V$ to get
the asserted inequality almost everywhere. Taking local
ball averages and shrinking the balls gives it everywhere
for the quasi-psh representatives.

\subsection{An equation with a parameter}\label{VI:sub:equation-parameter}
Write
\[
       P=K_M+\sum_i b_i D_i,\qquad b_i<1,
\]
with simple normal crossing support, and $b_i<0$ only for
exceptional $D_i$. Let $\ell$ be a smooth weight on $P$ pulled
back from $Y$ and $\theta=\dd\dd^c\ell$. Denote the minimal
envelope in this class by $\Phi=E_\theta$, defined as above.
Nefness gives a positive current by weak compactness, so
this envelope is not identically $-\infty$ and has minimal
singularities by the supremum construction. Suppose its
Lelong number is positive at some point. With $\lambda_0$
strictly between zero and this number the logarithmic growth
criterion gives, in coordinates centered there,
\begin{equation}\label{VI:k:eq:assumedpole}
                   \Phi(z)\leq\lambda_0\log|z|^2+O(1),
                             \qquad \lambda_0>0 .
\end{equation}
Write $s_i$ for the local coefficient of the defining section of
$D_i$, $d_i=\log|s_i|^2$, and let $d_i^0$ be a smooth weight on
its line. Define
\[
     d_{i,\epsilon}=\log(|s_i|^2+\epsilon\,\exp d_i^0),\qquad
     \lambda_\epsilon=\exp\left(\ell-\sum_i b_i d_{i,\epsilon}\right),
                     \qquad 0<\epsilon\leq1 .
\]
The last expression includes the local coordinate volume in
the canonical frame. Changes of divisor frame cancel, and the
factor from the canonical frame cancels the squared coordinate
Jacobian. This uses the rational line identification above.
Write $\lambda$ for the almost everywhere limit at
$\epsilon=0$. In SNC coordinates the only unbounded factors
of $\lambda_\epsilon/\dd V$ are bounded above by constants
times $|z_i|^{-2b_i}$ for $b_i>0$. Thus there is a uniform
$L^p$ bound for any $p>1$ sufficiently close to one that
$pb_i<1$ for all these indices. Choosing $0<s<1$ so small
that $(-b_i)s/(1-s)<1$ for every negative coefficient gives
\begin{equation}\label{VI:k:eq:inverse}
                \int(\lambda/\dd V)^{-s/(1-s)}\dd V<\infty ,
                  \qquad 0<s<1 .
\end{equation}
Fix $c_0>n/(s\lambda_0)$.

Take $t\downarrow0$ in a sequence. For a K\"ahler form $\eta$
on $Y$ put $\beta_t=\theta+t p^*\eta$. By nefness choose a
smooth $q_t\leq0$ with
$\beta_t+\dd\dd^c q_t\geq(t/2)p^*\eta$. In particular
$\int_M\beta_t^n>0$, since $p$ is an isomorphism over an
open set. For $b_i<0$ we have $\int_{D_i}\beta_t^{n-1}=0$,
since the form comes from $Y$ and the image has dimension
at most $n-2$. For each $t$ and integer $k\geq1$ choose,
in the order specified,
\[
 \begin{gathered}
    0<\delta\leq\min(t,k^{-1}),\quad \beta=\beta_t+\delta\omega,\\
    \psi\text{ smooth }\beta\text{-psh},\quad q_t-k-1\leq\psi\leq1,
       \qquad
    \|\psi-\max(\Phi,q_t-k)\|_{L^1(\dd V)}\leq\min(t,k^{-1}),\\
    0<\epsilon\leq\min(t,k^{-1}) .
 \end{gathered}
\]
The bounded maximum is $\beta_t$-psh. Smooth regularization
with loss less than $\delta\omega$ is possible by its zero
Lelong numbers \cite[Main Theorem~1.1]{k-DemReg}. Here one
can regularize the associated current and normalize potentials
to have the same mean, obtaining $L^1$ convergence by
compactness and uniqueness up to constants. Hartogs' lemma
gives a uniform upper bound $1/2$ for late approximants.
Taking a smooth convex maximum with $q_t-k$ preserves
$\beta$-psh positivity and adds arbitrarily little to the
$L^1$ error, since the target already dominates $q_t-k$.
We will impose further smallness on $\delta$ and $\epsilon$
after deriving initial bounds.

For $0\leq c\leq c_0$ solve
\begin{equation}\label{VI:k:eq:ma}
       T=\beta+\dd\dd^c u>0,\qquad
       \rho=\frac{T^n}{V_\beta}=e^{u+cH}\lambda_\epsilon,
                      \qquad H=u-\psi .
\end{equation}
The class is K\"ahler. After moving to a
positive representative, the Aubin--Yau theorem for the positive
coefficient $1+c$ in the exponential gives a unique smooth
solution \cite{Aubin78,k-Aubin,k-Yau}. In the notation of
\cite[Theorem~1, equation~(4)]{k-YauPN}, rescale the
background form and the potential by the same positive
factor $1+c$ to obtain coefficient one. The linearization
of the logarithmic equation is $\Delta_T-(1+c)$, where
$\Delta_T=\tr_T\dd\dd^c$. Its kernel vanishes by the maximum
principle, and it is invertible by elliptic self-adjointness
for $T^n$. The implicit function theorem and regularity give
smooth dependence on $c$. All other data are independent
of $c$.

First $\sup u\leq C$ uniformly. Otherwise take a subsequence
on which $u-\sup u$ tends almost everywhere to a finite function
and the densities of $\lambda_\epsilon$ have a positive finite limit
almost everywhere. Since $\psi\leq1$, Fatou's lemma contradicts
total mass one in \eqref{VI:k:eq:ma}.
Take $c_0/(1+c_0)<r<1$ and use the comparison with $v=\psi$.
On $H_l$ in that comparison,
\[
       (1+c)u-c\psi\leq((1+c)r-c)\psi+(1+c)(1-r)E-l\leq C-l .
\]
Thus we may use the decaying version of \eqref{VI:k:eq:resmass}
with measure $\lambda_\epsilon$. This gives
$u\geq r\psi+(1-r)E-C\geq\psi-C-1$ since $E\geq\psi-1$.
Since $\int\psi\,\dd V\geq\int\Phi\,\dd V-t$, this yields
\begin{equation}\label{VI:k:eq:H}
                    H\geq-C,\qquad -C\leq\sup u\leq C .
\end{equation}

In what follows, $o(1)$ is uniform in $k,c$ as $t\downarrow0$,
with the choices of small parameters made below. There is a
fixed large $R$ for which the $\dd V$-measure of $\{H>R\}$ is
$o(1)$. Indeed on every sequence with $t\to0$ one can take
an $L^1$ limit $u_\infty$ of a subsequence of $u$, by
\eqref{VI:k:eq:H} and $\beta\leq C\omega$. This limit is
$\theta$-psh and at most $\Phi+C$. Hence
\[
 \int(H-C)_+\,\dd V
 \leq\|u-u_\infty\|_{L^1}+\|(\Phi-\psi)_+\|_{L^1}
 \leq\|u-u_\infty\|_{L^1}+t
\]
along the subsequence. A sequence violating uniform decay
would contradict this estimate. Choose $R>C+1$. By
H\"older's inequality and \eqref{VI:k:eq:ma}, the region
\[
                            \mathcal R=\{R\leq H\leq R+1\}
\]
has $o(1)$ mass for $\lambda,\lambda_\epsilon,\rho$, increasing $R$
slightly if necessary. At $c=0$ the entire region $\{H>R\}$
has $\rho$-mass $o(1)$. Our next aim is to prove a similar
estimate at $c=c_0$ despite the factor $\exp(cH)$.

\subsection{Differentiation and the exceptional divisors}\label{VI:sub:differentiation-exceptional-divisors}

Put $h=-\partial_c u$ and $\Delta_T=\tr_T\dd\dd^c$. Differentiating
\eqref{VI:k:eq:ma} gives
\[
     \partial_c\rho=(H-(1+c)h)\rho=-\Delta_T h\,\rho,\qquad
                       \Delta_T h=(1+c)h-H .
\]
Since $\dd\dd^c H=T-(\beta+\dd\dd^c\psi)\leq T$, we have
$\Delta_T H\leq n$. At a minimum of $h$ we have
$(1+c)h\geq H$, while at a maximum of $D=(1+c)h-H$ we have
$0\geq\Delta_T D=(1+c)D-\Delta_T H$. These two tests give
\[
         h\geq-C,\qquad (1+c)h-H\leq n/(1+c).
\]
In particular
\begin{equation}\label{VI:k:eq:energy}
 |\partial_c\rho|\leq C(1+H_+)\rho,\qquad
 \int e^{-h}|\partial h|_T^2\rho
          =\int e^{-h}\Delta_T h\,\rho\leq C .
\end{equation}
The energy identity is integration by parts against $e^{-h}$,
with the upper bound from $h\geq-C$ and $\Delta_T h\leq n$.
Fix $C_*$ with $h+C_*\geq1$. The positive form
\[
                  Q=(h+C_*)\,nT^{n-1}/V_\beta
                  \quad\text{satisfies}\quad
                  \dd\dd^c Q=-\partial_c\rho ,
\]
by closedness in the spatial variables.

To control the negative coefficients in the log pullback set
\[
           m_i=\max(0,\lceil-b_i\rceil),\quad
           N=\sum m_iD_i,\qquad d_{N,\epsilon}=\sum m_i d_{i,\epsilon}.
\]
For the defining section $s_N$ of $N$ put
$|s_N|_\epsilon^2=|s_N|^2\exp(-d_{N,\epsilon})$. We can arrange
\begin{align}
 \sup_M(h+C_*)\int|\tr_T\dd\dd^c d_{N,\epsilon}|\,\rho&=O(t),
                    \label{VI:k:eq:exceptional1}\\
 \int(1-|s_N|_\epsilon^2)\,|\partial_c\rho|&=O(t).
                    \label{VI:k:eq:exceptional2}
\end{align}
Fix $t,k$. For every allowed choice of $\delta,\psi,\epsilon$
the lower bound $\psi\geq q_t-k-1$ and \eqref{VI:k:eq:H}
bound $|u|$ and $|H|$ by constants depending only on $t,k$
and the fixed data. The two maximum principles then give
a bound $B_{t,k}\geq\sup(h+C_*)$ independent also of $c$.
Before taking an absolute value inside the integral in
\eqref{VI:k:eq:exceptional1}, the signed trace integral equals
\[
              \frac{2\pi n}{V_\beta}
                         \int_M c_1(N)\beta^{n-1}.
\]
Its numerator tends to zero with $\delta$ by exceptionality,
and its denominator has a positive limit for fixed $t$.
Choose $\delta$ to make the absolute value of this expression
times the preceding bound for $h+C_*$ at most $t$. Choose
$\psi$ next.

For the negative part of the trace use the local estimate
\[
          \dd\dd^c d_{i,\epsilon}\geq
                 -C\frac{\epsilon}{|s_i|^2\exp(-d_i^0)+\epsilon}\,\omega,
\]
since the complex Hessian of the logarithm of a sum of
exponentials contains the convex combination of the two
Hessians plus a nonnegative variance term. Off the divisor
the Hessian of $\log|s_i|^2$ is zero, and continuity gives
the inequality across it. At fixed $t,k,\delta$, the
measures $T^{n-1}\wedge\omega$
are bounded by a fixed multiple of ordinary $\omega$-capacity
on sets, uniformly in $\epsilon,c$. Indeed, for $|u|\leq B$ and
large fixed $A$, $v=(u-B)/A$ lies in $[-1,0]$,
$\omega+\dd\dd^c v\geq\omega/2$ and
$T\leq A(\omega+\dd\dd^c v)$. Consequently
$T^{n-1}\wedge\omega\leq2A^{n-1}(\omega+\dd\dd^c v)^n$.
Tubes shrinking to a divisor have capacity tending to zero
\cite[Corollary~2.11 and Theorem~6.2]{k-GZ}. Indeed the
compact divisor has zero outer capacity, and every open
neighborhood contains a sufficiently thin tube. Off the
tube the factor in the local estimate tends uniformly to
zero. Use
\[
 (\tr_T\omega)\rho=n\,T^{n-1}\wedge\omega/V_\beta,
\]
where $V_\beta$ is now fixed. Choose the tube and then
$\epsilon$ so that the negative part of the trace has
integral at most $t/B_{t,k}$. Adding twice this bound to
the signed estimate gives \eqref{VI:k:eq:exceptional1}.
At this stage $|\partial_c\rho|$
is bounded by a constant depending on $t,k$ times $\lambda_\epsilon$.
Uniform $L^p$ control and convergence of $|s_N|_\epsilon^2$ to one almost
everywhere give \eqref{VI:k:eq:exceptional2} after a further decrease
of $\epsilon$. This completes the parameter choices.

\subsection{A weighted estimate on the complement of the divisors}\label{VI:sub:weighted-estimate-complement-divisors}

Take a smooth increasing cutoff $\chi$ from zero to one on
$[R,R+1]$, constant outside. Choose a smooth convex function $f$
with $c_0+2\leq f'\leq b-1$ for a fixed $b$ and
$f''>0$ on $[-R-1,-R]$. For instance take
$f(x)=(c_0+2)x+\log(1+e^x)$ and $b=c_0+4$. Then
\[
          W=\exp(-f(-H)-cH)
                  \geq C^{-1}\big(1+H_+^2+h+C_*+e^h\big).
\]
Indeed $H\geq-C$, the slope bound gives $W\geq C^{-1}e^{2H}$,
and $(1+c)h\leq H+n$. On $\mathcal R$ the weight $W$ is bounded.

We construct a section $w=s_N\chi(H)-U$ such that
\begin{equation}\label{VI:k:eq:weight}
           \int_M\big(|U|_\epsilon^2+|\bar\partial w|_{\epsilon,T}^2\big)
                           W\rho=o(1).
\end{equation}
It suffices to have small derivative. We make no assertion that
$w$ is holomorphic.

On $M^\circ=M\setminus\bigcup D_i$, regard sections of $N$
as top forms with values in $-K_M+N$. The identity
$-P+\sum_i(b_i+m_i)D_i=-K_M+N$ gives the weight
\[
                   A=-\ell-u+\sum_i(b_i+m_i)d_i+f(-H).
\]
In $\dd\dd^c A$ the first two terms contribute
$-T+(\beta-\theta)$. The divisor weights are pluriharmonic
there. Since $f'(-H)\in[0,b-1]$,
$\dd\dd^c H\leq T$ and $\beta-\theta\geq0$, one has
\[
           \dd\dd^c A\ \geq\
          -bT+ f''(-H)\ii\partial H\wedge\bar\partial H .
\]
Work first with $T_j=T+j^{-1}\Omega$ for a complete
K\"ahler form $\Omega$ on $M^\circ$. For example, choose
constants $A_i$ so that $r_i=d_i-d_i^0-A_i<-2$ and add
$\sum_i\dd\dd^c(-\log(-r_i))$ to a large multiple of
$\omega$. The negative parts are bounded by a fixed
multiple of $\omega$, while the terms
$\ii\partial r_i\wedge\bar\partial r_i/r_i^2$ give infinite
length on approach to a component.
Write $g=s_N\chi'(H)\bar\partial H$. This is closed since
it is $\bar\partial(s_N\chi(H))$. It is square integrable
for each fixed choice of parameters. Indeed $T_j\geq T$,
$\bar\partial H$ is bounded for fixed $T$ on $M$, and the
top-form density of $s_N$ computed below is integrable.
For a $\bar\partial$-closed $(n,1)$-form
$\zeta$ in the adjoint domain the Bochner--Kodaira--Nakano
inequality \cite[(4.6)--(4.7)]{k-DemLtwo} gives
\begin{equation}\label{VI:k:eq:boch}
 |\langle g,\zeta\rangle|^2\leq
 C\left(\int_{\mathcal R}\exp(u-f(-H))\,\lambda\right)
      \left(\|\bar\partial^*\zeta\|^2+b\|\zeta\|^2\right).
\end{equation}
First apply the inequality to smooth compactly supported forms,
including the term $\|\bar\partial\zeta\|^2$ on the right.
Completeness gives approximation in the joint graph norm
of $\bar\partial$ and $\bar\partial^*$ as in the proof of
\cite[Theorem~5.1]{k-DemLtwo}. Only this density assertion is
used from that proof. At a point choose a $T_j$-unitary
coframe and write $\zeta_{\bar k}$ for the coefficients
after removing the unit volume and line frames. On
$(n,1)$-forms the curvature commutator is the Hermitian
matrix of the curvature acting on this list. Its negative
part costs at most $b|\zeta|^2$ since $T\leq T_j$. Its
rank-one lower bound after adding that cost is
\[
 f''(-H)\left|\sum_k H_{z_k}\zeta_{\bar k}\right|^2 .
\]
This is precisely the contraction that occurs when pairing
with $g$. Apply Cauchy--Schwarz and the bound on $(\chi')^2/f''(-H)$
on the indicated region. This bound follows since $f''$
has a positive minimum on the compact interval and $\chi'$
vanishes outside the cutoff interval. The squared top-form density of
$s_N$ in this metric is exactly $\exp(u-f(-H))\lambda$,
independent of $T_j$. Thus the first factor is $o(1)$.

On the subspace of pairs
$(\bar\partial^*\zeta,\sqrt b\,\zeta)$ with $\zeta$ closed
in the adjoint domain, the functional given by
$\langle g,\zeta\rangle$ has squared norm $o(1)$ uniformly
in $j$. Extend to the closure and use Hilbert space
representation there. Writing the two components as
$U,V_1$, we obtain
\[
         \bar\partial U+\sqrt b\,V_1=g,\qquad
         \bar\partial V_1=0,\qquad
                           \|U\|^2+\|V_1\|^2=o(1).
\]
The second component lies in the closed kernel of
$\bar\partial$, since it is a limit of closed components.
For any adjoint-domain test $\zeta$, let $\zeta_0$ be the
orthogonal projection onto this kernel. Its complement
annihilates the range from degree $(n,0)$, hence belongs to
the adjoint domain with adjoint zero. Thus $\zeta_0$ has
the original adjoint, and projection preserves both pairings
with $g$ and $V_1$. This proves the first equation on all
tests. Now let $j\to\infty$. The top-form norms
are unchanged, and the $(n,1)$-norms increase to those for $T$.
For each fixed index, the tail is bounded in the norm at
that index. Take a weakly convergent diagonal subsequence.
The limits agree as distributions on compact subsets and
satisfy the equations there. Weak lower semicontinuity at
each fixed index, then monotone convergence for the limiting
forms, gives the same estimate for $T$.

For sections, the ratio of the density defined by $A$ to the
density for $|\,\cdot\,|_\epsilon^2W\rho$ is
\[
      \prod_i\left(1+\frac{\epsilon\,\exp d_i^0}{|s_i|^2}\right)^{b_i+m_i}
                       \geq1 .
\]
The same holds for $(n,1)$-forms measured with $T$.
Since $\bar\partial w=\sqrt b\,V_1$ this proves
\eqref{VI:k:eq:weight} off the divisors. At fixed parameters the
weights in that estimate are smooth positive on $M$.
The section and its displayed derivative are locally in $L^2$
up to the divisors. The derivative extends distributionally,
as one sees with cutoffs whose gradients are $O(\tau^{-1})$ on
tubes of volume $O(\tau^2)$. Their gradient $L^2$ norms are
bounded while the section has $L^2$ norm tending to zero in
the tubes. By ellipticity on sections, $w\in W^{1,2}(M,N)$.

\subsection{Control of the mass at the last parameter}\label{VI:sub:control-mass-last-parameter}

For $z=1+|w|_\epsilon^2$ set $a=\langle\bar\partial w,w\rangle_\epsilon/z$,
linear in the first argument. The identity needed for the sign
of the estimate is
\begin{align*}
 \dd\dd^c\log z
   &=\ii\partial a-\ii\bar\partial\bar a
              -\frac{|w|_\epsilon^2}{z}\dd\dd^c d_{N,\epsilon}\\
   &\quad+\frac{\ii}{z^2}
       \left(\partial w\wedge\bar\partial\bar w
                 -\partial\bar w\wedge\bar\partial w\right).
\end{align*}
For smooth $w$ take a local holomorphic frame of norm one
and zero first metric derivative at the point. To verify
the formula on a complex tangent line with local coordinate
$\zeta$, write $p=w_\zeta$, $q=w_{\bar\zeta}$. On
subtracting the two exact terms the pure first-derivative
contribution, in units of its positive area form, is
\[
 (|p|^2-|q|^2)\left(\frac{1}{1+|w|^2}
                 -\frac{|w|^2}{(1+|w|^2)^2}\right).
\]
The mixed second derivatives of $w$ cancel. The second
derivative of the metric gives the stated curvature term.
Polarization proves the identity, with the last line written
in this normal frame. Thus the uncontrolled $\partial w$
has favorable sign. This is the calculation in
\cite[equation~(82)]{k-OAICB}. The formula
can be integrated against $Q$ for our Sobolev section by smooth
approximation. In each fixed smooth metric the scalar logarithm
of one plus the squared norm has bounded first and second
derivatives in the fiber variables. Strong $W^{1,2}$
approximation gives convergence of products of first
covariant derivatives in $L^1$. Their bounded coefficients
converge almost everywhere along a subsequence, so the
weighted products also converge in $L^1$. The exact terms
converge after one integration by parts.

The negative quadratic term costs at most
$C\int(h+C_*)|\bar\partial w|_{\epsilon,T}^2\rho=o(1)$ by
\eqref{VI:k:eq:weight}. The curvature term costs $O(t)$ by
\eqref{VI:k:eq:exceptional1}. For the two exact terms, integration
by parts differentiates only $h$ in $Q$. The total cost is
bounded by
\[
        C\left(\int|\bar\partial w|_{\epsilon,T}^2 W\rho
                  \int|\partial h|_T^2 W^{-1}\rho\right)^{1/2}
                     =o(1)
\]
by \eqref{VI:k:eq:weight}, \eqref{VI:k:eq:energy} and $W^{-1}\leq Ce^{-h}$.
It follows that
\[
               \int\log z\,\partial_c\rho
                    =-\int\dd\dd^c\log z\wedge Q\leq o(1).
\]
In this integral replace $\log z$ by $\log(1+\chi(H)^2)$.
First replace $w$ by $s_N\chi(H)$. The radial logarithm is
Lipschitz, so the cost is at most
$C\int|U|_\epsilon(1+H_+)\rho=o(1)$ by Cauchy--Schwarz and
\eqref{VI:k:eq:weight}. Removing $|s_N|_\epsilon^2$ inside the logarithm
then costs $O(t)$ by \eqref{VI:k:eq:exceptional2}.

Put $\gamma(H)=\log(1+\chi(H)^2)/\log2$. We have
\[
 \partial_c\int\gamma(H)\rho
     =\int\gamma(H)\partial_c\rho-\int\gamma'(H)h\rho
     \leq o(1)
\]
since $\gamma'$ is nonnegative, bounded and supported in
$\mathcal R$, and $h\geq-C$. In fact
$-\gamma'(H)h\leq C\|\gamma'\|_\infty\mathbf{1}_{\mathcal R}$.
The choice of $w$ was made separately at each $c$. Only
the smooth family \eqref{VI:k:eq:ma} occurs in this last
derivative. Its upper bound is uniform for $0\leq c\leq c_0$.
The integral is $o(1)$ at zero, so integration in $c$ gives
\begin{equation}\label{VI:k:eq:lasttail}
           \int_{\{H>R+1\}}\rho=o(1)\qquad(c=c_0).
\end{equation}

\subsection{A second comparison and the two limits}\label{VI:sub:second-comparison-limits}

Fix $c=c_0$. Take a smooth cutoff $0\leq\xi(H)\leq1$ from
zero to one on $[R+1,R+2]$. The measure $\xi(H)\rho+t\,\dd V$
has mass $a_{t,k}>0$. By \eqref{VI:k:eq:lasttail} one can
take $r_t$ with $a_{t,k}\leq r_t^n$ and $r_t\downarrow0$,
uniformly in $k$. For example, take the supremum of these
masses over all indices $k$ and all sequence parameters
at most $t$, and then its $n$-th root. Solve the prescribed
volume equation \cite[Theorem~1, equation~(2)]{k-YauPN},
\cite{k-Yau}. The added $t\,\dd V$ makes the right side strictly
positive and the denominator normalizes its mass to one. Thus
we can take
\[
                  \mu_\beta(v)=
                   \frac{\xi(H)\rho+t\,\dd V}{a_{t,k}},
                   \qquad \sup v=0 .
\]
On the support of $1-\xi$, the factor $\exp(u+c_0H)$ is bounded.
Thus
\[
                    \rho\leq C_R\lambda_\epsilon+r_t^n\mu_\beta(v).
\]
Apply \eqref{VI:k:eq:resmass} with $r=r_t\leq1/2$. The uniform
initial smallness follows since $r_t v+(1-r_t)E\leq0$.
Indeed $H_l\subseteq\{u<-l\}$, whose $\dd V$-measure
decays exponentially by \eqref{VI:k:eq:H} and
\eqref{VI:k:eq:skoda}. H\"older's inequality with the
uniform $L^p$ bound gives the same conclusion with a
smaller exponent for $\lambda_\epsilon$. We obtain
\begin{equation}\label{VI:k:eq:vt}
                     u\geq r_t v+(1-r_t)E-C .
\end{equation}

First fix $t$ and let $k\to\infty$. After passing to a
subsequence, $u,v$ converge in $L^1$ and almost everywhere
to $\beta_t$-psh functions $u_t,v_t$, and $\psi\to\Phi$
almost everywhere. For the last convergence use monotone
$L^1$ convergence of $\max(\Phi,q_t-k)$ to $\Phi$ and the
error bound $1/k$, then pass to a common subsequence. Here
\eqref{VI:k:eq:H} controls the normalization of $u$ and
$\delta\to0$. Each varying envelope satisfies $E\geq q_t$.
Thus \eqref{VI:k:eq:vt} gives, first almost everywhere and
then by the quasi-psh representatives,
\[
               u_t\geq r_t v_t-C_t,\qquad
               \nu(u_t,0)\leq r_t\nu(v_t,0)\leq C r_t .
\]
The last constant is independent of $t$ by \eqref{VI:k:eq:skoda}.
Indeed for normalized $v_t$ a Lelong number greater than
$n/a$ would preclude integrability of $\exp(-a v_t)$
with the normalization of this appendix. One may add a
constant to normalize the supremum without changing that
number.
By Fatou's lemma applied to \eqref{VI:k:eq:ma},
$\int X_t\lambda\leq1$ for
$X_t=\exp((1+c_0)u_t-c_0\Phi)$. With $F=\lambda/\dd V$,
\eqref{VI:k:eq:inverse} and H\"older's inequality give
\[
 \int X_t^s\,\dd V
 \leq\left(\int X_t\lambda\right)^s
      \left(\int F^{-s/(1-s)}\,\dd V\right)^{1-s}<\infty .
\]
Together with \eqref{VI:k:eq:assumedpole} this gives
\[
             \int_{\text{near }0}\exp(a u_t)|z|^{-2b}\dd V
                       <\infty,\qquad
               a=s(1+c_0),\quad b=sc_0\lambda_0>n .
\]
Add a smooth local potential of $\beta_t$ to $u_t$ before
applying the submean inequality to the exponential. The
smooth factor is bounded above and below on a smaller
coordinate ball. On the ball of radius $|z|/2$ about $z$,
every point $y$ satisfies $|z|/2\leq|y|\leq3|z|/2$. Thus
\[
 e^{a u_t(z)}\leq C_t |z|^{-2n}|z|^{2b}
            \int_{\text{near }0} e^{a u_t(y)}|y|^{-2b}\dd V(y).
\]
The additive constant after taking logarithms may depend
on $t$, while the coefficient of $\log|z|^2$ is
$(b-n)/a>0$ independently of $t$. Consequently
$\nu(u_t,0)\geq(b-n)/a$. Letting $t\downarrow0$ contradicts
the upper bound $C r_t$. Metrics with minimal singularities
differ by bounded weights, so this proves
Theorem~\ref{VI:k:thm:metric}.

\clearpage
\markboth{REFERENCES}{REFERENCES}
\renewcommand{\bibliofont}{\fontsize{10pt}{11.7pt}\selectfont}


\begin{thebibliography}{CLNLPT}
\setlength{\itemsep}{3.9pt plus .5pt minus .5pt}
\setlength{\parsep}{0pt}
\raggedright
\interlinepenalty=10000
\bibitem[Amb]{n-AmbroModuli}
F.~Ambro,
\href{https://doi.org/10.1112/S0010437X04001071}{\emph{The moduli
b-divisor of an lc-trivial fibration}}, Compos. Math.
\textbf{141} (2005), 385--403.

\bibitem[And]{And}
A.~Andreotti, \emph{Th\'eor\`emes de d\'ependance alg\'ebrique sur les espaces complexes pseudo-concaves},
Bull. Soc. Math. France \textbf{91} (1963), 1--38.
\doi{10.24033/bsmf.1587}.

\bibitem[AD19]{AD}
C.~Araujo and S.~Druel,
\href{https://ems.press/journals/cmh/articles/16655}{\emph{Characterization of generic
projective space bundles and algebraicity of foliations}},
\href{https://doi.org/10.4171/cmh/475}{Comment. Math. Helv. \textbf{94} (2019), 833--853}.
Numbering as in \href{https://arxiv.org/abs/1711.10174v2}{arXiv:1711.10174v2}.

\bibitem[SGA4]{SGA4}
M.~Artin, A.~Grothendieck and J.-L.~Verdier (dir.),
\emph{Th\'eorie des topos et cohomologie \'etale des sch\'emas},
tome~3, SGA~4, Lecture Notes in Mathematics \textbf{305},
Springer, 1973, \href{https://www.normalesup.org/~forgogozo/SGA4/tomes/tome3.pdf\#page=130}{Exp.~XVI, Corollaire~2.2}.

\bibitem[Aub78]{Aubin78}
T.~Aubin,
\href{https://zbmath.org/0374.53022}{\emph{\'Equations du type
Monge--Amp\`ere sur les vari\'et\'es k\"ahl\'eriennes compactes}},
Bull. Sci. Math. (2) \textbf{102} (1978), 63--95.

\bibitem[Aub]{k-Aubin}
T.~Aubin,
\href{https://doi.org/10.1007/978-3-662-13006-3}{\emph{Some Nonlinear
Problems in Riemannian Geometry}}, Springer, 1998, Chapter~7, pp.~251--288.

\bibitem[BPR13]{BPR}
M.~Baker, S.~Payne and J.~Rabinoff,
\href{https://doi.org/10.1090/conm/605/12113}{\emph{On the structure of non-Archimedean
analytic curves}},
in \emph{Tropical and non-Archimedean geometry}, Contemp. Math. \textbf{605},
Amer. Math. Soc., Providence, RI, 2013, 93--121.
Numbering as in \href{https://arxiv.org/abs/1404.0279v1}{arXiv:1404.0279v1}.

\bibitem[BGL]{n-BGL}
B.~Bakker, H.~Guenancia and C.~Lehn,
\emph{Algebraic
approximation and the decomposition theorem for K\"ahler
Calabi--Yau varieties},
\href{https://doi.org/10.1007/s00222-022-01096-y}{Invent. Math. \textbf{228} (2022), 1255--1308}. \arx{2012.00441v3}.

\bibitem[BL]{n-BL}
B.~Bakker and C.~Lehn,
\emph{The global moduli
theory of symplectic varieties},
\href{https://doi.org/10.1515/crelle-2022-0033}{J. Reine Angew. Math. \textbf{790} (2022), 223--265}. \arx{1812.09748v4}.

\bibitem[Bar26]{Barbosa}
G.~S.~Barbosa,
\href{https://arxiv.org/abs/2605.23749v1}{\emph{Linear spaces of rational integrable
$1$-forms}}, arXiv:2605.23749v1 (2026).

\bibitem[BB72]{BB}
P.~Baum and R.~Bott,
\href{https://doi.org/10.4310/jdg/1214431158}{\emph{Singularities of holomorphic foliations}},
J. Differential Geom. \textbf{7} (1972), 279--342.

\bibitem[Bea96]{Beauville}
A.~Beauville,
\href{https://doi.org/10.1017/CBO9780511623936}{\emph{Complex algebraic surfaces}},
second ed., London Math. Soc. Student Texts \textbf{34},
Cambridge University Press, Cambridge, 1996.

\bibitem[BT82]{BT82}
E.~Bedford and B.~A.~Taylor,
\href{https://doi.org/10.1007/BF02392348}{\emph{A new capacity for plurisubharmonic functions}},
Acta Math. \textbf{149} (1982), 1--40.

\bibitem[BM]{n-BM}
E.~Bierstone and P.~D.~Milman,
\href{https://doi.org/10.2977/PRIMS/1210167338}{\emph{Functoriality
in resolution of singularities}}, Publ. Res. Inst. Math. Sci.
\textbf{44} (2008), 609--639.

\bibitem[BG]{k-FujikiGraphs}
L.~Biliotti and A.~Ghigi,
\emph{Meromorphic limits of
automorphisms},
\href{https://doi.org/10.1007/s00031-020-09551-x}{Transform. Groups \textbf{26} (2021), 1147--1168}. \arx{1901.10724v1}.

\bibitem[BSW]{k-BSW}
J.-M.~Bismut, S.~Shen and Z.~Wei,
\href{https://arxiv.org/abs/2102.08129v2}{\emph{Coherent sheaves,
superconnections, and RRG}}, arXiv:2102.08129v2.
\href{https://doi.org/10.1007/978-3-031-27234-9}{Published as \emph{Coherent sheaves, superconnections, and Riemann--Roch--Grothendieck}, Progr. Math. \textbf{347}, Birkh\"auser, 2023}.

\bibitem[Bou1]{k-BouVolume}
S.~Boucksom,
\emph{On the volume of
a line bundle},
\href{https://doi.org/10.1142/s0129167x02001575}{Internat. J. Math. \textbf{13} (2002), 1043--1063}. \arx{math/0201031v1}.

\bibitem[Bou2]{k-BouZD}
S.~Boucksom,
\href{https://numdam.org/articles/10.1016/j.ansens.2003.04.002/}{\emph{Divisorial
Zariski decompositions on compact complex manifolds}},
Ann. Sci. \'Ecole Norm. Sup. (4) \textbf{37} (2004), 45--76.

\bibitem[BDPP]{BDPP}
S.~Boucksom, J.-P.~Demailly, M.~P\u{a}un and T.~Peternell,
\emph{The pseudo-effective cone of a compact
K\"ahler manifold and varieties of negative Kodaira dimension},
\href{https://doi.org/10.1090/s1056-3911-2012-00574-8}{J. Algebraic Geom. \textbf{22} (2013), 201--248}. \arx{math/0405285v1}.

\bibitem[BEGZ]{k-BEGZ}
S.~Boucksom, P.~Eyssidieux, V.~Guedj and A.~Zeriahi,
\emph{Monge--Amp\`ere equations in big
cohomology classes},
\href{https://doi.org/10.1007/s11511-010-0054-7}{Acta Math. \textbf{205} (2010), 199--262}. \arx{0812.3674v2}.

\bibitem[Bru97]{BrIndices}
M.~Brunella,
\href{https://doi.org/10.5565/PUBLMAT_41297_17}{\emph{Some remarks on indices of holomorphic vector fields}},
Publ. Mat. \textbf{41} (1997), 527--544.

\bibitem[Bud]{Bud}
N.~Budur, \emph{On Hodge spectrum and multiplier ideals},
\href{https://doi.org/10.1007/s00208-003-0450-9}{Math. Ann. \textbf{327} (2003), 257--270}. \arx{math/0210254v2}.

\bibitem[CS82]{CS}
C.~Camacho and P.~Sad,
\href{https://doi.org/10.2307/2007013}{\emph{Invariant varieties through singularities of holomorphic vector fields}},
Ann. of Math. (2) \textbf{115} (1982), 579--595.

\bibitem[Cam80]{k-FujikiCycles}
F.~Campana,
\href{https://doi.org/10.1007/BF01420277}{\emph{Alg\'ebricit\'e et compacit\'e dans l'espace des cycles d'un
espace analytique complexe}}, Math. Ann. \textbf{251} (1980), 7--18.

\bibitem[Cam04]{k-Campana}
F.~Campana,
\href{https://arxiv.org/abs/math/0110051v9}{\emph{Special varieties
and classification theory}}, arXiv:math/0110051v9, in particular
Theorem~7.10 in the preprint.
\href{https://doi.org/10.5802/aif.2027}{Published as \emph{Orbifolds, special varieties and classification theory}, Ann. Inst. Fourier (Grenoble) \textbf{54} (2004), 499--630}.

\bibitem[Cam26]{n-Cam26}
F.~Campana,
\href{https://arxiv.org/abs/2605.19713v2}{\emph{Bogomolov decomposition
and compact K\"ahler manifolds of algebraic dimension zero}},
arXiv:2605.19713v2.

\bibitem[CCE]{k-CCE}
F.~Campana, B.~Claudon and P.~Eyssidieux,
\emph{Repr\'esentations
lin\'eaires des groupes k\"ahl\'eriens : factorisations et conjecture
de Shafarevich lin\'eaire},
\href{https://doi.org/10.1112/s0010437x14007751}{Compos. Math. \textbf{151} (2015), 351--376}. \arx{1302.5016v3}.

\bibitem[CDV]{k-CDV}
F.~Campana, J.-P.~Demailly and M.~Verbitsky,
\emph{Compact K\"ahler
3-manifolds without non-trivial subvarieties},
\href{https://doi.org/10.14231/ag-2014-007}{Algebr. Geom. \textbf{1} (2014), 131--139}. \arx{1304.7891v2}.

\bibitem[COP]{k-COP}
F.~Campana, K.~Oguiso and T.~Peternell,
\emph{Non-algebraic
hyperk\"ahler manifolds},
\href{https://doi.org/10.4310/jdg/1292940689}{J. Differential Geom. \textbf{85} (2010), 397--424}. \arx{0804.1682v1}.

\bibitem[Can04]{Cano}
F.~Cano,
\href{https://annals.math.princeton.edu/wp-content/uploads/annals-v160-n3-p03.pdf}{\emph{Reduction
of the singularities of codimension one singular foliations in dimension three}},
Ann. of Math. (2) \textbf{160} (2004), 907--1011.

\bibitem[CC92]{CC92}
F.~Cano and D.~Cerveau,
\href{https://doi.org/10.1007/BF02392757}{\emph{Desingularization of
non-dicritical holomorphic foliations and existence of separatrices}},
Acta Math. \textbf{169} (1992), 1--103.

\bibitem[CDM]{k-CDM}
J.~Cao, Y.~Deng and S.~Matsumura,
\href{https://arxiv.org/abs/2609.05154v1}{\emph{A flatness criterion for
pseudo-effective sheaves on compact K\"ahler spaces}}, arXiv:2609.05154v1.

\bibitem[CP17]{CaoPaun}
J.~Cao and M.~P\u{a}un, \href{https://arxiv.org/abs/1504.01095v3}{\emph{Kodaira dimension of algebraic fiber spaces over abelian varieties}},
\href{https://doi.org/10.1007/s00222-016-0672-6}{Invent. Math. \textbf{207} (2017), 345--387}.

\bibitem[CP26]{CPext}
J.~Cao and M.~P\u{a}un, \href{https://arxiv.org/abs/2611.03225v1}{\emph{Human variations on AI mathematics}},
arXiv:2611.03225v1.

\bibitem[Car]{Car}
H.~Cartan, \emph{Faisceaux analytiques sur les vari\'et\'es de Stein},
S\'eminaire Henri Cartan \textbf{4} (1951--52),
\href{https://www.numdam.org/item/SHC_1951-1952__4__A18_0/}{Expos\'e 18}
and \href{https://www.numdam.org/item/SHC_1951-1952__4__A19_0/}{Expos\'e 19}
(\emph{D\'emonstration des th\'eor\`emes fondamentaux}).

\bibitem[CKS]{n-CKS}
E.~Cattani, A.~Kaplan and W.~Schmid,
\href{https://doi.org/10.2307/1971333}{\emph{Degeneration of
Hodge structures}}, Ann. of Math. (2) \textbf{123} (1986),
457--535.

\bibitem[Cer13]{Cerveau}
D.~Cerveau,
\href{https://arxiv.org/abs/1201.6165v2}{\emph{Codimension one holomorphic foliations on
$\PP^n_{\CC}$: problems in complex geometry}},
\href{https://doi.org/10.1007/s13398-012-0087-1}{Rev. R. Acad. Cienc. Exactas F\'is. Nat. Ser.
A Mat. RACSAM \textbf{107} (2013), 69--77}.

\bibitem[CLN13]{CLNPisa}
D.~Cerveau and A.~Lins Neto,
\href{https://www.numdam.org/item/ASNSP_2013_5_12_1_1_0.pdf}{\emph{A structural
theorem for codimension-one foliations on $\PP^n$, $n\geq3$,
with an application to degree-three foliations}},
Ann. Sc. Norm. Super. Pisa Cl. Sci. (5) \textbf{12} (2013), 1--41.

\bibitem[CLNLPT]{GV}
D.~Cerveau, A.~Lins Neto, F.~Loray, J.~V.~Pereira and F.~Touzet,
\href{https://arxiv.org/abs/math/0406293v2}{\emph{Complex codimension
one singular foliations and Godbillon--Vey sequences}},
\href{https://doi.org/10.17323/1609-4514-2007-7-1-21-54}{Mosc. Math. J. \textbf{7} (2007), 21--54}.
Numbering as in arXiv:math/0406293v2.

\bibitem[CW24]{CW}
X.~Chen and R.~A.~Wentworth,
\emph{A Donaldson--Uhlenbeck--Yau theorem for normal
varieties and semistable bundles on degenerating families},
\href{https://doi.org/10.1007/s00208-023-02565-2}{Math. Ann. \textbf{388} (2024), 1903--1935}. \arx{2108.06741v3}. \href{https://doi.org/10.1007/s00208-023-02586-x}{Correction to Corollary~1.7, ibid., 3319}.

\bibitem[CM]{ChenMor}
H.~Chen and A.~Moriwaki, \href{https://link.springer.com/book/10.1007/978-981-15-1728-0}{\emph{Arakelov Geometry over Adelic Curves}}, Springer, 2020.
Section numbers refer to \href{https://webusers.imj-prg.fr/~huayi.chen/Recherche/adelic_curve.pdf}{version~1.2, October 2019}.

\bibitem[CLPT]{CLPT}
B.~Claudon, F.~Loray, J.~V.~Pereira and F.~Touzet,
\emph{Compact leaves of codimension one holomorphic foliations on
projective manifolds}, Ann. Sci. \'Ec. Norm. Sup\'er. (4)
\textbf{51} (2018), 1457--1506. \doi{10.24033/asens.2379}.

\bibitem[CT]{k-CT}
T.~C.~Collins and V.~Tosatti,
\emph{Restricted volumes
on K\"ahler manifolds},
\href{https://doi.org/10.5802/afst.1708}{Ann. Fac. Sci. Toulouse Math. (6) \textbf{31} (2022), 907--947}. \arx{1608.07089v2}.

\bibitem[Con]{Conrad}
B.~Conrad, \href{https://math.stanford.edu/~conrad/248APage/handouts/algclosurecomp.pdf}{\emph{Completion of algebraic closure}},
Math 248A, Stanford University, Theorem~1.1.

\bibitem[CLP22]{CLP}
R.~Constant da Costa, R.~Lizarbe and J.~V.~Pereira,
\href{https://arxiv.org/abs/2102.10608v2}{\emph{Codimension one foliations of degree three on
projective spaces}},
\href{https://doi.org/10.1016/j.bulsci.2021.103092}{Bull. Sci. Math. \textbf{174} (2022),
article 103092}.

\bibitem[CL19]{CL}
M.~Corr\^ea and F.~Louren\c{c}o,
\emph{Determination of Baum--Bott residues of higher
codimensional foliations},
\href{https://doi.org/10.4310/ajm.2019.v23.n3.a8}{Asian J. Math. \textbf{23} (2019), 527--538}. \arx{1612.05787v2}.

\bibitem[Dar78]{Darboux}
G.~Darboux,
\href{https://www.numdam.org/item/BSMA_1878_2_2_1_60_1/}{\emph{M\'emoire sur les \'equations diff\'erentielles alg\'ebriques du premier ordre et du premier degr\'e}},
Bull. Sci. Math. Astronom. (2) \textbf{2} (1878), 60--96.

\bibitem[DO1]{k-DOI}
O.~Das and W.~Ou,
\emph{On the log abundance
for compact K\"ahler 3-folds},
\href{https://doi.org/10.1007/s00229-023-01467-6}{Manuscripta Math. \textbf{173} (2024), 341--404}. \arx{2201.01202v3}.

\bibitem[DO2]{k-DOII}
O.~Das and W.~Ou,
\emph{On the log abundance
for compact K\"ahler threefolds II},
\href{https://doi.org/10.1112/plms.70141}{Proc. Lond. Math. Soc. (3) \textbf{132} (2026), e70141}. \arx{2306.00671v4}.

\bibitem[Das]{k-SDas}
S.~Das,
\href{https://arxiv.org/abs/2604.28085v2}{\emph{Abundance for
semi log canonical compact K\"ahler threefolds}}, arXiv:2604.28085v2.

\bibitem[Del71]{DelH}
P.~Deligne,
\href{https://www.numdam.org/item/PMIHES_1971__40__5_0/}{\emph{Th\'eorie de Hodge, II}},
Publ. Math. IH\'ES \textbf{40} (1971), 5--57.

\bibitem[Del06]{Deligne}
P.~Deligne,
\href{https://www.claymath.org/wp-content/uploads/2022/06/hodge.pdf}{\emph{The Hodge conjecture}},
in \emph{The Millennium Prize Problems}, Clay Mathematics Institute,
2006.

\bibitem[Dem92]{k-DemReg}
J.-P.~Demailly,
\href{https://www-fourier.univ-grenoble-alpes.fr/~demailly/manuscripts/regularization.pdf}{\emph{Regularization
of closed positive currents and intersection theory}},
J. Algebraic Geom. \textbf{1} (1992), 361--409.

\bibitem[Dem96]{k-DemLtwo}
J.-P.~Demailly,
\href{https://arxiv.org/abs/alg-geom/9410022v3}{\emph{$L^2$
vanishing theorems for positive line bundles and adjunction theory}},
\href{https://doi.org/10.1007/bfb0094302}{CIME lectures, Cetraro, 1994, Lecture Notes in Math. \textbf{1646} (1996), 1--97}.
Numbering as in \href{https://arxiv.org/abs/alg-geom/9410022v3}{arXiv:alg-geom/9410022v3}.

\bibitem[Dem12]{Dem}
J.-P.~Demailly, \emph{Complex Analytic and Differential Geometry},
\href{https://www-fourier.univ-grenoble-alpes.fr/~demailly/manuscripts/agbook.pdf}{online monograph}, version of June 21, 2012.

\bibitem[DK]{k-DK}
J.-P.~Demailly and J.~Koll\'ar,
\href{https://numdam.org/item/ASENS_2001_4_34_4_525_0/}{\emph{Semi-continuity
of complex singularity exponents and K\"ahler--Einstein metrics
on Fano orbifolds}}, Ann. Sci. \'Ecole Norm. Sup. (4)
\textbf{34} (2001), 525--556.

\bibitem[DP]{k-DP}
J.-P.~Demailly and M.~P\u{a}un,
\emph{Numerical
characterization of the K\"ahler cone of a compact K\"ahler
manifold},
\href{https://doi.org/10.4007/annals.2004.159.1247}{Ann. of Math. (2) \textbf{159} (2004), 1247--1274}. \arx{math/0105176v2}.

\bibitem[DPS]{k-DPS}
J.-P.~Demailly, T.~Peternell and M.~Schneider,
\emph{Pseudo-effective line
bundles on compact K\"ahler manifolds},
\href{https://doi.org/10.1142/S0129167X01000861}{Internat. J. Math. \textbf{12} (2001), 689--741}. \arx{math/0006205v2}.

\bibitem[Den]{n-Deng}
Y.~Deng, with an appendix by D.~Abramovich,
\href{https://doi.org/10.4171/JEMS/1152}{\emph{On the
hyperbolicity of base spaces for maximally variational families
of smooth projective varieties}}, J. Eur. Math. Soc.
\textbf{24} (2022), 2315--2359.

\bibitem[DN]{n-DN}
T.-C.~Dinh and V.-A.~Nguy\^en,
\emph{The mixed
Hodge--Riemann bilinear relations for compact K\"ahler manifolds},
\href{https://doi.org/10.1007/s00039-006-0572-9}{Geom. Funct. Anal. \textbf{16} (2006), 838--849}. \arx{math/0501449v2}.

\bibitem[Dou]{Dou}
A.~Douady, \emph{Le probl\`eme des modules pour les sous-espaces analytiques
compacts d'un espace analytique donn\'e}, Ann. Inst. Fourier
\textbf{16} (1966), no.~1, 1--95. \doi{10.5802/aif.226}.

\bibitem[EM]{k-EM}
P.~Engel and M.~Mauri,
\href{https://arxiv.org/abs/2610.12277v2}{\emph{Hyperk\"ahler SYZ
conjecture}}, arXiv:2610.12277v2.

\bibitem[EV92]{EV92}
H.~Esnault and E.~Viehweg,
\href{https://page.mi.fu-berlin.de/esnault/books/esvibuch.pdf}{\emph{Lectures on vanishing theorems}},
Birkh\"auser, Basel, 1992.

\bibitem[FF79]{FischFor}
G.~Fischer and O.~Forster,
\href{https://doi.org/10.1515/crll.1979.306.88}{\emph{Ein Endlichkeitssatz f\"ur Hyperfl\"achen auf kompakten komplexen R\"aumen}},
J. Reine Angew. Math. \textbf{306} (1979), 88--93.

\bibitem[FO]{FuOu}
X.~Fu and W.~Ou, \href{https://arxiv.org/abs/2511.03530v1}{\emph{Orbifold Bogomolov--Gieseker inequalities on compact K\"ahler varieties}}, arXiv:2511.03530v1.

\bibitem[Fuj78]{n-FujD}
A.~Fujiki,
\href{https://doi.org/10.2977/PRIMS/1195189279}{\emph{Closedness
of the Douady spaces of compact K\"ahler spaces}},
Publ. Res. Inst. Math. Sci. \textbf{14} (1978), 1--52.

\bibitem[Fuj82]{FujCycle82}
A.~Fujiki,
\href{https://doi.org/10.1017/S002776300001970X}{\emph{On the Douady space of a compact complex space in the category $\mathcal C$}},
Nagoya Math. J. \textbf{85} (1982), 189--211.

\bibitem[Fuj2]{k-FujikiRelative}
A.~Fujiki,
\href{https://ems.press/content/serial-article-files/42145?nt=1}{\emph{Relative
algebraic reduction and relative Albanese map for a fiber space
in \textit{C}}}, Publ. Res. Inst. Math. Sci. \textbf{19}
(1983), 207--236.

\bibitem[Fuj]{n-FujA}
O.~Fujino,
\href{https://arxiv.org/abs/2201.11315v1}{\emph{Minimal model
program for projective morphisms between complex analytic spaces}},
arXiv:2201.11315v1.

\bibitem[Fuj1]{k-FujAd}
O.~Fujino,
\href{https://arxiv.org/abs/2506.00760v2}{\emph{On finiteness of
relative log pluricanonical representations}}, arXiv:2506.00760v2.

\bibitem[FG]{n-FG}
O.~Fujino and Y.~Gongyo,
\emph{Log pluricanonical
representations and the abundance conjecture},
\href{https://doi.org/10.1112/s0010437x13007495}{Compos. Math. \textbf{150} (2014), 593--620}. \arx{1104.0361v3}.

\bibitem[Ghy00]{Ghys}
\'E.~Ghys,
\href{https://doi.org/10.1007/BF02904228}{\emph{\`A propos d'un th\'eor\`eme de J.-P. Jouanolou concernant les feuilles ferm\'ees des feuilletages holomorphes}},
Rend. Circ. Mat. Palermo (2) \textbf{49} (2000), 175--180.

\bibitem[GSV91]{GSV}
X.~G\'omez-Mont, J.~Seade and A.~Verjovsky,
\href{https://doi.org/10.1007/BF01445237}{\emph{The index of a holomorphic flow with an isolated singularity}},
Math. Ann. \textbf{291} (1991), 737--751.

\bibitem[GK]{k-GrafK}
P.~Graf and T.~Kirschner,
\href{https://doi.org/10.5802/aif.3326}{\emph{Finite quotients of
three-dimensional complex tori}}, Ann. Inst. Fourier (Grenoble)
\textbf{70} (2020), 881--914.

\bibitem[Gra60]{k-Gra}
H.~Grauert,
\href{https://www.numdam.org/articles/10.1007/BF02684746/}{\emph{Ein
Theorem der analytischen Garbentheorie und die Modulr\"aume
komplexer Strukturen}}, Publ. Math. Inst. Hautes \'Etudes Sci.
\textbf{5} (1960), 5--64, \S6, Hauptsatz~I.

\bibitem[Gra62]{Gra}
H.~Grauert, \emph{\"Uber Modifikationen und exzeptionelle analytische
Mengen}, Math. Ann. \textbf{146} (1962), 331--368.
\doi{10.1007/BF01441136}.

\bibitem[GKP16]{GGKP}
D.~Greb, S.~Kebekus and T.~Peternell,
\emph{\'Etale fundamental groups of Kawamata log terminal spaces, flat sheaves, and quotients of Abelian varieties},
\href{https://doi.org/10.1215/00127094-3450859}{Duke Math. J. \textbf{165} (2016), 1965--2004}. \arx{1307.5718v3}.

\bibitem[Gri70]{Griff}
P.~A.~Griffiths,
\href{https://doi.org/10.1007/BF02684654}{\emph{Periods of integrals on algebraic manifolds, III (Some global differential-geometric properties of the period mapping)}},
Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{38} (1970), 125--180.

\bibitem[GS]{n-GS}
P.~Griffiths and W.~Schmid,
\href{https://doi.org/10.1007/BF02392390}{\emph{Locally homogeneous
complex manifolds}}, Acta Math. \textbf{123} (1969), 253--302.

\bibitem[EGA]{EGA}
A.~Grothendieck, with J.~Dieudonn\'e,
\href{https://www.numdam.org/item/PMIHES_1966__28__5_0/}{\emph{\'El\'ements de
g\'eom\'etrie alg\'ebrique : IV. \'Etude locale des sch\'emas et des morphismes de
sch\'emas, Troisi\`eme partie}}, Publ. Math. IH\'ES \textbf{28} (1966), 5--255.

\bibitem[Gue]{Gue}
H.~Guenancia, \href{https://arxiv.org/abs/2509.10053v3}{\emph{Beauville--Bogomolov decomposition for klt varieties}}, arXiv:2509.10053v3.

\bibitem[GZ]{k-GZ}
V.~Guedj and A.~Zeriahi,
\emph{Intrinsic capacities
on compact K\"ahler manifolds},
\href{https://doi.org/10.1007/bf02922247}{J. Geom. Anal. \textbf{15} (2005), 607--639}. \arx{math/0401302v2}.

\bibitem[HLX]{n-HLX}
C.~Hacon, Y.~Li and L.~Xie,
\href{https://arxiv.org/abs/2608.20588v2}{\emph{Fujiki class C
varieties and a K\"ahler criterion}}, arXiv:2608.20588v2.

\bibitem[HPS]{k-HPS}
C.~D.~Hacon, M.~Popa and C.~Schnell,
\emph{Algebraic fiber
spaces over abelian varieties: around a recent theorem by Cao
and P\u{a}un},
\href{https://doi.org/10.1090/conm/712/14346}{in \emph{Local and global methods in algebraic geometry}, Contemp. Math. \textbf{712}, Amer. Math. Soc., 2018, 143--195}. \arx{1611.08768v2}.

\bibitem[HW]{k-HW}
C.~Hacon and P.~Wang,
\href{https://arxiv.org/abs/2611.29683v1}{\emph{Termination of the
K\"ahler MMP with scaling}}, arXiv:2611.29683v1.

\bibitem[HX]{k-HX}
C.~Hacon and L.~Xie,
\href{https://arxiv.org/abs/2607.24986v2}{\emph{On the K\"ahler MMP and
the transcendental base-point-free theorem}}, arXiv:2607.24986v2.

\bibitem[Has]{k-Hashizume}
K.~Hashizume,
\emph{Log Iitaka conjecture
for abundant log canonical fibrations},
\href{https://doi.org/10.3792/pjaa.96.017}{Proc. Japan Acad. Ser. A Math. Sci. \textbf{96} (2020), 87--92}. \arx{1902.10923v2}.

\bibitem[Hir]{n-Hir}
H.~Hironaka,
\href{https://doi.org/10.2307/2373721}{\emph{Flattening theorem
in complex-analytic geometry}}, Amer. J. Math. \textbf{97}
(1975), 503--547.

\bibitem[HJL]{k-HJL}
Z.~Hu, Y.~Ji and K.~Liu,
\href{https://arxiv.org/abs/2612.25116v1}{\emph{Log abundance via
pluricanonical nonvanishing}}, arXiv:2612.25116v1.

\bibitem[Huy]{k-Huy}
D.~Huybrechts,
\emph{The K\"ahler cone
of a compact hyperk\"ahler manifold},
\href{https://doi.org/10.1007/s00208-003-0433-x}{Math. Ann. \textbf{326} (2003), 499--513}. \arx{math/9909109v2}.

\bibitem[Jou78]{Jouanolou}
J.-P.~Jouanolou,
\href{https://doi.org/10.1007/BF01351428}{\emph{Hypersurfaces solutions d'une \'equation de Pfaff analytique}},
Math. Ann. \textbf{232} (1978), 239--245.

\bibitem[Jou79]{JouBook}
J.-P.~Jouanolou,
\href{https://doi.org/10.1007/BFb0063393}{\emph{\'Equations de Pfaff alg\'ebriques}},
Lecture Notes in Mathematics \textbf{708}, Springer, 1979.

\bibitem[Kaw81]{Kaw81}
Y.~Kawamata, \href{https://www.numdam.org/article/CM_1981__43_2_253_0.pdf}{\emph{Characterization of abelian varieties}},
Compos. Math. \textbf{43} (1981), 253--276.

\bibitem[KS]{k-KS}
S.~Kebekus and C.~Schnell,
\emph{Extending holomorphic
forms from the regular locus of a complex space to a resolution
of singularities},
\href{https://doi.org/10.1090/jams/962}{J. Amer. Math. Soc. \textbf{34} (2021), 315--368}. \arx{1811.03644v4}.

\bibitem[Kob87]{Kobayashi}
S.~Kobayashi,
\href{https://www.mathsoc.jp/assets/pdf/publications/pubmsj/Vol15.pdf}{\emph{Differential
geometry of complex vector bundles}},
Publ. Math. Soc. Japan \textbf{15}, Iwanami Shoten, Tokyo, and Princeton University Press,
Princeton, NJ, 1987.

\bibitem[Kod60]{Kod60}
K.~Kodaira,
\href{https://doi.org/10.2307/1969881}{\emph{On compact complex analytic surfaces, I}},
Ann. of Math. (2) \textbf{71} (1960), 111--152.

\bibitem[Koi17]{Knodes}
T.~Koike, \emph{Ueda theory for compact curves with nodes},
Indiana Univ. Math. J. \textbf{66} (2017), 845--876. \doi{10.1512/iumj.2017.66.6038}.
Numbering and statements here refer to \arx{1507.00109v1} (2015).

\bibitem[KoiF]{Kformal}
T.~Koike, \emph{Formal principle for line bundles on neighborhoods of
an analytic subset of a compact K\"ahler manifold},
\arx{2409.20367v3} (2026).

\bibitem[Koi26]{Klin}
T.~Koike, \emph{Ueda-type linearization for singular curves},
\arx{2612.09133v1} (2026).

\bibitem[KO]{KO}
T.~Koike and N.~Ogawa, \emph{On the neighborhood of a torus leaf
and dynamics of holomorphic foliations}, Tohoku Math. J. (2)
\textbf{77} (2025), 421--443. \doi{10.2748/tmj.20231108}.
\arx{1808.10219v4}.

\bibitem[KT]{KT}
T.~Koike and M.~Takakura, \emph{Pseudoconvexity and Pseudoconcavity
of Divisor Neighborhoods and Ueda Theory}, \arx{2612.26812v1} (2026).

\bibitem[KU]{KU}
T.~Koike and T.~Uehara, \emph{Neighborhood of a rational curve with
an ordinary cusp}, \arx{2407.01877v1} (2024).

\bibitem[Kol]{n-Kol}
J.~Koll\'ar,
\emph{Sources of log
canonical centers},
\href{https://doi.org/10.2969/aspm/07010029}{in \emph{Minimal models and extremal rays (Kyoto, 2011)}, Adv. Stud. Pure Math. \textbf{70}, Math. Soc. Japan, 2016, 29--48}. \arx{1107.2863v3}.

\bibitem[Kol98]{Kolodziej}
S.~Ko\l odziej,
\href{https://doi.org/10.1007/BF02392879}{\emph{The complex Monge--Amp\`ere equation}},
Acta Math. \textbf{180} (1998), 69--117.

\bibitem[Kra75]{Krasnov}
V.~A.~Krasnov,
\href{https://www.mathnet.ru/eng/mzm7230}{\emph{Compact complex manifolds without meromorphic functions}},
Mat. Zametki \textbf{17} (1975), 119--122 (Russian).
English translation in
\href{https://doi.org/10.1007/BF01093846}{Math. Notes \textbf{17} (1975), 69--71}.

\bibitem[Kum08]{Kumar}
A.~Kumar,
\href{https://ocw.mit.edu/courses/18-727-topics-in-algebraic-geometry-algebraic-surfaces-spring-2008/3d867f3ce99fa44cc12a6e39cd48177a_lect10.pdf}{\emph{Algebraic
surfaces, Lecture~10}},
MIT OpenCourseWare, 18.727, Spring 2008.

\bibitem[Lie78]{Lieberman}
D.~I.~Lieberman,
\href{https://doi.org/10.1007/BFb0064399}{\emph{Compactness of the Chow scheme: Applications to automorphisms and deformations of K\"ahler manifolds}},
in \emph{Fonctions de plusieurs variables complexes III}, Lecture Notes in Mathematics \textbf{670}, Springer, 1978, 140--186.

\bibitem[LBPRT]{LBPRT}
F.~Lo Bianco, J.~V.~Pereira, E.~Rousseau and F.~Touzet,
\emph{Rational endomorphisms of codimension
one holomorphic foliations},
\href{https://doi.org/10.1515/crelle-2022-0023}{J. Reine Angew. Math. \textbf{789} (2022), 43--101}. \arx{2007.12541v2}.

\bibitem[LPT20]{LPT-def}
F.~Loray, J.~V.~Pereira and F.~Touzet,
\emph{Deformation of rational curves along
foliations},
\href{https://doi.org/10.2422/2036-2145.201712_010}{Ann. Sc. Norm. Super. Pisa Cl. Sci. (5) \textbf{21} (2020), 1315--1331}. \arx{1712.08330v1}.

\bibitem[LPT18]{LPT-K}
F.~Loray, J.~V.~Pereira and F.~Touzet, \emph{Singular foliations with
trivial canonical class}, \href{https://doi.org/10.1007/s00222-018-0806-0}{Invent. Math. \textbf{213} (2018),
1327--1380}. \arx{1107.1538v6}.

\bibitem[Mag]{k-Mag}
J.~I.~Magn\'usson,
\href{https://www.ruhr-uni-bochum.de/imperia/md/content/mathematik/lehrstuhl-ii/cyclespace.pdf}{\emph{Lectures
on cycle spaces}}, Ruhr-Universit\"at Bochum, 2004, \S\S11.1--11.2.

\bibitem[MP]{MP}
W.~Mendson and J.~V.~Pereira,
\emph{Codimension one foliations in positive
characteristic},
\href{https://doi.org/10.1017/s1474748023000361}{J. Inst. Math. Jussieu \textbf{23} (2024), 1705--1750}. \arx{2207.08957v2}.

\bibitem[Mil08]{Milne-AV}
J.~S.~Milne, \href{https://www.jmilne.org/math/CourseNotes/AV.pdf}{\emph{Abelian varieties}},
course notes, version 2.0 (2008), I, \S5 and III, \S\S1--4.

\bibitem[Mil13]{Milne}
J.~S.~Milne,
\href{https://www.jmilne.org/math/CourseNotes/LEC.pdf}{\emph{Lectures
on \'etale cohomology}}, version 2.21 (2013).

\bibitem[Mor]{MoriHeight}
A.~Moriwaki, \emph{Arithmetic height functions over finitely generated fields}, \href{https://doi.org/10.1007/s002220050358}{Invent. Math. \textbf{140} (2000), 101--142}. \arx{math/9809016v2}.

\bibitem[Nad90]{Nadel}
A.~M.~Nadel,
\href{https://annals.math.princeton.edu/1990/132-3/p04}{\emph{Multiplier ideal sheaves and K\"ahler--Einstein metrics of positive scalar curvature}},
Ann. of Math. (2) \textbf{132} (1990), 549--596.

\bibitem[Nam]{k-Nam}
Y.~Namikawa,
\emph{Projectivity
criterion of Moishezon spaces and density of projective
symplectic varieties},
\href{https://doi.org/10.1142/s0129167x02001277}{Internat. J. Math. \textbf{13} (2002), 125--135}. \arx{math/0101019v6}.

\bibitem[Nee]{Neeman}
A.~Neeman, \emph{Ueda theory: theorems and problems}, Mem. Amer. Math. Soc. \textbf{81} (1989), no.~415, vi+123 pp. \doi{10.1090/memo/0415}.

\bibitem[Nit06]{Nitsure}
N.~Nitsure,
\emph{Construction of Hilbert and Quot schemes},
\href{https://doi.org/10.1090/surv/123/05}{in \emph{Fundamental algebraic geometry}, Math. Surveys Monogr. \textbf{123}, Amer. Math. Soc., 2006, 107--137}. \arx{math/0504590v1}.

\bibitem[O1]{k-OAIOrb}
OpenAI,
\href{https://github.com/openai/math/blob/main/preprints/Orbifold-and-logarithmic-Iitaka-subadditivity-September-26-2026/paper.pdf}{\emph{Orbifold
and logarithmic Iitaka subadditivity}}, OpenAI Math Release
preprint, 26 September 2026.

\bibitem[O2]{k-OAILog}
OpenAI,
\href{https://github.com/openai/math/blob/main/preprints/Log-abundance-for-compact-Kahler-spaces-under-logarithmic-Iitaka-subadditivity-October-6-2026/main.pdf}{\emph{Log
abundance for compact K\"ahler spaces under logarithmic Iitaka
subadditivity}}, OpenAI Math Release preprint, 6 October 2026.

\bibitem[O3]{k-OAINum}
OpenAI,
\href{https://github.com/openai/math/blob/main/preprints/Numerical-semiampleness-of-nef-adjoint-classes-on-compact-Kahler-manifolds-October-6-2026/numerical-generalized-abundance.pdf}{\emph{Numerical
semiampleness of nef adjoint classes on compact K\"ahler manifolds}},
OpenAI Math Release preprint, 6 October 2026.

\bibitem[O4]{k-OAICB}
OpenAI,
\href{https://github.com/openai/math/blob/main/preprints/Conditional-good-minimal-models-for-compact-Kahler-fourfolds-October-6-2026/paper.pdf}{\emph{Conditional
good minimal models for compact K\"ahler fourfolds}},
OpenAI Math Release preprint, 6 October 2026.

\bibitem[O5]{n-OAIBL}
OpenAI,
\href{https://github.com/openai/math/blob/main/preprints/Abundance-after-nonvanishing-for-compact-Kahler-fourfolds-September-27-2026/paper.pdf}{\emph{Abundance
after nonvanishing for compact K\"ahler fourfolds}}, OpenAI
Math Release preprint, 27 September 2026.

\bibitem[O6]{k-OAIChar}
OpenAI,
\href{https://github.com/openai/math/blob/main/preprints/Log-abundance-in-characteristic-zero-September-24-2026/paper.pdf}{\emph{Log
abundance in characteristic zero}}, OpenAI Math Release preprint,
24 September 2026.

\bibitem[O7]{OAIgen}
OpenAI, \href{https://github.com/openai/math/blob/main/preprints/Minimal-models-and-Mori-fibre-spaces-for-generalized-log-canonical-Q-pairs-September-24-2026/paper.pdf}{\emph{Minimal models and Mori fibre spaces
for generalized log canonical $\QQ$-pairs}}, OpenAI Math Release
preprint, 24 September 2026.

\bibitem[O8]{OAIfour}
OpenAI, \href{https://github.com/openai/math/blob/main/preprints/Finite-ordinary-minimal-model-programs-on-compact-Kahler-fourfolds-October-6-2026/paper.pdf}{\emph{Finite ordinary minimal model programs
on compact K\"ahler fourfolds}}, OpenAI Math Release preprint,
6 October 2026.

\bibitem[O9]{OAImet}
OpenAI, \href{https://github.com/openai/math/blob/main/preprints/Minimal-metrics-and-interior-injectivity-for-nef-adjoints-September-27-2026/paper.pdf}{\emph{Minimal metrics and interior injectivity
for nef adjoints}}, OpenAI Math Release preprint, 27 September
2026.

\bibitem[Ou]{k-Ou}
W.~Ou,
\href{https://arxiv.org/abs/2501.18088v1}{\emph{A characterization of
uniruled compact K\"ahler manifolds}}, arXiv:2501.18088v1.

\bibitem[Per01]{PereiraVector}
J.~V.~Pereira,
\href{https://www.numdam.org/articles/10.5802/aif.1858/}{\emph{Vector fields, invariant
varieties and linear systems}},
Ann. Inst. Fourier (Grenoble) \textbf{51} (2001), 1385--1405.

\bibitem[Per02]{PereiraPos}
J.~V.~Pereira,
\href{https://w3.impa.br/~jvp/positiva.pdf}{\emph{Invariant hypersurfaces for positive characteristic vector fields}},
\href{https://doi.org/10.1016/S0022-4049(01)00150-5}{J. Pure Appl. Algebra \textbf{171} (2002), 295--301}.

\bibitem[Per17]{Oberwolfach}
J.~V.~Pereira,
\href{https://ems.press/content/serial-article-files/46702\#page=10}{\emph{Holonomy
representation of quasi-projective leaves}}, in \emph{Komplexe Analysis},
Oberwolfach Report 39/2017, Conjecture~1, p.~2436.

\bibitem[Per19]{PereiraSep}
J.~V.~Pereira,
\href{https://arxiv.org/abs/1801.03280v1}{\emph{Algebraic separatrices for non-dicritical
foliations on projective spaces of dimension at least four}},
\href{https://doi.org/10.1007/s13398-018-0569-x}{Rev. R. Acad. Cienc. Exactas F\'is. Nat. Ser.
A Mat. RACSAM \textbf{113} (2019), 3921--3929}.

\bibitem[Per24]{PereiraForms}
J.~V.~Pereira,
\emph{Closed meromorphic $1$-forms},
in \href{https://doi.org/10.1007/978-3-031-52481-3_9}{\emph{Handbook of geometry and topology
of singularities V: Foliations}},
Springer, Cham, 2024, 447--499. Numbering as in
\href{https://arxiv.org/abs/2206.09745v3}{arXiv:2206.09745v3}.

\bibitem[PT]{PT}
J.~V.~Pereira and O.~Thom,
\emph{On the formal principle for curves on projective surfaces},
Math. Ann. \textbf{381} (2021), 1869--1883.
\doi{10.1007/s00208-020-02085-3}. \arx{1906.12219v2}.

\bibitem[PT13]{PTou}
J.~V.~Pereira and F.~Touzet,
\href{https://arxiv.org/abs/1210.5916v1}{\emph{Foliations with vanishing Chern classes}},
\href{https://doi.org/10.1007/s00574-013-0032-8}{Bull. Braz. Math. Soc. (N.S.) \textbf{44} (2013), 731--754}.

\bibitem[PM]{PM}
R.~P\'erez-Marco, \emph{Fixed points and circle maps},
Acta Math. \textbf{179} (1997), 243--294. \doi{10.1007/BF02392745}.

\bibitem[PTW]{PTW}
M.~Popa, B.~Taji and L.~Wu,
\href{https://arxiv.org/abs/1801.05898v4}{\emph{Brody hyperbolicity of base spaces of certain families of varieties}},
\href{https://doi.org/10.2140/ant.2019.13.2205}{Algebra Number Theory \textbf{13} (2019), 2205--2242}.

\bibitem[Sch]{n-Schmid}
W.~Schmid,
\href{https://doi.org/10.1007/BF01389674}{\emph{Variation of
Hodge structure. The singularities of the period mapping}},
Invent. Math. \textbf{22} (1973), 211--319.

\bibitem[Sch20]{Schwald}
M.~Schwald,
\href{https://doi.org/10.46298/epiga.2020.volume4.4557}{\emph{Fujiki relations and fibrations of irreducible symplectic varieties}},
\'{E}pijournal G\'eom. Alg\'ebrique \textbf{4} (2020), article~7.

\bibitem[Ser]{Serre}
J.-P.~Serre, \href{https://www.numdam.org/item/AIF_1956__6__1_0/}{\emph{G\'eom\'etrie
alg\'ebrique et g\'eom\'etrie analytique}}, Ann. Inst. Fourier
\textbf{6} (1955--1956), 1--42.

\bibitem[Sko]{k-Skoda}
H.~Skoda,
\href{https://www.numdam.org/item/BSMF_1972__100__353_0/}{\emph{Sous-ensembles
analytiques d'ordre fini ou infini dans $\CC^n$}},
Bull. Soc. Math. France \textbf{100} (1972), 353--408.

\bibitem[SP]{Stacks}
The Stacks Project Authors, \emph{The Stacks Project}.
\href{https://stacks.math.columbia.edu/tag/02KH}{Flat base change, Tag~02KH},
\href{https://stacks.math.columbia.edu/tag/02OC}{The theorem on formal functions,
Tag~02OC},
\href{https://stacks.math.columbia.edu/tag/02TW}{Projective space bundle formula, Tag~02TW},
\href{https://stacks.math.columbia.edu/tag/054K}{Chevalley's theorem, Tag~054K},
\href{https://stacks.math.columbia.edu/tag/088C}{Grothendieck's existence theorem, Proposition~30.25.4,
Tag~088C},
\href{https://stacks.math.columbia.edu/tag/0B5U}{Serre vanishing, Tag~0B5U},
\href{https://stacks.math.columbia.edu/tag/0BGP}{Lipman's resolution theorem, Tag~0BGP},
\href{https://stacks.math.columbia.edu/tag/0FVA}{Blow up formula, Tag~0FVA}.

\bibitem[Sut21]{Cheb}
A.~V.~Sutherland,
\href{https://math.mit.edu/classes/18.785/2021fa/LectureNotes28.pdf}{\emph{Global class field theory, the Chebotarev density theorem}},
MIT 18.785, lecture 28 (2021).

\bibitem[Tak95]{Takegoshi}
K.~Takegoshi, \href{https://doi.org/10.1007/BF01460997}{\emph{Higher direct images of canonical sheaves tensorized with semi-positive vector bundles by proper K\"ahler morphisms}},
Math. Ann. \textbf{303} (1995), 389--416.

\bibitem[Tos1]{k-TosSesh}
V.~Tosatti,
\emph{The Calabi--Yau theorem
and K\"ahler currents},
\href{https://doi.org/10.4310/ATMP.2016.v20.n2.a4}{Adv. Theor. Math. Phys. \textbf{20} (2016), 381--404}. \arx{1505.02124v3}.

\bibitem[Tos2]{k-Morse}
V.~Tosatti,
\href{https://arxiv.org/abs/2608.30153v3}{\emph{Transcendental Morse
inequality on K\"ahler manifolds}}, arXiv:2608.30153v3.

\bibitem[Tou]{Touzet}
F.~Touzet,
\emph{On the structure of codimension 1
foliations with pseudoeffective conormal bundle},
\href{https://doi.org/10.1007/978-3-319-24460-0_7}{in \emph{Foliation theory in algebraic geometry}, Simons Symp., Springer, 2016, 157--216}. \arx{1404.6985v1}.

\bibitem[Ued83]{U83}
T.~Ueda, \emph{On the neighborhood of a compact complex curve with
topologically trivial normal bundle}, J. Math. Kyoto Univ.
\textbf{22} (1983), 583--607. \doi{10.1215/kjm/1250521670}.

\bibitem[Ued91]{U91}
T.~Ueda, \href{https://ems.press/journals/prims/articles/3611}{\emph{Neighborhood of a rational curve with a node}},
Publ. Res. Inst. Math. Sci. \textbf{27} (1991), 681--693.
\doi{10.2977/prims/1195169425}.

\bibitem[Uen75]{Ueno}
K.~Ueno,
\href{https://doi.org/10.1007/BFb0070570}{\emph{Classification theory of algebraic varieties and compact complex spaces}},
Lecture Notes in Mathematics \textbf{439}, Springer, 1975.

\bibitem[UY86]{UY}
K.~Uhlenbeck and S.-T.~Yau,
\href{https://doi.org/10.1002/cpa.3160390714}{\emph{On the existence of Hermitian--Yang--Mills
connections in stable vector bundles}},
Comm. Pure Appl. Math. \textbf{39} (1986), suppl., S257--S293.
See also their \href{https://doi.org/10.1002/cpa.3160420505}{\emph{A note on our previous paper: On the existence of Hermitian Yang--Mills connections in stable vector bundles}},
ibid. \textbf{42} (1989), 703--707.

\bibitem[Vill]{n-Vill}
M.~B.~Villadsen,
\href{https://arxiv.org/abs/2401.09544v1}{\emph{Hodge modules
and K\"ahler morphisms}}, arXiv:2401.09544v1.

\bibitem[Vu]{k-Vu}
D.-V.~Vu,
\emph{Derivative of volumes
of big cohomology classes},
\href{https://doi.org/10.1512/iumj.2025.74.60525}{Indiana Univ. Math. J. \textbf{74} (2025), 1531--1560}. \arx{2307.15909v1}.

\bibitem[Wall]{Wall}
C.~T.~C.~Wall, \emph{Singular Points of Plane Curves},
London Mathematical Society Student Texts \textbf{63},
Cambridge University Press, 2004. \doi{10.1017/CBO9780511617560}.

\bibitem[W{\l}04]{Wlod}
J.~W{\l}odarczyk,
\emph{Simple Hironaka resolution in
characteristic zero},
\href{https://doi.org/10.1090/s0894-0347-05-00493-5}{J. Amer. Math. Soc. \textbf{18} (2005), 779--822}. \arx{math/0401401v1}.

\bibitem[Yau77]{k-YauPN}
S.-T.~Yau,
\href{https://www-fourier.univ-grenoble-alpes.fr/~demailly/source_files/bourbaki_190316/PNAS-1977-Yau-1798-9.pdf}{\emph{Calabi's conjecture and some new results in algebraic geometry}},
\href{https://doi.org/10.1073/pnas.74.5.1798}{Proc. Natl. Acad. Sci. USA \textbf{74} (1977), 1798--1799}.

\bibitem[Yau]{k-Yau}
S.-T.~Yau,
\href{https://doi.org/10.1002/cpa.3160310304}{\emph{On the Ricci
curvature of a compact K\"ahler manifold and the complex
Monge--Amp\`ere equation, I}}, Comm. Pure Appl. Math. \textbf{31}
(1978), 339--411.

\end{thebibliography}
\end{document}